\documentclass[10pt]{amsart}
\pdftrailerid{}
\usepackage{mathtools,amssymb,mathrsfs}
\usepackage{booktabs,array}
\usepackage{enumitem,needspace,setspace,etoolbox}
\setlist[enumerate]{font=\normalfont,beginpenalty=10000}
\setlist[enumerate,1]{label=(\roman*)}
\usepackage[a4paper,left=2.8cm,right=2.8cm,top=3cm,bottom=3cm]{geometry}
\usepackage[hidelinks]{hyperref}
\AddToHook{cmd/subsection/before}{\Needspace{4\baselineskip}}
\AddToHook{cmd/subsubsection/before}{\Needspace{6\baselineskip}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\makeatletter
\patchcmd{\@tocline}{\hfil\hbox}
  {\nobreak\leaders\hbox{\normalfont\kern.25em.\kern.25em}\hfill\hbox}
  {}{}
\patchcmd{\abstract}{\leftmargin3pc}{\leftmargin4pc}{}{}
\makeatother
\numberwithin{equation}{section}
\numberwithin{table}{section}
\allowdisplaybreaks
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}
\newcounter{proofstep}
\newcounter{proofstepanchor}

\AtBeginEnvironment{proof}{\setcounter{proofstep}{0}}
\makeatletter
\newcommand{\proof@heading}[1]{\par\if@inlabel\else\addvspace{\smallskipamount}\fi\noindent #1\par\nobreak}
\newcommand{\proofstep}[1]{%
  \par\stepcounter{proofstepanchor}\refstepcounter{proofstep}%
  \proof@heading{\textbf{Step~\theproofstep.} \emph{#1}}}
\newcommand{\proofcase}[1]{\proof@heading{\textbf{Case.} \emph{#1}}}
\makeatother

\newcommand{\FF}{\mathbb{F}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}

\newcommand{\Frob}{\mathop{\mathrm{Fr}}\nolimits}

\newcommand{\Cent}{C}
\newcommand{\Norm}{N}
\newcommand{\Zent}{\mathrm{Z}}
\newcommand{\Osub}{\mathrm{O}}
\newcommand{\via}[2]{{}^{#1}\!#2}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\RHom}{RHom}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Inf}{Inf}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\br}{Br}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\Db}{D^{\mathrm{b}}}
\newcommand{\Kb}{K^{\mathrm{b}}}
\newcommand{\Kh}{K}
\newcommand{\Dsg}{D_{\mathrm{sg}}}
\newcommand{\modc}{\operatorname{mod}}
\newcommand{\smod}{\underline{\operatorname{mod}}}
\newcommand{\sHom}{\underline{\operatorname{Hom}}}
\newcommand{\sEnd}{\underline{\operatorname{End}}}

\newcommand{\iso}{\cong}
\newcommand{\hs}{\simeq}
\newcommand{\dual}{^{\vee}}
\newcommand{\DD}{\Delta}

\newcommand{\ob}{\mathfrak{b}}
\newcommand{\oc}{\mathfrak{c}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\Sym}{\mathfrak{S}}
\newcommand{\Alt}{\mathfrak{A}}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\PSU}{\operatorname{PSU}}
\newcommand{\Sp}{\operatorname{Sp}}

\begin{document}
\title[The Kessar--Linckelmann refinement of Brou\'e's conjecture]{The Kessar--Linckelmann refinement of\\ Brou\'e's abelian defect group conjecture}
\date{}
\begin{abstract}
Let $p$ be a prime and $\mathcal{O}$ a complete discrete valuation ring of characteristic $0$ whose residue field has characteristic $p$. Let $\mathfrak{b}$ be a block of a finite group $G$ over $\mathcal{O}$ with an abelian defect group $P$. Brou\'e's abelian defect group conjecture of 1990 predicts that $\mathfrak{b}$ and its Brauer correspondent in $\mathcal{O}N_G(P)$ are derived equivalent if the field of fractions of $\mathcal{O}$ is sufficiently large. Rickard suggested that for principal blocks the equivalence could be chosen to be splendid. In 2018 Kessar and Linckelmann conjectured that $\mathfrak{b}$ and its Brauer correspondent are splendidly Rickard equivalent over $\mathcal{O}$ without any splitting field hypothesis. Craven and Rouquier reduced several forms of Brou\'e's conjecture for principal blocks to simple groups, generalising a reduction of Marcus. This preprint proposes a proof of the Kessar--Linckelmann conjecture, and hence of Brou\'e's abelian defect group conjecture, for all primes. The proposed proof gives a complex over the minimal complete discrete valuation ring of $\mathfrak{b}$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\setcounter{tocdepth}{2}

\section{Introduction}

Let $p$ be a prime, $G$ a finite group and $\OO$ a complete discrete valuation ring of characteristic $0$ whose residue field has characteristic $p$. Let $\ob$ be a block of $\OO G$ with an abelian defect group $P$, and let $\oc$ be its Brauer correspondent in $\OO\Norm_G(P)$. Brou\'e's abelian defect group conjecture, in the form of~\cite[Conjecture~6.7.10]{Linck18}, predicts that the bounded derived categories of the block algebras $\OO G\ob$ and $\OO\Norm_G(P)\oc$ are equivalent. For Brou\'e's original question see~\cite[Question~6.2]{Broue90}.

Rickard~\cite[Section~2]{Rickard96} introduced splendid equivalences between blocks of two finite groups with a common Sylow $p$-subgroup $P$. They are given by complexes of $p$-permutation bimodules. Linckelmann~\cite[Definition~9.7.5]{Linck18} defines splendid equivalences for blocks with a common defect group by means of almost source idempotents. Rickard~\cite[Section~6]{Rickard98a} suggested for principal blocks that Brou\'e's conjecture should still hold if the derived equivalence is required to be splendid. For arbitrary blocks with abelian defect groups see~\cite[Conjecture~9.7.6]{Linck18}. Kessar and Linckelmann~\cite{KL18} conjectured the existence of a splendid Rickard equivalence between a block with abelian defect group and its Brauer correspondent over every complete discrete valuation ring $\OO$ of characteristic $0$ whose residue field has characteristic $p$. They assume neither that the field of fractions of $\OO$ is sufficiently large nor that $\OO$ is unramified.

\begin{definition}\label{def:splendidO}
Let $p$ be a prime and $(K,\OO,k_0)$ a \emph{$p$-modular system}, that is, $\OO$ is a complete discrete valuation ring of characteristic $0$ with field of fractions $K$ and residue field $k_0$ of characteristic $p$. Let $G$ be a finite group, $\ob$ a block of $\OO G$ with a defect group $P$, $H=\Norm_G(P)$ and $\oc$ the Brauer correspondent of $\ob$ in $\OO H$. We regard an $(\OO G,\OO H)$-bimodule $M$ as an $\OO[G\times H]$-module by $(g,h)m=gmh^{-1}$, and for $R\le P$ let $\DD R=\{(u,u):u\in R\}\le G\times H$. A bounded complex $Y$ of $(\OO G\ob,\OO H\oc)$-bimodules is a \emph{splendid Rickard complex} if its terms are direct summands of finite direct sums of the modules $\OO[(G\times H)/\DD R]$ with $R\le P$ and
\begin{equation*}
 Y\otimes_{\OO H}\Hom_{\OO}(Y,\OO)\hs\OO G\ob,\qquad \Hom_{\OO}(Y,\OO)\otimes_{\OO G}Y\hs\OO H\oc
\end{equation*}
as complexes of $(\OO G,\OO G)$-bimodules and of $(\OO H,\OO H)$-bimodules, where $\hs$ denotes homotopy equivalence.
\end{definition}

Rouquier~\cite[Section~10.2.3]{Rouquier98} used Rickard's condition on the terms of the complex in Definition~\ref{def:splendidO} for blocks with a common defect group.

\begin{conjecture}[{Kessar and Linckelmann~\cite{KL18}}]\label{conj:kl}
Let $p$ be a prime, $(K,\OO,k_0)$ a $p$-modular system, $G$ a finite group and $\ob$ a block of $\OO G$ with an abelian defect group $P$. Let $\oc$ be the Brauer correspondent of $\ob$ in $\OO\Norm_G(P)$. Then there is a splendid Rickard complex of $(\OO G\ob,\OO\Norm_G(P)\oc)$-bimodules.
\end{conjecture}

By~\cite[Theorem~1.3(b)]{KL18} a splendid Rickard equivalence over $\OO$ induces a bijection of irreducible characters which commutes with the action of the absolute Galois group of the field of fractions. The two blocks have the same minimal complete discrete valuation ring in the sense of~\cite[Definition~1.8]{KL18}. As Kessar and Linckelmann~\cite{KL18} observed, over this ring Conjecture~\ref{conj:kl} implies Navarro's stronger form of the Alperin--McKay conjecture~\cite[Conjecture~B]{Nav04} for blocks with abelian defect groups. By a theorem of Boltje~\cite[Theorem~1.4]{Bol24}, Conjecture~\ref{conj:kl} for $\OO=\ZZ_p$ implies the stronger forms of the Alperin--McKay conjecture due to Isaacs and Navarro~\cite[Conjecture~B]{IN02} and to Turull~\cite{Tur08,Tur13} for blocks with abelian defect groups.

Conjecture~\ref{conj:kl} is known in several cases. Kessar and Linckelmann~\cite[Theorem~1.12]{KL18} proved the conjecture for nontrivial cyclic defect groups with the complexes constructed by Rouquier~\cite[Theorem~10.1]{Rouquier98}. Huang~\cite[Theorem~3]{Huang23} proved it for Klein four defect groups. For principal blocks over $\ZZ_p$ Craven and Rouquier~\cite[Theorem~4.36(a)]{CR13} give the result for $p=2$, due to Marcus~\cite{Mar02}, and for $p=3$ with $|P|\le9$. For $P\iso C_3\times C_3$ Koshitani and Kunugi~\cite[Theorem~0.2]{KK02} proved the splendid equivalence of principal blocks over an algebraically closed field of characteristic $3$ and over a complete discrete valuation ring with this residue field.

For blocks with nontrivial abelian defect groups Chuang and Rouquier~\cite[Theorem~7.6]{ChR08} proved the result over $\ZZ_{(p)}$ for symmetric groups and Huang~\cite[Theorem~1.2]{Huang24a} over $\ZZ_p$ for alternating groups. For double covers of symmetric and alternating groups Du and Huang~\cite[Theorems~1.2 and~1.10]{DH26} proved Conjecture~\ref{conj:kl} for $p=2$ and, for odd $p$, for spin RoCK blocks of positive weight less than $p$. For these RoCK blocks Kleshchev and Livesey~\cite[Theorem~B]{KlL25b} had constructed splendid Rickard equivalences when the residue field of $\OO$ is algebraically closed and its field of fractions is sufficiently large. Over algebraically closed fields of odd characteristic Brou\'e's conjecture for the blocks of these double covers was proved by Brundan and Kleshchev~\cite[Corollary~16.5]{BK26} and by Ebert, Lauda and Vera~\cite[Corollary~6.4]{ELV23}.

Huang, Li and Zhang~\cite[Theorem~1.1]{HLZ23} proved Conjecture~\ref{conj:kl} for the blocks of $\SL_2(q)$ and $\GL_2(q)$ if $q$ is a power of $p$. They also proved it in~\cite[Theorem~1.2]{HLZ24} for the unipotent blocks of $\GL_n(q)$ if $q$ is prime to $p$. Over $\FF_p$ Boltje and Y\i lmaz~\cite[Theorem~A]{BY22} constructed splendid Rickard equivalences for certain blocks of $p$-nilpotent groups. Miller~\cite[Theorem~1]{Miller25} did so for all blocks of $p$-nilpotent groups with abelian Sylow $p$-subgroups and in~\cite[Theorem~1.1]{Miller26} for certain blocks of $p$-solvable groups.

We recall some results on Brou\'e's conjecture for a sufficiently large $p$-modular system with algebraically closed residue field. Wu, Zhang and Zhou~\cite{WZZ18} proved that a block with defect group $C_{2^n}\times C_{2^n}\times C_{2^m}$, where $n\ge2$ and $m\ge1$, is Morita equivalent to its Brauer correspondent.

Let $T$ be the hyperfocal subgroup of a block with defect group $P$. Suppose that $T$ is cyclic. Watanabe~\cite{W05} proved that the block and its Brauer correspondent are isotypic when $P$ is abelian. Hu and Zhou~\cite[Theorem~1.1]{HZ22} extended this result to the case where $P/T$ is abelian. For abelian $P$, Hu, Zhang and Zhou~\cite[Theorem~1.1]{HZZ24} proved that the two blocks are Rickard equivalent. When $P$ is abelian we have $T=[P,E]$, where $E$ is the inertial quotient of the block~\cite[p.~2194]{HZZ24}. In this case Corollary~\ref{cor:cyclic} gives a splendid Rickard complex over an algebraic closure of $\FF_p$ which satisfies the invariance condition~\eqref{eq:strong} described below.

Categorical actions have also been used to prove cases of Brou\'e's conjecture. Let $q$ be an odd prime power and $p$ an odd prime not dividing $q$. Dudas, Varagnolo and Vasserot~\cite[Theorem~C]{DVV19} proved the conjecture for unipotent blocks of $\mathrm{GU}_n(q)$ when the order of $-q$ modulo $p$ is even and greater than two. If $p$ does not divide $q-1$, Li, Shan and Zhang~\cite{LSZ25} constructed categorical actions of Kac--Moody algebras on the categories of representations over $\overline{\FF}_p$ of the finite symplectic and full orthogonal groups over $\FF_q$.

A \emph{section} of a group $G$ is a group $U/V$, where $U$ is a subgroup of $G$ and $V$ is a normal subgroup of $U$. We propose a proof of Conjecture~\ref{conj:kl} for every prime. Theorem~\ref{th:relative} reduces the problem to $46$ blocks of quasisimple groups. The supplement~\cite{Zha26} treats these blocks. We first give the results that follow from the reduction alone. For $p=2$ and for $p\ge13$ the proposed proof does not need the supplement.

Let $k$ be an algebraic closure of $\FF_p$ and let $b$ be a block of $kG$ with an abelian defect group $P$. Condition~\eqref{eq:strong} requires a splendid Rickard complex between $b$ and its Brauer correspondent. For each pair of an automorphism of $G$ and a power of the Frobenius automorphism of $k$ which together fix $b$ and $P$, the twist by this pair must be homotopy equivalent to the complex. Suppose that this condition holds for all blocks of $kG$ with abelian defect groups. Then by Theorem~\ref{th:descent} Conjecture~\ref{conj:kl} holds for $G$ and all $p$-modular systems $(K,\OO,k_0)$.

For principal blocks Marcus~\cite[Theorem~5.1]{Mar96} and Craven and Rouquier~\cite[Theorem~4.35]{CR13} reduced forms of Brou\'e's conjecture to simple groups. Let $N$ be a normal subgroup of a finite group $H$ and suppose that $\OO$ has algebraically closed residue field. For blocks of $\OO N$ with abelian defect groups, Marcus~\cite[(2.5) and (4.1.1)]{Mar99} formulated an equivariant version of Brou\'e's conjecture. It asserts that one can choose a splendid equivalence with the Brauer correspondent such that the complex is isomorphic in the derived category to each of its twists by elements of the stabiliser of the block in $H/N$.

For principal blocks of groups with abelian Sylow $p$-subgroups, Zhou~\cite[Theorem~1.1]{Zhou15} proved a reduction over algebraically closed fields of characteristic $p$ with an invariance hypothesis. The hypothesis is that for each nonabelian composition factor $L$ of the group there is a splendid Rickard complex for the principal block of $L$ and its Brauer correspondent which is isomorphic to its twist by every automorphism of $L$ stabilising the chosen Sylow $p$-subgroup. Condition~\eqref{eq:strong} concerns arbitrary blocks with abelian defect groups and requires invariance up to homotopy under the simultaneous action of group automorphisms and powers of Frobenius.

\begin{theorem}\label{th:relative}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$, $G$ a finite group and $b$ a block of $kG$ with an abelian defect group $P$. Let $\mathcal{T}$ be the set of all pairs $(J,b_J)$ of a quasisimple group $J$ and a block $b_J$ of $kJ$ which are listed for the prime $p$ in Table~\textup{\ref{tab:list}} and are not marked by a dagger. Suppose that~\eqref{eq:strong} holds for $b_J$ for every pair $(J,b_J)$ in $\mathcal{T}$ such that $J/\Zent(J)$ is isomorphic to a section of $G$ and a defect group of $b_J$ is isomorphic to a direct factor of $P$. Then~\eqref{eq:strong} holds for $b$.
\end{theorem}

Up to isomorphisms $J\to J'$ whose $k$-linear extension maps $b_J$ to $b_{J'}$, the set $\mathcal{T}$ in Theorem~\ref{th:relative} has $8$ elements for $p=3$, $26$ for $p=5$, $11$ for $p=7$ and $1$ for $p=11$, and it is empty for all other primes. If $(J,b_J)\in\mathcal{T}$, then $J/\Zent(J)$ is a sporadic group or is isomorphic to $\Omega_8^+(2)$, $\mathsf{G}_2(4)$, $\mathsf{F}_4(2)$ or ${}^2\mathsf{E}_6(2)$. By Proposition~\ref{prop:enumeration} the defect groups of $b_J$ are elementary abelian. They have order $81$ if $b_J$ is the principal $3$-block of $\mathrm{O'N}$, and order $p^2$ in all other cases. In~\cite[Theorem~1.1]{Zha26} we prove~\eqref{eq:strong} for the pairs in $\mathcal{T}$. Of the pairs in the table, $14$ for $p=3$ and two for $p=5$ are marked by a dagger. We prove~\eqref{eq:strong} for them in Propositions~\ref{list:ninelist} and~\ref{list:jtwo}, respectively.

\begin{theorem}\label{th:first}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$ and $G$ a finite group. For $p\in\{3,5,7,11\}$ suppose that no section of $G$ is isomorphic to one of the groups in the line for the prime $p$ of the following list.
\begin{center}
\begin{tabular}{@{}ll@{}}
$p=3$ & $\mathrm{O'N}$, $\mathrm{Fi}_{24}'$, $\mathsf{F}_4(2)$\\
$p=5$ & $\mathsf{G}_2(4)$, $\mathrm{He}$, $\Omega_8^+(2)$\\
$p=7$ & $\mathrm{Co}_1$, $\mathrm{Th}$, $\mathsf{F}_4(2)$\\
$p=11$ & $\mathbb{M}$
\end{tabular}
\end{center}
Then the following hold.
\begin{enumerate}
\item Condition~\eqref{eq:strong} holds for every block of $kG$ with an abelian defect group.
\item Let $(K,\OO,k_0)$ be a $p$-modular system, $\ob$ a block of $\OO G$ with an abelian defect group $P$ and $\oc$ the Brauer correspondent of $\ob$ in $\OO\Norm_G(P)$. Then there is a splendid Rickard complex of $(\OO G\ob,\OO\Norm_G(P)\oc)$-bimodules.
\end{enumerate}
\end{theorem}

From Theorem~\ref{th:relative} we also obtain a criterion in terms of the cyclic direct factors of a defect group.

\begin{corollary}\label{cor:firstfactor}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$, $G$ a finite group and $P$ a finite abelian $p$-group. Let $m$ be the number of cyclic factors of order $p$ in a decomposition of $P$ into a direct product of cyclic groups of prime power order. For $p=3$ and $m<4$ let $\mathcal{S}=\{\mathrm{Fi}_{24}',\mathsf{F}_4(2)\}$. For $p=3$ and $m\ge4$, or for $p\in\{5,7,11\}$, let $\mathcal{S}$ consist of the groups listed for $p$ in Theorem~\textup{\ref{th:first}}. For $p=2$ or $p\ge13$ let $\mathcal{S}=\emptyset$. Suppose that $m<2$ or that no section of $G$ is isomorphic to a group in $\mathcal{S}$. Then the following hold.
\begin{enumerate}
\item Condition~\eqref{eq:strong} holds for every block of $kG$ with a defect group isomorphic to $P$.
\item Let $(K,\OO,k_0)$ be a $p$-modular system, $\ob$ a block of $\OO G$ with a defect group $D$ isomorphic to $P$ and $\oc$ the Brauer correspondent of $\ob$ in $\OO\Norm_G(D)$. Then there is a splendid Rickard complex of $(\OO G\ob,\OO\Norm_G(D)\oc)$-bimodules.
\end{enumerate}
\end{corollary}

In particular, for every prime $p$ and every finite group $G$ these conclusions hold for blocks with abelian defect groups in which at most one cyclic factor has order $p$. The orders of the simple groups in Theorem~\ref{th:first} imply the following corollary.

\begin{corollary}\label{cor:first}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$ and $G$ a finite group. Suppose that one of the following conditions holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $p=2$ or $p\ge13$.
\item We have $p=3$, and at least one of the primes $5$ and $7$ does not divide $|G|$.
\item We have $p=5$, and $7$ does not divide $|G|$.
\item We have $p=7$, and $13$ does not divide $|G|$.
\item We have $p=11$, and $71$ does not divide $|G|$.
\end{enumerate}
Then~\eqref{eq:strong} holds for every block of $kG$ with an abelian defect group. Moreover, for every $p$-modular system $(K,\OO,k_0)$ and every block of $\OO G$ with an abelian defect group there is a splendid Rickard complex between the block and its Brauer correspondent.
\end{corollary}

\Needspace{11\baselineskip}
We now state the result obtained by combining Theorem~\ref{th:relative} with the supplement.

\begin{theorem}\label{th:full}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$ and $G$ a finite group. Then the following hold.
\begin{enumerate}
\item Condition~\eqref{eq:strong} holds for every block of $kG$ with an abelian defect group.
\item Let $(K,\OO,k_0)$ be a $p$-modular system and let $\ob$ be a block of $\OO G$ with an abelian defect group $P$. Then $\ob$ and its Brauer correspondent in $\OO\Norm_G(P)$ are splendidly Rickard equivalent over $\OO$.
\end{enumerate}
\end{theorem}

Theorem~\ref{th:full} implies Brou\'e's abelian defect group conjecture. If $K$ is a splitting field for all subgroups of $G$, then in Theorem~\ref{th:full}\textup{(ii)} the block $\ob$ and its Brauer correspondent are isotypic by Corollary~\ref{cor:broue}. The consequences for characters and weights are given in Corollaries~\ref{cor:characters}, \ref{cor:navarro} and~\ref{cor:weights}.

To prove Theorem~\ref{th:relative} we consider in Section~\ref{sec:min} a minimal counterexample to~\eqref{eq:strong} in the class of pairs in Theorem~\ref{th:main}. For such a pair $(G,b)$ the group $G$ is quasisimple and its centre has order prime to $p$. The inertial quotient $E$ of $b$ acts on a defect group $P$ of $b$ with $\Cent_P(E)=1$. To see this suppose that $R=\Cent_P(E)\ne1$. We apply minimality to a block of $k[\Cent_G(R)/R]$ with defect group $P/R$. We glue complexes for the centralisers of nontrivial subgroups of $P$ as in Theorem~\ref{th:glue}. By Theorem~\ref{th:reduce} we lift the resulting stable equivalence to a splendid Rickard equivalence. We thus obtain~\eqref{eq:strong} for $b$, a contradiction.

For groups of Lie type in characteristic different from $p$ we follow a proposal of Brou\'e~\cite[p.~81]{Broue90} and use the complex of a Deligne--Lusztig variety when there is a Levi subgroup adapted to $P$ in the sense of Definition~\ref{g2:adapted}. A filtration by relative position as in the work of Eteve~\cite[Lemmas~2.3.1 and~2.4.1]{Eteve26} is used in Theorem~\ref{g1:main} to study the composite of Deligne--Lusztig induction and its right adjoint. For elementary abelian defect groups of order $p^2$ we use Theorem~\ref{r2:stable} on equivalences of stable categories. By Corollary~\ref{r2:main}\textup{(i)} a $k$-linear derived equivalence between $b$ and its Brauer correspondent then implies the existence of a splendid Rickard complex. For the covering groups of alternating groups at odd primes we follow Brundan and Kleshchev~\cite[Section~16]{BK26} in changing the core of a spin block. For blocks of the same positive weight whose cores satisfy the parity condition in Proposition~\ref{sp:core} we construct a splendid Rickard complex. Its Frobenius twist is isomorphic to the complex itself or to its twist on the right by conjugation by a lift of an odd permutation. For $p=2$ we prove~\eqref{eq:strong} in Theorem~\ref{g5:ptwo} by means of a theorem of Eaton, Kessar, K\"ulshammer and Sambale~\cite[Theorem~6.1]{EKKS14} on blocks of quasisimple groups.

The proofs of Theorems~\ref{th:relative} and~\ref{th:first} use the classification of the finite simple groups. For $p\le11$ they also depend on computer calculations, listed in Section~\ref{list:calculations}. For $p\ge13$ the proofs do not use these calculations. The additional calculations for Theorem~\ref{th:full} are given in the supplement.

\section{Splendid Rickard complexes and automorphisms}\label{sec:results}

\subsection{Conventions}\label{sec:conventions}

Throughout, $p$ is a prime, $k$ is an algebraic closure of $\FF_p$ and $\Frob$ is the automorphism $a\mapsto a^p$ of $k$. For elements $x,g$ of a group we write ${}^gx=gxg^{-1}$ and $x^g=g^{-1}xg$. If an element $g$ of a group normalises a subgroup $U$, then $\intr(g)$ denotes the automorphism $x\mapsto{}^gx$ of $U$. Automorphisms act from the left.

Algebras over a field are finite dimensional, and algebras over a complete discrete valuation ring $\OO$ are finitely generated and free as $\OO$-modules. Unless otherwise stated, modules are finitely generated left modules. On an $(A,B)$-bimodule the two actions of the ground field or of $\OO$ agree. Such a bimodule is \emph{projective on both sides} if it is projective as a left $A$-module and as a right $B$-module. For finite groups $G,H$ we regard a $(kG,kH)$-bimodule $M$ as a $k[G\times H]$-module, and an $(\OO G,\OO H)$-bimodule $M$ as an $\OO[G\times H]$-module, by $(g,h)m=gmh^{-1}$. The dual of a module $M$ is $M\dual=\Hom_k(M,k)$ over $k$ and $M\dual=\Hom_\OO(M,\OO)$ over $\OO$. The dual of an $(A,B)$-bimodule is a $(B,A)$-bimodule.

Complexes are cochain complexes, and they are bounded if nothing else is said. A module is regarded as a complex in degree $0$. For a complex $X$ with the differential $d$ we write $X[1]$ for the complex with $X[1]^i=X^{i+1}$ and the differential $-d$, and $X\dual$ for the complex with $(X\dual)^i=(X^{-i})\dual$ and the differential $f\mapsto(-1)^ifd$ for $f\in(X^{-i})\dual$. A tensor product of complexes $X$ and $Y$ has the differential $x\otimes y\mapsto dx\otimes y+(-1)^ix\otimes dy$ for $x\in X^i$ and $y\in Y^j$. A \emph{contraction} of $X$ is a homotopy $s$ with $ds+sd=1$, and $X$ is \emph{contractible} if it has a contraction. We denote by $\Kb(\mathcal{E})$ the homotopy category of bounded complexes over an additive category $\mathcal{E}$, and by $\Db(A)$ the derived category of bounded complexes of modules over an algebra $A$. The groups of homotopy classes of chain maps are denoted by $\Hom_{\Kh}$ and $\End_{\Kh}$. The sign $\hs$ denotes homotopy equivalence of complexes of modules or bimodules, and $\iso$ denotes isomorphism in all categories. We say that an object $X$ has the image $Y$ under a functor $F$ if $F(X)\iso Y$.

Let $G$ and $H$ be finite groups. For a common subgroup $Q$ of $G$ and $H$ let $\DD Q=\{(u,u):u\in Q\}$, a subgroup of $G\times H$. A \emph{$p$-permutation module} is a direct summand of a permutation module. For a $p$-subgroup $Q$ of $G$ and a $kG$-module $M$ let $M(Q)=M^Q/\sum_{Q'<Q}\Tr_{Q'}^Q(M^{Q'})$ be the Brauer construction, where $\Tr_{Q'}^Q(m)=\sum_{u\in Q/Q'}um$ for $m\in M^{Q'}$ is the relative trace. Let $Q$ act on $kG$ by conjugation. The Brauer homomorphism $\br_Q\colon(kG)^Q\to k\Cent_G(Q)$ sends $\sum_{g\in G}a_gg$ to $\sum_{g\in\Cent_G(Q)}a_gg$. A \emph{block} of $kG$ or $\OO G$ is a primitive central idempotent, and $kGb$ is the \emph{block algebra} of the block $b$ of $kG$.

\Needspace{7\baselineskip}
\subsection{Definitions and statements}

\begin{definition}\label{def:splendid}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$ and $A,B$ symmetric $k$-algebras. A \emph{Rickard complex} of $(A,B)$-bimodules is a bounded complex $X$ of $(A,B)$-bimodules which are projective on both sides, such that
\begin{equation}\label{eq:rickard}
 X\otimes_BX\dual\hs A,\qquad X\dual\otimes_AX\hs B
\end{equation}
as complexes of $(A,A)$-bimodules and of $(B,B)$-bimodules, where $X\dual$ is the $k$-dual complex and $\hs$ denotes homotopy equivalence. Let $G,H$ be finite groups, $b$ a block of $kG$ and $c$ a block of $kH$. A Rickard complex of $(kGb,kHc)$-bimodules is \emph{splendid} if all its terms are $p$-permutation $k[G\times H]$-modules.
\end{definition}

This definition does not require a common defect group or a choice of almost source idempotents. Let $R$ be a commutative ring and $\tau$ an automorphism of $R$. Let $A_1$, $A_2$, $B_1$ and $B_2$ be $R$-algebras, and let $\gamma\colon A_1\to A_2$ and $\gamma'\colon B_1\to B_2$ be $\tau$-semilinear ring isomorphisms. For a complex $X$ of $(A_1,B_1)$-bimodules let $\via{(\gamma,\gamma')}{X}$ be the complex of $(A_2,B_2)$-bimodules with elements $\via{(\gamma,\gamma')}{x}$, $x\in X$, the differential of $X$ and
\begin{equation}\label{eq:twistdef}
 \via{(\gamma,\gamma')}{(axa')}=\gamma(a)\,\via{(\gamma,\gamma')}{x}\,\gamma'(a')\qquad(a\in A_1,\ a'\in B_1).
\end{equation}
For a complex $U$ of $A_1$-modules let $\via{\gamma}{U}=\via{(\gamma,\tau)}{U}$, where $B_1=B_2=R$.

Let $G$ be a finite group and $b$ a block of $kG$ with defect group $P$. Let $H=\Norm_G(P)$ and let $c=\br_P(b)$ be the Brauer correspondent of $b$ in $kH$. A pair $\gamma=(\alpha,\sigma)$ with $\alpha\in\Aut(G)$ and $\sigma\in\langle\Frob\rangle$ acts on $kG$ by $\gamma(\sum a_gg)=\sum\sigma(a_g)\alpha(g)$, and for a subgroup $U$ of $G$ we write $\gamma(U)=\alpha(U)$. Let $\cA(G,b,P)$ be the group of all pairs $\gamma$ with $\gamma(P)=P$ and $\gamma(b)=b$. Let $\gamma\in\cA(G,b,P)$. Then $\gamma(H)=H$, since $\gamma(P)=P$. We have $\br_P(\gamma(x))=\gamma(\br_P(x))$ for $x\in(kG)^P$, and hence $\gamma(c)=c$. For a complex $X$ of $(kGb,kHc)$-bimodules we write $\via{\gamma}{X}=\via{(\gamma,\gamma')}{X}$, where $\gamma'$ is the restriction of $\gamma$ to $kH$. For $h\in H$ the pair $(\intr(h),1)$ belongs to $\cA(G,b,P)$, and $\via{(\intr(h),1)}{x}\mapsto hxh^{-1}$ is an isomorphism $\via{(\intr(h),1)}{X}\to X$. We study the following condition on a block $b$ of $kG$ with abelian defect group $P$.
\begin{equation}\label{eq:strong}
\begin{gathered}
\text{There is a splendid Rickard complex $X$ of $(kGb,k\Norm_G(P)\br_P(b))$-bimodules}\\
\text{such that $\via{\gamma}{X}\hs X$ for all $\gamma\in\cA(G,b,P)$.}
\end{gathered}
\end{equation}
The condition does not depend on the choice of $P$. The defect groups of $b$ are conjugate in $G$, and the twist~\eqref{eq:twistdef} by conjugation with $g\in G$ maps a complex as in~\eqref{eq:strong} for $P$ to such a complex for ${}^gP$. If $P=1$, then $\Norm_G(P)=G$ and $\br_P(b)=b$, and~\eqref{eq:strong} holds for $b$ with $X=kGb$, since $\via{\gamma}{x}\mapsto\gamma(x)$ is an isomorphism from $\via{\gamma}{X}$ to $X$. In Definition~\ref{def:splendid} the only conditions on the individual terms of $X$ are that they be $p$-permutation bimodules projective on both sides. If~\eqref{eq:strong} holds for $b$, then by Corollary~\ref{cor:normalised}\textup{(i), (ii)} with $Z=1$ and Lemma~\ref{lem:vertex}\textup{(i)} we may choose $X$ such that its terms are direct summands of finite direct sums of the modules $k[(G\times\Norm_G(P))/\DD R]$ with $R\le P$. This is the form of the terms which is required over $\OO$ in Definition~\ref{def:splendidO}.

\begin{theorem}\label{th:descent}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$ and $(K,\OO,k_0)$ a $p$-modular system such that $k_0$ and $k$ are subfields of an algebraically closed field $k'$. Let $G$ be a finite group, $\ob$ a block of $\OO G$ with an abelian defect group $P$, $\oc$ its Brauer correspondent in $\OO\Norm_G(P)$ and $\overline{\ob}$ the image of $\ob$ in $k_0G$. Let $b$ be a block of $kG$ with $b\,\overline{\ob}=b$ in $k'G$. Then $P$ is a defect group of $b$. If~\eqref{eq:strong} holds for $b$, then there is a splendid Rickard complex $Y$ of $(\OO G\ob,\OO\Norm_G(P)\oc)$-bimodules in the sense of Definition~\textup{\ref{def:splendidO}}.
\end{theorem}

The ring $\OO$ may be ramified, and neither $k_0$ nor the field of fractions of $\OO$ is assumed to be a splitting field for the subgroups of $G$. If~\eqref{eq:strong} holds for $b$, then the complex $Y$ of Theorem~\ref{th:descent} induces an equivalence between the derived categories of $\OO G\ob$ and $\OO\Norm_G(P)\oc$. Every isomorphism between two algebraic closures of $\FF_p$ commutes with the maps $a\mapsto a^p$. Hence~\eqref{eq:strong} does not depend on the choice of $k$, and we may assume that $k$ is a subfield of an algebraic closure $k'$ of $k_0$. The blocks of $k'G$ belong to $kG$, because $k$ is algebraically closed. So for every block $\ob$ of $\OO G$ there is a block $b$ of $kG$ with $b\,\overline{\ob}=b$. Therefore by Theorem~\ref{th:descent} Conjecture~\ref{conj:kl} holds for all blocks of $\OO G$ with abelian defect groups if~\eqref{eq:strong} holds for all blocks of $kG$ with abelian defect groups.

For a block $b$ of $kG$ with abelian defect group $P$ let $e$ be a block of $k\Cent_G(P)$ with $e\br_P(b)=e$ and let $\Norm_G(P,e)$ be the stabiliser of $e$ in $\Norm_G(P)$. The \emph{inertial quotient} of $b$ is $E=\Norm_G(P,e)/\Cent_G(P)$. It acts on $P$ by conjugation.

\begin{theorem}\label{th:main}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$, $G_0$ a finite group and $\mathcal{D}$ a class of finite abelian $p$-groups. Suppose that every group isomorphic to a direct factor of a group in $\mathcal{D}$ belongs to $\mathcal{D}$. Let $\mathcal{I}$ be the class of all pairs $(G,b)$ such that $G$ is a finite group, $G/\Zent(G)$ is isomorphic to a section of $G_0$ and $b$ is a block of $kG$ with a defect group in $\mathcal{D}$. Suppose that~\eqref{eq:strong} fails for some pair in $\mathcal{I}$, and let $(G,b)$ be such a pair for which $(|G:\Zent(G)|,|G|)$ is least in the lexicographic order. Let $P$ be a defect group of $b$ and $E$ the inertial quotient of $b$, which acts on $P$ by conjugation. Then the following hold.
\begin{enumerate}
\item The group $G$ is quasisimple, and $\Zent(G)$ is a cyclic group of order prime to $p$.
\item The block $b$ lies over a faithful linear character $\lambda\colon\Zent(G)\to k^\times$, that is, $zb=\lambda(z)b$ for all $z\in\Zent(G)$.
\item The group $P$ is not cyclic, $\Cent_P(E)=1$ and $P=[P,E]$.
\end{enumerate}
\end{theorem}

\section{Permutation modules and blocks}\label{sec:prelim}

\subsection{Permutation modules and complexes}\label{sec:perm}

Let $L$ be a finite group and $D$ a $p$-subgroup of $L$. The Brauer construction $M(D)$ of a $kL$-module $M$ is a module for $\Norm_L(D)$ on which $D$ acts trivially. We write $[x]$ for the image of $x\in M^D$ in $M(D)$ and $f(D)\colon M(D)\to N(D)$ for the map induced by a homomorphism $f\colon M\to N$ of $kL$-modules. For a complex $X$ of $kL$-modules we write $X(D)$ for the complex obtained by applying the Brauer construction at $D$ term by term. Every transitive permutation module of a finite $p$-group is indecomposable, since its fixed point space has dimension $1$ and every nonzero module has a nonzero fixed point. Hence by the Krull--Schmidt theorem a $p$-permutation module $M$ has a basis $\Sigma$ permuted by $D$, and the images of the elements of $\Sigma^D$ form a basis of $M(D)$. It follows that for $p$-permutation modules $M,N$ there are natural isomorphisms
\begin{equation}\label{eq:brauerrules}
 (M\otimes_kN)(D)\iso M(D)\otimes_kN(D),\quad M\dual(D)\iso M(D)\dual,\quad M(D)(D')\iso M(D')
\end{equation}
where in the third isomorphism $D'$ is a $p$-subgroup of $L$ with $D\le D'\le\Norm_L(D)$. The first two are isomorphisms of $k\Norm_L(D)$-modules. The isomorphism $M(D)(D')\iso M(D')$ is equivariant for $\Norm_L(D)\cap\Norm_L(D')$ and sends $[[x]]$ to $[x]$ for $x\in M^{D'}$. Indeed one can use a basis permuted by $D'$. The isomorphism for the dual is induced by the pairing $M^D\times(M\dual)^D\to k$, which vanishes on relative traces from proper subgroups of $D$. Let $M$ be an indecomposable $p$-permutation module with vertex $D$. Then $M$ is a summand of $\Ind_D^L\Res_D^L M$, a direct sum of modules $k[L/R]$, where $R$ runs through the stabilisers in $D$ of orbit representatives in a basis of $M$ permuted by $D$. By the Krull--Schmidt theorem $M$ is a summand of one such module, and then $R=D$ by minimality. Thus the basis has a $D$-fixed element. Hence $M(D')\ne0$ for every subgroup $D'$ of a conjugate of $D$. Conversely, if $M(D')\ne0$ for a $p$-subgroup $D'$ of $L$, then $D'$ fixes a coset in $L/D$ and is therefore contained in a conjugate of $D$. If a central $p$-subgroup $Z$ of $L$ acts trivially on $M$, then $Z\le D$. Since $Z$ fixes each basis element, the basis permuted by $D$ is permuted by $DZ$ and has a $DZ$-fixed element. Hence $M(DZ)\ne0$, and $DZ$ is contained in a conjugate of $D$. Therefore $DZ=D$. By the vertices of a $p$-permutation module we mean the vertices of its indecomposable direct summands.

\begin{lemma}\label{lem:maps}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $L$ be a finite group, $D$ a $p$-subgroup of $L$ and $W=\Norm_L(D)/D$, and let $M$ and $N$ be $p$-permutation $kL$-modules. Then the following hold.
\begin{enumerate}
\item Suppose that the vertices of $M$, or those of $N$, are conjugate to subgroups of $D$. Then the map $\Hom_{kL}(M,N)\to\Hom_{kW}(M(D),N(D))$, $f\mapsto f(D)$, is surjective, and its kernel consists of the maps which factor through a $p$-permutation module all of whose vertices have order less than $|D|$.
\item Suppose that all indecomposable direct summands of $M$ have vertex $D$. Then the $kW$-module $M(D)$ is projective, and $h\in\End_{kL}(M)$ is invertible if $h(D)$ is invertible.
\item Suppose that all indecomposable direct summands of $M$ have vertex $D$. If $M(D)$ is isomorphic to a direct summand of $N(D)$, then $M$ is isomorphic to a direct summand of $N$. If moreover $M(D)\iso N(D)$ and all indecomposable direct summands of $N$ have vertex $D$, then $M\iso N$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By duality we may assume that the condition holds for $M$, and we may assume that $M$ is indecomposable. If the vertices of $M$ have order less than $|D|$, then $M(D)=0$, and every map $M\to N$ factors through $M$. Otherwise $D$ is a vertex of $M$, and $M$ is a direct summand of $k[L/D]$. Hence we may assume that $M=k[L/D]$. Then $M(D)=kW$, and by evaluation at the coset $D$ the map in (i) corresponds to the quotient map $N^D\to N(D)$. Its kernel is spanned by the relative traces $\Tr_R^D(v)$ with $R<D$ and $v\in N^R$. The corresponding maps factor through $k[L/R]$ by $D\mapsto\sum_{x\in D/R}xR$ followed by $R\mapsto v$. Conversely, the Brauer construction at $D$ is $0$ on the $p$-permutation modules whose vertices have order less than $|D|$. This proves (i).

(ii) The module $M$ is a direct summand of a direct sum of copies of $k[L/D]$. Hence $M(D)$ is a direct summand of a free $kW$-module. By Fitting's lemma $M=M_1\oplus M_2$, where $h$ is nilpotent on $M_1$ and invertible on $M_2$. As $h(D)$ is invertible, $M_1(D)=0$. An indecomposable direct summand $U$ of $M_1$ would have vertex $D$ and satisfy $U(D)\ne0$. Therefore $M_1=0$.

(iii) Let $f\colon M\to N$ and $g\colon N\to M$ be maps with $g(D)f(D)=1$, which exist by (i). By (ii) $gf$ is invertible, and $M$ is isomorphic to a direct summand of $N$. In the second case we can choose $f(D)$ invertible, and $fg$ is also invertible by (ii).
\end{proof}

Let $\mathcal{E}$ be an additive category over a field in which idempotents split and all morphism spaces are finite dimensional. Then the Krull--Schmidt theorem holds in $\mathcal{E}$. A bounded complex is \emph{minimal} if each differential lies in the radical of $\mathcal{E}$. Otherwise some component of a differential between indecomposable summands is an isomorphism, and we can split off a contractible direct summand of the complex. Hence by induction every bounded complex over $\mathcal{E}$ is the direct sum of a minimal complex and a contractible complex. Homotopy equivalent minimal complexes are isomorphic, since endomorphisms homotopic to zero lie in the radical in each degree.

Let $\mathcal{L}$ be an ideal of $\mathcal{E}$. Idempotents lift along surjections of finite dimensional algebras. Hence idempotents split in $\mathcal{E}/\mathcal{L}$ and in $\Kb(\mathcal{E})$, and both categories satisfy the Krull--Schmidt theorem. The quotient functor $\mathcal{E}\to\mathcal{E}/\mathcal{L}$ is full. Therefore it maps the radical of $\mathcal{E}$ into the radical of $\mathcal{E}/\mathcal{L}$ and sends minimal complexes to minimal complexes. The image of an indecomposable object is $0$ or has a local endomorphism ring. An isomorphism between nonzero images of two indecomposable objects lifts to an isomorphism, since the composites of lifts of two inverse maps are not nilpotent and hence invertible. Thus
\begin{equation}\label{eq:quotientiso}
\begin{gathered}
 \text{two objects of $\mathcal{E}$ have isomorphic images in $\mathcal{E}/\mathcal{L}$ if and only if their indecomposable direct}\\
 \text{summands with nonzero image agree up to isomorphism, with multiplicities.}
\end{gathered}
\end{equation}

Let $L'$ be a subgroup of a finite group $L$ with $p\nmid|L:L'|$, and let $X$ be a complex of $kL$-modules. If $s$ is a contraction of $X$ over $kL'$, then $|L:L'|^{-1}\sum_{g\in L/L'}gsg^{-1}$ is a contraction of $X$ over $kL$. Hence
\begin{equation}\label{eq:average}
 \text{if $X$ is contractible over $kL'$, then $X$ is contractible over $kL$.}
\end{equation}

\begin{lemma}\label{lem:radical}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $L$ be a finite group, $X$ a minimal bounded complex of $p$-permutation $kL$-modules, $D$ a $p$-subgroup of $L$ and $n$ an integer. Let $M$ be an indecomposable direct summand of $X^n$ with vertex $D$. Then the following hold.
\begin{enumerate}
\item Let $d$ be the differential of $X(D)$, $\varepsilon$ a central idempotent of $k\Norm_L(D)$ and $s$ an endomorphism of degree $-1$ of the graded $k\Norm_L(D)$-module $X(D)$ such that $ds+sd$ acts on $X^n(D)$ as $\varepsilon$. Then $\varepsilon M(D)=0$.
\item There is no integer $l\ne n$ such that for all $i\ne l$ the $k[\Norm_L(D)/D]$-module $X^i(D)$ is projective and $H^i(X(D))=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $\iota\colon M\to X^n$ and $\pi\colon X^n\to M$ be the inclusion and the projection. By Lemma~\ref{lem:maps}(i) there are maps $s_1\colon M\to X^{n-1}$ and $s_2\colon X^{n+1}\to M$ with $s_1(D)=s\iota(D)$ and $s_2(D)=\pi(D)s$. Let $\partial$ denote the differential of $X$. Since $X$ is minimal, $h=\pi\partial s_1+s_2\partial\iota$ lies in the radical of $\End_{kL}(M)$. So $h$ and $h(D)$ are nilpotent. On the other hand $h(D)$ is multiplication by the idempotent $\varepsilon$ on $M(D)$. Hence $\varepsilon M(D)=0$.

(ii) Suppose that $l$ is such an integer. Starting in the highest degree greater than $l$, we split off the surjective differentials by projectivity. Starting in the lowest degree less than $l$, we split off the injective differentials by injectivity of projective modules over a group algebra. This leaves only a module in degree $l$. Hence there is a map $s$ such that $ds+sd$ is the identity on $X^i(D)$ for $i\ne l$. By (i) with $\varepsilon=1$ we have $M(D)=0$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:split}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $L$ be a finite group and $X$ a bounded complex of $p$-permutation $kL$-modules such that $H^i(X(D))=0$ for all $i\ne0$ and all $p$-subgroups $D$ of $L$. Then the following hold.
\begin{enumerate}
\item We have $X\hs H^0(X)$.
\item The module $H^0(X)$ is a $p$-permutation module.
\item We have $H^0(X)(D)\iso H^0(X(D))$ for every $p$-subgroup $D$ of $L$.
\end{enumerate}
\end{lemma}
\begin{proof}
We may assume that $X$ is minimal. Suppose that $X^i\ne0$ for some $i\ne0$. Let $D$ have the largest order among the vertices of the indecomposable direct summands of the modules $X^i$ with $i\ne0$. Choose $n\ne0$ such that $X^n$ has a summand with vertex $D$. By maximality only summands with vertex $D$ contribute to $X^i(D)$ for $i\ne0$. Hence the $k[\Norm_L(D)/D]$-modules $X^i(D)$ with $i\ne0$ are projective by Lemma~\ref{lem:maps}(ii). This contradicts Lemma~\ref{lem:radical}(ii) with $l=0$. So $X=X^0=H^0(X)$.
\end{proof}

Let $G$ and $H$ be finite groups. Let $Q$ be a finite $p$-group and let $\varphi\colon Q\to G$ and $\psi\colon Q\to H$ be injective homomorphisms. We write $M(\varphi,\psi)$ for the Brauer construction of a $k[G\times H]$-module $M$ at $\{(\varphi(u),\psi(u)):u\in Q\}$. If $\varphi$ is the inclusion of a subgroup $Q$ of $G$, then the group $\{(u,\psi(u)):u\in Q\}$ is denoted by $\DD_\psi$. For a homomorphism $\theta$ from $Q$ to a group and an element $g$ of this group let ${}^g\theta$ be the map $u\mapsto{}^g\theta(u)$.

\begin{lemma}\label{lem:bimodules}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $G$, $H$ and $G'$ be finite groups, $X$ a $p$-permutation $k[G\times H]$-module and $Y$ a $p$-permutation $k[H\times G']$-module, both projective on both sides. Then the following hold.
\begin{enumerate}
\item The vertices of the indecomposable direct summands of $X$ are graphs $\DD_\theta=\{(u,\theta(u)):u\in R\}$ of injective homomorphisms $\theta\colon R\to H$ from $p$-subgroups $R$ of $G$. Moreover $X$ is a direct summand of $k\Sigma$ for a finite $G\times H$-set $\Sigma$ on which $G$ and $H$ act with trivial stabilisers and in which each point stabiliser in $G\times H$ is a vertex of an indecomposable direct summand of $X$.
\item Let $Q$ be a finite $p$-group and let $\varphi\colon Q\to G$ and $\psi\colon Q\to H$ be injective homomorphisms. Then the Brauer construction $X(\varphi,\psi)$ at $\{(\varphi(u),\psi(u)):u\in Q\}$ is projective as a left $k\Cent_G(\varphi(Q))$-module and as a right $k\Cent_H(\psi(Q))$-module.
\item The module $X\otimes_{kH}Y$ is a $p$-permutation $k[G\times G']$-module, and it is projective on both sides. For every integer $m$
\begin{equation}\label{eq:orders}
\begin{gathered}
 \text{if all vertices of $X$ or all vertices of $Y$ have order at most $m$,}\\
 \text{then all vertices of $X\otimes_{kH}Y$ have order at most $m$.}
\end{gathered}
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $D$ be a vertex of an indecomposable direct summand $M$ of $X$. Then $M(D_1)\ne0$ for every subgroup $D_1$ of $D$. As $M$ is projective over $k[G\times1]$ and over $k[1\times H]$, it follows that $D\cap(G\times1)=1$ and $D\cap(1\times H)=1$. Hence $D=\DD_\theta$ for some $\theta$. The module $M$ is a direct summand of $k[(G\times H)/D]$, and $G$ and $H$ act with trivial stabilisers on $(G\times H)/D$.

(ii) Let $\Sigma$ be as in (i). The groups $\Cent_G(\varphi(Q))$ and $\Cent_H(\psi(Q))$ act with trivial stabilisers on the set $\Sigma_0$ of the fixed points of $\{(\varphi(u),\psi(u)):u\in Q\}$ in $\Sigma$, and $X(\varphi,\psi)$ is a direct summand of $k\Sigma_0$.

(iii) Let $\Sigma$ be a set as in (i) for $X$, and let $\Sigma'$ be such a set for $Y$ and the groups $H$ and $G'$. By (i) $X$ is a direct summand of $k\Sigma$ and $Y$ is one of $k\Sigma'$, where all stabilisers in $\Sigma$ and $\Sigma'$ are vertices of $X$ and of $Y$. Let $\Sigma\times_H\Sigma'$ be the set of the orbits of $H$ on $\Sigma\times\Sigma'$, where $h\in H$ acts by $(\omega,\omega')\mapsto(\omega h^{-1},h\omega')$. Then $k\Sigma\otimes_{kH}k\Sigma'=k[\Sigma\times_H\Sigma']$. Let $(g,g')\in G\times G'$ stabilise the orbit of $(\omega,\omega')$. Since $H$ acts with trivial stabilisers on $\Sigma$, there is exactly one $h\in H$ with $g\omega=\omega h$, and then $h\omega'=\omega'g'$. The maps $(g,g')\mapsto(g,h)$ and $(g,g')\mapsto(h,g')$ are homomorphisms from the stabiliser of the orbit to the stabilisers of $\omega$ and of $\omega'$. They are injective, since $G'$ acts with trivial stabilisers on $\Sigma'$ and $G$ acts with trivial stabilisers on $\Sigma$. This proves~\eqref{eq:orders}. If $g=1$ or $g'=1$, then $h=1$ and $(g,g')=1$. Hence $G$ and $G'$ act with trivial stabilisers on $\Sigma\times_H\Sigma'$.
\end{proof}

\begin{lemma}\label{lem:tensor}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$ and $Q$ a finite $p$-group. Let $G$, $H$ and $G'$ be finite groups, $X$ a $p$-permutation $k[G\times H]$-module and $Y$ a $p$-permutation $k[H\times G']$-module, both projective on both sides. Suppose that $\varphi\colon Q\to G$ and $\psi\colon Q\to G'$ are injective homomorphisms. We use the notation of Lemma~\textup{\ref{lem:bimodules}(ii)} for the Brauer construction at a pair of injective homomorphisms. For an injective homomorphism $\theta\colon Q\to H$ let $S_\theta=X(\varphi,\theta)\otimes_{k\Cent_H(\theta(Q))}Y(\theta,\psi)$. For a fixed point $z$ let $[z]$ denote its image in the Brauer construction. Then the maps $[x]\otimes[y]\mapsto[x\otimes y]$ for $x\in X$ and $y\in Y$ satisfying $\varphi(u)x=x\theta(u)$ and $\theta(u)y=y\psi(u)$ for all $u\in Q$ induce an isomorphism
\begin{equation*}
 \bigoplus_\theta S_\theta\longrightarrow(X\otimes_{kH}Y)(\varphi,\psi)
\end{equation*}
of $(k\Cent_G(\varphi(Q)),k\Cent_{G'}(\psi(Q)))$-bimodules, where $\theta$ runs through representatives of the $H$-conjugacy classes of injective homomorphisms $Q\to H$. It is natural in $X$ and $Y$. For $h\in H$ the elements $[x]\otimes[y]$ of $S_\theta$ and $[xh^{-1}]\otimes[hy]$ of $S_{{}^h\theta}$ have the same image. Let $(g,g')\in G\times G'$ and $\tau\in\Aut(Q)$ be such that ${}^g\varphi(u)=\varphi(\tau(u))$ and ${}^{g'}\psi(u)=\psi(\tau(u))$ for all $u\in Q$. Then $(g,g')$ maps the image of the element $[x]\otimes[y]$ of $S_\theta$ to the image of the element $[gx]\otimes[yg'^{-1}]$ of $S_{\theta\tau^{-1}}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:bimodules}(i) all vertices of $X$ and $Y$ are graphs of injective homomorphisms. Hence the first statement is a theorem of Boltje and Danz~\cite[Theorem~3.3]{BD12}, and naturality in $X$ and $Y$ follows from $[x]\otimes[y]\mapsto[x\otimes y]$. In $X\otimes_{kH}Y$ we have $xh^{-1}\otimes hy=x\otimes y$. If $\varphi(u)x=x\theta(u)$ and $\theta(u)y=y\psi(u)$ for all $u\in Q$, then $\varphi(\tau(u))gx=g\varphi(u)x=gx\theta(u)$ and $\theta(u)yg'^{-1}=y\psi(u)g'^{-1}=yg'^{-1}\psi(\tau(u))$. This proves the last two statements.
\end{proof}

Let $A,B$ be symmetric $k$-algebras and $X$ a bounded complex of $(A,B)$-bimodules which are projective on both sides. Fix a symmetrising form on $A$. It gives isomorphisms $(X^i)\dual\iso\Hom_A(X^i,A)$, by which we regard the elements of $(X^i)\dual$ as maps from $X^i$ to $A$. As $A$ and $B$ are symmetric, each of the functors $X\otimes_B-$ and $X\dual\otimes_A-$ on homotopy categories of bimodules is left and right adjoint to the other. For the adjunction in which $X\dual\otimes_A-$ is right adjoint to $X\otimes_B-$ the counit at $A$ is the \emph{evaluation map} $X\otimes_BX\dual\to A$. It is given in degree $0$ by $x\otimes f\mapsto f(x)$ for $x\in X^i$ and $f\in(X^i)\dual$, and it is a chain map with the signs of Section~\ref{sec:conventions}. By a triangle identity $X$ is a direct summand of $X\otimes_BX\dual\otimes_AX$ up to homotopy, and
\begin{equation}\label{eq:adjoint}
 \text{if $X\otimes_BX\dual$ is contractible, then $X$ is contractible.}
\end{equation}

\begin{lemma}\label{lem:oneside}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $A\ne0$ and $B$ be symmetric $k$-algebras such that $B$ is indecomposable as an algebra, and let $X$ be a bounded complex of $(A,B)$-bimodules whose terms are projective on both sides. Suppose that $X\otimes_BX\dual\hs A$ as complexes of $(A,A)$-bimodules. Then $X\dual\otimes_AX\hs B$ as complexes of $(B,B)$-bimodules. Moreover, in the homotopy category of complexes of $(A,B)$-bimodules, right multiplication defines an isomorphism $\Zent(B)\to\End_{\Kh}(X)$, and $\Hom_{\Kh}(X,X[n])=0$ for $n\ne0$.
\end{lemma}
\begin{proof}
We adapt the proof of Rickard~\cite[Theorem~2.1]{Rickard96} to symmetric algebras. Let $U=X\dual\otimes_AX$. Let $\zeta\colon B\to U$ be the unit at $B$ of the adjunction in which $X\dual\otimes_A-$ is right adjoint to $X\otimes_B-$, and let $\zeta'\colon U\to B$ be the counit at $B$ of the adjunction in which $X\dual\otimes_A-$ is left adjoint to $X\otimes_B-$. By the triangle identities $X\otimes_B\zeta$ is split injective and $X\otimes_B\zeta'$ is split surjective in the homotopy category. Since $X\otimes_BU\hs X$, both are isomorphisms by the Krull--Schmidt theorem. The composite $\zeta'\zeta$ is multiplication by an element of $\Zent(B)$. As $B$ is indecomposable, $\Zent(B)$ is local and its nonunits are nilpotent. Thus $\zeta'\zeta$ is a unit, since $X\otimes_B(\zeta'\zeta)$ is invertible and $X\otimes_BX\dual\hs A\ne0$.

Write $U\hs B\oplus W$. As $X\otimes_BX\dual\hs A$, we have $U\hs U\otimes_BU\hs U\oplus(W\otimes_BU)$. Hence $W\otimes_BU\hs0$ by the Krull--Schmidt theorem. This gives $W\hs0$, since $B$ is a summand of $U$. Hence $X\otimes_B-$ and $X\dual\otimes_A-$ are inverse equivalences on homotopy categories of bimodules. Tensoring on the left with $X$ induces an isomorphism from $\Hom_{\Kh}(B,B[n])$ to $\Hom_{\Kh}(X,X[n])$ and preserves right multiplication. This proves the remaining assertions.
\end{proof}

Let $A$ and $B_1,\dots,B_m$ be indecomposable symmetric $k$-algebras, let $B=B_1\times\dots\times B_m$, and let $X$ be a bounded complex of $(A,B)$-bimodules whose terms are projective on both sides such that $X\otimes_BX\dual\hs A$. Then
\begin{equation}\label{eq:oneblock}
 \text{exactly one $XB_l$ is not contractible, and it is a Rickard complex of $(A,B_l)$-bimodules.}
\end{equation}
In fact $A\hs\bigoplus_lXB_l\otimes_{B_l}(XB_l)\dual$. By the Krull--Schmidt theorem exactly one of these summands is not contractible, and it is homotopy equivalent to $A$. Hence~\eqref{eq:oneblock} follows from~\eqref{eq:adjoint} and Lemma~\ref{lem:oneside}.

\subsection{Blocks with an abelian defect group}\label{sec:blocks}

We use the following facts. Let $G$ be a finite group and $b$ a block of $kG$ with defect group $D$. For a $p$-subgroup $R$ of $G$ we have $\br_R(b)\ne0$ if and only if $R$ is contained in a conjugate of $D$. The $k[G\times G]$-module $kGb$ is indecomposable with vertex $\DD D$, and $b\in\Tr_D^G((kG)^D)$. The algebra $\Zent(kGb)$ is local with residue field $k$. If $R$ is a normal $p$-subgroup of $G$, then by \cite[Theorem~6.2.6(ii)]{Linck18}
\begin{equation}\label{eq:normalcentral}
 \text{every central idempotent $u$ of $kG$ belongs to $k\Cent_G(R)$, and hence $\br_R(u)=u$.}
\end{equation}
Let $i$ be an idempotent of $(kGb)^D$ with $\br_D(i)\ne0$, and let $A=kGb$. By~\cite[proof of Theorem~6.4.7]{Linck18}
\begin{equation}\label{eq:multiplication}
 \text{the multiplication map $Ai\otimes_{kD}iA\to A$ is a split surjection of $(A,A)$-bimodules.}
\end{equation}

\begin{lemma}\label{lem:quotient}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $L$ be a finite group, $Z$ a central $p$-subgroup of $L$, $\bar{L}=L/Z$ and $x\mapsto\bar{x}$ the quotient map $kL\to k\bar{L}$. Then the following hold.
\begin{enumerate}
\item Let $R$ be a $p$-subgroup of $L$ which contains $Z$ and let $\bar{R}=R/Z$. Then $\br_{\bar{R}}(\bar{x})=\overline{\br_R(x)}$ for all $x\in(kL)^R$.
\item The map $u\mapsto\bar{u}$ is a bijection from the set of the blocks of $kL$ to the set of the blocks of $k\bar{L}$. If $D$ is a defect group of a block $u$ of $kL$, then $Z\le D$ and $D/Z$ is a defect group of $\bar{u}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) We may assume that $x$ is the sum of the orbit of an element $g\in L$ under conjugation by $R$. If $g\in\Cent_L(R)$, then $x=g$. If $\bar{g}\notin\Cent_{\bar{L}}(\bar{R})$, then both sides are $0$. If $g\notin\Cent_L(R)$ but $\bar{g}\in\Cent_{\bar{L}}(\bar{R})$, then the orbit is contained in $gZ$ and its length is a nontrivial power of $p$. Hence both sides are $0$.

(ii) By~\eqref{eq:normalcentral} we have $\br_Z(u)=u$ and hence $Z\le D$. The kernel of $kL\to k\bar{L}$ is generated by the nilpotent ideal $\rad(kZ)$. Thus $\bar{u}\ne0$. Since $Z$ is central in $L$, the map $u\mapsto\bar{u}$ is a bijection on blocks and $D/Z$ is a defect group of $\bar{u}$ by~\cite[Theorem~9.10]{Nav98}.
\end{proof}

\begin{lemma}[{\cite[Theorem~6.6.6]{Linck18}}]\label{lem:centraldefect}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $L$ be a finite group, $\varepsilon$ a block of $kL$ with a defect group $V$ which is central in $L$, and $i_0$ a primitive idempotent of $kL\varepsilon$. Then $i_0kLi_0=kVi_0\iso kV$. Moreover all primitive idempotents of $kL\varepsilon$ are conjugate by units of $kL\varepsilon$, and $kL\varepsilon$ has only one simple module up to isomorphism.
\end{lemma}

In most statements we consider a prime $p$, an algebraic closure $k$ of $\FF_p$, a finite group $G$, a block $b$ of $kG$ with an abelian defect group $P$, and
\begin{equation}\label{eq:notation}
\begin{gathered}
H=\Norm_G(P),\quad C=\Cent_G(P),\quad c=\br_P(b),\quad A=kGb,\quad B=kHc,\\
e\text{ a block of }kC\text{ with }ec=e,\quad I=\Norm_G(P,e),\quad E=I/C .
\end{gathered}
\end{equation}
Whenever we assume the notation~\eqref{eq:notation}, we use $\cA(G,b,P)$ and the twists by its elements as in Section~\ref{sec:results}. The symbols $M(\varphi,\psi)$ and $\DD_\psi$ have the meanings given in Section~\ref{sec:perm}. When $Z\le Q\le P$ and $Z$ is central in $G$, we use $\cP_Z(A,B)$, $L_Q$, $J_Q$ and $M_Q$ as in Section~\ref{sec:category}. By Brauer's first main theorem $c$ is a block of $kH$ with defect group $P$.

A \emph{$b$-Brauer pair} is a pair $(Q,f)$ of a $p$-subgroup $Q$ of $G$ and a block $f$ of $k\Cent_G(Q)$ with $\br_Q(b)f=f$. It is \emph{maximal} if $Q$ is a defect group of $b$. Hence $(P,e)$ is a maximal $b$-Brauer pair.

\begin{lemma}\label{lem:pairs}
Assume the notation~\eqref{eq:notation}. Then the following hold.
\begin{enumerate}
\item The group $H$ permutes the blocks $e'$ of $kC$ with $e'c=e'$ transitively by conjugation. Every maximal $b$-Brauer pair is conjugate to $(P,e)$ in $G$.
\item For each $U\le P$ there is exactly one block $e_U$ of $k\Cent_G(U)$ with $\br_P(e_U)e=e$. We have $e_1=b$, $e_P=e$ and $\br_U(b)e_U=e_U$, and $P$ is a defect group of $e_U$.
\item Let $U\le P$ and $g\in G$ be such that ${}^gU\le P$ and ${}^ge_U=e_{{}^gU}$. Then $\Cent_G({}^gU)g\cap I\ne\emptyset$.
\item The order of $E$ is prime to $p$.
\item Every $b$-Brauer pair is conjugate in $G$ to the pair $(U,e_U)$ for some $U\le P$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i) see~\cite[Theorems~6.3.7 and~6.7.6(iii)]{Linck18}. For (iv) see~\cite[Theorem~6.7.6(v)]{Linck18}. Let $U\le P$. As $P$ is abelian, it is contained in $\Cent_G(U)$ and stabilises all blocks of $k\Cent_G(U)$. So the first statement of (ii) holds by \cite[Proposition~6.3.4]{Linck18}, and the others follow from \cite[Propositions~6.3.5 and~6.3.6, Corollary~6.3.12]{Linck18}. For (iii) let $U'={}^gU$. The groups $P$ and ${}^gP$ are abelian. Hence they are contained in $\Cent_G(U')$. By (ii) the pairs $(P,e)$ and ${}^g(P,e)$ are maximal $e_{U'}$-Brauer pairs of $\Cent_G(U')$. By (i) there is $m\in\Cent_G(U')$ with ${}^{mg}(P,e)=(P,e)$, and this means $mg\in I$.

(v) By \cite[Proposition~6.3.4 and Theorem~6.3.7]{Linck18} every $b$-Brauer pair is conjugate in $G$ to a pair $(U,f)$ with $U\le P$ and $\br_P(f)e=e$, and $f=e_U$ by~(ii).
\end{proof}

Let $Q\le P$. By Lemma~\ref{lem:pairs}(ii) the notation~\eqref{eq:notation} applies to $\Cent_G(Q)$, its block $e_Q$ and the pair $(P,e)$, with $\Cent_H(Q)$ and $\Cent_I(Q)$ in place of $H$ and $I$. For $T\le P$ the corresponding block is $e_{QT}$ by Lemma~\ref{lem:pairs}(ii), since $\Cent_{\Cent_G(Q)}(T)=\Cent_G(QT)$. In particular this is $e_T$ when $Q\le T$. The notation applies also to $H$, $c$ and $(P,e)$, with the same groups $C$, $I$ and $E$. For $U\le P$ write $f_U$ for the block of $k\Cent_H(U)$ with $\br_P(f_U)e=e$. As $\br_P(e_U)$ is a block of $k\Cent_H(U)$ by Brauer's first main theorem, we have $f_U=\br_P(e_U)\in kC$. For $Q\le P$ let
\begin{equation*}
 A_Q=k\Cent_G(Q)e_Q,\qquad B_Q=k\Cent_H(Q)f_Q .
\end{equation*}
For subgroups $U,Q\le P$ the symbols $e_U$, $f_U$, $A_Q$ and $B_Q$ have this meaning whenever we assume the notation~\eqref{eq:notation}. Hence $A_1=A$, $B_1=B$ and $A_P=B_P=kCe$. For $x\in I$ and $U\le P$ we have ${}^xe_U=e_{{}^xU}$ and ${}^xf_U=f_{{}^xU}$.

Let $Q$ be a finite $p$-group. The group $G$ acts by conjugation on the pairs $(\varphi,e')$ of an injective homomorphism $\varphi\colon Q\to G$ and a block $e'$ of $k\Cent_G(\varphi(Q))$. For an injective homomorphism $\theta\colon Q\to P$ with image $T$ let $\theta_G=(\theta,e_T)$ and $\theta_H=(\theta,f_T)$. If $e'\br_{\varphi(Q)}(b)=e'$, then $(\varphi,e')$ is conjugate in $G$ to $\theta_G$ for some $\theta$ by Lemma~\ref{lem:pairs}(v). By Lemma~\ref{lem:pairs}(iii) for $G$ and for $H$ the following statements are equivalent for injective homomorphisms $\theta,\theta'\colon Q\to P$.
\begin{equation}\label{eq:inertial}
\begin{gathered}
 \text{$\theta_G$ and $\theta'_G$ are conjugate in $G$, \quad $\theta_H$ and $\theta'_H$ are conjugate in $H$,}\\
 \text{$\theta'={}^x\theta$ for some $x\in I$.}
\end{gathered}
\end{equation}

A \emph{source idempotent} for $(P,e)$ in $G$ is a primitive idempotent $i$ of $A^P$ with $\br_P(i)e\ne0$. Whenever we assume the notation~\eqref{eq:notation}, the letters $i$ and $j$ denote arbitrary source idempotents for $(P,e)$ in $G$ and in $H$, if nothing else is said.

\begin{lemma}\label{lem:source}
Assume the notation~\eqref{eq:notation}, and let $i$ be a source idempotent for $(P,e)$ in $G$. Then the following hold.
\begin{enumerate}
\item For $U\le P$ the element $\br_U(i)$ is a source idempotent for $(P,e)$ in $\Cent_G(U)$. In particular $\br_U(i)=\br_U(i)e_U$.
\item Any two source idempotents for $(P,e)$ in $G$ are conjugate by a unit of $A^P$. The elements ${}^xi$ with $x\in I$ and $\gamma(i)$ with $\gamma\in\cA(G,b,P)$ and $\gamma(e)=e$ are source idempotents for $(P,e)$.
\item The multiplication map $Ai\otimes_{kP}iA\to A$ is a split surjection of $(A,A)$-bimodules. In particular $AiA=A$.
\item Let $Q$ be a finite $p$-group, let $\varphi\colon Q\to G$ and $\theta\colon Q\to P$ be injective homomorphisms and let $T=\theta(Q)$. If $\varphi$ and $\theta$ are not conjugate in $G$, then $(Ai)(\varphi,\theta)=(iA)(\theta,\varphi)=0$. Suppose that $\varphi={}^g\theta$ with $g\in G$. Then $(kG)(\varphi,\theta)=gk\Cent_G(T)$ and $(kG)(\theta,\varphi)=k\Cent_G(T)g^{-1}$, where the image of a fixed element of $G$ in the Brauer construction is denoted by the same letter. In this notation $(Ai)(\varphi,\theta)=gA_T\br_T(i)$ and $(iA)(\theta,\varphi)=\br_T(i)A_Tg^{-1}$.
\item The $(kP,kP)$-bimodule $iAi$ is a direct sum of bimodules isomorphic to $kP\otimes_{kT}{}_x(kP)$, where $x\in I$, $T\le P$ and $t\in T$ acts on ${}_x(kP)=kP$ from the left as $t^x$. If $P$ is normal in $G$, then $T=P$ in all these summands.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) As $U\le\Zent(P)$, the element $\br_U(i)$ is a source idempotent of a block $f$ of $k\Cent_G(U)$ with defect group $P$ by~\cite[Proposition~6.4.13]{Linck18}. Since $\br_P(\br_U(i))e=\br_P(i)e\ne0$, we have $\br_P(f)e\ne0$. Thus $\br_P(f)e=e$ and $f=e_U$ by Lemma~\ref{lem:pairs}(ii).

(ii) The group $P$ is centric in the fusion system of $b$ on $P$ determined by $(P,e)$. Hence by~\cite[Proposition~8.5.3(iii)]{Linck18} the primitive idempotents $i'$ of $A^P$ with $\br_P(i')e\ne0$ form a single conjugacy class under $(A^P)^\times$. The second statement follows, since $\gamma$ and conjugation by $x$ map $A^P$ onto itself, fix $e$ and commute with $\br_P$.

(iii) This is~\eqref{eq:multiplication}, and $AiA$ is the image of the multiplication map.

(iv) The fixed elements of $G$ are the solutions of $\varphi(u)y=y\theta(u)$ for all $u\in Q$. They form $g\Cent_G(T)$ or the empty set. Let $i=\sum_{x\in G}a_xx$ with $a_x\in k$, and let $y$ be a fixed element. For $x\in G$ the element $yx$ is fixed if and only if $x\in\Cent_G(T)$. Hence the image of $yi$ in $(kG)(\varphi,\theta)$ is $y\br_T(i)$. Thus the projection of $kG$ onto $Ai$ induces right multiplication by $\br_T(i)$ on the span of the fixed elements, and $\br_T(i)=e_T\br_T(i)$ by (i). Interchanging $\varphi$ and $\theta$ replaces each fixed element by its inverse, and the projection onto $iA$ induces left multiplication by the same idempotent.

(v) By (i) the block of $k\Cent_G(T)$ determined by $i$ is $e_T$ for every $T\le P$. By~\cite[Definition~8.5.1 and Theorem~8.7.1(i)]{Linck18} for the two subgroups $P,P$, each indecomposable summand has the form $kP\otimes_{kT}{}_\varphi(kP)$, where $t\in T$ acts on the second factor by left multiplication by $\varphi(t)$ and $\varphi\colon T\to P$ is induced by conjugation carrying $e_T$ to $e_{\varphi(T)}$. By Lemma~\ref{lem:pairs}(iii) we have $\varphi(t)=t^x$ for some $x\in I$ and all $t\in T$. If $P$ is normal, then all $P\times P$-orbits in $G$ have size $|P|$. Their permutation modules are indecomposable. Hence $|P|^2/|T|=|P|$ and $T=P$.
\end{proof}

For a finite abelian $p$-group $V$, a finite group $E_0$ which acts on $V$ and a class $\alpha\in H^2(E_0,k^\times)$ let $k_\alpha[V\rtimes E_0]$ be the twisted group algebra defined by the inflation to $V\rtimes E_0$ of a normalised cocycle representing $\alpha$.

\begin{lemma}\label{lem:kuelshammer}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $L$ be a finite group and $u$ a block of $kL$ with a normal abelian defect group $V$, and let $C_0=\Cent_L(V)$. Suppose that $\varepsilon$ is a block of $kC_0$ with $\varepsilon u=\varepsilon$. Let $L_\varepsilon$ be its stabiliser in $L$, $E_0=L_\varepsilon/C_0$ and $i_0$ a primitive idempotent of $kC_0\varepsilon$. Then $E_0$ is a group of order prime to $p$ which acts faithfully on $V$ by conjugation, and there is $\alpha\in H^2(E_0,k^\times)$ such that the following hold.
\begin{enumerate}
\item The idempotent $i_0$ is a source idempotent for $(V,\varepsilon)$ in $L$. The bimodules $kLi_0$ and $i_0kL$ induce a Morita equivalence between $kLu$ and $i_0kLi_0$, and $\rad(kLu)=\rad(kV)kLu$.
\item There is an isomorphism of algebras $i_0kLi_0\to k_\alpha[V\rtimes E_0]$ which maps $vi_0$ to $v$ for all $v\in V$ and $i_0kC_0gi_0$ onto $kV\bar{g}$ for all $g\in L_\varepsilon$, where $\bar{g}$ is the image of $g$ in $E_0$. The cocycles defining the twisted group algebras in \textup{(ii)} and \textup{(iii)} are inflated from a normalised representative of $\alpha$.
\item If $Q\le V$ is a central subgroup of $L$, then $kLu\otimes_{kQ}k$ is Morita equivalent to $k_\alpha[(V/Q)\rtimes E_0]$.
\end{enumerate}
\end{lemma}
\begin{proof}
The assertion on $E_0$ follows from its definition and Lemma~\ref{lem:pairs}(iv). By K\"ulshammer's theorem~\cite[Theorem~A]{Ku85} in the form of~\cite[Theorem~6.14.1]{Linck18}, $i_0$ is a source idempotent and $i_0kLi_0\iso k_\alpha[V\rtimes E_0]$ as interior $V$-algebras for some $\alpha\in H^2(E_0,k^\times)$. For $g\notin L_\varepsilon$ we have $i_0kC_0gi_0=0$ by orthogonality of $\varepsilon$ and ${}^g\varepsilon$. For $g\in L_\varepsilon$ the proof in~\cite[pp.~86--87]{Linck18} uses a unit $s_{\bar{g}}$ in $i_0kC_0gi_0$. We take $s_1=i_0$. Multiplying these units by elements of $(kVi_0)^\times$ to obtain a cocycle with values in $k^\times$ preserves the spaces $i_0kC_0gi_0$. Thus the isomorphism taking the resulting units to $\bar{g}$ maps $i_0kC_0gi_0$ onto $kV\bar{g}$.

By Lemma~\ref{lem:source}(iii) the idempotent $i_0$ of $kLu$ is \emph{full}, that is, it generates $kLu$ as an ideal. This gives the Morita equivalence in (i). The image of $i_0$ in every quotient algebra of $kLu$ is also full. For $S=V$ or $S=Q$ as in (iii), $S$ is normal in $L$ and
\begin{equation*}
 i_0\bigl(kLu/\rad(kS)kLu\bigr)i_0\iso k_\alpha[(V/S)\rtimes E_0]
\end{equation*}
by (ii), since $\rad(kS)$ commutes with $i_0$. For $S=Q$ this gives (iii). For $S=V$ the right side is semisimple since $p\nmid|E_0|$. Thus $\rad(kV)kLu$ is a nilpotent ideal with semisimple quotient. This proves (i).
\end{proof}

\subsection{A category of bimodules}\label{sec:category}

Assume the notation~\eqref{eq:notation}, and let $Z$ be a subgroup of $P$ which is central in $G$. The case $Z=1$ is allowed. We denote by $\cP(A,B)=\cP_Z(A,B)$ the category of the $p$-permutation $(A,B)$-bimodules $M$ which are projective on both sides, on which $\DD Z$ acts trivially, and which have the following property. Let $\varphi\colon Q\to G$ and $\psi\colon Q\to H$ be injective homomorphisms from a finite $p$-group $Q$, and let $e'$ and $f'$ be blocks of $k\Cent_G(\varphi(Q))$ and $k\Cent_H(\psi(Q))$. We use the notation of~\eqref{eq:inertial} for the pairs $\theta_G$ and $\theta_H$.
\begin{equation}\label{eq:fusion}
\begin{gathered}
 \text{If $e'M(\varphi,\psi)f'\ne0$, then there is an injective homomorphism $\theta\colon Q\to P$ such that}\\
 \text{$(\varphi,e')$ is conjugate to $\theta_G$ in $G$ and $(\psi,f')$ is conjugate to $\theta_H$ in $H$.}
\end{gathered}
\end{equation}
For a finite $p$-group $Q$ let $\operatorname{Inj}(Q,P)$ be the set of injective homomorphisms from $Q$ to $P$. The group $I$ acts on this set by conjugation on $P$. By Lemma~\ref{lem:pairs}(v) for $G$ and by~\eqref{eq:inertial} the map $\theta\mapsto\theta_G$ gives a bijection from $I\backslash\operatorname{Inj}(Q,P)$ to the set of the $G$-conjugacy classes of pairs $(\varphi,e')$ with $e'\br_{\varphi(Q)}(b)=e'$. By Lemma~\ref{lem:pairs}(v) for $H$ and by~\eqref{eq:inertial} the map $\theta\mapsto\theta_H$ gives a bijection from $I\backslash\operatorname{Inj}(Q,P)$ to the set of the $H$-conjugacy classes of pairs $(\psi,f')$ with $f'\br_{\psi(Q)}(c)=f'$. Since $M=bMc$, the conjugacy classes of the two pairs belong to the ranges of these bijections whenever $e'M(\varphi,\psi)f'\ne0$. In this case~\eqref{eq:fusion} requires that they correspond to the same $I$-orbit.

The categories $\cP(B,A)$, $\cP(A,A)$ and $\cP(B,B)$ are defined by the corresponding conditions. The statements of this subsection about arbitrary objects of $\cP(A,B)$ hold for them with the same proofs, because Lemmas~\ref{lem:pairs} and~\ref{lem:source} hold for $G$ and for $H$, and $G$ and $H$ can be exchanged in~\eqref{eq:inertial}. For two bimodules $M$ and $N$ over the same algebras we denote by $\Hom(M,N)$ the space of the homomorphisms of bimodules. The categories are closed under direct sums and direct summands. They do not depend on the choice of $e$, since $H$ permutes the possible blocks $e$ transitively.

For $Z\le Q\le P$ let $L_Q=\Cent_G(Q)\times\Cent_H(Q)$ and $J_Q=L_Q\,\DD\Norm_I(Q)$. The group $J_Q/L_Q\iso\Norm_I(Q)/\Cent_I(Q)$ is a quotient of a subgroup of $E$. Hence its order is prime to $p$ by Lemma~\ref{lem:pairs}(iv). For a $p$-permutation $(A,B)$-bimodule or a complex $M$ of such bimodules let
\begin{equation*}
 M_Q=e_QM(\DD Q)f_Q ,
\end{equation*}
a module or a complex for $k[J_Q/\DD Q]$. For $\cP(A,A)$, $\cP(B,A)$ and $\cP(B,B)$ we use $e_QM(\DD Q)e_Q$, $f_QM(\DD Q)e_Q$ and $f_QM(\DD Q)f_Q$. In $L_Q$ and $J_Q$ we use the corresponding ordered pair of groups in place of $(G,H)$, with the same diagonal subgroup $\DD\Norm_I(Q)$. For the bimodules $A$ and $B$ these are the algebras $A_Q$ and $B_Q$ of Section~\ref{sec:blocks}.

\begin{lemma}\label{lem:generators}
Assume the notation~\eqref{eq:notation} and let $Z\le P$ be a central subgroup of $G$. Let $i$ and $j$ be source idempotents for $(P,e)$ in $G$ and in $H$. Let $Z\le R\le P$ and let $M=Ai\otimes_{kR}jB$. Then the following hold.
\begin{enumerate}
\item We have $M\in\cP_Z(A,B)$, and $\Hom(M,N)\to(iNj)^{\DD R}$, $f\mapsto f(i\otimes j)$, is an isomorphism for every $(A,B)$-bimodule $N$.
\item For $Z\le Q\le P$ there is an isomorphism of $(A_Q,B_Q)$-bimodules
\begin{equation*}
 M_Q\iso\bigoplus_xA_Q\br_Q({}^xi)\otimes_{k[{}^xR]}\br_Q({}^xj)B_Q,
\end{equation*}
where $x$ runs through representatives of the cosets $\Cent_I(Q)x$ in $\{x\in I:Q\le{}^xR\}$, and $(n,n)$ with $n\in\Norm_I(Q)$ maps the summand indexed by $\Cent_I(Q)x$ to the summand indexed by $\Cent_I(Q)nx$.
\item We have
\begin{equation}\label{eq:inducedtop}
 M_R\iso\Ind_{L_R}^{J_R}\bigl(A_R\br_R(i)\otimes_{kR}\br_R(j)B_R\bigr).
\end{equation}
Every projective $k[J_R/\DD R]$-module $V$ with $e_RVf_R=V$ is a direct summand of a direct sum of copies of $M_R$.
\end{enumerate}
\end{lemma}
\begin{proof}
The bimodule $M$ is a direct summand of $kG\otimes_{kR}kH\iso k[(G\times H)/\DD R]$. Hence it is a $p$-permutation module, it is projective on both sides, and $\DD Z$ acts trivially on it. The statement on $\Hom(M,N)$ is the universal property of the tensor product. Let $\varphi\colon Q\to G$ and $\psi\colon Q\to H$ be injective homomorphisms from a finite $p$-group $Q$. We apply Lemma~\ref{lem:tensor} to the groups $G$, $R$ and $H$ and the bimodules $Ai$ and $jB$. Since $R$ is abelian, $\Cent_R(\theta(Q))=R$ for every injective homomorphism $\theta\colon Q\to R$, and different homomorphisms from $Q$ to $R$ are not conjugate in $R$. Hence by Lemma~\ref{lem:source}(iv) $M(\varphi,\psi)$ is the direct sum of the spaces
\begin{equation*}
 (Ai)(\varphi,\theta)\otimes_{kR}(jB)(\theta,\psi)=gA_T\br_T(i)\otimes_{kR}\br_T(j)B_Th^{-1},\qquad T=\theta(Q),
\end{equation*}
where $\theta\colon Q\to R$ runs through the injective homomorphisms with $\varphi={}^g\theta$ and $\psi={}^h\theta$ for some $g\in G$ and $h\in H$. This space belongs to the blocks ${}^ge_T$ and ${}^hf_T$, which proves~\eqref{eq:fusion}. Now let $Z\le Q\le P$ and let $\varphi$ and $\psi$ be the inclusions of $Q$. By~\eqref{eq:inertial} the summands with ${}^ge_T=e_Q$ are those with $\theta(u)=u^x$ for some $x\in I$, and we can take $g=h=x$. Since $xA_T\br_T(i)=A_Q\br_Q({}^xi)x$, such a summand is isomorphic to $A_Q\br_Q({}^xi)\otimes_{k[{}^xR]}\br_Q({}^xj)B_Q$. Every $x\in I$ with $Q\le{}^xR$ occurs, and $x,x'$ give the same $\theta$ if and only if $\Cent_I(Q)x=\Cent_I(Q)x'$. The action of $(n,n)$ is described in Lemma~\ref{lem:tensor}. This proves (i) and (ii).

(iii) For $x\in I$ the condition $R\le{}^xR$ means $x\in\Norm_I(R)$. Hence by (ii) for $Q=R$ the group $J_R/L_R\iso\Norm_I(R)/\Cent_I(R)$ acts regularly on the set of the summands in the decomposition of $M_R$. This proves~\eqref{eq:inducedtop}. Let $V$ be as in (iii). Then $V$ is a direct summand of $\Ind_{L_R}^{J_R}\Res_{L_R}^{J_R}V$, since $p\nmid|J_R:L_R|$. The restriction of $V$ to $L_R$ is projective over $k[L_R/\DD R]$. The map $(u,v)\DD R\mapsto u\otimes v^{-1}$ gives an isomorphism of the regular module of $k[L_R/\DD R]$ onto $k\Cent_G(R)\otimes_{kR}k\Cent_H(R)$. Since $e_RVf_R=V$, the restriction is a direct summand of a direct sum of copies of $A_R\otimes_{kR}B_R$. By Lemma~\ref{lem:source}(i) and~(iii) we have $A_R\br_R(i)A_R=A_R$ and $B_R\br_R(j)B_R=B_R$. Since $R$ is central in $\Cent_G(R)$ and in $\Cent_H(R)$, it follows that the restriction of $V$ to $L_R$ is also a direct summand of a direct sum of copies of $A_R\br_R(i)\otimes_{kR}\br_R(j)B_R$. Hence by~\eqref{eq:inducedtop} the module $V$ is a direct summand of a direct sum of copies of $M_R$.
\end{proof}

\begin{lemma}\label{lem:vertex}
Assume the notation~\eqref{eq:notation} and let $Z\le P$ be a central subgroup of $G$. Let $i$ and $j$ be source idempotents for $(P,e)$ in $G$ and in $H$, and let $M$ be an indecomposable $p$-permutation $(A,B)$-bimodule. Then the following hold.
\begin{enumerate}
\item If $M\in\cP_Z(A,B)$, then there is a subgroup $T$ with $Z\le T\le P$, unique up to conjugation by $I$, such that $M$ is a direct summand of $Ai\otimes_{kT}jB$ and $M_T\ne0$. The group $\DD T$ is a vertex of $M$, and the module $M_T$ is projective over $k[J_T/\DD T]$. If $Z\le Q\le P$ and $M_Q\ne0$, then $Q\le{}^xT$ for some $x\in I$. For $N\in\cP_Z(A,B)$ the maps
\begin{equation*}
 \Hom(M,N)\to\Hom_{kJ_T}(M_T,N_T),\qquad\Hom(N,M)\to\Hom_{kJ_T}(N_T,M_T)
\end{equation*}
which send a homomorphism $h$ to the map $h_T$ induced by $h$ are surjective.
\item If $M$ has vertex $\DD T$ with $Z\le T\le P$ and $M_T\ne0$, then $M\in\cP_Z(A,B)$, $M$ is a direct summand of $Ai\otimes_{kT}jB$ and $M_T$ is projective over $k[J_T/\DD T]$. Moreover $M(\DD T)\iso\Ind_{J_T}^{\Norm_{G\times H}(\DD T)}M_T$.
\item The bimodules $A$ and $B$ belong to $\cP_Z(A,A)$ and $\cP_Z(B,B)$. The $kJ_P$-module $kCe$, where $(u,v)(t,t)$ with $u,v\in C$ and $t\in I$ acts as $a\mapsto u\,{}^ta\,v^{-1}$, is projective over $k[J_P/\DD P]$.
\item Let $Z\le T\le P$. Then for every projective $k[J_T/\DD T]$-module $V$ with $e_TVf_T=V$ there is $N\in\cP_Z(A,B)$ with $N_T\iso V$ as $kJ_T$-modules such that each indecomposable direct summand $N'$ of $N$ has vertex $\DD T$ and satisfies $N'_T\ne0$.
\end{enumerate}
\end{lemma}
\begin{proof}
We first prove (ii). Let $J=\Norm_{G\times H}(\DD T)$. The group $J_T$ is contained in $J$ and fixes $e_T$ and $f_T$. Conversely let $(g,h)\in J$ fix $e_T$ and $f_T$. By Lemma~\ref{lem:pairs}(iii) there is $x\in\Norm_I(T)$ with $g\in\Cent_G(T)x$. As $g$, $h$ and $x$ act in the same way on $T$, we have $h\in\Cent_H(T)x$ and $(g,h)\in J_T$. So $J_T$ is the stabiliser of the pair $(e_T,f_T)$ in $J$. Distinct conjugates of the pair act by orthogonal idempotents whose sum is central in $kJ$. Hence for every $kJ$-module $U$ the sum of the conjugates of $e_TUf_T$ is a direct summand of $U$ isomorphic to $\Ind_{J_T}^J(e_TUf_T)$. By Lemma~\ref{lem:maps}(i) and~(ii) $M(\DD T)$ is projective over $k[J/\DD T]$, and its endomorphism ring is a quotient of the local ring $\End(M)$. Since $M_T\ne0$, the induced summand is nonzero. Therefore $M(\DD T)\iso\Ind_{J_T}^J(M_T)$, and $M_T$ is projective over $k[J_T/\DD T]$. By Lemma~\ref{lem:generators}(iii) it is a direct summand of $(N_0)_T$ for a direct sum $N_0$ of copies of $Ai\otimes_{kT}jB$, and $M(\DD T)$ is a direct summand of $N_0(\DD T)$. By Lemma~\ref{lem:maps}(iii) $M$ is a direct summand of $N_0$, and so of $Ai\otimes_{kT}jB$, which belongs to $\cP_Z(A,B)$ by Lemma~\ref{lem:generators}(i).

(i) Let $D$ be a vertex of $M$. By Lemma~\ref{lem:bimodules}(i) and~\eqref{eq:fusion} we may assume after conjugation in $G\times H$ that $D=\DD T$ with $T\le P$ and $M_T\ne0$. Since $\DD Z$ is central in $G\times H$ and acts trivially on $M$, it is contained in $\DD T$. Hence $Z\le T$. By (ii) $M$ is a direct summand of $Ai\otimes_{kT}jB$ and $M_T$ is projective over $k[J_T/\DD T]$. The statement on $M_Q$ follows from Lemma~\ref{lem:generators}(ii), and it implies that $T$ is unique up to conjugation by $I$. For $J=\Norm_{G\times H}(\DD T)$ we have $M(\DD T)\iso\Ind_{J_T}^J(M_T)$ by (ii). In each direction we can project $N(\DD T)$ onto $N_T$, since the idempotent acting as $v\mapsto e_Tvf_T$ is central in $kJ_T$ and acts as the identity on $M_T$. Thus by Frobenius reciprocity
\begin{equation*}
 \Hom_{kJ}(M(\DD T),N(\DD T))\iso\Hom_{kJ_T}(M_T,N_T),\quad\Hom_{kJ}(N(\DD T),M(\DD T))\iso\Hom_{kJ_T}(N_T,M_T).
\end{equation*}
The first adjunction uses the inclusion of $M_T$ for the identity coset and the second the projection $v\mapsto e_Tvf_T$ onto this summand. Hence the last statement follows from Lemma~\ref{lem:maps}(i).

(iii) By Lemma~\ref{lem:source}(iii) $A$ is a direct summand of $Ai\otimes_{kP}iA$, and $B$ is a direct summand of $Bj\otimes_{kP}jB$. This proves the first statement. The action of $J_P$ on $kCe$ is induced by that on $kG$. By Lemma~\ref{lem:pairs}(ii) the block $e$ has defect group $P$. Thus the $kL_P$-module $kCe$ has vertex $\DD P$. As $\DD P$ is central in $L_P$ and acts trivially, $(kCe)(\DD P)=kCe$. Hence $kCe$ is projective over $k[L_P/\DD P]$ by Lemma~\ref{lem:maps}(ii), and over $k[J_P/\DD P]$ since $p\nmid|J_P:L_P|$.

(iv) We may assume that $V$ is indecomposable. By Lemma~\ref{lem:generators}(iii) and the Krull--Schmidt theorem $V$ is a direct summand of $N_T$ for an indecomposable summand $N$ of $Ai\otimes_{kT}jB$. Let $R$ be the subgroup in (i) for $N$. As $N_T\ne0$ and $N_R\ne0$, we have $T\le{}^xR$ by (i) and $R\le{}^yT$ by Lemma~\ref{lem:generators}(ii), with $x,y\in I$. Thus $T={}^xR$ and we can take $R=T$. Hence $\DD T$ is a vertex of $N$ and $\End(N)\to\End_{kJ_T}(N_T)$ is surjective by (i). As $\End(N)$ is local and $N_T\ne0$, the module $N_T$ is indecomposable and isomorphic to its direct summand $V$.
\end{proof}

By Lemmas~\ref{lem:generators}(i) and~\ref{lem:vertex}(i) the objects of $\cP(A,B)$ are the bimodules which are isomorphic to direct summands of finite direct sums of the bimodules $Ai\otimes_{kR}jB$ with $Z\le R\le P$. For $Z=1$ these are the terms allowed by~\cite[Definition~9.7.5]{Linck18} for the chosen source idempotents.

Let $\gamma\in\cA(G,b,P)$ with $\gamma(e)=e$ and $\gamma(Z)=Z$, and let $Q\le P$. We have $\br_P(\gamma(e_Q))e=\gamma(\br_P(e_Q)e)=e$ and $\gamma(f_Q)=\gamma(\br_P(e_Q))=\br_P(\gamma(e_Q))$. Hence by Lemma~\ref{lem:pairs}(ii)
\begin{equation}\label{eq:gammablocks}
 \gamma(e_Q)=e_{\gamma(Q)},\qquad\gamma(f_Q)=f_{\gamma(Q)} .
\end{equation}
As $\gamma(e)=e$, we have $\gamma(I)=I$. Suppose now that $Z\le Q$, and let $\gamma=(\alpha,\sigma)$. Then the map $(g,h)\mapsto(\alpha(g),\alpha(h))$ is an isomorphism from $J_Q$ to $J_{\gamma(Q)}$ which maps $L_Q$ onto $L_{\gamma(Q)}$. Applying $\sigma$ to the coefficients, we obtain a ring isomorphism $kJ_Q\to kJ_{\gamma(Q)}$. For a complex $V$ of $kJ_Q$-modules or of $kL_Q$-modules we denote by $\via{\gamma}{V}$ the twist of $V$ by this isomorphism or by its restriction to $kL_Q$. For complexes of $(k\Cent_G(Q),k\Cent_H(Q))$-bimodules this is the twist~\eqref{eq:twistdef}.

\begin{lemma}\label{lem:local}
Assume the notation~\eqref{eq:notation} and let $Z\le P$ be a central subgroup of $G$. Let $M\in\cP_Z(A,B)$ and $Z\le Q\le P$. Then the following hold.
\begin{enumerate}
\item We have $e_QM(\DD Q)=M_Q=M(\DD Q)f_Q$ and $M_Q\in\cP_Q(A_Q,B_Q)$, and for $Q\le Q'\le P$ there is a natural isomorphism $(M_Q)_{Q'}\iso M_{Q'}$ over $k[L_{Q'}\,\DD(\Norm_I(Q')\cap\Cent_I(Q))]$, with $M_{Q'}$ restricted to this group.
\item Let $A',A'',A'''\in\{A,B\}$, $M'\in\cP_Z(A',A'')$ and $N'\in\cP_Z(A'',A''')$. Then $M'\otimes_{A''}N'\in\cP_Z(A',A''')$, and there is a natural isomorphism
\begin{equation}\label{eq:comp}
 M'_Q\otimes_{A''_Q}N'_Q\iso(M'\otimes_{A''}N')_Q
\end{equation}
which commutes with the action of $\DD\Norm_I(Q)$.
\item We have $M\dual\in\cP_Z(B,A)$, and there is an isomorphism $(M\dual)_Q\iso(M_Q)\dual$ which commutes with the action of $\DD\Norm_I(Q)$.
\item Let $\gamma\in\cA(G,b,P)$ with $\gamma(e)=e$ and $\gamma(Z)=Z$. Then $\via{\gamma}{M}\in\cP_Z(A,B)$, and $(\via{\gamma}{M})_{\gamma(Q)}\iso\via{\gamma}{(M_Q)}$ as $kJ_{\gamma(Q)}$-modules, where the twist of $M_Q$ is by the ring isomorphism $kJ_Q\to kJ_{\gamma(Q)}$ induced by $\gamma$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $\iota$ be the inclusion of $Q$ in $P$. Let $e'$ be a block of $k\Cent_G(Q)$ and $f'$ a block of $k\Cent_H(Q)$ with $e'M(\DD Q)f'\ne0$. By~\eqref{eq:fusion} with $\varphi=\psi=\iota$ and by~\eqref{eq:inertial} the pair $(\iota,e')$ is conjugate to $\iota_G$ in $G$ if and only if $(\iota,f')$ is conjugate to $\iota_H$ in $H$. An element of $G$ which conjugates $(\iota,e')$ to $\iota_G$ centralises $Q$ and hence fixes $e'$, and the same holds for $H$ and $f'$. Thus $e'=e_Q$ if and only if $f'=f_Q$, which proves the two equalities. For the second statement we may assume $M=Ai\otimes_{kR}jB$ with $Z\le R\le P$. By Lemma~\ref{lem:generators}(ii) and Lemma~\ref{lem:source}(i) and~(ii) $M_Q$ is a direct sum of bimodules $A_Qi'\otimes_{k[{}^xR]}j'B_Q$ with $Q\le{}^xR\le P$ and source idempotents $i'$ and $j'$ for $(P,e)$ in $\Cent_G(Q)$ and in $\Cent_H(Q)$. So $M_Q\in\cP_Q(A_Q,B_Q)$ by Lemma~\ref{lem:generators}(i) for $\Cent_G(Q)$ and $\Cent_H(Q)$. In $\Cent_G(Q)$ the inertial subgroup is $\Cent_I(Q)$, and by Lemma~\ref{lem:pairs}(ii) for the two centralisers we have $e_{Q'}\br_{Q'}(e_Q)=e_{Q'}$ and $f_{Q'}\br_{Q'}(f_Q)=f_{Q'}$. Thus the isomorphism in~\eqref{eq:brauerrules} for $\DD Q\le\DD Q'$ restricts to the required isomorphism, equivariantly for $L_{Q'}\,\DD(\Norm_I(Q')\cap\Cent_I(Q))$.

(ii) By Lemma~\ref{lem:bimodules}(iii) the tensor product is a $p$-permutation module and projective on both sides. As $\DD Z$ acts trivially on $M'$ and on $N'$, it acts trivially on $M'\otimes_{A''}N'$. Let $G'$, $G''$ and $G'''$ be the groups corresponding to $A'$, $A''$ and $A'''$. For injective homomorphisms $\varphi\colon U\to G'$ and $\psi\colon U\to G'''$ from a finite $p$-group $U$ and blocks $e',e''$ as in~\eqref{eq:fusion}, multiply both sides of the isomorphism in Lemma~\ref{lem:tensor} on the left by $e'$ and on the right by $e''$. The summand of an injective homomorphism $\rho\colon U\to G''$ is the direct sum of the tensor products
\begin{equation*}
 e'M'(\varphi,\rho)f'\otimes_{k\Cent_{G''}(\rho(U))} f'N'(\rho,\psi)e''
\end{equation*}
over the blocks $f'$ of $k\Cent_{G''}(\rho(U))$. If such a tensor product is nonzero, then by~\eqref{eq:fusion} for the two factors the three pairs $(\varphi,e')$, $(\rho,f')$ and $(\psi,e'')$ correspond to the same orbit in $I\backslash\operatorname{Inj}(U,P)$. This proves~\eqref{eq:fusion} for the product. Let $\iota$ be the inclusion of $Q$ in $P$. For $U=Q$ and the outer pairs $\iota_{G'}$ and $\iota_{G'''}$ only the class of $\iota_{G''}$ can contribute. Taking this representative gives~\eqref{eq:comp}. By the last two assertions of Lemma~\ref{lem:tensor} the action is $[m]\otimes[n]\mapsto[hmh^{-1}]\otimes[hnh^{-1}]$ for $h\in\Norm_I(Q)$.

(iii), (iv) Duality and the twist by $\gamma$ preserve $p$-permutation modules and the projectivity on both sides. The group $\DD Z$ acts trivially on $M\dual$ and, as $\gamma(Z)=Z$, on $\via{\gamma}{M}$. By~\eqref{eq:brauerrules} the component $f'M\dual(\psi,\varphi)e'$ is dual to $e'M(\varphi,\psi)f'$. For $\gamma=(\alpha,\sigma)$ the twist sends the component at $(\varphi,e')$, $(\psi,f')$ to that at $(\alpha\varphi,\gamma(e'))$, $(\alpha\psi,\gamma(f'))$. By~\eqref{eq:gammablocks} the corresponding injection $\theta$ becomes $\alpha\theta$. Hence both operations preserve~\eqref{eq:fusion}. The formulas follow from~\eqref{eq:brauerrules} and~\eqref{eq:gammablocks}. The isomorphism in (iii) is induced by the pairing $(m,f)\mapsto f(m)$ of $M$ and $M\dual$, which is invariant under $\DD\Norm_I(Q)$. The isomorphism in (iv) maps the class of $\via{\gamma}{m}$ with $m\in M^{\DD Q}$ and $[m]\in M_Q$ to $\via{\gamma}{[m]}$, and it commutes with the action of $J_{\gamma(Q)}$.
\end{proof}

A bounded complex $X$ of $p$-permutation $(A,B)$-bimodules is called \emph{normalised} if $X_P\hs kCe$ as complexes of $kJ_P$-modules, with the action given in Lemma~\ref{lem:vertex}(iii). For principal blocks Rouquier~\cite[Section~5.2.1]{Rouquier01} calls a splendid Rickard equivalence normalised if it maps the trivial module to the trivial module.

\begin{lemma}\label{lem:localpair}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $G$ and $H'$ be finite groups, $b$ and $c'$ blocks of $kG$ and $kH'$ and $X$ a splendid Rickard complex of $(kGb,kH'c')$-bimodules. Suppose that $R$ is a $p$-subgroup of $G$ and $e'$ a block of $k\Cent_G(R)$ with $e'\br_R(b)=e'$. For an injective homomorphism $\theta\colon R\to H'$ let $\DD_\theta=\{(u,\theta(u)):u\in R\}$. Then there is, up to conjugation in $H'$, exactly one pair $(\theta,f')$ of such a homomorphism and a block $f'$ of $k\Cent_{H'}(\theta(R))$ such that the complex $V=e'X(\DD_\theta)f'$ of $(k\Cent_G(R),k\Cent_{H'}(\theta(R)))$-bimodules is not contractible. For this pair $f'\br_{\theta(R)}(c')=f'$, and $V$ is a Rickard complex of $(k\Cent_G(R)e',k\Cent_{H'}(\theta(R))f')$-bimodules.
\end{lemma}
\begin{proof}
By naturality we can apply Lemma~\ref{lem:tensor} term by term to $X\otimes_{kH'}X\dual\hs kGb$ and $\DD R$ and multiply by $e'$ on both sides. This gives
\begin{equation*}
 k\Cent_G(R)e'\hs\bigoplus_{(\theta,f')}V_{\theta,f'}\otimes_{k\Cent_{H'}(\theta(R))}V_{\theta,f'}\dual,\qquad V_{\theta,f'}=e'X(\DD_\theta)f',
\end{equation*}
where the pairs run through representatives up to $H'$-conjugacy. By Lemma~\ref{lem:bimodules}(ii) the terms of $V_{\theta,f'}$ are projective on both sides. Apply~\eqref{eq:oneblock} to the direct sum of the complexes $V_{\theta,f'}$ over the product of the block algebras $k\Cent_{H'}(\theta(R))f'$, which acts from the right. It follows that exactly one $V_{\theta,f'}$ is not contractible and it is a Rickard complex. Since $X=Xc'$, we have $V_{\theta,f'}=0$ if $f'\br_{\theta(R)}(c')=0$.
\end{proof}

\begin{lemma}\label{lem:terms}
Assume the notation~\eqref{eq:notation} and let $Z\le P$ be a central subgroup of $G$. Let $X$ be a minimal normalised splendid Rickard complex of $(A,B)$-bimodules on which $\DD Z$ acts trivially. Then all terms of $X$ belong to $\cP_Z(A,B)$.
\end{lemma}
\begin{proof}
Let $M$ be an indecomposable direct summand of $X^n$. By Lemma~\ref{lem:bimodules}(i) it has a vertex $D=\{(\delta(u),\psi(u)):u\in Q\}$ with a finite $p$-group $Q$ and injective homomorphisms $\delta\colon Q\to G$ and $\psi\colon Q\to H$. Let $e'$ be a block of $k\Cent_G(\delta(Q))$ and $f'$ a block of $k\Cent_H(\psi(Q))$ with $e'M(D)f'\ne0$. As $M=Mc$, we have $\br_{\psi(Q)}(c)f'=f'$. Hence by Lemma~\ref{lem:pairs}(v) for $H$ and $c$ the pair $(\psi,f')$ is conjugate in $H$ to $\theta_H$ for some injective homomorphism $\theta\colon Q\to P$. Conjugating in $H$ and replacing $Q$ by $\theta(Q)$ via $\theta$, we may assume that $Q\le P$, that $\psi$ is the inclusion $\iota$ and that $f'=f_Q$. Since $\DD Z$ is central in $G\times H$ and acts trivially on $M$, it is contained in $D$. Hence $Z\le Q$. Let $V=e'X(D)f_Q$ and $L=\Cent_G(\delta(Q))\times\Cent_H(Q)$.

Let $N=\Norm_{G\times H}(D)$ and let $J$ be the stabiliser in $N$ of $(e',f_Q)$. The action on $Q$ through the second coordinate embeds $J/L$ in $\Norm_I(Q)/\Cent_I(Q)$ by~\eqref{eq:inertial}, since an element of $N$ centralising $Q$ in the second coordinate centralises $D$. Thus $p\nmid|J:L|$. Let $\beta=e'\otimes f_Q^\#$, where $\#$ is the linear map induced by inversion on $\Cent_H(Q)$. This block of $kL$ acts on $X(D)$ as $x\mapsto e'xf_Q$. Then $V=\beta X(D)$, the group $J$ is the stabiliser of $\beta$ in $N$, and $\varepsilon=\sum_{g\in N/J}{}^g\beta$ is a central idempotent of $kN$. Suppose that $V$ is contractible over $kL$. By~\eqref{eq:average} there is a contraction $s$ of $V$ over $kJ$. We extend it by zero on $(1-\beta)X(D)$. If $d$ is the differential of $X(D)$, then $ds+sd$ acts on $X(D)$ as $\beta$. Hence $s'=\sum_{g\in N/J}gsg^{-1}$ is an endomorphism of degree $-1$ of the graded $kN$-module $X(D)$, and $ds'+s'd$ acts as $\varepsilon$. By Lemma~\ref{lem:radical}(i) we have $\varepsilon M(D)=0$, and therefore $e'M(D)f_Q=\beta\varepsilon M(D)=0$, contrary to the choice of $e'$ and $f'$. Hence $V$ is not contractible over $kL$.

By~\eqref{eq:brauerrules} and $\br_P(e_Q)e=\br_P(f_Q)e=e$ we have $e(X_Q(\DD P))e\iso X_P\hs kCe$, and hence $X_Q$ is not contractible either. By~\eqref{eq:brauerrules} the corresponding complexes for $X\dual$ are $V\dual$ and $X_Q\dual$, neither of which is contractible. By Lemma~\ref{lem:localpair} for $X\dual$, $Q$ and $f_Q$ the pair $(\delta,e')$ is therefore conjugate in $G$ to $(\iota,e_Q)$. After this conjugation $D=\DD Q$ and $M_Q\ne0$. Therefore Lemma~\ref{lem:vertex}(ii) applies.
\end{proof}

\subsection{Normalisation}

Let $L$ be a finite group. A \emph{monomial automorphism} of $kL$ is a ring automorphism of the form
\begin{equation}\label{eq:monomial}
 \gamma\Bigl(\sum_{g\in L}a_gg\Bigr)=\sum_{g\in L}\sigma(a_g)\mu(g)\alpha(g)
\end{equation}
with $\alpha\in\Aut(L)$, a homomorphism $\mu\colon L\to k^\times$ and $\sigma\in\langle\Frob\rangle$. For $\mu=1$ it is given by the pair $(\alpha,\sigma)$. For a subgroup $U$ of $L$ we write $\gamma(U)=\alpha(U)$. We have $\gamma(\br_D(x))=\br_{\gamma(D)}(\gamma(x))$ for a $p$-subgroup $D$ of $L$ and $x\in(kL)^D$, since $\alpha(\Cent_L(D))=\Cent_L(\gamma(D))$. A homomorphism to $k^\times$ is trivial on all $p$-subgroups. Hence $\gamma(u)=\alpha(u)$ for all elements $u$ of a $p$-subgroup $S$ of $L$, and the twist~\eqref{eq:twistdef} by $\gamma$ maps a basis permuted by $S$ to a basis permuted by $\gamma(S)$. Thus the twist of a $p$-permutation module by $\gamma$ is a $p$-permutation module. For two monomial automorphisms with the same $\sigma$ and characters $\mu$ and $\nu$, the twist of a bimodule is the twist by a monomial automorphism of the group algebra of the direct product with character $(g,h)\mapsto\mu(g)\nu(h)^{-1}$. Hence it also maps $p$-permutation modules to $p$-permutation modules. If $\gamma$ is a monomial automorphism of $kG$ with $\gamma(P)=P$ and $\gamma(b)=b$ in the notation~\eqref{eq:notation}, then $\gamma(kH)=kH$ and $\gamma(c)=c$, and we define $\via{\gamma}{X}$ for complexes $X$ of $(A,B)$-bimodules as in Section~\ref{sec:results}.

\begin{lemma}\label{lem:top}
Assume the notation~\eqref{eq:notation}. Let $H'$ be a finite group, $c'$ a block of $kH'$ with a normal abelian defect group $P'$, let $B'=kH'c'$ and let $X$ be a splendid Rickard complex of $(A,B')$-bimodules. Then there are an integer $n$ and a $p$-permutation $(B,B')$-bimodule $W$, projective on both sides, with the following properties. We have $W\otimes_{kH'}W\dual\iso B$ and $W\dual\otimes_{kH}W\iso B'$. The complex $Y=X\otimes_{kH'}W\dual[n]$ is a normalised splendid Rickard complex of $(A,B)$-bimodules. We have $Y(\DD P)\hs kCc$ as complexes of $k[(C\times C)\DD H]$-modules, where $(u,v)(h,h)$ with $u,v\in C$ and $h\in H$ acts on $kCc$ as $a\mapsto u\,{}^ha\,v^{-1}$. Moreover the following hold.
\begin{enumerate}
\item Let $\gamma$ and $\gamma'$ be monomial automorphisms of $kG$ and $kH'$ with the same $\sigma$ in~\eqref{eq:monomial}, such that $\gamma(P)=P$, $\gamma(b)=b$ and $\gamma'(c')=c'$. If $\via{(\gamma,\gamma')}{X}\hs X$, then $\via{\gamma}{Y}\hs Y$.
\item If $H'=H$ and $Z\le P$ is a central subgroup of $G$ such that $\DD Z$ acts trivially on $X$, then $\DD Z$ acts trivially on $Y$.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{We have $|P|=|P'|$, and there is an integer $n$ such that for all isomorphisms $\eta\colon P\to P'$ the cohomology of $X(\DD_\eta)$ is concentrated in degree $n$.}
Take the pair $(\theta,f')$ of Lemma~\ref{lem:localpair} for $(P,e)$. Since $f'\br_{\theta(P)}(c')=f'$ and $P'$ is normal, $\theta(P)\le P'$. Applying Lemma~\ref{lem:localpair} to $X\dual$ and a maximal $c'$-Brauer pair, we obtain an embedding of $P'$ in a conjugate of $P$. Thus $\theta(P)=P'$.

Let $C'=\Cent_{H'}(P')$ and $V=eX(\DD_\theta)f'$. By Lemma~\ref{lem:localpair} the complex $V$ is a Rickard complex. The equivalence $-\otimes_{kCe}V$ takes the right regular module of $kCe$ to $V$. Thus as a complex of right $kC'f'$-modules $V$ is nonzero in the derived category and has no nonzero maps to $V[r]$ for $r\ne0$. Let $a,z$ be its least and greatest degrees with nonzero cohomology. The block $f'$ has central defect group $P'$ by Lemma~\ref{lem:pairs}(ii). Hence $H^z(V)$ has a simple quotient isomorphic to a submodule of $H^a(V)$ by Lemma~\ref{lem:centraldefect}. Composing the resulting map with the truncation maps gives
\begin{equation*}
 V\longrightarrow H^z(V)[-z]\longrightarrow H^a(V)[-z]\longrightarrow V[a-z],
\end{equation*}
nonzero on $H^z$. Thus $a=z=n$, say. Now let $\eta\colon P\to P'$ be an isomorphism, and let $e''$ and $f''$ be blocks of $kC$ and of $kC'$ such that $e''X(\DD_\eta)f''$ is not contractible. Since $X=bX$, we have $e''c=e''$, and $e''$ is conjugate to $e$ in $H$ by Lemma~\ref{lem:pairs}(i). Hence $e''X(\DD_\eta)f''$ is conjugate to $V$ under $H\times H'$ by Lemma~\ref{lem:localpair}. Thus the cohomology of $X(\DD_\eta)$ is concentrated in degree $n$.

\proofstep{In a minimal complex $X_1$ homotopy equivalent to the restriction of $cX$ to $H\times H'$, only the term in degree $n$ can have a vertex of order $|P|$.}
By Lemma~\ref{lem:bimodules}(i) every vertex of an indecomposable summand of a term of $X_1$ is a graph $\DD_\eta$ with $\eta\colon R\to H'$ injective. Since $X_1=cX_1c'$, we have $\br_R(c)\ne0$ and $\br_{\eta(R)}(c')\ne0$. Thus $R\le P$ and $\eta(R)\le P'$ by normality. For an isomorphism $\eta\colon P\to P'$ only summands with vertex $\DD_\eta$ contribute to $X_1(\DD_\eta)$. Hence its terms are projective over $k[\Norm_{H\times H'}(\DD_\eta)/\DD_\eta]$ by Lemma~\ref{lem:maps}(ii). As $X_1(\DD_\eta)\hs X(\DD_\eta)$ by $\br_P(c)=c=\br_P(b)$, the assertion follows from Step~1 and Lemma~\ref{lem:radical}(ii).

Let $W$ be the sum of the indecomposable summands with vertex of order $|P|$ in a decomposition of $X_1^n$. It is unique up to isomorphism, projective on both sides, and $W=cWc'$. In each category of $p$-permutation bimodules projective on both sides let $\pi$ denote the quotient by the maps factoring through bimodules with all vertices of order less than $|P|$. Then
\begin{equation}\label{eq:topW}
 \pi X_1\iso\pi W[-n].
\end{equation}

\proofstep{We have $W\otimes_{kH'}W\dual\iso B$ and $W\dual\otimes_{kH}W\iso B'$.}
Let $U=W\otimes_{kH'}W\dual$. By~\eqref{eq:topW} and~\eqref{eq:orders} we have
\begin{equation*}
 \pi U\iso\pi(X_1\otimes_{kH'}X_1\dual)\iso\pi(cAc)\iso\pi B
\end{equation*}
in the homotopy category. Indeed by~\cite[Theorem~6.7.2(ii),(iii)]{Linck18} every indecomposable summand of $cAc$ with vertex of order $|P|$ is isomorphic to $B$, and $B$ occurs just once since $(cAc)(\DD P)=kCc=B(\DD P)\ne0$.

Every indecomposable summand of $U$ has a vertex of order $|P|$. To see this, restrict $W$ to $P\times P'$. It is a sum of modules $k[(P\times P')/\DD_\eta]$ for isomorphisms $\eta\colon P\to P'$, since $P,P'$ are normal and the transitive permutation modules for $P\times P'$ are indecomposable. By~\eqref{eq:multiplication} for $B'$ and $c'$, $U$ is a summand of $W\otimes_{kP'}W\dual$. Over $P\times P$ this last module is a sum of modules $k[(P\times P)/\DD_\tau]$ with $\tau\in\Aut(P)$, since $k[(P\times P')/\DD_\eta]\otimes_{kP'}k[(P'\times P)/\DD_{\eta'}]\iso k[(P\times P)/\DD_{\eta'\eta}]$ for isomorphisms $\eta\colon P\to P'$ and $\eta'\colon P'\to P$. Thus for each indecomposable summand $M$ of $U$ there is a $\tau\in\Aut(P)$ with $M(\DD_\tau)\ne0$, and~\eqref{eq:orders} gives the bound in the other direction.

Consequently all indecomposable direct summands of $U$ have nonzero images under $\pi$, and so has $B$, which is indecomposable with vertex $\DD P$. As $\pi U$ and $\pi B$ are concentrated in degree $0$, we have $U\iso B$ by~\eqref{eq:quotientiso}. By Lemma~\ref{lem:oneside} we have $W\dual\otimes_{kH}W\iso B'$.

\proofstep{The complex $Y=X\otimes_{kH'}W\dual[n]$ has the properties in the lemma.}
By Step~3 and Lemma~\ref{lem:bimodules}(iii), $Y$ is a splendid Rickard complex. Over $H\times H$ we have $\pi(cY)\iso\pi(X_1\otimes_{kH'}W\dual[n])\iso\pi B$ by~\eqref{eq:topW} and~\eqref{eq:orders}. The Brauer construction at $\DD P$ factors through this quotient. Thus $Y(\DD P)=(cY)(\DD P)\hs B(\DD P)=kCc$ with the stated action, and multiplication by $e$ on both sides gives $Y_P\hs kCe$.

(i) The twist of $X_1$ by the restriction of $\gamma$ to $kH$ and by $\gamma'$ is a minimal complex homotopy equivalent to $cX$. Hence it is isomorphic to $X_1$. Twisting preserves the orders of vertices. So the twist $W_1$ of $W$ is isomorphic to $W$, and $\via{\gamma}{Y}\iso\via{(\gamma,\gamma')}{X}\otimes_{kH'}W_1\dual[n]\hs Y$.

(ii) The complex $X_1$ is a direct summand of the restriction of $cX$. Hence $\DD Z$ acts trivially on $X_1$ and on $W$. For $z\in Z$, $x\in X$ and $w\in W\dual$ we have $zx\otimes wz^{-1}=xz\otimes wz^{-1}=x\otimes zwz^{-1}=x\otimes w$.
\end{proof}

\begin{corollary}\label{cor:normalised}
Assume the notation~\eqref{eq:notation}. Let $T$ be a splendid Rickard complex of $(A,B)$-bimodules. Let $n$ and $W$ be as in Lemma~\textup{\ref{lem:top}} with $H'=H$, $c'=c$ and $T$ in place of $X$. Then there is a minimal normalised splendid Rickard complex $X$ of $(A,B)$-bimodules with $X\hs T\otimes_{kH}W\dual[n]$ and the following properties.
\begin{enumerate}
\item For $\gamma\in\cA(G,b,P)$ with $\via{\gamma}{T}\hs T$ we have $\via{\gamma}{X}\iso X$.
\item If $Z\le P$ is a central subgroup of $G$ such that $\DD Z$ acts trivially on $T$, then all terms of $X$ belong to $\cP_Z(A,B)$.
\item We have $X(\DD P)\hs kCc$ as complexes of $k[(C\times C)\DD H]$-modules, with the action given in Lemma~\textup{\ref{lem:top}}.
\end{enumerate}
In particular, if~\eqref{eq:strong} holds for $b$ and $T$ is a complex as in~\eqref{eq:strong}, then $\via{\gamma}{X}\iso X$ for all $\gamma\in\cA(G,b,P)$, and all terms of $X$ belong to $\cP_1(A,B)$.
\end{corollary}
\begin{proof}
Let $Y=T\otimes_{kH}W\dual[n]$. Let $X$ be a minimal complex which is a direct summand of $Y$ and homotopy equivalent to $Y$. Then $X$ is a normalised splendid Rickard complex and (iii) holds by Lemma~\ref{lem:top}. Let $\gamma$ be as in~(i). By Lemma~\ref{lem:top}(i), where $\gamma'$ is the restriction of $\gamma$ to $kH$, we have $\via{\gamma}{Y}\hs Y$ and hence $\via{\gamma}{X}\hs X$. Homotopy equivalent minimal complexes are isomorphic, and $\via{\gamma}{X}$ is minimal. This proves~(i). In (ii) the group $\DD Z$ acts trivially on $Y$ by Lemma~\ref{lem:top}(ii), hence also on $X$. Now Lemma~\ref{lem:terms} applies.
\end{proof}

When~\eqref{eq:strong} holds for $b$, we take $T$ in Corollary~\ref{cor:normalised} to be a complex as in~\eqref{eq:strong} unless specified otherwise.

\subsection{Lifting and extending complexes}

\begin{lemma}\label{lem:lift}
Let $\Lambda$ be a complete noetherian commutative local ring with maximal ideal $\mathfrak{m}$ and residue field $F$. Let $\mathcal{E}$ be an additive $\Lambda$-linear category in which idempotents split. Suppose that $\Hom_{\mathcal{E}}(M,N)$ is finitely generated and free over $\Lambda$ for all objects $M,N$ of $\mathcal{E}$. Let $\bar{\mathcal{E}}$ have the same objects as $\mathcal{E}$ and morphism spaces $\Hom_{\bar{\mathcal{E}}}(M,N)=F\otimes_\Lambda\Hom_{\mathcal{E}}(M,N)$. The image in $\bar{\mathcal{E}}$ of an object or a morphism $X$ of $\mathcal{E}$, or of a complex $X$ over $\mathcal{E}$, is called the reduction of $X$ and is denoted by $\bar{X}$. Then the following hold.
\begin{enumerate}
\item Idempotents split in $\bar{\mathcal{E}}$, and a morphism $M\to N$ of $\mathcal{E}$ is an isomorphism if its reduction $\bar{M}\to\bar{N}$ is an isomorphism.
\item Let $\bar{X}$ be a bounded complex over $\bar{\mathcal{E}}$ with $\Hom_{\Kh}(\bar{X},\bar{X}[2])=0$. Then there is a complex over $\mathcal{E}$ with the same terms and with reduction $\bar{X}$.
\item Let $X,X'$ be bounded complexes over $\mathcal{E}$ with $\bar{X}\hs\bar{X}'$ and $\Hom_{\Kh}(\bar{X},\bar{X}[1])=0$. Then every chain map $\bar{X}\to\bar{X}'$ lifts to a chain map $X\to X'$. Every such lift of an isomorphism is an isomorphism, and every such lift of a homotopy equivalence is a homotopy equivalence. In particular $X\hs X'$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The endomorphism rings in $\mathcal{E}$ are complete for the $\mathfrak{m}$-adic topology. Hence every idempotent of $\bar{\mathcal{E}}$ lifts to an idempotent of $\mathcal{E}$. As idempotents split in $\mathcal{E}$, they also split in $\bar{\mathcal{E}}$. Let $f$ be a morphism of $\mathcal{E}$ whose reduction is an isomorphism, and let $g$ be a lift of the inverse of this reduction. Then $fg$ and $gf$ are congruent to the identity modulo $\mathfrak{m}$. Hence they are invertible, and $f$ is an isomorphism.

(ii) Write $C^n$ for the module of graded endomorphisms of degree $n$ of the given terms over $\mathcal{E}$. Let $\overline{C}^n=F\otimes_\Lambda C^n$ and $I_a=\mathfrak{m}^a/\mathfrak{m}^{a+1}$ for $a\ge1$. Since $C^n$ is free, we have
\begin{equation*}
 \mathfrak{m}^a C^n/\mathfrak{m}^{a+1}C^n\iso I_a\otimes_F\overline{C}^n .
\end{equation*}
Suppose that $\delta\in C^1$ lifts the differential of $\bar{X}$ and $\delta^2\in\mathfrak{m}^a C^2$. Let $\overline{C}^\bullet$ be the endomorphism complex of $\bar{X}$. Since $\delta\delta^2=\delta^2\delta$, the class of $\delta^2$ is a cocycle in $I_a\otimes_F\overline{C}^\bullet$. By hypothesis the cocycle is a coboundary. Hence there is $u\in\mathfrak{m}^a C^1$ with $\delta^2\equiv\delta u+u\delta\pmod{\mathfrak{m}^{a+1}C^2}$. Replacing $\delta$ by $\delta-u$ gives a differential modulo $\mathfrak{m}^{a+1}$. Starting with any lift and taking the limit gives the required differential.

(iii) Now let $C^\bullet$ be the complex of homomorphisms from $X$ to $X'$ and let $\overline{C}^\bullet=F\otimes_\Lambda C^\bullet$. Since $\bar{X}\hs\bar{X}'$, the hypothesis gives $H^1(\overline{C}^\bullet)=0$. If $f\in C^0$ lifts a chain map and $df\in\mathfrak{m}^a C^1$, then the class of $df$ in $I_a\otimes_F\overline{C}^1$ is a coboundary. As in \textup{(ii)} we can correct $f$ successively and take the limit. The assertion on isomorphisms follows term by term from \textup{(i)}. Suppose that the reduction of a chain map is a homotopy equivalence. Let $s$ lift a contraction of the reduction of its cone. On the cone the chain map $ds+sd$ is invertible by \textup{(i)}, and $s(ds+sd)^{-1}$ is a contraction.
\end{proof}

Let $\Lambda$ be a complete discrete valuation ring whose residue field $F$ has characteristic $p$, let $J$ be a finite group and let $\mathcal{E}$ be the category of $p$-permutation $\Lambda J$-modules. Then
\begin{equation}\label{eq:permlift}
\begin{gathered}
\text{$\mathcal{E}$ satisfies the hypotheses of Lemma~\ref{lem:lift}, and $M\mapsto F\otimes_\Lambda M$ defines}\\
\text{an equivalence from $\bar{\mathcal{E}}$ to the category of $p$-permutation $FJ$-modules.}
\end{gathered}
\end{equation}
Idempotents split in $\mathcal{E}$, since a direct summand of a $p$-permutation module is a $p$-permutation module. Let $M$ and $N$ be permutation modules with bases $\Sigma$ and $\Sigma'$ permuted by $J$. The $\Lambda$-module $\Hom_\Lambda(M,N)$ has a basis permuted by $J$ which corresponds to $\Sigma\times\Sigma'$. The sums over the orbits of $J$ on this basis form a basis of $\Hom_{\Lambda J}(M,N)$, and their reductions form a basis of $\Hom_{FJ}(F\otimes_\Lambda M,F\otimes_\Lambda N)$. Passing to direct summands, we obtain the freeness and the isomorphism on reduction for all objects of $\mathcal{E}$, since finitely generated projective $\Lambda$-modules are free. Every $p$-permutation $FJ$-module is a direct summand of $F\otimes_\Lambda N$ for a permutation module $N$ over $\Lambda J$. As idempotents split in $\bar{\mathcal{E}}$ by Lemma~\ref{lem:lift}(i), it is isomorphic to $F\otimes_\Lambda M$ for some $M$ in $\mathcal{E}$. This proves~\eqref{eq:permlift}. For complexes of $p$-permutation modules the lifting argument in Lemma~\ref{lem:lift} is due to Rickard~\cite[Lemma~5.1]{Rickard96}.

Assume the notation~\eqref{eq:notation}, let $Z\le P$ be a central subgroup of $G$, let $\bar{G}=G/Z$, $\bar{H}=H/Z$ and $\bar{P}=P/Z$, and let $\bar{b}$ be the image of $b$ in $k\bar{G}$. By Lemma~\ref{lem:quotient} $\bar{b}$ is a block of $k\bar{G}$ with defect group $\bar{P}$, and
\begin{equation}\label{eq:centralbar}
 \bar{H}=\Norm_{\bar{G}}(\bar{P}),\qquad\bar{A}=A\otimes_{kZ}k\iso k\bar{G}\bar{b},\qquad\bar{B}=B\otimes_{kZ}k\iso k\bar{H}\br_{\bar{P}}(\bar{b}).
\end{equation}
We regard $(\bar{A},\bar{B})$-bimodules also as $(A,B)$-bimodules. For $M\in\cP_Z(A,B)$ let $\bar{M}=M\otimes_{kZ}k$. As $\DD Z$ acts trivially on $M$, this is an $(\bar{A},\bar{B})$-bimodule. We call it the \emph{reduction} of $M$. Since $M$ is free over $kZ$, the norm $\sum_{z\in Z}z$ induces an isomorphism from the coinvariants of $M\dual$ to its invariants, that is, to $\bar{M}\dual$. Reduction commutes with tensor products since the two actions of $Z$ agree.

\begin{lemma}\label{lem:free}
Assume the notation~\eqref{eq:notation} and let $Z\le P$ be a central subgroup of $G$. Let $(A',B')$ be one of the pairs $(A,B)$, $(A,A)$ and $(B,B)$, and let $\bar{A}'=A'\otimes_{kZ}k$, $\bar{B}'=B'\otimes_{kZ}k$, $M,N\in\cP_Z(A',B')$, $\bar{M}=M\otimes_{kZ}k$ and $\bar{N}=N\otimes_{kZ}k$. Then the following hold.
\begin{enumerate}
\item Let $kZ$ act on $\Hom(M,N)$ by $(zf)(m)=zf(m)$ for $z\in Z$ and $m\in M$. Then $\Hom(M,N)$ is a free $kZ$-module, and the map $f\mapsto f\otimes_{kZ}k$ induces an isomorphism $\Hom(M,N)\otimes_{kZ}k\to\Hom(\bar{M},\bar{N})$.
\item Let $\Hom'(M,N)$ be the quotient of $\Hom(M,N)$ by the maps which factor through projective modules over $A'\otimes_{kZ}B'^{\op}$. Then $\Hom'(M,N)$ is a free $kZ$-module, and $\Hom'(M,N)\otimes_{kZ}k$ is the quotient of $\Hom(\bar{M},\bar{N})$ by the maps which factor through projective $(\bar{A}',\bar{B}')$-bimodules.
\item Suppose that $Z<P$, let $h\colon M\to N$ be a map of bimodules, and for $Z<Q\le P$ let $h_Q\colon M_Q\to N_Q$ be the map induced by $h$. Then $h_Q=0$ for all $Z<Q\le P$ if and only if $h$ factors through a projective module over $A'\otimes_{kZ}B'^{\op}$.
\end{enumerate}
\end{lemma}
\begin{proof}
We first take $(A',B')=(A,B)$. Let $i$ and $j$ be source idempotents for $(P,e)$ in $G$ and in $H$. By Lemma~\ref{lem:vertex}(i) it suffices to take $M=Ai\otimes_{kR}jB$ with $Z\le R\le P$. Let $V=iNj$ and $\bar{V}=V\otimes_{kZ}k$. By Lemma~\ref{lem:generators}(i) for $N$ and for $\bar{N}$ the map $f\mapsto f(i\otimes j)$ gives isomorphisms $\Hom(M,N)\iso V^{\DD R}$ and $\Hom(\bar{M},\bar{N})\iso\Hom(M,\bar{N})\iso\bar{V}^{\DD R}$. The map $f\mapsto f\otimes_{kZ}k$ corresponds to the map $V^{\DD R}\to\bar{V}^{\DD R}$ induced by $V\to\bar{V}$. For $w\in V$ the map given by $\Tr_Z^R(w)$ factors through the projective module $Ai\otimes_{kZ}jB$ by
\begin{equation*}
 i\otimes j\longmapsto\sum_{x\in R/Z}ix\otimes x^{-1}j\longmapsto
 \sum_{x\in R/Z}xwx^{-1}.
\end{equation*} If $M_1$ is a projective module over $A\otimes_{kZ}B^{\op}$, then the restriction of $iM_1j$ to $R/Z$, acting through $\DD R$, is projective, and $(iM_1j)^{\DD R}=\Tr_Z^R(iM_1j)$. Indeed $A\otimes_{kZ}B^{\op}$ is a direct summand of $k[(G\times H)/\DD Z]$, and $v\mapsto ivj$ commutes with $\DD R$. Hence a map $M\to N$ factors through a projective module if and only if the corresponding element belongs to $\Tr_Z^R(V)$. Let $\bar{i}$ and $\bar{j}$ be the images of $i$ and $j$ in $\bar{A}$ and $\bar{B}$, respectively. For $\bar{M}$ and $\bar{N}$ we use $\bar{A}\bar{i}\otimes_k\bar{j}\bar{B}$ and the trace from $1$ to $R/Z$. Thus the maps through projective modules correspond to the subspace $\Tr_1^{R/Z}(\bar{V})=\Tr_Z^R(\bar{V})$.

Let $R\times Z$ act on $V$ by $(r,z)v=zrvr^{-1}$. The module $V$ is a summand of the restriction of $N$ along $(r,z)\mapsto(zr,r)$ and hence has a permutation basis. Suppose $(r,z)$ fixes a basis element. Then $V(S)\ne0$ for $S=\langle(r,z)\rangle$. The maps $\varphi,\psi\colon S\to P$ given on the generator by $zr,r$ are injective, since $N$ is projective on both sides. By Lemma~\ref{lem:source}(i) we have
\begin{equation*}
 0\ne V(S)=\br_{\varphi(S)}(i)N(\varphi,\psi)\br_{\psi(S)}(j)
 \subseteq e_{\varphi(S)}N(\varphi,\psi)f_{\psi(S)} .
\end{equation*}
By~\eqref{eq:fusion} and~\eqref{eq:inertial} we have $zr={}^xr$ for some $x\in I$. Conjugation by $x$ fixes $z$ and has order $m$ prime to $p$ on $P$. Thus $r=z^mr$ and $z=1$. Since all stabilisers lie in $R\times1$, every orbit is the product of an $R$-set with the regular $Z$-set. Hence $V\iso V'\otimes_k kZ$ for a permutation $kR$-module $V'$ on which $Z$ acts trivially, since $\DD Z$ acts trivially on $N$.

Now $\bar{V}=V'$, $V^{\DD R}=V'^R\otimes_kkZ$ and $\Tr_Z^R(V)=\Tr_Z^R(V')\otimes_kkZ$. This proves (i) and (ii).

(iii) Suppose that $h$ factors through a projective module. Then $h(i\otimes j)\in\Tr_Z^R(V)$, and therefore $h$ factors through $Ai\otimes_{kZ}jB$. Hence $h_Q=0$ for all $Z<Q\le P$ by Lemma~\ref{lem:generators}(ii). Conversely, suppose that $h_Q=0$ for all $Z<Q\le P$. Let $\Sigma$ be a basis of $V$ permuted by $\DD R$. For $Z<Q\le R$ we have
\begin{equation*}
 V(\DD Q)=\br_Q(i)N_Q\br_Q(j)
\end{equation*}
by Lemma~\ref{lem:source}(i). The image of $h(i\otimes j)$ in this space is $h_Q([i\otimes j])=0$. The images of the elements of $\Sigma^{\DD Q}$ form a basis of this space. Hence for $Z<Q\le R$ the coefficients in $h(i\otimes j)$ of all elements of $\Sigma^{\DD Q}$ are $0$. Since $\DD Z$ acts trivially on $V$, every element of $\Sigma$ with a nonzero coefficient in $h(i\otimes j)$ has the stabiliser $\DD Z$ in $\DD R$. As $h(i\otimes j)$ is fixed by $\DD R$, it is a linear combination of the sums of the orbits of such elements under $\DD R$. The sum of the orbit of such an element $\omega$ is $\Tr_Z^R(\omega)$. Hence $h(i\otimes j)$ belongs to $\Tr_Z^R(V)$, and $h$ factors through a projective module.

For $\cP_Z(A,A)$ we use $Ai\otimes_{kR}iA$ and $V=iNi$ in this proof, and for $\cP_Z(B,B)$ we use $Bj\otimes_{kR}jB$ and $V=jNj$.
\end{proof}

\begin{corollary}\label{cor:liftZ}
Assume the notation~\eqref{eq:notation} and let $Z\le P$ be a central subgroup of $G$. Let $\bar{A}=A\otimes_{kZ}k$ and $\bar{B}=B\otimes_{kZ}k$, and let $\bar{\cP}$ be the category of the direct summands of the bimodules $M\otimes_{kZ}k$ with $M\in\cP_Z(A,B)$. Suppose that $\bar{X}\in\Kb(\bar{\cP})$ is a Rickard complex of $(\bar{A},\bar{B})$-bimodules. Then the following hold.
\begin{enumerate}
\item There is $X\in\Kb(\cP_Z(A,B))$ with $X\otimes_{kZ}k\hs\bar{X}$. It is unique up to homotopy equivalence and it is a splendid Rickard complex of $(A,B)$-bimodules.
\item Let $\gamma\in\cA(G,b,P)$ with $\gamma(Z)=Z$ and $\gamma(e)=e$, and let $\via{\gamma}{\bar{X}}$ be the twist of $\bar{X}$ by the ring automorphisms of $\bar{A}$ and $\bar{B}$ induced by $\gamma$. Then $\via{\gamma}{X}\hs X$ if and only if $\via{\gamma}{\bar{X}}\hs\bar{X}$.
\end{enumerate}
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:free} and Lemma~\ref{lem:lift}(i) with $\Lambda=kZ$ and $\mathcal{E}=\cP_Z(A,B)$ every object of $\bar{\cP}$ is isomorphic to $\bar{M}$ for some $M\in\cP_Z(A,B)$. Since $\bar{B}$ is a block algebra by~\eqref{eq:centralbar}, we have $\Hom_{\Kh}(\bar{X},\bar{X}[n])=0$ for $n\ne0$ by Lemma~\ref{lem:oneside}. Hence $X$ exists and is unique up to homotopy equivalence by Lemma~\ref{lem:lift}(ii) and~(iii). Let $\gamma$ be as in the corollary. By Lemma~\ref{lem:local}(iv) the complex $\via{\gamma}{X}$ belongs to $\Kb(\cP_Z(A,B))$, and $\via{\gamma}{X}\otimes_{kZ}k\hs\via{\gamma}{\bar{X}}$. So the last statement follows from the uniqueness. The complexes $X\otimes_BX\dual$ and $A$ belong to $\Kb(\cP_Z(A,A))$ by Lemma~\ref{lem:local}(ii) and~(iii) and Lemma~\ref{lem:vertex}(iii). Reduction commutes with tensor products and duals as observed after~\eqref{eq:centralbar}. Hence the reductions of $X\otimes_BX\dual$ and of $A$ are homotopy equivalent, since $\bar{X}$ is a Rickard complex. As $\Hom_{\Kh}(\bar{A},\bar{A}[1])=0$, we have $X\otimes_BX\dual\hs A$ by Lemma~\ref{lem:lift}(iii), which applies to $\cP_Z(A,A)$ by Lemma~\ref{lem:free}. By Lemma~\ref{lem:oneside} $X$ is a Rickard complex. Its terms belong to $\cP_Z(A,B)$, hence are $p$-permutation bimodules projective on both sides. Thus $X$ is splendid.
\end{proof}

\begin{lemma}\label{lem:extend}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$, $\cJ$ a finite group and $L$ a normal subgroup of $\cJ$ with $p\nmid|\cJ:L|$. Let $\cP(L)$ and $\cP(\cJ)$ be the categories of the $p$-permutation modules over $kL$ and $k\cJ$. Suppose that $\cV$ is a class of $p$-permutation $kL$-modules closed under direct sums, direct summands, isomorphisms and conjugation by $\cJ$. Let $\cP(L)/\cV$ be the quotient of $\cP(L)$ by the maps which factor through modules in $\cV$, and let $\cP(\cJ)/\cV$ be the quotient of $\cP(\cJ)$ by the maps which factor through modules whose restriction to $L$ is in $\cV$. Both quotient functors are denoted by $\pi$. We write $\Res_L$ for restriction from $\cJ$ to $L$ and for the induced functor on the quotient categories. Let $X\in\Kb(\cP(L))$ and $\cX\in\Kb(\cP(\cJ)/\cV)$, and suppose that the following hold.
\begin{enumerate}[label=(\alph*)]
\item We have ${}^gX\hs X$ for all $g\in\cJ$, where ${}^gX$ is the twist of $X$ by the automorphism $x\mapsto{}^gx$ of $kL$.
\item We have $\pi X\iso\Res_L(\cX)$ in $\Kb(\cP(L)/\cV)$.
\item The map $\End(X)\to\End(\pi X)$ of endomorphism rings in the homotopy categories is surjective, and its kernel is nilpotent.
\end{enumerate}
Then there is a complex $V$ over $\cP(\cJ)$ such that $\Res_L(V)\hs X$ and $\pi V$ is isomorphic to $\cX$ in $\Kb(\cP(\cJ)/\cV)$. It is unique up to homotopy equivalence, and it can be chosen as a direct summand of the complex $\Ind_L^\cJ(X)$.
\end{lemma}
\begin{proof}
Let $n=|\cJ:L|$ and $Y=\Ind_L^\cJ X$. Induction and restriction preserve the classes of modules through which we factor, since $\cV$ is closed under direct sums and conjugation. The two functors are therefore adjoint on the quotients and on the homotopy categories. The counit $g\otimes s\mapsto gs$ has the natural section $s\mapsto n^{-1}\sum_{g\in\cJ/L}g\otimes g^{-1}s$. Thus restriction is faithful.

By (a) $\Res_L Y\hs X^{\oplus n}$. Hence by (c) the map $\End(\Res_L Y)\to\End(\pi\Res_L Y)$ is surjective with nilpotent kernel. The map $\End(Y)\to\End(\pi Y)$ also has these two properties. Its kernel is nilpotent, since restriction to $L$ is faithful. By adjunction the map $\End(Y)\to\End(\pi Y)$ corresponds to the map $\Hom(X,\Res_L Y)\to\Hom(\pi X,\pi\Res_L Y)$, which is surjective by (a) and (c).

Therefore $\pi$ induces a bijection between the isomorphism classes of direct summands of $Y$ and of $\pi Y$ in the homotopy categories, and the same holds for $\Res_L Y$. Indeed idempotents lift, maps between summands lift by composition with projections and inclusions, and lifts of inverse maps have invertible composites. By (b) and the natural section of the counit, $\cX$ is a summand of $\pi Y\iso\Ind_L^\cJ\Res_L\cX$. Lift its idempotent to $\End(Y)$ and then to an idempotent chain map on $Y$. Its image $V$ satisfies $\pi V\iso\cX$. Both $\Res_L V$ and $X$ are summands of $\Res_L Y$ with isomorphic images. Hence $\Res_L V\hs X$. Any other such complex is a summand of $Y$ in the homotopy category by the same section and is therefore isomorphic to $V$ there.
\end{proof}

\section{Descent and normal subgroups}\label{sec:descentnormal}

Theorem~\ref{th:descent} follows from Proposition~\ref{cor:descentterms}. Related results on descent are due to Kessar and Linckelmann~\cite[Theorem~6.5]{KL18} and to Miller~\cite[Theorem~2]{Miller25}. In Lemma~\ref{lem:transfer} we relate condition~\eqref{eq:strong} for blocks of two groups by means of a splendid Rickard complex. For a finite group $G$ we also consider stabilisers of blocks of normal subgroups, normal subgroups of index prime to $p$ and central quotients. If $G$ is a central product of quasisimple groups, then we consider its factors.

\subsection{Complexes over discrete valuation rings}

The ring $\OO_1$ of Proposition~\ref{cor:descentterms}(i) is the minimal complete discrete valuation ring of $\ob$ in $\OO$ in the sense of Kessar and Linckelmann~\cite[Definition~1.8]{KL18}. The complex over this ring and its invariance are used in the proofs of Corollaries~\ref{cor:broue} and~\ref{cor:characters}.

\begin{proposition}\label{cor:descentterms}
Let $p$, $\OO$, $k_0$, $k$, $k'$, $G$, $\ob$, $P$, $\oc$ and $b$ be as in Theorem~\textup{\ref{th:descent}}, and let $H=\Norm_G(P)$. Let $k_1$ be the subfield of $k_0$ generated by the coefficients of the image $\overline{\ob}$ of $\ob$ in $k_0G$. Then the following hold.
\begin{enumerate}
\item The field $k_1$ is a finite subfield of $k$, and $\OO$ contains a root of unity $\zeta$ of order $|k_1|-1$. The ring $\OO_1=\ZZ_p[\zeta]$ is a complete discrete valuation ring with residue field $k_1$. We have $\ob\in\OO_1G$ and $\oc\in\OO_1H$, and $\ob$ is a block of $\OO_1G$ with defect group $P$ and Brauer correspondent $\oc$ in $\OO_1H$. Let $|k_1|=p^m$, let $\varphi=(1,\Frob^m)$, and let $r$ be the least positive integer with $\varphi^r(b)=b$. Then the blocks $\varphi^l(b)$ with $0\le l<r$ are pairwise distinct and are precisely the blocks $\beta$ of $kG$ with $\beta\,\overline{\ob}=\beta$ in $k'G$. Each has defect group $P$.
\item Let $\OO_1$, $\varphi$ and $r$ be as in~\textup{(i)}. Suppose that~\eqref{eq:strong} holds for $b$, and let $X$ be a complex as in Corollary~\textup{\ref{cor:normalised}} for a complex $T$ as in~\eqref{eq:strong}. Then there is a splendid Rickard complex $Y$ of $(\OO_1G\ob,\OO_1H\oc)$-bimodules in the sense of Definition~\textup{\ref{def:splendidO}} with the following three properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have
\begin{equation*}
 k\otimes_{\OO_1}Y\iso\bigoplus_{0\le l<r}\via{\varphi^l}{X},
\end{equation*}
where $\via{\varphi^l}{X}$ is the twist~\eqref{eq:twistdef} of $X$ by the actions of $\varphi^l$ on $kG$ and on $kH$.
\item Let $\alpha\in\Aut(G)$ with $\alpha(P)=P$, let $\tau$ be an automorphism of the ring $\OO_1$, and let $\gamma=(\alpha,\tau)$ act on $\OO_1G$ and on $\OO_1H$ by $\gamma(\sum a_gg)=\sum\tau(a_g)\alpha(g)$. If $\gamma(\ob)=\ob$, then $\gamma(\oc)=\oc$ and $\via{\gamma}{Y}\iso Y$, where $\via{\gamma}{Y}$ is the twist~\eqref{eq:twistdef} of $Y$ by the actions of $\gamma$ on $\OO_1G$ and on $\OO_1H$.
\item The complex $\OO\otimes_{\OO_1}Y$ is a splendid Rickard complex of $(\OO G\ob,\OO H\oc)$-bimodules in the sense of Definition~\textup{\ref{def:splendidO}}.
\end{enumerate}
\end{enumerate}
\end{proposition}
\begin{proof}
Let $b_0=\overline{\ob}$, and let $k'$ be the field in Theorem~\ref{th:descent}. The blocks of $k'G$ belong to $kG$, because $k$ is algebraically closed. As $b_0$ is a sum of blocks of $k'G$, its coefficients belong to $k$. Hence $k_1$ is a finite subfield of $k$. By the choice of $r$ the blocks $\varphi^l(b)$ for $0\le l<r$ are distinct. Their sum belongs to $\Zent(k_1G)$ since $\varphi$ fixes it. Multiplication by $b_0$ fixes the sum since $\varphi$ fixes $b_0$ and $b_0b=b$. The map $\Zent(\OO G)\to\Zent(k_0G)$ is surjective, and every idempotent of $\Zent(k_0G)$ lifts to an idempotent of $\Zent(\OO G)$. Hence $b_0$ is primitive in $\Zent(k_0G)$ and equals this sum. For every $p$-subgroup $D$ the idempotents $\varphi^l(\br_D(b))$ are orthogonal with sum $\br_D(b_0)$, and hence $\br_D(b_0)\ne0$ if and only if $\br_D(b)\ne0$. Thus $P$ is a defect group of each block $\varphi^l(b)$.

Let $c=\br_P(b)$ and $c_0=\br_P(b_0)=\sum_{0\le l<r}\varphi^l(c)$. By~\cite[Theorem~6.2.6(ii)]{Linck18} we have $\oc\in\OO\Cent_G(P)$. Hence $\br_P$ fixes the image of $\oc$ in $k_0H$, and this image is $c_0$ by the definition of the Brauer correspondent. By Hensel's lemma a generator of $k_1^\times$ lifts to a root of unity $\zeta$ of the same order. Therefore $\OO_1$ is the ring of integers of the unramified extension of $\QQ_p$ with residue field $k_1$. Since $b_0$ and $c_0$ have coefficients in $k_1$, the uniqueness of the lifts of central idempotents gives $\ob\in\OO_1G$ and $\oc\in\OO_1H$. Both are blocks over $\OO_1$, since they are primitive over $\OO$. For every $p$-subgroup $D$ of $G$ the element $\br_D(b_0)$ is the same over $k_1$ and over $k_0$. Hence $P$ is also a defect group of $\ob$ as a block of $\OO_1G$, and $\oc$ is its Brauer correspondent in $\OO_1H$. This proves~(i).

Suppose that~\eqref{eq:strong} holds for $b$, and let $X$ be as in~(ii).

\proofstep{There is a bounded complex $X_1$ of $(k_1Gb_0,k_1Hc_0)$-bimodules satisfying~\eqref{eq:rickard} for $k_1Gb_0$ and $k_1Hc_0$ such that $k\otimes_{k_1}X_1\iso\bigoplus_{0\le l<r}\via{\varphi^l}{X}$. Its terms are direct summands of direct sums of modules $k_1[(G\times H)/\DD R]$ with $R\le P$. If $\gamma$ is a pair as in~\textup{(ii)(b)} with $\gamma(\ob)=\ob$, then the twist of $X_1$ by the automorphisms of $k_1G$ and $k_1H$ induced by $\gamma$ is isomorphic to $X_1$.}
Let $X'=\bigoplus_{0\le l<r}\via{\varphi^l}{X}$, a complex of $(kGb_0,kHc_0)$-bimodules. The complex $\via{\varphi^l}{X}$ is a splendid Rickard complex of $(kG\varphi^l(b),kH\varphi^l(c))$-bimodules. For $0\le l<l'<r$ the blocks $\varphi^l(b)$ and $\varphi^{l'}(b)$ are orthogonal, and so are their images $\varphi^l(c)$ and $\varphi^{l'}(c)$ under $\br_P$. Hence for distinct $l,l'\in\{0,\dots,r-1\}$ both $\via{\varphi^l}{X}\otimes_{kH}(\via{\varphi^{l'}}{X})\dual$ and $(\via{\varphi^l}{X})\dual\otimes_{kG}\via{\varphi^{l'}}{X}$ are $0$. Thus
\begin{equation}\label{eq:evalF}
 X'\otimes_{kH}X'^{\vee}\hs kGb_0,\qquad X'^{\vee}\otimes_{kG}X'\hs kHc_0 .
\end{equation}
Since $\varphi^r\in\cA(G,b,P)$, we have $\via{\varphi^r}{X}\iso X$ by Corollary~\ref{cor:normalised}(i), and hence $\via{\varphi}{X'}\iso X'$. So there is a $\Frob^m$-semilinear bijection $\varsigma\colon X'\to X'$ which commutes with the differential and with the action of $G\times H$. By Lang's theorem $X'=k\otimes_{k_1}X_1$ with $X_1=\{x\in X':\varsigma(x)=x\}$, a complex of $k_1[G\times H]$-modules.

Let $\gamma=(\alpha,\tau)$ be as in~\textup{(ii)(b)} with $\gamma(\ob)=\ob$. The automorphism of $k_1$ induced by $\tau$ is the restriction of $\Frob^j$ for some integer $j\ge0$. Let $\bar{\gamma}=(\alpha,\Frob^j)$. This pair acts on $kG$ and on $kH$, and on $k_1G$ and $k_1H$ it agrees with the automorphisms induced by $\gamma$. Hence $\bar{\gamma}(b_0)=b_0$. Since $\alpha(P)=P$, we obtain $\bar{\gamma}(c_0)=\br_P(\bar{\gamma}(b_0))=c_0$, and $\gamma(\oc)=\oc$ by uniqueness of the lift of $c_0$. By~(i) the block $\bar{\gamma}(b)$ of $kG$ equals $\varphi^l(b)$ for some $l$, since $\bar{\gamma}(b)b_0=\bar{\gamma}(b)$. Thus $\varphi^{-l}\bar{\gamma}$ belongs to $\cA(G,b,P)$, and $\via{\varphi^{-l}\bar{\gamma}}{X}\iso X$ by Corollary~\ref{cor:normalised}(i). As $\bar{\gamma}$ commutes with $\varphi$ and $\via{\varphi^r}{X}\iso X$, twisting by $\bar{\gamma}$ permutes the summands of $X'$ up to isomorphism. Hence $\via{\bar{\gamma}}{X'}\iso X'$.

By Corollary~\ref{cor:normalised}(ii) and Lemma~\ref{lem:vertex}(i) applied to the indecomposable summands of the terms of $X$, and then by twisting, the terms of $X'$ are summands of finite sums of modules $k[(G\times H)/\DD R]$ with $R\le P$. The map $\via{\bar{\gamma}}{(a\otimes x)}\mapsto\Frob^j(a)\otimes\via{\bar{\gamma}}{x}$ with $a\in k$ and $x\in X_1$ is an isomorphism from $\via{\bar{\gamma}}{X'}$ to $k\otimes_{k_1}\via{\bar{\gamma}}{X_1}$. Hence $k\otimes_{k_1}\via{\bar{\gamma}}{X_1}\iso k\otimes_{k_1}X_1$. For a given $\gamma$ only finitely many coefficients occur in this isomorphism and its inverse, in the homotopy equivalences~\eqref{eq:evalF} and in their homotopies. The same holds for the inclusions of the terms of $X'$ into direct sums of modules $k[(G\times H)/\DD R]$ and the projections onto these terms. Hence all these maps are defined over a finite extension $k_2$ of $k_1$. As in the proof of the Noether--Deuring theorem we restrict scalars from $k_2$ to $k_1$. For every finite group $J$ and every complex $U$ of $k_1J$-modules the restriction of $k_2\otimes_{k_1}U$ to $k_1J$ is a direct sum of $[k_2:k_1]$ copies of $U$. Hence the terms of $X_1$ are direct summands of direct sums of modules $k_1[(G\times H)/\DD R]$ with $R\le P$, and there are such homotopy equivalences and isomorphisms over $k_1$ for $[k_2:k_1]$ copies of each complex. By the Krull--Schmidt theorem in the homotopy categories of bounded complexes, and for the isomorphisms in the category of bounded complexes, they exist for one copy as well.

\proofstep{The complex $X_1$ lifts to a complex $Y$ as in \textup{(ii)}.}
By~\eqref{eq:permlift} we can apply Lemma~\ref{lem:lift} with $\Lambda=\OO_1$ to the $p$-permutation modules for $G\times H$, $G\times G$ and $H\times H$. By Step~1 tensoring on the left with $X_1$ gives an equivalence from the homotopy category of bounded complexes of $(k_1Hc_0,k_1Hc_0)$-bimodules to that of bounded complexes of $(k_1Gb_0,k_1Hc_0)$-bimodules. It takes $k_1Hc_0$ to $X_1$. Hence $\Hom_{\Kh}(X_1,X_1[n])=0$ for $n\ne0$. The terms of $X_1$ are the reductions of direct summands of finite direct sums of the modules $\OO_1[(G\times H)/\DD R]$ with $R\le P$ by Step~1 and Lemma~\ref{lem:lift}(i). Hence by Lemma~\ref{lem:lift}(ii) there is a complex $Y$ with these direct summands as terms and with $k_1\otimes_{\OO_1}Y\iso X_1$. It follows that $k\otimes_{\OO_1}Y\iso k\otimes_{k_1}X_1\iso\bigoplus_{0\le l<r}\via{\varphi^l}{X}$. The idempotents $\ob$ and $\oc$ act as the identity on $Y$ by Nakayama's lemma.

Let $\gamma$ be as in~\textup{(ii)(b)} with $\gamma(\ob)=\ob$. The twist by $\gamma$ maps permutation modules to permutation modules. Hence the terms of $\via{\gamma}{Y}$ are $p$-permutation modules, and the reduction of $\via{\gamma}{Y}$ is $\via{\bar{\gamma}}{X_1}$ with $\bar{\gamma}$ as in Step~1. By Lemma~\ref{lem:lift}(iii) the isomorphism $X_1\iso\via{\bar{\gamma}}{X_1}$ of Step~1 lifts to an isomorphism $Y\iso\via{\gamma}{Y}$.

Let $(V,U)$ be either $(Y\otimes_{\OO_1 H}Y\dual,\OO_1 G\ob)$ or $(Y\dual\otimes_{\OO_1 G}Y,\OO_1 H\oc)$. The terms of $V$ are $p$-permutation modules, since the tensor product over $\OO_1H$ or over $\OO_1G$ of two permutation modules is a permutation module. The module $U$ is a direct summand of the permutation module $\OO_1G$ or $\OO_1H$. The reduction commutes with duals and tensor products. Hence by Step~1 the reductions $\bar{V}$ of $V$ and $\bar{U}$ of $U$ are homotopy equivalent. As $\Hom_{\Kh}(\bar{U},\bar{U}[1])=0$, we have $V\hs U$ by Lemma~\ref{lem:lift}(iii). So $Y$ is a splendid Rickard complex of $(\OO_1G\ob,\OO_1H\oc)$-bimodules.

Let $Y_\OO=\OO\otimes_{\OO_1}Y$. The terms of $Y_\OO$ are direct summands of finite direct sums of the modules in Definition~\ref{def:splendidO}. Since the terms of $Y$ are finitely generated and free over $\OO_1$, we have $\Hom_\OO(Y_\OO,\OO)\iso\OO\otimes_{\OO_1}\Hom_{\OO_1}(Y,\OO_1)$. Hence extension of scalars gives the two homotopy equivalences in Definition~\ref{def:splendidO} for $Y_\OO$. This proves~(ii).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{th:descent}}]
By Proposition~\ref{cor:descentterms}(i) the group $P$ is a defect group of $b$. If~\eqref{eq:strong} holds for $b$, then there is a splendid Rickard complex of $(\OO G\ob,\OO\Norm_G(P)\oc)$-bimodules by Proposition~\ref{cor:descentterms}(ii).
\end{proof}

\subsection{Normal subgroups}

Assume the notation~\eqref{eq:notation}, and let $\cA'$ be a subgroup of $\cA(G,b,P)$ which contains the pairs $(\intr(h),1)$ with $h\in H$, for example $\cA'=\cA(G,b,P)$. Let $\gamma\in\cA'$. By Lemma~\ref{lem:pairs}(i) there is $h\in H$ with $\gamma(e)={}^he$, and $(\intr(h),1)^{-1}\gamma$ is an element of $\cA'$ which fixes $e$. The pair $(\intr(h),1)$ fixes the isomorphism class of every complex of $(A,B)$-bimodules. Hence for every complex $X$ of $(A,B)$-bimodules
\begin{equation}\label{eq:fixe}
\begin{gathered}
\text{if $\via{\gamma}{X}\hs X$ for all $\gamma\in\cA'$ with $\gamma(e)=e$,}\\
\text{then $\via{\gamma}{X}\hs X$ for all $\gamma\in\cA'$.}
\end{gathered}
\end{equation}

Assume again the notation~\eqref{eq:notation}. A normal subgroup $N$ of $G$ is called \emph{$\cA(G,b,P)$-invariant} if $\gamma(N)=N$ for all $\gamma\in\cA(G,b,P)$. Characteristic subgroups of $G$ have this property.

Now let $G$ be a finite group, $b$ an arbitrary block of $kG$ and $N$ a normal subgroup of $G$. A block $a$ of $kN$ is \emph{covered} by $b$ if $ab\ne0$. The blocks of $kN$ covered by $b$ form one $G$-conjugacy class by~\cite[Proposition~6.8.2]{Linck18}. If one of them, say $a$, is $G$-stable, then it is the only one, and $ba=b$.

\begin{lemma}\label{lem:cover}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $G$ be a finite group, $b$ a block of $kG$ with defect group $P$, $N$ a normal subgroup of $G$ and $a$ a $G$-stable block of $kN$ with $ba=b$. Then the following hold.
\begin{enumerate}
\item The group $P\cap N$ is a defect group of $a$.
\item If $G/N$ is a $p$-group, then $a=b$ and $G=NP$.
\end{enumerate}
\end{lemma}
\begin{proof}
By~\cite[Theorem~6.8.9(ii)]{Linck18} the group $P\cap N$ is a defect group of some block of $kN$ covered by $b$. Since $a$ is $G$-stable, this block is $a$. Assertion~(ii) follows from~\cite[Proposition~6.8.11]{Linck18}.
\end{proof}

\begin{proposition}\label{prop:up}
Assume the notation~\eqref{eq:notation}. Let $L$ be a normal subgroup of $G$ with $p\nmid|G:L|$ and $a$ a $G$-stable block of $kL$ with $ba=b$. Then $P$ is a defect group of $a$. If~\eqref{eq:strong} holds for $a$, then there is a splendid Rickard complex $X$ of $(A,B)$-bimodules such that $\via{\gamma}{X}\hs X$ for every monomial automorphism $\gamma$ of $kG$ as in~\eqref{eq:monomial} with $\gamma(P)=P$, $\gamma(b)=b$, $\gamma(L)=L$ and $\mu(L)=1$. In particular, if~\eqref{eq:strong} holds for $a$ and $L$ is $\cA(G,b,P)$-invariant, then~\eqref{eq:strong} holds for $b$.
\end{proposition}
\begin{proof}
We have $P\le L$ since $p\nmid|G:L|$, and $P$ is a defect group of $a$ by Lemma~\ref{lem:cover}(i). Since $a$ is $G$-stable, all $G$-conjugates of $P$ are defect groups of $a$, and hence they are conjugate to $P$ in $L$. Thus $G=LH$. Let $H_L=\Norm_L(P)$, $C_L=\Cent_L(P)$ and $a'=\br_P(a)$, a block of $kH_L$ which is $H$-stable. Suppose now that~\eqref{eq:strong} holds for $a$, and choose a complex $T$ as in~\eqref{eq:strong} for $a$. Let $X_L$ be a complex of $(kLa,kH_La')$-bimodules as in Corollary~\ref{cor:normalised} for $T$, and let $\mathcal{G}$ be the group of the monomial automorphisms $\gamma$ in the statement. If $\gamma\in\mathcal{G}$, then $\gamma(a)=a$, because $a$ is the only block of $kL$ covered by $b$. Since $\mu(L)=1$, the restriction of $\gamma$ to $kL$ is given by a pair in $\cA(L,a,P)$. Hence $\via{\gamma}{X_L}\hs X_L$.

\proofstep{The complex $X_L$ extends to a complex $X^+$ of $p$-permutation modules for $\cJ=(L\times H_L)\DD H$ with $\via{\gamma}{X^+}\hs X^+$ for all $\gamma\in\mathcal{G}$.}
Let $D=L\times H_L$, a normal subgroup of $\cJ$, and $M_0=akLa'$, with $\DD H$ acting by conjugation. Let $\cV$ be the class of $p$-permutation $kD$-modules with all vertices of order less than $|P|$. We denote both quotient functors of Lemma~\ref{lem:extend} for $\cV$ by $\pi$ and apply the lemma to $D\le\cJ$, $X_L$ and $\pi M_0$. As $|\cJ:D|=|H:H_L|=|G:L|$ is prime to $p$, $M_0$ is a summand of the module induced from its restriction to $D$ and hence a $p$-permutation module over $k\cJ$. An element of $D$ fixes the isomorphism class of every complex of $kD$-modules. For $h\in H$ the twist of $X_L$ by the conjugation with $(h,h)$ is its twist by the pair $(\intr(h),1)$ in $\cA(L,a,P)$, since $h$ normalises $L$ and $P$ and fixes $a$. Hence condition (a) holds by Corollary~\ref{cor:normalised}(i).

All vertices over $D$ of $M_0$ and of the terms of $X_L$ are conjugate to subgroups of $\DD P$. The $kD$-module $kL$ is isomorphic to $k[D/\DD H_L]$. Hence every vertex of $M_0$ is conjugate to $\DD R$ for some $p$-subgroup $R$ of $H_L$ with $M_0(\DD R)\ne0$. As $M_0=M_0a'$, this gives $\br_R(a')\ne0$, and $R\le P$ since $P$ is a normal defect group of the block $a'$ of $kH_L$. The terms of $X_L$ belong to $\cP_1(kLa,kH_La')$ by Corollary~\ref{cor:normalised}(ii), and their vertices are conjugate to subgroups of $\DD P$ by Lemma~\ref{lem:vertex}(i). We have $\Norm_D(\DD P)=(C_L\times C_L)\DD H_L$, since the two coordinates of each element of $\Norm_D(\DD P)$ induce the same automorphism of $P$. By Lemma~\ref{lem:maps}(i) the Brauer construction at $\DD P$ induces a fully faithful functor on the quotient of the full subcategory on $M_0$ and the terms of $X_L$ by the maps which factor through objects of $\cV$. By Corollary~\ref{cor:normalised}(iii) it gives $X_L(\DD P)\hs kC_La'=M_0(\DD P)$ over $(C_L\times C_L)\DD H_L$. This proves (b). Under this isomorphism $\End(\pi X_L)$ consists of right multiplications by elements of $\Zent(kC_La')^{H_L}$. Each such element $z$ is central in $kH_La'$ and satisfies $\br_P(z)=z$. Therefore right multiplication on $X_L$ lifts the endomorphism. The ring $\End_{\Kh}(X_L)\iso\Zent(kH_La')$ is local by Lemma~\ref{lem:oneside}, and $\pi X_L\ne0$ since $X_L(\DD P)$ is not contractible. Hence the kernel is nilpotent. This proves (c).

Choose $X^+$ as a summand of $\Ind_D^\cJ X_L$ as in Lemma~\ref{lem:extend}. Its restriction is minimal since it is a summand of a sum of conjugates of $X_L$. Hence $\Res_D X^+\iso X_L$. For $\gamma\in\mathcal{G}$ with $\alpha$, $\sigma$ and $\mu$ as in~\eqref{eq:monomial} the twist on $k[G\times H]$ sends $(g,h)$ to $\mu(g)\mu(h)^{-1}(\alpha(g),\alpha(h))$ and acts on scalars by $\sigma$. The scalar factor is $1$ on $\cJ$, since $gh^{-1}\in L$ for $(g,h)\in\cJ$. Hence the twist on $\cJ$ commutes with induction to $G\times H$, and $m\mapsto\gamma(m)$ gives $\via{\gamma}{M_0}\iso M_0$. Thus $\pi\via{\gamma}{X^+}\iso\pi M_0$, and $\Res_D\via{\gamma}{X^+}\iso\via{\gamma}{X_L}\hs X_L$. By uniqueness in Lemma~\ref{lem:extend} we have $\via{\gamma}{X^+}\hs X^+$.

\proofstep{The terms of $Y=\Ind_{\cJ}^{G\times H}(X^+)$ are $p$-permutation modules and projective on both sides, and $Y\otimes_{kH}Y\dual\hs kGa$.}
For the construction of $Y$ by induction see Marcus~\cite[Theorem~3.4(b)]{Mar96} and Ruhstorfer~\cite[Theorem~1.7(b)]{Ru22}. We give the argument over $k$. Induction preserves $p$-permutation modules. Since $G=LH$ and $\cJ\cap(G\times H_L)=D=\cJ\cap(L\times H)$, Mackey's formula gives
\begin{equation*}
 \Res_{G\times H_L}Y\iso kG\otimes_{kL}X_L,\qquad
 \Res_{L\times H}Y\iso X_L\otimes_{kH_L}kH .
\end{equation*}
Thus $Y=aYa'$ and the terms of $Y$ are projective on both sides. Dualising the second formula and using the first gives
\begin{equation*}
 \Res_{G\times L}(Y\otimes_{kH}Y\dual)\iso kG\otimes_{kL}(X_L\otimes_{kH_L}X_L\dual).
\end{equation*}
Since $X_L\otimes_{kH_L}X_L\dual\hs kLa$, we have $Y\otimes_{kH}Y\dual\hs kGa$ over $G\times L$ and, by taking duals, also over $L\times G$. Let $\xi\colon Y\otimes_{kH}Y\dual\to kGa$ be the evaluation map and $W$ its cone. By a triangle identity the map $\xi\otimes_{kG}Y$ from $Y\otimes_{kH}Y\dual\otimes_{kG}Y$ to $Y$ is split surjective in the homotopy category. Over $L\times H$ these two complexes are homotopy equivalent, since $Y\otimes_{kH}Y\dual\hs kGa$ over $L\times G$. Hence $\xi\otimes_{kG}Y$ is a homotopy equivalence over $L\times H$ by the Krull--Schmidt theorem, and its cone $W\otimes_{kG}Y$ is contractible over $L\times H$. It follows that $W\otimes_{kG}Y\otimes_{kH}Y\dual$ is contractible over $L\times L$. This complex is homotopy equivalent to $W\otimes_{kG}kGa=W$ over $L\times L$, since $Y\otimes_{kH}Y\dual\hs kGa$ over $G\times L$. So $W$ is contractible over $L\times L$, and by~\eqref{eq:average} it is contractible over $G\times G$. Therefore $\xi$ is a homotopy equivalence.

\proofstep{The complex $X=bYc$ has the properties in the proposition.}
By Step~2 we have $bY\otimes_{kH}(bY)\dual\hs kGb$. A $k\cJ$-module with restriction in $\cV$ is a summand of the module induced from that restriction, since $|\cJ:L\times H_L|$ is prime to $p$. Hence induction to $G\times H$ followed by the Brauer construction at $\DD P$ annihilates it. Since $\pi X^+\iso\pi M_0$ and $\Ind_{\cJ}^{G\times H}M_0\iso akGa'$ by multiplication, we obtain $Y(\DD P)\hs(akGa')(\DD P)=kCa'$. As $ca'=\br_P(ba)=c$, we have $X(\DD P)\hs kCc\ne0$, and $X$ is not contractible. Hence $X$ is a splendid Rickard complex of $(A,B)$-bimodules by~\eqref{eq:oneblock} for $bY$. If $\gamma\in\mathcal{G}$, then $\via{\gamma}{Y}\hs Y$ by Step~1, $\gamma(b)=b$ and $\gamma(c)=c$. Hence $\via{\gamma}{X}\hs X$. The last statement follows, since the pairs in $\cA(G,b,P)$ are the monomial automorphisms $\gamma$ of $kG$ with $\mu=1$, $\gamma(P)=P$ and $\gamma(b)=b$.
\end{proof}

\begin{lemma}\label{lem:transfer}
Assume the notation~\eqref{eq:notation}. Let $L$ be a finite group, $\beta$ a block of $kL$ and $T$ a splendid Rickard complex of $(A,kL\beta)$-bimodules. Let $L_0$ be a normal subgroup of $L$, $a$ a block of $kL_0$ covered by $\beta$ and $J$ the stabiliser of $a$ in $L$. Then $u=a\beta$ is a block of $kJ$, and all defect groups of $u$ are defect groups of $\beta$ and isomorphic to $P$. If $p\nmid|J:L_0|$, then they are also defect groups of $a$. Suppose that at least one of the following conditions holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Condition~\eqref{eq:strong} holds for $u$.
\item We have $p\nmid|J:L_0|$, and~\eqref{eq:strong} holds for $a$.
\end{enumerate}
Then for each condition that holds there is a normalised splendid Rickard complex $Y$ of $(A,B)$-bimodules such that $\via{\gamma}{Y}\hs Y$ for every $\gamma=(\alpha_G,\sigma)\in\cA(G,b,P)$ with the following property. There is a monomial automorphism $\delta$ of $kL$ as in~\eqref{eq:monomial} with field automorphism $\sigma$ and character $\mu$, with $\mu=1$ in case~\textup{(a)} and $\mu(L_0)=1$ in case~\textup{(b)}, such that
\begin{equation*}
 \delta(\beta)=\beta,\qquad \delta(L_0)=L_0,\qquad \via{(\gamma,\delta)}{T}\hs T .
\end{equation*}
In particular, if every $\gamma\in\cA(G,b,P)$ with $\gamma(e)=e$ has this property, then~\eqref{eq:strong} holds for $b$.
\end{lemma}
\begin{proof}
By the Fong--Reynolds correspondence~\cite{Fong61,Rey63} in the form of~\cite[Theorem~6.8.3 and Lemma~6.8.4]{Linck18} the block of $kJ$ corresponding to $\beta$ is $u=a\beta$, since multiplication by $a$ is inverse to the relative trace on the corresponding centres. The $(kL\beta,kJu)$-bimodule $kLu$ induces a Morita equivalence between $kL\beta$ and $kJu$. Let $P'$ be a defect group of $u$. Then $P'$ is also a defect group of $\beta$. Since $kLu$ is a direct summand of the permutation $k[L\times J]$-module $kL$, the complex $Tu\iso T\otimes_{kL}kLu$ is a splendid Rickard complex of $(A,kJu)$-bimodules by Lemma~\ref{lem:bimodules}(iii). By Lemma~\ref{lem:localpair} for $Tu$ and $(P,e)$ there is an injection $\theta\colon P\to J$ with $\br_{\theta(P)}(u)\ne0$. Thus $\theta(P)$ lies in a conjugate of $P'$. Applying Lemma~\ref{lem:localpair} to $(Tu)\dual$ and a maximal $u$-Brauer pair gives $|P'|\le |P|$. Hence $P'\iso P$. The block $a$ is $J$-stable, and $ua=u$. If $p\nmid|J:L_0|$, then $P'\le L_0$, and $P'$ is a defect group of $a$ by Lemma~\ref{lem:cover}(i) for $J$, $u$ and $L_0$.

Let $H'=\Norm_J(P')$ and $u'=\br_{P'}(u)$. In case (a) take a splendid Rickard complex $X'$ of $(kJu,kH'u')$-bimodules as in~\eqref{eq:strong} for $u$. In case (b) take $X'$ as in Proposition~\ref{prop:up} for $J$, $L_0$, $u$ and $a$. By Lemma~\ref{lem:bimodules}(iii) $X=Tu\otimes_{kJ}X'$ is a splendid Rickard complex of $(A,kH'u')$-bimodules. Since $P'$ is a normal abelian defect group of $u'$, by Lemma~\ref{lem:top} applied to $X$ there is a normalised splendid Rickard complex $Y$ of $(A,B)$-bimodules.

Let $\gamma$ and $\delta$ be as in the lemma. For $l\in L$ the monomial automorphism $\delta'=(\intr(l),1)\delta$ has the same $\sigma$ and $\mu$ as $\delta$. We have $\delta'(\beta)=\beta$, since $\beta$ is central in $kL$, and $\delta'(L_0)=L_0$, since $L_0$ is normal in $L$. The map $\via{(\gamma,\delta)}{x}\mapsto\via{(\gamma,\delta')}{x}\,l$ is an isomorphism from $\via{(\gamma,\delta)}{T}$ to $\via{(\gamma,\delta')}{T}$. Hence we may replace $\delta$ by $\delta'$. The block $\delta(a)$ of $kL_0$ is covered by $\beta$, since $\delta(a)\beta=\delta(a\beta)\ne0$. So it is conjugate to $a$ in $L$, and we may assume that $\delta(a)=a$. Then $\delta(J)=J$ and $\delta(u)=u$. By the identity for the Brauer maps following~\eqref{eq:monomial}, $\delta(P')$ is a defect group of $u$, and so it is conjugate to $P'$ in $J$. The conjugations by elements of $J$ fix $a$. Hence we may also assume that $\delta(P')=P'$.

Now $\delta$ stabilises $H'$ and fixes $u'$. We use the same letter to denote its restrictions to $kJ$ and $kH'$. In case (a) the automorphism $\delta$ of $kJ$ is given by a pair in $\cA(J,u,P')$, since $\mu=1$. In case (b) it is one of the monomial automorphisms in Proposition~\ref{prop:up}, since $\mu(L_0)=1$. Hence $\via{\delta}{X'}\hs X'$ by the choice of $X'$. Since $\delta(u)=u$, we have $\via{(\gamma,\delta)}{(Tu)}\iso(\via{(\gamma,\delta)}{T})u\hs Tu$. Thus by~\eqref{eq:twistdef}
\begin{equation*}
 \via{(\gamma,\delta)}{X}\iso\via{(\gamma,\delta)}{(Tu)}\otimes_{kJ}\via{\delta}{X'}\hs X .
\end{equation*}
Hence $\via{\gamma}{Y}\hs Y$ by Lemma~\ref{lem:top}(i). The assertion on~\eqref{eq:strong} follows from~\eqref{eq:fixe}.
\end{proof}

If $L_0=L$ in Lemma~\ref{lem:transfer}, then $J=L$ and $a=u=\beta$. In this case the conditions (a) and (b) are the same.

\begin{proposition}\label{prop:fong}
Assume the notation~\eqref{eq:notation}. Let $N$ be an $\cA(G,b,P)$-invariant normal subgroup of $G$, $a$ a block of $kN$ covered by $b$ and $L$ the stabiliser of $a$ in $G$. Then $u=ab$ is a block of $kL$, and the defect groups of $u$ are conjugate to $P$ in $G$. If~\eqref{eq:strong} holds for $u$, then it holds for $b$. If $p\nmid|L:N|$, then the defect groups of $u$ are defect groups of $a$, and~\eqref{eq:strong} holds for $b$ if it holds for $a$.
\end{proposition}
\begin{proof}
We use Lemma~\ref{lem:transfer} with $G$, $b$ and $N$ in place of $L$, $\beta$ and $L_0$ and with $T=kGb$. The group $J$ of the lemma is then the group $L$ of the proposition. The bimodule $kGb$ is a direct summand of the permutation $k[G\times G]$-module $kG$, and so it is a splendid Rickard complex of $(A,A)$-bimodules. By the lemma $u$ is a block of $kL$, and the defect groups of $u$ are defect groups of $b$. Hence they are conjugate to $P$ in $G$. If $p\nmid|L:N|$, then they are also defect groups of $a$. Let $\gamma\in\cA(G,b,P)$. Then $\gamma(b)=b$ and $\gamma(N)=N$, and $\via{(\gamma,\gamma)}{x}\mapsto\gamma(x)$ is an isomorphism from $\via{(\gamma,\gamma)}{(kGb)}$ to $kGb$. Thus $\gamma$ has the property in the lemma with $\delta=\gamma$ and $\mu=1$ in both cases. This proves the two assertions on~\eqref{eq:strong}.
\end{proof}

\subsection{Central subgroups}

\begin{theorem}\label{lem:centrallift}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$ and $G$ a finite group. Let $N=Z\times M$ be a central subgroup of $G$ with $Z$ a $p$-group and $p\nmid|M|$, let $\hat{G}=G/N$ and let $x\mapsto\hat{x}$ be the quotient map $kG\to k\hat{G}$. Then $b\mapsto\hat{b}$ is a bijection from the set of the blocks $b$ of $kG$ with $mb=b$ for all $m\in M$ to the set of the blocks of $k\hat{G}$, and $\hat{b}=0$ for all other blocks $b$ of $kG$. Let $b$ be a block of $kG$ with $\hat{b}\ne0$, let $P$ be a defect group of $b$ and let $\hat{P}=PN/N$. Then $Z\le P$ and $\hat{P}\iso P/Z$. Moreover $\hat{P}$ is a defect group of $\hat{b}$, and the quotient map induces an isomorphism
\begin{equation*}
 kGb\otimes_{kZ}k\iso k\hat{G}\hat{b}.
\end{equation*}
Suppose that $P$ is abelian, and assume the notation~\eqref{eq:notation}. Then the following hold.
\begin{enumerate}
\item If~\eqref{eq:strong} holds for $\hat{b}$, then there is a normalised splendid Rickard complex $X\in\Kb(\cP_Z(A,B))$ with $\via{\gamma}{X}\hs X$ for all $\gamma\in\cA(G,b,P)$ with $\gamma(N)=N$. If in addition $N$ is $\cA(G,b,P)$-invariant, then~\eqref{eq:strong} holds for $b$.
\item If~\eqref{eq:strong} holds for $b$, and if every $\alpha\in\Aut(\hat{G})$ which occurs in a pair of $\cA(\hat{G},\hat{b},\hat{P})$ is induced by an automorphism of $G$ which stabilises $N$, then~\eqref{eq:strong} holds for $\hat{b}$.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $\varepsilon=|M|^{-1}\sum_{m\in M}m$. The projection to $k[G/M]$ maps $kG\varepsilon$ isomorphically onto this algebra and $kG(1-\varepsilon)$ to $0$. For a block $b$ of $kG$ the element $b\varepsilon$ is $b$ or $0$, and it is $b$ if and only if $mb=b$ for all $m\in M$. Hence the assertions on blocks and block algebras follow from Lemma~\ref{lem:quotient}(ii) for $G/M$ and its central subgroup $N/M$ and from the isomorphism $kG\varepsilon\otimes_{kZ}k\iso k\hat{G}$ induced by the quotient map $kG\to k\hat{G}$. The kernel of $kG\varepsilon\to k\hat{G}$ is generated by $\rad(kZ)$. Hence it is nilpotent and contains no nonzero idempotent.

Let $D$ be a Sylow $p$-subgroup of the inverse image of a $p$-subgroup of $\hat{G}$. Then $Z\le D$ and the inverse image is $D\times M$ since $M$ is central and has index a power of $p$ in it. Thus $D$ is the only Sylow $p$-subgroup of the inverse image. For every subgroup $R$ of $G$ let $\hat{R}=RN/N$. Then $D\mapsto\hat{D}$ is an isomorphism of partially ordered sets from the set of the $p$-subgroups of $G$ which contain $Z$ onto the set of the $p$-subgroups of $\hat{G}$. For every $p$-subgroup $D$ of $G$ which contains $Z$ we have
\begin{equation}\label{eq:hatbrauer}
 \br_{\hat{D}}(\hat{x})=\widehat{\br_D(x)}\qquad(x\in(kG)^D).
\end{equation}
The quotient map $kG\to k[G/M]$ commutes with the Brauer maps at $D$ and at $DM/M$. Indeed, let $g\in G$ be an element whose image in $G/M$ centralises $DM/M$. Then $[g,D]\le M$. Hence $g$ normalises $DM$ and its only Sylow $p$-subgroup $D$, and $[g,D]\le D\cap M=1$. So $\Cent_G(D)$ is the inverse image of $\Cent_{G/M}(DM/M)$ in $G$. The formula now follows from Lemma~\ref{lem:quotient}(i) for $G/M$ and its central subgroup $N/M$.

Let $b$ be a block of $kG$ with $\hat{b}\ne0$. Then $b=b\varepsilon$. Hence $\br_D(b)$ is an idempotent in $kG\varepsilon$ since $\br_D(\varepsilon)=\varepsilon$. By~\eqref{eq:hatbrauer} its image in $k\hat{G}$ is $\br_{\hat{D}}(\hat{b})$. The kernel of $kG\varepsilon\to k\hat{G}$ contains no nonzero idempotent. Hence $\br_D(b)\ne0$ if and only if $\br_{\hat{D}}(\hat{b})\ne0$. By Lemma~\ref{lem:quotient}(ii) for $G$ and $Z$ we have $Z\le P$. As $D\mapsto\hat{D}$ is an isomorphism of partially ordered sets, $\hat{P}$ is a defect group of $\hat{b}$, and $\hat{P}\iso P/(P\cap N)=P/Z$.

Suppose that $P$ is abelian. Since $P$ is the unique Sylow $p$-subgroup of $PN$, we have $\hat{H}=H/N=\Norm_{\hat{G}}(\hat{P})$. By~\eqref{eq:hatbrauer} the image $\hat{c}$ of $c=\br_P(b)$ is $\br_{\hat{P}}(\hat{b})$, the Brauer correspondent of $\hat{b}$. We have $c\varepsilon=c$, since $b\varepsilon=b$ and $\br_P(\varepsilon)=\varepsilon$. Hence the same algebra isomorphism for $H$ and $c$ gives
\begin{equation*}
 \hat{A}=k\hat{G}\hat{b}\iso A\otimes_{kZ}k,\qquad
 \hat{B}=k\hat{H}\hat{c}\iso B\otimes_{kZ}k.
\end{equation*}
By these isomorphisms we regard $\hat{A}$ and $\hat{B}$ as the algebras $\bar{A}$ and $\bar{B}$ in~\eqref{eq:centralbar}. Then the reduction of a bimodule in $\cP_Z(A,B)$ is an $(\hat{A},\hat{B})$-bimodule.

(i) Suppose that~\eqref{eq:strong} holds for $\hat{b}$. Choose a complex $\hat{T}$ as in~\eqref{eq:strong} for $\hat{b}$. We will check the condition on the terms in Corollary~\ref{cor:liftZ} for the complex obtained from $\hat{T}$ by Corollary~\ref{cor:normalised}. Let $i$ be a source idempotent for $(P,e)$ in $G$. By Lemma~\ref{lem:source}(i) for $U=P$ the idempotent $j=\br_P(i)$ is primitive in $kCe$ and hence in $kC$. Since $P$ is normal in $H$, the idempotent $j$ remains primitive in $(kH)^P$ by~\cite[Theorem~6.2.6(iv)]{Linck18}. As $ec=e$, we have $jc=j$ and $\br_P(j)e=j\ne0$. Thus $j$ is a source idempotent for $(P,e)$ in $H$. Since $c\varepsilon=c$, we have $j\in kG\varepsilon$. The kernel of $kG\varepsilon\to k\hat{G}$ contains no nonzero idempotent. By~\eqref{eq:hatbrauer} we therefore have
\begin{equation*}
 \br_{\hat{P}}(\hat{\imath})=\hat{\jmath}=\br_{\hat{P}}(\hat{\jmath})\ne0.
\end{equation*}
Choose a block $e'$ of $k\Cent_{\hat{G}}(\hat{P})$ with $e'\hat{\jmath}\ne0$. Then $e'\hat{c}=e'$ since $\hat{\jmath}\hat{c}=\hat{\jmath}$. Hence a primitive decomposition of $\hat{\imath}$ in $\hat{A}^{\hat{P}}$ contains a source idempotent $i'$ for $(\hat{P},e')$ in $\hat{G}$, and a primitive decomposition of $\hat{\jmath}$ in $\hat{B}^{\hat{P}}$ contains a source idempotent $j'$ for $(\hat{P},e')$ in $\hat{H}$. The bimodules $\hat{A}i'$ and $j'\hat{B}$ are direct summands of $\hat{A}\hat{\imath}$ and of $\hat{\jmath}\hat{B}$.

Take $\hat{X}$ as in Corollary~\ref{cor:normalised} for $\hat{T}$ and $(\hat{P},e')$. Its terms belong to $\cP_1(\hat{A},\hat{B})$ by part~(ii) of the corollary. By Lemma~\ref{lem:vertex}(i) for $i'$ and $j'$, they are therefore summands of sums of
\begin{equation*}
 \hat{A}\hat{\imath}\otimes_{k\hat{R}}\hat{\jmath}\hat{B}
 \iso(Ai\otimes_{kR}jB)\otimes_{kZ}k,\qquad Z\le R\le P,
\end{equation*}
since every subgroup of $\hat{P}$ is of the form $\hat{R}$. The isomorphism follows since the two actions of $Z$ agree on $Ai\otimes_{kR}jB$ and $R/Z\iso\hat{R}$. Thus the terms of $\hat{X}$ belong to $\bar{\cP}$ in Corollary~\ref{cor:liftZ} by Lemma~\ref{lem:generators}(i).

Let $\cA'$ be the stabiliser of $N$ in $\cA(G,b,P)$. It contains the pairs $(\intr(h),1)$ with $h\in H$. As $Z$ is characteristic in $N$, each element of $\cA'$ stabilises $Z$ and induces a pair in $\cA(\hat{G},\hat{b},\hat{P})$ fixing the isomorphism class of $\hat{X}$ in the homotopy category. By Corollary~\ref{cor:liftZ} there is a splendid Rickard complex $X_1\in\Kb(\cP_Z(A,B))$ with $X_1\otimes_{kZ}k\hs\hat{X}$. Its isomorphism class in the homotopy category is fixed by the stabiliser of $e$ in $\cA'$, hence by $\cA'$ by~\eqref{eq:fixe}. Apply Corollary~\ref{cor:normalised} to $T=X_1$. Since $\DD Z$ acts trivially on $X_1$, the complex $X$ belongs to $\Kb(\cP_Z(A,B))$ by part~(ii). By part~(i) we have $\via{\gamma}{X}\hs X$ for all $\gamma\in\cA'$. If $N$ is $\cA(G,b,P)$-invariant, then $\cA'=\cA(G,b,P)$, and~\eqref{eq:strong} holds for $b$.

(ii) Choose a complex $T$ as in~\eqref{eq:strong} for $b$, and let $X$ be as in Corollary~\ref{cor:normalised} for $T$. Its terms belong to $\cP_1(A,B)$. Since $Z$ is central in $G$, we have $A_Z=A$, $B_Z=B$ and $X_Z=X(\DD Z)$. Thus $X_Z$ belongs to $\Kb(\cP_Z(A,B))$ and satisfies~\eqref{eq:rickard} by Lemma~\ref{lem:local}. Its reduction $\hat{X}=X_Z\otimes_{kZ}k$ satisfies both identities for $\hat{A}$ and $\hat{B}$, since reduction commutes with tensor products and duals. By Lemma~\ref{lem:vertex}(i) the terms of $X_Z$ are summands of sums of the bimodules $Ai\otimes_{kR}jB$ with $Z\le R\le P$, where $i$ and $j$ are source idempotents for $(P,e)$ in $G$ and in $H$. As in the proof of~(i), the reduction of $Ai\otimes_{kR}jB$ is $\hat{A}\hat{\imath}\otimes_{k\hat{R}}\hat{\jmath}\hat{B}$. Hence the terms of $\hat{X}$ are summands of sums of $k\hat{G}\otimes_{k\hat{R}}k\hat{H}\iso k[(\hat{G}\times\hat{H})/\DD\hat{R}]$ with $Z\le R\le P$. These permutation modules are free over $k\hat{G}$ and over $k\hat{H}$. Thus $\hat{X}$ is a splendid Rickard complex.

Let $(\hat{\alpha},\sigma)\in\cA(\hat{G},\hat{b},\hat{P})$. By hypothesis there is an automorphism $\alpha$ of $G$ which stabilises $N$ and induces $\hat{\alpha}$. Let $\gamma=(\alpha,\sigma)$. Then $\gamma(b)$ is a block of $kG$ with image $\hat{b}$. As $b$ is the only block of $kG$ with this image, we have $\gamma(b)=b$. Moreover $\alpha(PN)=PN$, since $PN$ is the inverse image of $\hat{P}$, and $\alpha(P)=P$, since $P$ is the only Sylow $p$-subgroup of $PN$. Hence $\gamma\in\cA(G,b,P)$, and $\via{\gamma}{X}\hs X$ by Corollary~\ref{cor:normalised}(i). As $Z$ is characteristic in $N$, we have $\alpha(Z)=Z$. Therefore the Brauer construction at $\DD Z$ and the reduction commute with this twist. Thus $\via{(\hat{\alpha},\sigma)}{\hat{X}}\hs\hat{X}$. This proves~\eqref{eq:strong} for $\hat{b}$.
\end{proof}

A \emph{component} of a finite group is a subnormal quasisimple subgroup. Distinct components of a finite group commute by~\cite[(31.5)]{Asch00}.

\begin{lemma}\label{lem:centralproduct}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $G$ be a finite group which is the central product of quasisimple normal subgroups $S_1,\dots,S_m$, and suppose that $p\nmid|\Zent(G)|$. Let $b$ be a block of $kG$ with defect group $P$. Then for each $l$ exactly one block $b_l$ of $kS_l$ is covered by $b$, and the following hold.
\begin{enumerate}
\item The group $P$ is the direct product of the groups $P\cap S_1,\dots,P\cap S_m$, and $P\cap S_l$ is a defect group of $b_l$ for each $l$.
\item Suppose that $P$ is abelian. If~\eqref{eq:strong} holds for $b_1,\dots,b_m$, then it holds for $b$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $G=S_l\Cent_G(S_l)$, each block of $kS_l$ is $G$-stable. Hence $b$ covers exactly one such block $b_l$. By Lemma~\ref{lem:cover}(i) the group $P_l=P\cap S_l$ is a defect group of $b_l$.

(i) Let $\tilde{G}=\prod_l S_l$ and $\tilde{b}=\bigotimes_l b_l$. This is a block, since its algebra has centre $\bigotimes_l\Zent(kS_lb_l)$, a tensor product of local algebras with residue field $k$ and hence local. For $D\le\tilde{G}$ a $p$-subgroup with projections $D_l$ we have $\br_D(\tilde{b})=\bigotimes_l\br_{D_l}(b_l)$ since $\Cent_{\tilde{G}}(D)=\prod_l\Cent_{S_l}(D_l)$. Thus $\tilde{P}=\prod_l P_l$ is a defect group of $\tilde{b}$.

The kernel $N$ of multiplication $\tilde{G}\to G$ is contained in $\prod_l\Zent(S_l)$ since an equation $s_1\cdots s_m=1$ with $s_l\in S_l$ shows that each $s_l$ is a product of elements of the other factors. As $\Zent(S_l)\le\Zent(G)$, the group $N$ has order prime to $p$. The image of $\tilde{b}$ in $kG$ is $b_1\cdots b_m$. It is not $0$, since $b_1\cdots b_mb=b$. By Theorem~\ref{lem:centrallift} it is therefore a block of $kG$, and this block is $b$. Hence $\tilde{P}$ maps isomorphically onto a defect group contained in $P$, necessarily $P$ itself.

(ii) The groups $S_l$ are the components of $G$, since any other component would commute with all of them and hence be contained in $\Zent(G)$. Thus every automorphism $\alpha$ of $G$ permutes the groups $S_l$. The restrictions of $\alpha$ to these groups define an automorphism of $\tilde{G}$ which stabilises $N$ and induces $\alpha$. By Theorem~\ref{lem:centrallift}(ii) for $\tilde{G}$, $\tilde{b}$ and $N$ the condition~\eqref{eq:strong} holds for $b$ if it holds for $\tilde{b}$. Therefore we may assume that $G=\tilde{G}$ and $b=\tilde{b}$. Then $H=\Norm_G(P)=\prod_l\Norm_{S_l}(P_l)$ and $c=\br_P(b)=\bigotimes_l\br_{P_l}(b_l)$.

For $\gamma\in\cA(G,b,P)$ and $1\le l\le m$ let $\gamma(l)$ be the index with $\gamma(S_l)=S_{\gamma(l)}$. Then $\gamma(b_l)=b_{\gamma(l)}$, since $b$ covers exactly one block of $kS_{\gamma(l)}$, and $\gamma(P_l)=P_{\gamma(l)}$, since $P_l=P\cap S_l$. Let $\gamma_l$ be the restriction of $\gamma$ to a ring isomorphism from $kS_l$ onto $kS_{\gamma(l)}$. If $\gamma(l)=l$, then $\gamma_l$ is given by a pair in $\cA(S_l,b_l,P_l)$.

We choose representatives of the orbits of $\cA(G,b,P)$ on $\{1,\dots,m\}$. For each representative $l$ let $X_l$ be a complex as in~\eqref{eq:strong} for $b_l$. For every index $l'$ in the orbit of $l$ we choose $\delta\in\cA(G,b,P)$ with $\delta(l)=l'$, where $\delta=1$ if $l'=l$, and let $X_{l'}=\via{\delta_l}{X_l}$ be the twist of $X_l$ by $\delta_l$ and its restriction to $k\Norm_{S_l}(P_l)$. Now let $\gamma\in\cA(G,b,P)$, and let $\delta'$ be the element chosen for the index $\gamma(l')$. Then $\delta'^{-1}\gamma\delta$ fixes $l$, and its restriction to $kS_l$ fixes the isomorphism class of $X_l$ in the homotopy category. Hence $\via{\gamma_{l'}}{X_{l'}}\hs X_{\gamma(l')}$.

Let $X=X_1\otimes_k\dots\otimes_kX_m$. Tensoring~\eqref{eq:rickard} for the factors shows that $X$ is a Rickard complex of $(kGb,kHc)$-bimodules. It is splendid, since a tensor product over $k$ of permutation modules for the groups $S_l\times\Norm_{S_l}(P_l)$ is a permutation module for $G\times H$. The permutation of the tensor factors with the usual signs is an isomorphism from $\via{\gamma}{X}$ onto the tensor product of the complexes $\via{\gamma_l}{X_l}$ in the order of the indices $\gamma(l)$. As $\via{\gamma_l}{X_l}\hs X_{\gamma(l)}$ for all $l$, we obtain $\via{\gamma}{X}\hs X$. Therefore~\eqref{eq:strong} holds for $b$.
\end{proof}

\section{Normal subgroups with blocks of defect zero}

Let $G$ be a finite group and $b$ a block of $kG$ with an abelian defect group $P$. Let $N$ be an $\cA(G,b,P)$-invariant normal subgroup of $G$, and suppose that $b$ covers a $G$-stable block of $kN$ with trivial defect group. By Theorem~\ref{prop:zero} the condition~\eqref{eq:strong} holds for $b$ if it holds for a certain block of a finite group $L$ such that $L/\Zent(L)$ is isomorphic to a quotient of $G/(\Zent(G)N)$. In Theorem~\ref{th:resolve} we construct a splendid Rickard complex from a Morita equivalence with an endo-permutation source. For the construction without automorphisms when the resolution is stable under fusion see Linckelmann~\cite[Theorem~1.3]{Linck98} and~\cite[Theorem~9.11.5(i)]{Linck18}.

\subsection{Morita equivalences with an endo-permutation source}\label{sec:resolve}

Let $P$ be a finite $p$-group. A $kP$-module $V$ is an \emph{endo-permutation module} if $\End_k(V)$ is a permutation $kP$-module for the action of $P$ by conjugation. Let $\alpha\in\Aut(P)$ and $\sigma\in\langle\Frob\rangle$. The pair $(\alpha,\sigma)$ acts on $kP$ as in Section~\ref{sec:results}, and we denote by $\via{(\alpha,\sigma)}{X}$ the twist of a complex $X$ of $kP$-modules by this automorphism of $kP$.

Suppose that $P$ is abelian, and let $V$ be an indecomposable endo-permutation $kP$-module with vertex $P$. An \emph{endosplit $p$-permutation resolution} of $V$~\cite[Definition~7.11.1]{Linck18} is a bounded complex $Y$ of permutation $kP$-modules whose cohomology is concentrated in degree $0$ and isomorphic to $V$, such that $Y\dual\otimes_kY\hs V\dual\otimes_kV$ for the diagonal action of $P$. By a theorem of Rickard~\cite[Theorem~7.2]{Rickard96} in the form of~\cite[Theorem~7.11.9(i)]{Linck18} there is such a resolution $Y$ with $\via{(\alpha',1)}{Y}\hs Y$ for all $\alpha'\in\Aut(P)$ with $\via{(\alpha',1)}{V}\iso V$. The proof uses Dade's classification of these modules~\cite[Theorem~12.5]{Dade78}. Let $Y$ be such a resolution.

If $\via{(\alpha,\sigma)}{V}\iso V$, then
\begin{equation}\label{eq:mtwist}
 Y\dual\otimes_k\via{(\alpha,\sigma)}{Y}\hs V\dual\otimes_k\via{(\alpha,\sigma)}{V}
\end{equation}
for the diagonal action of $P$. Indeed $V$ is defined over $\FF_p$ by~\cite[Remark~7.8.5]{Linck18}. Hence $\via{(1,\sigma)}{V}\iso V$, and the hypothesis gives $\via{(\alpha,1)}{V}\iso V$. By the choice of $Y$ we have $\via{(\alpha,1)}{Y}\hs Y$ and thus $\via{(\alpha,\sigma)}{Y}\hs\via{(1,\sigma)}{Y}$. Let $R\le P$. By~\eqref{eq:brauerrules} the complex $Y(R)\dual\otimes_kY(R)\iso(Y\dual\otimes_kY)(R)$ is homotopy equivalent to the module $(V\dual\otimes_kV)(R)$ in degree $0$. Hence $Y(R)$ has cohomology in at most one degree by K\"unneth's formula. Twisting by $(1,\sigma)$ commutes with the Brauer construction. Thus $Y(R)$ and $\via{(1,\sigma)}{Y}(R)$ have nonzero cohomology in the same degrees. By~\eqref{eq:brauerrules} and K\"unneth's formula the cohomology of $(Y\dual\otimes_k\via{(1,\sigma)}{Y})(R)$ vanishes outside degree $0$. By Lemma~\ref{lem:split} the left side of~\eqref{eq:mtwist} is homotopy equivalent to its cohomology in degree $0$, and this is the right side by K\"unneth's formula.

Let $\psi\colon P\to P'$ be an isomorphism of groups, $V$ a left $kP$-module or a complex of such modules and $N$ a left $kP'$-module, possibly with a commuting right action of an algebra. We write $V\otimes_\psi N$ for $V\otimes_kN$ with the left action of $u\in P$ given by $u\otimes\psi(u)$. Any such right action on $N$ induces a right action on $V\otimes_\psi N$ through the second factor.

\begin{lemma}\label{lem:endosource}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $F$ be a finite group, $J$ a subgroup of $F$ and $W$ a $kJ$-module such that $\End_k(W)$ is a $p$-permutation $kJ$-module for the action of $J$ by conjugation. For a $p$-subgroup $D$ of $F$ let $V$ be an indecomposable direct summand of $\Res_D^F\Ind_J^F(W)$ with vertex $D$. Then $V$ is an endo-permutation $kD$-module.
\end{lemma}
\begin{proof}
By Mackey's formula $\Res_D^F\Ind_J^F(W)$ is the direct sum of the modules $\Ind_{D\cap{}^xJ}^D(W_x)$, where $x$ runs through representatives of the double cosets $DxJ$ in $F$. The module $W_x$ is the restriction to $D\cap{}^xJ$ of the conjugate ${}^xW$ of $W$. By the Krull--Schmidt theorem $V$ is a direct summand of one of these modules. As $V$ has vertex $D$, we have $D\le{}^xJ$ for this $x$, and $V$ is a direct summand of $W_x$. Hence $\End_k(V)$ is a direct summand of the $p$-permutation $kD$-module $\End_k(W_x)$. As $D$ is a $p$-group, $\End_k(V)$ is a permutation $kD$-module.
\end{proof}

\begin{theorem}\label{th:resolve}
Assume the notation~\eqref{eq:notation}, and let $i$ be a source idempotent for $(P,e)$ in $G$. Let $L$ be a finite group, $\beta$ a block of $kL$ with defect group $P'$ and $B'=kL\beta$. Let $M$ be an $(A,B')$-bimodule which, as a $k[G\times L]$-module, has an endo-permutation module as a source. Suppose that $M\otimes_{B'}M\dual\iso A$ and $M\dual\otimes_AM\iso B'$. Let $e'$ be a block of $k\Cent_L(P')$ with $e'\br_{P'}(\beta)=e'$ and $j'$ a primitive idempotent of $B'^{P'}$ with $\br_{P'}(j')e'\ne0$. Then $P'\iso P$. In particular $P'$ is abelian, and $j'$ is a source idempotent for $(P',e')$ in $L$. Moreover the following hold.
\begin{enumerate}
\item There are an isomorphism $\psi\colon P\to P'$ and an indecomposable endo-permutation $kP$-module $V$ with vertex $P$ such that the $(kP,B')$-bimodule $iM$ is a direct summand of $V\otimes_\psi j'B'$. The symbol $V\otimes_\psi j'B'$ denotes $V\otimes_k j'B'$ with $u\in P$ acting by $u\otimes\psi(u)$ and $B'$ acting on the second factor from the right. Up to isomorphism the module $V$ is unique and does not depend on the choice of $\psi$.
\item Let $\psi$ and $V$ be as in~\textup{(i)}. Let $Y$ be an endosplit $p$-permutation resolution of $V$ such that $\via{(\alpha,1)}{Y}\hs Y$ for all $\alpha\in\Aut(P)$ with $\via{(\alpha,1)}{V}\iso V$, and let $T_0=Ai\otimes_{kP}(Y\otimes_\psi j'B')$. Then in the homotopy category $T_0$ has a direct summand represented by a minimal complex $T$ with cohomology $M$ concentrated in degree $0$. The complex $T$ is unique up to isomorphism and is a splendid Rickard complex of $(A,B')$-bimodules.
\item Let $V$ and $T$ be as in~\textup{(ii)}. Let $\gamma\in\cA(G,b,P)$ and $\gamma'\in\cA(L,\beta,P')$ be pairs as in Section~\ref{sec:results} with the same second component, and let $\tau=(\gamma,\gamma')$. The symbol $\via{\gamma}{V}$ denotes the twist of $V$ by the restriction of $\gamma$ to $kP$. If $\via{\tau}{M}\iso M$, then $\via{\tau}{T}\hs T$. If $\gamma(e)=e$, $\gamma'(e')=e'$ and $\via{\gamma}{V}\iso V$, then
\begin{equation*}
 T\dual\otimes_A\via{\tau}{T}\hs M\dual\otimes_A\via{\tau}{M}.
\end{equation*}
\end{enumerate}
\end{theorem}
\begin{proof}
The functor $M\otimes_{B'}-$ is a Morita equivalence. So $M$ is projective on both sides, and left multiplication gives $A\iso\End_{B'^{\op}}(M)$. The endomorphism ring of the bimodule $M$ is isomorphic to the local algebra $\Zent(A)$. Hence $M$ is indecomposable.

\proofstep{We have $P'\iso P$, and assertion \textup{(i)} holds.}
The endomorphism ring of $iM$ as a $(kP,B')$-bimodule is $(iAi)^P$, which is local since $i$ is primitive in $A^P$. Thus $iM$ is indecomposable. By~\eqref{eq:multiplication} for $j'$, $iM$ is a direct summand of $iMj'\otimes_{kP'}j'B'$. Hence there is an indecomposable summand $N$ of $iMj'$ over $P\times P'$ such that $iM$ is a summand of $N\otimes_{kP'}j'B'$. Let $D$ be a vertex of $N$, and let the $kD$-module $V$ be a source of $N$. By Lemma~\ref{lem:source}(iii) $M$ is a summand of $Ai\otimes_{kP}iM$, hence of
\begin{equation*}
 Ai\otimes_{kP}\Ind_D^{P\times P'}(V)\otimes_{kP'}j'B'
\end{equation*}
and thus of $\Ind_D^{G\times L}(V)$. Since $m\mapsto imj^{\prime}$ commutes with $P\times P^{\prime}$, $V$ is a summand of $\Res_D^{G\times L}(M)$ with vertex $D$. Hence it is an endo-permutation module by Lemma~\ref{lem:endosource} for $F=G\times L$, a vertex $J$ of $M$ and an endo-permutation $kJ$-module $W$ which is a source of $M$. By~\cite[Proposition~7.3.10(i)]{Linck18} the dimension of $V$ is prime to $p$.

As $M$ is projective on both sides, $V$ is projective over the kernels of the projections $D\to P$ and $D\to P'$. So the orders of these kernels divide the dimension of $V$, which is prime to $p$. Hence both projections are injective. Let $R$ be the image of $D$ in $P$. As $M$ is relatively $(R\times L)$-projective, it is a summand of $kG\otimes_{kR}M$. Tensoring over $B'$ with $M\dual$ shows that $A$ is a summand of $kG\otimes_{kR}A$. Thus the vertex $\DD P$ of $A$ lies in a conjugate of $R\times G$, which forces $R=P$. Let $R'$ be the image of $D$ in $P'$. Then $M$ is relatively $(G\times R')$-projective and a direct summand of $M\otimes_{kR'}kL$. Tensoring on the left over $A$ with $M\dual$ makes $B'$ a direct summand of $B'\otimes_{kR'}kL$. As $B'$ has vertex $\DD P'$, we have $R'=P'$. Thus $D=\DD_\psi=\{(u,\psi(u)):u\in P\}$ for an isomorphism $\psi\colon P\to P'$. We regard $V$ as a $kP$-module by the first projection. Since $\Ind_D^{P\times P'}(V)\iso V\otimes_\psi kP'$, this proves the existence in (i).

Let $I'=\Norm_L(P',e')$. Suppose also that $iM$ is a summand of $V_1\otimes_{\psi_1}j'B'$ with $V_1$ and $\psi_1$ as in (i). Then $N$ is a summand of $V_1\otimes_{\psi_1}j'B'j'$. By Lemma~\ref{lem:source}(v) for $L$ this is a sum of modules induced from subgroups of the graphs of the maps $u\mapsto{}^x\psi_1(u)$ for $x\in I'$, with the action on $V_1$ through the first projection. Choose one such induced module with summand $N$. As $P\times P'$ is abelian, the inducing subgroup contains the vertex $D$ of $N$ and thus equals $D$, since the graph has order $|D|$. On restriction to $D$ we get a sum of copies of $V_1$ with $V$ as a summand. Hence $V_1\iso V$.

Let $\gamma$, $\gamma'$ and $\tau$ be as in~(iii). Suppose for the moment that $\gamma(e)=e$ and $\gamma'(e')=e'$. By Lemma~\ref{lem:source}(ii) the idempotents $\gamma(i)$ and $\gamma'(j')$ are conjugate to $i$ and $j'$ by units of $A^P$ and $B'^{P'}$, respectively. Thus on twisting the bimodules in~(i) by $\tau$ we see from~\eqref{eq:twistdef} that $i(\via{\tau}{M})$ is a direct summand of $\via{\gamma}{V}\otimes_{\gamma'\psi\gamma^{-1}}j'B'$. If $\via{\tau}{M}\iso M$, then $\via{\gamma}{V}\iso V$ by the uniqueness in~(i). In particular $\via{(\intr(z),1)}{V}\iso V$ for $z\in I$, since left multiplication by $z$ gives $\via{\tau}{M}\iso M$ for $\gamma=(\intr(z),1)$ and $\gamma'=1$.

\proofstep{Suppose that $\gamma(e)=e$, $\gamma'(e')=e'$ and $\via{\gamma}{V}\iso V$. Then $U_\tau=T_0\dual\otimes_A\via{\tau}{T_0}$ is homotopy equivalent to a bimodule in degree $0$.}
As $A$ and $B'$ are symmetric and $Ai$ is projective over $kP$, we have $(Ai)\dual\iso iA$, $(j'B')\dual\iso B'j'$ and $T_0\dual\iso(Y\otimes_\psi j'B')\dual\otimes_{kP}iA$. Hence by the conjugacy of the idempotents in Step~1
\begin{equation*}
 U_\tau\iso B'j'\otimes_{kP}(Y\dual\otimes_k iAi\otimes_k\via{\gamma}{Y})\otimes_{kP}j'B'
\end{equation*}
with $P$ acting on $B'j'$ by $\psi$ and on $j'B'$ by $\gamma'\psi\gamma^{-1}$. On the middle complex $u\in P$ acts from the left by $y\otimes a\otimes y'\mapsto uy\otimes ua\otimes y'$ and from the right by $y\otimes a\otimes y'\mapsto y\otimes au\otimes u^{-1}y'$ for $y\in Y\dual$, $a\in iAi$ and $y'\in\via{\gamma}{Y}$. By Lemma~\ref{lem:source}(v) the middle complex is a sum of complexes induced from the subgroups $\{(u,{}^zu):u\in R\}$ of $P\times P$ for $R\le P$ and $z\in I$. For $z\in I$ and $R\le P$ the action of $(u,{}^zu)$ with $u\in R$ on $Y\dual\otimes_k\via{\gamma}{Y}$ is given by $u\otimes{}^zu$. Thus the complex on the graph is the restriction to $R$ of $Y\dual\otimes_k\via{(\intr(z^{-1}),1)\gamma}{Y}$ with the diagonal action. It is homotopy equivalent to a module in degree $0$ by~\eqref{eq:mtwist}, since $\via{(\intr(z^{-1}),1)}{V}\iso V$ by Step~1 and $\via{\gamma}{V}\iso V$ by hypothesis. Restriction and induction preserve homotopy equivalences, as does tensoring over $kP$ on the left with $B'j'$ and on the right with $j'B'$. This proves the assertion.

\proofstep{Assertions \textup{(ii)} and \textup{(iii)} hold.}
As $Y$ has permutation modules as terms, the terms of $T_0$ are sums of $Ai\otimes_{kR}j'B'$ with $R\le P$ acting on $j'B'$ by $\psi$. Hence they are $p$-permutation modules and projective on both sides. Since $Ai$ is projective over $kP$, the cohomology of $T_0$ is $M_0=Ai\otimes_{kP}(V\otimes_\psi j'B')$ in degree $0$. It contains $M$ as a summand by Step~1.

The left $A$-module $M_0$ is projective since $V\otimes_\psi j'B'$ is projective over $kP$. Thus over $A$ the complex $T_0$ is a direct sum of its cohomology and a contractible complex. The natural bimodule map $M_0\dual\otimes_A\via{\tau}{M_0}\to H^0(U_\tau)$ on cohomology classes is an isomorphism by this splitting over $A$.

Take $\tau=1$ and write $U=U_1$. By adjunction the map $\End_{\Kh}(T_0)\to\End(M_0)$ induced by cohomology for $(A,B')$-bimodules corresponds to $\Hom_{\Kh}(B',U)\to\Hom(B',H^0(U))$, an isomorphism by Step~2. As idempotents split, $T_0$ has a summand $T$ with cohomology $M$, unique up to homotopy equivalence by the Krull--Schmidt theorem. We take $T$ minimal, with terms direct summands of terms of $T_0$.

For $\tau$ as in Step~2 the complex $T\dual\otimes_A\via{\tau}{T}$ is a direct summand of $U_\tau$ up to homotopy. Hence it is homotopy equivalent to its cohomology $M\dual\otimes_A\via{\tau}{M}$ in degree $0$. For $\tau=1$ we get $T\dual\otimes_AT\hs B'$. Therefore $T$ is a splendid Rickard complex by Lemma~\ref{lem:oneside} applied to $T\dual$.

Finally suppose that $\via{\tau}{M}\iso M$. The twist of a complex of $(A,B')$-bimodules by inner automorphisms of $G$ and $L$ is isomorphic to this complex. Thus by Lemma~\ref{lem:pairs}(i) for $G$ and $L$ we may assume $\gamma(e)=e$ and $\gamma'(e')=e'$. Then $\via{\gamma}{V}\iso V$ by Step~1. So $\tau$ is as in Step~2, and $T\dual\otimes_A\via{\tau}{T}\hs M\dual\otimes_A\via{\tau}{M}\iso M\dual\otimes_AM\iso B'$. As $T$ is a Rickard complex, it follows that $\via{\tau}{T}\hs T\otimes_{B'}T\dual\otimes_A\via{\tau}{T}\hs T$.
\end{proof}

\subsection{Blocks that cover a block of defect zero}

\begin{theorem}\label{prop:zero}
Assume the notation~\eqref{eq:notation}. Let $N$ be an $\cA(G,b,P)$-invariant normal subgroup of $G$, and suppose that $b$ covers a $G$-stable block $a$ of $kN$ with trivial defect group. Then there are a finite group $L$ and a block $\beta$ of $kL$ with the following properties.
\begin{enumerate}
\item The group $L/\Zent(L)$ is isomorphic to a quotient of $G/(\Zent(G)N)$.
\item The defect groups of $\beta$ are isomorphic to $P$.
\item If~\eqref{eq:strong} holds for $\beta$, then~\eqref{eq:strong} holds for $b$.
\end{enumerate}
\end{theorem}
\begin{proof}
\proofstep{There are a finite group $L$ with the property~\textup{(i)}, a block $\beta$ of $kL$ and a vector space $V$ over $k$ such that $kNa\iso\End_k(V)$ and $A\iso\End_k(V)\otimes_kkL\beta$.}
By Lemma~\ref{lem:centraldefect} we have $kNa=\End_k(V)$ for a simple $kNa$-module $V$. Write $\rho(g)=ga$ for $g\in N$. For $\sigma\in\langle\Frob\rangle$ every $\sigma$-semilinear automorphism of $kNa$ is conjugation by a $\sigma$-semilinear bijection of $V$, since the twist of $V$ by this automorphism is a simple $kNa$-module and hence isomorphic to $V$.

Let $G^*$ consist of the pairs $(g,s)\in G\times\GL(V)$ with $sts^{-1}={}^gt$ for all $t\in kNa$ and $(\det s)^{|N|}=1$. This group maps onto $G$, since we can choose $s$ inducing conjugation by $g$ and then multiply $s$ by a scalar to make its determinant $1$. The kernel $\mu$ consists of the pairs $(1,\zeta)$ with $\zeta$ a scalar and $\zeta^{|N|\dim V}=1$. Thus $G^*$ is finite and $\mu$ is central of order prime to $p$. For $g\in N$ we have $\rho(g)^{|N|}=1$. The set $N^*=\{(g,\rho(g)):g\in N\}$ is a normal subgroup of $G^*$ with $N^*\cap\mu=1$. Let $L=G^*/N^*$. We regard $\mu$ as a subgroup of $L$, since the quotient map $G^*\to L$ is injective on $\mu$. Then $L/\mu\iso G/N$. If $(z,s)\in G^*$ and $z\in\Zent(G)$, then $s$ is a scalar and $(z,s)\in\Zent(G^*)$. Hence the isomorphism $L/\mu\iso G/N$ maps $\Zent(L)/\mu$ onto a subgroup which contains $\Zent(G)N/N$, and $L/\Zent(L)$ is isomorphic to a quotient of $G/(\Zent(G)N)$.

Let $\varepsilon=|\mu|^{-1}\sum_{(1,\zeta)\in\mu}\zeta(1,\zeta)$, the block of $k\mu$ with $(1,\zeta)\varepsilon=\zeta^{-1}\varepsilon$ for all $(1,\zeta)\in\mu$. If $(g,s)\in G^*$ has the image $l$ in $L$, then $s\otimes l\varepsilon\in\End_k(V)\otimes_kkL\varepsilon$ depends only on $g$. Indeed, replacing $(g,s)$ by $(g,\zeta s)$ with $(1,\zeta)\in\mu$ multiplies $l\varepsilon$ by $\zeta^{-1}$. Thus $g\mapsto s\otimes l\varepsilon$ defines a homomorphism on $kG$. It maps $g\in N$ to $\rho(g)\otimes\varepsilon$ and $a$ to $1$. The induced homomorphism
\begin{equation*}
 \Theta\colon kGa\to\End_k(V)\otimes_kkL\varepsilon
\end{equation*}
is surjective, since its image contains $\End_k(V)\otimes\varepsilon$ and $s\otimes l\varepsilon$ with $s$ invertible. Both sides have dimension $|G:N|(\dim V)^2$. Hence $\Theta$ is an isomorphism. The centre of $\End_k(V)\otimes_kkL\varepsilon$ is $1\otimes\Zent(kL\varepsilon)$. So $\Theta(b)=1\otimes\beta$ with a block $\beta$ of $kL$ such that $\beta\varepsilon=\beta$. Let $B'=kL\beta$. We regard $A$ as the algebra $\End_k(V)\otimes_kB'$ by means of $\Theta$.

\proofstep{The $(A,B')$-bimodule $M=V\otimes_kB'$ satisfies the hypotheses of Theorem~\textup{\ref{th:resolve}}, and the defect groups of $\beta$ are isomorphic to $P$.}
The algebra $A=\End_k(V)\otimes_kB'$ acts on $M$ from the left, $B'$ acts on $M$ from the right, and $M\otimes_{B'}M\dual\iso A$ and $M\dual\otimes_AM\iso B'$. The map $(g,s)\mapsto(g,l)$, where $l$ is the image of $(g,s)$ in $L$, is an injective homomorphism $G^*\to G\times L$, since $N^*\cap\mu=1$. We regard $G^*$ as a subgroup of $G\times L$ by means of this map. Its index is $|L:\mu|$. The subspace $V\otimes\varepsilon$ of the $k[G\times L]$-module $V\otimes_kkL\varepsilon$ is stable under $G^*$, and $(g,s)$ acts on it as $s$. Its translates under $1\times L$ span $V\otimes_kkL\varepsilon$. Comparing dimensions we get $V\otimes_kkL\varepsilon\iso\Ind_{G^*}^{G\times L}(V)$. The $kG^*$-module $\End_k(V)=kNa$ is a direct summand of the permutation module $kN$ for the action by conjugation. As $M$ is a direct summand of $\Ind_{G^*}^{G\times L}(V)$, every source of $M$ is an endo-permutation module by Lemma~\ref{lem:endosource} for $F=G\times L$, $J=G^*$ and $W=V$. Let $P'$ be a defect group of $\beta$, and choose $e'$ and $j'$ as in Theorem~\ref{th:resolve}. By this theorem we have $P'\iso P$, and there is a splendid Rickard complex $T$ of $(A,B')$-bimodules as in part~(ii) of the theorem.

\proofstep{If~\eqref{eq:strong} holds for $\beta$, then it holds for $b$.}
Let $\gamma=(\alpha,\sigma)\in\cA(G,b,P)$ with $\gamma(e)=e$. Then $\gamma(a)=a$, as $a$ is the only block of $kN$ covered by $b$. Hence $\gamma$ induces a $\sigma$-semilinear automorphism of $kNa=\End_k(V)$, given by $s\mapsto fsf^{-1}$ for a $\sigma$-semilinear bijection $f$ of $V$ by Step~1. Since $\det(\gamma(s))=\sigma(\det s)$, the map $(g,s)\mapsto(\alpha(g),\gamma(s))$ is an automorphism of $G^*$. It preserves $N^*$, since $\gamma(\rho(g))=\rho(\alpha(g))$ for $g\in N$, and it maps $(1,\zeta)$ to $(1,\sigma(\zeta))$. So it induces an automorphism $\alpha_L$ of $L$, and $\gamma_L=(\alpha_L,\sigma)$ satisfies $\gamma_L(\varepsilon)=\varepsilon$ and $\Theta\gamma=(\gamma\otimes\gamma_L)\Theta$. Hence $\gamma_L(\beta)=\beta$, and $v\otimes b'\mapsto f(v)\otimes\gamma_L(b')$ gives $\via{(\gamma,\gamma_L)}{M}\iso M$. The group $\gamma_L(P')$ is a defect group of $\gamma_L(\beta)=\beta$, and so it is conjugate to $P'$ in $L$. The pairs given by inner automorphisms of $L$ fix $\beta$ and the isomorphism class of $M$. Therefore we may compose $\gamma_L$ on the left with such a pair and assume that $\gamma_L(P')=P'$. Then $\via{(\gamma,\gamma_L)}{T}\hs T$ by Theorem~\ref{th:resolve}(iii), and the assertion follows from Lemma~\ref{lem:transfer} with $L_0=L$ and $\delta=\gamma_L$.
\end{proof}

\section{Gluing}\label{sec:glue}

Let $G$ be a finite group and $H$ a subgroup which contains a Sylow $p$-subgroup $P$ of $G$ and controls fusion of $p$-subgroups in $G$. With the coefficient ring of~\cite[Hypothesis~2]{Rouquier01}, Rouquier~\cite[Theorem~5.6]{Rouquier01} proved the following criterion for the principal blocks of $G$ and $H$. Let $X$ be a bounded complex of $p$-permutation bimodules such that each indecomposable summand of each term has a vertex contained in $\DD P$, as in~\cite[Section~5.2.1]{Rouquier01}. Then $X$ induces a stable equivalence if and only if for each $Q\le P$ of order $p$ its Brauer construction at $\DD Q$ induces a Rickard equivalence between the principal blocks of $\Cent_G(Q)$ and $\Cent_H(Q)$ over the residue field. Now let $H=\Norm_G(P)$. For $P\iso C_p\times C_p$ Rouquier~\cite[Theorem~6.3]{Rouquier01} constructed a stable equivalence by gluing complexes for centralisers. Under a hypothesis on the lifting of stable equivalences the construction in~\cite[Theorem~7.8]{Rouquier01} applies to principal blocks with arbitrary abelian defect groups.

In this section we use the notation~\eqref{eq:notation}. The letter $Z$ denotes a subgroup of $P$ which is central in $G$, and the letters $Q$ and $T$ denote subgroups of $P$ which contain $Z$. Only in Section~\ref{sec:endo} is $T$ the complex of Theorem~\ref{th:resolve}. For the category $\cP_Z(A,B)$, the groups $L_Q,J_Q$ and the functor $M\mapsto M_Q$ we use the notation of Section~\ref{sec:category}.

For $Z<P$ a compatible family of normalised splendid Rickard complexes for $Z<Q\le P$ as in Theorem~\ref{th:glue} determines a normalised complex over a quotient of $\cP(A,B)$, unique up to homotopy equivalence. By Proposition~\ref{prop:endo} the condition~\eqref{eq:strong} holds for $b$ if there is a Morita equivalence between $A$ and $B$ given by a bimodule with an endo-permutation module as a source.

Let $Z\le P$ be a central subgroup of $G$, and let $\Gamma$ be a group with
\begin{equation}\label{eq:gluenotation}
 \{(\intr(x),1):x\in I\}\subseteq\Gamma\subseteq\{\gamma\in\cA(G,b,P):\gamma(e)=e,\ \gamma(Z)=Z\}.
\end{equation}
By Lemma~\ref{lem:local}(iv) the group $\Gamma$ acts on the isomorphism classes of $\cP(A,B)=\cP_Z(A,B)$. Let $Z\le Q\le P$. We write $\Gamma_Q$ for the stabiliser of $Q$ in $\Gamma$. The restrictions of the elements of $\Gamma_Q$ to $k\Cent_G(Q)$ fix $e$, $P$ and $Q$, and by~\eqref{eq:gammablocks} they fix $e_Q$. The pairs $(\intr(x),1)$ with $x\in\Cent_I(Q)$ are among them. Hence these restrictions form a group as in~\eqref{eq:gluenotation} for $\Cent_G(Q)$, its block $e_Q$ and the central subgroup $Q$, and $\Gamma_Q$ acts on the isomorphism classes of $\cP_Q(A_Q,B_Q)$. In the applications to $G$ we have
\begin{equation}\label{eq:allgamma}
 Z=1,\qquad\Gamma=\{\gamma\in\cA(G,b,P):\gamma(e)=e\}.
\end{equation}

\subsection{A quotient category and uniqueness up to homotopy}

For $Z<P$ let $\cP_{>Z}(A,B)$ be the quotient of $\cP_Z(A,B)$ by the maps which factor through projective modules over $A\otimes_{kZ}B^{\op}$. By Lemma~\ref{lem:free}(iii) a map $h\colon M\to N$ is zero in the quotient if and only if $h_Q\colon M_Q\to N_Q$ is zero for all $Z<Q\le P$. Thus the functors $M\mapsto M_Q$ for these $Q$ are defined on the quotient. The categories $\cP_{>Z}(A,A)$, $\cP_{>Z}(B,A)$ and $\cP_{>Z}(B,B)$ are defined in the same way. For $(B,A)$ the criterion follows by duality from Lemma~\ref{lem:local}(iii), since the dual of a projective module over a group algebra is projective. By~\eqref{eq:comp} and Lemma~\ref{lem:local}(iii) tensor products, duals and the adjunctions between $M\otimes_B-$ and $M\dual\otimes_A-$ are defined on the quotient categories.

In this subsection $\cQ$ denotes one of the sets $\{Q:Z\le Q\le P\}$ and $\{Q:Z<Q\le P\}$. We allow the second set only if $Z<P$. We write $\cP_\cQ$ for $\cP_Z$ in the first case and for $\cP_{>Z}$ in the second. As $Z$ is central in $G$, we have $A_Z=A$ and $B_Z=B$, and $M_Z=M$ for $M\in\cP_Z(A,B)$, since $\DD Z$ acts trivially on $M$. Hence in both cases the functors $M\mapsto M_Q$ with $Q\in\cQ$ are defined on $\cP_\cQ(A,B)$, and an object $M$ is $0$ in $\cP_\cQ(A,B)$ if and only if $M_Q=0$ for all $Q\in\cQ$. The same holds for the pairs $(A,A)$, $(B,A)$ and $(B,B)$.

An object $X\in\Kb(\cP_\cQ(A,B))$ is called \emph{normalised} if $X_P\hs kCe$ as complexes of $kJ_P$-modules with the action on $kCe$ of Lemma~\ref{lem:vertex}(iii), and \emph{invertible} if $X\otimes_BX\dual\iso A$ and $X\dual\otimes_AX\iso B$ in $\Kb(\cP_\cQ(A,A))$ and $\Kb(\cP_\cQ(B,B))$. We use the same words for the pairs $(A,A)$, $(B,A)$ and $(B,B)$ of algebras. The coefficient of $1$ defines a symmetrising form on $kCe$ which is invariant under conjugation by $I$. Hence $(kCe)\dual\iso kCe$ as $kJ_P$-modules, and by~\eqref{eq:comp} and Lemma~\ref{lem:local}(iii) duals and tensor products of normalised objects are normalised. If $\cQ=\{Q:Z\le Q\le P\}$, then the invertible objects are the splendid Rickard complexes with terms in $\cP(A,B)$. If $X$ is invertible, then $X_Q$ is a splendid Rickard complex of $(A_Q,B_Q)$-bimodules for all $Q\in\cQ$ by~\eqref{eq:comp}, and $X\otimes_B-\colon\Kb(\cP_\cQ(B,B))\to\Kb(\cP_\cQ(A,B))$ is an equivalence.

Let $\Gamma$ be as in~\eqref{eq:gluenotation}. As $\gamma(Z)=Z$ for $\gamma\in\Gamma$, the set $\cQ$ is stable under $\Gamma$, and twisting by $\gamma$ maps projective modules over $A\otimes_{kZ}B^{\op}$ to such modules. Hence $\Gamma$ acts on the isomorphism classes of $\Kb(\cP_\cQ(A,B))$. An object $X\in\Kb(\cP_\cQ(A,B))$ is called \emph{$\Gamma$-invariant} if $\via{\gamma}{X}\iso X$ for all $\gamma\in\Gamma$.

\begin{lemma}\label{lem:rigid}
Assume the notation~\eqref{eq:notation} and let $Z\le P$ be a central subgroup of $G$. Let $\cQ=\{Q:Z\le Q\le P\}$ or, if $Z<P$, $\cQ=\{Q:Z<Q\le P\}$. Let $A'\in\{A,B\}$ and let $D\in\Kb(\cP_\cQ(A',A'))$ be normalised. For $Q\in\cQ$ let $A'_Q$ denote $A_Q$ if $A'=A$ and $B_Q$ if $A'=B$. Suppose that for all $Q\in\cQ$ the cohomology of $D_Q$ is an indecomposable $(A'_Q,A'_Q)$-bimodule in degree $0$. Then $D\iso A'$.
\end{lemma}
\begin{proof}
We may assume that $D$ is minimal and that its terms have no direct summand $M\ne0$ which is $0$ in $\cP_\cQ(A',A')$. Suppose that $D^n\ne0$ for some $n>0$. Take the largest such $n$ and an indecomposable direct summand $M$ of $D^n$ with projection $\pi\colon D^n\to M$. Choose a subgroup $T$ as in Lemma~\ref{lem:vertex}(i) for $M$. Then $T\in\cQ$, since $M$ is not $0$ in $\cP_\cQ(A',A')$ and $M_Q\ne0$ implies $Q\le{}^xT$ for some $x\in I$. Since $H^n(D_T)=0$, $(\pi d)_T\colon(D^{n-1})_T\to M_T$ is surjective. As $M_T$ is projective over $k[J_T/\DD T]$, this surjection has a section. By Lemma~\ref{lem:vertex}(i) the section is $s_T$ for some $s\colon M\to D^{n-1}$. Thus $(\pi ds)_T=1$, and $\pi ds$ is invertible in the local ring $\End_{\cP_\cQ(A',A')}(M)$ since it is not nilpotent. This contradicts the minimality of $D$. Therefore $D^n=0$ for $n>0$, and for $n<0$ we apply this to $D\dual$. Hence $D\iso M$ for an object $M$ of $\cP(A',A')$. We have $M_P\iso kCe=A'_P$. By Lemma~\ref{lem:vertex}(i), since $A'$ is indecomposable with $A'_P\ne0$, this isomorphism and its inverse are of the form $h_P$, $g_P$ with $h\colon A'\to M$ and $g\colon M\to A'$. Then $(gh)_P=1$, and $gh$ is invertible as $\End(A')$ is local. So $M\iso A'\oplus M'$. For $Q\in\cQ$ the bimodule $M_Q\iso A'_Q\oplus M'_Q$ is indecomposable, and therefore $M'_Q=0$. Hence $M'$ is $0$ in $\cP_\cQ(A',A')$, and $D\iso A'$.
\end{proof}

\begin{proposition}\label{prop:unique}
Assume the notation~\eqref{eq:notation}, and let $Z$ and $\Gamma$ be as in~\eqref{eq:gluenotation}. Let $\cQ=\{Q:Z\le Q\le P\}$ or, if $Z<P$, $\cQ=\{Q:Z<Q\le P\}$. Let $X,Y\in\Kb(\cP_\cQ(A,B))$ be normalised, and suppose that for every $Q\in\cQ$ we have
\begin{equation*}
 X_Q\otimes_{B_Q}X_Q\dual\iso A_Q,\qquad
 X_Q\dual\otimes_{A_Q}X_Q\iso B_Q
\end{equation*}
in the bounded derived categories of bimodules. Then the following hold.
\begin{enumerate}
\item The object $X$ is invertible.
\item If $Y_Q\iso X_Q$ in the derived category of $(A_Q,B_Q)$-bimodules for all $Q\in\cQ$, then $Y\iso X$.
\item If $\gamma\in\Gamma$ and $\via{\gamma}{(X_Q)}\iso X_{\gamma(Q)}$ in the derived category of $(A_{\gamma(Q)},B_{\gamma(Q)})$-bimodules for all $Q\in\cQ$, then $\via{\gamma}{X}\iso X$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The complexes $D=X\otimes_BX\dual$ and $D'=X\dual\otimes_AX$ are normalised. By~\eqref{eq:comp} and the hypothesis, for each $Q\in\cQ$ the cohomology of $D_Q$ and $D'_Q$ is $A_Q$ and $B_Q$, respectively, in degree $0$. These bimodules are indecomposable, since $A_Q$ and $B_Q$ are block algebras. Hence $D\iso A$ and $D'\iso B$ by Lemma~\ref{lem:rigid}.

(ii) The complex $D=X\dual\otimes_AY$ is normalised, and $D_Q\iso X_Q\dual\otimes_{A_Q}Y_Q$ is isomorphic to $B_Q$ in the derived category. Hence $D\iso B$ by Lemma~\ref{lem:rigid}. By~(i) we have $Y\iso X\otimes_BX\dual\otimes_AY=X\otimes_BD\iso X$.

(iii) We have $(\via{\gamma}{X})_{\gamma(Q)}\iso\via{\gamma}{(X_Q)}\iso X_{\gamma(Q)}$, and $\via{\gamma}{X}$ is normalised as $\gamma(e)=e$. Hence (ii) applies.
\end{proof}

\subsection{Gluing a family of complexes}

Rouquier~\cite[Appendix~A.3.1]{Rouquier01} observed that gluing a compatible family of local complexes can give a graded $p$-permutation module with an endomorphism of degree $1$ whose square factors through a projective module. We use this observation for bimodules.

\begin{theorem}\label{th:glue}
Assume the notation~\eqref{eq:notation}, and let $Z$ and $\Gamma$ be as in~\eqref{eq:gluenotation} with $Z<P$. For each $Z<Q\le P$ let $X^{(Q)}\in\Kb(\cP_Q(A_Q,B_Q))$ be a normalised splendid Rickard complex. Suppose that $(X^{(Q)})_T\iso X^{(T)}$ in $\Kb(\cP_T(A_T,B_T))$ for $Z<Q\le T\le P$. Suppose also that $\via{\gamma}{(X^{(Q)})}\iso X^{(\gamma(Q))}$ in $\Kb(\cP_{\gamma(Q)}(A_{\gamma(Q)},B_{\gamma(Q)}))$ for all $Z<Q\le P$ and $\gamma\in\Gamma$. Then there is, up to isomorphism, exactly one normalised object $\cX\in\Kb(\cP_{>Z}(A,B))$ with $\cX_Q\iso X^{(Q)}$ in $\Kb(\cP_Q(A_Q,B_Q))$ for $Z<Q\le P$. Moreover $\cX$ is invertible and $\Gamma$-invariant.
\end{theorem}
\begin{proof}
Uniqueness, invertibility and invariance follow from Proposition~\ref{prop:unique}. We construct a graded bimodule $Y=\bigoplus_nY^n$ with $Y^n\in\cP_Z(A,B)$ for all $n$ and $Y^n=0$ for all but finitely many $n$, and an endomorphism $d$ of $Y$ of degree $1$. We require that for $Z<Q\le P$
\begin{equation*}
 d_Q^2=0,\qquad (Y_Q,d_Q)\hs X^{(Q)}
\end{equation*}
over $L_Q$. Then $d^2=0$ in $\cP_{>Z}(A,B)$ by Lemma~\ref{lem:free}(iii). Hence $(Y,d)$ defines an object $\cX$ of $\Kb(\cP_{>Z}(A,B))$ with $\cX_Q\iso X^{(Q)}$ for $Z<Q\le P$.

By Lemma~\ref{lem:vertex}(iii) and~(iv) for $T=P$ and $V=kCe$ there is a bimodule $M\in\cP_Z(A,B)$ with $M_P\iso kCe$ as $kJ_P$-modules. Initially take $Y$ to be $M$ in degree $0$ and $d=0$. The conditions hold for $P$, since $X^{(P)}$ is normalised. We leave $Y_P$ unchanged as a $kJ_P$-module. Hence the resulting complex is normalised.

The group $I$ acts by conjugation on the set of the subgroups $Q$ with $Z<Q<P$. We take one representative of each orbit, starting with the subgroups of largest order. Let $Q$ be the next representative. Then the conditions hold for $Q<T\le P$. We show how to choose new $Y$ and $d$ such that the conditions hold also for $Q$ and the complexes at the subgroups already considered remain unchanged.

\proofstep{Modulo projective modules $(Y_Q,d_Q)$ is a complex over $k[J_Q/\DD Q]$, and on restriction to $L_Q$ it is isomorphic to $X^{(Q)}$ modulo projective modules in the homotopy category.}
By Lemma~\ref{lem:local}(i) we have $(d_Q^2)_T=d_T^2=0$ for $Q<T\le P$. Hence $d_Q^2$ factors through a projective module over $A_Q\otimes_{kQ}B_Q^{\op}$ by Lemma~\ref{lem:free}(iii) for $\Cent_G(Q)$ and its central subgroup $Q$. The isomorphism $k[L_Q/\DD Q]\iso k\Cent_G(Q)\otimes_{kQ}k\Cent_H(Q)^{\op}$ given by $(g,h)\DD Q\mapsto g\otimes h^{-1}$ makes $A_Q\otimes_{kQ}B_Q^{\op}$ a direct summand of the algebra $k[L_Q/\DD Q]$. Thus $d_Q^2$ factors through a projective module over $k[L_Q/\DD Q]$. It also factors through a projective module over $k[J_Q/\DD Q]$. Indeed take a surjection from a projective module over this algebra onto the target of $d_Q^2$. We can lift $d_Q^2$ to this module over $L_Q$. Averaging this lift over $J_Q/L_Q$ gives a lift over $J_Q$, since $p\nmid |J_Q:L_Q|$.

For maps between $(A_Q,B_Q)$-bimodules we can replace any projective $k[L_Q/\DD Q]$-module $U$ in a factorisation by its direct summand $e_QUf_Q$, which is projective over $A_Q\otimes_{kQ}B_Q^{\op}$. So the restriction of $(Y_Q,d_Q)$ to $L_Q$ defines an object of $\Kb(\cP_{>Q}(A_Q,B_Q))$. This object is normalised, since the group used in the normalisation for $\Cent_G(Q)$ is $(C\times C)\DD\Cent_I(Q)\le J_P$. For $Q<T\le P$ its complex at $T$ is $(Y_T,d_T)$ by Lemma~\ref{lem:local}(i), and $(Y_T,d_T)\hs X^{(T)}$ since the conditions hold for $T$. The image of $X^{(Q)}$ in the same category has these properties by hypothesis. Therefore the restriction of $(Y_Q,d_Q)$ to $L_Q$ and the complex $X^{(Q)}$ have isomorphic images in $\Kb(\cP_{>Q}(A_Q,B_Q))$ by Proposition~\ref{prop:unique}(ii) for $\Cent_G(Q)$, its block $e_Q$ and the central subgroup $Q$.

\proofstep{There is a bounded complex $V$ of $p$-permutation $k[J_Q/\DD Q]$-modules with $\Res_{L_Q}(V)\hs X^{(Q)}$ such that $V$ is isomorphic to $(Y_Q,d_Q)$ modulo projective modules in the homotopy category.}
Apply Lemma~\ref{lem:extend} with $\cJ=J_Q/\DD Q$, $L=L_Q/\DD Q$, the class of projective modules and the complexes $X^{(Q)}$ and $(Y_Q,d_Q)$, where we take $(Y_Q,d_Q)$ modulo projective modules. A $k\cJ$-module is projective if and only if its restriction to $L$ is projective, since $p\nmid|\cJ:L|$. For $x\in\Norm_I(Q)$ the pair $(\intr(x),1)$ belongs to $\Gamma$ and fixes $Q$. Since $J_Q=L_Q\,\DD\Norm_I(Q)$, the hypothesis on the twists gives condition~(a). Condition~(b) holds by Step~1. For (c), tensoring on the left with $X^{(Q)}$ over $B_Q$ induces an equivalence between the homotopy categories for $(B_Q,B_Q)$ and $(A_Q,B_Q)$, also modulo maps through modules projective over $B_Q\otimes_{kQ}B_Q^{\op}$ and $A_Q\otimes_{kQ}B_Q^{\op}$, respectively. For $(A_Q,B_Q)$-bimodules these are precisely the maps that factor through projective $kL$-modules by Step~1. Thus the map in (c) corresponds to the quotient map on endomorphisms of $B_Q$ from $\cP_Q(B_Q,B_Q)$ to $\cP_{>Q}(B_Q,B_Q)$. The first ring is the local algebra $\Zent(B_Q)$, and the second is a quotient of it, which is nonzero since $(B_Q)_P\ne0$. Hence the kernel is nilpotent, and (c) holds. We take $V$ to be a direct summand of $\Ind_L^\cJ(X^{(Q)})$. Therefore $e_QVf_Q=V$ since $J_Q$ fixes $e_Q$ and $f_Q$.

\proofstep{We can make $(Y_Q,d_Q)$ isomorphic to $V$ after adding contractible complexes to $V$ and changing $Y$ and $d$.}
We may assume that $V$ is minimal. Then its image modulo projective modules is minimal, and $(Y_Q,d_Q)$ modulo projective modules is isomorphic to the direct sum of this image and a contractible complex. We add to $V$ the corresponding complexes $N\xrightarrow{1}N$, where we can take $N$ with $e_QNf_Q=N$. This gives an isomorphism of complexes modulo projective modules. For each $n$ let $F^n$ be the sum of the projective summands in a decomposition of $(Y^n)_Q$ into indecomposable modules. We add to $V$ the complex $F^n\xrightarrow{1}F^n$ in degrees $n,n+1$ for every $n$. The isomorphism is now represented in each degree by an isomorphism
\begin{equation*}
 V^n\iso (Y^n)_Q\oplus U^n
\end{equation*}
with $U^n$ projective. Indeed on the sums of nonprojective indecomposable summands the maps factoring through projective modules belong to the radical by the Krull--Schmidt theorem. So the component between these sums is invertible. As $F^n$ is a direct summand of $V^n$, the sum of the projective indecomposable summands of $V^n$ is isomorphic to $F^n\oplus U^n$ for a projective module $U^n$ by the Krull--Schmidt theorem. The direct sum of such an isomorphism and the invertible component on the nonprojective summands represents the given isomorphism, since every map from or to a projective module is $0$ modulo projective modules.

As $U^n$ is a direct summand of $V^n$, we have $e_QU^nf_Q=U^n$. By Lemma~\ref{lem:vertex}(iv) there is $N^n\in\cP_Z(A,B)$ with $(N^n)_Q\iso U^n$ whose indecomposable direct summands have vertex $\DD Q$. Replace $Y^n$ by $Y^n\oplus N^n$, extending $d$ by zero. Let $\partial$ be the map of degree $1$ on the new $Y_Q$ which corresponds to the differential of $V$ under these isomorphisms. They represent an isomorphism of complexes modulo projective modules. Hence in every degree the map $\partial-d_Q$ factors through a projective $k[J_Q/\DD Q]$-module $U'$, and we can take $U'$ with $e_QU'f_Q=U'$. By Lemma~\ref{lem:vertex}(iv) there is $N'\in\cP_Z(A,B)$ with $N'_Q\iso U'$ such that every indecomposable direct summand $N''$ of $N'$ has vertex $\DD Q$ and satisfies $N''_Q\ne0$. By Lemma~\ref{lem:vertex}(i) applied to each such $N''$ the two maps in this factorisation lift to maps from $Y^n$ to $N'$ and from $N'$ to $Y^{n+1}$. We add their composite to $d$.

Thus $d_Q=\partial$ and the required conditions hold at $Q$. By Lemma~\ref{lem:local}(iv) and the hypothesis on the twists they hold at every conjugate of $Q$ by $I$. Indeed, for $x\in I$ the map $\via{(\intr(x),1)}{m}\mapsto xmx^{-1}$ is an isomorphism from $\via{(\intr(x),1)}{Y}$ to $Y$ which commutes with $d$. Let $T$ be one of the subgroups already considered, that is, $P$ or a conjugate under $I$ of an earlier representative. Then $|T|\ge|Q|$, and $T$ is not conjugate to $Q$ under $I$. So $T$ is not contained in an $I$-conjugate of $Q$, and all summands added and all corrections to $d$ are $0$ at $T$ by Lemma~\ref{lem:vertex}(i). After finitely many steps the conditions hold for all $Q$ with $Z<Q\le P$. This proves the theorem.
\end{proof}

\subsection{Morita equivalences between a block and its Brauer correspondent}\label{sec:endo}

\begin{proposition}\label{prop:endo}
Assume the notation~\eqref{eq:notation}. Let $M$ be an $(A,B)$-bimodule which, as a $k[G\times H]$-module, has an endo-permutation module as a source. Suppose that $M\otimes_BM\dual\iso A$ and $M\dual\otimes_AM\iso B$. Then~\eqref{eq:strong} holds for $b$.
\end{proposition}
\begin{proof}
Let $Z$ and $\Gamma$ be as in~\eqref{eq:allgamma}. Let $i$ and $j$ be source idempotents for $(P,e)$ in $G$ and in $H$, and let $V$, $\psi$ and $T$ be as in Theorem~\ref{th:resolve} for $L=H$, $\beta=c$, $P'=P$, $e'=e$ and $j'=j$.

\proofstep{We have $\via{\gamma}{V}\iso V$ for all $\gamma\in\Gamma$.}
Let $S$ be a simple $B$-module. The normal $p$-subgroup $P$ of $H$ acts trivially on $S$. Hence for the simple $A$-module $S'=M\otimes_BS$ the $kP$-module $iS'=iM\otimes_BS$ is a direct summand of $V\otimes_\psi jS$, which is a direct sum of copies of $V$. Moreover $iS'\ne0$, since $AiA=A$. As $M\otimes_B-$ is a Morita equivalence, every simple $A$-module is of the form $S'$. Let $\gamma\in\Gamma$. The module $\via{\gamma}{S'}$ is simple, and $\gamma(i)$ is conjugate to $i$ by a unit of $A^P$ by Lemma~\ref{lem:source}(ii). So $\via{\gamma}{(iS')}=\gamma(i)\,\via{\gamma}{S'}\iso i\,\via{\gamma}{S'}$. The left side is a nonzero direct sum of copies of $\via{\gamma}{V}$, and the right side is a direct sum of copies of $V$. Therefore $\via{\gamma}{V}\iso V$ by the Krull--Schmidt theorem.

\proofstep{There is a splendid Rickard complex $X$ of $(A,B)$-bimodules with $\via{\gamma}{X}\hs X$ for all $\gamma\in\Gamma$.}
Let $n$, $W$ and $X$ be as in Corollary~\ref{cor:normalised} for $T$. Then $X\hs T\otimes_{kH}W\dual[n]$, where $n$ is an integer and $W$ is a $p$-permutation $(B,B)$-bimodule, projective on both sides. By part~(ii) of the corollary with $Z=1$ we have $X\in\Kb(\cP_1(A,B))$. Let $\gamma\in\Gamma$ and $D=X\dual\otimes_A\via{\gamma}{X}$. Let $\gamma'$ be the restriction of $\gamma$ to $kH$. Then $\gamma'\in\cA(H,c,P)$ and $\gamma'(e)=e$. We have $X\dual\hs W\otimes_{kH}T\dual[-n]$ and $\via{\gamma}{X}\hs\via{(\gamma,\gamma')}{T}\otimes_{kH}\via{(\gamma',\gamma')}{W\dual}[n]$. Hence by Step~1 and Theorem~\ref{th:resolve}(iii)
\begin{equation*}
 D\hs W\otimes_{kH}M\dual\otimes_A\via{\gamma}{M}\otimes_{kH}\via{(\gamma',\gamma')}{W\dual}.
\end{equation*}
Thus $D$ is homotopy equivalent to a bimodule in degree $0$. The complex $\via{\gamma}{X}$ is normalised and invertible, since $X$ has these properties and $\gamma(e)=e$. Hence $D$ is a normalised and invertible object of $\Kb(\cP_1(B,B))$ by Lemma~\ref{lem:local}(ii) to~(iv). Let $Q\le P$. By~\eqref{eq:comp} the complex $D_Q$ is a Rickard complex of $(B_Q,B_Q)$-bimodules. It is homotopy equivalent to a bimodule in degree $0$, since $D$ has this property and the functor $N\mapsto f_QN(\DD Q)f_Q$ on $(B,B)$-bimodules is additive. This bimodule is indecomposable, since its endomorphism ring is isomorphic to the local ring $\Zent(B_Q)$ by Lemma~\ref{lem:oneside}. By Lemma~\ref{lem:rigid} for $Z=1$ and the set of all subgroups of $P$ we have $D\hs B$. Therefore $\via{\gamma}{X}\hs X\otimes_BX\dual\otimes_A\via{\gamma}{X}=X\otimes_BD\hs X$ for all $\gamma\in\Gamma$, and~\eqref{eq:strong} holds for $b$ by~\eqref{eq:fixe}.
\end{proof}

\section{Lifting stable equivalences}\label{sec:lifting}

Assume the notation~\eqref{eq:notation}, and let $Z$ and $\Gamma$ be as in~\eqref{eq:gluenotation} with $Z<P$. By Theorem~\ref{th:glue} a compatible family of normalised splendid Rickard complexes for $Z<Q\le P$ gives a complex modulo projective modules over $A\otimes_{kZ}B^{\op}$. By Theorem~\ref{th:reduce} this complex lifts to a splendid Rickard complex under a condition on the images of the simple modules of a block of $k[G/Z]$. In Theorem~\ref{th:freestep} we apply these two results in $\Cent_G(Q)$ for certain $Q<P$, with $Q$ in place of $Z$. The condition holds if $[P,\Cent_E(Q)]$ is cyclic or $\Cent_P(\Cent_E(Q))\ne Q$, where $\Cent_E(Q)$ is the subgroup of the elements of $E$ which act trivially on $Q$. By Corollary~\ref{cor:cyclic} the condition~\eqref{eq:strong} holds for $b$ if $[P,E]$ is cyclic.

\subsection{Stable categories and singularity categories}

In this section we use the following notation for symmetric $k$-algebras $A$ and $B$. We denote by $\smod(A)$ the \emph{stable category} of $A$, the quotient of the category of $A$-modules by the maps which factor through projective modules. For $A$-modules $U,V$ we write $\sHom_A(U,V)$ for the morphism space in this category and $\sEnd_A(U)=\sHom_A(U,U)$. An object of $\Db(A)$ is called \emph{perfect} if it is isomorphic to a bounded complex of projective modules. The \emph{singularity category} $\Dsg(A)$ is the quotient of $\Db(A)$ by the category of perfect complexes.

Let $\modc^\flat(A,B)$ be the category of the $(A,B)$-bimodules which are projective as left $A$-modules and as right $B$-modules. It contains the projective bimodules, and it is closed under kernels of surjections and cokernels of injections, since these maps split on each side. Let $\smod^\flat(A,B)$ be the quotient of $\modc^\flat(A,B)$ by the maps which factor through projective bimodules, a full subcategory of $\smod(A\otimes_kB^{\op})$. Let $D$ be a symmetric $k$-algebra. If $M\in\modc^\flat(A,B)$, $N\in\modc^\flat(B,D)$ and one of them is a projective bimodule, then $M\otimes_BN$ is projective, since $M\otimes_B(B\otimes_kD)\iso M\otimes_kD$ and $(A\otimes_kB)\otimes_BN\iso A\otimes_kN$. The dual of a projective bimodule is projective, since the algebras are symmetric. Hence tensor products, duals and the adjunctions are defined for the categories $\smod^\flat$.

We write $\Omega N$ for the kernel of a projective cover of a module $N$. For $M\in\modc^\flat(A,B)$ and $N\in\modc^\flat(B,D)$ we have $\Omega(M\otimes_BN)\iso M\otimes_B\Omega N$ in $\smod^\flat(A,D)$, naturally in $M$ and $N$. Indeed tensoring a projective cover of $N$ with $M$ gives a surjection from a projective bimodule onto $M\otimes_BN$ with kernel $M\otimes_B\Omega N$.

An object $\cX\in\Kb(\smod^\flat(A,B))$ is \emph{invertible} if $\cX\otimes_B\cX\dual\iso A$ and $\cX\dual\otimes_A\cX\iso B$ in $\Kb(\smod^\flat(A,A))$ and $\Kb(\smod^\flat(B,B))$. If a bimodule $M\in\modc^\flat(A,B)$, regarded as a complex in degree $0$, is invertible, then we say that $M$ induces a \emph{stable equivalence of Morita type} between $A$ and $B$.

\begin{lemma}\label{lem:qmaps}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $B$ be a symmetric $k$-algebra, let $q\colon\Db(B)\to\Dsg(B)$ be the quotient functor, and let $V,W\in\Db(B)$ be such that $\Hom(W,V[m])=0$ for all $m<0$. Then the map $\Hom(V,W[m])\to\Hom(qV,qW[m])$ induced by $q$ is bijective for $m>0$ and surjective for $m=0$.
\end{lemma}
\begin{proof}
Fix $m\ge0$. We represent $W$ by a bounded above complex $F$ of projective modules. For $r\in\ZZ$ let $L_r$ be the subcomplex of $F$ with $L_r^i=F^i$ for $i>-r$ and $L_r^i=0$ for $i\le-r$. For all sufficiently large $r$ the inclusion $L_r\to F$ gives a triangle
\begin{equation*}
 L_r\longrightarrow W\xrightarrow{u_r}M_r[r]\longrightarrow L_r[1],
 \qquad M_r=\operatorname{coker}(F^{-r-1}\to F^{-r}).
\end{equation*}
For $n>0$ we have $\Hom(W,V[-n])=0$ by hypothesis and $\Hom(M_r[r-1],V[-n])=0$ for large $r$ since $V$ is bounded. Thus $\Hom(L_r,V[-n])=0$. As $B$ is symmetric, $\Hom(V,L_r[n])\iso\Hom(L_r,V[-n])\dual$ by the duality for bounded complexes of projective modules in~\cite[Corollary~3.2]{Rickard02}. Taking $n=m+1$ and also $n=m$ if $m>0$, we see that composition with $u_r[m]$ induces a surjection
\begin{equation*}
 \Hom(V,W[m])\longrightarrow\Hom(V,M_r[r+m])
\end{equation*}
which is an isomorphism for $m>0$.

A morphism $qV\to qW[m]$ is represented by $V\xrightarrow{f}W'\xleftarrow{s}W[m]$ where the cone $L$ of $s$ is perfect. For large $r$ we have $\Hom(L[-1],M_r[r+m])=0$, since $L$ is perfect. Thus $u_r[m]=hs$ for some $h$. As composition with $u_r[m]$ is surjective, there is $g'\colon V\to W[m]$ with $u_r[m]g'=hf$. Since $L_r$ and $L$ are perfect, $q(u_r[m])$ and $q(s)$ are invertible, and so is $q(h)$. Hence $q(g')=q(s)^{-1}q(f)$, which is the given morphism. If a map $g\colon V\to W[m]$ has zero image under $q$, then $sg=0$ for some such $s$. Hence $u_r[m]g=0$ for large $r$, and therefore $g=0$ if $m>0$.
\end{proof}

\begin{lemma}\label{lem:singular}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $A$ be a symmetric $k$-algebra. Then the following hold.
\begin{enumerate}
\item The functor $\smod(A)\to\Dsg(A)$ which sends each module to itself in degree $0$ is an equivalence. If $V$ is an injective hull of an $A$-module $M$, then $M[1]\iso V/M$ and $M[-1]\iso\Omega M$ in $\Dsg(A)$.
\item Let $D$ be a symmetric $k$-algebra, and let $N\in\modc^\flat(D,A)$ have no nonzero projective direct summand. Then for every simple $A$-module $S$ the $D$-module $N\otimes_AS$ has no nonzero projective direct summand.
\item Let $D$ be a symmetric $k$-algebra, and suppose that $A$ and $D$ are indecomposable as algebras and not semisimple. Let $N\in\modc^\flat(D,A)$ have no nonzero projective direct summand, and suppose that $N\otimes_A-$ induces an equivalence $\smod(A)\to\smod(D)$. If for every simple $A$-module $S$ the module $N\otimes_AS$ is isomorphic in $\smod(D)$ to a simple $D$-module, then $N\otimes_AN\dual\iso D$ and $N\dual\otimes_DN\iso A$ as bimodules.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) As $A$ is symmetric, $A$ and $A^{\op}$ are selfinjective. For right modules over a selfinjective algebra Rickard~\cite[Theorem~2.1]{Rickard89} proved that the functor in (i) is an equivalence. We apply this to $A^{\op}$. Let $F$ be a projective cover of $M$. The injective hull $V$ is projective, since $A$ is selfinjective. Hence $V$ and $F$ are isomorphic to $0$ in $\Dsg(A)$. So the exact sequences $0\to M\to V\to V/M\to0$ and $0\to\Omega M\to F\to M\to0$ give $M[1]\iso V/M$ and $M[-1]\iso\Omega M$ in $\Dsg(A)$.

(ii) The algebras $A$ and $D$ are selfinjective, since they are symmetric. Their semisimple quotients are separable, since $k$ is algebraically closed. Let $S$ be a simple $A$-module, and let $N'$ be an indecomposable direct summand of $N$. Then $N'$ is projective as a right $A$-module and is not projective as a bimodule. Hence the $D$-module $N'\otimes_AS$ has no nonzero projective direct summand by a result of Linckelmann~\cite[Proposition~2.3]{Linck96}. As $N\otimes_AS$ is a direct sum of such modules, the assertion follows from the Krull--Schmidt theorem.

(iii) Let $S$ be a simple $A$-module. Since $D$ is indecomposable, symmetric and not semisimple, no simple $D$-module is projective. By (ii) the module $N\otimes_AS$ has no nonzero projective direct summand. By hypothesis it is isomorphic in $\smod(D)$ to a simple $D$-module $U$. Hence $N\otimes_AS\iso U$ as $D$-modules by~\eqref{eq:quotientiso}, and $N\otimes_AS$ is simple. The algebras $A$ and $D$ are not simple, since they are not semisimple. As in (ii), both algebras are selfinjective and their semisimple quotients are separable. So $N\otimes_A-$ is a Morita equivalence by a theorem of Linckelmann~\cite[Theorem~2.1(iii)]{Linck96}. As $D$ is symmetric and $N$ is projective as a left $D$-module, $N\dual\otimes_D-\iso\Hom_D(N,-)$ is right adjoint to $N\otimes_A-$. Hence the unit at $A$ and the counit at $D$ are isomorphisms $A\to N\dual\otimes_DN$ and $N\otimes_AN\dual\to D$. Both are maps of bimodules by naturality of the adjunction with respect to right multiplication.
\end{proof}

By Lemma~\ref{lem:singular}(i) we regard $\Dsg(A)$ as the category $\smod(A)$, and we write $\sHom_A(U,U'[n])=\Hom_{\Dsg(A)}(U,U'[n])$ for $A$-modules $U,U'$ and $n\in\ZZ$. There is an isomorphism
\begin{equation}\label{eq:tate}
 \sHom_A(U,U'[n])\dual\iso\sHom_A(U',U[-1-n])
\end{equation}
which is natural in $U$ and $U'$. Indeed splice a projective resolution of $U$ to an injective resolution of $U$. This gives a possibly unbounded acyclic complex $L$ of projective modules with $U$ the image of $L^0\to L^1$. Since projective modules are injective, $L$ is functorial in $U$ up to homotopy. The complexes $\Hom_A(L,U')$ and $\Hom_A(U',L)$ have the cohomology $\sHom_A(U,U'[n])$ in degree $n$ and $\sHom_A(U',U[-1-n])$ in degree $-n$. Indeed the images of $L^{-n}\to L^{1-n}$ and $L^{-n-1}\to L^{-n}$ represent $U[-n]$ and $U[-n-1]$ in the stable category. The boundaries in the two Hom complexes correspond to the maps factoring through projective modules, since projective modules are injective. As $A$ is symmetric, $\Hom_A(L^m,U')\dual\iso\Hom_A(U',L^m)$ for all $m$, naturally in $L^m$ and $U'$. Hence $\Hom_A(U',L)$ is isomorphic to the dual of the complex $\Hom_A(L,U')$, and~\eqref{eq:tate} is the isomorphism of their cohomology in degree $-n$.

\begin{lemma}\label{lem:singtensor}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $A$, $B$ and $D$ be symmetric $k$-algebras, and let $M_1$ and $M_2$ be bounded complexes over $\modc^\flat(A,B)$ with $M_1\iso M_2$ in $\Dsg(A\otimes_kB^{\op})$. Then the following hold.
\begin{enumerate}
\item We have $M_1\dual\iso M_2\dual$ in $\Dsg(B\otimes_kA^{\op})$, and $M_1\otimes_BN\iso M_2\otimes_BN$ in $\Dsg(A\otimes_kD^{\op})$ for every bounded complex $N$ over $\modc^\flat(B,D)$.
\item The functors $M_1\otimes_B-$ and $M_2\otimes_B-$ induce isomorphic functors from $\Dsg(B)$ to $\Dsg(A)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The duals of projective $(A,B)$-bimodules are projective $(B,A)$-bimodules. Hence duality maps perfect complexes to perfect complexes, and it induces a contravariant functor from $\Dsg(A\otimes_kB^{\op})$ to $\Dsg(B\otimes_kA^{\op})$. This gives the first isomorphism. Let $N$ be a bounded complex over $\modc^\flat(B,D)$. The functor $-\otimes_BN$ on bounded complexes of $(A,B)$-bimodules preserves acyclic complexes, since the terms of $N$ are projective as left $B$-modules. It maps perfect complexes to perfect complexes, since the tensor product of a projective $(A,B)$-bimodule and $N^j$ over $B$ is projective for all $j$. Therefore $-\otimes_BN$ induces a functor from $\Dsg(A\otimes_kB^{\op})$ to $\Dsg(A\otimes_kD^{\op})$. This gives the second isomorphism.

(ii) The terms of $M_1$ and $M_2$ are projective as left $A$-modules and as right $B$-modules. So the functors $M_1\otimes_B-$ and $M_2\otimes_B-$ from $\Db(B)$ to $\Db(A)$ are defined and map perfect complexes to perfect complexes. Hence they induce functors from $\Dsg(B)$ to $\Dsg(A)$. Let $\mathcal{U}$ be the full subcategory of $\Db(A\otimes_kB^{\op})$ of the objects which are perfect as complexes of right $B$-modules. It is a triangulated subcategory which contains $M_1$, $M_2$ and all perfect complexes of $(A,B)$-bimodules. The isomorphism $M_1\iso M_2$ in $\Dsg(A\otimes_kB^{\op})$ is given by morphisms $M_1\leftarrow U\to M_2$ in $\Db(A\otimes_kB^{\op})$ whose cones are perfect. Therefore $U$ belongs to $\mathcal{U}$.

Let $V\in\Db(B)$. For every object $U'$ of $\mathcal{U}$ the cohomology of $U'\otimes_B^{\mathrm{L}}V$ is bounded, since $U'$ is isomorphic to a bounded complex of projective modules as a complex of right $B$-modules. So $-\otimes_B^{\mathrm{L}}V$ is a functor from $\mathcal{U}$ to $\Db(A)$. It maps perfect complexes of $(A,B)$-bimodules to perfect complexes, since $(A\otimes_kB)\otimes_BV^j\iso A\otimes_kV^j$ is a free $A$-module for all $j$. Hence we obtain morphisms $M_1\otimes_BV\leftarrow U\otimes_B^{\mathrm{L}}V\to M_2\otimes_BV$ in $\Db(A)$ whose cones are perfect. They give an isomorphism $M_1\otimes_BV\iso M_2\otimes_BV$ in $\Dsg(A)$ which is natural in $V\in\Db(B)$. Every morphism of $\Dsg(B)$ is a composite of images of morphisms of $\Db(B)$ and of inverses of such images. Therefore the isomorphism is also natural for the morphisms of $\Dsg(B)$.
\end{proof}

\subsection{Lifting complexes modulo projective bimodules}

\begin{proposition}\label{prop:diff}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $A$ and $B$ be symmetric $k$-algebras and let $\cX\in\Kb(\smod^\flat(A,B))$ be invertible. Then the following hold.
\begin{enumerate}
\item There is a bounded complex $T$ over $\modc^\flat(A,B)$ with image $\cX$ in $\Kb(\smod^\flat(A,B))$ such that $T^m$ is the direct sum of $\cX^m$ and a projective bimodule for all $m$.
\item All bounded complexes over $\modc^\flat(A,B)$ with image $\cX$ are isomorphic in $\Dsg(A\otimes_kB^{\op})$. We denote by $\hat{\cX}$ the object of $\Dsg(A\otimes_kB^{\op})$ which they define. We have $\hat{\cX}\otimes_B\hat{\cX}\dual\iso A$ in $\Dsg(A\otimes_kA^{\op})$ and $\hat{\cX}\dual\otimes_A\hat{\cX}\iso B$ in $\Dsg(B\otimes_kB^{\op})$, and $\hat{\cX}\otimes_B-$ is an equivalence $\Dsg(B)\to\Dsg(A)$ with inverse $\hat{\cX}\dual\otimes_A-$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) We put a projective resolution below each term of $\cX$. We lift the differential to maps between consecutive columns. We use invertibility to add maps between columns farther apart until the square of the differential is zero. Truncation then gives the required bounded complex.

Let $\Lambda=A\otimes_kB^{\op}$, and let $d^i\colon\cX^i\to\cX^{i+1}$ be $\Lambda$-linear maps which represent the differential of $\cX$. Let $L_i$ be the acyclic complex which has $\cX^i$ in degree $0$ and a minimal projective resolution of $\cX^i$ in the negative degrees. For $s\ge0$ let $\Omega^s\cX^i$ be the kernel of $L_i^{-s}\to L_i^{-s+1}$. In particular $\Omega^0\cX^i=\cX^i$. The quotient $L_i/\cX^i$ is a complex of projective modules which is bounded above. In the homotopy category it has no nonzero maps to the acyclic complexes $L_j[n]$. Hence $\Hom_{\Kh}(L_i,L_j[n])$ is the cohomology of $\Hom_\Lambda(\cX^i,L_j)$ in degree $n$. A cocycle of degree $-s\le0$ is a map $\cX^i\to\Omega^s\cX^j$, and the coboundaries are the maps which factor through the surjection $L_j^{-s-1}\to\Omega^s\cX^j$, that is, through projective modules. So
\begin{equation}\label{eq:columns}
 \Hom_{\Kh}(L_i,L_j[-s])\iso\sHom_\Lambda(\cX^i,\Omega^s\cX^j)\qquad(s\ge0).
\end{equation}
Under these isomorphisms the composition with chain maps $L_{i'}\to L_i$ and $L_j\to L_{j'}$ corresponds to the composition in the stable category with the maps $\cX^{i'}\to\cX^i$ and $\Omega^s\cX^j\to\Omega^s\cX^{j'}$ which they induce.

Let $N=\bigoplus_iL_i[-i]$ with differential $d_0$. The module $\cX^i$ lies in degree $i$ of $N$. Let $\mathbb{E}_a^n$ be the space of the maps of degree $n$ from $N$ to $N$ which map $L_i[-i]$ to $L_{i+a}[-i-a]$ for all $i$. Before shifting, such a component has degree $n-a$, and the shift multiplies the differential on the complex of homomorphisms by $(-1)^{i+a}$. For maps $f,g$ of degrees $m,n$ write $[f,g]=fg-(-1)^{mn}gf$. By~\eqref{eq:columns} the cohomology of $\mathbb{E}_a$ with differential $[d_0,-]$ in degree $n\le a$ is $\bigoplus_i\sHom_\Lambda(\cX^i,\Omega^{a-n}\cX^{i+a})$. We construct $\delta_a\in\mathbb{E}_a^1$ for all $a\ge1$ such that $d_0+\delta_1+\delta_2+\cdots$ is a differential. Only finitely many of the spaces $\mathbb{E}_a$ are not $0$. Let $\delta_1$ be a cocycle with class $(d^i)_i$. The class of $\delta_1^2$ is $(d^{i+1}d^i)_i=0$. Hence there is $\delta_2$ with $[d_0,\delta_2]=-\delta_1^2$.

Let $a\ge3$ and suppose that $\delta_1,\dots,\delta_{a-1}$ are chosen such that the components $\rho_m\in\mathbb{E}_m^2$ of $\rho=(d_0+\delta_1+\dots+\delta_{a-1})^2$ are $0$ for $m<a$. From $[d_0+\delta_1+\dots+\delta_{a-1},\rho]=0$ we get $[d_0,\rho_a]=0$ and $[d_0,\rho_{a+1}]+[\delta_1,\rho_a]=0$.

Let $s=a-2$ and let $f_i\colon\cX^i\to\Omega^s\cX^{i+a}$ be the components of the class of $\rho_a$. By the second equation and the composition rule following~\eqref{eq:columns} we have $\Omega^s(d^{i+a})f_i=f_{i+1}d^i$ in the stable category. We also write $d$ for the differentials of $\cX$ and $\Omega^s\cX$. So with signs $\varepsilon_i$ satisfying $\varepsilon_{i+1}=(-1)^a\varepsilon_i$ the maps $\varepsilon_if_i$ form a chain map from $\cX$ to $\Omega^s\cX[a]$ over $\smod^\flat(A,B)$. As $\cX\otimes_B-$ is an equivalence on homotopy categories over $\smod^\flat$ and $a\ne0$, we have
\begin{equation*}
 \Hom_{\Kh}(\cX,\Omega^s\cX[a])\iso\Hom_{\Kh}(\cX\otimes_BB,\cX\otimes_B\Omega^sB[a])\iso\Hom_{\Kh}(B,\Omega^sB[a])=0 .
\end{equation*}
Hence there are maps $h_i\colon\cX^i\to\Omega^s\cX^{i+a-1}$ in the stable category with $\varepsilon_if_i=(-1)^adh_i+h_{i+1}d$. Let $z_i=(-1)^{a+1}\varepsilon_ih_i$. Since $\varepsilon_{i+1}=(-1)^a\varepsilon_i$, we have $dz_i+z_{i+1}d=-f_i$. By~\eqref{eq:columns} choose a cocycle $\zeta\in\mathbb{E}_{a-1}^1$ with class $(z_i)_i$. Then $\rho_a+\delta_1\zeta+\zeta\delta_1$ has class $0$. We replace $\delta_{a-1}$ by $\delta_{a-1}+\zeta$. Since $\zeta$ is a cocycle and $\zeta^2\in\mathbb{E}_{2a-2}^2$ with $2a-2>a$, this does not change $\delta_1$ and $\rho_m$ for $m<a$, and it adds $\delta_1\zeta+\zeta\delta_1$ to $\rho_a$. Therefore there is $\delta_a$ with $\rho_a+[d_0,\delta_a]=0$, and the construction continues.

The term in degree $m$ of the complex $L=(N,d_0+\delta_1+\delta_2+\cdots)$ is the direct sum of $\cX^m$ and a projective module, and the component $\cX^m\to\cX^{m+1}$ of its differential is $d^m$ modulo projective modules. Let $n$ be smaller than all $i$ with $\cX^i\ne0$. Then the subcomplex $T$ of $L$ with $T^m=L^m$ for $m\ge n$ and $T^m=0$ for $m<n$ has the required properties.

(ii) Let $U$ be a bounded complex over $\modc^\flat(B,B)$ with image $B$. We show that $U\iso B$ in $\Dsg(B\otimes_kB^{\op})$. We may replace $U$ by a homotopy equivalent minimal complex. Its image is minimal. Hence $U^m$ is projective for $m\ne0$ and $U^0\iso B$ in $\smod^\flat(B,B)$. The subcomplex $0\to U^1\to U^2\to\cdots$ and the quotient complex $\cdots\to U^{-2}\to U^{-1}\to0$ of $U$ are perfect. So $U\iso U^0\iso B$ in $\Dsg(B\otimes_kB^{\op})$. The proof by truncation applies to every symmetric algebra in place of $B$, in particular to $A$.

Let $T_1$ and $T_2$ be bounded complexes over $\modc^\flat(A,B)$ with image $\cX$. Then $T_2\dual\otimes_AT_2$ has the image $B$ and $T_1\otimes_BT_2\dual$ has the image $A$, and tensoring with $T_1$ or $T_2$ preserves perfect complexes of bimodules. Therefore $T_1\iso T_1\otimes_BT_2\dual\otimes_AT_2\iso T_2$ in $\Dsg(A\otimes_kB^{\op})$. The complexes $T_1\otimes_BT_1\dual$ and $T_1\dual\otimes_AT_1$ have the images $A$ and $B$. Hence they are isomorphic to $A$ and $B$ in the singularity categories of bimodules. By Lemma~\ref{lem:singtensor}(ii) the functors $T_1\otimes_BT_1\dual\otimes_A-$ and $T_1\dual\otimes_AT_1\otimes_B-$ are isomorphic to the identity functors of $\Dsg(A)$ and $\Dsg(B)$. So $\hat{\cX}\otimes_B-$ and $\hat{\cX}\dual\otimes_A-$ are inverse equivalences between $\Dsg(B)$ and $\Dsg(A)$.
\end{proof}

\subsection{Generation of the derived category by images of simple modules}

Let $\mathcal{C}$ be a set of objects of a triangulated category. The \emph{extension closure} of $\mathcal{C}$ is the smallest class of objects that contains $0$ and $\mathcal{C}$, is closed under isomorphisms and contains $Y$ whenever there is a triangle $X\to Y\to Z\to X[1]$ with $X$ and $Z$ in the class. In particular the extension closure is closed under finite direct sums, by the split triangles.

\begin{proposition}\label{lem:generate}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $D$ and $B$ be symmetric $k$-algebras which are indecomposable as algebras and not semisimple, and let $q\colon\Db(B)\to\Dsg(B)$ be the quotient functor. Let $S_1,\dots,S_n$ be the simple $D$-modules up to isomorphism, let $\Phi\colon\Dsg(D)\to\Dsg(B)$ be a $k$-linear equivalence of triangulated categories, and let $Y_1,\dots,Y_n\in\Db(B)$ satisfy, for all $1\le i,j\le n$, $qY_i\iso\Phi(S_i)$ and
\begin{equation}\label{eq:orth}
 \Hom(Y_i,Y_j[m])=0\ \ (m<0),\qquad\Hom(Y_i,Y_j)=\begin{cases}k&(i=j),\\0&(i\ne j).\end{cases}
\end{equation}
Then $Y_1,\dots,Y_n$ \emph{generate} $\Db(B)$ as a triangulated category, that is, $\Db(B)$ is the smallest triangulated subcategory of $\Db(B)$ which contains $Y_1,\dots,Y_n$ and is closed under isomorphisms.
\end{proposition}
\begin{proof}
Let $\mathcal{F}$ be the extension closure of $\{Y_1,\dots,Y_n\}$ in $\Db(B)$. For $U,V\in\mathcal{F}$ and $m<0$ we have $\Hom(U,V[m])=0$ by~\eqref{eq:orth} and the long exact sequences of morphism spaces in both variables. Hence Lemma~\ref{lem:qmaps} applies to objects of $\mathcal{F}$.

\proofstep{There are perfect complexes $\Pi_1,\dots,\Pi_n\in\mathcal{F}$ with $\Hom(\Pi_i,Y_j[m])=0$ for all $j$ and all $m\ne0$, and there are triangles $\Pi_i'\to\Pi_i\to Y_i\to\Pi_i'[1]$ and $Y_i\to\Pi_i\to\Pi_i''\to Y_i[1]$ with $\Pi_i',\Pi_i''\in\mathcal{F}$ and a nonzero map $\Pi_i\to Y_i$.}
Let $P_i$ be the projective cover of $S_i$. As $D$ is symmetric, indecomposable and not semisimple, $P_i$ is not simple, and its socle and its largest semisimple quotient are isomorphic to $S_i$. Let $0=N_0<N_1<\dots<N_l=P_i$ be a composition series. We construct $N_r^\sharp\in\mathcal{F}$ with $qN_r^\sharp\iso\Phi(N_r)$ by induction on $r$, beginning with $N_0^\sharp=0$. Choose isomorphisms $N_r/N_{r-1}\iso S_j$, $qY_j\iso\Phi(S_j)$ and $qN_{r-1}^\sharp\iso\Phi(N_{r-1})$. With these choices $\Phi$ maps the class of the extension $N_r$ in $\Hom_{\Dsg(D)}(S_j,N_{r-1}[1])$ to a morphism $qY_j\to qN_{r-1}^\sharp[1]$. By Lemma~\ref{lem:qmaps} this morphism lifts to exactly one $\xi\in\Hom(Y_j,N_{r-1}^\sharp[1])$. We define $N_r^\sharp$ by the triangle $N_{r-1}^\sharp\to N_r^\sharp\to Y_j\to N_{r-1}^\sharp[1]$ with third map $\xi$. Let $\Pi_i=N_l^\sharp$. As $N_l/N_{l-1}\iso S_i$, the triangle for $r=l$ is the first one, with $\Pi_i'=N_{l-1}^\sharp$. As $N_1\iso S_i$, we have $N_1^\sharp\iso Y_i$. By the octahedral axiom and induction on $r$ the cone of the composite $N_1^\sharp\to N_r^\sharp$ belongs to $\mathcal{F}$ for $1\le r\le l$. For $r=l$ this gives the second triangle, where $\Pi_i''$ is this cone. We have $q\Pi_i\iso\Phi(P_i)=0$. Hence $\Pi_i$ is perfect, and $\Hom(\Pi_i,Y_j[m])=0$ for $m>0$ by Lemma~\ref{lem:qmaps}. If the map $\Pi_i\to Y_i$ were $0$, then $Y_i$ would be a direct summand of $\Pi_i'[1]$. This is impossible, since $\Hom(\Pi_i'[1],Y_i)=0$ and $Y_i\ne0$.

\proofstep{Let $\mathcal{T}$ be the triangulated subcategory of $\Db(B)$ generated by $Y_1,\dots,Y_n$, and let $V\in\Db(B)$. Then $V\iso V''\oplus V'$ with $V''\in\mathcal{T}$ and $\Hom(Y_i,V'[m])=0=\Hom(V',Y_i[m])$ for all $i$ and $m$.}
Let $\Pi=\bigoplus_i\Pi_i$. By Step~1 we have $\Pi\in\mathcal{F}$. Let $h(V)$ be the sum of the numbers $\dim\Hom(\Pi,V[m])$ for all $m$, which is finite as $\Pi$ is perfect. We prove by induction on $h(V)$ that there is a triangle $V''\to V\to V'\to V''[1]$ with $V''\in\mathcal{T}$ and $\Hom(Y_i,V'[m])=0$ for all $i$ and $m$. If $\Hom(Y_i,V[m])=0$ for all $i$ and $m$, then we take $V''=0$ and $V'=V$. Otherwise we choose $j$ and $r$ with $\Hom(Y_j,V[r])\ne0$ and $r$ as small as possible. Let $0\ne f\colon Y_j\to V[r]$. Let $V_1$ be the cone of $f[-r]\colon Y_j[-r]\to V$. For every $l$ the map $\Hom(Y_l,Y_j)\to\Hom(Y_l,V[r])$ given by composition with $f$ is injective by~\eqref{eq:orth}. Since $\Hom(Y_l,V[r-1])=0$ by the choice of $r$, the long exact sequence gives $\Hom(Y_l,V_1[r-1])=0$. As this vanishing is preserved under extensions in the first variable, we have $\Hom(\Pi,V_1[r-1])=0$. Thus the map $\Hom(\Pi,Y_j)\to\Hom(\Pi,V[r])$ is injective.

By Step~1 we have $\Hom(\Pi,Y_j[m])=0$ for $m\ne0$. Hence $h(V_1)=h(V)-\dim\Hom(\Pi,Y_j)$ by the long exact sequence. This number is less than $h(V)$, since $\Hom(\Pi_j,Y_j)\ne0$ by Step~1. By induction on $h(V)$ there is a triangle $V_1''\to V_1\to V'\to V_1''[1]$ with $V_1''\in\mathcal{T}$ and $\Hom(Y_i,V'[m])=0$ for all $i$ and $m$. We complete the composite $V\to V_1\to V'$ to a triangle $V''\to V\to V'\to V''[1]$. By the octahedral axiom there is a triangle $Y_j[-r]\to V''\to V_1''\to Y_j[1-r]$, and so $V''\in\mathcal{T}$. This proves the existence of the triangle.

As $B$ is symmetric and $\Pi_i\in\mathcal{T}$ is perfect, $\Hom(V',\Pi_i[m])\iso\Hom(\Pi_i,V'[-m])\dual=0$. So the maps $\Hom(V',\Pi_i''[m-1])\to\Hom(V',Y_i[m])$ are surjective. These spaces are $0$ for $m\ll0$, and $\Pi_i''\in\mathcal{F}$. Therefore $\Hom(V',Y_i[m])=0$ for all $i$ and $m$ by induction on $m$. In particular $\Hom(V',V''[1])=0$, and $V\iso V''\oplus V'$.

\proofstep{Every $V\in\Db(B)$ belongs to $\mathcal{T}$.}
By Step~2 for the $B$-module $B$ we have $B=V''\oplus V'$ with projective modules $V''$ and $V'$ and no nonzero maps between them. As $B$ is indecomposable as an algebra, $V''=0$ or $V'=0$. If $V''=0$, then $\Hom(B,Y_i[m])=0$ for all $m$ and $Y_i=0$, which contradicts~\eqref{eq:orth}. So $B\in\mathcal{T}$. For any $V\in\Db(B)$ and $V'$ as in Step~2 we get $\Hom(B,V'[m])=0$ for all $m$. Hence $V'=0$ and $V\in\mathcal{T}$.
\end{proof}

\subsection{From stable equivalences to derived equivalences}

Let $D$ and $B$ be $k$-algebras.
For $U\in\Db(B)$ and a simple $B$-module $S$ the dimension of $\Hom(U,S[m])$ is the multiplicity of the projective cover of $S$ in the term of degree $-m$ of a minimal projective resolution of $U$. So $U$ is perfect if and only if $\bigoplus_m\Hom(U,V[m])$ has finite dimension for all $V\in\Db(B)$. Hence
\begin{equation}\label{eq:perfect}
\begin{gathered}
 \text{every $k$-linear equivalence $\Db(D)\to\Db(B)$ of triangulated categories}\\
 \text{preserves perfect complexes.}
\end{gathered}
\end{equation}

Let $D$ and $B$ be symmetric $k$-algebras. A \emph{two-sided tilting complex} for $D$ and $B$ is a bounded complex $W$ over $\modc^\flat(D,B)$ with $W\otimes_BW\dual\iso D$ in $\Db(D\otimes_kD^{\op})$ and $W\dual\otimes_DW\iso B$ in $\Db(B\otimes_kB^{\op})$. The following lemma is a consequence of Rickard's theorem on two-sided tilting complexes.

\begin{lemma}\label{lem:twosided}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $B$ be a symmetric $k$-algebra, and let $L$ be a bounded complex of projective $B$-modules such that $\Hom_{\Kh}(L,L[n])=0$ for all $n\ne0$. Suppose that $B$ belongs to the smallest triangulated subcategory of $\Db(B)$ which contains $L$ and is closed under isomorphisms and direct summands. Let $D$ be a symmetric $k$-algebra which is isomorphic to the opposite algebra of $\End_{\Kh}(L)$. Then there is a two-sided tilting complex $W$ for $D$ and $B$ with $W\otimes_BL\iso D$ in $\Db(D)$.
\end{lemma}
\begin{proof}
The complex $L$ is a tilting complex. Indeed, if $C$ is a bounded above complex of $B$-modules with $\Hom(L,C[m])=0$ in the derived category for every $m$, the same holds with $B$ in place of $L$ by the generation hypothesis. Hence $H^m(C)=0$ for all $m$, as required by the criterion in~\cite[Section~5]{Rickard02}. Rickard~\cite[Proposition~3.1, Lemma~3.2 and Theorem~3.3]{Rickard91} uses right modules. We therefore apply these results to $B^{\op}$. The algebras are flat over the field $k$ and coherent since they are finite dimensional. We obtain a complex $V$ of $(B,D)$-bimodules which is isomorphic to $L$ in the derived category of $B$-modules and perfect on each side. Derived tensor product with $V$ gives an equivalence $\Db(D)\to\Db(B)$. In Rickard's convention the endomorphism algebra is $D^{\op}$. Tensoring a right $D^{\op}$-module with the complex corresponds to tensoring a left $D$-module with $V$.

Rickard~\cite[Section~9.1.2]{Rickard98} also uses right modules, and we apply the results to the symmetric algebras $D^{\op}$ and $B^{\op}$. By~\cite[Lemma~9.2.6]{Rickard98} the complex $V$ is isomorphic in the derived category of $(B,D)$-bimodules to a bounded complex over $\modc^\flat(B,D)$. We denote this bounded complex also by $V$, and we let $W=V\dual$. As $B$ and $D$ are symmetric, $W$ belongs to $\Kb(\modc^\flat(D,B))$, and $W\otimes_B-$ is right adjoint to $V\otimes_D-$ by~\cite[Corollary~9.2.5]{Rickard98}. Since $V\otimes_D-$ is an equivalence, the unit $D\to W\otimes_BV$ and the counit $V\otimes_DW\to B$ are quasi-isomorphisms. Both are maps of bimodules by naturality of the adjunction of complexes with respect to right multiplication. Hence $W$ is a two-sided tilting complex, and $W\otimes_BL\iso W\otimes_BV\iso D$.
\end{proof}

\begin{lemma}\label{lem:rickardsimples}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $B$ be a symmetric $k$-algebra and let $Y_1,\dots,Y_n\in\Db(B)$ satisfy~\eqref{eq:orth} and generate $\Db(B)$ as a triangulated category. Then there are a symmetric $k$-algebra $D$ and a two-sided tilting complex $W$ for $D$ and $B$ such that the objects $W\otimes_BY_i$ are the simple $D$-modules up to isomorphism.
\end{lemma}
\begin{proof}
Let $L$ be the direct sum of the complexes constructed by Rickard~\cite[Section~5]{Rickard02} for the objects $Y_i$. By~\cite[Lemmas~5.5 and~5.7]{Rickard02} we may take $L$ bounded with projective terms, and $\Hom_{\Kh}(L,L[m])=0$ for $m\ne0$. By~\cite[Corollary~3.2 and Lemma~5.8]{Rickard02} every nonzero bounded above complex $C$ in the derived category admits a nonzero map $L\to C[m]$ for some $m$. Thus $L$ satisfies the generation condition of Lemma~\ref{lem:twosided} by the criterion in~\cite[Section~5]{Rickard02}. By~\cite[Lemma~5.6]{Rickard02} we have $\dim\Hom(L,Y_i[m])=\delta_{m0}$ for every $i$. The algebra $D=\End_{\Kh}(L)^{\op}$ is symmetric, since the natural duality of~\cite[Corollary~3.2]{Rickard02} gives $D\iso D\dual$ as bimodules. Take $W$ as in Lemma~\ref{lem:twosided}. Then
\begin{equation*}
 H^m(W\otimes_BY_i)\iso\Hom(D,W\otimes_BY_i[m])\iso\Hom(L,Y_i[m]).
\end{equation*}
Thus each $W\otimes_BY_i$ is isomorphic to a one-dimensional module in degree $0$. These modules are pairwise nonisomorphic by~\eqref{eq:orth}. They generate $\Db(D)$. Hence every simple $D$-module occurs among them. Indeed complexes whose cohomology has only these composition factors form a triangulated subcategory.
\end{proof}

Let a stable equivalence of Morita type between two symmetric $k$-algebras $A$ and $B$ be given. Suppose that the images of the simple $A$-modules in $\Dsg(B)$ are represented by objects $Y_1,\dots,Y_n$ of $\Db(B)$ which satisfy~\eqref{eq:orth} and generate $\Db(B)$ as a triangulated category. Using Okuyama's method~\cite{Oku97}, Rickard~\cite[Theorem~6.1]{Rickard02} proved that $A$ and $B$ are then derived equivalent. Holloway~\cite[Theorem~4.4]{Holloway03} considered a block with abelian defect group $P$ and its Brauer correspondent in the normaliser of $P$. Under the same hypotheses on the $Y_i$ Holloway proved that a splendid stable equivalence in the sense of~\cite[Definition~3.1]{Holloway03} lifts to a splendid Rickard equivalence.

Hu and Xi~\cite{HX18} considered finite dimensional algebras $A$ and $B$ that need not be symmetric. For idempotents $e\in A$ and $f\in B$ they gave conditions under which a stable equivalence of Morita type between $A$ and $B$ induces one between $eAe$ and $fBf$, and lifts to a derived equivalence if the induced equivalence does. The supplement uses these results.

In Proposition~\ref{prop:realize} we omit the hypothesis of Rickard and Holloway that the objects $Y_i$ generate $\Db(B)$, since this follows from Proposition~\ref{lem:generate}. We use the construction in the proof of Rickard's theorem~\cite[Theorem~5.1]{Rickard02} to obtain a derived equivalence sending the $Y_i$ to simple modules. We then apply Linckelmann's criterion~\cite[Theorem~2.1(iii)]{Linck96} to a stable equivalence of Morita type which sends simple modules to simple modules.

\begin{lemma}\label{lem:liftstable}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $A$ and $B$ be symmetric $k$-algebras which are indecomposable as algebras and not semisimple, and let $S_1,\dots,S_n$ be the simple $A$-modules up to isomorphism. Let $T$ be a bounded complex over $\modc^\flat(A,B)$ such that $T\dual\otimes_A-$ induces an equivalence $\Dsg(A)\to\Dsg(B)$, and let $Y_1,\dots,Y_n\in\Db(B)$ satisfy~\eqref{eq:orth} and $Y_i\iso T\dual\otimes_AS_i$ in $\Dsg(B)$ for all $i$. Then there is a two-sided tilting complex $X_0$ for $A$ and $B$ with $X_0\iso T$ in $\Dsg(A\otimes_kB^{\op})$ and $X_0\dual\otimes_AS_i\iso Y_i$ in $\Db(B)$ for all $i$.
\end{lemma}
\begin{proof}
Let $\Lambda=A\otimes_kB^{\op}$. By Proposition~\ref{lem:generate}, with $A$ in place of $D$ and with the equivalence induced by $T\dual\otimes_A-$ in place of $\Phi$, the objects $Y_1,\dots,Y_n$ generate $\Db(B)$. Let $D$ and $W$ be as in Lemma~\ref{lem:rickardsimples}, and let $U_i=W\otimes_BY_i$. Then $U_1,\dots,U_n$ are the simple $D$-modules up to isomorphism. The equivalence $W\otimes_B-\otimes_BW\dual$ between the derived categories of bimodules maps $B$ to $D$. Hence $\Zent(B)\iso\Zent(D)$ and $D$ is indecomposable. By~\eqref{eq:perfect} the equivalence $W\otimes_B-$ induces an equivalence $\Dsg(B)\to\Dsg(D)$. As $B$ is not semisimple, $\Dsg(B)\ne0$. So $D$ is not semisimple.

The complex $W\otimes_BT\dual$ over $\modc^\flat(D,A)$ induces an equivalence $\Dsg(A)\to\Dsg(D)$ which maps $S_i$ to $U_i$. By Lemma~\ref{lem:singular}(i) there is a $(D,A)$-bimodule $N$ without nonzero projective direct summands which is isomorphic to $W\otimes_BT\dual$ in $\Dsg(D\otimes_kA^{\op})$. Restriction to either side preserves projectives and hence induces a functor on singularity categories. As $W\otimes_BT\dual$ is perfect on each side, $N$ is $0$ in both $\Dsg(D)$ and $\Dsg(A^{\op})$. Thus $N$ is projective on both sides by Lemma~\ref{lem:singular}(i). By Lemma~\ref{lem:singtensor}(ii) the functors $N\otimes_A-$ and $W\otimes_BT\dual\otimes_A-$ from $\Dsg(A)$ to $\Dsg(D)$ are isomorphic, and the second one is an equivalence. Thus $N\otimes_A-$ induces an equivalence $\smod(A)\to\smod(D)$ by Lemma~\ref{lem:singular}(i), and $N\otimes_AS_i\iso U_i$ in $\smod(D)$ for all $i$. Hence by Lemma~\ref{lem:singular}(iii) $N\otimes_A-$ is a Morita equivalence with inverse $N\dual\otimes_D-$. As no simple $D$-module is projective, the simple $D$-modules $N\otimes_AS_i$ and $U_i$ are isomorphic for all $i$ by~\eqref{eq:quotientiso}.

Let $X_0=N\dual\otimes_DW$. This is a two-sided tilting complex. By Lemma~\ref{lem:singtensor}(i) we have $N\dual\iso T\otimes_BW\dual$ in $\Dsg(A\otimes_kD^{\op})$ and $X_0\iso T\otimes_BW\dual\otimes_DW$ in $\Dsg(\Lambda)$. As $W\dual\otimes_DW\iso B$ in $\Db(B\otimes_kB^{\op})$, it follows that $X_0\iso T$ in $\Dsg(\Lambda)$. For all $i$ we have $X_0\dual\otimes_AS_i\iso W\dual\otimes_DN\otimes_AS_i\iso W\dual\otimes_DU_i\iso Y_i$ in $\Db(B)$.
\end{proof}

\begin{proposition}\label{prop:realize}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $A$ and $B$ be symmetric $k$-algebras which are indecomposable as algebras and not semisimple, and let $S_1,\dots,S_n$ be the simple $A$-modules up to isomorphism. Let $\cX\in\Kb(\smod^\flat(A,B))$ be invertible, let $\hat{\cX}$ be the object of $\Dsg(A\otimes_kB^{\op})$ in Proposition~\textup{\ref{prop:diff}(ii)}, and let $Y_1,\dots,Y_n\in\Db(B)$ satisfy~\eqref{eq:orth} and $Y_i\iso\hat{\cX}\dual\otimes_AS_i$ in $\Dsg(B)$ for all $i$. Then the following hold.
\begin{enumerate}
\item There is, up to homotopy equivalence, exactly one Rickard complex $X$ of $(A,B)$-bimodules with image $\cX$ in $\Kb(\smod^\flat(A,B))$ such that the objects $X\dual\otimes_AS_1,\dots,X\dual\otimes_AS_n$ are isomorphic in $\Db(B)$ to $Y_1,\dots,Y_n$ in some order.
\item For this complex $X$ we have $X\dual\otimes_AS_i\iso Y_i$ in $\Db(B)$ for all $i$. The complex $X$ can be chosen such that $X^m$ is the direct sum of $\cX^m$ and a projective bimodule for all $m$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $T$ be the complex of Proposition~\ref{prop:diff}(i) and $\Lambda=A\otimes_kB^{\op}$.

\proofstep{There is a two-sided tilting complex $X_0$ for $A$ and $B$ with $X_0\iso T$ in $\Dsg(\Lambda)$ and $X_0\dual\otimes_AS_i\iso Y_i$ in $\Db(B)$ for all $i$.}
By Proposition~\ref{prop:diff}(ii) the complex $T$ represents $\hat{\cX}$, and $T\dual\otimes_A-$ induces an equivalence $\Dsg(A)\to\Dsg(B)$. Hence $Y_i\iso T\dual\otimes_AS_i$ in $\Dsg(B)$ for all $i$, and the assertion follows from Lemma~\ref{lem:liftstable}.

\proofstep{There is a bounded complex $X$ over $\modc^\flat(A,B)$ with image $\cX$ such that $X\iso X_0$ in $\Db(\Lambda)$ and $X^m$ is the direct sum of $\cX^m$ and a projective bimodule for all $m$.}
The isomorphism $T\iso X_0$ in $\Dsg(\Lambda)$ is given by morphisms $T\leftarrow U\to X_0$ in $\Db(\Lambda)$ whose cones $L$ and $L'$ are perfect. We represent $L$ and $L'$ by bounded complexes of projective modules. Projective $\Lambda$-modules are injective. Hence the morphism $T\to L$ is given by a chain map. We replace $U$ by the cone of this map shifted by $-1$, which has the terms $T^m\oplus L^{m-1}$. The morphism $L'[-1]\to U$ is given by a chain map, since $L'$ is a complex of projective modules. Let $X$ be its cone. Then $X\iso X_0$ in $\Db(\Lambda)$, and $X$ has the terms $T^m\oplus L^{m-1}\oplus L'^m$ and the same image as $T$.

\proofstep{Let $X$ be the complex of Step~\textup{2}, and let $X'$ be a two-sided tilting complex for $A$ and $B$ with image $\cX$ in $\Kb(\smod^\flat(A,B))$ and with $X'^{\vee}\otimes_AS_i\iso Y_i$ in $\Db(B)$ for all $i$. Then $X'\otimes_BX\dual\hs A$.}
Let $V$ be a minimal complex which is homotopy equivalent to $X'\otimes_BX\dual$. Its image in $\Kb(\smod^\flat(A,A))$ is minimal and isomorphic to $\cX\otimes_B\cX\dual\iso A$. Hence $V^m$ is projective for $m\ne0$. As $X\iso X_0$ in $\Db(\Lambda)$, we have $X\dual\otimes_AS_i\iso Y_i$, and
\begin{equation*}
 V\otimes_AS_i\iso X'\otimes_BY_i\iso X'\otimes_BX'^{\vee}\otimes_AS_i\iso S_i
\end{equation*}
in $\Db(A)$ for all $i$. Tensoring a composition series of the left regular module with $V$ gives a filtration of $V$ with quotients $V\otimes_AS_i$, since each term of $V$ is projective as a right $A$-module. So the cohomology of $V\iso V\otimes_AA$ is concentrated in degree $0$. Suppose that $V$ has a nonzero term in a negative degree, and let $m$ be the least such degree. Then $V^m\to V^{m+1}$ is injective, and it splits, since the projective module $V^m$ is injective. Suppose that $V$ has a nonzero term in a positive degree, and let $m$ be the largest such degree. Then $V^{m-1}\to V^m$ is surjective, and it splits, since $V^m$ is projective. Both contradict the minimality of $V$. Therefore $V$ is a bimodule in degree $0$. The complex $X$ is a two-sided tilting complex, since $X\iso X_0$ in $\Db(\Lambda)$, and so is $X'$ by hypothesis. Hence $V\otimes_A-$ is an equivalence of derived categories of bimodules, and $\End(V)\iso\End(A)=\Zent(A)$ is local. So $V$ is indecomposable. The bimodule $A$ is not projective, since $A$ is not semisimple. As $V\iso A$ in $\smod^\flat(A,A)$, we have $V\iso A$ as bimodules.

\proofstep{The complex $X$ of Step~\textup{2} is a Rickard complex with the properties in the proposition, and every complex with these properties is homotopy equivalent to $X$.}
By Step~3 for $X'=X$ we have $X\otimes_BX\dual\hs A$. By Lemma~\ref{lem:oneside} we then have $X\dual\otimes_AX\hs B$. Hence $X$ is a Rickard complex with the properties in the proposition. Let $X'$ be another Rickard complex with image $\cX$, and let $X'^{\vee}\otimes_AS_i\iso Y_{\varrho(i)}$ for a permutation $\varrho$ of $\{1,\dots,n\}$ and all $i$. By Proposition~\ref{prop:diff}(ii) we have $\hat{\cX}\dual\otimes_AS_i\iso Y_{\varrho(i)}\iso\hat{\cX}\dual\otimes_AS_{\varrho(i)}$ in $\Dsg(B)$. Hence $S_i$ and $S_{\varrho(i)}$ are isomorphic in $\smod(A)$ by Lemma~\ref{lem:singular}(i), since $\hat{\cX}\dual\otimes_A-$ is an equivalence. As they are simple and not projective, $\varrho(i)=i$. Therefore $X'\hs X'\otimes_BX\dual\otimes_AX\hs X$ by Step~3.
\end{proof}

\subsection{Lifting to splendid Rickard complexes}

\begin{lemma}\label{lem:barcx}
Assume the notation~\eqref{eq:notation}, and let $Z<P$ be a central subgroup of $G$. Let $\cP_{>Z}(A,B)$ be the quotient category of Section~\ref{sec:glue}, and let $\bar{A}=A\otimes_{kZ}k$ and $\bar{B}=B\otimes_{kZ}k$. Then the following hold.
\begin{enumerate}
\item The algebras $\bar{A}$ and $\bar{B}$ are symmetric, indecomposable as algebras and not semisimple.
\item The functor $M\mapsto M\otimes_{kZ}k$ from $\cP_{>Z}(A,B)$ to $\smod^\flat(\bar{A},\bar{B})$ is defined, and it is compatible with tensor products and duals. If $\cX\in\Kb(\cP_{>Z}(A,B))$ is invertible, then $\bar{\cX}=\cX\otimes_{kZ}k$ is invertible in $\Kb(\smod^\flat(\bar{A},\bar{B}))$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By Lemma~\ref{lem:quotient} $\bar{A}$ and $\bar{B}$ are block algebras of $k[G/Z]$ and $k[H/Z]$ with the defect group $P/Z$. Hence they are symmetric and indecomposable, and they are not semisimple since $P/Z\ne1$.

(ii) The functor $M\mapsto M\otimes_{kZ}k$ sends projective modules over $A\otimes_{kZ}B^{\op}$ to projective $(\bar{A},\bar{B})$-bimodules and preserves projectivity on each side. It commutes with tensor products since the two actions of $Z$ agree. It commutes with duals since the norm induces an isomorphism from coinvariants to invariants on modules free over $kZ$, as observed after~\eqref{eq:centralbar}. The same holds for the pairs $(A,A)$ and $(B,B)$, and the bimodules $A$ and $B$ are mapped to $\bar{A}$ and $\bar{B}$. Hence invertibility is preserved.
\end{proof}

\begin{theorem}\label{th:reduce}
Assume the notation~\eqref{eq:notation}, and let $Z$ and $\Gamma$ be as in~\eqref{eq:gluenotation} with $Z<P$. Suppose that $\cX\in\Kb(\cP_{>Z}(A,B))$ is normalised, invertible and $\Gamma$-invariant in the sense of Section~\ref{sec:glue}. Let $\bar{A}$, $\bar{B}$ and $\bar{\cX}$ be as in Lemma~\textup{\ref{lem:barcx}}, and let $W$ be the object of $\Dsg(\bar{A}\otimes_k\bar{B}^{\op})$ of Proposition~\textup{\ref{prop:diff}(ii)} for $\bar{\cX}$. Let $S_1,\dots,S_n$ be the simple $\bar{A}$-modules up to isomorphism and let $Y_1,\dots,Y_n\in\Db(\bar{B})$. Suppose that the $Y_l$ satisfy~\eqref{eq:orth} and $Y_l\iso W\dual\otimes_{\bar{A}}S_l$ in $\Dsg(\bar{B})$ for all $l$. Suppose also that $\Gamma$ permutes their isomorphism classes, where $\gamma\in\Gamma$ acts as the twist by the ring automorphism of $\bar{B}$ induced by $\gamma$. Then there is, up to homotopy equivalence, exactly one normalised splendid Rickard complex $X\in\Kb(\cP_Z(A,B))$ with image $\cX$ in $\Kb(\cP_{>Z}(A,B))$ such that
\begin{equation*}
 (X\otimes_{kZ}k)\dual\otimes_{\bar{A}}S_l\iso Y_l\quad\text{in }\Db(\bar{B})\quad\text{for all }l.
\end{equation*}
Moreover $X$ is $\Gamma$-invariant.
\end{theorem}
\begin{proof}
Let $i$ and $j$ be source idempotents for $(P,e)$ in $G$ and in $H$, and let $\bar{X}$ be the complex of Proposition~\ref{prop:realize} for $\bar{\cX}$ and the $Y_l$. We choose it such that $\bar{X}^m$ is the direct sum of $\bar{\cX}^m$ and a projective $(\bar{A},\bar{B})$-bimodule for all $m$. Every projective $(\bar{A},\bar{B})$-bimodule is a direct summand of a direct sum of copies of $(Ai\otimes_{kZ}jB)\otimes_{kZ}k$, since $AiA=A$ and $BjB=B$ by Lemma~\ref{lem:source}(iii). As $Ai\otimes_{kZ}jB\in\cP_Z(A,B)$ by Lemma~\ref{lem:generators}(i), the terms of $\bar{X}$ belong to the category $\bar{\cP}$ of Corollary~\ref{cor:liftZ}. By this corollary there is a splendid Rickard complex $X\in\Kb(\cP_Z(A,B))$ with $X\otimes_{kZ}k\hs\bar{X}$.

Let $U$ be the image of $X$ in $\Kb(\cP_{>Z}(A,B))$. By Lemma~\ref{lem:free}(ii) the reduction of $\cP_{>Z}(A,B)$ embeds fully faithfully in $\smod^\flat(\bar{A},\bar{B})$. The reductions of $U$ and $\cX$ are isomorphic in $\Kb(\smod^\flat(\bar{A},\bar{B}))$ by the choice of $\bar{X}$. By invertibility of $\bar{\cX}$ we have $\Hom_{\Kh}(\bar{\cX},\bar{\cX}[1])\iso\Hom_{\Kh}(\bar{B},\bar{B}[1])=0$ over $\smod^\flat$. Hence $U\iso\cX$ by Lemma~\ref{lem:lift}(iii). As $Z<P$, it follows that $X_P\hs\cX_P$ as complexes of $kJ_P$-modules, and $X$ is normalised.

Let $X'$ be another splendid Rickard complex in $\Kb(\cP_Z(A,B))$ with image $\cX$ and $(X'\otimes_{kZ}k)\dual\otimes_{\bar{A}}S_l\iso Y_l$ for all $l$. Then $X'\otimes_{kZ}k$ is a Rickard complex with image $\bar{\cX}$. So $X'\otimes_{kZ}k\hs\bar{X}$ by Proposition~\ref{prop:realize}, and $X'\hs X$ by Corollary~\ref{cor:liftZ}.

Let $\gamma\in\Gamma$. As $\cX$ is $\Gamma$-invariant, the complex $\via{\gamma}{\bar{X}}$ has the image $\via{\gamma}{\bar{\cX}}\iso\bar{\cX}$. We have $(\via{\gamma}{\bar{X}})\dual\otimes_{\bar{A}}\via{\gamma}{S_l}\iso\via{\gamma}{Y_l}$ for all $l$, and $\gamma$ permutes the simple $\bar{A}$-modules up to isomorphism. By hypothesis it also permutes the isomorphism classes of the objects $Y_l$. Hence $\via{\gamma}{\bar{X}}\hs\bar{X}$ by Proposition~\ref{prop:realize}, and $\via{\gamma}{X}\hs X$ by Corollary~\ref{cor:liftZ}.
\end{proof}

\begin{corollary}\label{cor:laststep}
Assume the notation~\eqref{eq:notation} with $P\ne1$, and let $Z$ and $\Gamma$ be as in~\eqref{eq:allgamma}. Let $T$ be a bounded complex over $\cP_1(A,B)$ whose image in $\Kb(\cP_{>1}(A,B))$ is normalised and $\Gamma$-invariant in the sense of Section~\ref{sec:glue}. Suppose that $T_Q=e_QT(\DD Q)f_Q$ is a Rickard complex of $(A_Q,B_Q)$-bimodules for all $1<Q\le P$. Let $S_1,\dots,S_n$ be the simple $A$-modules up to isomorphism. The group $\Gamma$ acts on the isomorphism classes in $\Db(B)$ by twists through its restrictions to $B$. Suppose that there are $Y_1,\dots,Y_n\in\Db(B)$ which satisfy~\eqref{eq:orth} and $Y_l\iso T\dual\otimes_AS_l$ in $\Dsg(B)$ for all $l$ and whose isomorphism classes are permuted by $\Gamma$. Then there is a normalised splendid Rickard complex $X$ of $(A,B)$-bimodules such that $\via{\gamma}{X}\hs X$ for all $\gamma\in\Gamma$, $X\dual\otimes_AS_l\iso Y_l$ in $\Db(B)$ for all $l$, and $X_Q\hs T_Q$ for $1<Q\le P$. In particular~\eqref{eq:strong} holds for $b$.
\end{corollary}
\begin{proof}
The image $\cX$ of $T$ in $\Kb(\cP_{>1}(A,B))$ is invertible by Proposition~\ref{prop:unique}(i). For $Z=1$ we have $\bar{A}=A$ and $\bar{B}=B$, and $T$ is a complex over $\modc^\flat(A,B)$ with image $\bar{\cX}$ in $\Kb(\smod^\flat(A,B))$. Hence $T$ represents the object $W$ in Theorem~\ref{th:reduce} by Proposition~\ref{prop:diff}(ii). Thus by Theorem~\ref{th:reduce} there is a normalised splendid Rickard complex $X$ of $(A,B)$-bimodules with image $\cX$ such that $\via{\gamma}{X}\hs X$ for all $\gamma\in\Gamma$ and $X\dual\otimes_AS_l\iso Y_l$ for all $l$. As $X$ and $T$ have isomorphic images in $\Kb(\cP_{>1}(A,B))$, we have $X_Q\hs T_Q$ for $1<Q\le P$. Hence~\eqref{eq:strong} holds for $b$ by~\eqref{eq:fixe}.
\end{proof}

\subsection{Complexes with trivial action of a cyclic factor}

In the rest of this section the letter $T$ denotes a cyclic group. We use the following notation.
\begin{equation}\label{eq:cyclicnotation}
\begin{gathered}
 \text{$T=\langle t_0\rangle$ is a cyclic $p$-group of order $N>1$ and $t=t_0-1\in kT$,}\\
 \text{$B_0$ is a symmetric $k$-algebra, $B=kT\otimes_kB_0$, and $\Inf\colon\Db(B_0)\to\Db(B)$ is}\\
 \text{the functor given by the homomorphism $B\to B/tB=B_0$.}
\end{gathered}
\end{equation}
Hence $kT=k[t]/(t^N)$.

\begin{lemma}\label{lem:inflate}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Assume the notation~\eqref{eq:cyclicnotation}, and let $q\colon\Db(B)\to\Dsg(B)$ be the quotient functor. Then the following hold.
\begin{enumerate}
\item For all $Y,Y'\in\Db(B_0)$ and $n\in\ZZ$ the map $\Hom(\Inf Y,\Inf Y'[n])\to\Hom(q\Inf Y,q\Inf Y'[n])$ induced by $q$ is injective.
\item For all $Y,Y'\in\Db(B_0)$ and $n\in\ZZ$ we have $\Hom(\Inf Y,\Inf Y'[n])\iso\bigoplus_{m\ge0}\Hom(Y,Y'[n-m])$, and the maps in the summands with $m\ge1$ become $0$ in $\Db(B_0)$ after restriction to $B_0$.
\item Let $W_1,\dots,W_s$ be $B$-modules with $\dim\sHom_B(W_i,W_j)=\delta_{ij}$ for all $i$ and $j$, and let $Y_1,\dots,Y_s\in\Db(B_0)$ with $q\Inf Y_i\iso W_i$ for all $i$. Then the objects $\Inf Y_i$ satisfy~\eqref{eq:orth}.
\item Let $X\in\Db(B)$ with $\End(X)=k$ and $\Hom(X,X[n])=0$ for all $n<0$, and let $Y$ be the restriction of $X$ to $B_0$. Then $X\iso\Inf Y$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $f\colon\Inf Y\to\Inf Y'[n]$ be a morphism in $\Db(B)$. If $q(f)=0$, then $f$ is a composite $\Inf Y\to L\to\Inf Y'[n]$ with a bounded complex $L$ of projective $B$-modules. These modules are injective, since $B$ is symmetric. Hence both maps are given by chain maps. The terms of $\Inf Y$ are annihilated by $t$. Therefore the image of the first map lies in $\{l\in L:tl=0\}=t^{N-1}L$, and the second one maps $t^{N-1}L$ to $0$.

(ii) In the proofs of (ii) and (iv) we compute $\RHom$ using projective resolutions bounded above in the first variable. The resulting complexes are bounded below but need not be bounded above. The first statement follows from $\dim\Ext^m_{kT}(k,k)=1$ for $m\ge0$ and
\begin{equation*}
 \RHom_B(k\otimes_kY,k\otimes_kY')\iso\RHom_{kT}(k,k)\otimes_k\RHom_{B_0}(Y,Y') .
\end{equation*}
For $m\ge1$ the restriction of $\Ext^m_{kT}(k,k)$ to the trivial group is $0$.

(iii) By (i) and (ii) for $n=0$ we have $\sum_{m\ge0}\dim\Hom(Y_i,Y_j[-m])\le\delta_{ij}$. For $i=j$ the identity contributes to $m=0$. Hence $\Hom(Y_i,Y_j[-m])=0$ for all $m\ge1$ and all $i,j$, and the statement follows from (ii) for $n\le0$.

(iv) The central element $t_0$ of $B$ acts trivially on $X$ in $\Db(B)$, since it has $p$-power order and $\End(X)^\times=k^\times$. The map $g\otimes x\mapsto g\otimes gx$ for $g\in T$ is an isomorphism from $B\otimes_{B_0}Y$ to $kT\otimes_kX$ with diagonal action of $T$. Since every composition factor of $kT$ is isomorphic to the trivial module, this object is an iterated extension of copies of $X$. Let $M=\RHom_{B_0}(Y,X)$, with $T$ acting through its action on $X$. By adjunction, and since $\Hom(X,X[n])=0$ for $n<0$, we have
\begin{equation*}
 H^n(M)=\Hom_{\Db(B_0)}(Y,Y[n])\iso\Hom_{\Db(B)}(B\otimes_{B_0}Y,X[n])=0\qquad(n<0).
\end{equation*}
By adjunction $\RHom_B(\Inf Y,X)\iso\RHom_{kT}(k,M)$. Since $H^n(M)=0$ for $n<0$, truncation at degree $0$ gives $H^0(\RHom_{kT}(k,M))\iso H^0(M)^T$. Hence $\Hom_{\Db(B)}(\Inf Y,X)=H^0(\RHom_{kT}(k,M))=H^0(M)^T=H^0(M)$, where the last equality holds since $t_0$ acts on $X$ as the identity. Under adjunction the map to $H^0(M)$ is restriction to $B_0$, since the augmentation of a projective resolution of $k$ over $kT$ splits up to homotopy over $k$. Thus the identity of $Y$ is the restriction of a morphism $\Inf Y\to X$ in $\Db(B)$. Its cone has zero cohomology. Hence the morphism is an isomorphism.
\end{proof}

\begin{proposition}\label{lem:expand}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Assume the notation~\eqref{eq:cyclicnotation}, and let $q\colon\Db(B)\to\Dsg(B)$ be the quotient functor. Let $W$ be an indecomposable $B$-module with $\sEnd_B(W)=k$ whose restriction to $B_0$ is not projective. Then there is, up to isomorphism, exactly one $X\in\Db(B)$ with $qX\iso W$, $\End(X)=k$ and $\Hom(X,X[n])=0$ for all $n<0$. Moreover there is $Y\in\Db(B_0)$ with $X\iso\Inf Y$.
\end{proposition}
\begin{proof}
We prove the uniqueness of $X$ first. By Lemma~\ref{lem:inflate}(iv) two such objects are of the form $\Inf Y$ and $\Inf Y'$. Let $r\ge1$ and let $f\colon\Inf Y'\to\Inf Y$ belong to the summand $\Hom(Y',Y[-r])$ in Lemma~\ref{lem:inflate}(ii). Then its restriction to $B_0$ is $0$. If $f\ne0$, then $q(f)\ne0$ by Lemma~\ref{lem:inflate}(i), and $q(f)$ is an isomorphism, since $\sEnd_B(W)=k$. Since $B$ is free over $B_0$, restriction preserves perfect complexes. Thus the restriction of $W$ to $B_0$ is $0$ in the stable category, which contradicts the hypothesis. Hence $\Hom(Y',Y[-r])=0$ for all $r\ge1$, and $\Hom(\Inf Y',\Inf Y[m])=0$ for all $m<0$ by Lemma~\ref{lem:inflate}(ii). Exchanging $Y$ and $Y'$, we obtain $\Hom(\Inf Y,\Inf Y'[m])=0$ for all $m<0$. By Lemma~\ref{lem:qmaps} an isomorphism $q\Inf Y\iso q\Inf Y'$ and its inverse are the images of maps $g\colon\Inf Y\to\Inf Y'$ and $g'\colon\Inf Y'\to\Inf Y$. By Lemma~\ref{lem:inflate}(i) $g'g=1$ and $gg'=1$.

We prove the existence of $X$. By Lemma~\ref{lem:inflate}(iii) for $s=1$ it is enough to find $Y\in\Db(B_0)$ with $q\Inf Y\iso W$. Let $x\in\End_{B_0}(W)$ be the action of $t$. We shall grade $W$ so that $x$ has degree $1$ and the terms of nonzero degree are projective over $B_0$. Since $x^N=0$, we can then use $x$ and $x^{N-1}$ alternately as the differentials of $Y$.

Let $J$ be the ideal of $\End_{B_0}(W)$ consisting of the maps which factor through projective $B_0$-modules. For $h\in\End_{B_0}(W)$ define $\partial h=xh-hx$. As $N$ is a power of $p$, we have
\begin{equation}\label{eq:partial}
 \partial^N=0,\qquad\partial^{N-1}h=\sum_{l=0}^{N-1}x^lhx^{N-1-l}.
\end{equation}

\proofstep{We have $x\in J$, the kernel of $\partial^{N-1}$ on $J$ is $\partial J$, and all elements of $J\cap\End_B(W)$ are nilpotent.}
The group $T$ acts on $J$ by conjugation, and the fixed points form the ideal $J^T=J\cap\End_B(W)$ of the local algebra $\End_B(W)$. Since $W$ is not projective over $B_0$, the ideal $J^T$ does not contain $1$. Hence every element of $J^T$ is nilpotent. Let $J_0$ be the ideal of $\End_B(W)$ of the maps which factor through projective $B$-modules. It is the radical of $\End_B(W)$, since $\sEnd_B(W)=k$. Let $\beta\alpha\in J_0$, where $\alpha\colon W\to kT\otimes_kP_1$ and $\beta\colon kT\otimes_kP_1\to W$ are $B$-linear and $P_1$ is a projective $B_0$-module. The identity of $kT\otimes_kP_1$ is $\Tr_1^T(\pi)$, where $\pi$ is the projection onto $1\otimes P_1$ with kernel $\bigoplus_{1\ne g\in T}g\otimes P_1$. So $\beta\alpha=\Tr_1^T(\beta\pi\alpha)$ with $\beta\pi\alpha\in J$. Hence
\begin{equation*}
 J_0\subseteq\Tr_1^T(J)\subseteq J^T\subseteq J_0 .
\end{equation*}
If the $kT$-module $J$ had an indecomposable direct summand $J_1$ which is not projective, then $\Tr_1^T(J_1)=t^{N-1}J_1=0\ne J_1^T$. So $J$ is a projective $kT$-module, and the kernel of $t^{N-1}$ on $J$ is $tJ$. For $h\in J$ we have $t\cdot h=t_0ht_0^{-1}-h=\partial(h)t_0^{-1}$, and right multiplication by $t_0^{-1}$ is a bijection of $J$ which commutes with $\partial$. Therefore the powers of $\partial$ and of $t$ have the same kernels and the same images on $J$. The map $x$ is a nilpotent element of $\End_B(W)$. Hence $x\in J_0\subseteq J$.

\proofstep{There are $B_0$-submodules $U^l$ of $W$, $l\in\ZZ$, such that $W=\bigoplus_lU^l$, $xU^l\subseteq U^{l+1}$ for all $l$, and $U^l$ is a projective $B_0$-module for $l\ne0$.}
For $\lambda\in k^\times$ and $h\in J$ let $\partial_\lambda h=\lambda xh-hx$. Left and right multiplication by $x$ on $J$ commute, $x^N=0$ and $N$ is a power of $p$. Hence $\partial_\lambda^N=0$. Therefore the rank of $\partial_\lambda$ is at most $r=\frac{N-1}{N}\dim J$. Equality holds if and only if all Jordan blocks of $\partial_\lambda$ have size $N$, that is, if and only if the kernel of $\partial_\lambda^{N-1}$ on $J$ is $\partial_\lambda J$. By Step~1 the rank of $\partial_1=\partial$ is $r$. The minors of size $r$ of a matrix of $\partial_\lambda$ are polynomials in $\lambda$, and one of them is not $0$ at $\lambda=1$. Hence the rank of $\partial_\lambda$ is $r$ for all but finitely many $\lambda$. Since $k$ contains finite subfields of arbitrarily large order, we can choose such a $\lambda$ of order $s>\dim W$. By Step~1 $x\in J$, and $\partial_\lambda^{N-1}x$ is a multiple of $x^N=0$. Hence there is $h\in J$ with $\lambda xh-hx=(\lambda-1)x$, and $g=1-h$ satisfies $gx=\lambda xg$.

Let $W_\mu$ be the generalised eigenspace of $g$ for $\mu\in k$. It is a $B_0$-submodule, and $xW_\mu\subseteq W_{\lambda\mu}$, since $(g-\lambda\mu)x=\lambda x(g-\mu)$. If $\mu\ne1$, then $1-g=h\in J$ is invertible on $W_\mu$, and therefore $W_\mu$ is a projective $B_0$-module. For each orbit of $\langle\lambda\rangle$ on $k$ the sum of the $W_\mu$ with $\mu$ in this orbit is a direct summand of the $B$-module $W$. As $W$ is indecomposable and its restriction to $B_0$ is not projective, $W=\bigoplus_{\mu\in\langle\lambda\rangle}W_\mu$ and $W_1\ne0$. Since $s>\dim W$, there is $l_0$ with $-s<l_0<0$ and $W_{\lambda^{l_0}}=0$. Let $U^l=W_{\lambda^l}$ for $l_0<l<l_0+s$ and $U^l=0$ for the other integers $l$.

\proofstep{The map $x\colon U^l\to U^{l+1}$ is bijective if $l\not\equiv0,-1$ modulo $N$.}
Fix such an $l$, and for every integer $r$ let $e_r$ be the projection onto the sum of the $U^m$ with $m\equiv r$ modulo $N$. By~\eqref{eq:partial} we have $\partial^{N-1}e_r=x^{N-1}$, since on $U^m$ just one index $i$ with $0\le i<N$ satisfies $m+N-1-i\equiv r$ modulo $N$. Both $e_l$ and $e_{l+1}$ belong to $J$ by Step~2. By Step~1 there is $h\in J$ with $xh-hx=e_l-e_{l+1}$. We may replace $h$ by its component of degree $-1$ with respect to the grading $W=\bigoplus_mU^m$, since $J$ is an ideal, $x$ has degree $1$ and $e_l-e_{l+1}$ has degree $0$. Then
\begin{equation*}
 a=hx+e_l=xh+e_{l+1}
\end{equation*}
commutes with $x$, since $xe_l=e_{l+1}x$. Hence $a$ is nilpotent by Step~1. Now $hx$ on $U^l$ and $xh$ on $U^{l+1}$ are both given by $a-1$. Therefore both are invertible.

\proofstep{Let $Y$ be the complex with $Y^{2n}=U^{nN}$ and $Y^{2n+1}=U^{nN+1}$ for $n\in\ZZ$, whose differential $d$ is given by $x$ on $Y^{2n}$ and by $x^{N-1}$ on $Y^{2n+1}$. Then $W\iso q\Inf Y$.}
Let $r_{2n}=nN$, $r_{2n+1}=nN+1$ and $a_j=r_{j+1}-r_j$. Then $Y^j=U^{r_j}$ and $d^j=x^{a_j}$, with $d^{j+1}d^j=x^N=0$. We write $C^{\le0}$ for the quotient of a complex $C$ by its subcomplex of terms in positive degrees. Let $F$ be the complex of $kT$-modules with $F^i=kT$ and differential $(-1)^{i+1}t^{a_{-i-1}}$ for all $i\in\ZZ$. Since $a_j+a_{j+1}=N$ and $a_0=1$, $F$ is acyclic and $F^{\le0}$ is a resolution of $k$.

Let $E=F\otimes_kY$. As $Y$ is bounded, $E$ is acyclic. Thus $E^{\le0}$ represents the cokernel of $E^{-1}\to E^0$ in degree $0$. The differential on $F^{-j-1}\otimes_kY^j$ gives the relations $t^{a_j}\otimes y=1\otimes d^jy$ for $y\in Y^j$. Hence $1\otimes y\mapsto y$ defines a $B$-linear map from the cokernel to $W$. The elements $t^l\otimes y$ with $0\le l<a_j$ span the cokernel. By Step~3 the maps $x^l\colon Y^j\to U^{r_j+l}$ are isomorphisms for these $l$. Since the intervals $r_j\le m<r_{j+1}$ partition $\ZZ$, the map is an isomorphism.

Let $C=F^{\le0}\otimes_kY$, which represents $\Inf Y$. The kernels of the projections $E^{\le0}\to C^{\le0}$ and $C\to C^{\le0}$ are bounded complexes. In each degree the first kernel is the sum of the terms $F^i\otimes_kY^j$ with $i>0$ and $i+j\le0$. The second consists of the terms with $i\le0$ and $i+j>0$. In both cases $j\ne0$. Hence these terms are projective over $B$ by Step~2. Since $Y$ is bounded, the complexes $E^{\le0}$, $C$ and $C^{\le0}$ agree in all sufficiently small degrees, and their cohomology is bounded. Hence for a sufficiently small integer $m$ the canonical truncations $\tau_{\ge m}$ of these complexes are bounded and isomorphic to them in the derived category, and the projections between the truncations have the same kernels as before. The projections therefore become isomorphisms in $\Dsg(B)$, and $W\iso q\Inf Y$.
\end{proof}

\subsection{Cyclic defect groups and fixed points of the inertial quotient}

\begin{theorem}\label{th:cyclicstep}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $V\ne1$ be a finite abelian $p$-group, $E_0\le\Aut(V)$ with $p\nmid|E_0|$ and $\alpha\in H^2(E_0,k^\times)$. Suppose that $V$ is cyclic or that $\Cent_V(E_0)\ne1$. Let $B$ be a $k$-algebra which is Morita equivalent to the twisted group algebra $k_\alpha[V\rtimes E_0]$ of Section~\ref{sec:blocks}, and let $q\colon\Db(B)\to\Dsg(B)$ be the quotient functor. Let $A$ be a symmetric $k$-algebra which is indecomposable as an algebra and not semisimple, let $S_1,\dots,S_n$ be the simple $A$-modules up to isomorphism, and let $\Phi\colon\Dsg(A)\to\Dsg(B)$ be a $k$-linear equivalence of triangulated categories. Then there are $Y_1,\dots,Y_n\in\Db(B)$ such that the following hold.
\begin{enumerate}
\item The objects $Y_1,\dots,Y_n$ satisfy~\eqref{eq:orth}, and $qY_i\iso\Phi(S_i)$ for all $i$.
\item If $\gamma$ is a ring automorphism of $B$ which induces an automorphism of $k$, and $\pi$ is a permutation of $\{1,\dots,n\}$ with $\via{\gamma}{\Phi(S_i)}\iso\Phi(S_{\pi(i)})$ for all $i$, then $\via{\gamma}{Y_i}\iso Y_{\pi(i)}$ for all $i$.
\end{enumerate}
\end{theorem}
\begin{proof}
The twisted group algebra $k_\alpha[V\rtimes E_0]$ is symmetric, and so is $B$. Let $W_i$ be the indecomposable nonprojective $B$-module with $W_i\iso\Phi(S_i)$ in the stable category. As no $S_i$ is projective, we have $\dim\sHom_B(W_i,W_j)=\dim\sHom_A(S_i,S_j)=\delta_{ij}$ for all $i$ and $j$.

\proofcase{$V$ is cyclic.}
Let $N=|V|$. The group $\Aut(V)$ is a $p$-group if $p=2$ and cyclic if $p$ is odd. Hence $E_0$ is cyclic, and $H^2(E_0,k^\times)=k^\times/(k^\times)^{|E_0|}=0$. So the class $\alpha$ is trivial, and $k_\alpha[V\rtimes E_0]$ is isomorphic to $k[V\rtimes E_0]$. By \cite[Theorem~11.3.2]{Linck18} all indecomposable $k[V\rtimes E_0]$-modules are uniserial, and the projective ones have length $N$. By Morita equivalence the same holds for $B$.

For $W_i$ of length at most $N/2$ let $U_i=W_i$ and $\varepsilon_i=0$. Otherwise let $U_i$ be the cokernel of an injective hull of $W_i$ and $\varepsilon_i=1$. In both cases $U_i$ is uniserial of length at most $N/2$ and $U_i\iso W_i[\varepsilon_i]$ in the stable category. Let $Y_i=U_i[-\varepsilon_i]$. Then $qY_i\iso W_i$. A map $U_i\to U_j$ which factors through a projective module factors through the projective cover $U\to U_j$. The module $U$ is uniserial of length $N$. Hence the kernel of $U\to U_j$ has length at least $N/2$ and contains the image of $U_i$. So $\Hom_B(U_i,U_j)=\sHom_B(U_i,U_j)$.

We verify~\eqref{eq:orth}. Let $r\le0$ and $m=r+\varepsilon_i-\varepsilon_j\le1$. Then $\Hom(Y_i,Y_j[r])=\Hom(U_i,U_j[m])$. If $m<0$, then this space is $0$, and $i\ne j$ if $r=0$. Suppose now that $m\in\{0,1\}$. For $m=0$ the calculation of $\Hom_B(U_i,U_j)$ applies, and for $m=1$ we use Lemma~\ref{lem:qmaps} for the modules $U_i$ and $U_j$. In both cases the space is isomorphic to $\sHom_B(U_i,U_j[m])\iso\sHom_B(W_i,W_j[r])$. For $r=0$ its dimension is $\delta_{ij}$. If $r<0$, then $m\ge0$ forces $r=-1$, $\varepsilon_i=1$ and $\varepsilon_j=0$. Hence $i\ne j$, and by~\eqref{eq:tate} the space is dual to $\sHom_B(W_j,W_i)=0$.

Let $\gamma$ and $\pi$ be as in the theorem. The twist by $\gamma$ preserves injective hulls and the lengths of modules. Since $\via{\gamma}{W_i}\iso W_{\pi(i)}$, we have $\via{\gamma}{U_i}\iso U_{\pi(i)}$, $\varepsilon_i=\varepsilon_{\pi(i)}$ and $\via{\gamma}{Y_i}\iso Y_{\pi(i)}$.

\proofcase{$V$ is not cyclic and $\Cent_V(E_0)\ne1$.}
Assertion~(i) is invariant under Morita equivalence. Hence we first assume $B=k_\alpha[V\rtimes E_0]$. By coprime action $V=\Cent_V(E_0)\times[V,E_0]$. Let $T\ne1$ be a cyclic direct factor of $\Cent_V(E_0)$. Then $V=T\times V_1$ with an $E_0$-stable subgroup $V_1$, and $B=kT\otimes_kB_0$ with the symmetric algebra $B_0=k_\alpha[V_1\rtimes E_0]$. We claim that the restriction of $W_j$ to $B_0$ is not projective for any $j$.

Suppose that $W=W_j$ is projective over $B_0$. We let $T$ act diagonally on $kT\otimes_kW$ and $B_0$ on the factor $W$. The map $g\otimes w\mapsto g\otimes g^{-1}w$ for $g\in T$ is an isomorphism from this module to the projective $B$-module $B\otimes_{B_0}W$. So the exact sequence $0\to k\to kT\to kT\to k\to0$ of $kT$-modules, tensored with $W$, shows that $W\iso W[2]$ in the stable category. Hence $S_j\iso S_j[2]$ in the stable category of $A$. For $i\ne j$ it follows from~\eqref{eq:tate} that $\Ext^1_A(S_i,S_j)$ is dual to $\sHom_A(S_j,S_i[-2])\iso\sHom_A(S_j,S_i)=0$ and $\Ext^1_A(S_j,S_i)$ is dual to $\sHom_A(S_i,S_j[-2])\iso\sHom_A(S_i,S_j)=0$. Thus in the quiver of $A$ there is no arrow in either direction between the vertex of $S_j$ and that of any other simple module. The quiver is connected since $A$ is indecomposable as an algebra. Hence $S_j$ is the only simple $A$-module up to isomorphism.

It follows that $S_j$ generates $\Dsg(A)$, and hence $W$ generates $\Dsg(B)$. Restriction to $B_0$ preserves projectives and induces a triangulated functor $\Dsg(B)\to\Dsg(B_0)$. It maps $W$ to $0$. Hence the functor is zero. But $B_0\otimes_{kV_1}k$ is not projective, since $V_1\ne1$ and its restriction to $V_1$ is a direct sum of copies of $k$. Its inflation to $B$ therefore has nonzero image under restriction to $\Dsg(B_0)$, a contradiction.

By Proposition~\ref{lem:expand} for each $i$ there is, up to isomorphism, exactly one $Y_i\in\Db(B)$ with
\begin{equation}\label{eq:characterised}
 qY_i\iso W_i,\qquad\End(Y_i)=k,\qquad\Hom(Y_i,Y_i[r])=0\quad(r<0),
\end{equation}
and $Y_i$ is of the form $\Inf Y_i'$ with $Y_i'\in\Db(B_0)$. By Lemma~\ref{lem:inflate}(iii) the $Y_i$ satisfy~\eqref{eq:orth}. Let $B$ now be any algebra which is Morita equivalent to $k_\alpha[V\rtimes E_0]$, and let $\gamma$ and $\pi$ be as in the theorem. The object $Y_i$ is characterised by the properties~\eqref{eq:characterised}, which are preserved by Morita equivalences. As $\via{\gamma}{Y_i}$ has the properties which characterise $Y_{\pi(i)}$, we have $\via{\gamma}{Y_i}\iso Y_{\pi(i)}$.
\end{proof}

\begin{theorem}\label{th:freestep}
Assume the notation~\eqref{eq:notation} with $P\ne1$, and let $Z$ and $\Gamma$ be as in~\eqref{eq:allgamma}. Let $1<R\le P$ be stable under $\Gamma$. The group $\Gamma$ acts on the isomorphism classes in $\Kb(\cP_R(A_R,B_R))$ by twists through its restrictions to $A_R$ and $B_R$ as in Section~\ref{sec:glue}. Let $X^{(R)}\in\Kb(\cP_R(A_R,B_R))$ be a normalised $\Gamma$-invariant splendid Rickard complex. Suppose that for every $1<Q<P$ with $R\not\le Q$ the group $[P,\Cent_E(Q)]$ is cyclic or $\Cent_P(\Cent_E(Q))\ne Q$, where $\Cent_E(Q)$ is the subgroup of the elements of $E$ which act trivially on $Q$. Then the following hold.
\begin{enumerate}
\item There is a normalised, invertible, $\Gamma$-invariant object $\cX\in\Kb(\cP_{>1}(A,B))$ with $\cX_R\iso X^{(R)}$ in $\Kb(\cP_R(A_R,B_R))$.
\item If $[P,E]$ is cyclic or $\Cent_P(E)\ne1$, then~\eqref{eq:strong} holds for $b$.
\end{enumerate}
\end{theorem}
\begin{proof}
For $R\le U\le P$ let $X^{(U)}=(X^{(R)})_U$. By Lemma~\ref{lem:local} these are normalised splendid Rickard complexes in $\Kb(\cP_U(A_U,B_U))$ with
\begin{equation}\label{eq:compat}
 (X^{(U)})_{U'}\iso X^{(U')}\quad (U\le U'\le P),\qquad
 \via{\gamma}{(X^{(U)})}\iso X^{(\gamma(U))}\quad(\gamma\in\Gamma).
\end{equation}
Indeed the group used in the normalisation for $\Cent_G(U)$ is $(C\times C)\DD\Cent_I(U)$, contained in the corresponding group for $\Cent_G(R)$.

We now choose complexes $X^{(Q)}$ for the subgroups $1<Q<P$ with $R\not\le Q$, and also for $Q=1$ under the additional hypothesis in (ii). Suppose that $X^{(Q)}$ is not chosen yet for some of these subgroups, and let $Q$ be one of largest order among them. Then normalised splendid Rickard complexes $X^{(U)}$ are given for all $Q<U\le P$, and the complexes given so far satisfy~\eqref{eq:compat}. For $Q<U\le P$ the centralisers of $U$ in $\Cent_G(Q)$ and $\Cent_H(Q)$ are $\Cent_G(U)$ and $\Cent_H(U)$, and the corresponding blocks are $e_U$ and $f_U$ by Lemma~\ref{lem:pairs}(ii). Let $\Gamma_Q$ be the stabiliser of $Q$ in $\Gamma$. The group induced by $\Gamma_Q$ on $k\Cent_G(Q)$ satisfies~\eqref{eq:gluenotation} with $Q$ in place of $Z$. By Theorem~\ref{th:glue} for $\Cent_G(Q)$, its block $e_Q$, the central subgroup $Q$ and the complexes $X^{(U)}$ with $Q<U\le P$ there is a normalised, invertible, $\Gamma_Q$-invariant object $\cX^{(Q)}\in\Kb(\cP_{>Q}(A_Q,B_Q))$ with $(\cX^{(Q)})_U\iso X^{(U)}$ for $Q<U\le P$.

Write $\bar{A}_Q=A_Q\otimes_{kQ}k$ and $\bar{B}_Q=B_Q\otimes_{kQ}k$. By Lemma~\ref{lem:barcx} for $\Cent_G(Q)$ and its central subgroup $Q$ these algebras are symmetric, indecomposable as algebras and not semisimple, and $\cX^{(Q)}\otimes_{kQ}k$ is invertible in $\Kb(\smod^\flat(\bar{A}_Q,\bar{B}_Q))$. Let $W$ be the corresponding object of $\Dsg(\bar{A}_Q\otimes_k\bar{B}_Q^{\op})$ in Proposition~\ref{prop:diff}(ii). Then $\Phi=W\dual\otimes_{\bar{A}_Q}-$ is an equivalence from $\Dsg(\bar{A}_Q)$ to $\Dsg(\bar{B}_Q)$. Let $\gamma\in\Gamma_Q$. As $\cX^{(Q)}$ is $\Gamma_Q$-invariant and $\gamma(Q)=Q$, the complex $\cX^{(Q)}\otimes_{kQ}k$ is isomorphic to its twist by $\gamma$. Hence $\via{\gamma}{W}\iso W$ by Proposition~\ref{prop:diff}(ii), and by Lemma~\ref{lem:singtensor} we have $\via{\gamma}{\Phi(M)}\iso(\via{\gamma}{W})\dual\otimes_{\bar{A}_Q}\via{\gamma}{M}\iso\Phi(\via{\gamma}{M})$ for every object $M$ of $\Dsg(\bar{A}_Q)$.

Let $E_0=\Cent_E(Q)$. By coprime action $P=\Cent_P(E_0)\times[P,E_0]$ and $\Cent_{P/Q}(E_0)=\Cent_P(E_0)/Q$, and $E_0$ acts faithfully on $P/Q$. Indeed $E_0$ acts faithfully on $[P,E_0]$, which embeds in $P/Q$ since $Q\le\Cent_P(E_0)$. If $\Cent_{P/Q}(E_0)=1$, then $\Cent_P(E_0)=Q$ and $P/Q\iso[P,E_0]$, and this group is cyclic by hypothesis. So $P/Q$ is cyclic or $\Cent_{P/Q}(E_0)\ne1$. The block $f_Q$ of $k\Cent_H(Q)$ has normal defect group $P$, and the stabiliser of $e$ in $\Cent_H(Q)$ is $\Cent_I(Q)$. By Lemma~\ref{lem:kuelshammer}(iii) for $L=\Cent_H(Q)$, $u=f_Q$, $V=P$ and $\varepsilon=e$ the algebra $\bar{B}_Q$ is Morita equivalent to $k_\alpha[(P/Q)\rtimes E_0]$ for some $\alpha\in H^2(E_0,k^\times)$. Let $S_1,\dots,S_n$ be the simple $\bar{A}_Q$-modules up to isomorphism. By Theorem~\ref{th:cyclicstep} for $A=\bar{A}_Q$, $B=\bar{B}_Q$, $V=P/Q$ and $\Phi$ there are $Y_1,\dots,Y_n\in\Db(\bar{B}_Q)$ which satisfy~\eqref{eq:orth} and $Y_l\iso\Phi(S_l)$ in $\Dsg(\bar{B}_Q)$ for all $l$. The group $\Gamma_Q$ acts on $\bar{A}_Q$ and $\bar{B}_Q$ by ring automorphisms which induce automorphisms of $k$. It permutes the isomorphism classes of the modules $S_l$ and hence those of the objects $\Phi(S_l)$. So it permutes the isomorphism classes of the objects $Y_l$ by Theorem~\ref{th:cyclicstep}(ii).

By Theorem~\ref{th:reduce} for $\Cent_G(Q)$, its block $e_Q$ and the central subgroup $Q$ there is a normalised $\Gamma_Q$-invariant splendid Rickard complex $X^{(Q)}\in\Kb(\cP_Q(A_Q,B_Q))$ with image $\cX^{(Q)}$. Hence $(X^{(Q)})_U\iso X^{(U)}$ for $Q<U\le P$. Since $R$ is $\Gamma$-stable, the subgroups for which complexes were chosen before this step form a $\Gamma$-stable set disjoint from the orbit of $Q$. For each subgroup in this orbit choose a $\gamma\in\Gamma$ taking $Q$ to it and let $X^{(\gamma(Q))}=\via{\gamma}{(X^{(Q)})}$. Up to isomorphism this complex depends only on $\gamma(Q)$, since $X^{(Q)}$ is $\Gamma_Q$-invariant. The pair $\gamma$ maps $\Cent_G(Q)$ and $\Cent_H(Q)$ onto $\Cent_G(\gamma(Q))$ and $\Cent_H(\gamma(Q))$, respectively. By~\eqref{eq:gammablocks} it maps the blocks $e_U,f_U$ for $Q\le U\le P$ to $e_{\gamma(U)},f_{\gamma(U)}$. Thus the twist preserves~\eqref{eq:fusion} and maps modules with trivial action of $\DD Q$ to modules with trivial action of $\DD\gamma(Q)$. It also preserves $p$-permutation modules, projectivity on both sides and the identities~\eqref{eq:rickard}. Hence $X^{(\gamma(Q))}$ is a splendid Rickard complex in $\Kb(\cP_{\gamma(Q)}(A_{\gamma(Q)},B_{\gamma(Q)}))$. It is normalised, since $\gamma(e)=e$. For $Q<U\le P$ we have $(X^{(\gamma(Q))})_{\gamma(U)}\iso\via{\gamma}{((X^{(Q)})_U)}\iso\via{\gamma}{(X^{(U)})}\iso X^{(\gamma(U))}$. For $\delta\in\Gamma$ we have $\via{\delta}{(X^{(\gamma(Q))})}\iso\via{\delta\gamma}{(X^{(Q)})}\iso X^{(\delta\gamma(Q))}$. So the enlarged family satisfies~\eqref{eq:compat}.

After finitely many steps the complexes $X^{(Q)}$ are chosen for all $1<Q\le P$, and (i) follows from Theorem~\ref{th:glue}. Under the hypothesis of (ii) the induction step at $Q=1$ gives a $\Gamma$-invariant splendid Rickard complex of $(A,B)$-bimodules. Hence~\eqref{eq:strong} holds for $b$ by~\eqref{eq:fixe}.
\end{proof}

\begin{corollary}\label{cor:cyclic}
Assume the notation~\eqref{eq:notation}. If $[P,E]$ is cyclic, then~\eqref{eq:strong} holds for $b$. In particular~\eqref{eq:strong} holds if $P$ is cyclic, and also if $E=1$.
\end{corollary}
\begin{proof}
If $P=1$, then~\eqref{eq:strong} holds for $b$, as we saw in Section~\ref{sec:results}. Let $P\ne1$, and let $Z$ and $\Gamma$ be as in~\eqref{eq:allgamma}. For $Q<P$ the group $[P,\Cent_E(Q)]$ is cyclic, since it is contained in $[P,E]$. Apply Theorem~\ref{th:freestep}(ii) with $R=P$ and $X^{(P)}=kCe$. This is a normalised splendid Rickard complex, since $A_P=B_P=kCe$. For $\gamma\in\Gamma$ we have $\gamma(e)=e$, and the map $\via{\gamma}{a}\mapsto\gamma(a)$ is an isomorphism $\via{\gamma}{(kCe)}\to kCe$. Hence $kCe$ is $\Gamma$-invariant.
\end{proof}

\begin{corollary}\label{cor:onlytrivial}
Assume the notation~\eqref{eq:notation} with $P\ne1$, and let $Z$ and $\Gamma$ be as in~\eqref{eq:allgamma}. Suppose that $P$ has rank at most $2$, or that no nonidentity element of $E$ fixes a nonidentity element of $P$. Then there is a normalised, invertible, $\Gamma$-invariant object $\cX$ of $\Kb(\cP_{>1}(A,B))$ in the sense of Section~\ref{sec:glue}.
\end{corollary}
\begin{proof}
Let $1<Q<P$ and $E_0=\Cent_E(Q)$, and suppose that $\Cent_P(E_0)=Q$. Then $E_0\ne1$, since $Q\ne P$, and the elements of $E_0$ fix all elements of $Q\ne1$. Hence $P$ has rank at most $2$ by hypothesis. As $P=Q\times[P,E_0]$ by coprime action and $Q\ne1$, the group $[P,E_0]$ is cyclic. Hence the result follows from Theorem~\ref{th:freestep}(i) with $R=P$ and $X^{(P)}=kCe$. This is a normalised $\Gamma$-invariant splendid Rickard complex, since $A_P=B_P=kCe$ and $\gamma(e)=e$ for all $\gamma\in\Gamma$.
\end{proof}

\section{Reduction to quasisimple groups}

Let $G$ be a finite group, $b$ a block of $kG$ with an abelian defect group $P$ and inertial quotient $E$, and let $R=\Cent_P(E)$. By Theorem~\ref{th:remove} the condition~\eqref{eq:strong} holds for $b$ if it holds for the corresponding block of $k[\Cent_G(R)/R]$. We use this and the results of Sections~\ref{sec:descentnormal} to~\ref{sec:lifting} to prove Theorem~\ref{th:main}.

\subsection{Fixed points of the inertial quotient}

\begin{theorem}\label{th:remove}
Assume the notation~\eqref{eq:notation}, let $R=\Cent_P(E)$ and let $\bar{e}_R$ be the image of $e_R$ in $k[\Cent_G(R)/R]$, a block with defect group $P/R$. If~\eqref{eq:strong} holds for $\bar{e}_R$, then~\eqref{eq:strong} holds for $b$.
\end{theorem}
\begin{proof}
If $R=1$, then $\bar{e}_R=b$ and there is nothing to prove. Suppose that $R\ne1$, and let $Z$ and $\Gamma$ be as in~\eqref{eq:allgamma}. For $\gamma\in\Gamma$ we have $\gamma(P)=P$ and $\gamma(e)=e$, and therefore $\gamma(I)=I$. As $R=\Cent_P(I)$, it follows that $\gamma(R)=R$, and $\gamma(e_R)=e_R$ by~\eqref{eq:gammablocks}. By Theorem~\ref{lem:centrallift}(i) for $\Cent_G(R)$, its block $e_R$ and the central subgroup $R$ there is a normalised splendid Rickard complex $X^{(R)}\in\Kb(\cP_R(A_R,B_R))$ with $\via{\gamma}{(X^{(R)})}\hs X^{(R)}$ for all $\gamma\in\Gamma$. If $1<Q<P$ and $R\not\le Q$, then $\Cent_P(\Cent_E(Q))\ne Q$, since $R\le\Cent_P(\Cent_E(Q))$. As $\Cent_P(E)=R\ne1$, the result follows from Theorem~\ref{th:freestep}(ii).
\end{proof}

\subsection{A minimal counterexample}\label{sec:min}

\begin{proof}[Proof of Theorem~\textup{\ref{th:main}}]
Let $G_0$, $\mathcal{D}$, $\mathcal{I}$, $G$, $b$ and $P$ be as in Theorem~\ref{th:main}, and use the notation~\eqref{eq:notation}. We call a pair $(G_1,b_1)\in\mathcal{I}$ \emph{smaller} if
\begin{equation*}
 (|G_1:\Zent(G_1)|,|G_1|)<(|G:\Zent(G)|,|G|)
\end{equation*}
in the lexicographic order. Then~\eqref{eq:strong} holds for all smaller pairs. Let $U\le G$, let $V$ be a normal subgroup of $U$ with $U\ne G$ or $V\ne1$, and let $b_1$ be a block of $k[U/V]$ with a defect group in $\mathcal{D}$. The image of $U\cap\Zent(G)$ in $U/V$ is central. Hence the quotient of $U/V$ by its centre is isomorphic to a quotient of the subgroup $U\Zent(G)/\Zent(G)$ of $G/\Zent(G)$. Therefore it is isomorphic to a section of $G_0$, and $|U/V:\Zent(U/V)|\le|G:\Zent(G)|$ and $|U/V|<|G|$. This shows that $(U/V,b_1)$ is smaller. In this proof a normal subgroup of $G$ is called invariant if it is $\cA(G,b,P)$-invariant.

\proofstep{We have $\Cent_P(E)=1$ and $P=[P,E]$, the group $P$ is not cyclic, and $p\nmid|\Zent(G)|$.}
Let $R=\Cent_P(E)$ and suppose that $R\ne1$. By Lemma~\ref{lem:quotient} the image of $e_R$ is a block of $k[\Cent_G(R)/R]$ with defect group $P/R$. By coprime action $P=R\times[P,E]$. Therefore $P/R\iso[P,E]$ belongs to $\mathcal{D}$. The block gives a smaller pair. Hence~\eqref{eq:strong} holds for it, and then for $b$ by Theorem~\ref{th:remove}, a contradiction. Thus $R=1$ and $P=[P,E]$ by coprime action. By Corollary~\ref{cor:cyclic} $P$ is not cyclic. The Sylow $p$-subgroup of $\Zent(G)$ is contained in $P$ and centralised by $E$. Hence it is trivial.

\proofstep{If $N$ is an invariant normal subgroup of $G$, then $b$ covers exactly one block $a$ of $kN$. The block $a$ is $G$-stable, $ab=b$, and $P\cap N$ is a defect group of $a$.}
Let $a$ be a block of $kN$ covered by $b$ and $L$ its stabiliser in $G$. If $L\ne G$, then by Proposition~\ref{prop:fong} $ab$ is a block of $kL$ whose defect groups are isomorphic to $P$. Hence $(L,ab)$ is smaller, and~\eqref{eq:strong} holds for $b$ by Proposition~\ref{prop:fong}, a contradiction. So $L=G$. Hence $a$ is the only block covered by $b$ and $ab=b$, as observed before Lemma~\ref{lem:cover}. By Lemma~\ref{lem:cover}(i) $P\cap N$ is a defect group of $a$.

\proofstep{If $N$ is an invariant normal subgroup and $P\cap N=1$, then $N\le\Zent(G)$.}
Suppose that $N\not\le\Zent(G)$. By Step~2 the block of $kN$ covered by $b$ is $G$-stable and has trivial defect group. Let $L$ and $\beta$ be as in Theorem~\ref{prop:zero}. Then $L/\Zent(L)$ is isomorphic to a quotient of $G/(\Zent(G)N)$, hence to a section of $G_0$, and $|L:\Zent(L)|<|G:\Zent(G)|$. The defect groups of $\beta$ are isomorphic to $P$. So $(L,\beta)$ is smaller, and~\eqref{eq:strong} holds for $b$ by Theorem~\ref{prop:zero}(iii), a contradiction.

\proofstep{If $N$ is an invariant normal subgroup such that $p\nmid|G:N|$ or $\Cent_G(P)\le N$, then $N=G$.}
Let $a$ be the block of Step~2. Suppose first that $p\nmid|G:N|$ and $N\ne G$. By Proposition~\ref{prop:up} $P$ is a defect group of $a$. Hence $(N,a)$ is smaller, and~\eqref{eq:strong} holds for $b$ by Proposition~\ref{prop:up}, a contradiction. Suppose now that $C=\Cent_G(P)\le N$. Then $P\le N$ is a defect group of $a$, and $e$ is a block of $k\Cent_N(P)$ since $\Cent_N(P)=C$. As $ab=b$, we have $\br_P(a)e=e$. Thus $(P,e)$ is a maximal $a$-Brauer pair in $N$. Let $g\in G$. As $a$ is $G$-stable, by Lemma~\ref{lem:pairs}(i) for $N$ and $a$ there is $n\in N$ with ${}^{ng}(P,e)=(P,e)$. So $G=NI$, and $G/N$ is a quotient of $I/C=E$. Hence $p\nmid|G:N|$, and $N=G$ by the first case.

\proofstep{The Fitting subgroup of $G$ is $\Zent(G)$, and $G$ is perfect.}
By Step~3 $\Osub_{p'}(G)\le\Zent(G)$. By~\eqref{eq:normalcentral} we have $\br_{\Osub_p(G)}(b)=b$. Hence $\Osub_p(G)$ lies in a conjugate of $P$ and, by normality, in $P$ itself. Thus $\Cent_G(P)\le\Cent_G(\Osub_p(G))$. Hence $\Osub_p(G)\le\Zent(G)$ by Step~4 and $\Osub_p(G)=1$ by Step~1. This proves the first statement. By Step~1 $P=[P,E]$ is contained in the commutator subgroup $G'$. Let $N\ge G'$ be the subgroup with $N/G'=\Osub_{p'}(G/G')$. It is characteristic and $G/N$ is a $p$-group. By Step~2 and Lemma~\ref{lem:cover}(ii) $G=NP=N$. So $p\nmid|G:G'|$, and $G=G'$ by Step~4.

\proofstep{Let $S_1,\dots,S_m$ be the components of $G$ and let $N=S_1\cdots S_m$. Then $m\ge1$, $\Cent_G(N)=\Zent(G)$ and $p\nmid|\Zent(N)|$. Let $a$ be the block of $kN$ covered by $b$ and $a_l$ the block of $kS_l$ covered by $a$. Then $P\cap N$ is the direct product of the groups $P_l=P\cap S_l$, and $P_l$ is a defect group of $a_l$.}
The components of $G$ are permuted by all automorphisms of $G$. Hence $N$ is characteristic. By Step~5 the Fitting subgroup of $G$ is $\Zent(G)$. Hence the generalised Fitting subgroup is $F^*(G)=\Zent(G)N$ and $\Cent_G(F^*(G))=\Cent_G(N)$. Also $\Zent(N)\le\Zent(G)$ since $\Zent(N)$ is an abelian normal subgroup of $G$. By~\cite[(31.13)]{Asch00} we therefore have
\begin{equation*}
 \Cent_G(N)=\Cent_G(F^*(G))\le F^*(G)=\Zent(G)N .
\end{equation*}
Thus $\Cent_G(N)=\Zent(G)\Zent(N)=\Zent(G)$. If $m=0$, then $N=1$ and $G=\Zent(G)$. This is impossible, since $p\nmid|\Zent(G)|$ and $P$ is not cyclic by Step~1. Hence $m\ge1$. By Step~1 we have $p\nmid|\Zent(N)|$ since $\Zent(N)\le\Zent(G)$. The group $P\cap N$ is a defect group of $a$ by Step~2. Since distinct components commute, $N$ is the central product of its normal subgroups $S_1,\dots,S_m$. Thus Lemma~\ref{lem:centralproduct}(i) applies to $N$ and $a$.

\proofstep{We have $P_l\ne1$ for all $l$.}
Let $N_0$ be the product of the $S_l$ with $P_l=1$. The group $G$ fixes $a$. Hence it permutes the blocks $a_l$, and conjugate blocks have conjugate defect groups. The elements of $\cA(G,b,P)$ fix $P$ and permute the $S_l$. So $N_0$ is an invariant normal subgroup. By Step~6 the group $P\cap N_0$ lies in the intersection of $N_0$ and the product of the $S_l$ with $P_l\ne1$. These two subgroups commute and generate $N$. Thus $P\cap N_0\le\Zent(N)$, and $P\cap N_0=1$ since $p\nmid|\Zent(N)|$. By Step~3 $N_0\le\Zent(G)$. As each $S_l$ is nonabelian, $N_0=1$.

\proofstep{We have $G=N$.}
Let $M$ be the intersection of the groups $\Norm_G(S_l)$, a characteristic subgroup of $G$. An element $g\in\Cent_G(P)$ centralises $P_l\ne1$. Hence $P_l\le S_l\cap{}^gS_l$. If ${}^gS_l\ne S_l$, then this intersection is contained in $\Zent(N)$, whose order is prime to $p$. So $\Cent_G(P)\le M$, and $M=G$ by Step~4. Let $\bar{S}_l=S_l/\Zent(S_l)$. By the classification of the finite simple groups and~\cite[Theorem~7.1.1(a)]{GLS98} each $\Out(\bar{S}_l)$ is solvable. Since $G$ is perfect by Step~5, the homomorphism $G\to\Out(\bar{S}_l)$ given by conjugation is trivial. Let $g\in G$. Then for every $l$ there is an element $s_l\in S_l$ which induces the same automorphism of $\bar{S}_l$ as $g$. Let $n=s_1\cdots s_m$. Since distinct components commute, $gn^{-1}$ acts trivially on every $\bar{S}_l$. Then $x\mapsto{}^{gn^{-1}}x\,x^{-1}$ is a homomorphism from $S_l$ to $\Zent(S_l)$. This homomorphism is trivial since $S_l$ is perfect. Thus $gn^{-1}\in\Cent_G(N)=\Zent(G)$ by Step~6. It follows that $G=N\Zent(G)$ and $G=G'=N$.

\proofstep{The group $G$ is quasisimple, $\Zent(G)$ is cyclic, and $b$ lies over a faithful linear character of $\Zent(G)$.}
By Step~8 $G$ is the central product of the normal subgroups $S_1,\dots,S_m$. By Step~6 we now have $P=P_1\times\cdots\times P_m$. Hence each $P_l$ belongs to $\mathcal{D}$. If $m\ge2$, then all pairs $(S_l,a_l)$ are smaller, and~\eqref{eq:strong} holds for $b$ by Lemma~\ref{lem:centralproduct}(ii), a contradiction. Hence $G$ is quasisimple. Let $N_1$ be the group of all $z\in\Zent(G)$ with $zb=b$. It is invariant, since $\gamma(b)=b$ for $\gamma\in\cA(G,b,P)$. If $N_1\ne1$, then the block $\hat{b}$ of $k[G/N_1]$ in Theorem~\ref{lem:centrallift} has a defect group isomorphic to $P$. Thus it gives a smaller pair, and~\eqref{eq:strong} holds for $b$ by Theorem~\ref{lem:centrallift}(i), a contradiction. So $N_1=1$. As $p\nmid|\Zent(G)|$ and $b$ is primitive, there is a linear character $\lambda\colon\Zent(G)\to k^\times$ with $zb=\lambda(z)b$ for all $z\in\Zent(G)$. Its kernel is $N_1=1$. Hence $\lambda$ is faithful and $\Zent(G)$ is cyclic. This proves the theorem in view of Step~1.
\end{proof}

\section{Blocks with a defect group of order \texorpdfstring{$p^2$}{p2}}

Let $G$ be a finite group and $b$ a block of $kG$ with a defect group $P$ of order $p^2$. If $P$ is cyclic, then~\eqref{eq:strong} holds for $b$ by Corollary~\ref{cor:cyclic}. Suppose that $P\iso C_p\times C_p$, let $(P,e)$ be a maximal $b$-Brauer pair, let $H=\Norm_G(P)$ and let $c$ be the Brauer correspondent of $b$ in $kH$. By Corollary~\ref{r2:main} condition~\eqref{eq:strong} is equivalent to the existence of a $k$-linear equivalence $\Psi\colon\Db(kGb)\to\Db(kHc)$ of triangulated categories such that the pairs in~\eqref{eq:strong} which fix $e$ permute the isomorphism classes of the objects $\Psi^{-1}(T)$ for the simple $kHc$-modules $T$.

Now let $b$ have an abelian defect group $P$ of arbitrary rank, let $e$, $H$ and $c$ be as in~\eqref{eq:notation}, and suppose that the inertial quotient $E$ of $(P,e)$ is cyclic and acts semiregularly on $P\setminus\{1\}$. Carlson and Rouquier~\cite[Corollary~4.4]{CaR00} deduced a splendid Rickard equivalence between $kGb$ and $k[P\rtimes E]$ from a Rickard equivalence between these algebras. Under these hypotheses $kHc$ is Morita equivalent to $k[P\rtimes E]$. Indeed $H^2(E,k^\times)=k^\times/(k^\times)^{|E|}=0$ for cyclic $E$. Hence the class $\alpha$ in Lemma~\ref{lem:kuelshammer} is trivial. Let $i_0$ be a primitive idempotent of $k\Cent_G(P)e$. We apply Lemma~\ref{lem:kuelshammer} with $L=H$, $u=c$, $V=P$ and $\varepsilon=e$. The Morita equivalence is given by the $(kHc,k[P\rtimes E])$-bimodule $kHi_0$. The restriction of $kHi_0$ to $H\times P$ is a direct summand of $kH$, since $i_0$ commutes with $P$. As $p\nmid|E|$, the bimodule is a direct summand of the module induced from this restriction. It is therefore a $p$-permutation module, as is its dual. Tensoring a splendid Rickard complex for $kGb$ and $k[P\rtimes E]$ with this dual over $k[P\rtimes E]$ gives such a complex for $kGb$ and $kHc$. For this action of $E$ on $P$, Carlson and Rouquier~\cite[Lemma~3.1]{CaR00} proved that for every triangulated self-equivalence $\Phi$ of the stable category of $k[P\rtimes E]$ there is an integer $n$ such that $T\mapsto\Phi(T)[-n]$ permutes the isomorphism classes of the simple modules.

For $P\iso C_p\times C_p$ the object of Corollary~\ref{cor:onlytrivial} induces a stable equivalence from $kHc$ to $kGb$ by Lemma~\ref{r2:hat}(ii) and Proposition~\ref{prop:diff}(ii). Let $\Psi\colon\Db(kGb)\to\Db(kHc)$ be an equivalence as in Corollary~\ref{r2:main}(ii). By Theorem~\ref{r2:stable} we can compose the stable equivalence with a stable self-equivalence of $kHc$ such that for some permutation $T\mapsto T^\circ$ of the isomorphism classes of simple $kHc$-modules and some integer $n$, the composite maps each $T$ to $\Psi^{-1}(T^\circ)[n]$ in the stable category. We can then apply Proposition~\ref{prop:realize}.

\subsection{Stable self-equivalences for a normal defect group}

In this section $Z$ denotes a module. In the notation~\eqref{eq:notation} we take $1$ as the central subgroup for bimodules over $A$ and $B$. In the proof of Proposition~\ref{r2:glued} we take $Q$ as the central subgroup of $\Cent_H(Q)$ for bimodules over $B_Q$ with $1<Q\le P$.

\begin{lemma}\label{r2:hat}
Assume the notation~\eqref{eq:notation} with $P\ne1$. Let $\cP_{>1}$ and $\smod^\flat$ be the categories of Sections~\textup{\ref{sec:glue}} and~\textup{\ref{sec:lifting}}, respectively. Then the following hold.
\begin{enumerate}
\item Let $(A',B')$ be one of the pairs $(A,B)$, $(A,A)$ and $(B,B)$. Then the projective $(A',B')$-bimodules belong to $\cP_1(A',B')$, and $\cP_{>1}(A',B')$ is a full subcategory of $\smod^\flat(A',B')$.
\item Let $\cX$ be an invertible object of $\Kb(\cP_{>1}(A,B))$. Then $\cX$ is also invertible in $\Kb(\smod^\flat(A,B))$, and there is a bounded complex $X$ over $\cP_1(A,B)$ with image $\cX$ in $\Kb(\cP_{>1}(A,B))$. For every such complex $X$ we have $X\iso\hat{\cX}$ in $\Dsg(A\otimes_kB^{\op})$, where $\hat{\cX}$ is the object in Proposition~\textup{\ref{prop:diff}(ii)}.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For each of the three pairs a projective bimodule is a direct summand of a finite sum of copies of the regular module of the corresponding group $G\times H$, $G\times G$ or $H\times H$. Hence it is a $p$-permutation module whose Brauer construction at every nontrivial $p$-subgroup is zero. For the trivial subgroup only the blocks defining $A'$ and $B'$ can occur in~\eqref{eq:fusion}, and~\eqref{eq:fusion} holds for them since $e_1=b$ and $f_1=c$. For each pair the maps which become zero in the quotient are by definition exactly those which factor through projective bimodules.

(ii) The tensor products and the duals in all these categories are induced by those of bimodules. Hence by (i) for the pairs $(A,A)$ and $(B,B)$ the isomorphisms $\cX\otimes_B\cX\dual\iso A$ and $\cX\dual\otimes_A\cX\iso B$ hold also in $\Kb(\smod^\flat(A,A))$ and $\Kb(\smod^\flat(B,B))$. By Proposition~\ref{prop:diff}(i) there is a bounded complex $X$ over $\modc^\flat(A,B)$ with image $\cX$ whose terms are direct sums of terms of $\cX$ and projective bimodules. Hence by (i) it is a complex over $\cP_1(A,B)$ with image $\cX$ in $\Kb(\cP_{>1}(A,B))$. By Proposition~\ref{prop:diff}(ii) every such complex $X$ is isomorphic to $\hat{\cX}$ in $\Dsg(A\otimes_kB^{\op})$.
\end{proof}

Let $H$ be a finite group and $c$ a block of $kH$ with a normal abelian defect group $P$. Then $\Norm_H(P)=H$ and $\br_P(c)=c$. Hence the notation~\eqref{eq:notation} for $H$ and $c$ in place of $G$ and $b$ is
\begin{equation*}
 C=\Cent_H(P),\quad e\text{ a block of }kC\text{ with }ec=e,\quad I=\Norm_H(P,e),\quad E=I/C,\quad A=B=kHc .
\end{equation*}
We use Sections~\ref{sec:category}, \ref{sec:glue} and~\ref{sec:lifting} also in this case.

\begin{theorem}\label{r2:stable}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$, $H$ a finite group and $c$ a block of $kH$ with a normal defect group $P\iso C_p\times C_p$. Suppose that $e$ is a block of $k\Cent_H(P)$ with $ec=e$, and let $B=kHc$. With $\cA(H,c,P)$ as in Section~\textup{\ref{sec:results}} let $\Gamma$ be a subgroup of $\{\gamma\in\cA(H,c,P):\gamma(e)=e\}$ containing the pairs $(\intr(x),1)$ with $x\in\Norm_H(P,e)$. Suppose that $\Phi\colon\Dsg(B)\to\Dsg(B)$ is a $k$-linear equivalence of triangulated categories and that for every $\gamma\in\Gamma$ and every simple $B$-module $T$ there is a simple $B$-module $T_1$ with $\via{\gamma}{\Phi(T)}\iso\Phi(T_1)$. For each invertible object $\mathcal{U}$ of $\Kb(\cP_{>1}(B,B))$ let $\hat{\mathcal{U}}$ denote the object of $\Dsg(B\otimes_kB^{\op})$ in Lemma~\textup{\ref{r2:hat}(ii)}. Then there are a normalised, invertible, $\Gamma$-invariant object $\cX$ of $\Kb(\cP_{>1}(B,B))$, an integer $n$ and a permutation $T\mapsto T^\circ$ of the isomorphism classes of simple $B$-modules such that $\hat{\cX}\otimes_B\Phi(T)\iso T^\circ[n]$ in $\Dsg(B)$ for every simple $B$-module $T$.
\end{theorem}

Until the end of Section~\ref{r2:secbundle} we keep the notation of Theorem~\ref{r2:stable} and write $C=\Cent_H(P)$, $I=\Norm_H(P,e)$ and $E=I/C$.

We study the images of the simple modules under $\Phi$ at the points of the projective line associated with the cohomology of $P$. At the points corresponding to subgroups $D$ of order $p$ we construct complexes for $\Cent_H(D)$ and glue them by Theorem~\ref{th:glue}. We then use vector bundles on the projective line to show that the resulting functor sends the $\Phi(T)$ for simple $T$ to simple modules with a common shift.

Let $i_0$ be a primitive idempotent of $kCe$ and $\Lambda=i_0kHi_0$. We apply Lemma~\ref{lem:kuelshammer} with $L=H$, $u=c$, $V=P$ and $\varepsilon=e$. The functor $Z\mapsto i_0Z$ is by~(i) a Morita equivalence from $B$ to $\Lambda$. By~(ii) the map $kP\to\Lambda$, $v\mapsto vi_0$, is injective, and we regard $kP$ as a subalgebra of $\Lambda$. Moreover there are units $x_g$ of $\Lambda$, one for each $g\in E$, and a cocycle $\alpha\in Z^2(E,k^\times)$ such that $x_1=1$ and for $v\in P$ and $g,h\in E$
\begin{equation}\label{r2:crossed}
 \Lambda=\bigoplus_{g\in E}kPx_g,\qquad kPx_g=i_0kC\dot{g}i_0,\qquad x_gv={}^gv\,x_g,\qquad x_gx_h=\alpha(g,h)x_{gh},
\end{equation}
where $\dot{g}\in I$ is an inverse image of $g$. The algebra $\Lambda$ is symmetric, indecomposable and not semisimple, since $B$ has these properties. The group $E$ has order prime to $p$ and acts faithfully on $P$. Hence $k_\alpha E=\bigoplus_{g\in E}kx_g$ is a semisimple algebra, and $\rad(\Lambda)=\rad(kP)\Lambda$. Therefore $P$ acts trivially on the simple $\Lambda$-modules, and these are the simple $k_\alpha E$-modules.

For $E'\le E$ let $\Lambda(E')=\bigoplus_{g\in E'}kPx_g$. If $M$ is a $k[P\rtimes E']$-module and $Z$ is a $\Lambda(E')$-module, then $M\otimes_kZ$ is a $\Lambda(E')$-module, on which $vx_g$ acts as $vg\otimes vx_g$ for $v\in P$ and $g\in E'$. If $Z$ and $Z'$ are $\Lambda(E')$-modules, then $\Hom_k(Z,Z')$ is a $k[P\rtimes E']$-module, on which $vg$ acts as $f\mapsto vx_gf(vx_g)^{-1}$. We write $\sHom^n(Z,Z')=\sHom(Z,Z'[n])$ for $n\in\ZZ$ and $\sHom^*(Z,Z')$ for the direct sum of these spaces. For $Z'=Z$ we write $\sEnd^n(Z)$ and $\sEnd^*(Z)$. If $F$ is a complete resolution of the $k[P\rtimes E']$-module $k$, then $F\otimes_kZ$ is a complete resolution of the $\Lambda(E')$-module $Z$, since a $\Lambda(E')$-module is projective if its restriction to $kP$ is projective. For $g,h\in E'$ the scalars $\alpha(g,h)$ and $\alpha(g,h)^{-1}$ from the actions on $Z'$ and $Z$ cancel on $\Hom_{kP}(F\otimes_kZ,Z')$. Thus $\Hom_{\Lambda(E')}(F\otimes_kZ,Z')\iso\Hom_{k[P\rtimes E']}(F,\Hom_k(Z,Z'))$. As $|E'|$ is prime to $p$, we get
\begin{equation}\label{r2:invariants}
 \sHom_{\Lambda(E')}^n(Z,Z')\iso\sHom_{k[P\rtimes E']}^n(k,\Hom_k(Z,Z'))\iso\sHom_{kP}^n(Z,Z')^{E'} .
\end{equation}
Let $k_\alpha E'=\bigoplus_{g\in E'}kx_g$. The $\Lambda(E')$-module $\Lambda(E')\otimes_{kP}k$ is isomorphic to $k_\alpha E'$ with trivial action of $P$, and $k_\alpha E'$ acts on it from the right. Hence by precomposition $k_\alpha E'$ acts from the left on $\sHom_{kP}^n(k,Z)\iso\sHom_{\Lambda(E')}^n(\Lambda(E')\otimes_{kP}k,Z)$ for every $\Lambda(E')$-module $Z$. We regard $k_\alpha E'$-modules as $\Lambda(E')$-modules with trivial action of $P$. As $k_\alpha E'$ is semisimple, we get for every $k_\alpha E'$-module $U$
\begin{equation}\label{r2:semisimple}
 \sHom_{\Lambda(E')}^n(U,Z)\iso\Hom_{k_\alpha E'}\bigl(U,\sHom_{kP}^n(k,Z)\bigr) .
\end{equation}

Let $D\le P$ have order $p$. Let $f_D$ be the block of $k\Cent_H(D)$ with $\br_P(f_D)e=e$ and let $B_D=k\Cent_H(D)f_D$ as in Section~\ref{sec:blocks}. Then $f_D\in kC$ and $f_De=e$. Hence $i_0f_D=i_0$, and $i_0B_Di_0=i_0k\Cent_H(D)i_0=\Lambda(\Cent_E(D))$ by~\eqref{r2:crossed}. By Lemma~\ref{lem:kuelshammer}(i) for $\Cent_H(D)$ and $f_D$ the functor $Z\mapsto i_0Z$ is a Morita equivalence from $B_D$ to $\Lambda(\Cent_E(D))$.

Let $\gamma\in\Gamma$. By Lemma~\ref{lem:centraldefect} there is a unit $u$ of $kCe$ with $u\gamma(i_0)u^{-1}=i_0$. We fix $u$ and set $\gamma'(a)=u\gamma(a)u^{-1}$ for $a\in\Lambda$. This is a ring automorphism of $\Lambda$ which induces the same automorphism of $k$ as $\gamma$. We have $\gamma'(v)=\gamma(v)$ for $v\in P$, because $u$ centralises $P$, and $\gamma'(kPx_g)=kPx_{\gamma(g)}$ by~\eqref{r2:crossed}, where $\gamma(g)$ is the image of $\gamma(\dot{g})$ in $E$. Hence $\gamma'$ maps $\Lambda(\Cent_E(D))$ onto $\Lambda(\Cent_E(\gamma(D)))$. By~\eqref{eq:gammablocks} $\gamma(f_D)=f_{\gamma(D)}$. So $\via{\gamma}{Z}$ is a $B_{\gamma(D)}$-module if $Z$ is a $B_D$-module. For a $B$-module or a $B_D$-module $Z$ the map $\via{\gamma'}{z}\mapsto u\,\via{\gamma}{z}$, $z\in i_0Z$, is an isomorphism
\begin{equation}\label{r2:twist}
 \via{\gamma'}{(i_0Z)}\iso i_0\,\via{\gamma}{Z}.
\end{equation}

\subsection{The cohomology of \texorpdfstring{$P$}{P}}\label{r2:seccoh}

From here to the end of Section~\ref{r2:secbundle} graded algebras need not be finite dimensional, and graded modules over them need not be finitely generated. For $p=2$ let $\delta=1$, $S_1=H^1(P,k)$ and $\omega=0$. For odd $p$ let $\delta=2$, let $S_1$ be the $k$-subspace of $H^2(P,k)$ spanned by the image of the Bockstein homomorphism $H^1(P,\FF_p)\to H^2(P,\FF_p)$, and let $\omega$ be a generator of $\bigwedge^2H^1(P,k)\subseteq H^2(P,k)$. Let $S$ be the subalgebra of $H^*(P,k)$ generated by $S_1$ and let $S_j=S\cap H^{\delta j}(P,k)$. By~\cite[Section~3.5]{Evens91} $S$ is a polynomial ring over $k$ in two variables which form a basis of $S_1$, and $H^*(P,k)$ is equal to $S$ if $p=2$ and to $S\otimes_k\bigwedge H^1(P,k)$ if $p$ is odd. The identity for $p=2$ and the Bockstein homomorphism for odd $p$ give an isomorphism of $k\Aut(P)$-modules
\begin{equation}\label{r2:bockstein}
 \beta\colon k\otimes_{\FF_p}\Hom(P,\FF_p)\to S_1 .
\end{equation}
It is natural in $P$, and for a subgroup $D$ of order $p$ in place of $P$ it is an isomorphism onto $H^\delta(D,k)$. Hence the elements of $S_1$ with restriction $0$ to $D$ form the space $\beta(k\otimes\Hom(P/D,\FF_p))$, which has dimension $1$.

\begin{lemma}\label{r2:cohomology}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$ and $P\iso C_p\times C_p$. With $S_1$ and $\delta$ as in Section~\textup{\ref{r2:seccoh}} let $0\ne\eta\in S_1$. Then there is $a\in\rad(kP)$ with $a^p=0$ such that the following hold.
\begin{enumerate}
\item The restriction $S_1\to\Ext^\delta_{k[a]}(k,k)$ is surjective, and its kernel is $k\eta$.
\item For every subgroup $D'$ of order $p$ of $P$ to which $\eta$ has a nonzero restriction the multiplication map $k[a]\otimes_kkD'\to kP$ is an isomorphism.
\end{enumerate}
If $\eta$ has restriction $0$ to a subgroup $D=\langle g\rangle$ of order $p$ of $P$, then $a=g-1$ satisfies \textup{(i)} and \textup{(ii)}, and $D$ is the only subgroup of order $p$ of $P$ to which $\eta$ has restriction $0$.
\end{lemma}
\begin{proof}
Let $P=\langle g_1\rangle\times\langle g_2\rangle$, let $a_l=g_l-1$ for $l=1,2$ and let $\chi_1,\chi_2$ be the basis of $\Hom(P,\FF_p)$ dual to $g_1,g_2$. By naturality $\zeta_l=\beta(\chi_l)$ is inflated from $\langle g_l\rangle$. For $0\ne(u_1,u_2)\in k^2$ take $a=u_1a_1+u_2a_2$. Every invertible linear change of variables preserves the relations $a_1^p=a_2^p=0$ of $kP$. Hence $k[a]\iso k[t]/(t^p)$ with $t$ corresponding to $a$.

As $\zeta_l$ is inflated from an element of $H^\delta(\langle g_l\rangle,k)$, its restriction to $k[a]$ is the image of this element under the map to $\Ext^\delta_{k[a]}(k,k)$ induced by the composite $k[a]\to kP\to k\langle g_l\rangle$, which sends $a$ to $u_la_l$. To compute this map we use the resolution of $k$ over $k[t]/(t^p)$ with differentials alternately multiplication by $t$ and $t^{p-1}$, starting with $t$ in degree $1$. For $u\in k$ a chain map over $t\mapsto ut$ acts by this substitution in degree $0$. In degrees $1$ and $2$ the substitution is followed by multiplication by $u$ and $u^p$, respectively. By the naturality of $\beta$ the elements of $H^\delta(\langle g_1\rangle,k)$ and $H^\delta(\langle g_2\rangle,k)$ from which $\zeta_1$ and $\zeta_2$ are inflated correspond to the same generator of $\Ext^\delta_{k[t]/(t^p)}(k,k)$ under the isomorphisms $k\langle g_l\rangle\to k[t]/(t^p)$ with $a_l\mapsto t$. Thus relative to this generator the restrictions of $\zeta_l$ are $u_l$ for $p=2$ and $u_l^p$ for odd $p$. For $\eta=s_1\zeta_1+s_2\zeta_2$ the pairs $(u_1,u_2)$ for which $\eta$ has restriction $0$ to $k[a]$ are therefore the nonzero elements of a subspace of $k^2$ of dimension $1$, since $k$ is perfect. For such a pair the restriction $S_1\to\Ext^\delta_{k[a]}(k,k)$ is not $0$, and its kernel is $k\eta$. This proves (i).

(ii) Let $D'=\langle g'\rangle$ be a subgroup of order $p$ to which $\eta$ has a nonzero restriction, and write $g'=g_1^{i_1}g_2^{i_2}$. Then $g'-1\equiv i_1a_1+i_2a_2$ modulo $\rad(kP)^2$, and by~\eqref{r2:bockstein} $\zeta_l=\beta(\chi_l)$ restricts on $D'$ to $i_l\beta(\chi')$, where $\chi'\in\Hom(D',\FF_p)$ has the value $1$ at $g'$. Hence $\eta$ restricts on $D'$ to $s_1i_1+s_2i_2$ times the generator $\beta(\chi')$. If the images of $a$ and $g'-1$ in $\rad(kP)/\rad(kP)^2$ were linearly dependent, then $(i_1,i_2)$ would be a multiple of $(u_1,u_2)$. As $i_l^p=i_l$ in $k$, the restriction of $\eta$ to $D'$ would be $0$, a contradiction. Therefore these images form a basis of $\rad(kP)/\rad(kP)^2$, and $k[a]\otimes_kkD'\to kP$ is surjective. It is bijective, since both sides have dimension $p^2$.

Suppose that $\eta$ has restriction $0$ to $D=\langle g\rangle$. We choose $g_1=g$. Then $\eta\in k\zeta_2$, and we can take $(u_1,u_2)=(1,0)$, which gives $a=g-1$. If $\eta$ had restriction $0$ also to a subgroup of order $p$ different from $D$, then choosing $g_2$ to generate this subgroup would give $\eta\in k\zeta_1\cap k\zeta_2=0$.
\end{proof}

A \emph{point} is a closed point of $\PP^1=\operatorname{Proj}S$. For a point $x$ the corresponding homogeneous prime ideal of $S$ is generated by an element of $S_1$, which we denote by $\eta_x$. We call $x$ \emph{rational} if $\eta_x$ has restriction $0$ to a subgroup $D$ of order $p$ of $P$, and then we write $x=D$. By~\eqref{r2:bockstein} and Lemma~\ref{r2:cohomology} this is a bijection from the set of the $p+1$ subgroups of order $p$ to the set of the rational points. The action of the inertial quotient $E$ on $P$ induces actions on $S$ and on $\PP^1$ by~\eqref{r2:bockstein}. Let $\tilde{E}_x$ be the stabiliser of $x$ in $E$, let $E_x$ be the kernel of the action of $\tilde{E}_x$ on $S_1/k\eta_x$, and let $h_x=|E_x|$ and $n_x=|\tilde{E}_x:E_x|$.

\begin{lemma}\label{r2:stabiliser}
Let $P\iso C_p\times C_p$ and let $E$ be a subgroup of $\Aut(P)$ of order prime to $p$. With $S$ and $S_1$ as in Section~\textup{\ref{r2:seccoh}} let $x$ be a closed point of $\PP^1=\operatorname{Proj}S$ and let $\eta_x\in S_1$ generate its homogeneous prime ideal. Let $\tilde{E}_x=\{g\in E:gx=x\}$, and let $E_x=\ker(\tilde{E}_x\to\Aut_k(S_1/k\eta_x))$ and $h_x=|E_x|$. Then the following hold.
\begin{enumerate}
\item There is $\zeta_x\in S_1\setminus k\eta_x$ such that $\tilde{E}_x$ stabilises $k\zeta_x$. The group $\tilde{E}_x/E_x$ is cyclic and acts faithfully on $k\zeta_x$. The group $E_x$ fixes $\zeta_x$ and acts on $k\eta_x$ by a faithful character $\lambda_x$.
\item If $x$ is not rational, then $E_x=1$.
\item If $x$ is the rational point corresponding to a subgroup $D$ of order $p$ of $P$, then $E_x=\Cent_E(D)$, there is an $E_x$-stable subgroup $D'$ of order $p$ with $P=D\times D'$, and $h_x$ divides $p-1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) As $p\nmid|E|$, the line $k\eta_x$ has an $\tilde{E}_x$-stable complement $k\zeta_x$ in $S_1$, and $k\zeta_x\iso S_1/k\eta_x$. This gives the statements on $\zeta_x$. The group $E$ acts faithfully on $P$, and hence on $S_1$ by~\eqref{r2:bockstein}. Therefore $E_x$ acts faithfully on $k\eta_x$.

(ii) Let $1\ne g\in E_x$. On $S_1$ the element $g$ has the eigenvalues $1$ and $\lambda_x(g)\ne1$. As $S_1\iso k\otimes\Hom(P,\FF_p)$, the characteristic polynomial of $g$ on $S_1$ has coefficients in $\FF_p$ and the root $1$. Hence $\lambda_x(g)\in\FF_p$, and $k\eta_x$ is spanned by $\beta(\chi)$ with $0\ne\chi\in\Hom(P,\FF_p)$. So $x$ is the rational point $\ker\chi$.

(iii) By~\eqref{r2:bockstein} we have $S_1/k\eta_x\iso k\otimes\Hom(D,\FF_p)$. Hence $E_x=\Cent_E(D)$. By Maschke's theorem $P=D\times D'$ with an $E_x$-stable subgroup $D'$. The group $E_x$ acts faithfully on $D'$, and its order divides $p-1$.
\end{proof}

For every point $x$ we fix $\eta_x$ and $\zeta_x$, and we set $\varpi_x=\eta_x^{h_x}$, an element of $S^{E_x}$. For a rational point $x=D$ let $a_x=g-1$ for a generator $g$ of $D$, and let $D'_x$ be a subgroup $D'$ as in Lemma~\ref{r2:stabiliser}(iii). For a nonrational point $x$ let $a_x$ be an element $a$ as in Lemma~\ref{r2:cohomology} for $\eta=\eta_x$ and let $D_x'$ be any subgroup of order $p$ of $P$. Let
\begin{equation}\label{r2:split}
 \Lambda_x=\Lambda(E_x)=\bigoplus_{g\in E_x}kPx_g,\qquad\Lambda'_x=\bigoplus_{g\in E_x}kD'_xx_g,\qquad\Lambda_x=k[a_x]\otimes_k\Lambda'_x .
\end{equation}
The last equation holds by Lemma~\ref{r2:cohomology}(ii), since $a_x$ is central in $\Lambda_x$. In fact $E_x$ centralises $D$ if $x=D$, and $E_x=1$ otherwise. So $\Lambda_x'\iso\Lambda_x/a_x\Lambda_x$. The twisted group algebra $\Lambda_x'$ is symmetric. As $E_x$ is cyclic, the algebra $\bigoplus_{g\in E_x}kx_g$ is commutative and semisimple. Hence its $h_x$ simple modules have dimension $1$, and tensoring with the powers of $\lambda_x$ permutes them transitively. These simple modules are also the simple modules of $\Lambda_x$ and of $\Lambda'_x$.

\subsection{Local parts}\label{r2:seclocal}

Let $x$ be a point with $S$, $E_x$ and $\delta$ as in Section~\ref{r2:seccoh} and $\Lambda_x$ as in~\eqref{r2:split}. By~\eqref{r2:invariants} an element $\xi\in S^{E_x}_j$ with $j\ge1$ is a map $k\to k[\delta j]$ in the stable category of $k[P\rtimes E_x]$. The tensor products with $Z$ are maps $\xi_Z\colon Z\to Z[\delta j]$, natural in $Z\in\smod(\Lambda_x)$. They commute with shifts without signs, since $\delta j$ is even or $p=2$. Thus for $Z,Z'\in\smod(\Lambda_x)$ the space $\sHom^*(Z,Z')$ is a graded $S^{E_x}$-module, and composition is bilinear. In $S$ and its localisations and completions the elements of $S_j$ have degree $j$. In the cohomological grading these elements have degree $\delta j$. The elements of $S^{E_x}_j$ raise the degree in $\sHom^*(Z,Z')$ by $\delta j$. We say that $\xi$ is invertible or nilpotent on $Z$ if $\xi_Z$ has this property, where the powers of $\xi_Z$ are formed with the shifts of $\xi_Z$. For a $k[P\rtimes E_x]$-module $M$ the map $\xi_{M\otimes_kZ}$ is equal to $\xi_M\otimes1$ and to $1\otimes\xi_Z$.

Let $Z\xrightarrow{\xi_Z}Z[\delta j]\xrightarrow{u}U\xrightarrow{v}Z[1]$ be a triangle. By naturality $\xi_Uu=(u\xi_Z)[\delta j]=0$ and $v[\delta j]\,\xi_U=\xi_Z[1]\,v=0$. Hence $\xi_U=u[\delta j]\,f$ with a map $f\colon U\to Z[2\delta j]$, and $\xi_U^2=(\xi_Uu)[\delta j]\,f=0$. This proves that
\begin{equation}\label{r2:cone}
 \text{$\xi^2$ is $0$ on the cone of $\xi_Z$.}
\end{equation}
The same definitions and statements apply to $\smod(k[P\rtimes E_x])$, which is the case $\alpha=1$, and to $\smod(kP)$, with the trivial group in place of $E_x$.

\begin{lemma}\label{r2:detect}
Let $P\iso C_p\times C_p$ and let $E$ and $\Lambda$ be as in~\eqref{r2:crossed}. Let $x$ be a point with $S$, $E_x$ and $\Lambda_x$ as in Section~\textup{\ref{r2:seccoh}}, and let $\Lambda_1$ be one of the algebras $\Lambda_x$, $k[P\rtimes E_x]$ and $kP$. Then the following hold.
\begin{enumerate}
\item A map in $\smod(\Lambda_1)$ is an isomorphism if it induces bijections on the spaces $\sHom^n_{kP}(k,-)$ for all $n\in\ZZ$.
\item For finitely generated $kP$-modules $M$ and $N$ the $S$-module $\Ext^*_{kP}(M,N)$ is finitely generated. A finitely generated $kP$-module $U$ is projective if the elements of a basis of $S_1$ are nilpotent on $U$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $U$ be the cone of such a map. Then $\Ext_{kP}^1(k,U)=0$, and $\Ext^1_{kP}(M,U)=0$ for all finitely generated $kP$-modules $M$ by induction on the length. Hence the $kP$-module $U$ is injective. Therefore it is projective over $kP$, and also over $\Lambda_1$, as $p\nmid|E_x|$, and the map is an isomorphism.

(ii) The first assertion holds for $M=N=k$ by the description of $H^*(P,k)$, and it follows in general by composition series in both variables and the long exact sequences, since $S$ is noetherian and $k$ is the only simple module. An element $\xi$ of the basis acts on $\Ext^*_{kP}(U,k)$ by composition with $\xi_U$, and hence nilpotently. So this finitely generated $S$-module has finite dimension, and $\Ext^n_{kP}(U,k)=0$ for large $n$. Therefore the minimal projective resolution of $U$ is finite. As $kP$ is selfinjective, $U$ is projective.
\end{proof}

\begin{lemma}\label{r2:nilpotent}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$ and $A$ a symmetric $k$-algebra. For $j\ge1$ let $\tau_Z\colon Z\to Z[j]$, $Z\in\smod(A)$, be a natural transformation. For $m\ge1$ let $\tau_Z^m\colon Z\to Z[mj]$ be the composite of $\tau_Z,\tau_Z[j],\dots,\tau_Z[(m-1)j]$. Then the following hold.
\begin{enumerate}
\item Let $Z'\to Z\to Z''\to Z'[1]$ be a triangle in $\smod(A)$, and let $m',m''\ge1$ be such that $\tau_{Z'}^{m'}=0$ and $\tau_{Z''}^{m''}=0$. Then $\tau_Z^{m'+m''}=0$.
\item Let $m\ge1$ be such that $\tau_T^m=0$ for every simple $A$-module $T$, and let $l$ be the Loewy length of $A$. Then $\tau_Z^{lm}=0$ for all $Z\in\smod(A)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $i\colon Z'\to Z$ and $\pi\colon Z\to Z''$ be the first two maps of the triangle. By naturality $\pi[m''j]\,\tau_Z^{m''}=\tau_{Z''}^{m''}\pi=0$. Hence $\tau_Z^{m''}=i[m''j]f$ with a map $f\colon Z\to Z'[m''j]$, and $\tau_Z^{m'+m''}=(\tau_Z^{m'}i)[m''j]\,f=(i[m'j]\,\tau_{Z'}^{m'})[m''j]\,f=0$.

(ii) By naturality $\tau_Z^m=0$ for all semisimple modules $Z$. The Loewy length of an $A$-module $Z$ is at most $l$. Hence (ii) follows from (i) by induction on the Loewy length of $Z$.
\end{proof}

We complete graded rings and modules separately in each degree. For a point $x$ we use the notation of Section~\ref{r2:seccoh}. In the definition of local parts and in Lemma~\ref{r2:localpart} we write $\zeta=\zeta_x$, $\eta=\eta_x$, $h=h_x$, and $\varpi=\varpi_x$. Let $t_x=\varpi_x\zeta_x^{-h_x}$. The completion of $S[\zeta^{-1}]$ at $(\eta)$ is
\begin{equation*}
 \hat{S}_x=k[[\eta/\zeta]][\zeta,\zeta^{-1}],\qquad \hat{S}_x^{E_x}=k[[t_x]][\zeta,\zeta^{-1}] .
\end{equation*}
The second equality follows from Lemma~\ref{r2:stabiliser}(i). Let $\hat{H}_x=\hat{S}_x\otimes_SH^*(P,k)$ with the cohomological grading.

Let $\mathcal{L}_x(\Lambda_x)$ be the idempotent completion of the additive category which has an object $Z_x$ for each $Z\in\smod(\Lambda_x)$, the graded spaces of maps
\begin{equation*}
 \sHom_{\Lambda_x}^*(Z_x,Z'_x)=\hat{S}_x^{E_x}\otimes_{S^{E_x}}\sHom_{\Lambda_x}^*(Z,Z')
\end{equation*}
and the composition extended by bilinearity. The morphisms are the maps of degree $0$. The shifts extend to $\mathcal{L}_x(\Lambda_x)$, and for a map $f$ in $\smod(\Lambda_x)$ we write $f_x=1\otimes f$. We call $Z_x$ and $f_x$ the \emph{local parts} of $Z$ and $f$ at $x$, respectively. For $kP$ we define the category $\mathcal{L}_x(kP)$ and the local parts by replacing $E_x$ by the trivial group and $\Lambda_x$ by $kP$. Restriction to $P$ extends to these categories by~\eqref{r2:invariants} and the inclusion $\hat{S}_x^{E_x}\subseteq\hat{S}_x$.

\begin{lemma}\label{r2:localpart}
Let $P\iso C_p\times C_p$ and let $E$ and $\Lambda$ be as in~\eqref{r2:crossed}. For a point $x$ let $E_x$, $\Lambda_x$, $\zeta=\zeta_x$ and $\varpi=\varpi_x$ be as in Section~\textup{\ref{r2:seccoh}}. We use $\hat{S}_x$ and the local parts of Section~\textup{\ref{r2:seclocal}}. Suppose that $Z$ and $Z'$ are finitely generated modules over the same algebra, either $\Lambda_x$ or $kP$. Then the following hold.
\begin{enumerate}
\item For every triangle in $\smod(\Lambda_x)$ or in $\smod(kP)$ the long exact sequences of maps into and out of the triangle remain exact on passing to local parts. Let $Z_1\to Z_2\to Z_3\to Z_1[1]$ and $Z_1'\to Z_2'\to Z_3'\to Z_1'[1]$ be triangles in one of these two categories, and let $u_1\colon(Z_1)_x\to(Z_1')_x$ and $u_2\colon(Z_2)_x\to(Z_2')_x$ be maps such that the square formed by $u_1$, $u_2$ and the local parts of the first maps of the triangles commutes. Then there is a map $u_3\colon(Z_3)_x\to(Z_3')_x$ such that the squares formed by $u_2,u_3$ with the local parts of the second maps and by $u_3,u_1[1]$ with those of the third maps commute.
\item If $\varpi$ is nilpotent on $Z$ or on $Z'$, then $\sHom^*(Z,Z')\to\sHom^*(Z_x,Z'_x)$ is bijective. We have $Z_x=0$ if and only if $\varpi$ is invertible on $Z$.
\item The graded module $\sHom^*(Z_x,Z'_x)$ is finitely generated over $\hat{S}_x^{E_x}$ for $\Lambda_x$-modules and over $\hat{S}_x$ for $kP$-modules. In both cases $\sHom^*(Z_x,Z'_x)$ is obtained from $\sHom^*(Z,Z')$ by inverting $\zeta$ and completing at $(\varpi)$ in each degree. The Krull--Schmidt theorem holds in $\mathcal{L}_x(\Lambda_x)$ and $\mathcal{L}_x(kP)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For $\Lambda_x$ the extension of scalars from $S^{E_x}=k[\zeta,\varpi]$ to $\hat{S}_x^{E_x}$ is flat. It inverts $\zeta$ and then extends scalars from $k[t_x]$ to $k[[t_x]]$, a torsion-free module over a principal ideal domain. This proves exactness, also for maps to and from direct summands. For each shift of the second triangle the map from morphisms of triangles to commutative squares is surjective by the axioms of a triangulated category. Take the direct sum of these surjections over all shifts. The source and the target of this sum are kernels of $S^{E_x}$-linear maps between finite direct sums of graded spaces of maps, and the extension of scalars is exact. Hence this sum remains surjective after the extension of scalars, and in particular in degree $0$. For $kP$ the extension of scalars with $\eta$ in place of $\varpi$ is again flat and preserves the exact sequences and surjections. In particular a map whose cone has zero local part induces an isomorphism on local parts.

(ii) Suppose that $\varpi$ is nilpotent on $Z$. Let $U$ be the cone of $\zeta_Z$. By~\eqref{r2:cone} $\zeta$ is nilpotent on $U$. Over $kP$ the element $\eta$ is nilpotent on $Z[\delta]$ and on $Z[1]$, since $\varpi=\eta^h$ and $\eta$ commutes with shifts. Hence it is nilpotent on $U$ by Lemma~\ref{r2:nilpotent}(i). So $U$ is projective by Lemma~\ref{r2:detect}(ii), as $p\nmid|E_x|$. Thus $\zeta_Z$ is invertible. Therefore multiplication by $\zeta$ is a bijection on $\sHom^*(Z,Z')$, and a power of $\varpi$ annihilates this space. So the extension of scalars in the definition of $\sHom^*(Z_x,Z'_x)$ does not change it. This also applies if $\varpi$ is nilpotent on $Z'$. If $\varpi$ is invertible on $Z$, then multiplication by $\varpi$ is also a bijection on $\sEnd^*(Z_x)$, which is therefore zero by (iii) and Nakayama's lemma in each degree, since $t_x=\varpi\zeta^{-h}$. The proof of (iii) does not use (ii). Conversely, if $Z_x=0$, then the local part of the cone of $\varpi_Z$ is zero by (i). By~\eqref{r2:cone} and the first assertion of (ii) its identity is zero.

(iii) By~\eqref{r2:invariants} and Lemma~\ref{r2:detect}(ii) the spaces of maps in nonnegative degrees form a finitely generated module over $S^{E_x}$, since $S$ is finite over $S^{E_x}$. After inverting $\zeta$ every homogeneous element is the product of a power of $\zeta^{-1}$ and the image of an element of nonnegative degree. Hence the asserted finite generation holds. Before the completion every component is a finitely generated $k[t_x]$-module. Therefore its tensor product with $k[[t_x]]$ over $k[t_x]$ is its completion. For $kP$ use $\eta/\zeta$ instead. Its powers and those of $t_x$ define the same topology. Each endomorphism ring is finite as a module over the complete local ring $k[[t_x]]$ and thus semiperfect. Idempotents split by construction.
\end{proof}

For every point $x$ we have $(1+a_x)^p=1$. Let $D_x=\langle1+a_x\rangle$, a group of order $p$ of units of $kP$. Then $kD_x=k[a_x]$, and by Lemma~\ref{r2:cohomology}(ii) $kP$ is the group algebra of the group $P_x=D_x\times D'_x$. If $x=D$ is rational, then $D_x=D$ and $P_x=P$. Let $D'_x=\langle g'\rangle$. For a $kP$-module $Z$ we regard $Z$ as a $kP_x$-module and form the tensor product over $k$ of $Z$ and the exact sequence
\begin{equation}\label{r2:koszul}
 0\to k\to k[P_x/D_x]\xrightarrow{\ d\ }k[P_x/D_x]\to k\to0
\end{equation}
of $kP_x$-modules. The first map sends $1$ to $\sum_{u\in P_x/D_x}u$, the last map is the augmentation and $d$ is multiplication by $g'D_x-1$. The class of the resulting exact sequence, on which $P_x$ acts diagonally, gives a natural map $\tilde{\eta}_Z\colon Z\to Z[2]$ in $\smod(kP)$, which commutes with shifts. The element $\eta_x^{2/\delta}$ of $H^2(P,k)$ is $\eta_x^2$ for $p=2$ and $\eta_x$ for odd~$p$.

\begin{lemma}\label{r2:fibre}
Let $P\iso C_p\times C_p$ and let $E$ and $\Lambda$ be as in~\eqref{r2:crossed}. For a point $x$ let $\delta$, $\eta_x$ and $\Lambda_x$ be as in Section~\textup{\ref{r2:seccoh}}. We use the local parts of Section~\textup{\ref{r2:seclocal}}. Let $D_x$ and $D'_x=\langle g'\rangle$ be as in the construction of~\eqref{r2:koszul}, and let $\tilde{\eta}$ be the natural transformation defined by tensoring with this sequence. Then the following hold.
\begin{enumerate}
\item There is $s\in k^\times$ such that $\tilde{\eta}_Z-s(\eta_x^{2/\delta})_Z$ is nilpotent for all $Z\in\smod(kP)$.
\item Restriction to $kD_x$ extends to functors from $\mathcal{L}_x(\Lambda_x)$ and from $\mathcal{L}_x(kP)$ to $\smod(kD_x)$. For $Z\in\smod(\Lambda_x)$ or $\smod(kP)$ we have $Z_x=0$ if and only if $Z$ is projective over $kD_x$.
\item Let $Z$ and $Z'$ be objects of the same category, either $\smod(\Lambda_x)$ or $\smod(kP)$. Then $Z_x\iso Z'_x$ if and only if for some $m\ge0$ there is a map $Z\to Z'[\delta m]$ whose restriction to $kD_x$ is an isomorphism in $\smod(kD_x)$.
\item Let $Z,Z'\in\smod(kP)$. For $j\in\ZZ$ let $\mathcal{E}^j=\sHom^j_{kP}(Z_x,Z'_x)$ and $\mathcal{D}^j=\sHom^j_{kD_x}(Z,Z')$, and let $\partial f=g'^{-1}fg'-f$ for $f\in\mathcal{D}^j$. Suppose that the composition with $(\tilde{\eta}_{Z'})_x$ is injective on $\bigoplus_j\mathcal{E}^j$. Then for every $j\in\ZZ$ there is an exact sequence
\begin{equation*}
 0\to\operatorname{coker}(\partial|\mathcal{D}^{j-1})\to\mathcal{E}^j/(\tilde{\eta}_{Z'})_x\mathcal{E}^{j-2}\to\ker(\partial|\mathcal{D}^j)\to0 .
\end{equation*}
The map to $\ker(\partial|\mathcal{D}^j)$ is induced by the restriction $\mathcal{E}^j\to\mathcal{D}^j$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $\xi$ be the inflation of a generator of $\Ext^\delta_{k[P_x/D_x]}(k,k)$. Then $\xi$ restricts to $0$ on $kD_x$ and to a generator on $kD'_x$. If $p$ is odd, then products of elements of degree $1$ are $0$ in the cohomology of a group of order $p$, and $\omega$ restricts to $0$ on both subalgebras. As $\xi\in S_1\oplus k\omega$, by Lemma~\ref{r2:cohomology}(i) we can write $\xi=s_1\eta_x+s_2\omega$ with $s_1\in k^\times$ and $s_2\in k$. The two middle terms of~\eqref{r2:koszul} are projective over $k[P_x/D_x]$. Hence the class of this sequence is an isomorphism $k\to k[2]$ in $\smod(k[P_x/D_x])$, and it generates the one-dimensional space $\Ext^2_{k[P_x/D_x]}(k,k)$. The element $\xi^{2/\delta}$ is also inflated from a generator of this space, since for $p=2$ the cohomology ring of a group of order $2$ over $k$ is a polynomial ring in one variable of degree $1$. Thus $\tilde{\eta}_k=s_3\xi^{2/\delta}$ with $s_3\in k^\times$. Let $s=s_3s_1^{2/\delta}$. Then $\tilde{\eta}_k-s\eta_x^{2/\delta}$ is a multiple of $\omega$. As $\omega^2=0$, (i) follows from Lemma~\ref{r2:nilpotent}(ii) for the maps $\tilde{\eta}_Z-s(\eta_x^{2/\delta})_Z$.

(ii) The commuting maps $\tilde{\eta}_Z$ and $s(\eta_x^{2/\delta})_Z$ differ by a nilpotent map by (i). Hence one is invertible if and only if the other is. As $(\eta_x^{2/\delta})_Z$ is a power of $(\eta_x)_Z$, both are invertible if and only if $(\eta_x)_Z$ is invertible. If $Z$ is projective over $kD_x$, then $k[P_x/D_x]\otimes_kZ\iso kP\otimes_{kD_x}Z$ is projective and $\tilde{\eta}_Z$ is invertible by~\eqref{r2:koszul}. Hence $\varpi_x$ is invertible on $Z$, also over $\Lambda_x$ by Lemma~\ref{r2:detect}(i) when $Z$ is a $\Lambda_x$-module. Conversely, the group $D_x$ acts trivially on the terms of~\eqref{r2:koszul}. So this sequence splits over $kD_x$, and $\tilde{\eta}_Z$ restricts to zero over $kD_x$. Hence $(\eta_x)_Z$ restricts to a nilpotent map by (i). Thus if $\varpi_x$ is invertible, then $Z$ is projective over $kD_x$. This proves the equivalence by Lemma~\ref{r2:localpart}(ii).

The restriction of $(\zeta_x)_Z$ to $kD_x$ is an isomorphism. Indeed let $U$ be the cone of $(\zeta_x)_Z$, and let $U'$ be the cone of $(\eta_x)_U$ over $kP$. By~\eqref{r2:cone} $\zeta_x^2$ is $0$ on $U$ and $\eta_x^2$ is $0$ on $U'$. By Lemma~\ref{r2:nilpotent}(i) $\zeta_x$ is nilpotent on $U'$. Hence $U'$ is projective by Lemma~\ref{r2:detect}(ii), and $\eta_x$ is invertible on $U$. By Lemma~\ref{r2:localpart}(ii) and the equivalence just proved $U$ is projective over $kD_x$. Thus restriction extends first by inverting $\zeta_x$ and then to the completion, since on each source a power of $\eta_x$ restricts to zero. The resulting maps are compatible with composition. Before completion this follows from the bilinearity of the composition, and after completion it follows by truncation of the series. So restriction defines a functor on the local parts of modules, and this functor extends to direct summands, since idempotents split in $\smod(kD_x)$.

(iii) Let $Z\to Z'[\delta m]$ be a map whose restriction to $kD_x$ is an isomorphism in $\smod(kD_x)$. Its cone is projective over $kD_x$. Thus the map induces an isomorphism on local parts by (ii) and Lemma~\ref{r2:localpart}(i), and $\zeta_x^m$ gives an isomorphism $Z'_x\to Z'_x[\delta m]$. Conversely, the restriction of an isomorphism $Z_x\to Z'_x$ is by (ii) the restriction of a fraction $\zeta_x^{-m}f$ after truncating the series and taking a common denominator. Then $f$ has the required property.

(iv) Let $\mathcal{I}=k[P_x/D_x]\otimes_kZ'$. We write a $kP$-linear map $f\colon Z\to\mathcal{I}$ as $f(z)=\sum_{l\in\ZZ/p}g'^lD_x\otimes f_l(z)$. Then $f\mapsto f_0$ is an isomorphism from $\Hom_{kP}(Z,\mathcal{I})$ to $\Hom_{kD_x}(Z,Z')$. If $f$ is the composite of a map $Z\to Z'$ and the map $Z'\to\mathcal{I}$ given by the first map in~\eqref{r2:koszul}, then $f_0$ is this map $Z\to Z'$. As $f(g'z)=g'f(z)$, we have $f_{-1}(z)=g'^{-1}f_0(g'z)$. Hence composition with $d\otimes1_{Z'}$ maps $f_0$ to $f_{-1}-f_0=\partial f_0$. This is the adjunction for restriction to $D_x$ and coinduction to $P_x$. Both functors are exact and preserve projective modules. Thus $\sHom^j_{kP}(Z,\mathcal{I})\iso\mathcal{D}^j$ with these descriptions of the maps. This remains true on passing to local parts. Indeed $S$ acts by composition on the right. Therefore on $\mathcal{D}^*$ the element $\zeta_x$ acts invertibly and $\eta_x$ nilpotently by the proof of (ii).

Let $Z''$ be the image of $d\otimes1_{Z'}$ in $\mathcal{I}$ and $\mathcal{C}^j=\sHom^j_{kP}(Z_x,Z''_x)$. The triangles given by $0\to Z''\to \mathcal{I}\to Z'\to0$ and $0\to Z'\to \mathcal{I}\to Z''\to0$ have third maps $\mu_1\colon Z'\to Z''[1]$ and $\mu_2\colon Z''\to Z'[1]$ with $\mu_2[1]\mu_1=\pm\tilde{\eta}_{Z'}$. We also write $\mu_1$, $\mu_2$ and $\tilde{\eta}_{Z'}$ for composition with the corresponding maps of local parts. By hypothesis $\tilde{\eta}_{Z'}$ is injective, and hence so is $\mu_1$. Thus by Lemma~\ref{r2:localpart}(i) the first triangle gives exact sequences $0\to\mathcal{E}^{j-1}\to\mathcal{C}^j\to\mathcal{D}^j\to0$ with maps $\mu_1$ and $\rho$. The second one gives exact sequences $\mathcal{E}^j\to\mathcal{D}^j\to\mathcal{C}^j\to\mathcal{E}^{j+1}$ with maps $\iota$, $\pi$ and $\mu_2$, and $\rho\pi=\partial$. If $\partial f=0$, then $\pi f=\mu_1f'$ with $f'\in\mathcal{E}^{j-1}$. Hence $\tilde{\eta}_{Z'}f'=\pm\mu_2\pi f=0$ and $f'=0$. Therefore $\ker\partial=\ker\pi=\iota\mathcal{E}^j$. The kernel of the induced map $\mathcal{E}^j/\tilde{\eta}_{Z'}\mathcal{E}^{j-2}\to\ker\partial$ is
\begin{equation*}
 \mu_2\mathcal{C}^{j-1}/\mu_2\mu_1\mathcal{E}^{j-2}\iso\mathcal{C}^{j-1}/(\pi\mathcal{D}^{j-1}+\mu_1\mathcal{E}^{j-2})\iso\mathcal{D}^{j-1}/\partial\mathcal{D}^{j-1} .
\end{equation*}
This proves (iv).
\end{proof}

Let $x$ be a point. For a $\Lambda$-module $Z$ we denote by $Z_x$ the local part at $x$ of the restriction of $Z$ to $\Lambda_x$. The elements of $S^E$ act on $\smod(\Lambda)$ by tensor products, in the same way as $S^{E_x}$ acts on $\smod(\Lambda_x)$. For homogeneous elements $d,u\in S^E$ of positive degree and a graded $S^E$-module $N$ we write
\begin{equation*}
 \mathcal{C}_{d,u}(N)=\varprojlim_{m\ge1}N[d^{-1}]/u^mN[d^{-1}],
\end{equation*}
where we take the limit in each degree. Then $\mathcal{C}_{d,u}(N)$ is a graded module over the graded ring $\mathcal{C}_{d,u}(S^E)$.

\begin{lemma}\label{r2:orbit}
Let $P\iso C_p\times C_p$ and let $E$ and $\Lambda$ be as in~\eqref{r2:crossed}. For a point $x$ let $S$, $\tilde{E}_x$, $E_x$, $\Lambda_x$, $\zeta_x$ and $n=n_x$ be as in Section~\textup{\ref{r2:seccoh}}. We use $\hat{S}_x$ and the local parts of Section~\textup{\ref{r2:seclocal}}. Then the following hold.
\begin{enumerate}
\item We have $\zeta_x^n\in\hat{S}_x^{\tilde{E}_x}$ and $\hat{S}_x^{E_x}=\bigoplus_{i=0}^{n-1}\zeta_x^i\hat{S}_x^{\tilde{E}_x}$. The degrees of the homogeneous units of $\hat{S}_x^{\tilde{E}_x}$ are the multiples of $n$.
\item There are homogeneous elements $d,u\in S^E$ of positive degree such that $d$ does not vanish at any point of the orbit $Ex$ and the set of zeros of $u$ in $\PP^1$ is $Ex$. For any such pair $d,u$ let $\mathcal{C}_{d,u}$ denote completion at $(u)$ in each degree after inverting $d$. Then there is an isomorphism $\mathcal{C}_{d,u}(S^E)\iso\hat{S}_x^{\tilde{E}_x}$ of graded $S^E$-algebras. For each such pair $d,u$ and all finitely generated $\Lambda$-modules $Z,Z'$ there is an isomorphism of graded $\hat{S}_x^{E_x}$-modules, compatible with composition,
\begin{equation*}
 \sHom_{\Lambda_x}^*(Z_x,Z_x')\iso\hat{S}_x^{E_x}\otimes_{\hat{S}_x^{\tilde{E}_x}}\mathcal{C}_{d,u}\bigl(\sHom_\Lambda^*(Z,Z')\bigr).
\end{equation*}
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\chi_x$ be the character by which $\tilde{E}_x$ acts on $k\zeta_x$. By Lemma~\ref{r2:stabiliser}(i) it generates $\Hom(\tilde{E}_x/E_x,k^\times)$. Let $M$ be a graded $\hat{S}_x^{E_x}$-module with a semilinear action of $\tilde{E}_x/E_x$ preserving degrees. As $p\nmid|\tilde{E}_x|$, $M$ is the direct sum of its weight spaces. The multiplication by the unit $\zeta_x^i$ maps the space of invariants $M^{\tilde{E}_x}$ onto the weight space of $\chi_x^i$. Hence
\begin{equation}\label{r2:weights}
 M=\bigoplus_{i=0}^{n-1}\zeta_x^iM^{\tilde{E}_x}=\hat{S}_x^{E_x}\otimes_{\hat{S}_x^{\tilde{E}_x}}M^{\tilde{E}_x} .
\end{equation}
(i) The first statement is~\eqref{r2:weights} for $M=\hat{S}_x^{E_x}$. The homogeneous units of $\hat{S}_x^{E_x}$ are the elements $\zeta_x^jf(t_x)$ with $f(0)\ne0$. If such an element is invariant under $\tilde{E}_x$, then $\chi_x^j=1$, and $n$ divides $j$. This proves (i).

(ii) Let $d$ be the product of the $E$-conjugates of a linear form which does not vanish at any point of $Ex$, and let $u$ be the product of the $E$-conjugates of $\eta_x$. These elements have the required properties. Now let $d,u$ be any elements with these properties. As $k$ is algebraically closed, $u$ is a product of linear forms. Since $E$ fixes $u$ and permutes the points of $Ex$ transitively, $u$ is a scalar multiple of $\prod_{y\in Ex}\eta_y^j$ for some $j\ge1$. For distinct $y,z\in Ex$ the sum of the ideals $(\eta_y)$ and $(\eta_z)$ in $S[d^{-1}]$ contains $S_1$ and hence the unit $d$ of positive degree. Modulo $\eta_y$ the element $d$ is a nonzero scalar multiple of $\zeta_y^{\deg d}$, since $d$ does not vanish at $y$. For $m\ge1$ it follows that inverting either $d$ or $\zeta_y$ in $S/(\eta_y^m)$ makes the other a unit. Hence $S[d^{-1}]/\eta_y^mS[d^{-1}]\iso S[\zeta_y^{-1}]/\eta_y^mS[\zeta_y^{-1}]$ for all $y\in Ex$ and $m\ge1$.

Let $M$ be a graded $S$-module with a semilinear action of $E$ preserving degrees, and let $m\ge1$. We apply the Chinese remainder theorem to the ideals $(\eta_y^{jm})$ of $S[d^{-1}]$ with $y\in Ex$ and tensor with $M$ over $S$. This gives
\begin{equation*}
 M[d^{-1}]/u^mM[d^{-1}]\iso
 \prod_{y\in Ex}M[\zeta_y^{-1}]/\eta_y^{jm}M[\zeta_y^{-1}].
\end{equation*}
The action of $E$ permutes the factors transitively, and $\tilde{E}_x$ acts on the factor at $x$ since it stabilises $k\zeta_x$ and $k\eta_x$. As $p\nmid|E|$ and $E$ fixes $d$ and $u$, the space of invariants of $E$ on the left is $M^E[d^{-1}]/u^mM^E[d^{-1}]$. On the right the projection onto the factor at $x$ maps the space of invariants of $E$ isomorphically onto the space of invariants of $\tilde{E}_x$ in this factor. For $M=S$ these maps are homomorphisms of graded $S^E$-algebras, and in the limit over $m$ they give $\mathcal{C}_{d,u}(S^E)\iso\hat{S}_x^{\tilde{E}_x}$.

Now let $M=\sHom^*_{kP}(Z,Z')$. Then $M^E=\sHom_\Lambda^*(Z,Z')$ by~\eqref{r2:invariants}, and the limit over $m$ of the factors at $x$ is $\sHom^*_{kP}(Z_x,Z'_x)$ by Lemma~\ref{r2:localpart}(iii). Hence
\begin{equation*}
 \mathcal{C}_{d,u}\bigl(\sHom_\Lambda^*(Z,Z')\bigr)\iso\sHom^*_{kP}(Z_x,Z'_x)^{\tilde{E}_x}.
\end{equation*}
By~\eqref{r2:invariants} for $E'=E_x$ we have $\sHom^*_{kP}(Z,Z')^{E_x}\iso\sHom^*_{\Lambda_x}(Z,Z')$. As $p\nmid|E_x|$ and $E_x$ fixes $\zeta_x$ and $\varpi_x$, inverting $\zeta_x$ and completing at $(\varpi_x)$ commute with taking the invariants of $E_x$. Hence $\sHom^*_{kP}(Z_x,Z'_x)^{E_x}\iso\sHom^*_{\Lambda_x}(Z_x,Z'_x)$ by Lemma~\ref{r2:localpart}(iii). Now~\eqref{r2:weights} for the module $\sHom^*_{\Lambda_x}(Z_x,Z'_x)$ with the action of $\tilde{E}_x/E_x$ gives the isomorphism for $Z$ and $Z'$. It is compatible with composition, since the maps to the quotients and the projections onto the factors have this property.
\end{proof}

\subsection{Global sections}

\begin{lemma}\label{r2:sections}
Let $P\iso C_p\times C_p$ and let $S$ and $\delta$ be as in Section~\textup{\ref{r2:seccoh}}. For finitely generated $kP$-modules $Z,Z'$ and $j\in\ZZ$ let $\mathcal{H}^j(Z,Z')$ be the sheaf on $\PP^1=\operatorname{Proj}S$ given by the graded $S$-module with component $\sHom_{kP}^{\delta m+j}(Z,Z')$ in degree $m$ for each $m\in\ZZ$. Then the natural map $\sHom_{kP}^j(Z,Z')\to H^0(\PP^1,\mathcal{H}^j(Z,Z'))$ is surjective.
\end{lemma}
\begin{proof}
By Lemma~\ref{r2:detect}(ii) the truncation of this graded module to $\delta m+j>0$ is finitely generated over $S$. Hence the sheaf is coherent, and $\mathcal{H}^{j+\delta}(Z,Z')=\mathcal{H}^j(Z,Z')(1)$. By Lemma~\ref{r2:localpart}(iii) for $kP$-modules, the completed stalk of $\mathcal{H}^j(Z,Z')$ at a point $x$ is $\sHom_{kP}^j(Z_x,Z'_x)$.

Choose a point $x$ where $\mathcal{H}^j(Z,Z')$ is torsion-free. This is possible since the sheaf is coherent. Let $\eta=\eta_x$, which vanishes only at $x$. Outside $x$ a global section $s$ is therefore given by $f/\eta^m$ with $m\ge1$ and $f\in\sHom^{j+\delta m}_{kP}(Z,Z')$. Hence $f$ and $\eta^ms$ give the same section everywhere, since $\mathcal{H}^{j+\delta m}(Z,Z')=\mathcal{H}^j(Z,Z')(m)$ is torsion-free at $x$.

Let $U$ be the cone of $\eta^m\colon Z'[j]\to Z'[j+\delta m]$. The image of $f$ in $\sHom_{kP}(Z,U)$ becomes zero on passing to local parts at $x$, since $f_x=\eta^ms_x$, where $s_x$ is the image of $s$ in the completed stalk $\sHom_{kP}^j(Z_x,Z'_x)$. By~\eqref{r2:cone} $\eta$ is nilpotent on $U$. Thus the image of $f$ is zero by Lemma~\ref{r2:localpart}(ii), and by exactness $f=\eta^mf_0$ with $f_0\in\sHom^j_{kP}(Z,Z')$. Then $f_0$ gives $s$ outside $x$, and hence everywhere, since $\mathcal{H}^j(Z,Z')$ is torsion-free at $x$.
\end{proof}

\subsection{Automorphisms of \texorpdfstring{$S^E$}{the ring of invariants}}

By Lemma~\ref{lem:singular}(i) and the Morita equivalence $Z\mapsto i_0Z$ the self-equivalences of $\Dsg(B)$ correspond to those of $\smod(\Lambda)$. From now on $\Phi$ is a $k$-linear self-equivalence of the triangulated category $\smod(\Lambda)$, and $\Phi[1]$ denotes the self-equivalence $Z\mapsto\Phi(Z)[1]$. Let $V=\Lambda\otimes_{kP}k$ and $r=|E|=\dim V$. The group $P$ acts trivially on $V$, and $V$ is the regular module of $k_\alpha E$. Hence $V$ is the direct sum of the simple $\Lambda$-modules $T$, each with multiplicity $\dim T$. By~\eqref{r2:invariants}
\begin{equation}\label{r2:endV}
 \sEnd_\Lambda^{\delta j}(V)=\bigl((S_j\oplus\omega S_{j-1})\otimes_k\End_k(V)\bigr)^E\quad(j\ge1),\qquad\omega^2=0 .
\end{equation}

For odd $p$ the line $k\omega$ is stable under $E$, although $\omega$ need not be fixed. Let $E$ act on a ring $R$ in which $\omega$ is defined. By the multiples of $\omega$ in $R^E$ we mean the elements of $R^E\cap\omega R$.

\begin{lemma}\label{r2:action}
Let $P\iso C_p\times C_p$ and let $E$ and $\Lambda$ be as in~\eqref{r2:crossed}. We use $S$ and $\delta$ of Section~\textup{\ref{r2:seccoh}}. For $\xi\in S^E_j$ with $j\ge1$ let $\xi_Z\colon Z\to Z[\delta j]$ be its action by tensor product on $Z\in\smod(\Lambda)$ as in Section~\textup{\ref{r2:seclocal}}. Let $\Phi$ be a $k$-linear self-equivalence of the triangulated category $\smod(\Lambda)$ and let $\Phi[1](Z)=\Phi(Z)[1]$. Then the following hold.
\begin{enumerate}
\item There is exactly one automorphism $\varphi$ of the graded algebra $S^E$ such that $\Phi(\xi_Z)-\varphi(\xi)_{\Phi(Z)}$ is nilpotent for all $Z\in\smod(\Lambda)$ and all homogeneous $\xi\in S^E$ of positive degree. Moreover $\varphi$ satisfies this condition for $\Phi[1]$.
\item There is a power $p^l$ of $p$ such that $\Phi(\xi_Z)^{p^l}=\varphi(\xi)_{\Phi(Z)}^{p^l}$ for all $Z\in\smod(\Lambda)$ and all homogeneous $\xi\in S^E$ of positive degree.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\xi\in S^E_j$ with $j\ge1$. As $\Phi$ is an equivalence, there is a natural transformation $\tau$ from the identity to $[\delta j]$ on $\smod(\Lambda)$ with $\tau_{\Phi(Z)}=\Phi(\xi_Z)$ for all $Z$, and $\tau_{Z[1]}=\tau_Z[1]$, since the maps $\xi_Z$ commute with shifts without signs. We regard $S$ as the ring of polynomial functions on $S_1\dual$. For every $kE$-module $U$ and every nonzero $v\in S_1\dual$ with trivial stabiliser we have a surjection
\begin{equation}\label{r2:descent}
 \bigoplus_{m\ge1}(S_m\otimes_kU)^E\to U,\qquad f\mapsto f(v).
\end{equation}
Indeed let $a\in S$ be a polynomial with value $1$ at $v$ and $0$ on the rest of the orbit of $v$, and let $a'\in S_1$ have the value $1$ at $v$. For $u\in U$ the sum of the $E$-conjugates of $aa'\otimes u$ has the value $u$ at $v$. Its homogeneous components have positive degree, since $a'$ has degree $1$.

Let $\mathcal{K}=(S\otimes_k\End_k(V))^E$. Let $f$ be an element of $\mathcal{K}$ which commutes with all elements of positive degree. By~\eqref{r2:descent} for $U=\End_k(V)$ the value of $f$ at every such $v$ is a scalar matrix. These $v$ are dense since $E$ acts faithfully. Hence $f$ belongs to $S^E$. By naturality $\tau_V$ commutes with $\sEnd_\Lambda^{\delta m}(V)$ for all $m$. The part of degree $m\ge1$ of $\mathcal{K}$ is by~\eqref{r2:endV} the quotient of $\sEnd_\Lambda^{\delta m}(V)$ by the multiples of $\omega$. Therefore the image of $\tau_V$ in $\mathcal{K}$ is an element $\varphi(\xi)$ of $S_j^E$, and $\tau_V-\varphi(\xi)_V$ is a multiple of $\omega$. Hence $\tau_T-\varphi(\xi)_T$ is nilpotent for every simple $\Lambda$-module $T$, and $\tau_Z-\varphi(\xi)_Z$ is nilpotent for all $Z$ by Lemma~\ref{r2:nilpotent}(ii). This is the first property. If $s\in S_j^E$ is nilpotent on $V$, then $s=0$ by~\eqref{r2:endV}. Hence $\varphi(\xi)$ is unique.

By naturality the maps $\Phi(\xi_Z)$ and $\varphi(\xi')_{\Phi(Z)}$ for all $\xi$, $\xi'$ and $Z$ commute with each other. Hence $\varphi$ is linear in each positive degree and multiplicative by uniqueness. We extend it by the identity on $S^E_0=k$. If $\varphi(\xi)=0$, then $\Phi(\xi_V)$ and $\xi_V$ are nilpotent, and $\xi=0$. Hence $\varphi$ is injective, and it is bijective since the spaces $S^E_j$ have finite dimension. Since the maps $\xi_Z$ commute with shifts, the condition on $\varphi$ also holds for $\Phi[1]$. On every simple module the difference $\tau_T-\varphi(\xi)_T$ has square $0$. By Lemma~\ref{r2:nilpotent}(ii) its power with exponent twice the Loewy length of $\Lambda$ is $0$ on every module. We may therefore take any $p^l$ at least this large, since the maps commute and $k$ has characteristic $p$.
\end{proof}

For a point $x$ let $\mathfrak{q}_x=\eta_xS\cap S^E$. Let $\mathfrak{q}$ be a homogeneous prime ideal of $S^E$. As $S$ is integral over $S^E$, there is a prime ideal $\mathfrak{P}$ of $S$ with $\mathfrak{P}\cap S^E=\mathfrak{q}$. The ideal generated by the homogeneous elements of $\mathfrak{P}$ is a homogeneous prime ideal of $S$, and it also lies above $\mathfrak{q}$, since $\mathfrak{q}$ is generated by homogeneous elements. The group $E$ permutes transitively the prime ideals of $S$ over a given prime ideal of $S^E$. Hence the homogeneous prime ideals of $S^E$ different from $0$ and from the ideal of the elements of positive degree are the ideals $\mathfrak{q}_x$, and $\mathfrak{q}_x=\mathfrak{q}_y$ if and only if $x$ and $y$ are in the same $E$-orbit. Therefore $\varphi$ permutes the ideals $\mathfrak{q}_x$. For every point $x$ we choose a point $x'$ with $\varphi(\mathfrak{q}_{x'})=\mathfrak{q}_x$.

\begin{lemma}\label{r2:localring}
Let $\Phi$ and $\varphi$ be as in Lemma~\textup{\ref{r2:action}} and let $V=\Lambda\otimes_{kP}k$. For a point $y$ let $\eta_y$, $\varpi_y$, $E_y$ and $\Lambda_y$ be as in Section~\textup{\ref{r2:seccoh}} and let $\mathfrak{q}_y=\eta_yS\cap S^E$. We use $\hat{S}_y$ and the local parts of Section~\textup{\ref{r2:seclocal}}. Let $x$ and $x'$ be points with $\varphi(\mathfrak{q}_{x'})=\mathfrak{q}_x$. Then there are isomorphisms of graded rings
\begin{equation*}
 \varphi_x\colon\hat{S}_{x'}^{E_{x'}}\to\hat{S}_x^{E_x},\qquad\Theta_x\colon\sEnd^*_{\Lambda_{x'}}(V_{x'})\to\sEnd^*_{\Lambda_x}(\Phi(V)_x)
\end{equation*}
such that $\varphi_x(\varpi_{x'})$ is the product of $\varpi_x$ and a homogeneous unit. For every homogeneous $s\in\hat{S}_{x'}^{E_{x'}}$ the element $\Theta_x(s)-\varphi_x(s)$ is nilpotent and central, where the scalars act by multiplication. Moreover, for every homogeneous $f\in\sEnd_\Lambda^*(V)$ the map $\Theta_x$ takes the local part of $f$ at $x'$ to the local part of $\Phi(f)$ at $x$.
\end{lemma}
\begin{proof}
Let $d,u$ be as in Lemma~\ref{r2:orbit}(ii), and let $d'=\varphi^{-1}(d)$ and $u'=\varphi^{-1}(u)$. A homogeneous element of $S^E$ vanishes at a point $y$ if and only if it belongs to $\mathfrak{q}_y$. As $\varphi$ permutes the ideals $\mathfrak{q}_y$ and maps $\mathfrak{q}_{x'}$ to $\mathfrak{q}_x$, the elements $d'$ and $u'$ have the properties in Lemma~\ref{r2:orbit}(ii) for the point $x'$. Since $\varphi$ maps $d'$ to $d$ and $u'$ to $u$, it induces an isomorphism $\mathcal{C}_{d',u'}(S^E)\to\mathcal{C}_{d,u}(S^E)$. Hence by Lemma~\ref{r2:orbit}(ii) for $x'$ and for $x$ the automorphism $\varphi$ extends to an isomorphism $\hat{S}_{x'}^{\tilde{E}_{x'}}\to\hat{S}_x^{\tilde{E}_x}$, which we also denote by $\varphi$. We have $n_{x'}=n_x$ by Lemma~\ref{r2:orbit}(i), and we write $n$ for this number.

Let $p^l$ be as in Lemma~\ref{r2:action}. In the limits for $\mathcal{C}_{d,u}$ and $\mathcal{C}_{d',u'}$ we may replace $d,u,d',u'$ by their $p^l$-th powers. Indeed the localisations do not change, and it suffices to take the limits over the multiples of $p^l$ in place of all $m\ge1$. By Lemma~\ref{r2:action}(ii) multiplication by $s^{p^l}$ on $\sEnd_\Lambda^*(V)$ corresponds under $\Phi$ to multiplication by $\varphi(s)^{p^l}$ on $\sEnd_\Lambda^*(\Phi(V))$ for every homogeneous $s\in S^E$ of positive degree. For $s=d'$ and $s=u'$ this shows that $\Phi$ induces isomorphisms between the corresponding quotients in the two limits. Taking limits gives an isomorphism of graded rings
\begin{equation*}
 \Theta\colon\mathcal{R}'=\mathcal{C}_{d',u'}\bigl(\sEnd_\Lambda^*(V)\bigr)\to\mathcal{R}=\mathcal{C}_{d,u}\bigl(\sEnd_\Lambda^*(\Phi(V))\bigr)
\end{equation*}
with $\Theta(s)^{p^l}=\varphi(s)^{p^l}$ for every homogeneous $s\in\hat{S}_{x'}^{\tilde{E}_{x'}}$. Indeed this holds for the homogeneous elements of $S^E[d'^{-1}]$ by Lemma~\ref{r2:action}, and $s$ is a limit of such elements.

Let $z'=\zeta_{x'}^{p^l}$ and $z=\zeta_x^{p^l}$. As $n$ divides $|E|$, we have $p\nmid n$. Hence the exponents of $\zeta_x$ in $1,z,\dots,z^{n-1}$ represent all residue classes modulo $n$. As $\zeta_x^n$ is a unit in $\hat{S}_x^{\tilde{E}_x}$, we obtain $\hat{S}_x^{E_x}$ from $\hat{S}_x^{\tilde{E}_x}$ by adjoining $z$ with the single relation $z^n=(\zeta_x^n)^{p^l}$ by Lemma~\ref{r2:orbit}(i). Likewise by Lemma~\ref{r2:orbit}(ii) we obtain $\sEnd^*_{\Lambda_x}(\Phi(V)_x)$ from $\mathcal{R}$ by adjoining the same central element with this relation. For $x'$ and $V$ the corresponding relation is $(z')^n=(\zeta_{x'}^n)^{p^l}$.

We have $\Theta((z')^n)=\varphi((z')^n)$ since $(z')^n$ is the $p^l$-th power of the element $\zeta_{x'}^n$ of $\hat{S}_{x'}^{\tilde{E}_{x'}}$. The quotient $\varphi((z')^n)z^{-n}$ is a unit of degree $0$ in $\hat{S}_x^{\tilde{E}_x}$. Choose an $n$-th root of its constant term in $k$. As $p\nmid n$, this extends uniquely to an $n$-th root $w$ of the quotient in $k[[t_x]]$ since each successive coefficient of $w$ satisfies a linear equation with nonzero coefficient. Hence $\tilde{E}_x$ fixes $w$, since it fixes the quotient and the constant term. Sending $z'$ to $zw$ now extends both $\varphi$ and $\Theta$ to the required isomorphisms $\varphi_x$ and $\Theta_x$, since $w$ is an invariant unit. As $\Theta$ is induced by $\Phi$, the isomorphism $\Theta_x$ takes the image of $f$ to that of $\Phi(f)$.

For homogeneous $s\in\hat{S}_{x'}^{E_{x'}}$ the elements $\varphi_x(s)$ and $\Theta_x(s)$ are central by naturality and because $\Theta_x$ is an isomorphism. Their $p^l$-th powers agree, since this holds on $\hat{S}_{x'}^{\tilde{E}_{x'}}$ and on $z'$ and the $p^l$-th power map on the centre is a ring homomorphism. Hence $\Theta_x(s)-\varphi_x(s)$ is central and nilpotent. In $\hat{S}_x^{E_x}=k[[t_x]][\zeta_x,\zeta_x^{-1}]$ the homogeneous nonunits generate $(\varpi_x)$, and likewise for $x'$. Hence $\varphi_x$ maps $\varpi_{x'}$ to $\varpi_x$ times a homogeneous unit.
\end{proof}

\begin{lemma}\label{r2:types}
Let $\Phi$, $\varphi$, $x$ and $x'$ be as in Lemma~\textup{\ref{r2:localring}}, and let $V=\Lambda\otimes_{kP}k$. We use $\hat{S}_x$ and the category $\mathcal{L}_x(\Lambda_x)$ of Section~\textup{\ref{r2:seclocal}}. With $\delta$, $\varpi_x$, $E_x$ and $h_{x'}$ as in Section~\textup{\ref{r2:seccoh}} let $h'=h_{x'}$ and $r'=|E|/h'$. Then in $\mathcal{L}_x(\Lambda_x)$ there are pairwise nonisomorphic indecomposable objects $\Xi_i$, $i\in\ZZ/h'$, with $\Phi(V)_x\iso\bigoplus_i\Xi_i^{r'}$ such that the following hold.
\begin{enumerate}
\item For all $i,j$ the $\hat{S}_x^{E_x}$-module $\sHom^*(\Xi_i,\Xi_j)$ is finitely generated and torsion-free.
\item Let $\mathfrak{n}$ be the largest nilpotent ideal of the ring $\bigoplus_m\sEnd^{\delta m}(\bigoplus_i\Xi_i)$. Then there are homogeneous maps $\theta_i$ from $\Xi_i$ to $\Xi_{i+1}$ whose degrees are divisible by $\delta$ such that for all $i$ and $0\le m<h'$ the following holds modulo $\mathfrak{n}$. The image of $\bigoplus_{l\in\ZZ}\sHom^{\delta l}(\Xi_i,\Xi_{i+m})$ in the quotient is a free $\hat{S}_x^{E_x}$-module of rank $1$. It is generated by $\theta_{i+m-1}\cdots\theta_{i+1}\theta_i$, and this product is the identity for $m=0$. Moreover, for each $i$ there is a homogeneous unit $u_i$ of $\hat{S}_x^{E_x}$ such that $\theta_{i+h'-1}\cdots\theta_i\equiv u_i\varpi_x1_{\Xi_i}\pmod{\mathfrak{n}}$.
\end{enumerate}
\end{lemma}
\begin{proof}
As a module for $\bigoplus_{g\in E_{x'}}kx_g$ the module $V$ is free of rank $r'$. Hence its restriction to $\Lambda_{x'}$ is the direct sum of the simple modules $\psi_i=\psi_0\otimes\lambda_{x'}^{-i}$, $i\in\ZZ/h'$, each with multiplicity $r'$, where $\psi_0$ is one of them. By Lemma~\ref{r2:localpart}(iii) and~\eqref{r2:invariants} $\sHom^*((\psi_i)_{x'},(\psi_j)_{x'})$ is the space of the elements of weight $\lambda_{x'}^{j-i}$ in $\hat{H}_{x'}$. Hence it is torsion-free over $\hat{S}_{x'}^{E_{x'}}$. In the ring $\bigoplus_m\sEnd^{\delta m}(\bigoplus_i(\psi_i)_{x'})$ the multiples of $\omega$ form an ideal of square $0$. Modulo this ideal the maps from $(\psi_i)_{x'}$ to $(\psi_{i+m})_{x'}$ with $0\le m<h'$ form the free $\hat{S}_{x'}^{E_{x'}}$-module of rank $1$ generated by $\eta_{x'}^m$, and $\eta_{x'}^{h'}=\varpi_{x'}$. The quotient embeds in the ring of matrices over $\hat{S}_{x'}$ and has no nonzero nilpotent ideal. Indeed every nonzero ideal contains an element with exactly one nonzero entry. Its product with a nonzero map in the opposite direction belongs to the ideal and is not nilpotent, since $\hat{S}_{x'}$ is a domain. The endomorphism ring of $(\psi_i)_{x'}$ is local, since the multiples of $\omega$ form a nilpotent ideal of this ring with the quotient $k[[t_{x'}]]$. For $i\ne j$ the product of a map $(\psi_i)_{x'}\to(\psi_j)_{x'}$ and a map $(\psi_j)_{x'}\to(\psi_i)_{x'}$ is the sum of a multiple of $\varpi_{x'}$ and a multiple of $\omega$. Hence $(\psi_i)_{x'}\not\iso(\psi_j)_{x'}$.

The isomorphism $\Theta_x$ maps the projections of $V_{x'}$ onto its summands to idempotents of $\sEnd(\Phi(V)_x)$, which split. This gives the decomposition of $\Phi(V)_x$. Using one copy of each summand, let $\theta_i$ be the image under $\Theta_x$ of the component $\eta_{x'}$ from $(\psi_i)_{x'}$ to $(\psi_{i+1})_{x'}$. By Lemma~\ref{r2:localring} $\Theta_x(s)$ and $\varphi_x(s)$ are equal modulo the largest nilpotent ideal, and (ii) follows. The modules in (i) are finitely generated by Lemma~\ref{r2:localpart}(iii). By Lemma~\ref{r2:localring} there is a homogeneous unit $v$ of $\hat{S}_x^{E_x}$ such that $\kappa=\Theta_x(\varpi_{x'})-v\varpi_x$ is nilpotent and central. If $\varpi_xf=0$ for a map $f$, then $\Theta_x(\varpi_{x'})^mf=\kappa^mf=0$ for large $m$. Hence $f=0$, since $\Theta_x$ is an isomorphism and the modules $\sHom^*((\psi_i)_{x'},(\psi_j)_{x'})$ are torsion-free over $\hat{S}_{x'}^{E_{x'}}$. Every nonzero homogeneous element of $\hat{S}_x^{E_x}$ is a unit times a power of $\varpi_x$, and thus acts injectively. For an arbitrary nonzero scalar and a nonzero map, the product of their components of highest degree is nonzero. This proves (i).
\end{proof}

\subsection{Triviality at almost all points}

\begin{lemma}\label{r2:generic}
Let $\Phi$ be as in Lemma~\textup{\ref{r2:action}}, let $V=\Lambda\otimes_{kP}k$ and $r=|E|$, and let $\delta$ be as in Section~\textup{\ref{r2:seccoh}}. At a point $x$ we restrict $\Phi(V)$ to the algebra $\Lambda_x$ of~\eqref{r2:split}. For a $\Lambda_x$-module $U$ we form the sheaves $\mathcal{H}^j(k,U)$ of Lemma~\textup{\ref{r2:sections}} by restriction to $kP$. Then there is $d\in\{0,1\}$ with the following property. For every point $x$ there are $m\ge0$, simple $\Lambda_x$-modules $\psi_1,\dots,\psi_r$ and a map $f\colon\bigoplus_{l=1}^r\psi_l\to\Phi(V)[d+\delta m]$ in $\smod(\Lambda_x)$ such that for the cone $\Upsilon$ of $f$ the support of $\mathcal{H}^j(k,\Upsilon)$ is finite for every $j\in\ZZ$.
\end{lemma}
\begin{proof}
Let $W=\Phi(V)$. For every point $x$ we use the choice of $x'$ with $\varphi(\mathfrak{q}_{x'})=\mathfrak{q}_x$ as in Lemma~\ref{r2:localring} for $\Phi$. We choose a point $x_0$ such that $x_0$ and $x_0'$ are not rational and the sheaves $\mathcal{H}^j(k,W)$ are torsion-free at $x_0$. This excludes only finitely many points. Indeed $Ex\mapsto Ex'$ permutes the orbits, and since $\mathcal{H}^{j+\delta}(k,W)=\mathcal{H}^j(k,W)(1)$ it suffices to consider the sheaves with $0\le j<\delta$. We have $E_{x_0}=E_{x_0'}=1$ and $\Lambda_{x_0}=\Lambda_{x_0'}=kP$. Let $D_0=D_{x_0}$, $D'_{x_0}=\langle g'\rangle$ and $\hat{H}=\hat{H}_{x_0'}$. As $P$ acts trivially on $V$, by Lemma~\ref{r2:localring} we have
\begin{equation*}
 \sEnd_{kP}^*(W_{x_0})\iso\sEnd^*_{kP}(V_{x_0'})=\Mat_r(\hat{H}).
\end{equation*}
\proofstep{In $\smod(kD_0)$ we have $W[d]\iso k^r$ for some $d\in\{0,1\}$, and $g'$ acts on $W$ as the identity.}
By naturality $(\tilde{\eta}_W)_{x_0}$ is central in $\sEnd^*_{kP}(W_{x_0})$. Hence it corresponds to a scalar matrix whose diagonal entries are $z\in\hat{H}^2$. By Lemmas~\ref{r2:fibre}(i) and~\ref{r2:localring} we have $z=v\eta^{2/\delta}+v'\omega$ with $\eta=\eta_{x_0'}$ and $v,v'\in\hat{S}_{x_0'}$ of degree $0$, where $v$ is a unit. Indeed this holds modulo the nilpotent elements of degree $2$, which are multiples of $\omega$. Thus $z$ is not a zero divisor, and we can apply Lemma~\ref{r2:fibre}(iv) with $Z=Z'=W$.

Let $\zeta=\zeta_{x_0'}$ and $t=\eta/\zeta$. Multiplication by $\zeta^{2/\delta}$ maps $\hat{H}^{-2}$ onto $\hat{H}^0$. For $p=2$ we have $\hat{H}^0=k[[t]]$. For odd $p$ we have $\hat{H}^0=k[[t]]\oplus k[[t]]\omega/\zeta$ with $(\omega/\zeta)^2=0$. The filtration of $\hat{H}^0$ by the powers of its ideal of nilpotent elements has $\delta$ nonzero successive quotients, all isomorphic to $k[[t]]$. On each quotient $z/\zeta^{2/\delta}$ acts by $vt^{2/\delta}$. This multiplication is injective with cokernel of dimension $2/\delta$. Hence $\dim(\hat{H}^0/z\hat{H}^{-2})=\delta(2/\delta)=2$ by additivity.

By Lemma~\ref{r2:fibre}(iv) for $j=0$ we get
\begin{equation*}
 \dim\operatorname{coker}(\partial|\sEnd^{-1}_{kD_0}(W))
 +\dim\ker(\partial|\sEnd_{kD_0}(W))=r^2\dim(\hat{H}^0/z\hat{H}^{-2})=2r^2.
\end{equation*}
By naturality of~\eqref{eq:tate} the first space is dual to the kernel of $f\mapsto g'fg'^{-1}-f$ on $\sEnd_{kD_0}(W)$. This kernel and the second space are both the centraliser of $g'$. Hence the centraliser has dimension $r^2$ and is the image of the restriction $\sEnd_{kP}(W_{x_0})\to\sEnd_{kD_0}(W)$ by Lemma~\ref{r2:fibre}(iv).

By Lemma~\ref{r2:fibre}(ii) the restriction of $W$ to $kD_0$ is nonzero in the stable category. So the restriction is injective on the simple ring $\Mat_r(k)$ of the constant matrices in $\sEnd_{kP}(W_{x_0})$. By the dimension just computed the image of this ring is the centraliser of $g'$ in $\sEnd_{kD_0}(W)$. Hence $g'$ lies in the centre of this image, and it is a scalar multiple of the identity. As $g'^p=1$, it is the identity. Thus $\partial=0$ and $\sEnd_{kD_0}(W)\iso\Mat_r(k)$. By the Krull--Schmidt theorem $W$ is a sum of $r$ copies of one indecomposable object with stable endomorphism ring $k$. For an indecomposable $kD_0$-module of dimension $l<p$ this ring has dimension $\min(l,p-l)$. Hence the object is $k$ or $k[1]$, and $k[2]\iso k$. Take $d=0$ in the first case and $d=1$ in the second. Replacing $\Phi$ by $\Phi[d]$ and $W$ by $W[d]$, we may assume that $W\iso k^r$ in $\smod(kD_0)$. This changes neither $\varphi$ nor the choice of $x_0$.

\proofstep{For all large $m$ the restriction $\sHom_{kP}^{\delta m}(k,W)\to\sHom_{kD_0}^{\delta m}(k,W)\iso k^r$ is surjective.}
By the choice of $x_0$ the element $\eta_{x_0}$ acts injectively on $\sHom^*_{kP}(k_{x_0},W_{x_0})$. Thus composition with $(\tilde{\eta}_W)_{x_0}$ is injective there by Lemma~\ref{r2:fibre}(i). By Step~1 the element $g'$ acts on $W$ as the identity in $\smod(kD_0)$, and therefore $\partial=0$ on $\sHom_{kD_0}^*(k,W)$. Hence by Lemma~\ref{r2:fibre}(iv) for $Z=k$ and $Z'=W$ the restriction $\sHom_{kP}(k_{x_0},W_{x_0})\to\sHom_{kD_0}(k,W)$ is surjective. Choose maps in $\sHom_{kP}(k_{x_0},W_{x_0})$ whose restrictions form a basis of $\sHom_{kD_0}(k,W)$. Since $\eta_{x_0}$ acts nilpotently after restriction to $kD_0$ by Lemma~\ref{r2:fibre}(i) and~\eqref{r2:koszul}, we may truncate the series without changing their restrictions. With a common denominator the truncated series have the form $\zeta_{x_0}^{-m}f$ with $f\in\sHom_{kP}^{\delta m}(k,W)$. Multiplication on the source by $\zeta_{x_0}$ restricts to a periodicity isomorphism over $kD_0$. Hence surjectivity holds for this $m$ and all larger ones.

\proofstep{For every point $x$ there are $m$, $\psi_1,\dots,\psi_r$ and $f$ as in the lemma.}
Let $x$ be a point and $m$ as in Step~2. The commutative semisimple algebra $\bigoplus_{g\in E_x}kx_g$ acts on $\sHom_{kP}^{\delta m}(k,W)$. Hence this space has a basis of eigenvectors, and we choose $r$ of them whose restrictions form a basis of $\sHom_{kD_0}^{\delta m}(k,W)$. By~\eqref{r2:semisimple} an eigenvector is a map $\psi_l\to W[\delta m]$ in $\smod(\Lambda_x)$ with a simple $\Lambda_x$-module $\psi_l$. Let $f$ be the sum of these maps and $\Upsilon$ its cone. In $\smod(kD_0)$ the map $f$ goes from $k^r$ to $W[\delta m]\iso k^r$, and it induces a bijection on $\sHom_{kD_0}(k,-)$. Hence it is an isomorphism, and $\Upsilon$ is projective over $kD_0$. By Lemma~\ref{r2:fibre}(ii) the local part of the $kP$-module $\Upsilon$ at $x_0$ is $0$. Hence the coherent sheaves $\mathcal{H}^j(k,\Upsilon)$ are $0$ at $x_0$ by Lemma~\ref{r2:localpart}(iii), and their support is finite.
\end{proof}

\subsection{Local parts of inflated complexes}\label{r2:inflated}

For a point $x$ let $\Inf\colon\Db(\Lambda'_x)\to\Db(\Lambda_x)$ be the functor given by $\Lambda_x\to\Lambda_x/a_x\Lambda_x\iso\Lambda'_x$. We denote by $q$ the quotient functor from the bounded derived category to the singularity category of the algebra in question followed by a quasi-inverse of the equivalence in Lemma~\ref{lem:singular}(i). For a bounded complex $U$ of $\Lambda$-modules or of $\Lambda_x$-modules we write $U_x$ for the local part of $qU$ at $x$.

\begin{proposition}\label{r2:family}
Let $\Phi$ be as in Lemma~\textup{\ref{r2:action}} and suppose that one can take $d=0$ in Lemma~\textup{\ref{r2:generic}}. Let $x$, $x'$, $h'=h_{x'}$ and $\Xi_i$, $i\in\ZZ/h'$, be as in Lemma~\textup{\ref{r2:types}}. With $\delta$ and $h_x$ as in Section~\textup{\ref{r2:seccoh}} let $h=h_x$. Let $\Lambda_x$ and $\Lambda'_x$ be as in~\eqref{r2:split}. We use the functors $\Inf$ and $q$ and the notation $U_x$ for the local part of a complex $U$ as in Section~\textup{\ref{r2:inflated}}. Then $h'=h$ and the following hold.
\begin{enumerate}
\item There are $Y_i\in\Db(\Lambda'_x)$, $i\in\ZZ/h$, satisfying~\eqref{eq:orth} with $(\Inf Y_i)_x\iso\Xi_i$ for all $i$. In $\smod(\Lambda'_x)$ these $qY_i$ are isomorphic to the simple $\Lambda'_x$-modules, each occurring once up to isomorphism. The shift $[\delta]$ permutes the isomorphism classes of these simple modules in $\smod(\Lambda'_x)$. If $h=1$, then $\Xi_0\iso k_x$, and we can take $Y_0=k$.
\item Let $Y_i$, $i\in\ZZ/h$, be as in \textup{(i)}. If $Y'_i\in\Db(\Lambda'_x)$, $i\in\ZZ/h$, satisfy~\eqref{eq:orth} and $(\Inf Y'_i)_x\iso\Xi_i$ for all $i$, then there is an integer $s$ such that $Y'_i\iso Y_i[\delta s]$ for all $i$.
\end{enumerate}
\end{proposition}
\begin{proof}
We write $\varpi,\eta,\zeta,\lambda,a,D'$ for $\varpi_x,\eta_x,\zeta_x,\lambda_x,a_x,D'_x$, and $\Lambda'$ for $\Lambda'_x$. The indices $i$ and $j$ are elements of $\ZZ/h'$. Let $V$, $r$, $m$, $\psi_1,\dots,\psi_r$, $f$ and $\Upsilon$ be as in Lemma~\ref{r2:generic} for $d=0$ and the point $x$. Let $W=\Phi(V)$ and $L=\bigoplus_{l=1}^r\psi_l$.

We first realise each $\Xi_i$ as the local part of a module to which Proposition~\ref{lem:expand} applies. For $h>1$ we use the cones of maps between the resulting complexes over $\Lambda'$ to prove that their $h'$ classes in the Grothendieck group of rank $h$ are linearly independent. Comparing the orbits of points then gives $h'=h$.

\proofstep{For every $i$ there are a finitely generated $\Lambda_x$-module $W_i$ with $(W_i)_x\iso\Xi_i$, a module $\psi\in\{\psi_1,\dots,\psi_r\}$, an integer $m_1\ge0$ and a map $\psi[-\delta m_1]\to W_i$ in $\smod(\Lambda_x)$ on whose cone $\Upsilon_i$ the element $\varpi$ is nilpotent.}
The corresponding triangle is
\begin{equation}\label{r2:modification}
 \psi[-\delta m_1]\to W_i\to\Upsilon_i\to\psi[-\delta m_1+1] .
\end{equation}
Invert $t_x=\varpi\zeta^{-h}$ in $\mathcal{L}_x(\Lambda_x)$. The module $\sHom_{kP}^*(k_x,\Upsilon_x)$ is annihilated by a power of $\varpi$ since the sheaves $\mathcal{H}^n(k,\Upsilon)$ have finite support for all $n$ and $\zeta$ is invertible. By induction on length over $kP$ and~\eqref{r2:invariants} this gives $\sEnd^*(\Upsilon_x)[t_x^{-1}]=0$. Hence $f_x$ becomes an isomorphism by Lemma~\ref{r2:localpart}(i). The endomorphism rings of $(\psi_l)_x$ and $\Xi_i$ after inversion are local, since modulo nilpotent ideals they are $k((t_x))$ by~\eqref{r2:invariants} and Lemma~\ref{r2:types}(ii). By the Krull--Schmidt theorem we can therefore choose an isomorphism $L_x[-\delta m]\to W_x$ after inversion which is a direct sum of isomorphisms between the indecomposable summands.

Multiply this isomorphism and its inverse by sufficiently large powers of $t_x$ to obtain maps $F,F'$ in $\mathcal{L}_x(\Lambda_x)$ with $FF'=t_x^b$ for some $b\ge0$, where $F$ is still a direct sum. By Lemma~\ref{r2:localpart}(iii) we can truncate the series for $F$ modulo $t_x^{b+1}$ and take a common denominator $\zeta^l$ with $l\ge0$. Thus $F\equiv g_x\nu^{-1}$ modulo $t_x^{b+1}$ for a map $g\colon L[-\delta m_1]\to W$ in $\smod(\Lambda_x)$ with $m_1=m+l$, where $\nu\colon L_x[-\delta m_1]\to L_x[-\delta m]$ is multiplication by $\zeta^l$. Then $g_x\nu^{-1}=F+t_x^{b+1}J=F(1+t_xF'J)$ for some $J$. The last factor is invertible by completeness. Thus up to isomorphism $g_x$ is the direct sum given by $F$.

Let $U$ be the cone of $g$. By Lemma~\ref{r2:localpart}(i) the object $U_x$ becomes zero after inversion of $t_x$. So $\varpi^N$ is zero on $U_x$ for some $N\ge1$. Let $K$ be the cone of $U[-\delta hN]\xrightarrow{\varpi^N}U$. By exactness on local parts the map $U_x\to K_x$ has a left inverse. Hence $U_x$ is a summand of $K_x$, and $\varpi$ is nilpotent on $K$ by~\eqref{r2:cone}.

Take the projections onto corresponding summands $\psi_x[-\delta m_1]$ and $\Xi_i$ in the decomposition of $g_x$, with $\psi\in\{\psi_1,\dots,\psi_r\}$. They extend to an endomorphism of the diagram of local parts of the triangle of $g$ by Lemma~\ref{r2:localpart}(i). The endomorphisms zero on the first two objects form an ideal of square zero. In fact their components on $U_x$ factor through the third map by exactness and are annihilated by it. Thus we may replace the extension $a_0$ by the idempotent $3a_0^2-2a_0^3$. By Lemma~\ref{r2:localpart}(ii) the resulting summand of $U_x$ and its map to $\psi_x[-\delta m_1+1]$ come from a summand $\Upsilon_i$ of $K$ and a map $\Upsilon_i\to\psi[-\delta m_1+1]$ in $\smod(\Lambda_x)$. Complete the map to~\eqref{r2:modification}. By Lemma~\ref{r2:localpart}(i) after rotation and projection we get a map from the local parts of this triangle to the chosen summand of the diagram. It is an isomorphism on $(\Upsilon_i)_x$ and $\psi_x[-\delta m_1+1]$ and hence on $(W_i)_x$ by exactness. Thus $(W_i)_x\iso\Xi_i$.

\proofstep{We have $\sEnd(W_i)=k$, and $\Upsilon_i$ is projective over $kD'$.}
The restriction of $\eta$ to $D'$ is a generator of $H^\delta(D',k)$. Hence it is invertible on every $kD'$-module. As $\varpi$ is nilpotent on $\Upsilon_i$, this module is projective over $kD'$. The dimensions of projective modules for $kP$ and for $kD'$ are divisible by $p$. So $\dim\psi[-\delta m_1]\equiv\dim\psi=1$ modulo $p$, since $\delta$ is even or $p=2$. Hence $p\nmid\dim W_i$, and $\End_k(W_i)=k\oplus W'$ as a $k[P\rtimes E_x]$-module, where $W'$ is the kernel of the trace map $\End_k(W_i)\to k$.

After restriction to $P$ and inversion of $\varpi$, the first map of~\eqref{r2:modification} is an isomorphism by the long exact sequences, since $\varpi$ is nilpotent on $\Upsilon_i$. Hence $\sEnd_{kP}^*(W_i)[\varpi^{-1}]$ is generated over $\sEnd_{kP}^*(k)[\varpi^{-1}]$ by the identity, as this holds for a shift of $k$ and the action is natural. Under the adjunction between tensor product and $\Hom$ in~\eqref{r2:invariants} for $E'=1$, the map from $\sEnd^*_{kP}(k)$ given by tensoring with $W_i$ is induced by $k\to\End_k(W_i)$, $1\mapsto1_{W_i}$. Indeed the adjoint of the identity of $W_i$ is this map. After inverting $\varpi$, the inclusion $k\to\End_k(W_i)=k\oplus W'$ therefore induces a surjection on $\sHom_{kP}^*(k,-)$. Hence $\sHom_{kP}^*(k,W')[\varpi^{-1}]=0$. By induction on length also $\sEnd_{kP}^*(W')[\varpi^{-1}]=0$, and hence $\varpi$ is nilpotent on $W'$. Thus by Lemma~\ref{r2:localpart}(ii) for the $kP$-modules $k$ and $W'$ and by~\eqref{r2:invariants} the space $\sHom_{kP}^*(k,W')^{E_x}$ embeds in $\sEnd^*(\Xi_i)$. It is $0$, since $\varpi$ is nilpotent on $W'$ and $\sEnd^*(\Xi_i)$ is torsion-free by Lemma~\ref{r2:types}(i). Hence $\sEnd(W_i)=k$.

\proofstep{For every $i$ there is $Y_i\in\Db(\Lambda')$ with $q\Inf Y_i\iso W_i$, $\End(Y_i)=k$ and $\Hom(Y_i,Y_i[n])=0$ for $n<0$, and $qY_i\iso\psi[-\delta m_1]$ with $\psi$ and $m_1$ as in Step~$1$. If $h=1$, then $h'=1$ and $Y_0\iso k[-l]$ for a multiple $l$ of $\delta$.}
By Step~2 we may assume that $W_i$ is indecomposable. We have $\Lambda_x=kD_x\otimes_k\Lambda'$ by~\eqref{r2:split}. This is~\eqref{eq:cyclicnotation} with the cyclic group $D_x$ and $B_0=\Lambda'$. By Step~2 $p\nmid\dim W_i$, and the dimensions of projective $\Lambda'$-modules are divisible by $p$. Hence $W_i$ is not projective over $\Lambda'$. By Proposition~\ref{lem:expand} there is $Y_i\in\Db(\Lambda')$ with $q\Inf Y_i\iso W_i$, $\End(\Inf Y_i)=k$ and $\Hom(\Inf Y_i,\Inf Y_i[n])=0$ for $n<0$. Hence $\End(Y_i)=k$ and $\Hom(Y_i,Y_i[n])=0$ for $n<0$ by Lemma~\ref{lem:inflate}(ii). As $p\nmid|E_x|$, $\Upsilon_i$ is projective over $\Lambda'$ by Step~2. Hence the restriction of~\eqref{r2:modification} to $\Lambda'$ gives $qY_i\iso\psi[-\delta m_1]$.

Let $h=1$. Then $\Lambda'=kD'$ is a local algebra. Let $Y\in\Db(kD')$ be an object with $\End(Y)=k$ and $\Hom(Y,Y[n])=0$ for $n<0$. We show that $Y\iso k[-l]$ for some $l\in\ZZ$. Let $l_1\le l_2$ be the lowest and the highest degree in which $Y$ has nonzero cohomology. There is a map $H^{l_2}(Y)\to H^{l_1}(Y)$ with image $k$. Hence the composite $Y\to H^{l_2}(Y)[-l_2]\to H^{l_1}(Y)[-l_2]\to Y[l_1-l_2]$ is not $0$, since it is not $0$ on the cohomology in degree $l_2$. Therefore $l_1=l_2$, the composite is a nonzero multiple of the identity, and $Y\iso k[-l_2]$. In particular $Y_i\iso k[-l]$ for some $l\in\ZZ$. As $qY_i\iso k[-\delta m_1]$ and $k\not\iso k[1]$ in $\smod(kD')$ if $p$ is odd, $\delta$ divides $l$. Since $\zeta$ is invertible on $k_x$, we get $\Xi_i\iso k_x[-l]\iso k_x$ for all $i$. The objects $\Xi_i$ are pairwise nonisomorphic by Lemma~\ref{r2:types}. Hence $h'=1$.

As $\Lambda'=kD'$ with $|D'|=p$, we have $k[\delta]\iso k$ in $\smod(\Lambda')$. This proves (i) for $h=1$. In (ii) both $Y_0$ and $Y'_0$ have the properties of $Y$ by~\eqref{eq:orth}. Hence $Y_0\iso k[-l]$ and $Y'_0\iso k[-l']$ with $l,l'\in\ZZ$, and $k_x[-l]\iso\Xi_0\iso k_x[-l']$. The elements of odd degree of $\sEnd^*(k_x)$ are nilpotent if $p$ is odd. Therefore $\delta$ divides $l'-l$, which proves (ii) for $h=1$. The map $Ex\mapsto Ex'$ permutes the orbits, since $\varphi$ permutes the ideals $\mathfrak{q}_x$. Only finitely many orbits have $h_x>1$ by Lemma~\ref{r2:stabiliser}(ii). As $h_x=1$ implies $h_{x'}=1$ for every point $x$, the inverse permutation maps this finite set into itself and hence onto itself. Thus for the rest of the proof we may assume $h>1$ and $h'>1$. Then $p$ is odd, $x=D$ is rational and $a=g-1$ with $D=\langle g\rangle$.

\proofstep{There are integers $d_i$ with $\sum_id_i=h$ and maps $\mu_i\colon Y_i\to Y_{i+1}[2d_i]$ with~\eqref{r2:paths}.}
As in Section~\ref{r2:seclocal}, every $\xi\in S^{E_x}_n$ with $n\ge1$ gives by tensor products maps $U\to U[2n]$, natural in $U\in\Db(\Lambda_x)$, and $q$ maps them to the maps $\xi_{qU}$. In the same way the elements of $H^{2n}(D'\rtimes E_x,k)$ give maps $Y\to Y[2n]$ for $Y$ in $\Db(\Lambda')$ and in $\smod(\Lambda')$. By~\eqref{r2:bockstein}, the kernel of restriction from $S_1$ to $H^2(D,k)$ is the image of inflation from $P/D\iso D'$. Thus $\eta$ belongs to this image. Hence for $Y\in\Db(\Lambda')$ the map $\varpi$ on $\Inf Y$ is the inflation of a map on $Y$, which is given by the restriction of $\varpi$ to $D'\rtimes E_x$. We denote this map also by $\varpi$.

For $Y,Y'\in\Db(\Lambda')$ let $\mathcal{M}(Y,Y')=\bigoplus_n\Hom(Y,Y'[n])$, and let $\mathcal{M}_{ij}=\mathcal{M}(Y_i,Y_j)$. For simple $\Lambda'$-modules $T,T'$ the graded module $\mathcal{M}(T,T')$ is isomorphic to $(H^*(D',k)\otimes_k\Hom_k(T,T'))^{E_x}$ as in~\eqref{r2:invariants}, and is finite over $k[\varpi]$ since $\varpi$ restricts to the $h$-th power of a generator of $H^2(D',k)$. By truncation, composition series and the long exact sequences, $\mathcal{M}(Y,Y')$ is finitely generated over $k[\varpi]$ for all $Y,Y'\in\Db(\Lambda')$.

The class $\zeta$ is inflated from $P/D'\iso D$, because $E_x$ acts trivially on $P/D'$ and $k\zeta$ is the space of fixed points of $E_x\ne1$ on $S_1$. Let $0\ne\hat{\zeta}\in H^1(P,k)$ also be inflated from $P/D'$. By~\eqref{r2:split} the tensor product of bounded above projective resolutions of $k$ over $kD$ and $Y$ over $\Lambda'$ resolves $\Inf Y$. Since $Y'$ is bounded, we obtain $\RHom(\Inf Y,\Inf Y')\iso\RHom_{k[a]}(k,k)\otimes_k\RHom(Y,Y')$. In composing external products the interchange of maps of degrees $m,n$ gives the sign $(-1)^{mn}$. By inflation $\zeta,\hat{\zeta}$ act on the first factor and $\varpi$ on the second. In large degrees the morphisms in $\Db(\Lambda_x)$ and in $\smod(\Lambda_x)$ agree by Lemma~\ref{lem:qmaps} for $\Inf Y$ and $\Inf Y'[s]$ with large $s$. Hence by Lemma~\ref{r2:localpart}(iii) $\sHom^*((\Inf Y)_x,(\Inf Y')_x)$ is the completion with respect to $\varpi$ of
\begin{equation}\label{r2:kuenneth}
 k[\zeta^{\pm1}]\otimes_k\textstyle\bigwedge(\hat{\zeta})\otimes_k\mathcal{M}(Y,Y') .
\end{equation}
By Steps~1 and~3 we have $(\Inf Y_i)_x\iso\Xi_i$. The map from $\mathcal{M}_{ij}$ to the completion of~\eqref{r2:kuenneth} given by $f\mapsto1\otimes1\otimes f$ is injective. Indeed $\mathcal{M}_{ij}$ is a direct summand before completion over $k[\varpi]$, and $\bigcap_{l\ge0}\varpi^l\mathcal{M}_{ij}=0$ since $\mathcal{M}_{ij}$ is bounded below. Thus $\mathcal{M}_{ij}$ is torsion-free over $k[\varpi]$ by Lemma~\ref{r2:types}(i). For large $s$ we have $\Hom(Y_j[s],Y_i[n])=0$ for all $n<0$. By Lemma~\ref{lem:qmaps} applied to $Y_i,Y_j[s]$ the map $\mathcal{M}_{ij}\to\sHom^*(qY_i,qY_j)$ is bijective in degrees greater than $s$. As a power of $\varpi$ annihilates each homogeneous element of its kernel, it is injective in all degrees.

For a simple $\Lambda'$-module $\psi$ the restriction of $\eta$ to $D'$ has weight $\lambda$ and gives an isomorphism $k\to k[2]$ in $\smod(kD')$. Tensoring with a nonzero element of the one-dimensional space $\Hom_k(\psi\otimes\lambda,\psi)$ of weight $\lambda^{-1}$ gives an $E_x$-invariant isomorphism $\psi\otimes\lambda\to\psi[2]$. Its inverse is invariant too. Thus by~\eqref{r2:invariants} we have $\psi\otimes\lambda\iso\psi[2]$ in $\smod(\Lambda')$, and $[2]$ permutes the $h$ simple modules cyclically. The action of $\varpi=\eta^h$ on $\psi$ is likewise invertible, since its restriction to $D'$ is invertible. By Step~3 the $qY_i$ are simple. Hence $\sHom^{2s}(qY_i,qY_j)$ has dimension $1$ for $s$ in one residue class modulo $h$ and is $0$ otherwise. Its nonzero elements are isomorphisms. Let $\mathcal{N}_{ij}=\bigoplus_{s\in\ZZ}\Hom(Y_i,Y_j[2s])$. As $\mathcal{M}_{ij}$ is bounded below and the map to $\sHom^*(qY_i,qY_j)$ is bijective in large degrees, we can choose a nonzero homogeneous $g_{ij}$ of least degree in $\mathcal{N}_{ij}$. By injectivity and the invertible action of $\varpi$ of degree $2h$ on $\sHom^*(qY_i,qY_j)$, we have $\mathcal{N}_{ij}=k[\varpi]g_{ij}$, with $g_{ii}=1$ by Step~3.

In the ring $\bigoplus_{n\in\ZZ}\sEnd^{2n}(\bigoplus_i\Xi_i)$ let $\mathfrak{a}$ be the image of $\bigoplus_{n\in\ZZ}\sEnd^{2n+1}(\bigoplus_i\Xi_i)$ under multiplication by $\hat{\zeta}$. By~\eqref{r2:kuenneth} this is an ideal of square $0$, and it is therefore contained in the ideal $\mathfrak{n}$ of Lemma~\ref{r2:types}(ii). Modulo $\mathfrak{a}$ the maps from $\Xi_i$ to $\Xi_j$ form a free $\hat{S}_x^{E_x}$-module of rank $1$ generated by $g_{ij}$. By Lemma~\ref{r2:types}(ii) the maps modulo $\mathfrak{n}$ still form a free module of rank $1$. A surjection between free modules of rank $1$ over a commutative ring is an isomorphism. Thus $\mathfrak{a}=\mathfrak{n}$ and $g_{ij}$ generates the module modulo $\mathfrak{n}$. Let $\mu_i=g_{i,i+1}$ and let $2d_i$ be its degree. Since $h'>1$, we have $\mu_i\equiv v_i\theta_i\pmod{\mathfrak{n}}$ for some homogeneous unit $v_i$ of $\hat{S}_x^{E_x}$. By Lemma~\ref{r2:types}(ii) the product of $m'$ successive maps starting with $\mu_i$ is modulo $\mathfrak{n}$ a unit times $g_{i,i+m'}$ for $0\le m'<h'$ and a unit times $\varpi$ for $m'=h'$. In $\mathcal{N}_{i,i+m'}$ the product is a scalar multiple of $\varpi^lg_{i,i+m'}$ for some $l\ge0$ by homogeneity. Since $\varpi$ is not a unit in $\hat{S}_x^{E_x}$, we get
\begin{equation}\label{r2:paths}
 \mathcal{N}_{i,i+m'}=k[\varpi]\,\mu_{i+m'-1}\cdots\mu_{i+1}\mu_i\ \ (0\le m'<h'),\qquad\mu_{i+h'-1}\cdots\mu_{i+1}\mu_i\in k^\times\varpi,
\end{equation}
and hence $\sum_id_i=h$. If we replace each $Y_i$ by $Y_i[2l_i]$ with $l_i\in\ZZ$, then $d_i$ is replaced by $d_i+l_i-l_{i+1}$, and $(\Inf Y_i)_x$ does not change up to isomorphism, as $\zeta$ is invertible on it.

\proofstep{We have $h'=h$.}
Let $\mathcal{Z}_i$ be the cone of $\mu_i$. It is perfect since $q\mu_i$ is invertible. Composition with $\mu_i$ on either side is injective by Step~4, since it is bijective in the stable category. Thus the long exact sequences give
\begin{equation*}
\begin{aligned}
 \Hom(\mathcal{Z}_i,Y_j[n+1]) &\iso
  (\mathcal{M}_{ij}/\mathcal{M}_{i+1,j}\mu_i)^n,\\
 \Hom(Y_j,\mathcal{Z}_i[n-2d_i]) &\iso
  (\mathcal{M}_{j,i+1}/\mu_i\mathcal{M}_{ji})^n.
\end{aligned}
\end{equation*}
The superscript $n$ denotes the part of degree $n$. By~\eqref{r2:paths} the part of even degree of the first quotient is spanned by the class of the identity if $j=i$ and is $0$ otherwise. For the second quotient the corresponding index is $j=i+1$. Since $\Lambda'$ is symmetric and $\mathcal{Z}_i$ is perfect, $\Hom(Y_j,\mathcal{Z}_i[n])\iso\Hom(\mathcal{Z}_i,Y_j[-n])\dual$. Hence
\begin{equation*}
 \sum_n(-1)^n\dim\Hom(\mathcal{Z}_i,Y_j[n])=\begin{cases}1&(j=i+1),\\-1&(j=i),\\0&(j\ne i,i+1).\end{cases}
\end{equation*}
For $Y\in\Db(\Lambda')$ the integer $\sum_n(-1)^n\dim\Hom(\mathcal{Z}_i,Y[n])$ is additive on triangles. Thus it defines a homomorphism to $\ZZ$ from the Grothendieck group $G_0(\Lambda')$ of the category of $\Lambda'$-modules, in which $[Y]$ denotes the class of $Y$. Any relation $\sum_jc_j[Y_j]=0$ with integers $c_j$ therefore has $c_{i+1}=c_i$ for every $i$.

The alternating sum of the dimensions of the cohomology modules vanishes modulo $p$ on perfect complexes, since the restriction of every projective module to $D'$ is free. Its value modulo $p$ on each $Y_j$ is thus $1$, since $qY_j$ is simple of dimension $1$. As $h'$ divides $p-1$ by Lemma~\ref{r2:stabiliser}(ii) and~(iii), $\sum_j[Y_j]$ is nonzero in the free abelian group $G_0(\Lambda')$. Hence all $c_j$ vanish, and $h'\le\operatorname{rank}G_0(\Lambda')=h$. By Step~3 the map $Ex\mapsto Ex'$ permutes the finitely many orbits with $h_x>1$. On each cycle we have $h_{x'}\le h_x$ at every point. Hence equality holds throughout the cycle. Thus $h'=h$.

\proofstep{The objects $Y_i$ can be chosen as in \textup{(i)}.}
As $h'=h$ and $\sum_i d_i=h$, we may assume $d_i=1$ for all $i$ by Step~4. The maps $\mu_i$ give $qY_i\iso qY_{i+1}[2]$. Since $[2]$ permutes the $h$ simple $\Lambda'$-modules cyclically, the modules $qY_i$ represent all their isomorphism classes without repetition. By~\eqref{r2:paths}, for $0\le m'<h$ the space $\mathcal{N}_{i,i+m'}$ has dimension $1$ in the degrees $2m'+2hl$ with $l\ge0$ and is $0$ in all other degrees. This proves~\eqref{eq:orth} in even degrees. As $qY_{i+m'}\iso qY_i[-2m']$, the space $\sHom^{2s}(qY_i,qY_{i+m'})$ has dimension $1$ if $s\equiv m'$ modulo $h$ and is $0$ otherwise. For $s\ge0$ this congruence holds if and only if $2s=2m'+2hl$ with $l\ge0$. Hence the injective map $\mathcal{M}_{ij}\to\sHom^*(qY_i,qY_j)$ of Step~4 is surjective in the nonnegative even degrees for all $i$ and $j$.

Suppose that there is a nonzero $f'\in\Hom(Y_i,Y_j[n])$ with $n<0$ odd. Then $qf'\ne0$ by Step~4, and $\sHom^{-1-n}(qY_j,qY_i)\ne0$ by~\eqref{eq:tate}. Since $-1-n$ is even and nonnegative, there is a map $f''\colon Y_j\to Y_i[-1-n]$ with $qf''\ne0$. By Step~4 the map $qf''$ is invertible. Thus $f''[n]f'\colon Y_i\to Y_i[-1]$ is nonzero, contrary to Step~3. This proves~\eqref{eq:orth}.

\proofstep{There is an integer $s$ with $Y_i'\iso Y_i[2s]$ for all $i$ in \textup{(ii)}.}
We show first that $Y_i'\iso Y_i[2l_i]$ for some $l_i\in\ZZ$. Let $Y=Y_i$ and $Y'=Y'_i$. By~\eqref{r2:kuenneth} a map $(\Inf Y)_x\to(\Inf Y')_x$ of degree $0$ is modulo the multiples of $\hat{\zeta}$ a series $\sum_l\zeta^{-l}g_l$ with $g_l\in\Hom(Y,Y'[2l])$ and $g_l=0$ for all sufficiently small $l$. Indeed, before completion the part of degree $0$ modulo $\hat{\zeta}$ is the direct sum of the spaces $\zeta^{-l}\Hom(Y,Y'[2l])$. As $\mathcal{M}(Y,Y')$ is bounded below and finitely generated over $k[\varpi]$, the multiples of the powers of $\varpi\zeta^{-h}$ define on this direct sum the same topology as the subspaces $\bigoplus_{l\ge N}\zeta^{-l}\Hom(Y,Y'[2l])$ with $N\in\ZZ$. Let $\sum_l\zeta^{-l}g_l$ represent the image of an isomorphism and $\sum_l\zeta^{-l}g'_l$ that of its inverse, where $g'_l\in\Hom(Y',Y[2l])$. The coefficient of $\zeta^0$ in the product is the finite sum $\sum_lg'_{-l}[2l]\,g_l$, and it is $1$ in $\End(Y)=k$. Hence $g'_{-l}[2l]\,g_l\ne0$ for some $l$. Then $Y$ is a direct summand of $Y'[2l]$, and $Y\iso Y'[2l]$ as $\End(Y')=k$.

Now let the $Y_i$ be the objects of Step~6. For the objects $Y_i[2l_i]$ the numbers $d_i=1$ are replaced by $1+l_i-l_{i+1}$, and these are at least $1$ by~\eqref{eq:orth} for the $Y_i'$, since $h>1$. Hence $l_i\ge l_{i+1}$ for all $i\in\ZZ/h$, and all $l_i$ are equal. This holds also for every family as in (i) in place of the family $(Y'_i)$, and (ii) follows.
\end{proof}

\subsection{Gluing the complexes for centralisers}

\begin{proposition}\label{r2:glued}
Let $H$, $P$, $e$, $B$ and $\Gamma$ be as in Theorem~\textup{\ref{r2:stable}}, let $i_0$ be a primitive idempotent of $k\Cent_H(P)e$ and let $\Lambda=i_0kHi_0$ as in~\eqref{r2:crossed}. For $\gamma\in\Gamma$ let $\gamma'$ be the ring automorphism of $\Lambda$ defined before~\eqref{r2:twist}. Let $\Phi$ be as in Lemma~\textup{\ref{r2:action}} and suppose that one can take $d=0$ in Lemma~\textup{\ref{r2:generic}}. For each point $x$ we use the category $\mathcal{L}_x(kP)$ of Section~\textup{\ref{r2:seclocal}} and the notation $U_x$ of Section~\textup{\ref{r2:inflated}} for the local part of a complex $U$. Suppose that for every $\gamma\in\Gamma$ and every simple $\Lambda$-module $T$ there is a simple $\Lambda$-module $T_1$ with $\via{\gamma'}{\Phi(T)}\iso\Phi(T_1)$. Then there is a normalised, invertible, $\Gamma$-invariant object $\cX$ of $\Kb(\cP_{>1}(B,B))$ with the following property. Let $X$ be a bounded complex over $\cP_1(B,B)$ with image $\cX$, let $T$ be a simple $\Lambda$-module and let $x$ be a point. Then the restriction of $(i_0Xi_0\otimes_\Lambda\Phi(T))_x$ to $P$ is isomorphic in $\mathcal{L}_x(kP)$ to a finite direct sum of copies of $k_x$.
\end{proposition}
\begin{proof}
As in Lemma~\ref{r2:generic} let $V=\Lambda\otimes_{kP}k$ and $r=|E|$. We use $\delta$ of Section~\ref{r2:seccoh}.

We choose the families in Proposition~\ref{r2:family} compatibly with $\Gamma$ and use them to construct Rickard complexes for the centralisers. After gluing, we show that the action of the resulting complex at each point is determined by one of its Brauer constructions.
\proofstep{There are families as in Proposition~\textup{\ref{r2:family}}\textup{(i)}, one for each $D\le P$ of order $p$, with the following property. For all such $D$ and all $\gamma\in\Gamma$ twisting by $\gamma'$ sends the set of isomorphism classes of the objects for $D$ onto the corresponding set for $\gamma(D)$.}
For the point $D$ choose a family as in Proposition~\ref{r2:family}(i). By a common shift by a multiple of $\delta$ we may assume that the least degree in which some $Y_i$ has nonzero cohomology lies in $\{0,\dots,\delta-1\}$. Such a shift preserves the local parts since $\zeta_D$ is invertible there. By the Krull--Schmidt theorem the objects $\Xi_i$ at $D$ are determined by $\Phi(V)_D$ up to isomorphism and up to their numbering, and condition~\eqref{eq:orth} does not depend on the numbering. Hence by Proposition~\ref{r2:family}(ii) the set $\mathcal{Y}_D$ of objects in this family depends up to isomorphism only on $D$ and $\Phi$. Let $\gamma\in\Gamma$. The automorphism $\gamma'$ maps $\Lambda_D$ onto $\Lambda_{\gamma(D)}$ and $kD$ onto $k\gamma(D)$. On restriction to $kP$ twisting acts on the cohomology ring by the automorphism induced by $\gamma$ on $P$ and on $k$. Thus it sends $S$ to itself and $k\eta_D$ to $k\eta_{\gamma(D)}$ by~\eqref{r2:bockstein}. Since restriction of maps to $P$ is injective by~\eqref{r2:invariants}, twisting commutes with the action of $S^{E_D}$ up to this automorphism. The image of $\zeta_D$ lies outside $k\eta_{\gamma(D)}$ and is therefore a unit in $\hat{S}_{\gamma(D)}$. The image of $\varpi_D$ is a nonzero scalar multiple of $\varpi_{\gamma(D)}$ since the two centralisers in $E$ have the same order. Hence the twist induces an equivalence on the categories of local parts by extension to the completions and to direct summands. The objects $\Xi_i$ at $D$ are, up to isomorphism, the indecomposable direct summands of the objects $\Phi(T)_D$ for all simple $\Lambda$-modules $T$. By hypothesis $\gamma'$ therefore maps the set of their isomorphism classes into the corresponding set at $\gamma(D)$. The two sets have $|\Cent_E(D)|=|\Cent_E(\gamma(D))|$ elements by Proposition~\ref{r2:family}. Hence this map is bijective. Since $\gamma'$ maps the ideal $a_D\Lambda_D$ onto $a_{\gamma(D)}\Lambda_{\gamma(D)}$, it induces an isomorphism from $\Lambda'_D$ to $\Lambda'_{\gamma(D)}$. We write $\gamma'(\mathcal{Y}_D)$ for the set of the twists of the objects of $\mathcal{Y}_D$ by this isomorphism. Twisting by this isomorphism commutes with inflation, and it preserves~\eqref{eq:orth} and the degrees of the cohomology. Hence $\gamma'(\mathcal{Y}_D)=\mathcal{Y}_{\gamma(D)}$ up to isomorphism by Proposition~\ref{r2:family}(ii).

\proofstep{There is a normalised, invertible, $\Gamma$-invariant object $\cX$ of $\Kb(\cP_{>1}(B,B))$ which satisfies~\eqref{r2:simples} for all subgroups $D$ of order $p$ of $P$.}
For $D\le P$ of order $p$ let $\bar{B}_D=B_D\otimes_{kD}k$ and let $\Gamma_D$ be the stabiliser of $D$ in $\Gamma$. The functor $U\mapsto i_0U$ is a Morita equivalence from $\bar{B}_D$ to $\Lambda_D/a_D\Lambda_D\iso\Lambda'_D$. The objects of $\Db(\bar{B}_D)$ which correspond to the objects of $\mathcal{Y}_D$ satisfy~\eqref{eq:orth} by Proposition~\ref{r2:family}(i). Their images in $\Dsg(\bar{B}_D)$ are isomorphic to the simple $\bar{B}_D$-modules, each occurring once up to isomorphism. By~\eqref{r2:twist} and Step~1 the group $\Gamma_D$ permutes the isomorphism classes of these objects of $\Db(\bar{B}_D)$.

The restrictions of the elements of $\Gamma_D$ to $k\Cent_H(D)$ form a group as in~\eqref{eq:gluenotation} for $\Cent_H(D)$ and $Z=D$. They fix $e$ and $f_D$ by~\eqref{eq:gammablocks} and include the pairs induced by conjugation by the elements of $\Cent_I(D)$. We apply Theorem~\ref{th:reduce} for $\Cent_H(D)$, its block $f_D$ and the central subgroup $D$ to the image of $B_D$ in $\Kb(\cP_{>D}(B_D,B_D))$. This object is normalised, invertible and $\Gamma_D$-invariant. The object $W$ of the theorem is isomorphic to $\bar{B}_D$. Hence $W\dual\otimes_{\bar{B}_D}U\iso U$ in $\Dsg(\bar{B}_D)$ for every simple $\bar{B}_D$-module $U$. We get a normalised $\Gamma_D$-invariant splendid Rickard complex $X^{(D)}$ of $(B_D,B_D)$-bimodules. After reduction modulo $D$ its dual sends the simple $\bar{B}_D$-modules to the objects of $\Db(\bar{B}_D)$ which correspond to the objects of $\mathcal{Y}_D$.

For each orbit of $\Gamma$ on the subgroups of order $p$ of $P$ choose a representative $D$ and one such complex $X^{(D)}$. For each subgroup in its orbit choose a $\gamma\in\Gamma$ taking $D$ to this subgroup and let $X^{(\gamma(D))}=\via{\gamma}{(X^{(D)})}$. If $\gamma(D)=\gamma_2(D)$ for $\gamma,\gamma_2\in\Gamma$, then $\gamma_2^{-1}\gamma\in\Gamma_D$. Hence the isomorphism class of $X^{(\gamma(D))}$ depends only on $\gamma(D)$. Twisting carries the pairs in~\eqref{eq:fusion} to the corresponding pairs for $\gamma(D)$ by~\eqref{eq:gammablocks}, and preserves normalisation since $\gamma(e)=e$. Thus $X^{(\gamma(D))}$ is a normalised splendid Rickard complex in $\Kb(\cP_{\gamma(D)}(B_{\gamma(D)},B_{\gamma(D)}))$. Composition of twists gives $\via{\gamma_1}{(X^{(\gamma(D))})}\iso X^{(\gamma_1\gamma(D))}$ for all $\gamma_1\in\Gamma$. The assertion on simple modules holds throughout each orbit by Step~1 and~\eqref{r2:twist}. As $(X^{(D)})_P\hs kCe=B_P$ and $P$ is the only subgroup of $P$ which contains $D$ properly, these complexes and $X^{(P)}=B_P$ satisfy the hypotheses of Theorem~\ref{th:glue}. The resulting object $\cX$ has the required properties. Indeed the tensor product with the reduction of $\cX_D$ is inverse to that with its dual. Thus after applying the Morita equivalence we have for all $D$ and all $Y$ in $\mathcal{Y}_D$, with $\bar{X}_D=i_0(\cX_D\otimes_{kD}k)i_0$,
\begin{equation}\label{r2:simples}
 \bar{X}_D\otimes_{\Lambda'_D}Y\text{ is isomorphic in $\Db(\Lambda'_D)$ to a simple $\Lambda'_D$-module}.
\end{equation}

\proofstep{Let $X$ be a bounded complex over $\cP_1(B,B)$ with image $\cX$, let $x$ be a point, and let $Q=D$ if $x=D$ is rational and $Q=P$ otherwise. Let $X'_Q=i_0\cX_Qi_0$ and let $Z$ be a finitely generated $\Lambda$-module. Then $(i_0Xi_0\otimes_\Lambda Z)_x\iso (X'_Q\otimes_{\Lambda_x}Z)_x$ in $\mathcal{L}_x(\Lambda_x)$, and the functor $X'_Q\otimes_{\Lambda_x}-$ preserves isomorphism of local parts.}
Let $J=\Cent_H(Q)$ and $\mathcal{U}=X_Q\dual\otimes_{kJ}X$. By~\eqref{r2:crossed} and Lemmas~\ref{lem:kuelshammer}(i) and~\ref{r2:stabiliser} the idempotent $i_0$ gives a Morita equivalence from $B_Q$ to $i_0B_Qi_0=\Lambda_x$. We have $X_Q\hs\cX_Q$ and $X_Q=f_QX(\DD Q)$ by Lemma~\ref{lem:local}(i). Since $Q$ is central in $J$ and $\DD Q$ acts trivially on $X_Q\dual$, we have $v(y\otimes z)v^{-1}=y\otimes vzv^{-1}$ for $v\in Q$, $y\in X_Q\dual$ and $z\in X$. The terms of $X_Q\dual$ are projective on the right over $kJ$. Hence the tensor product with each of them commutes with taking fixed points and images of relative traces. Thus as complexes of $k[J\times J]$-modules we have
\begin{equation*}
 \mathcal{U}(\DD Q)\iso X_Q\dual\otimes_{kJ}X(\DD Q)\iso X_Q\dual\otimes_{B_Q}X_Q\hs B_Q=(f_QB)(\DD Q) ,
\end{equation*}
since $X_Q$ is a Rickard complex and $\br_Q(c)f_Q=f_Q$.

The module $f_QB$ and the terms of $\mathcal{U}$ are direct summands of finite direct sums of modules $N_R=kJ\otimes_{kR}kH$ with $R\le P$. Indeed, $f_QB\iso B_Q\otimes_{kJ}B$, and by Lemma~\ref{lem:vertex}(i) and~(iii) for $J$ and $H$ it suffices to consider $kJ\otimes_{kR'}kH\otimes_{kR}kH$ with $R',R\le P$. By Mackey's formula this is the direct sum of the $N_{R'\cap{}^hR}$ for $h\in R'\backslash H/R$.

On these summands the functor $N\mapsto N(\DD Q)$ to $k[J\times J]$-modules is full. In fact $N_R=k[(J\times H)/\DD R]$, and $\DD Q$ fixes the coset of $(j,h)$ if and only if $Q\le R$ and $h\in J$, since $j$ centralises $Q$. Hence $N_R(\DD Q)=0$ if $Q\not\le R$. Otherwise $N_R(\DD Q)=k[(J\times J)/\DD R]$, and $N_R$ is induced from this module. Inducing a map between two such Brauer constructions from $J\times J$ to $J\times H$ gives a lift, since all fixed cosets lie in the summand for the identity coset of $J\times J$. For direct summands use the inclusions and projections.

Replace $\mathcal{U}$ by a homotopy equivalent minimal complex. By fullness and Section~\ref{sec:perm} the complex $\mathcal{U}(\DD Q)$ is minimal, hence isomorphic to $B_Q$ in degree $0$. Thus the indecomposable summands of the terms of $\mathcal{U}$ with nonzero Brauer construction at $\DD Q$ occur only in degree $0$ and agree up to isomorphism, with multiplicities, with those of $f_QB$ having this property.

An indecomposable summand $N$ with $N(\DD Q)=0$ has a vertex $\DD R$ with $Q\not\le R\le P$ and is a summand of $N_R$ by Section~\ref{sec:perm}. For $h\in J$ we have $Q\not\le{}^hR$. If $|R|=p$, then $x$ is not the rational point ${}^hR$. Hence $\eta_x$ has nonzero restriction to ${}^hR$. By Lemma~\ref{r2:cohomology}(ii) the map $k[a_x]\otimes_k kR\to kPh$, $u\otimes v\mapsto uhv$, is then an isomorphism of bimodules. For $R=1$ the space $kPh$ is free of rank $p$ over $k[a_x]$ by~\eqref{r2:split}. Since $P$ is normal in $J$ and $R\le P$, each $kPh$ is stable under right multiplication by $R$. Taking the direct sum over representatives $h$ of $P\backslash J$ shows that $kJ$ is free as a $(k[a_x],kR)$-bimodule. Thus $i_0Ni_0\otimes_\Lambda Z$ is projective over $k[a_x]$, since it is a summand of $kJ\otimes_{kR}(kHi_0\otimes_\Lambda Z)$. Its local part is zero by Lemma~\ref{r2:fibre}(ii). Apply Lemma~\ref{r2:localpart}(i) to the triangles obtained by removing the terms in nonzero degrees successively. In degree $0$ the summands with zero Brauer construction contribute nothing on either side. Since $i_0f_Q=i_0$, this gives
\begin{equation*}
 (i_0\mathcal{U}i_0\otimes_\Lambda Z)_x\iso(i_0f_QBi_0\otimes_\Lambda Z)_x\iso Z_x .
\end{equation*}

The functor $X'_Q\otimes_{\Lambda_x}-$ preserves isomorphism of local parts. Indeed the cone of the map in Lemma~\ref{r2:fibre}(iii) is projective over $kD_x$. Since tensoring with $X^{\prime}_Q$ preserves perfect complexes, by Lemmas~\ref{r2:fibre}(ii) and~\ref{r2:localpart}(i) it suffices to show that the functor maps every module which is projective over $kD_x$ to a complex whose restriction to $kD_x$ is perfect. If $Q=P$, then $X'_Q\hs kP$. Otherwise $Q=D_x$, and $\DD Q$ acts trivially on every term of $X'_Q$. Let $N$ be one of these terms and $M$ a $\Lambda_x$-module. For $v\in Q$, $n\in N$ and $m\in M$ we have $v(n\otimes m)=nv\otimes m=n\otimes vm$ in $N\otimes_{\Lambda_x}M$. As $N$ is projective as a right $\Lambda_x$-module and $Q$ is central in $\Lambda_x$, the restriction of $N\otimes_{\Lambda_x}M$ to $kQ$ is a direct summand of a direct sum of copies of the restriction of $M$ to $kQ$. Hence $X'_Q\otimes_{\Lambda_x}M$ is a complex of projective $kQ$-modules if $M$ is projective over $kQ$. By the Morita equivalence from $B_Q$ to $\Lambda_x$ given by $i_0$ we have
\begin{equation*}
 i_0\mathcal{U}i_0\hs(X'_Q)\dual\otimes_{\Lambda_x}i_0Xi_0 .
\end{equation*}
Applying $X'_Q\otimes_{\Lambda_x}-$ to $i_0\mathcal{U}i_0\otimes_\Lambda Z$ and $Z$, whose local parts are isomorphic, now proves Step~3.

\proofstep{Let $X$ be as in Step~\textup{3}. Then for every point $x$ and every simple $\Lambda$-module $T$ the restriction of $(i_0Xi_0\otimes_\Lambda\Phi(T))_x$ to $P$ is a finite direct sum of copies of $k_x$.}
It is enough by the Krull--Schmidt theorem to consider $\Phi(V)$ in place of $\Phi(T)$. If $x$ is not rational, then $X'_P\hs kP$ by normalisation and $\Xi_0\iso k_x$ by Proposition~\ref{r2:family}(i). In this case the claim follows from Step~3 and Lemma~\ref{r2:types}. Let $x=D$ be rational. By Lemma~\ref{r2:types} and Proposition~\ref{r2:family}(i), $\Phi(V)_x$ is isomorphic to a direct sum of $r/h_x$ copies of each $(\Inf Y_i)_x$ for the family in Step~1. By Step~3 the functor $X'_D\otimes_{\Lambda_x}-$ preserves isomorphism of local parts, and the local part of $i_0Xi_0\otimes_\Lambda\Phi(V)$ is therefore the corresponding sum of the local parts of $X'_D\otimes_{\Lambda_x}\Inf Y_i$. As $\DD D$ acts trivially on $X'_D$, we have $X'_D\otimes_{\Lambda_x}\Inf Y_i\iso\Inf(\bar{X}_D\otimes_{\Lambda'_x}Y_i)$. By~\eqref{r2:simples} this object is isomorphic in $\Db(\Lambda_x)$ to the inflation of a simple $\Lambda'_x$-module, whose restriction to $P$ is $k$.
\end{proof}

\subsection{Vector bundles and the end of the proof}\label{r2:secbundle}

We keep the hypotheses of Proposition~\ref{r2:glued} and choose an object $\cX$ with the properties in its conclusion. By Lemma~\ref{r2:hat}(ii) there is a bounded complex $X$ over $\cP_1(B,B)$ with image $\cX$, and $X\iso\hat{\cX}$ in $\Dsg(B\otimes_kB^{\op})$. The functor $X\otimes_B-$ is a self-equivalence of $\Dsg(B)$ by Proposition~\ref{prop:diff}(ii). For every $B$-module $Z$ we have $i_0(X\otimes_BZ)\iso i_0Xi_0\otimes_\Lambda i_0Z$. Therefore $\Phi_1=i_0Xi_0\otimes_\Lambda\Phi(-)$ is a $k$-linear self-equivalence of the triangulated category $\smod(\Lambda)$.

With $\alpha$ and $x_g$ as in~\eqref{r2:crossed} we have $k_\alpha E=\bigoplus_{g\in E}kx_g$. For a finitely generated $\Lambda$-module $N$ and $j\in\ZZ$ the action of $k_\alpha E$ on $\bigoplus_m\sHom_{kP}^{\delta m+j}(k,N)$ preserves degrees. For $g\in E$, $s\in S$ and a map $f$ in this sum we have $x_g(sf)={}^gs\,x_gf$, since $x_gv={}^gv\,x_g$ for $v\in P$ by~\eqref{r2:crossed}. Thus $k_\alpha E$ acts on the twists of $\mathcal{H}^j(k,N)$ and on the direct sum of their spaces of global sections with the same rule for multiplication by $s$.

\begin{proposition}\label{r2:shift}
Assume the notation and hypotheses of Proposition~\textup{\ref{r2:glued}} for $B$, $i_0$, $\Lambda$, $\Gamma$ and $\Phi$, and let $\delta$ be as in Section~\textup{\ref{r2:seccoh}}. Let $\cX$ be an object of $\Kb(\cP_{>1}(B,B))$ with the properties in Proposition~\textup{\ref{r2:glued}}, let $X$ be a bounded complex over $\cP_1(B,B)$ with image $\cX$, and let $\Phi_1=i_0Xi_0\otimes_\Lambda\Phi(-)$ on $\smod(\Lambda)$. Then there are an integer $l$ and a permutation $T\mapsto T^\circ$ of the isomorphism classes of simple $\Lambda$-modules with $\Phi_1(T)\iso T^\circ[\delta l]$ for every simple $\Lambda$-module $T$.
\end{proposition}
\begin{proof}
We use $\omega$ of Section~\ref{r2:seccoh} and the sheaves of Lemma~\ref{r2:sections} for the restrictions to $kP$. For a finitely generated $\Lambda$-module $N$ let $\mathcal{W}(N)=\mathcal{H}^0(k,N)/\omega\mathcal{H}^{-\delta}(k,N)$, and for a simple $\Lambda$-module $T$ let $M_T=\Phi_1(T)$ and $\mathcal{W}_T=\mathcal{W}(M_T)$.

We use the maps between simple modules and their shifts in the stable category to determine the $E$-equivariant maps between the bundles $\mathcal{W}_T$ and their twists. The endomorphisms in degree $0$ show that each bundle is a sum of line bundles of one degree. We use $S_1$ to compare these degrees for different simple modules.

\proofstep{Let $N,N'$ be finitely generated $\Lambda$-modules whose local parts over $kP$ at every point $x$ are finite direct sums of copies of $k_x$. Then $\mathcal{W}(N)$ and $\mathcal{W}(N')$ are vector bundles, and for $j\in\ZZ$ there are maps~\eqref{r2:affine} compatible with composition. They are surjective for large $j$. This also holds for all $j\ge0$ if both bundles are trivial.}
The hypothesis holds for $T$ and $M_T$ by the trivial action of $P$ on $T$ and Proposition~\ref{r2:glued}. The sheaf $\mathcal{W}(N)$ is a vector bundle, since at every $x$ the $\hat{H}_x$-module $\sHom^*_{kP}(k_x,N_x)$ has a finite basis of homogeneous elements of degree $0$. Composition gives an isomorphism
\begin{equation}\label{r2:homsheaf}
 \mathcal{H}^0(N,N')/\omega\mathcal{H}^{-\delta}(N,N')\iso
 \mathcal{H}om(\mathcal{W}(N),\mathcal{W}(N')) .
\end{equation}
For odd $p$ multiplication by $\omega$ gives an isomorphism of sheaves after forgetting the action of $E$
\begin{equation}\label{r2:omega}
 \mathcal{H}om(\mathcal{W}(N),\mathcal{W}(N'))(-1)\iso\omega\mathcal{H}^{-\delta}(N,N').
\end{equation}
Both assertions hold on completed stalks, since $\sHom^*_{kP}(N_x,N'_x)$ consists of matrices over $\hat{H}_x$ and $\bigoplus_j\hat{H}_x^{\delta j}=\hat{S}_x\oplus\omega\hat{S}_x$ with $\omega^2=0$.

The group $E$ acts on both sides of~\eqref{r2:homsheaf} by conjugation with the units $x_g$, since $x_gx_{g'}\in k^\times x_{gg'}$, and the isomorphism commutes with this action. By~\eqref{r2:invariants} and Lemma~\ref{r2:sections} every section of $\mathcal{H}^{\delta j}(N,N')$ fixed by $E$ comes from a map $N\to N'[\delta j]$ in $\smod(\Lambda)$, since $p\nmid|E|$ and taking $E$-invariants is exact. Reduction modulo $\omega$ by~\eqref{r2:homsheaf} gives maps
\begin{equation}\label{r2:affine}
 \sHom_\Lambda^{\delta j}(N,N')\to H^0(\PP^1,\mathcal{H}om(\mathcal{W}(N),\mathcal{W}(N'))(j))^E
\end{equation}
compatible with composition. For $p=2$ these maps are surjective since $\omega=0$. For odd $p$ it suffices that the twist by $j$ of the sheaf in~\eqref{r2:omega} has vanishing first cohomology. This holds for large $j$ by the Birkhoff--Grothendieck theorem, and for $j\ge0$ if both bundles are trivial, since $H^1(\PP^1,\OO_{\PP^1}(j-1))=0$ for $j\ge0$.

\proofstep{For all simple $\Lambda$-modules $T,T_1$ and all $j\in\ZZ$ there are isomorphisms~\eqref{r2:homs}, and they are compatible with composition.}
Choose $x$ and $x'$ as in Lemma~\ref{r2:localring} for $\Phi_1$ with neither point rational. This excludes only finitely many orbits, and $\Lambda_x=\Lambda_{x'}=kP$ by Lemma~\ref{r2:stabiliser}(ii). In the rings of Lemma~\ref{r2:localring} consider only the degrees divisible by $\delta$. Then the multiples of $\omega$ form the largest nilpotent ideals. Indeed they have square $0$, and by Step~1 for $V$ and $\Phi_1(V)$ the quotients are matrix rings over the domains $\hat{S}_{x'}$ and $\hat{S}_x$. The isomorphism $\Theta_x$ is compatible with the map on stable endomorphisms induced by $\Phi_1$ by Lemma~\ref{r2:localring}. Hence it maps the first ideal onto the second and the projections onto chosen summands $T,T_1$ of $V$ to the projections onto $M_T,M_{T_1}$. A section of a vector bundle on $\PP^1$ is determined by its image in one completed stalk, since the bundle is torsion-free. Thus a map from $T$ to $T_1[\delta j]$ lies in the kernel of~\eqref{r2:affine} if and only if its image at $x'$ is a multiple of $\omega$. The same holds for $M_T,M_{T_1}$ at $x$. Therefore $\Phi_1$ maps the first kernel onto the second.

We have $\mathcal{W}(T)=\OO_{\PP^1}\otimes_kT$ and $H^0(\PP^1,\OO_{\PP^1}(j))=S_j$, with $S_j=0$ for $j<0$. Thus~\eqref{r2:affine} for $T,T_1$ is surjective for every $j$ by Step~1. Consequently $\Phi_1$ induces injections
\begin{equation}\label{r2:homs}
 \vartheta\colon(S_j\otimes_k\Hom_k(T,T_1))^E\longrightarrow H^0(\PP^1,\mathcal{H}om(\mathcal{W}_T,\mathcal{W}_{T_1})(j))^E .
\end{equation}
They are compatible with composition and surjective in large degrees. Let $\varphi_1$ be as in Lemma~\ref{r2:action} for $\Phi_1$. Take products $d_1,d_2$ of the $E$-conjugates of linear forms whose zeros lie in distinct orbits. By Lemma~\ref{r2:action} for every sufficiently large power $\nu$ of $p$ we have $\vartheta(d_i^\nu f)=\varphi_1(d_i)^\nu\vartheta(f)$ for $i=1,2$ and all homogeneous $f$ in the source of~\eqref{r2:homs} in any degree. Given a section $s$ on the right, choose such a $\nu$ with $\varphi_1(d_i)^\nu s=\vartheta(f_i)$ for homogeneous $f_i$ and $i=1,2$. By injectivity $d_2^\nu f_1=d_1^\nu f_2$. Since $d_1$ and $d_2$ are relatively prime, $f_1=d_1^\nu f$ for a matrix $f$ over $S$. As $d_1$ and $f_1$ are invariant, $f$ belongs to $(S_j\otimes_k\Hom_k(T,T_1))^E$. Cancelling $\varphi_1(d_1)^\nu$ gives $s=\vartheta(f)$, since the sheaf of homomorphisms is torsion-free.

\proofstep{For each simple $\Lambda$-module $T$ there are $l_T\in\ZZ$ and a simple $k_\alpha E$-module $T^\circ$ with $\mathcal{W}_T\iso\OO_{\PP^1}(l_T)\otimes_kT^\circ$, compatible with the action of $k_\alpha E$.}
By~\eqref{r2:homs} with $T_1=T$ and $j=0$ the ring $H^0(\PP^1,\mathcal{E}nd(\mathcal{W}_T))^E$ is $k$. In particular $\mathcal{W}_T\ne0$. By the Birkhoff--Grothendieck theorem $\mathcal{W}_T$ is a direct sum of line bundles. Let $l_T$ be the greatest degree of a summand, and let $T^\circ=H^0(\PP^1,\mathcal{W}_T(-l_T))$. For $l<l_T$ we have $H^0(\PP^1,\OO_{\PP^1}(l-l_T))=0$. Hence the evaluation map $\iota\colon\OO_{\PP^1}(l_T)\otimes_kT^\circ\to\mathcal{W}_T$ is an isomorphism onto the sum of the summands of degree $l_T$, and it has a left inverse. The map $\iota$ commutes with the action of $k_\alpha E$. As in Step~1 the group $E$ acts on the space of maps from $\mathcal{W}_T$ to $\OO_{\PP^1}(l_T)\otimes_kT^\circ$ by conjugation with the units $x_g$. Averaging a left inverse over $E$ gives a left inverse $\pi$ of $\iota$ which commutes with the action of $k_\alpha E$, since $p\nmid|E|$. Then $\iota\pi$ is a nonzero idempotent of $H^0(\PP^1,\mathcal{E}nd(\mathcal{W}_T))^E=k$. Hence $\iota\pi=1$, and $\iota$ is an isomorphism. Therefore $\End_{k_\alpha E}(T^\circ)\iso H^0(\PP^1,\mathcal{E}nd(\mathcal{W}_T))^E=k$. As $k_\alpha E$ is semisimple, $T^\circ$ is simple.

\proofstep{The map $T\mapsto T^\circ$ is a permutation of the isomorphism classes of simple $\Lambda$-modules, and all $l_T$ are equal.}
By Step~3 the right side of~\eqref{r2:homs} is $(S_i\otimes_k\Hom_k(T^\circ,T_1^\circ))^E$ with $i=j+l_{T_1}-l_T$, and by~\eqref{r2:homs} it is $0$ for $j<0$. Suppose that $T^\circ\iso T_1^\circ$. An isomorphism and its inverse give nonzero elements for $i=0$ in the two orders of $T,T_1$. Their degrees $j=l_T-l_{T_1}$ and $j=l_{T_1}-l_T$ are both nonnegative. Thus both degrees are $0$, and $T\iso T_1$ by~\eqref{r2:homs}. This proves the first statement.

Let $T$ be a simple submodule of $S_1\otimes_kT_1$. Then $(S_1\otimes_k\Hom_k(T,T_1))^E\ne0$. Hence $(S_i\otimes_k\Hom_k(T^\circ,T_1^\circ))^E\ne0$ for $i=1+l_{T_1}-l_T$, and $i\ge0$. If $i=0$, then $T^\circ\iso T_1^\circ$, and it follows that $T\iso T_1$ and $i=1$, a contradiction. Hence $l_T\le l_{T_1}$. As $k_\alpha E$ is semisimple, it follows by induction on $m$ that this holds for every simple submodule $T$ of the tensor product of $T_1$ and $m$ copies of $S_1$. For every simple module $T$ there is an $m$ with $(S_m\otimes_k\Hom_k(T,T_1))^E\ne0$ by~\eqref{r2:descent}. Hence $T$ embeds in $S_m\otimes_kT_1$. The surjection $S_1^{\otimes m}\otimes_kT_1\to S_m\otimes_kT_1$ splits over $k_\alpha E$ by semisimplicity. Therefore $l_T\le l_{T_1}$ for all $T$ and $T_1$, and all $l_T$ are equal.

\proofstep{If $l$ is the common value of the $l_T$, then $M_T\iso T^\circ[\delta l]$ in $\smod(\Lambda)$ for all $T$.}
Let $N=T^\circ$ and $N'=M_T[-\delta l]$. By Proposition~\ref{r2:glued} and the invertibility of $\zeta_x$ on local parts, $N$ and $N'$ satisfy the hypothesis of Step~1. By Step~3 we have
\begin{equation*}
 \mathcal{W}(N')=\mathcal{W}_T(-l)\iso\OO_{\PP^1}\otimes_kT^\circ=\mathcal{W}(N).
\end{equation*}
This isomorphism and its inverse commute with the action of $k_\alpha E$. Hence by Step~1 for $j=0$ they are induced by maps between $N$ and $N'$ in $\smod(\Lambda)$. Both composites are scalars, since $\Phi_1$ is an equivalence and $T,T^\circ$ are simple. They induce the identity on the bundles and are therefore identities.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{r2:stable}}]
With $i_0$ and $\Lambda$ as in~\eqref{r2:crossed} we regard $\Phi$ as a self-equivalence of $\smod(\Lambda)$ by Lemma~\ref{lem:singular}(i) and the Morita equivalence $Z\mapsto i_0Z$. Let $\delta$ be as in Section~\ref{r2:seccoh}. By~\eqref{r2:twist} the hypothesis on $\Gamma$ in Proposition~\ref{r2:glued} is satisfied for $\Phi$ and for $\Phi[1]$. Choose $d\in\{0,1\}$ as in Lemma~\ref{r2:generic}. Let $\cX$ be an object as in Proposition~\ref{r2:glued} for $\Phi[d]$. By Lemma~\ref{r2:hat}(ii) there is a bounded complex $X$ over $\cP_1(B,B)$ with image $\cX$, and $X\iso\hat{\cX}$ in $\Dsg(B\otimes_kB^{\op})$. Under the Morita equivalence given by $i_0$ we obtain from Proposition~\ref{r2:shift} an integer $l$ and a permutation $T\mapsto T^\circ$ of the isomorphism classes of simple $B$-modules. They satisfy $\hat{\cX}\otimes_B\Phi(T)[d]\iso T^\circ[\delta l]$ in $\Dsg(B)$ for every simple $B$-module $T$. Hence the theorem holds with $n=\delta l-d$.
\end{proof}

\subsection{From derived equivalences to splendid Rickard complexes}

\begin{theorem}\label{r2:blocks}
Assume the notation~\eqref{eq:notation} with $P\iso C_p\times C_p$. Let $\Gamma$ be a subgroup of $\{\gamma\in\cA(G,b,P):\gamma(e)=e\}$ which contains the pairs $(\intr(x),1)$ with $x\in I$. Let $\Psi\colon\Db(A)\to\Db(B)$ be a $k$-linear equivalence of triangulated categories, and suppose that for every $\gamma\in\Gamma$ and every simple $B$-module $T$ there is a simple $B$-module $T_1$ with $\via{\gamma}{\Psi^{-1}(T)}\iso\Psi^{-1}(T_1)$. Then there are a normalised splendid Rickard complex $X$ of $(A,B)$-bimodules and an integer $n$ such that the following hold.
\begin{enumerate}
\item We have $\via{\gamma}{X}\hs X$ for all $\gamma\in\Gamma$.
\item For every simple $B$-module $T$ there is a simple $B$-module $T_1$ with $X\otimes_BT\iso\Psi^{-1}(T_1)[n]$ in $\Db(A)$.
\end{enumerate}
\end{theorem}
\begin{proof}
The algebras $A$ and $B$ are symmetric, indecomposable and not semisimple. By~\eqref{eq:perfect} $\Psi$ and $\Psi^{-1}$ preserve perfect complexes. Hence $\Psi^{-1}$ induces an equivalence of triangulated categories from $\Dsg(B)$ to $\Dsg(A)$, which we also denote by $\Psi^{-1}$.

\proofstep{There are a normalised, invertible, $\Gamma$-invariant object $\cX_1$ of $\Kb(\cP_{>1}(A,B))$, an integer $n$ and a permutation $T\mapsto T^\circ$ of the isomorphism classes of simple $B$-modules with $\hat{\cX}_1\otimes_BT^\circ\iso\Psi^{-1}(T)[n]$ in $\Dsg(A)$ for every simple $B$-module $T$.}
By Corollary~\ref{cor:onlytrivial} there is a normalised, invertible object $\cX_0$ of $\Kb(\cP_{>1}(A,B))$ with $\via{\gamma}{\cX_0}\iso\cX_0$ for all $\gamma\in\cA(G,b,P)$ with $\gamma(e)=e$. In particular $\cX_0$ is $\Gamma$-invariant. By Lemma~\ref{r2:hat}(ii) $\hat{\cX}_0$ is defined. Let $\Phi$ be the $k$-linear self-equivalence $\hat{\cX}_0\dual\otimes_A\Psi^{-1}(-)$ of $\Dsg(B)$. For $\gamma\in\Gamma$ and a simple $B$-module $T$ let $T_1$ be as in the hypothesis. As $\cX_0$ is $\Gamma$-invariant, $\via{\gamma}{\hat{\cX}_0}\iso\hat{\cX}_0$ by Proposition~\ref{prop:diff}(ii). Hence $\via{\gamma}{\Phi(T)}\iso\hat{\cX}_0\dual\otimes_A\via{\gamma}{\Psi^{-1}(T)}\iso\Phi(T_1)$ by Lemma~\ref{lem:singtensor}. The restrictions of the elements of $\Gamma$ to $kH$ form a group as in Theorem~\ref{r2:stable}. Hence there are a normalised, invertible, $\Gamma$-invariant object $\cX$ of $\Kb(\cP_{>1}(B,B))$, an integer $n$ and a permutation $T\mapsto T^\circ$ of the isomorphism classes of simple $B$-modules with $\hat{\cX}\otimes_B\Phi(T)\iso T^\circ[-n]$ in $\Dsg(B)$ for all $T$. Let $\cX_1=\cX_0\otimes_B\cX\dual$. This object of $\Kb(\cP_{>1}(A,B))$ is normalised, invertible and $\Gamma$-invariant, and $\hat{\cX}_1\iso\hat{\cX}_0\otimes_B\hat{\cX}\dual$ by Proposition~\ref{prop:diff}(ii). For a simple $B$-module $T$ let $Y_{T^\circ}=\Psi^{-1}(T)[n]\in\Db(A)$. Then
\begin{equation}\label{r2:vt}
 \hat{\cX}_1\otimes_BT^\circ\iso\hat{\cX}_0\otimes_B\hat{\cX}\dual\otimes_B\hat{\cX}\otimes_B\Phi(T)[n]\iso\hat{\cX}_0\otimes_B\Phi(T)[n]\iso Y_{T^\circ}\quad\text{in }\Dsg(A).
\end{equation}

\proofstep{There is a normalised splendid Rickard complex $X$ of $(A,B)$-bimodules with image $\cX_1$ in $\Kb(\cP_{>1}(A,B))$ which satisfies \textup{(ii)}.}
As $\Psi^{-1}$ is an equivalence, the objects $Y_T$ with $T$ simple satisfy~\eqref{eq:orth}. By Lemma~\ref{r2:hat}(ii) $\cX_1$ is invertible in $\Kb(\smod^\flat(A,B))$. Hence $\cX_1\dual$ is invertible in $\Kb(\smod^\flat(B,A))$, and by~\eqref{r2:vt} we can apply Proposition~\ref{prop:realize} with $B$ and $A$ in place of $A$ and $B$, with $\cX_1\dual$ in place of $\cX$ and with the family $(Y_T)$. Thus there is a Rickard complex $X_1$ of $(B,A)$-bimodules with image $\cX_1\dual$ and $X_1\dual\otimes_BT\iso Y_T$ for all $T$. The terms of $X_1$ are direct sums of terms of $\cX_1\dual$ and projective bimodules. Let $X=X_1\dual$. By Lemma~\ref{r2:hat}(i) $X$ is a complex over $\cP_1(A,B)$ with image $\cX_1$ in $\Kb(\cP_{>1}(A,B))$, and $X_P\iso(\cX_1)_P\hs kCe$. Therefore $X$ is a normalised splendid Rickard complex. By the definition of the objects $Y_T$ it satisfies (ii).

\proofstep{We have $\via{\gamma}{X}\hs X$ for $\gamma\in\Gamma$.}
The complex $\via{\gamma}{X}$ has the image $\via{\gamma}{\cX_1}\iso\cX_1$, and $\via{\gamma}{X}\otimes_B\via{\gamma}{T}\iso\via{\gamma}{Y_T}$ for every simple $B$-module $T$. The element $\gamma$ permutes the isomorphism classes of the simple $B$-modules, and by the hypothesis it permutes the isomorphism classes of the objects $Y_T$. Hence $(\via{\gamma}{X})\dual\hs X\dual$ by the uniqueness in Proposition~\ref{prop:realize}, and $\via{\gamma}{X}\hs X$.
\end{proof}

\begin{corollary}\label{r2:main}
Assume the notation~\eqref{eq:notation} with $P\iso C_p\times C_p$. Then the following hold.
\begin{enumerate}
\item If $\Db(A)$ and $\Db(B)$ are equivalent as $k$-linear triangulated categories, then there is a normalised splendid Rickard complex of $(A,B)$-bimodules.
\item Condition~\eqref{eq:strong} holds for $b$ if and only if there is a $k$-linear equivalence $\Psi\colon\Db(A)\to\Db(B)$ of triangulated categories such that for every $\gamma\in\cA(G,b,P)$ with $\gamma(e)=e$ and every simple $B$-module $T$ there is a simple $B$-module $T_1$ with $\via{\gamma}{\Psi^{-1}(T)}\iso\Psi^{-1}(T_1)$.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) Let $\Gamma$ be the group of the pairs $(\intr(x),1)$ with $x\in I$. For such a pair $\gamma$ the map $\via{\gamma}{z}\mapsto xz$ is an isomorphism $\via{\gamma}{Z}\to Z$ for every complex $Z$ of $A$-modules. Hence every equivalence $\Psi$ satisfies the hypothesis of Theorem~\ref{r2:blocks}.

(ii) Let $\Gamma=\{\gamma\in\cA(G,b,P):\gamma(e)=e\}$. If there is such an equivalence $\Psi$, then the complex $X$ of Theorem~\ref{r2:blocks} satisfies $\via{\gamma}{X}\hs X$ for all $\gamma\in\Gamma$, and~\eqref{eq:strong} holds for $b$ by~\eqref{eq:fixe}. Conversely, let $X$ be a splendid Rickard complex as in~\eqref{eq:strong} and let $\Psi=X\dual\otimes_A-$. Then $\Psi^{-1}(T)\iso X\otimes_BT$ and $\via{\gamma}{(X\otimes_BT)}\iso\via{\gamma}{X}\otimes_B\via{\gamma}{T}\iso X\otimes_B\via{\gamma}{T}$ for $\gamma\in\Gamma$ and every simple $B$-module $T$. As $\via{\gamma}{T}$ is a simple $B$-module, $\Psi$ has the required property.
\end{proof}

\subsection{Perverse equivalences}

Assume the notation~\eqref{eq:notation} with $P\iso C_p\times C_p$. If an equivalence from $\Db(A)$ to $\Db(B)$ is a composite of perverse equivalences, then the condition in Corollary~\ref{r2:main}(ii) follows from a condition on the perversity functions and on the action of the pairs $\gamma\in\cA(G,b,P)$ with $\gamma(e)=e$ on the simple $A$-modules.

\begin{definition}\label{r2:perverse}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$ and $A_1,A_2$ finite dimensional $k$-algebras with the same number $n$ of isomorphism classes of simple modules. Let $S_1,\dots,S_n$ be the simple $A_1$-modules and $T_1,\dots,T_n$ the simple $A_2$-modules, up to isomorphism and in fixed orders, and let $\pi\colon\{1,\dots,n\}\to\ZZ_{\ge0}$ be a function. A $k$-linear equivalence $\Psi\colon\Db(A_1)\to\Db(A_2)$ of triangulated categories is \emph{perverse with respect to $\pi$} if the following holds for $i=1,\dots,n$. The module $T_i$ is a composition factor of multiplicity $1$ of $H^{-\pi(i)}(\Psi(S_i))$, and every other composition factor of a cohomology module of $\Psi(S_i)$ is isomorphic to $T_j$ for some $j$ with $\pi(j)<\pi(i)$.
\end{definition}

In the terminology of Craven and Rouquier~\cite[Sections~3.1.1 and~3.1.2]{CR13} the filtrations are given by $\{i:\pi(i)\le m\}$ and the perversity at level $m$ is $m$. The bijection between the simple modules sends $S_i$ to $T_i$. The function $\pi$ is called a \emph{perversity function} of $\Psi$. The derived equivalence induced by a Morita equivalence is perverse with $\pi=0$ if $S_i$ corresponds to $T_i$ for every $i$.

\begin{lemma}\label{r2:onefactor}
Let $D$ be a finite dimensional algebra over an algebraically closed field $k$ and let $\Theta\colon\Db(D)\to\Db(D)$ be an equivalence of triangulated categories which permutes a set $\mathcal{L}$ of isomorphism classes of simple $D$-modules. For $Y\in\Db(D)$ suppose that the cohomology of $Y$ and that of $\Theta(Y)$ each have exactly one composition factor outside $\mathcal{L}$, counted with multiplicity. Let $S$ and $S'$ be these factors, respectively, and suppose that both lie in the same degree $d$. Then $\Theta(S)\iso S'$.
\end{lemma}
\begin{proof}
Let $M=\Theta(S)$. For each simple module $T$ outside $\mathcal{L}$ let $\Pi_T$ be its projective cover. By truncation and composition series $Y$ is an iterated extension of $S[-d]$ and shifts of modules in $\mathcal{L}$. Every shift of a module in $\mathcal{L}$ has zero image under $\Hom(\Pi_T,-)$, also after applying $\Theta$. Thus for $a\in\ZZ$ the long exact sequences give
\begin{equation*}
 \Hom(\Pi_T,M[a])\iso\Hom(\Pi_T,\Theta(Y)[a+d])\iso\Hom(\Pi_T,S'[a]).
\end{equation*}
The dimension on the left is the multiplicity of $T$ in $H^a(M)$, since $\Pi_T$ is projective and $\End(T)=k$. Thus the only composition factor outside $\mathcal{L}$ is $S'$ in degree $0$, with multiplicity $1$. Let $l\le0\le r$ be the lowest and highest degrees of nonzero cohomology of $M$. A simple quotient $U$ of $H^r(M)$ and a simple submodule $V$ of $H^l(M)$ give nonzero maps $M\to U[-r]$ and $V\to M[l]$ by truncation. Every module in $\mathcal{L}$ is isomorphic to $\Theta(N)$ for a module $N$ in $\mathcal{L}$, and $S\not\iso N$. As $\Theta$ is fully faithful and $l\le0\le r$, we have $\Hom(M,\Theta(N)[-r])\iso\Hom(S,N[-r])=0$ and $\Hom(\Theta(N),M[l])\iso\Hom(N,S[l])=0$. Therefore neither $U$ nor $V$ belongs to $\mathcal{L}$. Hence $l=r=0$ and $U\iso V\iso S'$. Thus $M$ is isomorphic in $\Db(D)$ to the module $H^0(M)$, and we regard $M$ as a module. The composite $M\to U\iso V\to M$ of the surjection and the inclusion is nonzero. It is invertible, since the ring $\End(M)$ is isomorphic to the field $\End(S)=k$. Therefore the map $M\to U$ is injective, and $M\iso U\iso S'$.
\end{proof}

Chuang and Kessar~\cite[Proposition~4]{CK18} used perverse equivalences to compare Morita equivalences between algebras and their twists by a field automorphism. In the proof of the following theorem we conjugate a self-equivalence by successive perverse equivalences.

\begin{theorem}\label{r2:uniform}
Assume the notation~\eqref{eq:notation} with $P\iso C_p\times C_p$. Let $s\ge0$, let $A_0,\dots,A_s$ be finite dimensional $k$-algebras such that $B$ is Morita equivalent over $k$ to $A_s$, and let $\mathcal{F}$ be a $k$-linear equivalence from the category of $A$-modules to the category of $A_0$-modules. Suppose that $A_0,\dots,A_s$ have the same number $n$ of isomorphism classes of simple modules, and let $S_{j,1},\dots,S_{j,n}$ be the simple $A_j$-modules up to isomorphism for $j=0,\dots,s$. For $j=1,\dots,s$ let $\Psi_j\colon\Db(A_{j-1})\to\Db(A_j)$ be an equivalence which is perverse in the sense of Definition~\textup{\ref{r2:perverse}} with respect to a function $\pi_j\colon\{1,\dots,n\}\to\ZZ_{\ge0}$ for these orders of the simple modules. Let $S_1,\dots,S_n$ be the simple $A$-modules with $\mathcal{F}(S_i)\iso S_{0,i}$ for $i=1,\dots,n$. Suppose that at least one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For all $1\le i,l\le n$ we have $\pi_j(i)=\pi_j(l)$ for $j=1,\dots,s$ whenever $\via{\gamma}{S_i}\iso S_l$ for some $\gamma\in\cA(G,b,P)$ with $\gamma(e)=e$.
\item The functions $\pi_1,\dots,\pi_s$ are constant on the orbits of the group of all permutations of $\{1,\dots,n\}$ which preserve the Cartan matrix of $A_0$ for the simple modules $S_{0,1},\dots,S_{0,n}$.
\end{enumerate}
Then~\eqref{eq:strong} holds for $b$.
\end{theorem}
\begin{proof}
If $s=0$, then the conditions (a) and (b) are empty. Condition (b) implies (a). In fact for $\gamma\in\cA(G,b,P)$ the functor $U\mapsto\via{\gamma}{U}$ is an equivalence of the category of $A$-modules with itself which is semilinear with respect to an automorphism of $k$. Hence it preserves the Cartan matrix of $A$ for $S_1,\dots,S_n$, and this is the Cartan matrix in (b). So we assume (a).

Let $\gamma\in\cA(G,b,P)$ with $\gamma(e)=e$, and let $i\mapsto i^\circ$ be the permutation of $\{1,\dots,n\}$ with $\via{\gamma}{S_i}\iso S_{i^\circ}$. Let $\Theta_0\colon\Db(A_0)\to\Db(A_0)$ be the equivalence which corresponds to the functor $U\mapsto\via{\gamma}{U}$ under the equivalence $\Db(A)\to\Db(A_0)$ induced by $\mathcal{F}$, and let $\Theta_j=\Psi_j\Theta_{j-1}\Psi_j^{-1}$ for $j=1,\dots,s$. Then $\Theta_j$ is an equivalence of triangulated categories from $\Db(A_j)$ to itself. We show by induction on $j$ that $\Theta_j(S_{j,i})\iso S_{j,i^\circ}$ for $i=1,\dots,n$. For $j=0$ this is the definition of $i^\circ$. Let $j\ge1$ and $Y_i=\Psi_j(S_{j-1,i})$. As $\Theta_j\Psi_j\iso\Psi_j\Theta_{j-1}$, we have $\Theta_j(Y_i)\iso\Psi_j(S_{j-1,i^\circ})=Y_{i^\circ}$ by induction, and $\pi_j(i^\circ)=\pi_j(i)$ by (a).

We prove that $\Theta_j(S_{j,i})\iso S_{j,i^\circ}$ by induction on $m=\pi_j(i)$. By the induction hypothesis for all smaller values of $m$ and by~(a) the functor $\Theta_j$ permutes the isomorphism classes of the simple modules $S_{j,t}$ with $\pi_j(t)<m$. By Definition~\ref{r2:perverse} the only other composition factors for $Y_i$ and $Y_{i^\circ}$ are respectively $S_{j,i}$ and $S_{j,i^\circ}$, each with multiplicity $1$ in degree $-m$. The required isomorphism follows from Lemma~\ref{r2:onefactor}.

Let $\Psi\colon\Db(A)\to\Db(B)$ be the composite of the equivalence induced by $\mathcal{F}$, the equivalences $\Psi_1,\dots,\Psi_s$ and the equivalence induced by a Morita equivalence from $A_s$ to $B$. Let $T_i$ be the simple $B$-module which corresponds to $S_{s,i}$. By the definition of the functors $\Theta_j$ and the claim for $j=s$ we have $\via{\gamma}{\Psi^{-1}(T_i)}\iso\Psi^{-1}(T_{i^\circ})$ for $i=1,\dots,n$. As $\gamma$ is an arbitrary element of $\cA(G,b,P)$ with $\gamma(e)=e$, condition~\eqref{eq:strong} holds for $b$ by Corollary~\ref{r2:main}(ii).
\end{proof}

\section{Deligne--Lusztig induction}

Let $F$ be a Steinberg endomorphism of a connected reductive group $\mathbf{G}$ in characteristic different from $p$ and let $P$ be an abelian defect group of a block of $k\mathbf{G}^F$. Suppose that $\Cent_{\mathbf{G}}(P)$ is a Levi subgroup. Brou\'e~\cite[p.~81]{Broue90} proposed using the complex of a Deligne--Lusztig variety for this subgroup when the derived group of $\mathbf{G}$ is simply connected and $p$ is good for $\mathbf{G}$.

From this section through Section~\ref{g4:sec} some letters of~\eqref{eq:notation} have another meaning, except in the proofs of Lemma~\ref{g4:ree} and Theorem~\ref{g4:criterion}. A letter such as $H$ denotes the group of fixed points of an algebraic group $\mathbf{H}$ under a Steinberg endomorphism $F$, see Section~\ref{g2:levi}. The normaliser of a defect group $P$ and the Brauer correspondent of a block $b$ are written as $\Norm_G(P)$ and $\br_P(b)$. For a maximal $b$-Brauer pair $(P,e)$ the letters $C$, $I$ and $E$ still denote the groups $\Cent_G(P)$, $\Norm_G(P,e)$ and $I/C$. In Sections~\ref{g1:chambers} to~\ref{g1:proof}, however, the letter $C$ denotes a chamber. The letters $A$, $B$ and $c$ have no fixed meaning. The letter $\Phi$ denotes a root system and $\Phi_j$ the $j$-th cyclotomic polynomial, and $\sigma$ denotes an isomorphism of finite groups or a bijective isogeny. The elements of $\cA(G,b,P)$ are written as pairs $(\alpha,\Frob^n)$ with $n\in\ZZ$.

\Needspace{7\baselineskip}\subsection{Levi pairs and their complexes}\label{g2:levi}

\begin{hypothesis}\label{g1:base}
Let $p$ and $r$ be different primes, let $k$ be an algebraic closure of $\FF_p$, and let $\overline{\FF}_r$ be an algebraic closure of $\FF_r$. Let $\mathbf{G}$ be a connected reductive group over $\overline{\FF}_r$, let $F$ be a Steinberg endomorphism of $\mathbf{G}$ and let $G=\mathbf{G}^F$. If $\mathbf{H}$ is an $F$-stable closed subgroup of $\mathbf{G}$, then we write $H$ for the finite group $\mathbf{H}^F$ of its fixed points.
\end{hypothesis}

An \emph{isogeny} of $\mathbf{G}$ is a surjective homomorphism of algebraic groups from $\mathbf{G}$ to $\mathbf{G}$ with finite kernel. It is a \emph{Frobenius endomorphism} if it is the geometric Frobenius endomorphism for a rational structure of $\mathbf{G}$ over a finite field, see \cite[Definition~4.1.6]{DM20}. An endomorphism of $\mathbf{G}$ is a \emph{Steinberg endomorphism} in the sense of~\cite[Definition~21.3]{MT11} if some positive power of it is a Frobenius endomorphism. Digne and Michel~\cite[Definition~4.2.6]{DM20} call such an endomorphism a Frobenius root. It is an isogeny by \cite[Proposition~4.2.7]{DM20}. Bold letters denote algebraic groups and varieties over $\overline{\FF}_r$. Outside the numbered statements of this section we assume Hypothesis~\ref{g1:base}.

An object $\Theta$ of a triangulated category has a \emph{filtration} with the quotients $Q_1,\dots,Q_m$ if there is a sequence of morphisms $0=\Theta_0\to\Theta_1\to\dots\to\Theta_m=\Theta$ such that $Q_j$ is a cone of $\Theta_{j-1}\to\Theta_j$ for $1\le j\le m$.

For a torus $\mathbf{S}$ let $Y(\mathbf{S})$ be the group of its cocharacters, and let $Y(\mathbf{S})_{\RR}=Y(\mathbf{S})\otimes\RR$. We choose integers $m,n\ge1$ such that $F^m$ is the Frobenius endomorphism for a rational structure of $\mathbf{G}$ over the field with $r^n$ elements, and we set $q=r^{n/m}$. Let $\mathbf{S}$ be an $F$-stable torus of $\mathbf{G}$. Then $F$ acts on $Y(\mathbf{S})$ by $F(\lambda)=F\circ\lambda$. By \cite[Proposition~4.1.11(i)]{DM20} the restriction of $F^m$ to $\mathbf{S}$ is the Frobenius endomorphism for a rational structure of $\mathbf{S}$ over the same field. Let $X(\mathbf{S})$ be the group of characters of $\mathbf{S}$. By \cite[Lemma~4.2.5]{DM20} the linear map $\chi\mapsto\chi\circ F$ on $X(\mathbf{S})\otimes\RR$ is the product of $q$ and a linear map of finite order. The action of $F$ on $Y(\mathbf{S})_{\RR}$ is the transpose of $\chi\mapsto\chi\circ F$. Hence there is a linear map $\varphi$ of finite order such that $F=q\varphi$ on $Y(\mathbf{S})_{\RR}$. The map for an $F$-stable subtorus of $\mathbf{S}$ is the restriction of $\varphi$. Therefore we use the same letter for all $F$-stable tori of $\mathbf{G}$. Let $\mathbf{T}$ be an $F$-stable maximal torus of $\mathbf{G}$ and $W=\Norm_{\mathbf{G}}(\mathbf{T})/\mathbf{T}$, and let $g\in\mathbf{G}$ be such that ${}^g\mathbf{T}$ is $F$-stable. Under the isomorphism from $Y(\mathbf{T})$ to $Y({}^g\mathbf{T})$ given by conjugation by $g$ the action of $F$ on $Y({}^g\mathbf{T})$ corresponds to the action of $wF$ on $Y(\mathbf{T})$, where $w\in W$ is the image of $g^{-1}F(g)\in\Norm_{\mathbf{G}}(\mathbf{T})$.

Let $\mathbf{H}$ be a connected reductive subgroup of $\mathbf{G}$, let $\mathbf{S}$ be a torus of $\mathbf{H}$, let $y\in Y(\mathbf{S})_{\RR}$, and let $\mathbf{T}$ be a maximal torus of $\mathbf{H}$ that contains $\mathbf{S}$. For a root $\alpha$ of $\mathbf{H}$ with respect to $\mathbf{T}$ let $\mathbf{U}_\alpha$ be its root subgroup and let $\langle\alpha,y\rangle$ be the value of $\alpha$ at $y$. Let $\Cent_{\mathbf{H}}(y)$ be the group generated by $\mathbf{T}$ and the groups $\mathbf{U}_\alpha$ with $\langle\alpha,y\rangle=0$, and let $\mathbf{U}_{\mathbf{H}}(y)$ be the group generated by the groups $\mathbf{U}_\alpha$ with $\langle\alpha,y\rangle>0$. The weights of $\mathbf{S}$ on the Lie algebra of $\mathbf{G}$ are linear forms on $Y(\mathbf{S})_{\RR}$ that take integral values on $Y(\mathbf{S})$. Hence there is $\lambda\in Y(\mathbf{S})$ on which each of these weights has the same sign as on $y$. It follows that $\Cent_{\mathbf{H}}(y)$ is the centraliser of the image of $\lambda$ in $\mathbf{H}$, and that $\mathbf{U}_{\mathbf{H}}(y)$ is the set of all $g\in\mathbf{H}$ for which $\lambda(t)g\lambda(t)^{-1}$ tends to $1$ for $t\to0$. In particular neither group depends on the choice of $\mathbf{T}$, and
\begin{equation}\label{g2:intersect}
\Cent_{\mathbf{H}}(y)=\Cent_{\mathbf{G}}(y)\cap\mathbf{H},\qquad\mathbf{U}_{\mathbf{H}}(y)=\mathbf{U}_{\mathbf{G}}(y)\cap\mathbf{H} .
\end{equation}
The group $\Cent_{\mathbf{H}}(y)\mathbf{U}_{\mathbf{H}}(y)$ is a parabolic subgroup of $\mathbf{H}$ with unipotent radical $\mathbf{U}_{\mathbf{H}}(y)$ and Levi subgroup $\Cent_{\mathbf{H}}(y)$.

Let $\sigma$ be a bijective isogeny of $\mathbf{G}$, and let $\sigma(y)\in Y(\sigma(\mathbf{S}))_{\RR}$ be the image of $y$ under the linear map with $\lambda\mapsto\sigma\circ\lambda$ for $\lambda\in Y(\mathbf{S})$. By \cite[Theorem~2.4.8]{DM20} applied to the restriction to $\mathbf{H}$, the isogeny $\sigma$ maps $\mathbf{U}_\alpha$ onto the root subgroup of a root $\alpha'$ of $\sigma(\mathbf{H})$ with respect to $\sigma(\mathbf{T})$, and $\alpha'\circ\sigma$ is a positive multiple of $\alpha$. The same holds for $F$. Therefore
\begin{equation}\label{g2:sigma}
\sigma(\mathbf{U}_{\mathbf{H}}(y))=\mathbf{U}_{\sigma(\mathbf{H})}(\sigma(y)),\qquad F(\mathbf{U}_{\mathbf{H}}(y))=\mathbf{U}_{F(\mathbf{H})}(\varphi(y)),
\end{equation}
where $\mathbf{S}$ is $F$-stable in the second equation. The corresponding equations hold for $\Cent_{\mathbf{H}}(y)$. Let $\mathbf{U}=\mathbf{U}_{\mathbf{H}}(y)$. The morphism from $\mathbf{H}/\mathbf{U}$ to $\sigma(\mathbf{H})/\sigma(\mathbf{U})$ induced by $\sigma$ is bijective. Therefore it is finite over a nonempty open subset, and it is finite, since $\mathbf{H}$ acts transitively on both varieties. The same holds for $F$.

Let $\mathbf{H}$ be an $F$-stable connected reductive subgroup of $\mathbf{G}$. A \emph{Levi pair} in $\mathbf{H}$ is a pair $(\mathbf{L},\rho)$, where $\mathbf{L}$ is an $F$-stable Levi subgroup of $\mathbf{H}$ and $\rho$ is an element of $Y(\Zent^\circ(\mathbf{L}))_{\RR}$ with $\Cent_{\mathbf{H}}(\rho)=\mathbf{L}$. For a Levi pair $(\mathbf{L},\rho)$ and $\kappa\in\RR$ we shall use the condition
\begin{equation}\label{g2:eigen}
 (\varphi+\varphi^{-1})(\rho)=\kappa\rho .
\end{equation}

Let a finite group $N$ act on a quasi-projective variety $\mathbf{X}$ over $\overline{\FF}_r$. Write $\mathrm{G}\Gamma_c(\mathbf{X},k)$ for Rickard's complex over $\FF_p$ with scalars extended to $k$. By \cite[Theorem~3.2]{Rickard94} and \cite[Section~2.C]{BDR17} it represents $\mathrm{R}\Gamma_c(\mathbf{X},k)$ in $\Db(kN)$ and is well defined up to homotopy equivalence. It is a bounded complex of $p$-permutation modules. Its terms are summands of finite direct sums of modules $k[N/N_x]$ for the stabilisers $N_x$ of points of $\mathbf{X}$.

For a quasi-projective variety $\mathbf{Z}$ over $\overline{\FF}_r$ let $\Omega_c(\mathbf{Z},-)$ be Rickard's functor from the category of constructible sheaves of $\FF_pN$-modules on $\mathbf{Z}$ to the homotopy category of bounded complexes of $\FF_pN$-modules, see \cite[Theorem~2.7(a)]{Rickard94}. Let $\pi\colon\mathbf{X}\to\mathbf{X}/N$ be the quotient map. By \cite[Definition~3.1]{Rickard94} Rickard's complex over $\FF_p$ is $\Omega_c(\mathbf{X}/N,\pi_*\FF_p)$. If $f$ is a finite morphism from $\mathbf{X}/N$ to a quasi-projective variety $\mathbf{Z}$, then $\Omega_c(\mathbf{Z},f_*\pi_*\FF_p)\iso\Omega_c(\mathbf{X}/N,\pi_*\FF_p)$. Since $f$ is finite, $f_*$ is exact, commutes with $\mathcal{H}om$ from a constant module and preserves cohomology with compact support. Each stalk of $f_*\pi_*\FF_p$ is a direct sum of stalks of $\pi_*\FF_p$. Thus in~\cite[Definition~2.3 and Proposition~2.5]{Rickard94} we can take for both sheaves the sum of representatives of the isomorphism classes of stalks of $\pi_*\FF_p$ and the same complex of projective modules. By \cite[Lemma~2.8]{Rickard94} restriction or induction of the sheaf gives the restriction or induction of its complex up to homotopy. In particular restriction to a subgroup $N_0$ gives the complex for the action of $N_0$ on $\mathbf{X}$, since $\pi$ factors through $\mathbf{X}/N_0$ by a finite morphism. For a $p$-subgroup $Q$ of $N$ let $\mathbf{X}^Q$ be the variety of fixed points of $Q$. By \cite[Theorem~4.2]{Rickard94} its inclusion induces a homotopy equivalence
\begin{equation}\label{g2:rickard}
\mathrm{G}\Gamma_c(\mathbf{X},k)(Q)\hs\mathrm{G}\Gamma_c(\mathbf{X}^Q,k)
\end{equation}
of complexes of $k\Norm_N(Q)$-modules.

Let $\sigma\colon N\to N'$ be an isomorphism of finite groups. For a complex $X$ of $kN$-modules let $\via{\sigma}{X}$ be its twist in Section~\ref{sec:results} by the isomorphism from $kN$ to $kN'$ given by $\sigma$. If $H$ and $L$ are subgroups of $N$ and $X$ is a complex of $(kH,kL)$-bimodules, then $\via{\sigma}{X}$ denotes the twist~\eqref{eq:twistdef} by the isomorphisms from $kH$ to $k\sigma(H)$ and from $kL$ to $k\sigma(L)$ given by $\sigma$. If $\sigma$ is conjugation by an element $g$, then we also write $\via{g}{X}$. If $g\in N$, then $\via{g}{X}\iso X$ for all complexes $X$ of $kN$-modules.

Let $\mathbf{H}$ be an $F$-stable connected reductive subgroup of $\mathbf{G}$, let $(\mathbf{L},\rho)$ be a Levi pair in $\mathbf{H}$, and let $\mathbf{U}=\mathbf{U}_{\mathbf{H}}(\rho)$. The group $H\times L$ acts on
\begin{equation*}
\mathbf{Y}_{\mathbf{H}}(\rho)=\{x\mathbf{U}:x\in\mathbf{H},\ x^{-1}F(x)\in\mathbf{U}F(\mathbf{U})\}\qquad\text{by}\qquad(h,l)\cdot x\mathbf{U}=hxl^{-1}\mathbf{U} .
\end{equation*}
Let $\mathcal{C}_{\mathbf{H}}(\rho)=\mathrm{G}\Gamma_c(\mathbf{Y}_{\mathbf{H}}(\rho),k)$, regarded as a complex of $(kH,kL)$-bimodules. The stabiliser of $x\mathbf{U}$ in $H\times1$ is contained in ${}^x\mathbf{U}$. Hence it is an $r$-group. The group $1\times L$ acts with trivial stabilisers, since $\mathbf{L}\cap\mathbf{U}=1$. Therefore the terms of $\mathcal{C}_{\mathbf{H}}(\rho)$ are projective as left $kH$-modules and as right $kL$-modules, and the functors
\begin{equation*}
R_{\mathbf{L},\rho}^{\mathbf{H}}=\mathcal{C}_{\mathbf{H}}(\rho)\otimes_{kL}-\qquad\text{and}\qquad{}^*\!R_{\mathbf{L},\rho}^{\mathbf{H}}=\mathcal{C}_{\mathbf{H}}(\rho)\dual\otimes_{kH}-
\end{equation*}
between $\Db(kL)$ and $\Db(kH)$ preserve perfect complexes. Each of them is left adjoint and right adjoint to the other one, because $kH$ and $kL$ are symmetric algebras.

\begin{lemma}\label{g2:trans}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $\mathbf{H}$ be an $F$-stable connected reductive subgroup of $\mathbf{G}$, let $(\mathbf{L},\rho)$ be a Levi pair in $\mathbf{H}$, and let $(\mathbf{D},\rho')$ be a Levi pair in $\mathbf{L}$. We use the induction functors of Section~\textup{\ref{g2:levi}}. Then there is a number $\eta_0>0$ such that the following hold for all $\eta\in\RR$ with $0<\eta<\eta_0$ and for $\rho''=\rho+\eta\rho'$.
\begin{enumerate}
\item The pair $(\mathbf{D},\rho'')$ is a Levi pair in $\mathbf{L}$ and in $\mathbf{H}$. If $\kappa\in\RR$ and both $(\mathbf{L},\rho)$ and $(\mathbf{D},\rho')$ satisfy~\eqref{g2:eigen} for $\kappa$, then so does $(\mathbf{D},\rho'')$.
\item We have $R_{\mathbf{D},\rho''}^{\mathbf{L}}=R_{\mathbf{D},\rho'}^{\mathbf{L}}$ and $R_{\mathbf{L},\rho}^{\mathbf{H}}\circ R_{\mathbf{D},\rho'}^{\mathbf{L}}\iso R_{\mathbf{D},\rho''}^{\mathbf{H}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathbf{T}$ be a maximal torus of $\mathbf{D}$. All roots in this proof are roots with respect to $\mathbf{T}$. As $\Zent^\circ(\mathbf{L})\le\Zent^\circ(\mathbf{D})$, the vector $\rho''$ lies in $Y(\Zent^\circ(\mathbf{D}))_{\RR}$. If $(\mathbf{L},\rho)$ and $(\mathbf{D},\rho')$ satisfy~\eqref{g2:eigen} for $\kappa$, then $(\varphi+\varphi^{-1})(\rho'')=\kappa\rho''$. We choose $\eta_0>0$ such that every root of $\mathbf{H}$ that does not vanish on $\rho$ has the same sign on $\rho$ and on $\rho''$ for all $\eta$ with $0<\eta<\eta_0$. A root of $\mathbf{L}$ vanishes on $\rho$. Hence it has the same sign on $\rho'$ and on $\rho''$. It follows that $\Cent_{\mathbf{L}}(\rho'')=\Cent_{\mathbf{H}}(\rho'')=\mathbf{D}$, that $\mathbf{U}_{\mathbf{L}}(\rho'')=\mathbf{U}_{\mathbf{L}}(\rho')$, and that $\mathbf{U}_{\mathbf{H}}(\rho'')=\mathbf{U}_{\mathbf{H}}(\rho)\mathbf{U}_{\mathbf{L}}(\rho')$. This proves (i) and the first assertion of (ii). Digne and Michel~\cite[proof of Proposition~9.1.8]{DM20} show that the map $(x\mathbf{U}_{\mathbf{H}}(\rho),l\mathbf{U}_{\mathbf{L}}(\rho'))\mapsto xl\mathbf{U}_{\mathbf{H}}(\rho'')$ induces an isomorphism from the quotient of $\mathbf{Y}_{\mathbf{H}}(\rho)\times\mathbf{Y}_{\mathbf{L}}(\rho')$ by the diagonal action of $L$ onto $\mathbf{Y}_{\mathbf{H}}(\rho'')$. As $L$ acts with trivial stabilisers on $\mathbf{Y}_{\mathbf{H}}(\rho)$, the second assertion of (ii) follows from \cite[(3.4)]{BR03}.
\end{proof}

\begin{lemma}\label{g2:fixed}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $\mathbf{H}$ be an $F$-stable connected reductive subgroup of $\mathbf{G}$, and let $(\mathbf{L},\rho)$ be a Levi pair in $\mathbf{H}$. We use the variety $\mathbf{Y}_{\mathbf{H}}(\rho)$ and the complex $\mathcal{C}_{\mathbf{H}}(\rho)$ of Section~\textup{\ref{g2:levi}}. Then the following hold.
\begin{enumerate}
\item If a $p$-subgroup of $H\times L$ has a fixed point on $\mathbf{Y}_{\mathbf{H}}(\rho)$, then it is equal to $\{({}^hu,u):u\in Q\}$ for some $h\in H$ and some subgroup $Q$ of $L$.
\item Let $Q$ be a $p$-subgroup of $L$, let $\mathbf{H}'=\Cent^\circ_{\mathbf{H}}(Q)$, and let $\mathbf{L}'=\mathbf{L}\cap\mathbf{H}'$. Then $(\mathbf{L}',\rho)$ is a Levi pair in $\mathbf{H}'$. If $\kappa\in\RR$ and $(\mathbf{L},\rho)$ satisfies~\eqref{g2:eigen} for $\kappa$, then so does $(\mathbf{L}',\rho)$. The map $x\mathbf{U}_{\mathbf{H}'}(\rho)\mapsto x\mathbf{U}_{\mathbf{H}}(\rho)$ is an isomorphism from $\mathbf{Y}_{\mathbf{H}'}(\rho)$ onto a subvariety $\mathbf{Y}'$ of $\mathbf{Y}_{\mathbf{H}}(\rho)$. The set of fixed points of $\DD Q$ on $\mathbf{Y}_{\mathbf{H}}(\rho)$ is the disjoint union of the varieties $h\mathbf{Y}'$, where $h$ runs through representatives of the cosets of $H'$ in $\Cent_H(Q)$. Moreover, $\mathcal{C}_{\mathbf{H}}(\rho)(\DD Q)\hs k\Cent_H(Q)\otimes_{kH'}\mathcal{C}_{\mathbf{H}'}(\rho)$ as complexes of $k[\Cent_H(Q)\times L']$-modules.
\end{enumerate}
\end{lemma}

\begin{proof}
Assertion (i) holds by \cite[Lemma~3.7]{BDR17}. By \cite[Proposition~3.4(a) and~(b)]{BDR17} the group $\mathbf{H}'$ is reductive and $\Cent_{\mathbf{U}}(Q)$ is connected for $\mathbf{U}=\mathbf{U}_{\mathbf{H}}(\rho)$. As $Q\le L$, the groups $\mathbf{H}'$ and $\mathbf{L}'$ are $F$-stable, and the torus $\Zent^\circ(\mathbf{L})$ is contained in $\mathbf{H}'$ and hence in $\Zent^\circ(\mathbf{L}')$. The connected group $\Cent_{\mathbf{U}}(Q)$ is contained in $\mathbf{H}'$. Hence by~\eqref{g2:intersect} we have $\Cent_{\mathbf{H}'}(\rho)=\mathbf{L}'$ and $\Cent_{\mathbf{U}}(Q)=\mathbf{U}\cap\mathbf{H}'=\mathbf{U}_{\mathbf{H}'}(\rho)$. Therefore $(\mathbf{L}',\rho)$ is a Levi pair in $\mathbf{H}'$, and~\eqref{g2:eigen} for $\mathbf{L}$ implies~\eqref{g2:eigen} for $\mathbf{L}'$. The assertions on $\mathbf{Y}'$ hold by \cite[Proposition~3.4(e) and~(3.1)]{BDR17}. By the disjoint union in (ii) the quotient of the variety of fixed points of $\DD Q$ by $\Cent_H(Q)\times L'$ is $\mathbf{Y}'/(H'\times L')$. The direct image of $\FF_p$ under this quotient map is obtained from the direct image of $\FF_p$ under the quotient map of $\mathbf{Y}'$ by applying $\FF_p\Cent_H(Q)\otimes_{\FF_pH'}-$. Therefore the last assertion follows from~\eqref{g2:rickard}, restricted to $\Cent_H(Q)\times L'$, and from the compatibility of $\Omega_c$ with induction, see \cite[Lemma~2.8]{Rickard94}.
\end{proof}

\begin{lemma}\label{g2:finite}
Let $p$ and $r$ be different primes, let $k$ be an algebraic closure of $\FF_p$, and let $\overline{\FF}_r$ be an algebraic closure of $\FF_r$. Let $N$ be a finite group that acts on quasi-projective varieties $\mathbf{X}$ and $\mathbf{X}'$ over $\overline{\FF}_r$, and let $f\colon\mathbf{X}\to\mathbf{X}'$ be a finite bijective morphism that commutes with the actions of $N$. We write $\mathrm{G}\Gamma_c(-,k)$ for Rickard's complex with scalars extended from $\FF_p$ to $k$. Then $\mathrm{G}\Gamma_c(\mathbf{X},k)\hs\mathrm{G}\Gamma_c(\mathbf{X}',k)$ as complexes of $kN$-modules.
\end{lemma}

\begin{proof}
The map $\FF_p\to f_*\FF_p$ is an isomorphism on every stalk. Hence the morphisms $\mathbf{X}\to\mathbf{X}'/N$ and $\mathbf{X}'\to\mathbf{X}'/N$ give isomorphic direct images of $\FF_p$ on $\mathbf{X}'/N$. The first morphism is the composite of the quotient map $\mathbf{X}\to\mathbf{X}/N$ and the finite morphism $\mathbf{X}/N\to\mathbf{X}'/N$. Therefore the assertion follows from the property of finite morphisms proved before~\eqref{g2:rickard}.
\end{proof}

Let $\mathbf{H}$ be an $F$-stable connected reductive subgroup of $\mathbf{G}$, and let $(\mathbf{L},\rho)$ be a Levi pair in $\mathbf{H}$. By \cite[Corollary~4.2.15(iii)]{DM20} there is an $F$-stable maximal torus $\mathbf{T}$ of $\mathbf{L}$ that is contained in an $F$-stable Borel subgroup $\mathbf{B}_{\mathbf{L}}$ of $\mathbf{L}$, and we choose such groups. Let $\mathbf{U}_{\mathbf{L}}$ be the unipotent radical of $\mathbf{B}_{\mathbf{L}}$, and let $W_{\mathbf{L}}=\Norm_{\mathbf{L}}(\mathbf{T})/\mathbf{T}$. For $x\in W_{\mathbf{L}}$ with a representative $\dot{x}$ in $\Norm_{\mathbf{L}}(\mathbf{T})$ let
\begin{equation*}
V_x=\mathrm{R}\Gamma_c(\{l\mathbf{U}_{\mathbf{L}}:l\in\mathbf{L},\ l^{-1}F(l)\in\mathbf{U}_{\mathbf{L}}\dot{x}\mathbf{U}_{\mathbf{L}}\},k)\in\Db(kL).
\end{equation*}
The complex $V_x$ is perfect, since the stabiliser in $L$ of each point of the variety is an $r$-group. By \cite[Proposition~4.1.11(i) and Lemma~4.2.8]{DM20} the map $s\mapsto\dot{x}F(s)\dot{x}^{-1}$ is a Steinberg endomorphism of $\mathbf{T}$. For each $t\in\mathbf{T}$ there is, by the Lang--Steinberg theorem~\cite[Theorem~4.2.9]{DM20}, an element $s\in\mathbf{T}$ with $s^{-1}\dot{x}F(s)\dot{x}^{-1}=t$. Right multiplication by $s$ gives an isomorphism from the variety for $\dot{x}$ to that for $t\dot{x}$. Thus $V_x$ is independent of the choice of $\dot{x}$ up to isomorphism. By \cite[Section~2.3 and Th\'eor\`eme~A]{BR03} the complexes $V_x$ generate the category of perfect complexes of $kL$-modules as a triangulated category closed under direct summands. Indeed, for each rational series the complexes in the third family of Th\'eor\`eme~A are direct summands of the $V_x$ given by idempotents of $kT_x$, where $T_x=\{t\in\mathbf{T}:\dot{x}F(t)\dot{x}^{-1}=t\}$ acts by right multiplication. Consequently,
\begin{equation}\label{g2:generate}
\begin{gathered}
\text{if $X$ is a perfect complex of $kL$-modules with $\RHom_{kL}(X,V_x)=0$}\\
\text{for all $x\in W_{\mathbf{L}}$, then $X=0$ in $\Db(kL)$.}
\end{gathered}
\end{equation}

\subsection{The filtration}\label{g1:result}

Let $(\mathbf{L},\rho)$ be a Levi pair in $\mathbf{G}$. We choose $\mathbf{T}$, $\mathbf{B}_{\mathbf{L}}$, $\mathbf{U}_{\mathbf{L}}$ and $W_{\mathbf{L}}$ as in Section~\ref{g2:levi} for $\mathbf{H}=\mathbf{G}$, and we write $\mathbf{V}=\mathbf{U}_{\mathbf{G}}(\rho)$ and $W=\Norm_{\mathbf{G}}(\mathbf{T})/\mathbf{T}$. For $w\in W$ let $\dot{w}$ be a representative in $\Norm_{\mathbf{G}}(\mathbf{T})$, and let $T_w$ be the group of all $t\in\mathbf{T}$ with $\dot{w}F(t)\dot{w}^{-1}=t$. Let $x\in W_{\mathbf{L}}$. The group $T_x$ acts by right multiplication on the variety in the definition of $V_x$. This action has trivial stabilisers and commutes with the action of $L$. Hence $V_x$ is represented by a bounded complex of $(kL,kT_x)$-bimodules that are projective as right $kT_x$-modules. For $M\in\Db(kT_x)$ let $V_x(M)=V_x\otimes_{kT_x}M\in\Db(kL)$. In particular, $V_x(kT_x)=V_x$.

\begin{theorem}\label{g1:main}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $\kappa\in\RR$, let $(\mathbf{L},\rho)$ be a Levi pair in $\mathbf{G}$ that satisfies~\eqref{g2:eigen} for $\kappa$, and let $R=R_{\mathbf{L},\rho}^{\mathbf{G}}$ and ${}^*\!R={}^*\!R_{\mathbf{L},\rho}^{\mathbf{G}}$ be the functors of Section~\textup{\ref{g2:levi}}. Let $\mathbf{T}$ be an $F$-stable maximal torus of $\mathbf{L}$ that is contained in an $F$-stable Borel subgroup $\mathbf{B}_{\mathbf{L}}$ of $\mathbf{L}$, and let $W_{\mathbf{L}}\le W$ be the Weyl groups of $\mathbf{L}$ and $\mathbf{G}$ with respect to $\mathbf{T}$. We write $F$ also for the induced automorphism of $W$. For $w\in W$ we write ${}^w\mathbf{B}_{\mathbf{L}}$ for the conjugate of $\mathbf{B}_{\mathbf{L}}$ by any representative of $w$ in $\Norm_{\mathbf{G}}(\mathbf{T})$. For $w\in W_{\mathbf{L}}$ let $V_w$ be the complex of $kL$-modules in Section~\textup{\ref{g2:levi}} for $\mathbf{T}$ and $\mathbf{B}_{\mathbf{L}}$. Then for each $x\in W_{\mathbf{L}}$ the complex ${}^*\!RRV_x$ has a filtration in $\Db(kL)$ whose quotients $Q_{\mathfrak{d}}$ are indexed by the double cosets $\mathfrak{d}\in W_{\mathbf{L}}\backslash W/W_{\mathbf{L}}$ with $F(\mathfrak{d})=\mathfrak{d}$. The order of these double cosets is independent of $x$, and the quotients have the following properties.
\begin{enumerate}
\item Suppose that $\mathfrak{d}\subseteq\Norm_W(W_{\mathbf{L}})$. Then there is a unique $w\in\mathfrak{d}$ with ${}^w\mathbf{B}_{\mathbf{L}}=\mathbf{B}_{\mathbf{L}}$. It satisfies $F(w)=w$, and $Q_{\mathfrak{d}}\iso V_{wxw^{-1}}$.
\item Suppose that $\mathfrak{d}\not\subseteq\Norm_W(W_{\mathbf{L}})$. Then $Q_{\mathfrak{d}}$ belongs to the triangulated subcategory of $\Db(kL)$ generated by the complexes $R_{\mathbf{D},\rho'}^{\mathbf{L}}(N)$, where $(\mathbf{D},\rho')$ is a Levi pair in $\mathbf{L}$ that satisfies~\eqref{g2:eigen} for $\kappa$ and for which $\mathbf{D}=\mathbf{L}\cap{}^g\mathbf{L}\ne\mathbf{L}$ for some $g\in G$, and $N\in\Db(kD)$.
\end{enumerate}
\end{theorem}

In the proof we regard complexes of $kG$-modules and of $kL$-modules as complexes of sheaves on the quotient stacks in~\eqref{g1:lang}. The orbits of $\mathbf{G}$ on a product of two flag varieties give the filtration of ${}^*\!RRV_x$. For a similar filtration by relative position see~\cite[Lemmas~2.3.1, 2.4.1 and the proof of Lemma~2.4.2]{Eteve26}. The order relations in Step~1 of the proof of Theorem~\ref{g1:main} correspond to~\cite[Lemma~3.3.7]{Eteve26}, the inequalities in Step~2 to~\cite[Lemmas~3.1.11 and~3.2.5]{Eteve26} and the shift in Step~4 to~\cite[Lemma~3.3.8]{Eteve26}. For a Frobenius endomorphism $F$ and the parabolic Deligne--Lusztig varieties $\mathbf{Y}(\dot{c},\mathbf{P})$ of~\cite[Section~3.5]{Eteve26}, Eteve~\cite[Theorem~3.5.2]{Eteve26} proved that the endomorphism complex of $\mathrm{R}\Gamma_c(\mathbf{Y}(\dot{c},\mathbf{P}),k)$ over $kG$ has cohomology only in degree $0$.

\subsection{Sheaves on quotient stacks}

We use the unbounded derived categories of \'etale sheaves of $k$-modules on quotient stacks in \cite[Section~0.1]{LZ24}. For a linear algebraic group $\mathbf{H}$ acting on a variety $\mathbf{X}$, let $\Db(\mathbf{X}/\mathbf{H})$ denote the full subcategory of complexes on $[\mathbf{X}/\mathbf{H}]$ whose cohomology sheaves are constructible and vanish outside a finite set of degrees. For a finite group $A$ descent gives an equivalence from $\Db(\mathrm{pt}/A)$ to $\Db(kA)$. The complexes $\RHom$ need not be bounded.

All stacks in this section are of finite type over $\overline{\FF}_r$, and the morphisms between them are of finite presentation. Let $f$ be such a morphism. We use base change, the projection formula and smooth base change from~\cite[Corollaries~0.1.2, 0.1.3 and~0.1.5]{LZ24}. We omit Tate twists. If $f$ is smooth of relative dimension $n$, then by~\cite[Theorem~0.1.4]{LZ24} we have $f^!=f^*[2n]$. By \cite[Lemma~6.3.1 and Proposition~6.4.6]{LZ24} the functor $f^!$ has bounded cohomological amplitude and preserves constructibility. For representable $f$ both assertions hold for $f_*$. Under this hypothesis $f_!$ also preserves constructibility by \cite[Proposition~6.4.4(2)]{LZ24}. If $f$ is representable and $M$ is a sheaf in degree $0$, then the cohomology of $f_!M$ vanishes in sufficiently high degrees by \cite[Lemma~6.2.15]{LZ24} and in negative degrees by base change to geometric fibres. Indeed each fibre has a finite stratification whose strata are affine schemes. We use the following facts.
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item\label{g1:S1} Let a linear algebraic group $\mathbf{H}$ act on a variety $\mathbf{X}$, and let $\mathbf{H}_1$ and $\mathbf{H}_2$ be closed subgroups of $\mathbf{H}$ such that the multiplication map $\mathbf{H}_1\times\mathbf{H}_2\to\mathbf{H}$ is smooth and surjective. Then $[\mathbf{X}/(\mathbf{H}_1\cap\mathbf{H}_2)]$ is the fibre product of $[\mathbf{X}/\mathbf{H}_1]$ and $[\mathbf{X}/\mathbf{H}_2]$ over $[\mathbf{X}/\mathbf{H}]$. Indeed the fibre product is the quotient stack of $\mathbf{X}\times\mathbf{H}$ for the action $(h_1,h_2)\cdot(x,h)=(h_1x,h_2hh_1^{-1})$ of $\mathbf{H}_1\times\mathbf{H}_2$. The orbit map of $1\in\mathbf{H}$ is smooth and surjective, and the stabiliser of $1$ is $\{(h,h):h\in\mathbf{H}_1\cap\mathbf{H}_2\}$.
\item\label{g1:S2} Let a linear algebraic group $\mathbf{H}$ act on a variety $\mathbf{X}$, and let $\mathbf{H}_1$ be a closed subgroup of $\mathbf{H}$ such that $\mathbf{H}/\mathbf{H}_1$ is isomorphic to the affine space of dimension $n$. Then the morphism $f\colon[\mathbf{X}/\mathbf{H}_1]\to[\mathbf{X}/\mathbf{H}]$ is smooth, and the unit $\id\to f_*f^*$ and the trace $f_!f^*[2n]\to\id$ are isomorphisms. Indeed after base change along $\mathbf{X}\to[\mathbf{X}/\mathbf{H}]$ the morphism $f$ becomes the projection $\mathbf{X}\times\mathbf{H}/\mathbf{H}_1\to\mathbf{X}$. The assertion on the trace follows from the projection formula and the cohomology with compact support of affine space. The assertion on the unit follows by taking right adjoints.
\item\label{g1:S3} Let $\mathbf{N}\rtimes A$ be the semidirect product of a connected unipotent group $\mathbf{N}$ and a finite group $A$. Then the inverse image under $[\mathrm{pt}/(\mathbf{N}\rtimes A)]\to[\mathrm{pt}/A]$ is an equivalence from $\Db(kA)$ to $\Db(\mathrm{pt}/(\mathbf{N}\rtimes A))$. To see this, consider the morphisms $[\mathrm{pt}/A]\to[\mathrm{pt}/(\mathbf{N}\rtimes A)]\to[\mathrm{pt}/A]$, whose composite is the identity. The variety $(\mathbf{N}\rtimes A)/A$ is isomorphic to $\mathbf{N}$ and therefore to an affine space. By~\ref{g1:S2} the inverse image under the first morphism is fully faithful, and it is essentially surjective, because the composite is the identity. Hence it is an equivalence, and the inverse image under the second morphism is its inverse.
\item\label{g1:S4} Let a finite group $A$ act from the right on a quasi-projective variety $\mathbf{X}$ with trivial stabilisers. Let $\nu\colon\mathbf{X}\to\mathbf{X}/A$ be the quotient map and let $M\in\Db(kA)$. Then $\nu_!k\otimes_{kA}M$ is the inverse image of $M$ under the morphism $\mathbf{X}/A\to[\mathrm{pt}/A]$ given by the $A$-torsor $\nu$. By \cite[Lemme~3.2]{BR03} we have $\mathrm{R}\Gamma_c(\mathbf{X},k)\otimes_{kA}M\iso\mathrm{R}\Gamma_c(\mathbf{X}/A,\nu_!k\otimes_{kA}M)$. The isomorphism is equivariant for a commuting action of a finite group. We compute the derived tensor product on the left using $\mathrm{G}\Gamma_c(\mathbf{X},k)$, whose terms are projective over $kA$ since the stabilisers are trivial.
\end{enumerate}

The map $g\mapsto g^{-1}F(g)$ from $\mathbf{G}$ to $\mathbf{G}$ is \'etale, since some power of $F$ is a Frobenius endomorphism and the differential of $F$ at $1$ is therefore nilpotent. It is surjective by the Lang--Steinberg theorem \cite[Theorem~4.2.9]{DM20}. Its fibres are the cosets $Gg$. For a variety $\mathbf{X}$ on which $G$ acts let $G\backslash\mathbf{X}$ be the quotient stack. For every closed subgroup $\mathbf{H}$ of $\mathbf{G}$ we obtain
\begin{equation}\label{g1:lang}
G\backslash\mathbf{G}/\mathbf{H}=[\mathbf{G}/\mathbf{H}],\qquad g\mathbf{H}\mapsto g^{-1}F(g),
\end{equation}
where $b\in\mathbf{H}$ acts on $\mathbf{G}$ by $h\mapsto bhF(b)^{-1}$. The same holds for $F$-stable connected subgroups in place of $\mathbf{G}$. In particular, $\Db(\mathbf{G}/\mathbf{G})=\Db(kG)$ and $\Db(\mathbf{L}/\mathbf{L})=\Db(kL)$ for these actions, where $\mathbf{L}$ is the Levi subgroup of Section~\ref{g1:result}.

\subsection{Pairs of chambers}\label{g1:chambers}

In this subsection and in Section~\ref{g1:change} let $\mathbf{T}$ be an $F$-stable maximal torus of $\mathbf{G}$, and let $W$, $\dot{w}$ and $T_w$ for $w\in W$ be as in Section~\ref{g1:result}. We have $F=q\varphi$ on $Y(\mathbf{T})_{\RR}$ and $F(w)=\varphi w\varphi^{-1}$ for $w\in W$. As $\varphi$ has finite order, $W$ and $\varphi$ generate a finite group of automorphisms of $Y(\mathbf{T})_{\RR}$, and we fix a scalar product $(\ ,\ )$ on $Y(\mathbf{T})_{\RR}$ that is invariant under this group. For a root $\alpha$ let $\ker\alpha$ be the hyperplane of all $\mu\in Y(\mathbf{T})_{\RR}$ with $\langle\alpha,\mu\rangle=0$. In this section a \emph{wall} is a hyperplane $\ker\alpha$ for a root $\alpha$. The \emph{chambers} are the connected components of the complement in $Y(\mathbf{T})_{\RR}$ of the union of the walls. For a chamber $C$ let $\mathbf{U}_C$ be the subgroup generated by the groups $\mathbf{U}_\alpha$ for the roots $\alpha$ that are positive on $C$, and let $\mathbf{B}_C=\mathbf{T}\mathbf{U}_C$. Let $-C=\{-\lambda:\lambda\in C\}$ be the chamber opposite to $C$. By~\eqref{g2:sigma} the map $\varphi$ permutes the walls and the chambers, and $F(\mathbf{U}_C)=\mathbf{U}_{\varphi C}$. Let $d(C,C')$ be the number of walls that separate the chambers $C$ and $C'$. Let $C$, $C'$ and $C''$ be chambers. Counting the contribution of each wall to $d(C,C')+d(C',C'')-d(C,C'')$, we obtain twice the number of walls separating $C'$ from both $C$ and $C''$. We say that $C'$ lies between $C$ and $C''$ if no wall separates $C'$ from both $C$ and $C''$. This is equivalent to $d(C,C'')=d(C,C')+d(C',C'')$.

Let $\mathfrak{s}=(C,C')$ be a pair of chambers. Let $\mathbf{J}_{\mathfrak{s}}$ be the semidirect product $\mathbf{T}\ltimes(\mathbf{U}_C\times\mathbf{U}_{C'})$ in which $t\in\mathbf{T}$ acts on $\mathbf{U}_C$ by conjugation by $t$ and on $\mathbf{U}_{C'}$ by conjugation by $F(t)$. It acts on $\mathbf{G}$ by
\begin{equation*}
(t,u,u')\cdot h=tuhu'^{-1}F(t)^{-1}\qquad(t\in\mathbf{T},\ u\in\mathbf{U}_C,\ u'\in\mathbf{U}_{C'}).
\end{equation*}
By the Bruhat decomposition the sets $\mathbf{G}_y(\mathfrak{s})=\mathbf{G}_y(C,C')=\mathbf{U}_C\mathbf{T}\dot{y}\mathbf{U}_{C'}$ with $y\in W$ form a partition of $\mathbf{G}$ into finitely many locally closed subsets that are stable under $\mathbf{J}_{\mathfrak{s}}$. We call $\mathbf{G}_y(\mathfrak{s})$ the \emph{stratum} for $\mathfrak{s}$ indexed by $y$. Let $y\in W$. By \cite[Proposition~4.1.11(i) and Lemma~4.2.8]{DM20} the map $t\mapsto\dot{y}F(t)\dot{y}^{-1}$ is a Steinberg endomorphism of $\mathbf{T}$, and therefore its differential at $1$ is nilpotent. Hence the homomorphism
\begin{equation*}
\mathcal{L}_y\colon\mathbf{T}\to\mathbf{T},\qquad\mathcal{L}_y(t)=t\dot{y}F(t)^{-1}\dot{y}^{-1},
\end{equation*}
is \'etale and surjective. Its kernel is the finite group $T_y$. For $h=us\dot{y}u'$ with $u\in\mathbf{U}_C$, $s\in\mathbf{T}$ and $u'\in\mathbf{U}_{C'}$ the element $s$ is determined by $h$, and the action of $(t,u_1,u_1')\in\mathbf{J}_{\mathfrak{s}}$ multiplies it by $\mathcal{L}_y(t)$. Hence $h\mapsto s$ defines a morphism
\begin{equation}\label{g1:torsor}
[\mathbf{G}_y(\mathfrak{s})/\mathbf{J}_{\mathfrak{s}}]\to[\mathbf{T}/\mathbf{T}]=[\mathrm{pt}/T_y],
\end{equation}
where $t\in\mathbf{T}$ acts on $\mathbf{T}$ by multiplication by $\mathcal{L}_y(t)$ and the equality is given by the $T_y$-torsor $\mathcal{L}_y$. The group $\mathbf{J}_{\mathfrak{s}}$ acts transitively on $\mathbf{G}_y(\mathfrak{s})$. The orbit map of $\dot{y}$ is smooth, because $\mathcal{L}_y$ is \'etale, and the stabiliser of $\dot{y}$ is the semidirect product of $T_y$ and the connected unipotent group of all $(1,u,u')$ with $u\dot{y}=\dot{y}u'$. By~\ref{g1:S3} the inverse image under~\eqref{g1:torsor} is an equivalence from $\Db(kT_y)$ to $\Db(\mathbf{G}_y(\mathfrak{s})/\mathbf{J}_{\mathfrak{s}})$. For $M\in\Db(kT_y)$ let $\mathcal{S}_y^{\mathfrak{s}}(M)\in\Db(\mathbf{G}/\mathbf{J}_{\mathfrak{s}})$ be the extension by zero of the inverse image of $M[d(C,yC')]$ under~\eqref{g1:torsor}. Up to isomorphism it does not depend on the choice of $\dot{y}$, since $\mathcal{L}_y$ is surjective. The triangles for the inclusions of open and closed subsets show that the objects $\mathcal{S}_y^{\mathfrak{s}}(M)$ with $y\in W$ and $M\in\Db(kT_y)$ generate the triangulated category $\Db(\mathbf{G}/\mathbf{J}_{\mathfrak{s}})$.

Let $\le_{\mathfrak{s}}$ be the partial order on $W$ generated by the relations $y<_{\mathfrak{s}}s_\alpha y$ for the elements $y\in W$ and the roots $\alpha$ such that $\ker\alpha$ does not separate $C$ and $yC'$, where $s_\alpha\in W$ is the reflection for $\alpha$. We choose a chamber $C_1$ and elements $v,v'\in W$ with $C=vC_1$ and $C'=v'C_1$. Then $\mathbf{G}_y(\mathfrak{s})=\dot{v}(\mathbf{U}_{C_1}\dot{v}^{-1}\dot{y}\dot{v}'\mathbf{T}\mathbf{U}_{C_1})\dot{v}'^{-1}$, and $y\le_{\mathfrak{s}}y'$ holds if and only if $v^{-1}yv'\le v^{-1}y'v'$ in the Bruhat order for $C_1$. Hence the closure of $\mathbf{G}_y(\mathfrak{s})$ is the union of the sets $\mathbf{G}_{y'}(\mathfrak{s})$ with $y'\le_{\mathfrak{s}}y$.

The inversion $h\mapsto h^{-1}$ maps $\mathbf{G}_y(C,C')$ onto $\mathbf{G}_{y^{-1}}(C',C)$. It replaces the action of $t\in\mathbf{T}$ by $h\mapsto F(t)ht^{-1}$ and $\mathcal{L}_y$ by the homomorphism $t\mapsto\dot{y}^{-1}t^{-1}\dot{y}F(t)$, which is also \'etale and surjective with kernel $T_y$. In Section~\ref{g1:change} we use only the following facts on the action of $\mathbf{T}$. An element $t\in\mathbf{T}$ acts on $\mathbf{G}$ by multiplications with elements of $\mathbf{T}$ from the left and from the right, it multiplies the element $s$ in~\eqref{g1:torsor} by $\mathcal{L}_y(t)$, and $\mathcal{L}_y$ is \'etale and surjective with kernel $T_y$. We have $d(C',y^{-1}C)=d(C,yC')$. For a root $\alpha$ we have $(s_\alpha y)^{-1}=s_\beta y^{-1}$ with $\beta=y^{-1}\alpha$, and $\ker\alpha$ separates $C$ and $yC'$ if and only if $\ker\beta$ separates $C'$ and $y^{-1}C$. Hence $y\le_{(C,C')}y'$ holds if and only if $y^{-1}\le_{(C',C)}y'^{-1}$. Therefore an assertion of Section~\ref{g1:change} on two pairs of chambers that agree in one component has to be proved only for pairs that agree in the second component.

\begin{lemma}\label{g1:order}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $\mathbf{T}$, $W$, the scalar product and the order $\le_{\mathfrak{s}}$ be as in Section~\textup{\ref{g1:chambers}}. Let $\mathfrak{s}=(C,C')$ be a pair of chambers, let $\lambda$ and $\lambda'$ be elements of the closures of $C$ and $C'$, let $W_\lambda$ and $W_{\lambda'}$ be their stabilisers in $W$, and let $y,y'\in W$ with $y\le_{\mathfrak{s}}y'$. Then $(\lambda,y\lambda')\ge(\lambda,y'\lambda')$. If equality holds, then $y'\in W_\lambda yW_{\lambda'}$.
\end{lemma}

\begin{proof}
At each step $a\mapsto s_\alpha a$ of a chain from $y$ to $y'$ defining $y\le_{\mathfrak{s}}y'$ we choose $\alpha$ positive on $C$ and on $aC'$. Let $\alpha^*$ be the vector with $(\alpha^*,\mu)=\langle\alpha,\mu\rangle$ for all $\mu\in Y(\mathbf{T})_{\RR}$. Then
\begin{equation*}
(\lambda,a\lambda')-(\lambda,s_\alpha a\lambda')=2\langle\alpha,a\lambda'\rangle\langle\alpha,\lambda\rangle/(\alpha^*,\alpha^*)\ge0.
\end{equation*}
Summing gives the inequality. Equality implies that each difference is $0$ and hence at each step $s_\alpha$ fixes $\lambda$ or $a\lambda'$. Thus $s_\alpha a\in W_\lambda aW_{\lambda'}$ at every step, as required.
\end{proof}

For a pair $\mathfrak{s}$ of chambers and $y\in W$ let $j_y^{\mathfrak{s}}$ denote the inclusion of $[\mathbf{G}_y(\mathfrak{s})/\mathbf{J}_{\mathfrak{s}}]$ in $[\mathbf{G}/\mathbf{J}_{\mathfrak{s}}]$.

\subsection{Change of chambers}\label{g1:change}

For pairs $\mathfrak{s}_1=(C_1,C_1')$ and $\mathfrak{s}_2=(C_2,C_2')$ of chambers let $d(\mathfrak{s}_1,\mathfrak{s}_2)=d(C_1,C_2)+d(C_1',C_2')$, and let $\mathbf{J}_{12}$ be the group $\mathbf{T}\ltimes((\mathbf{U}_{C_1}\cap\mathbf{U}_{C_2})\times(\mathbf{U}_{C_1'}\cap\mathbf{U}_{C_2'}))$, which is contained in $\mathbf{J}_{\mathfrak{s}_1}$ and in $\mathbf{J}_{\mathfrak{s}_2}$. For $j=1,2$ let $a_j\colon[\mathbf{G}/\mathbf{J}_{12}]\to[\mathbf{G}/\mathbf{J}_{\mathfrak{s}_j}]$ be the morphism induced by the identity of $\mathbf{G}$. By~\ref{g1:S2} it is smooth of relative dimension $d(\mathfrak{s}_1,\mathfrak{s}_2)$, because $\mathbf{J}_{\mathfrak{s}_j}/\mathbf{J}_{12}$ is isomorphic to the affine space of this dimension. We define functors from $\Db(\mathbf{G}/\mathbf{J}_{\mathfrak{s}_1})$ to $\Db(\mathbf{G}/\mathbf{J}_{\mathfrak{s}_2})$ by
\begin{equation*}
\mathcal{T}^!_{\mathfrak{s}_2,\mathfrak{s}_1}=a_{2!}a_1^*[d(\mathfrak{s}_1,\mathfrak{s}_2)],\qquad\mathcal{T}^*_{\mathfrak{s}_2,\mathfrak{s}_1}=a_{2*}a_1^*[d(\mathfrak{s}_1,\mathfrak{s}_2)].
\end{equation*}
Since $a_1^!=a_1^*[2d(\mathfrak{s}_1,\mathfrak{s}_2)]$, the functor $\mathcal{T}^*_{\mathfrak{s}_2,\mathfrak{s}_1}$ is right adjoint to $\mathcal{T}^!_{\mathfrak{s}_1,\mathfrak{s}_2}$.

\begin{lemma}\label{g1:above}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $\mathbf{T}$, $W$, $T_w$ for $w\in W$, $\le_{\mathfrak{s}}$, $\mathcal{S}_y^{\mathfrak{s}}$ and $j_z^{\mathfrak{s}}$ be as in Section~\textup{\ref{g1:chambers}}, and let $\mathcal{T}^!_{\mathfrak{s}_2,\mathfrak{s}_1}$ and $\mathcal{T}^*_{\mathfrak{s}_2,\mathfrak{s}_1}$ be as in Section~\textup{\ref{g1:change}}. Let $\mathfrak{s}_1=(C_1,C_1')$ and $\mathfrak{s}_2=(C_2,C_2')$ be pairs of chambers with $C_1=C_2$ or $C_1'=C_2'$, let $y\in W$ and let $M\in\Db(kT_y)$. Then the following hold.
\begin{enumerate}
\item Let $\mathcal{Y}=\mathcal{T}^!_{\mathfrak{s}_2,\mathfrak{s}_1}\mathcal{S}_y^{\mathfrak{s}_1}(M)$ and $j_z=j_z^{\mathfrak{s}_2}$ for $z\in W$. Then $j_z^*\mathcal{Y}=0$ unless $y\le_{\mathfrak{s}_2}z$, and $j_y^*\mathcal{Y}\iso j_y^*\mathcal{S}_y^{\mathfrak{s}_2}(M)$ functorially in $M$.
\item Let $z\in W$ and $N\in\Db(kT_z)$. Then
\begin{equation*}
\RHom(\mathcal{S}_z^{\mathfrak{s}_2}(N),\mathcal{T}^*_{\mathfrak{s}_2,\mathfrak{s}_1}\mathcal{S}_y^{\mathfrak{s}_1}(M))
\end{equation*}
is zero unless $z\le_{\mathfrak{s}_2}y$. For $z=y$ it is isomorphic to $\RHom_{kT_y}(N,M)$, functorially in $N$.
\item If $C_1=C_2$ and $yC_1'$ lies between $C_1$ and $yC_2'$, then $\mathcal{T}^!_{\mathfrak{s}_2,\mathfrak{s}_1}\mathcal{S}_y^{\mathfrak{s}_1}(M)\iso\mathcal{S}_y^{\mathfrak{s}_2}(M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By the remark on the inversion in Section~\ref{g1:chambers} we may assume that $C_1'=C_2'$, and we denote this chamber by $C'$. For $C_1=C_2$ the inversion replaces $y$ by $y^{-1}$ and exchanges the components of the pairs. Hence the hypothesis in (iii) becomes the condition that $C_1$ lies between $yC'$ and $C_2$. Throughout this proof, after inversion we denote by $\mathcal{L}_w$ the homomorphism $t\mapsto F(t)\dot{w} t^{-1}\dot{w}^{-1}$ and by $T_w$ its kernel for each $w\in W$. This kernel is the group denoted by $T_{w^{-1}}$ in Section~\ref{g1:result}, since $F(t)=\dot{w} t\dot{w}^{-1}$ if and only if $\dot{w}^{-1}F(t)\dot{w}=t$.

\proofstep{Let $\mathbf{A}$ and $\mathbf{B}$ be affine spaces on which $\mathbf{G}_m$ acts diagonally with positive weights on $\mathbf{A}$ and negative weights on $\mathbf{B}$. Let $i_{\mathbf{A}}$ and $i_{\mathbf{B}}$ be the inclusions of the two factors in $\mathbf{A}\times\mathbf{B}$ at the origin. The following isomorphism holds for a bounded complex $\mathcal{K}$ of \'etale $k$-sheaves on $\mathbf{A}\times\mathbf{B}$ whose inverse images under the action and the projection from $\mathbf{G}_m\times\mathbf{A}\times\mathbf{B}$ to $\mathbf{A}\times\mathbf{B}$ are isomorphic.}
\begin{equation*}
\mathrm{R}\Gamma(\mathbf{A},i_{\mathbf{A}}^!\mathcal{K})\iso\mathrm{R}\Gamma_c(\mathbf{B},i_{\mathbf{B}}^*\mathcal{K}).
\end{equation*}

Apply Braden's theorem on hyperbolic localisation~\cite[Theorem~1]{Braden03} in the form of~\cite[Definition~2.1, Construction~2.2 and Theorem~2.6]{Richarz19} to the action obtained by replacing $t\in\mathbf{G}_m$ by $t^{-1}$. Its fixed point is the origin, its repeller is $\mathbf{A}$ and its attractor is $\mathbf{B}$. The action is linear and $\mathcal{K}$ is monodromic by~\cite[Definition~2.3]{Richarz19}. The theorem applies with coefficients in $\FF_p$, since $p\ne r$. For coefficients in $k$ we form the morphism of~\cite[Construction~2.2]{Richarz19}. To prove that it is an isomorphism it suffices to restrict scalars to $\FF_p$. Indeed restriction commutes with inverse images and derived direct images, since extension of scalars is exact. It commutes with extension by zero and hence, by compactification, with direct images with compact support. The triangle for the open complement shows that it also commutes with $i_{\mathbf{A}}^!$.

If a finite group acts diagonally on the coordinates and $\mathcal{K}$ is the inverse image of a complex on the quotient stack by this group, then we repeat the construction in~\cite[Construction~2.2]{Richarz19} for the quotient stacks. The resulting map is defined by adjunction and base change for the two inclusions, whose fibre product is the quotient stack of the origin by this group. By smooth base change the inverse image of this map under the atlas from the point to the quotient stack of the origin is Braden's isomorphism for $\mathbf{A}\times\mathbf{B}$. Thus the map is an isomorphism in the derived category of modules for the finite group, even when $p$ divides its order.

\proofstep{The complexes in \textup{(i)} and \textup{(ii)} are obtained from cohomology with compact support on affine spaces by inverse image and derived Hom, respectively, with suitable shifts.}
Fix $z\in W$ and let $e=d(C_1,C_2)$, $d_w=d(C_2,wC')$ for $w\in W$ and $\mathbf{J}=\mathbf{T}\ltimes(1\times\mathbf{U}_{C'})$. For $j=1,2$ let $p_j\colon[\mathbf{G}/\mathbf{J}]\to[\mathbf{G}/\mathbf{J}_{\mathfrak{s}_j}]$ be the morphism induced by the identity of $\mathbf{G}$. The group $\mathbf{J}$ is contained in $\mathbf{J}_{12}$, and $\mathbf{J}_{12}/\mathbf{J}$ is isomorphic to the affine space $\mathbf{U}_{C_1}\cap\mathbf{U}_{C_2}$. Hence by~\ref{g1:S2} we have
\begin{equation*}
\mathcal{T}^*_{\mathfrak{s}_2,\mathfrak{s}_1}\iso p_{2*}p_1^*[e],\qquad
\mathcal{T}^*_{\mathfrak{s}_1,\mathfrak{s}_2}\iso p_{1*}p_2^*[e].
\end{equation*}
Let $-C'$ be the chamber opposite to $C'$ and let
\begin{equation*}
\mathbf{A}=\mathbf{U}_{C_2}\cap{}^{\dot{z}}\mathbf{U}_{-C'},\qquad
\mathbf{B}=\mathbf{U}_{-C_2}\cap{}^{\dot{z}}\mathbf{U}_{-C'}.
\end{equation*}
As products of root subgroups these are affine spaces with origin $1$, and multiplication gives an isomorphism from $\mathbf{A}\times\mathbf{B}$ to ${}^{\dot{z}}\mathbf{U}_{-C'}$. Thus $(a,b)\mapsto ab\dot{z}$ gives an open immersion of $[(\mathbf{A}\times\mathbf{B})/T_z]$ into $[\mathbf{G}/\mathbf{J}]$. Indeed every element of the open subset ${}^{\dot{z}}\mathbf{U}_{-C'}\mathbf{T}\dot{z}\mathbf{U}_{C'}$ has a unique expression $cs\dot{z}u'$ with $c\in{}^{\dot{z}}\mathbf{U}_{-C'}$, $s\in\mathbf{T}$ and $u'\in\mathbf{U}_{C'}$. The subgroup $\mathbf{U}_{C'}$ of $\mathbf{J}$ fixes $c$ and $s$ and acts simply transitively on the elements $u'$, and $t\in\mathbf{T}$ multiplies $s$ by $\mathcal{L}_z(t)$. As $\mathcal{L}_z$ is \'etale and surjective with kernel $T_z$, the quotient stack of this open subset by $\mathbf{J}$ is the quotient stack of ${}^{\dot{z}}\mathbf{U}_{-C'}\dot{z}$ by $T_z$. An element $t\in T_z$ acts on the product $\mathbf{A}\times\mathbf{B}$ of root subgroups by conjugation by $t$, or by conjugation by $F(t)$ if we have applied the inversion at the beginning of the proof. Each element of $\mathbf{G}_z(\mathfrak{s}_2)$ has a unique expression $a\dot{z}b'$ with $a\in\mathbf{A}$ and $b'\in\mathbf{B}_{C'}$, since ${}^{\dot{z}}\mathbf{U}_{-C'}\cap{}^{\dot{z}}\mathbf{B}_{C'}=1$ and
\begin{equation*}
\mathbf{U}_{C_2}=\mathbf{A}(\mathbf{U}_{C_2}\cap{}^{\dot{z}}\mathbf{U}_{C'}).
\end{equation*}
Hence the inverse image of the stratum indexed by $z$ lies in this open substack and is $[\mathbf{A}/T_z]$. Let $\mathcal{F}$ be the restriction of $p_1^*\mathcal{S}_y^{\mathfrak{s}_1}(M)$ to the open substack. For $\mathbf{E}=\mathbf{A}$ or $\mathbf{B}$ let $i_{\mathbf{E}}$ also denote the inclusion of quotient stacks induced by the inclusion in Step~1. We take the direct image with compact support under $[\mathbf{E}/T_z]\to[\mathrm{pt}/T_z]$ and write
\begin{equation*}
K_{\mathbf{E}}=\mathrm{R}\Gamma_c(\mathbf{E},i_{\mathbf{E}}^*\mathcal{F})\in\Db(kT_z).
\end{equation*}

Let $N\in\Db(kT_z)$ and write $\widetilde{N}$ for its inverse image under~\eqref{g1:torsor}. By smooth base change $p_2^*j_{z*}\widetilde{N}$ is the direct image from $[\mathbf{A}/T_z]$ of the inverse image of $N$. Hence by adjunction
\begin{equation*}
\begin{aligned}
\RHom(j_z^*\mathcal{Y},\widetilde{N})
&\iso\RHom(p_1^*\mathcal{S}_y^{\mathfrak{s}_1}(M),p_2^*j_{z*}\widetilde{N})[e]\\
&\iso\RHom_{kT_z}(K_{\mathbf{A}}[2d_z-e],N),
\end{aligned}
\end{equation*}
since the projection $[\mathbf{A}/T_z]\to[\mathrm{pt}/T_z]$ is smooth of relative dimension $d_z$. Indeed the dimension of $\mathbf{A}$ is the number of walls that separate $C_2$ and $zC'$. These isomorphisms are functorial in $N$ and $M$, and every object of $\Db(\mathbf{G}_z(\mathfrak{s}_2)/\mathbf{J}_{\mathfrak{s}_2})$ is isomorphic to some $\widetilde{N}$. By Yoneda's lemma $j_z^*\mathcal{Y}$ is therefore isomorphic to the inverse image of $K_{\mathbf{A}}[2d_z-e]$ under~\eqref{g1:torsor}, functorially in $M$. By adjunction the complex in (ii) is isomorphic to
\begin{equation*}
\RHom_{kT_z}(N,\mathrm{R}\Gamma(\mathbf{A},i_{\mathbf{A}}^!\mathcal{F}))[e-d_z],
\end{equation*}
since $p_2^*\mathcal{S}_z^{\mathfrak{s}_2}(N)$ is the extension by zero from $[\mathbf{A}/T_z]$ of the inverse image of $N[d_z]$.

Choose $\lambda\in Y(\mathbf{T})\cap C_2$ and let $n=|T_y|$. Let $t\in\mathbf{G}_m$ act on $\mathbf{A}\times\mathbf{B}$ by conjugation by $\lambda(t)^n$. This action is diagonal in the coordinates given by the root subgroups, and its weights are positive on $\mathbf{A}$ and negative on $\mathbf{B}$, as in Step~1. It corresponds to $h\mapsto\lambda(t)^nh\dot{z}^{-1}\lambda(t)^{-n}\dot{z}$ on $\mathbf{G}$. For $h=us\dot{y}u'\in\mathbf{G}_y(\mathfrak{s}_1)$ with $u\in\mathbf{U}_{C_1}$, $s\in\mathbf{T}$ and $u'\in\mathbf{U}_{C'}$, the image belongs to the same stratum and its torus component is $m(t)^ns$, where $m(t)=\lambda(t)\dot{y}\dot{z}^{-1}\lambda(t)^{-1}\dot{z}\dot{y}^{-1}$. The $n$-th power map of $\mathbf{T}$ is trivial on $T_y$, and $\mathcal{L}_y$ is \'etale and surjective with kernel $T_y$. Hence the $n$-th power map is equal to $\delta\mathcal{L}_y$ for a homomorphism $\delta\colon\mathbf{T}\to\mathbf{T}$ of algebraic groups. It is also equal to $\mathcal{L}_y\delta$, because it commutes with $\mathcal{L}_y$ and $\mathcal{L}_y$ is surjective. The fibre of the torsor in~\eqref{g1:torsor} at $h$ consists of the elements $v\in\mathbf{T}$ with $\mathcal{L}_y(v)=s$. Thus $v\mapsto\delta(m(t))v$ induces a $T_z$-equivariant isomorphism of the two inverse images of the torsor in~\eqref{g1:torsor}, and hence of the two inverse images of $\mathcal{F}$. By Step~1 the complex in (ii) is isomorphic to $\RHom_{kT_z}(N,K_{\mathbf{B}}[e-d_z])$.

\proofstep{Assertions \textup{(i)}, \textup{(ii)} and \textup{(iii)} hold.}
For $\mathbf{E}=\mathbf{A}$ let $C_*=C_2$, and for $\mathbf{E}=\mathbf{B}$ let $C_*=-C_2$. If $K_{\mathbf{E}}\ne0$, then some $g\in\mathbf{E}\dot{z}$ belongs to $\mathbf{G}_y(\mathfrak{s}_1)$. Let $\lambda_1\in Y(\mathbf{T})$ be an element of $C_1$. As $g\in\mathbf{U}_{C_1}\dot{y}\mathbf{B}_{C'}$, the point $\lambda_1(t)g\mathbf{B}_{C'}$ of $\mathbf{G}/\mathbf{B}_{C'}$ tends to $\dot{y}\mathbf{B}_{C'}$ for $t\to0$. Since $\mathbf{E}\le\mathbf{U}_{C_*}$, the element $g$ also belongs to $\mathbf{G}_z(C_*,C')$. This set is stable under $\mathbf{T}$ from the left and under $\mathbf{B}_{C'}$ from the right. Hence its closure contains $\dot{y}$, and $y\le_{(C_*,C')}z$. Every wall separates a given chamber from exactly one of $C_2$ and $-C_2$, and $\ker\alpha$ separates $aC'$ and $s_\alpha aC'$ for all $a\in W$ and all roots $\alpha$. Hence replacing $C_2$ by $-C_2$ reverses all generating relations and therefore the order. Thus $K_{\mathbf{A}}=0$ unless $y\le_{\mathfrak{s}_2}z$, and $K_{\mathbf{B}}=0$ unless $z\le_{\mathfrak{s}_2}y$. This proves the assertions on vanishing in (i) and (ii).

Suppose $z=y$. As in Step~2 we have $\mathbf{U}_{C_1}=(\mathbf{U}_{C_1}\cap{}^{\dot{y}}\mathbf{U}_{-C'})(\mathbf{U}_{C_1}\cap{}^{\dot{y}}\mathbf{U}_{C'})$. Hence an element $g\in\mathbf{E}$ satisfies $g\dot{y}\in\mathbf{G}_y(\mathfrak{s}_1)$ if and only if $g\in\mathbf{U}_{C_1}$, and then the element $s$ in~\eqref{g1:torsor} for $g\dot{y}$ is $1$. Therefore $i_{\mathbf{E}}^*\mathcal{F}$ is the extension by zero of the constant complex $M[d(C_1,yC')]$ on $\mathbf{E}\cap\mathbf{U}_{C_1}$ with its $T_y$-action. The dimension of this affine space is the number of walls that separate $yC'$ from both $C_1$ and $C_*$. Thus
\begin{equation*}
2\dim(\mathbf{E}\cap\mathbf{U}_{C_1})=d(C_1,yC')+d(C_*,yC')-d(C_1,C_*).
\end{equation*}
The last two terms give $d_y-e$ for $\mathbf{A}$. They give $e-d_y$ for $\mathbf{B}$, since $d(C_2,C'')+d(-C_2,C'')$ is the number of all walls for every chamber $C''$. By the trace for affine space we have $K_{\mathbf{E}}\iso M[d(C_1,yC')-2\dim(\mathbf{E}\cap\mathbf{U}_{C_1})]$. Hence $K_{\mathbf{A}}[2d_y-e]\iso M[d_y]$ and $K_{\mathbf{B}}[e-d_y]\iso M$. This proves (i) and (ii).

Under the hypothesis of (iii) a root that is positive on $C_1$ and negative on $yC'$ is positive on $C_2$. Hence $\mathbf{U}_{C_1}\cap{}^{\dot{y}}\mathbf{U}_{-C'}\le\mathbf{U}_{C_2}$, and $\mathbf{G}_y(\mathfrak{s}_1)\subseteq\mathbf{G}_y(\mathfrak{s}_2)$. Therefore $\mathcal{Y}$ is supported on $\mathbf{G}_y(\mathfrak{s}_2)$, and (iii) follows from (i).
\end{proof}

\begin{lemma}\label{g1:inv}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $\mathbf{T}$ be as in Section~\textup{\ref{g1:chambers}}, and let $d$, $\mathcal{T}^!$ and $\mathcal{T}^*$ be as in Section~\textup{\ref{g1:change}}. For $j=1,2,3$ let $\mathfrak{s}_j=(C_j,C_j')$ be a pair of chambers. Suppose that $d(\mathfrak{s}_1,\mathfrak{s}_3)=d(\mathfrak{s}_1,\mathfrak{s}_2)+d(\mathfrak{s}_2,\mathfrak{s}_3)$. Then $\mathcal{T}^!_{\mathfrak{s}_3,\mathfrak{s}_1}\iso\mathcal{T}^!_{\mathfrak{s}_3,\mathfrak{s}_2}\mathcal{T}^!_{\mathfrak{s}_2,\mathfrak{s}_1}$ and $\mathcal{T}^*_{\mathfrak{s}_3,\mathfrak{s}_1}\iso\mathcal{T}^*_{\mathfrak{s}_3,\mathfrak{s}_2}\mathcal{T}^*_{\mathfrak{s}_2,\mathfrak{s}_1}$.
\end{lemma}

\begin{proof}
By the triangle inequality for $d$ the hypothesis implies that $d(C_1,C_3)=d(C_1,C_2)+d(C_2,C_3)$ and $d(C_1',C_3')=d(C_1',C_2')+d(C_2',C_3')$. Therefore $C_2$ lies between $C_1$ and $C_3$, and $C_2'$ lies between $C_1'$ and $C_3'$. It follows that $\mathbf{U}_{C_1}\cap\mathbf{U}_{C_3}\le\mathbf{U}_{C_2}$ and that every root that is positive on $C_2$ is positive on $C_1$ or on $C_3$. By \cite[Theorem~2.3.1(v)]{DM20} multiplication in any order gives an isomorphism of varieties from the product of the root subgroups of $\mathbf{U}_{C_2}$ to $\mathbf{U}_{C_2}$. Hence the multiplication map $(\mathbf{U}_{C_1}\cap\mathbf{U}_{C_2})\times(\mathbf{U}_{C_2}\cap\mathbf{U}_{C_3})\to\mathbf{U}_{C_2}$ is smooth and surjective. The same holds for the second components. For $1\le i<j\le3$ let $\mathbf{J}_{ij}$ be the group $\mathbf{T}\ltimes((\mathbf{U}_{C_i}\cap\mathbf{U}_{C_j})\times(\mathbf{U}_{C_i'}\cap\mathbf{U}_{C_j'}))$. As $\mathbf{T}$ normalises these intersections, the multiplication map $\mathbf{J}_{12}\times\mathbf{J}_{23}\to\mathbf{J}_{\mathfrak{s}_2}$ is also smooth and surjective. We have $\mathbf{J}_{12}\cap\mathbf{J}_{23}=\mathbf{J}_{13}$, because $\mathbf{U}_{C_1}\cap\mathbf{U}_{C_3}\le\mathbf{U}_{C_2}$ and $\mathbf{U}_{C_1'}\cap\mathbf{U}_{C_3'}\le\mathbf{U}_{C_2'}$. By~\ref{g1:S1} the stack $[\mathbf{G}/\mathbf{J}_{13}]$ is therefore the fibre product of $[\mathbf{G}/\mathbf{J}_{12}]$ and $[\mathbf{G}/\mathbf{J}_{23}]$ over $[\mathbf{G}/\mathbf{J}_{\mathfrak{s}_2}]$. As $d(\mathfrak{s}_1,\mathfrak{s}_3)=d(\mathfrak{s}_1,\mathfrak{s}_2)+d(\mathfrak{s}_2,\mathfrak{s}_3)$, the assertion on $\mathcal{T}^!$ follows from base change. The functor $\mathcal{T}^*_{\mathfrak{s}_3,\mathfrak{s}_1}$ is right adjoint to $\mathcal{T}^!_{\mathfrak{s}_1,\mathfrak{s}_3}\iso\mathcal{T}^!_{\mathfrak{s}_1,\mathfrak{s}_2}\mathcal{T}^!_{\mathfrak{s}_2,\mathfrak{s}_3}$. This proves the assertion on $\mathcal{T}^*$.
\end{proof}

\subsection{The filtration by relative position}\label{g1:position}

\begin{definition}\label{g1:pos}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $(\mathbf{L},\rho)$ be a Levi pair in $\mathbf{G}$, let $\mathbf{T}$, $\mathbf{B}_{\mathbf{L}}$, $\mathbf{U}_{\mathbf{L}}$, $\mathbf{V}$, $W$ and $W_{\mathbf{L}}$ be as in Section~\ref{g1:result}, and let $\mathbf{P}=\mathbf{L}\mathbf{V}$. For the torus $\mathbf{T}$ we use the map $\varphi$ and the chambers of Section~\ref{g1:chambers}. Let $C_0$ be the chamber with $\mathbf{B}_{C_0}=\mathbf{B}_{\mathbf{L}}\mathbf{V}$. Let $C_{\mathbf{L}}$ be the chamber for the roots of $\mathbf{L}$ that consists of all $\mu\in Y(\mathbf{T})_{\RR}$ with $\langle\alpha,\mu\rangle>0$ for every root $\alpha$ with $\mathbf{U}_\alpha\le\mathbf{U}_{\mathbf{L}}$. For a chamber $C$ let $\mathfrak{s}(C)=(C,\varphi C)$, and let $\mathfrak{s}_0=\mathfrak{s}(C_0)$. Let $i$ be the inclusion of the set $\mathbf{O}=\mathbf{P}F(\mathbf{P})=\mathbf{V}\mathbf{L}F(\mathbf{V})$ into $\mathbf{G}$.
\end{definition}

A chamber $C$ is contained in $C_{\mathbf{L}}$ if and only if $\mathbf{U}_{\mathbf{L}}\le\mathbf{U}_C$. This is equivalent to $\mathbf{B}_C\cap\mathbf{L}=\mathbf{B}_{\mathbf{L}}$, because $\mathbf{B}_C\cap\mathbf{L}$ is a Borel subgroup of $\mathbf{L}$. The vector $\rho$ lies in the closure of $C_0$. We have $C_0\subseteq C_{\mathbf{L}}$ and $\varphi C_{\mathbf{L}}=C_{\mathbf{L}}$, since $F(\mathbf{B}_{\mathbf{L}})=\mathbf{B}_{\mathbf{L}}$. As $W_{\mathbf{L}}$ acts simply transitively on the chambers for the roots of $\mathbf{L}$, every coset in $W_{\mathbf{L}}\backslash W$ contains exactly one element $z$ with $zC_0\subseteq C_{\mathbf{L}}$. By~\eqref{g2:sigma} we have $\Cent_{\mathbf{G}}(\varphi(\rho))=F(\mathbf{L})=\mathbf{L}$ and $F(\mathbf{V})=\mathbf{U}_{\mathbf{G}}(\varphi(\rho))$. Let $\mathbf{V}^-=\mathbf{U}_{\mathbf{G}}(-\varphi(\rho))$. A root that is positive on $\rho$ is not a root of $\mathbf{L}$. Hence it does not vanish on $\varphi(\rho)$. As $\mathbf{V}$ is the product of its root subgroups in every order, we obtain $\mathbf{V}=(\mathbf{V}\cap\mathbf{V}^-)(\mathbf{V}\cap F(\mathbf{V}))$. The group $\mathbf{L}$ normalises $\mathbf{V}\cap F(\mathbf{V})$. Therefore $\mathbf{O}=(\mathbf{V}\cap\mathbf{V}^-)\mathbf{L}F(\mathbf{V})$. The product map from $\mathbf{V}^-\times\mathbf{L}\times F(\mathbf{V})$ to $\mathbf{G}$ is an isomorphism onto an open subvariety. Hence $\mathbf{O}$ is locally closed in $\mathbf{G}$, and $\pi(vlv')=l$ for $v\in\mathbf{V}$, $l\in\mathbf{L}$ and $v'\in F(\mathbf{V})$ defines a morphism $\pi\colon\mathbf{O}\to\mathbf{L}$. If $h\in\mathbf{O}$ and if $b,b'\in\mathbf{P}$ have the images $l,l'$ in $\mathbf{P}/\mathbf{V}=\mathbf{L}$, then
\begin{equation}\label{g1:pi}
\pi(bhF(b')^{-1})=l\,\pi(h)F(l')^{-1}.
\end{equation}
As $\mathbf{U}_{C_0}=\mathbf{V}\mathbf{U}_{\mathbf{L}}$ and $\mathbf{U}_{\varphi C_0}=\mathbf{U}_{\mathbf{L}}F(\mathbf{V})$, the set $\mathbf{O}$ is stable under $\mathbf{J}_{\mathfrak{s}_0}$, and it is the union of the sets $\mathbf{G}_a(\mathfrak{s}_0)=\pi^{-1}(\mathbf{U}_{\mathbf{L}}\mathbf{T}\dot{a}\mathbf{U}_{\mathbf{L}})$ with $a\in W_{\mathbf{L}}$.

We use the actions in~\eqref{g1:lang}. For a chamber $C$ let $\delta_C\colon[\mathbf{G}/\mathbf{B}_C]\to[\mathbf{G}/\mathbf{J}_{\mathfrak{s}(C)}]$ be the morphism induced by the identity of $\mathbf{G}$ and by the homomorphism $\mathbf{B}_C\to\mathbf{J}_{\mathfrak{s}(C)}$ with $tu\mapsto(t,u,F(u))$ for $t\in\mathbf{T}$ and $u\in\mathbf{U}_C$. We denote the group homomorphism by $\delta_C$ as well. Let
\begin{equation*}
 \mathbf{J}^0=(\mathbf{V}\times F(\mathbf{V}))\rtimes\delta_{C_0}(\mathbf{B}_{\mathbf{L}})\le\mathbf{J}_{\mathfrak{s}_0}.
\end{equation*}
As $\pi$ is invariant under $\mathbf{V}\times F(\mathbf{V})$, it induces the morphisms
\begin{equation*}
 \theta\colon[\mathbf{O}/\mathbf{J}^0]\to[\mathbf{L}/\mathbf{B}_{\mathbf{L}}],\qquad
 \varpi\colon[\mathbf{O}/\mathbf{P}]\to[\mathbf{L}/\mathbf{L}]
\end{equation*}
by~\eqref{g1:pi}. Write $\beta_{\mathbf{L}}\colon[\mathbf{L}/\mathbf{B}_{\mathbf{L}}]\to[\mathbf{L}/\mathbf{L}]$ for the natural morphism. If an algebraic group $\mathbf{H}$ acts on a variety $\mathbf{X}$ and $\mathbf{H}_1$ is a closed subgroup of $\mathbf{H}$, then we write $\mathcal{K}|_{\mathbf{H}_1}$ for the inverse image of $\mathcal{K}\in\Db(\mathbf{X}/\mathbf{H})$ on $[\mathbf{X}/\mathbf{H}_1]$. For $\mathcal{K}\in\Db(\mathbf{O}/\mathbf{J}_{\mathfrak{s}_0})$ let
\begin{equation}\label{g1:ch}
 \mathrm{Ch}(\mathcal{K})=\beta_{\mathbf{L}*}\theta_*(\mathcal{K}|_{\mathbf{J}^0}).
\end{equation}

\begin{lemma}\label{g1:pieces}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $(\mathbf{L},\rho)$ be a Levi pair in $\mathbf{G}$, and let $R=R_{\mathbf{L},\rho}^{\mathbf{G}}$ and ${}^*\!R={}^*\!R_{\mathbf{L},\rho}^{\mathbf{G}}$ be the functors of Section~\textup{\ref{g2:levi}}. Let $\mathbf{T}$, $W$, $W_{\mathbf{L}}$, $T_y$, $V_x$ and $V_a(M)$ be as in Section~\textup{\ref{g1:result}}. We use $\mathbf{P}$, $\varphi$, $C_0$, $C_{\mathbf{L}}$, $\mathfrak{s}(C)$, $\mathfrak{s}_0$, $\mathbf{O}$ and $i$ as in Definition~\textup{\ref{g1:pos}}. Let $d$, $\mathbf{J}_{\mathfrak{s}}$, $\mathcal{S}_y^{\mathfrak{s}}$ and $\mathcal{T}^*_{\mathfrak{s}_2,\mathfrak{s}_1}$ be as in Sections~\textup{\ref{g1:chambers}} and~\textup{\ref{g1:change}} for the torus $\mathbf{T}$, and let $\mathrm{Ch}$ be as in~\eqref{g1:ch}. Then the following hold.
\begin{enumerate}
\item We have $\mathrm{Ch}(i^*\mathcal{S}_a^{\mathfrak{s}_0}(M))\iso V_a(M)[d(C_0,a\varphi C_0)]$ for $a\in W_{\mathbf{L}}$ and $M\in\Db(kT_a)$. In particular, $\mathrm{Ch}$ is an exact functor from $\Db(\mathbf{O}/\mathbf{J}_{\mathfrak{s}_0})$ to $\Db(\mathbf{L}/\mathbf{L})=\Db(kL)$.
\item Let $x\in W_{\mathbf{L}}$. Then ${}^*\!RRV_x$ has a filtration in $\Db(kL)$ whose quotients are the complexes
\begin{equation*}
Q_z=\mathrm{Ch}\bigl(i^!\,\mathcal{T}^*_{\mathfrak{s}_0,\mathfrak{s}(C)}\mathcal{S}_y^{\mathfrak{s}(C)}(kT_y)\bigr)[-d(C_0,x\varphi C_0)],\qquad y=zxF(z)^{-1},
\end{equation*}
for the elements $z\in W$ with $C=zC_0\subseteq C_{\mathbf{L}}$. The order of the elements $z$ does not depend on $x$, and the quotients for the elements $z$ in one double coset in $W_{\mathbf{L}}\backslash W/W_{\mathbf{L}}$ are consecutive.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\beta_{C_0}\colon[\mathbf{G}/\mathbf{B}_{C_0}]\to[\mathbf{G}/\mathbf{G}]$ and $\beta_{\mathbf{P}}\colon[\mathbf{G}/\mathbf{P}]\to[\mathbf{G}/\mathbf{G}]$ be the natural morphisms. All three morphisms $\beta_{C_0}$, $\beta_{\mathbf{P}}$ and $\beta_{\mathbf{L}}$ are proper, since the flag varieties are projective.

\proofstep{For $a\in W_{\mathbf{L}}$ and $M\in\Db(kT_a)$ let $\mathcal{S}=\mathcal{S}_a^{\mathfrak{s}_0}(M)[-d(C_0,a\varphi C_0)]$. Then $\mathrm{Ch}(i^*\mathcal{S})\iso V_a(M)$ and $\beta_{C_0*}\delta_{C_0}^*\mathcal{S}\iso RV_a(M)$.}
Let $\mathcal{E}$ on $[\mathbf{L}/\mathbf{B}_{\mathbf{L}}]$ be the extension by zero of the inverse image of $M$ under $us\dot{a}u'\mapsto s$ as in~\eqref{g1:torsor}, with $u,u'\in\mathbf{U}_{\mathbf{L}}$ and $s\in\mathbf{T}$. We have
\begin{equation*}
 \beta_{\mathbf{L}!}\mathcal{E}\iso V_a(M),\qquad R\iso\beta_{\mathbf{P}!}i_!\varpi^*.
\end{equation*}
Under~\eqref{g1:lang} the torsors for $T_a$ and $L$ are the projections from the variety defining $V_a$ to $\mathbf{L}/\mathbf{B}_{\mathbf{L}}$ and from $\mathbf{Y}_{\mathbf{G}}(\rho)$ to $\mathbf{G}/\mathbf{P}$, each onto its image. If $l\in\mathbf{L}$ satisfies $l^{-1}F(l)=us\dot{a}u'$ and $t\in\mathbf{T}$, then $lt\mathbf{U}_{\mathbf{L}}$ lies in the first variety exactly when $\mathcal{L}_a(t)=s$. For $g\in\mathbf{G}$ with $g^{-1}F(g)\in\mathbf{O}$ and $l\in\mathbf{L}$ we have $gl\mathbf{V}\in\mathbf{Y}_{\mathbf{G}}(\rho)$ exactly when $\pi(g^{-1}F(g))=lF(l)^{-1}$. Thus both isomorphisms follow from~\ref{g1:S4}.

By the description of $\mathbf{G}_a(\mathfrak{s}_0)$ in terms of $\pi$ we have $(i^*\mathcal{S})|_{\mathbf{J}^0}\iso\theta^*\mathcal{E}$. By~\ref{g1:S2} we may compute $\theta_*\theta^*$ with $\delta_{C_0}(\mathbf{B}_{\mathbf{L}})$ in place of $\mathbf{J}^0$, since the quotient is isomorphic to $\mathbf{V}\times F(\mathbf{V})$. After smooth base change along $\mathbf{L}\to[\mathbf{L}/\mathbf{B}_{\mathbf{L}}]$ the morphism from $[\mathbf{O}/\mathbf{B}_{\mathbf{L}}]$ becomes $\pi$, a projection with fibre $(\mathbf{V}\cap\mathbf{V}^-)\times F(\mathbf{V})$, an affine space. Hence $\id\iso\theta_*\theta^*$ by the argument of~\ref{g1:S2}. This proves $\mathrm{Ch}(i^*\mathcal{S})\iso V_a(M)$ and hence (i), since the $i^*\mathcal{S}$ generate $\Db(\mathbf{O}/\mathbf{J}_{\mathfrak{s}_0})$. Indeed $i^*i_!\iso\id$, and only the generators described after~\eqref{g1:torsor} with $a\in W_{\mathbf{L}}$ can have nonzero restriction to $\mathbf{O}$.

Now let $\theta_0\colon[\mathbf{O}/\mathbf{B}_{C_0}]\to[\mathbf{L}/\mathbf{B}_{\mathbf{L}}]$ be induced by $\pi$. Since $\delta_{C_0}(\mathbf{B}_{C_0})\le\mathbf{J}^0$ and $\mathcal{S}$ is extended by zero from $\mathbf{O}$, we have $\delta_{C_0}^*\mathcal{S}\iso i_!\theta_0^*\mathcal{E}$. As $\mathbf{B}_{C_0}$ is the inverse image of $\mathbf{B}_{\mathbf{L}}$ in $\mathbf{P}$, the square with horizontal maps $\theta_0$ and $\varpi$ and vertical maps induced by $\mathbf{B}_{C_0}\le\mathbf{P}$ and $\mathbf{B}_{\mathbf{L}}\le\mathbf{L}$ is cartesian. Thus $\beta_{C_0!}i_!\theta_0^*\mathcal{E}\iso\beta_{\mathbf{P}!}i_!\varpi^*\beta_{\mathbf{L}!}\mathcal{E}$ by base change.

\proofstep{Let $x\in W_{\mathbf{L}}$ and let $d_0=d(C_0,x\varphi C_0)$. The orbits of $\mathbf{G}$ on $\mathbf{G}/\mathbf{P}\times\mathbf{G}/\mathbf{B}_{C_0}$ under the diagonal action give a filtration of ${}^*\!RRV_x[d_0]$.}
Let $\mathcal{E}_0=\delta_{C_0}^*\mathcal{S}_x^{\mathfrak{s}_0}(kT_x)$. By Step~1 and adjunction ${}^*\!R\iso\varpi_*i^!\beta_{\mathbf{P}}^!$. Indeed, for $Y\in\Db(kG)$ the map from ${}^*\!RY$ to $\varpi_*i^!\beta_{\mathbf{P}}^!Y$ adjoint to the counit $R{}^*\!RY\to Y$ induces an isomorphism on applying $\Hom(kL[j],-)$ for every $j\in\ZZ$ by the two adjunctions. The inverse image on the atlas $\mathrm{pt}\to[\mathrm{pt}/L]$ is conservative, and the direct image with compact support of $k$ under this map is $kL$. Thus the morphisms from the shifts of $kL$ detect isomorphisms even in the unbounded derived category. Let $\mathrm{pr}_1$ and $\mathrm{pr}_2$ be the projections from $G\backslash(\mathbf{G}/\mathbf{P}\times\mathbf{G}/\mathbf{B}_{C_0})$ to $[\mathbf{G}/\mathbf{P}]$ and $[\mathbf{G}/\mathbf{B}_{C_0}]$. By~\eqref{g1:lang}, Step~1 and base change,
\begin{equation*}
 {}^*\!RRV_x[d_0]\iso\varpi_*i^!\beta_{\mathbf{P}}^!\beta_{C_0*}\mathcal{E}_0\iso\varpi_*i^!\mathrm{pr}_{1*}\mathrm{pr}_2^!\mathcal{E}_0 .
\end{equation*}
The $\mathbf{G}$-orbits on the product are represented by $(\mathbf{P},\dot{z}\mathbf{B}_{C_0})$ for the elements $z$ in (ii), one per coset $W_{\mathbf{L}}z$. Order the orbits on $\mathbf{G}/\mathbf{P}\times\mathbf{G}/\mathbf{P}$ by increasing dimension. Over each of them order the orbits on $\mathbf{G}/\mathbf{P}\times\mathbf{G}/\mathbf{B}_{C_0}$ by increasing dimension. This order does not depend on $x$, and it keeps the orbits for each double coset $W_{\mathbf{L}}zW_{\mathbf{L}}$ together. The union of the first $j$ orbits is closed for every $j$. Indeed an orbit in the boundary of another orbit has smaller dimension, and its image in $\mathbf{G}/\mathbf{P}\times\mathbf{G}/\mathbf{P}$ is either the image of the other orbit or an orbit of smaller dimension in the boundary of this image. The triangles for closed and open immersions give a filtration in the unbounded derived category with quotients
\begin{equation*}
 \varpi_*i^!(\mathrm{pr}_1j_z)_*(\mathrm{pr}_2j_z)^!\mathcal{E}_0,
\end{equation*}
where $j_z$ denotes the inclusion of the quotient by $G$ of the orbit for $z$.

Fix $z$, let $C=zC_0$, $y=zxF(z)^{-1}$ and $\mathcal{K}=\mathcal{S}_y^{\mathfrak{s}(C)}(kT_y)$. The isomorphism $g\mathbf{B}_{C_0}\mapsto g\dot{z}^{-1}\mathbf{B}_C$ replaces $g^{-1}F(g)$ by $\dot{z}g^{-1}F(g)F(\dot{z})^{-1}$. For $\dot{y}=\dot{z}\dot{x}F(\dot{z})^{-1}$ the map to $\mathbf{T}$ in~\eqref{g1:torsor} therefore changes by conjugation by $\dot{z}$. This conjugation maps $T_x$ onto $T_y$, and $d(C,y\varphi C)=d_0$ since $F(z)\varphi=\varphi z$. Hence the isomorphism of flag varieties carries $\mathcal{E}_0$ to $\delta_C^*\mathcal{K}$.

The orbit now has the representative $(\mathbf{P},\mathbf{B}_C)$ with stabiliser $\mathbf{H}_z=\mathbf{P}\cap\mathbf{B}_C=\mathbf{B}_{C_0}\cap\mathbf{B}_C$, since $C\subseteq C_{\mathbf{L}}$, see \cite[Proposition~3.4.8(ii)]{DM20}. By~\eqref{g1:lang} its quotient by $G$ is $[\mathbf{G}/\mathbf{H}_z]$. The second projection on this stack is smooth of relative dimension $\dim(\mathbf{B}_C/\mathbf{H}_z)=d(C_0,C)$. Since $i^!$ commutes with direct image under the first projection by base change, the quotient of the filtration for $z$ is
\begin{equation*}
 f_*i^!\bigl((\delta_C^*\mathcal{K})|_{\mathbf{H}_z}\bigr)[2d(C_0,C)],
\end{equation*}
where $f\colon[\mathbf{O}/\mathbf{H}_z]\to[\mathbf{L}/\mathbf{L}]$ is induced by $\pi$.

\proofstep{The quotient for $z$ is $Q_z[d_0]$.}
Let $\mathbf{J}_C=\mathbf{J}_{\mathfrak{s}_0}\cap\mathbf{J}_{\mathfrak{s}(C)}$. As $C,\varphi C\subseteq C_{\mathbf{L}}$, the group $\mathbf{J}_C$ contains $\mathbf{T}\ltimes(\mathbf{U}_{\mathbf{L}}\times\mathbf{U}_{\mathbf{L}})$, a complement to $\mathbf{V}\times F(\mathbf{V})$ in $\mathbf{J}_{\mathfrak{s}_0}$. Thus multiplication $\mathbf{J}^0\times\mathbf{J}_C\to\mathbf{J}_{\mathfrak{s}_0}$ is smooth and surjective. By~\ref{g1:S1} and smooth base change,
\begin{equation*}
 \mathrm{Ch}(i^!\mathcal{T}^*_{\mathfrak{s}_0,\mathfrak{s}(C)}\mathcal{K})
 \iso f'_*i^!(\mathcal{K}|_{\mathbf{J}^0\cap\mathbf{J}_C})[2d(C_0,C)],
\end{equation*}
where $f'\colon[\mathbf{O}/(\mathbf{J}^0\cap\mathbf{J}_C)]\to[\mathbf{L}/\mathbf{L}]$ is induced by $\pi$ and the shift is $d(\mathfrak{s}_0,\mathfrak{s}(C))$. By the definition of $\mathbf{J}^0$, multiplication induces an isomorphism of varieties from $F(\mathbf{V}\cap\mathbf{U}_C)\times\delta_C(\mathbf{H}_z)$ onto $\mathbf{J}^0\cap\mathbf{J}_C$, with the first factor in the last coordinate. The first factor is an affine space. Hence by~\ref{g1:S2} we may restrict to $\delta_C(\mathbf{H}_z)$ before taking direct image. As this restriction is smooth, it commutes with $i^!$, and we obtain the quotient in Step~2. By (i) all quotients and hence all terms of the filtration belong to $\Db(kL)$. Shifting by $-d_0$ proves (ii).
\end{proof}

\subsection{The quotients for the double cosets}\label{g1:proof}

\begin{proof}[Proof of Theorem~\textup{\ref{g1:main}}]
We fix $x\in W_{\mathbf{L}}$ and use the notation of Section~\ref{g1:position}. For $\lambda\in Y(\mathbf{T})_{\RR}$ let $W_\lambda$ be the stabiliser of $\lambda$ in $W$. By \cite[Theorem~A.27 and Corollary~A.28]{MT11}, applied to the root system of the coroots in its span, the group $W_\lambda$ is generated by the reflections $s_\alpha$ for the roots $\alpha$ that vanish on $\lambda$. If $\lambda$ lies in the closure of a chamber $C$, then $W_\lambda$ is generated by the simple reflections for $C$ that fix $\lambda$. The same holds for $W_{\mathbf{L}}$ and the roots of $\mathbf{L}$. As $\Cent_{\mathbf{G}}(\rho)=\mathbf{L}$ and $\varphi$ normalises $W_{\mathbf{L}}$, we have
\begin{equation}\label{g1:stab}
W_{\mathbf{L}}=W_\rho=W_{\varphi\rho}=W_{\varphi^{-1}\rho}.
\end{equation}
Hence for each of the vectors $\rho$, $\varphi\rho$ and $\varphi^{-1}\rho$ the roots that vanish on it are the roots of $\mathbf{L}$. Let $\ell$ be the length function of $W_{\mathbf{L}}$ with respect to $\mathbf{B}_{\mathbf{L}}$ and let $a\in W_{\mathbf{L}}$. The closures of $\varphi C_0$ and $a\varphi C_0$ contain $\varphi\rho$. Therefore a wall that separates these two chambers is the kernel of a root of $\mathbf{L}$, and the number of these walls is $\ell(a)$. They do not separate $C_0$ and $\varphi C_0$, because both chambers lie in $C_{\mathbf{L}}$. Hence
\begin{equation}\label{g1:len}
d(C_0,a\varphi C_0)=d(C_0,\varphi C_0)+\ell(a),\qquad d(\varphi C_0,a\varphi C_0)=\ell(a).
\end{equation}

In the filtration of Lemma~\ref{g1:pieces}(ii) we compose the consecutive morphisms for each double coset $\mathfrak{d}\in W_{\mathbf{L}}\backslash W/W_{\mathbf{L}}$. By the octahedral axiom the cone $Q_{\mathfrak{d}}$ of this composite has a filtration with quotients $Q_z$ for the elements $z\in\mathfrak{d}$ such that $zC_0\subseteq C_{\mathbf{L}}$. In the following steps we fix a double coset $\mathfrak{d}$ and such an element $z\in\mathfrak{d}$, and we write
\begin{equation*}
C=zC_0,\quad y=zxF(z)^{-1},\quad\omega=z\rho,\quad\omega^+=z\varphi\rho,\quad\omega^-=z\varphi^{-1}\rho,\quad\mathcal{Z}=i^!\,\mathcal{T}^*_{\mathfrak{s}_0,\mathfrak{s}(C)}\mathcal{S}_y^{\mathfrak{s}(C)}(kT_y).
\end{equation*}
Then $Q_z=\mathrm{Ch}(\mathcal{Z})[-d(C_0,x\varphi C_0)]$. The vector $\omega$ lies in the closure of $C$, and $\omega^++\omega^-=\kappa\omega$. By~\eqref{g1:stab} the group $W_\omega=zW_{\mathbf{L}}z^{-1}$ is the stabiliser of each of the vectors $\omega$, $\omega^+$ and $\omega^-$. As $\varphi z=F(z)\varphi$ and $x$ fixes $\rho$ and $\varphi\rho$, we have
\begin{equation}\label{g1:omega}
\varphi\omega^-=F(z)\rho,\qquad y\varphi\omega^-=zx\rho=\omega,\qquad y\varphi\omega=zx\varphi\rho=\omega^+.
\end{equation}

\proofstep{Let $v\in W_{\mathbf{L}}$, $C''=v^{-1}\varphi C_0$, $\mathfrak{s}''=(C_0,C'')$ and $\mathcal{Z}''=\mathcal{T}^*_{\mathfrak{s}'',\mathfrak{s}(C)}\mathcal{S}_y^{\mathfrak{s}(C)}(kT_y)$. Then $\mathbf{O}$ is stable under $\mathbf{J}_{\mathfrak{s}''}$ and it is the union of the sets $\mathbf{G}_a(\mathfrak{s}'')$ with $a\in W_{\mathbf{L}}$. For $a\in W_{\mathbf{L}}$ and $M\in\Db(kT_a)$ let $\mathcal{A}_a(M)=i^*\mathcal{T}^!_{\mathfrak{s}_0,\mathfrak{s}''}\mathcal{S}_a^{\mathfrak{s}''}(M)$. Then $\RHom(\mathcal{A}_a(M),\mathcal{Z})\iso\RHom(\mathcal{S}_a^{\mathfrak{s}''}(M),\mathcal{Z}'')$. If this complex is nonzero, then $a\le_{\mathfrak{t}}y$ for $\mathfrak{t}=(C,C'')$ and for $\mathfrak{t}=(C_0,\varphi C)$. If $a=y$, then $\RHom(\mathcal{S}_a^{\mathfrak{s}''}(M),\mathcal{Z}'')\iso\RHom_{kT_y}(M,kT_y)$, functorially in $M$.}
As $\varphi\rho$ lies in the closure of $C''$, we have $\mathbf{B}_{C''}\le F(\mathbf{P})$. Hence $\mathbf{O}=\mathbf{P}F(\mathbf{P})$ is stable under $\mathbf{J}_{\mathfrak{s}''}$. The double cosets of $\mathbf{P}$ and $F(\mathbf{P})$ in $\mathbf{G}$ correspond to the double cosets of $W_{\mathbf{L}}$ in $W$. This proves the second assertion on $\mathbf{O}$. It follows that $\mathcal{S}_a^{\mathfrak{s}''}(M)\iso i_!i^*\mathcal{S}_a^{\mathfrak{s}''}(M)$ for $a\in W_{\mathbf{L}}$. By base change we have $i_!\mathcal{A}_a(M)\iso\mathcal{T}^!_{\mathfrak{s}_0,\mathfrak{s}''}\mathcal{S}_a^{\mathfrak{s}''}(M)$. A wall that separates $C''$ and $\varphi C_0$ is the kernel of a root of $\mathbf{L}$. Hence it does not separate $\varphi C_0$ and $\varphi C$, because both chambers lie in $C_{\mathbf{L}}$. By Lemma~\ref{g1:inv} we have $\mathcal{Z}''\iso\mathcal{T}^*_{\mathfrak{s}'',\mathfrak{s}_0}\mathcal{T}^*_{\mathfrak{s}_0,\mathfrak{s}(C)}\mathcal{S}_y^{\mathfrak{s}(C)}(kT_y)$. This proves the isomorphism by adjunction. Each of the two pairs $\mathfrak{t}$ agrees with $\mathfrak{s}''$ and with $\mathfrak{s}(C)$ in one component. By Lemma~\ref{g1:inv} and by adjunction
\begin{equation*}
\RHom(\mathcal{S}_a^{\mathfrak{s}''}(M),\mathcal{Z}'')\iso\RHom(\mathcal{T}^!_{\mathfrak{t},\mathfrak{s}''}\mathcal{S}_a^{\mathfrak{s}''}(M),\mathcal{T}^*_{\mathfrak{t},\mathfrak{s}(C)}\mathcal{S}_y^{\mathfrak{s}(C)}(kT_y)).
\end{equation*}
By Lemma~\ref{g1:above}(i) the first argument is an extension by zero from the union of the strata indexed by $b\in W$ with $a\le_{\mathfrak{t}}b$. By the triangles for open and closed subsets and Lemma~\ref{g1:above}(ii) only the strata with $b\le_{\mathfrak{t}}y$ can contribute. Hence $a\le_{\mathfrak{t}}y$ if the complex is nonzero. If $a=y$, then only the stratum indexed by $y$ can contribute. This stratum is closed in the union of the strata with $a\le_{\mathfrak{t}}b$, and by Lemma~\ref{g1:above}(i) the restriction of the first argument to it, extended by zero, is isomorphic to $\mathcal{S}_y^{\mathfrak{t}}(M)$. The isomorphism for $a=y$ now follows from Lemma~\ref{g1:above}(ii).

\proofstep{If $\mathcal{Z}\ne0$, then $F(\mathfrak{d})=\mathfrak{d}$. Consequently, $Q_{\mathfrak{d}}=0$ if $F(\mathfrak{d})\neq\mathfrak{d}$.}
Suppose that $\mathcal{Z}\ne0$. We apply Step~1 with $v=1$. Then $\mathfrak{s}''=\mathfrak{s}_0$ and $i^!\mathcal{Z}''=\mathcal{Z}$. As in the proof of Lemma~\ref{g1:pieces}(i), the objects $i^*\mathcal{S}_a^{\mathfrak{s}_0}(M)$ for $a\in W_{\mathbf{L}}$ and $M\in\Db(kT_a)$ generate $\Db(\mathbf{O}/\mathbf{J}_{\mathfrak{s}_0})$. Thus for some such $a$ and $M$ the complex $\RHom(\mathcal{S}_a^{\mathfrak{s}_0}(M),\mathcal{Z}'')\iso\RHom(i^*\mathcal{S}_a^{\mathfrak{s}_0}(M),\mathcal{Z})$ is not $0$. Hence $a\le_{\mathfrak{t}}y$ for $\mathfrak{t}=(C,\varphi C_0)$ and for $\mathfrak{t}=(C_0,\varphi C)$. We apply Lemma~\ref{g1:order} to $\omega$ and $\varphi\rho$ for the first pair and to $\rho$ and $\varphi\omega$ for the second pair. As $a$ fixes $\rho$ and $\varphi\rho$, we obtain from~\eqref{g1:omega} that
\begin{equation*}
(\omega,\varphi\rho)\ge(\omega,y\varphi\rho)=(\varphi\omega^-,\varphi\rho)=(\omega^-,\rho),\qquad(\rho,\varphi\omega)\ge(\rho,y\varphi\omega)=(\rho,\omega^+).
\end{equation*}
The sum of the left sides is $(\omega,(\varphi+\varphi^{-1})\rho)=\kappa(\omega,\rho)$, and the sum of the right sides is $(\omega^-+\omega^+,\rho)=\kappa(\omega,\rho)$. Hence equality holds in both cases. By Lemma~\ref{g1:order} for the first pair and by~\eqref{g1:stab} we have $y\in W_\omega aW_{\mathbf{L}}$. Therefore $F(z)\rho=\varphi\omega^-=y^{-1}\omega\in W_{\mathbf{L}}\omega=W_{\mathbf{L}}z\rho$, and $F(z)\in W_{\mathbf{L}}zW_{\mathbf{L}}$. This proves the first assertion, and the second one follows, because $Q_{\mathfrak{d}}$ has a filtration by the quotients $Q_z$. Hence we may omit the double cosets $\mathfrak{d}$ with $F(\mathfrak{d})\neq\mathfrak{d}$ from the filtration. In the remaining steps we suppose that $F(\mathfrak{d})=\mathfrak{d}$.

\proofstep{Let $\lambda$ be an element of the closure of $C$, let $v\in W_{\mathbf{L}}$ with $v^{-1}\lambda=y^{-1}\lambda$, let $W'$ be the stabiliser of $\lambda$ in $W_{\mathbf{L}}$, and suppose that $v$ has minimal length in $W'v$. Then $Q_z$ belongs to the triangulated subcategory of $\Db(kL)$ generated by the complexes $V_a(M)$ with $a\in W'v$ and $M\in\Db(kT_a)$. If $v=y$ and $W'=1$, then $Q_z\iso V_y[d(C_0,y\varphi C_0)-d(C_0,x\varphi C_0)]$.}
We use the notation of Step~1. Let $a=a_1v$ with $a_1\in W'$ and let $M\in\Db(kT_a)$. Since $\lambda\in\overline{C}_{\mathbf{L}}$, the group $W'$ is generated by simple reflections of $W_{\mathbf{L}}$ with respect to $\mathbf{B}_{\mathbf{L}}$. By the minimality of $\ell(v)$ we have $\ell(a)=\ell(a_1)+\ell(v)$. As $aC''=a_1\varphi C_0$, we obtain by~\eqref{g1:len}
\begin{equation*}
d(C_0,a\varphi C_0)=d(C_0,\varphi C_0)+\ell(a_1)+\ell(v)=d(C_0,aC'')+d(aC'',a\varphi C_0).
\end{equation*}
Hence $\mathcal{A}_a(M)\iso i^*\mathcal{S}_a^{\mathfrak{s}_0}(M)$ by Lemma~\ref{g1:above}(iii).

Let $\mu\in C''$, $b\in W_{\mathbf{L}}\setminus W'v$ and $N\in\Db(kT_b)$. As $\lambda\in\overline{C}_{\mathbf{L}}$ and $v\mu\in\varphi C_0\subseteq C_{\mathbf{L}}$, we can apply Lemma~\ref{g1:order} in $\mathbf{L}$ to the pair $(C_{\mathbf{L}},C_{\mathbf{L}})$, the elements $\lambda$ and $v\mu$ and the relation $1\le bv^{-1}$. We obtain
\begin{equation*}
 (\lambda,b\mu)<(\lambda,v\mu)=(\lambda,y\mu)=(\lambda,a\mu).
\end{equation*}
Indeed $(\lambda,b\mu)=(\lambda,v\mu)$ would imply $bv^{-1}\in W'$, since $v\mu$ has trivial stabiliser. The two equalities hold because $y^{-1}\lambda=v^{-1}\lambda=a^{-1}\lambda$. Thus $b\not\le_{(C,C'')}y$ by Lemma~\ref{g1:order} in $\mathbf{G}$, and $\RHom(\mathcal{A}_b(N),\mathcal{Z})=0$ by Step~1.

Since $a$ and $b$ fix $\rho$, we also have
\begin{equation*}
 (\rho+\eta\lambda,b\mu)<(\rho+\eta\lambda,a\mu)\qquad(\eta>0).
\end{equation*}
Every root that is positive on $C_0$ and is not a root of $\mathbf{L}$ is positive on $\rho$. As $\lambda\in\overline{C}_{\mathbf{L}}$, it follows that $\rho+\eta\lambda$ lies in the closure of $C_0$ for sufficiently small $\eta>0$. Hence $b\not\le_{\mathfrak{s}''}a$ by Lemma~\ref{g1:order}. By Step~1 we have $i_!\mathcal{A}_b(N)\iso\mathcal{T}^!_{\mathfrak{s}_0,\mathfrak{s}''}\mathcal{S}_b^{\mathfrak{s}''}(N)$, and we have $i_!\mathcal{A}_a(M)\iso\mathcal{S}_a^{\mathfrak{s}_0}(M)$, since $\mathbf{G}_a(\mathfrak{s}_0)$ is contained in $\mathbf{O}$. Hence by adjunction and Lemma~\ref{g1:above}(ii) we obtain
\begin{equation*}
\RHom(\mathcal{A}_b(N),\mathcal{A}_a(M))\iso\RHom(\mathcal{S}_b^{\mathfrak{s}''}(N),\mathcal{T}^*_{\mathfrak{s}'',\mathfrak{s}_0}\mathcal{S}_a^{\mathfrak{s}_0}(M))=0.
\end{equation*}

As $W'$ is generated by simple reflections of $W_{\mathbf{L}}$, the set $\mathbf{P}'=\mathbf{B}_{\mathbf{L}}W'\mathbf{B}_{\mathbf{L}}$ is a parabolic subgroup of $\mathbf{L}$. Let $j$ be the inclusion into $\mathbf{O}$ of $\pi^{-1}(\mathbf{P}'\dot{v}\mathbf{B}_{\mathbf{L}})$, the locally closed union of the strata for $\mathfrak{s}_0$ indexed by $W'v$. The image of $j_!$ is generated by the $\mathcal{A}_a(M)$ for $a\in W'v$. Let $\mathcal{H}$ be a cone of $j_!j^!\mathcal{Z}\to\mathcal{Z}$. We have $\RHom(\mathcal{A}_b(N),\mathcal{H})=0$ for $b\in W'v$ by adjunction and for $b\in W_{\mathbf{L}}\setminus W'v$, since then $\RHom(\mathcal{A}_b(N),\mathcal{Z})=0$ and $\RHom(\mathcal{A}_b(N),\mathcal{A}_a(M))=0$ for all $a\in W'v$ and $M\in\Db(kT_a)$. To show that the objects $\mathcal{A}_b(N)$ for $b\in W_{\mathbf{L}}$ and $N\in\Db(kT_b)$ generate $\Db(\mathbf{O}/\mathbf{J}_{\mathfrak{s}_0})$, we argue by descending induction on $b$ for $\le_{\mathfrak{s}_0}$. By Lemma~\ref{g1:above}(i) the object $\mathcal{A}_b(N)$ is extended by zero from the union of the strata in $\mathbf{O}$ indexed by $c\ge_{\mathfrak{s}_0}b$. In this union the stratum indexed by $b$ is closed. In the triangle for this stratum and its open complement, the term from the complement belongs by induction to the subcategory generated by the $\mathcal{A}_c(M)$ and the term from the closed stratum is $i^*\mathcal{S}_b^{\mathfrak{s}_0}(N)$. Hence $\mathcal{H}=0$ and $\mathcal{Z}$ belongs to the image of $j_!$. If $v=y$ and $W'=1$, then $\mathcal{A}_y$ is an equivalence onto this image. Therefore $\mathcal{Z}\iso\mathcal{A}_y(kT_y)$ by Step~1 and Yoneda's lemma. Now apply Lemma~\ref{g1:pieces}(i).

\proofstep{Assertion \textup{(i)} holds.}
Suppose that $\mathfrak{d}\subseteq\Norm_W(W_{\mathbf{L}})$. Then $\mathfrak{d}=W_{\mathbf{L}}z$. By~\eqref{g1:stab} the roots of $\mathbf{L}$ are the roots $\alpha$ with $s_\alpha\in W_{\mathbf{L}}$. Hence they are permuted by $\Norm_W(W_{\mathbf{L}})$. For $w\in\mathfrak{d}$ it follows that $\dot{w}$ normalises $\mathbf{L}$ and that $\mathbf{B}_{wC_0}\cap\mathbf{L}=\dot{w}\mathbf{B}_{\mathbf{L}}\dot{w}^{-1}$. Hence $z$ is the only element $w$ of $\mathfrak{d}$ with ${}^w\mathbf{B}_{\mathbf{L}}=\mathbf{B}_{\mathbf{L}}$, and $Q_{\mathfrak{d}}=Q_z$. As $F(\mathbf{B}_{\mathbf{L}})=\mathbf{B}_{\mathbf{L}}$, the element $F(z)$ of $\mathfrak{d}$ has the same property. Therefore $F(z)=z$, and $y=zxz^{-1}$ lies in $W_{\mathbf{L}}$. We apply Step~3 to an element $\lambda$ of $C$ and to $v=y$. As $W'=1$, we obtain $Q_{\mathfrak{d}}\iso V_y[\ell(y)-\ell(x)]$ from~\eqref{g1:len}. The shift is $0$, because conjugation by $z$ stabilises $\mathbf{B}_{\mathbf{L}}$ and preserves $\ell$.

\proofstep{Assertion \textup{(ii)} holds.}
Suppose that $\mathfrak{d}\not\subseteq\Norm_W(W_{\mathbf{L}})$. As $F(\mathfrak{d})=\mathfrak{d}$, we have $y^{-1}\omega=F(z)\rho\in W_{\mathbf{L}}\omega$ by~\eqref{g1:omega}. The elements $a\in W_{\mathbf{L}}$ with $aF(z)\rho=\omega$ form a coset $W'v$, where $W'$ is the stabiliser of $\omega$ in $W_{\mathbf{L}}$ and we choose $v$ of minimal length. By Step~3 with $\lambda=\omega$ and the filtration of $Q_{\mathfrak{d}}$, it suffices to show for every $a\in W'v$ and $M\in\Db(kT_a)$ that $V_a(M)$ is isomorphic to one of the complexes $R_{\mathbf{D},\rho'}^{\mathbf{L}}(N)$ in (ii).

Fix such an $a$. By the Lang--Steinberg theorem choose $l\in\mathbf{L}$ with $l^{-1}F(l)=\dot{a}$. As $z^{-1}aF(z)$ fixes $\rho$, it belongs to $W_{\mathbf{L}}$. Hence $h=l\dot{z}$ satisfies $h^{-1}F(h)\in\mathbf{L}$. Applying the Lang--Steinberg theorem in $\mathbf{L}$ gives $l'\in\mathbf{L}$ with $l'^{-1}F(l')=h^{-1}F(h)$. Therefore $g=hl'^{-1}\in G$. Let $\rho'={}^l\omega$. By~\eqref{g2:intersect},
\begin{equation*}
\mathbf{D}=\Cent_{\mathbf{L}}(\rho')=\mathbf{L}\cap{}^h\mathbf{L}=\mathbf{L}\cap{}^g\mathbf{L}.
\end{equation*}
Thus $\mathbf{D}$ is $F$-stable. If $\mathbf{D}=\mathbf{L}$, then ${}^h\mathbf{L}=\mathbf{L}$ by connectedness and equality of dimensions. Hence $\dot{z}$ normalises $\mathbf{L}$ and $z$ normalises $W_{\mathbf{L}}$, a contradiction.

The torus ${}^l\mathbf{T}$ is $F$-stable, and conjugation by $l$ carries $a\varphi$ to $q^{-1}F$ on $Y({}^l\mathbf{T})_{\RR}$. Since $z^{-1}aF(z)$ fixes $\varphi\rho$, we have $a\varphi\omega=\omega^+$. Also $(a\varphi)^{-1}\omega=\varphi^{-1}F(z)\rho=\omega^-$, since $a^{-1}\omega=F(z)\rho$, see~\eqref{g1:omega}. Thus $(a\varphi+(a\varphi)^{-1})\omega=\kappa\omega$. As the roots of $\mathbf{D}$ vanish on $\rho'$, we have $\rho'\in Y(\Zent^\circ(\mathbf{D}))_{\RR}$, and $(\mathbf{D},\rho')$ is a Levi pair in $\mathbf{L}$ that satisfies~\eqref{g2:eigen} for $\kappa$.

Choose $\mu\in C$ and let $\mu'={}^l\mu$. Then $({}^l\mathbf{T},\mu')$ is a Levi pair in $\mathbf{D}$. For sufficiently small $\eta>0$ let $\rho''=\rho'+\eta\mu'$. Since $\omega+\eta\mu\in C\subseteq C_{\mathbf{L}}$, we have $\mathbf{U}_{\mathbf{L}}(\rho'')={}^l\mathbf{U}_{\mathbf{L}}$. Thus right multiplication by $l^{-1}$ gives an isomorphism from the variety defining $V_a$ to $\mathbf{Y}_{\mathbf{L}}(\rho'')$. It is equivariant for the isomorphism $T_a\to({}^l\mathbf{T})^F$ given by conjugation by $l$. We regard $M$ as a complex of $k({}^l\mathbf{T})^F$-modules through this isomorphism. Hence by Lemma~\ref{g2:trans}(ii) we have
\begin{equation*}
V_a(M)\iso R_{{}^l\mathbf{T},\rho''}^{\mathbf{L}}(M)\iso R_{\mathbf{D},\rho'}^{\mathbf{L}}\bigl(R_{{}^l\mathbf{T},\mu'}^{\mathbf{D}}(M)\bigr).
\end{equation*}
This proves (ii).
\end{proof}

\section{Groups of Lie type at good primes}

We use the notation of Section~\ref{g2:levi}. Theorem~\ref{g2:main} is a criterion for~\eqref{eq:strong} in terms of the adapted Levi subgroups of Definition~\ref{g2:adapted}. For $\mathbf{G}$, $F$ and $G$ as in Definition~\ref{g3:set}, we apply this criterion in Theorem~\ref{g3:good} to all blocks of $kG$ with abelian defect groups if $p$ is odd and good for $\mathbf{G}$. Proposition~\ref{g3:central} treats the blocks of central quotients of $G$ that have abelian defect groups.

\subsection{Endomorphism complexes}

\begin{lemma}\label{g2:free}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $\mathbf{H}$ be an $F$-stable connected reductive subgroup of $\mathbf{G}$, let $\kappa\in\RR$, and let $(\mathbf{L},\rho)$ be a Levi pair in $\mathbf{H}$ that satisfies~\eqref{g2:eigen} for $\kappa$. Let the functor $R=R_{\mathbf{L},\rho}^{\mathbf{H}}$, the group $W_{\mathbf{L}}$ and the complexes $V_x$ with $x\in W_{\mathbf{L}}$ be as in Section~\textup{\ref{g2:levi}}. We write $V=\bigoplus_{x\in W_{\mathbf{L}}}V_x$ and $N=\Norm_H(\mathbf{L})$. Let $X$ be a perfect complex of $kL$-modules that is not acyclic. Suppose that for every Levi pair $(\mathbf{D},\rho')$ in $\mathbf{L}$ that satisfies~\eqref{g2:eigen} for $\kappa$ and for which $\mathbf{D}=\mathbf{L}\cap{}^h\mathbf{L}\neq\mathbf{L}$ for some $h\in H$, we have $\RHom_{kL}(X,R_{\mathbf{D},\rho'}^{\mathbf{L}}(X'))=0$ for all $X'\in\Db(kD)$. Then the following hold.
\begin{enumerate}
\item We have $\via{n}{V}\iso V$ for all $n\in N$. The complex $\RHom_{kH}(R(X),R(V))$ has a filtration with $|N:L|$ quotients, all isomorphic to $\RHom_{kL}(X,V)$.
\item Let $A$ be a finite dimensional symmetric local $k$-algebra and let $Y$ be a perfect complex of left $A$-modules isomorphic to $\RHom_{kL}(X,V)$ in $\Db(k)$. Let $\Theta$ be a bounded complex of finitely generated projective right $A$-modules. If $\RHom_{kH}(R(X),R(V))$ has a direct summand isomorphic in $\Db(k)$ to the direct sum of $m\ge1$ copies of $\Theta\otimes_AY$, then there is an integer $s\ge0$ with $ms\le|N:L|$ such that $\Theta$ is isomorphic in the derived category to $A^s$ in degree $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By \cite[Proposition~4.1.11(i)]{DM20} the restriction of $F$ to $\mathbf{H}$ is a Steinberg endomorphism of $\mathbf{H}$ with the same number $q$ and the same maps $\varphi$. Hence Theorem~\ref{g1:main} holds for $\mathbf{H}$ in place of $\mathbf{G}$. Let $\mathbf{T}$ and $\mathbf{B}_{\mathbf{L}}$ be the groups that are chosen in Section~\ref{g2:levi} in the definition of $W_{\mathbf{L}}$ and the complexes $V_x$, let $W=\Norm_{\mathbf{H}}(\mathbf{T})/\mathbf{T}$, and let $W_0=\Norm_W(W_{\mathbf{L}})$. By \cite[Corollary~12.11]{MT11} there is a natural isomorphism from $\Norm_{\mathbf{H}}(\mathbf{L})/\mathbf{L}$ to $W_0/W_{\mathbf{L}}$. It commutes with $F$, since $\mathbf{T}$ is $F$-stable. Hence, by the Lang--Steinberg theorem \cite[Theorem~4.2.9]{DM20} for $\mathbf{L}$,
\begin{equation*}
 N/L\iso(\Norm_{\mathbf{H}}(\mathbf{L})/\mathbf{L})^F\iso(W_0/W_{\mathbf{L}})^F.
\end{equation*}
Therefore there are exactly $|N:L|$ double cosets $\mathfrak{d}$ as in Theorem~\ref{g1:main}(i) for $\mathbf{H}$. For each of them let $w$ be the element of $\mathfrak{d}$ with ${}^w\mathbf{B}_{\mathbf{L}}=\mathbf{B}_{\mathbf{L}}$. By Theorem~\ref{g1:main}(i) we have $F(w)=w$. Hence by the Lang--Steinberg theorem for $\mathbf{T}$ there is a representative $n\in\Norm_H(\mathbf{T})$ of $w$. Conjugation by $n$ preserves $\mathbf{B}_{\mathbf{L}}$ and carries the variety defining $V_x$ to that for $wxw^{-1}$ with representative $n\dot{x} n^{-1}$. Hence $\via{n}{V_x}\iso V_{wxw^{-1}}$, and therefore $\via{n}{V}\iso V$. The same isomorphism holds with any element of $nL$ in place of $n$, since inner automorphisms of $L$ preserve the isomorphism class of $V$.

Let ${}^*\!R={}^*\!R_{\mathbf{L},\rho}^{\mathbf{H}}$. By adjunction we have $\RHom_{kH}(R(X),R(V))\iso\RHom_{kL}(X,{}^*\!RRV)$. By Theorem~\ref{g1:main} the double cosets occur in the same order in the filtrations of ${}^*\!RRV_x$ for all $x$. Hence the direct sum over $x$ of these filtrations is a filtration of ${}^*\!RRV$ whose quotients are the direct sums over $x$ of the quotients for one double coset. We apply $\RHom_{kL}(X,-)$ to this filtration. The quotients in Theorem~\ref{g1:main}(ii) give zero by hypothesis. Each of the others gives $\RHom_{kL}(X,V)$ by the permutation $x\mapsto wxw^{-1}$, and there are $|N:L|$ of them by the isomorphism $N/L\iso(W_0/W_{\mathbf{L}})^F$. This proves (i).

(ii) We may assume $\Theta\ne0$ in the derived category, and $Y\ne0$ by~\eqref{g2:generate}. Represent $\Theta$ and $Y$ by bounded complexes of finite free modules whose differentials have entries in $\rad(A)$. Let $a,b$ and $c,d$ be their respective lowest and highest nonzero degrees. The cohomology of $\Theta\otimes_A Y$ is nonzero in degrees $a+c$ and $b+d$. Indeed the first differential is zero on the socle of each copy of $A$ since $\rad(A)\soc(A)=\soc(A)\rad(A)=0$, and the image of the last differential lies in the sum of the radicals. By~(i) and the hypothesis on $Y$ the cohomology of $\RHom_{kH}(R(X),R(V))$ and of its direct summand $\Theta\otimes_AY$ vanishes outside the degrees from $c$ to $d$. Hence $a+c\ge c$ and $b+d\le d$. Thus $a=b=0$ and $\Theta\iso A^s$ for some $s\ge1$. The direct summand in (ii) has the cohomology of $ms$ copies of $Y$. The long exact cohomology sequences of the filtration in (i) now imply
\begin{equation*}
 ms\dim_k H^\bullet(Y)\le |N:L|\dim_k H^\bullet(Y),
\end{equation*}
as required.
\end{proof}

\subsection{Blocks with trivial inertial quotient}

\begin{lemma}\label{g2:subgroup}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $G$ be a finite group, let $b$ be a block of $kG$ with an abelian defect group $P$, let $(P,e)$ be a maximal $b$-Brauer pair, and let $L$ be a subgroup of $G$ that contains $\Cent_G(P)$. Then there is exactly one block $f$ of $kL$ with $\br_P(f)e=e$, and $(P,e)$ is a maximal $f$-Brauer pair.
\end{lemma}

\begin{proof}
The elements $\br_P(f)$, where $f$ runs through the blocks of $kL$, are orthogonal central idempotents of $k\Cent_G(P)$ with sum $1$. Hence there is exactly one $f$ with $\br_P(f)e=e$. By \cite[Theorem~6.3.7]{Linck18} the $f$-Brauer pair $(P,e)$ is contained in a maximal $f$-Brauer pair $(D,e')$. This is also a $b$-Brauer pair by \cite[Remark~6.3.8]{Linck18}. By Lemma~\ref{lem:pairs}(v) the group $D$ is conjugate in $G$ to a subgroup of $P$. As $P\le D$, we have $D=P$. Hence $(P,e)$ is a maximal $f$-Brauer pair.
\end{proof}

\begin{lemma}\label{g2:nilpotent}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $L$ be a finite group, let $\beta$ be a block of $kL$ with an abelian defect group $P$, and let $(P,e)$ be a maximal $\beta$-Brauer pair with $\Norm_L(P,e)=\Cent_L(P)$. Then~\eqref{eq:strong} holds for $\beta$, and $kL\beta$ is isomorphic to a matrix algebra over $kP$. In particular all primitive idempotents of $kL\beta$ are conjugate in $kL\beta$, every primitive idempotent $i$ of $kL\beta$ satisfies $ikLi\iso kP$ and $kLikL=kL\beta$, and $\beta$ has only one irreducible Brauer character.
\end{lemma}

\begin{proof}
As the inertial quotient of $\beta$ is trivial, condition~\eqref{eq:strong} holds for $\beta$ by Corollary~\ref{cor:cyclic}. By~\cite[(1.ex.3)]{BP80} the block $\beta$ is nilpotent. Since $P$ is abelian, $kL\beta$ is isomorphic to a matrix algebra over $kP$. This follows from an observation of Dade in~\cite[p.~120]{BP80}, or directly from Puig's theorem~\cite[(1.4.1)]{Puig88}.
\end{proof}

\subsection{The vanishing theorem}\label{g2:van}

Let $\OO$ be the ring of Witt vectors of $k$, let $K$ be its field of fractions, let $\overline{K}$ be an algebraic closure of $K$, and let $\overline{\QQ}_p$ be the algebraic closure of $\QQ_p$ in $\overline{K}$. For a finite group $J$ let $\Irr(J)$ be the set of the characters of the simple $\overline{K}J$-modules. Their values lie in $\overline{\QQ}_p$. Every block $b$ of $kJ$ is the image of exactly one block of $\OO J$, and $\Irr(b)$ is the set of all $\chi\in\Irr(J)$ that belong to this block of $\OO J$. We say that $b$ \emph{contains} these characters.

Assume Hypothesis~\ref{g1:base}. Let $\mathbf{L}$ be an $F$-stable connected reductive subgroup of $\mathbf{G}$, and let $(\mathbf{D},\rho)$ be a Levi pair in $\mathbf{L}$. Let $\tau(l,d)$ be the alternating sum of the traces of $(l,d)\in L\times D$ on the cohomology groups with compact support of $\mathbf{Y}_{\mathbf{L}}(\rho)$ with coefficients in $\overline{\QQ}_p$. For a class function $\chi$ on $L$ with values in $\overline{\QQ}_p$ and $d\in D$ let
\begin{equation}\label{g2:formula}
{}^*\!R_{\mathbf{D},\rho}^{\mathbf{L}}(\chi)(d)=\frac{1}{|L|}\sum_{l\in L}\tau(l^{-1},d^{-1})\chi(l).
\end{equation}
This map and its adjoint $R_{\mathbf{D},\rho}^{\mathbf{L}}$ for the usual scalar products map characters to virtual characters. We write $g_p$ and $g_{p'}$ for the $p$-part and the $p'$-part of an element $g$ of a finite group.

Let $(\mathbf{L}^*,F^*)$ be in duality with $(\mathbf{L},F)$. For an $F$-stable maximal torus $\mathbf{T}$ of $\mathbf{L}$ and a linear character $\vartheta$ of $\mathbf{T}^F$ let $R_{\mathbf{T}}(\vartheta)$ be the corresponding Deligne--Lusztig character of $L$. By \cite[Propositions~11.1.14 and~11.1.16]{DM20} the pair $(\mathbf{T},\vartheta)$ determines a semisimple element $s$ of $\mathbf{L}^{*F^*}$ up to conjugation, and $s$ has the same order as $\vartheta$. The \emph{rational Lusztig series} of $s$ consists of all irreducible constituents of the characters $R_{\mathbf{T}}(\vartheta)$ for the pairs corresponding to $s$. These series form a partition of $\Irr(L)$ by \cite[Proposition~12.4.4]{DM20}.

\begin{theorem}\label{g2:vanishing}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $\mathbf{L}$ be an $F$-stable connected reductive subgroup of $\mathbf{G}$, let $\beta$ be a block of $kL$ with an abelian defect group $P$, and let $(P,e)$ be a maximal $\beta$-Brauer pair with $\Norm_L(P,e)=\Cent_L(P)$. Let $\kappa\in\RR$, and let $(\mathbf{D},\rho)$ be a Levi pair in $\mathbf{L}$ that satisfies~\eqref{g2:eigen} for $\kappa$. We use the induction functor $R_{\mathbf{D},\rho}^{\mathbf{L}}$ of Section~\textup{\ref{g2:levi}}. Suppose that some $p$-element $z\in\Zent(\mathbf{D})^F$ is not conjugate in $L$ to an element of $P$. Then $\beta R_{\mathbf{D},\rho}^{\mathbf{L}}(X')=0$ in $\Db(kL)$ for all $X'\in\Db(kD)$.
\end{theorem}

\begin{proof}
\proofstep{Let $\chi$ be a class function on $L$ with values in $\overline{\QQ}_p$ whose restriction to the $p$-regular elements of $L$ is a multiple of the unique irreducible Brauer character of $\beta$ in Lemma~\ref{g2:nilpotent}. Then the class function ${}^*\!R_{\mathbf{D},\rho}^{\mathbf{L}}(\chi)$ of~\eqref{g2:formula} vanishes on all $p$-regular elements of $D$.}
For $(l,d)\in L\times D$ the number $\tau(l,d)$ in~\eqref{g2:formula} is the alternating sum of the traces of $(l_{p'},d_{p'})$ on the cohomology with compact support of the fixed points of $(l_p,d_p)$ on $\mathbf{Y}_{\mathbf{L}}(\rho)$ by \cite[(4.16)]{BDR17}. Hence $\tau(l,d)=0$ unless $l_p$ and $d_p$ are conjugate in $L$, by Lemma~\ref{g2:fixed}(i). For every Levi pair $(\mathbf{D},\rho)$ in $\mathbf{L}$ it follows from~\eqref{g2:formula} that the values of ${}^*\!R_{\mathbf{D},\rho}^{\mathbf{L}}(\chi)$ on the $p$-regular elements of $D$ depend only on the values of $\chi$ on the $p$-regular elements of $L$.

Let $\mathbf{T}$ be an $F$-stable maximal torus of $\mathbf{L}$, and let $\vartheta$ be a linear character of $\mathbf{T}^F$. If $\rho_0\in Y(\mathbf{T})_{\RR}$ and no root of $\mathbf{L}$ with respect to $\mathbf{T}$ vanishes on $\rho_0$, then $(\mathbf{T},\rho_0)$ is a Levi pair in $\mathbf{L}$ and $R_{\mathbf{T}}(\vartheta)=R_{\mathbf{T},\rho_0}^{\mathbf{L}}(\vartheta)$, see \cite[Definition~9.1.1, Proposition~9.1.6 and Definition~9.2.7]{DM20}.

Let $\chi_1$ be the character of a lift of a nonzero projective $kL\beta$-module. Its scalar product with the regular character of $L$ is $\chi_1(1)\ne0$. By \cite[Corollary~10.2.6]{DM20} the regular character is a linear combination of the $R_{\mathbf{T}}(\vartheta)$. Hence $\chi_1$ has nonzero scalar product with some $R_{\mathbf{T}}(\vartheta)$. Choose $\rho_0\in Y(\mathbf{T})_{\RR}$ on which no root of $\mathbf{L}$ with respect to $\mathbf{T}$ vanishes. For the pair $(\mathbf{T},\rho_0)$ and $(l,t)\in L\times\mathbf{T}^F$ the trace $\tau(l,t)$ vanishes unless $l_p$ and $t_p$ are conjugate in $L$. As $\chi_1$ vanishes on elements of order divisible by $p$, the adjoint of $R_{\mathbf{T}}$ maps $\chi_1$ to a class function supported on the $p$-regular elements of $\mathbf{T}^F$. Thus this scalar product is unchanged if we replace $\vartheta$ by its $p'$-part. It follows that some $\chi_0\in\Irr(\beta)$ lies in the rational Lusztig series of an element $s$ of order prime to $p$.

Let $\psi={}^*\!R_{\mathbf{D},\rho}^{\mathbf{L}}(\chi_0)$, and let $\mathbf{D}^*$ be an $F^*$-stable Levi subgroup of $\mathbf{L}^*$ in duality with $\mathbf{D}$. Let $\mu$ be an irreducible constituent of $\psi$ in the rational Lusztig series of $t\in\mathbf{D}^{*F^*}$. By adjunction $\chi_0$ is a constituent of $R_{\mathbf{D},\rho}^{\mathbf{L}}(\mu)$. By \cite[Remarque~11.3 and Th\'eor\`eme~11.4]{BR03} for coefficients in a field of characteristic $0$ all constituents of this virtual character lie in the rational Lusztig series of $t$ for $L$. Thus $t$ is conjugate to $s$ in $\mathbf{L}^{*F^*}$. Therefore $\mu$ occurs in a Deligne--Lusztig character of $D$ for an $F$-stable maximal torus $\mathbf{T}'$ of $\mathbf{D}$ and a character $\vartheta'$ of $\mathbf{T}'^F$ of order prime to $p$. As $z\in\mathbf{T}'^F$ and $(z,z)$ acts trivially on the variety defining this character, $z$ acts as $\vartheta'(z)=1$ in every representation with character $\mu$.

Let $x$ be a $p$-regular element of $D$. Then $\psi(x)=\psi(zx)$. In~\eqref{g2:formula} for $d=zx$ only elements $l$ with $l_p$ conjugate to $z$ in $L$ can contribute. For all such $l$ we have $\chi_0(l)=0$ by the hypothesis on $z$ and \cite[Corollary~5.9]{Nav98}. Thus $\psi(x)=0$. On the $p$-regular elements of $L$ the character $\chi_0$ is a positive multiple of the unique irreducible Brauer character of $\beta$. Hence $\chi$ agrees there with a scalar multiple of $\chi_0$. For $d=x$ only $p$-regular elements $l$ contribute to~\eqref{g2:formula}, and the assertion follows.

\proofstep{We have $\beta R_{\mathbf{D},\rho}^{\mathbf{L}}(X')=0$ in $\Db(kL)$ for all $X'\in\Db(kD)$.}
We argue by induction on $\dim\mathbf{D}$. Let $R=R_{\mathbf{D},\rho}^{\mathbf{L}}$ and ${}^*\!R={}^*\!R_{\mathbf{D},\rho}^{\mathbf{L}}$, let $i$ be a primitive idempotent of $kL\beta$, let $A=ikLi$, and let $X={}^*\!R(kLi)$, a perfect complex of $kD$-modules. By Lemma~\ref{g2:nilpotent} the algebra $A\iso kP$ is symmetric and local, and multiplication by $i$ is an equivalence from the category of $kL\beta$-modules to the category of $A$-modules. For $X'\in\Db(kD)$ we have by adjunction
\begin{equation}\label{g2:adj}
iR(X')\iso\RHom_{kL}(kLi,R(X'))\iso\RHom_{kD}(X,X').
\end{equation}
Hence it suffices to show that $X=0$ in $\Db(kD)$. We suppose that $X\ne0$ and apply Lemma~\ref{g2:free} to the pair $(\mathbf{D},\rho)$ in $\mathbf{L}$ and to $X$. Let $(\mathbf{D}',\rho')$ be a Levi pair in $\mathbf{D}$ that satisfies~\eqref{g2:eigen} for $\kappa$, and suppose that $\mathbf{D}'\neq\mathbf{D}$. A maximal torus of $\mathbf{D}'$ is a maximal torus of $\mathbf{D}$ and contains $\Zent(\mathbf{D})$. Hence $z\in\Zent(\mathbf{D}')^F$, and the hypothesis on $z$ still holds. By~\eqref{g2:adj}, Lemma~\ref{g2:trans} and induction
\begin{equation*}
\RHom_{kD}(X,R_{\mathbf{D}',\rho'}^{\mathbf{D}}(X''))\iso iR_{\mathbf{D}',\rho+a\rho'}^{\mathbf{L}}(X'')=0
\end{equation*}
for sufficiently small $a>0$ and all $X''\in\Db(kD')$. This is the hypothesis of Lemma~\ref{g2:free}. Let $W_{\mathbf{D}}$ and $V_x$ for $x\in W_{\mathbf{D}}$ be as in Section~\ref{g2:levi} for the Levi pair $(\mathbf{D},\rho)$ in $\mathbf{L}$. For $V=\bigoplus_{x\in W_{\mathbf{D}}}V_x$ the complex $Y=iR(V)$ of $A$-modules is perfect and isomorphic to $\RHom_{kD}(X,V)$. Let $X_0$ be a bounded complex of free $A$-modules of finite rank that is isomorphic to $iR(X)$ in $\Db(A)$, and let $\Theta=\Hom_A(X_0,A)$. Then
\begin{equation*}
\Theta\otimes_AY\iso\RHom_A(iR(X),iR(V))\iso\RHom_{kL}(\beta R(X),\beta R(V)),
\end{equation*}
and this is a direct summand of $\RHom_{kL}(R(X),R(V))$. By Lemma~\ref{g2:free}(ii) with one copy the complex $\Theta$ is isomorphic to a free module in degree $0$. Hence there is $m\ge0$ such that $iR(X)\iso A^m$ in degree $0$. By~\eqref{g2:adj} the complex $\RHom_{kD}(X,X)$ has cohomology only in degree $0$, and $\dim_k H^0(\RHom_{kD}(X,X))=m|P|$. As the identity of $X$ is not $0$, we have $m>0$.

Choose a finite extension of $\QQ_p$ in $\overline{\QQ}_p$ that is a splitting field for $L$ and $D$ and whose residue field contains the coefficients of $i$, and let $\OO_1$ be its ring of integers. By completeness $i$ lifts to an idempotent $\hat{i}\in\OO_1 L$. Let $\chi_1$ be the character of $\OO_1 L\hat{i}$. By~\cite[Theorem~3.5]{Rickard94} and extension of scalars from $\ZZ_p$ to $\OO_1$ there is a bounded complex $\widehat{\mathcal{C}}$ of $\OO_1[L\times D]$-modules with $\OO_1$-free terms that has the following two properties. Its reduction, with scalars extended to $k$, is homotopy equivalent to $\mathcal{C}_{\mathbf{L}}(\rho)$. Its cohomology, with scalars extended to $\overline{\QQ}_p$, is the cohomology with compact support of $\mathbf{Y}_{\mathbf{L}}(\rho)$ with coefficients in $\overline{\QQ}_p$. Hence the alternating sum of the characters of the terms of $\widehat{\mathcal{C}}$ is the function $\tau$ in~\eqref{g2:formula}. Duality and tensoring with $\OO_1 L\hat{i}$ commute with reduction. Therefore the Brauer character of $X$, the alternating sum of the Brauer characters of its terms, is the restriction of ${}^*\!R_{\mathbf{D},\rho}^{\mathbf{L}}(\chi_1)$ to the $p$-regular elements of $D$. This restriction is zero by Step~1, since $\beta$ has only one irreducible Brauer character.

By linear independence of the irreducible Brauer characters, $X$ has zero class in the Grothendieck group of $\Db(kD)$. As $X$ is perfect, the Euler characteristic of $\RHom_{kD}(X,-)$ is finite and additive on triangles. Its value at $X$ is therefore zero, whereas we have proved that it is $m|P|>0$.
\end{proof}

\subsection{Change of the parabolic subgroup}

\begin{proposition}\label{g2:change}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $\mathbf{H}$ be an $F$-stable connected reductive subgroup of $\mathbf{G}$, let $\kappa\in\RR$, and let $(\mathbf{L},\rho)$ and $(\mathbf{L},\rho')$ be Levi pairs in $\mathbf{H}$ that satisfy~\eqref{g2:eigen} for $\kappa$. We use the complexes $\mathcal{C}_{\mathbf{H}}(\rho)$ and $\mathcal{C}_{\mathbf{H}}(\rho')$ of Section~\textup{\ref{g2:levi}}. Then $\mathcal{C}_{\mathbf{H}}(\rho)\hs\mathcal{C}_{\mathbf{H}}(\rho')$ as complexes of $k[H\times L]$-modules.
\end{proposition}

\begin{proof}
Let $\mathfrak{a}$ be the space of all $y\in Y(\Zent^\circ(\mathbf{L}))_{\RR}$ with $(\varphi+\varphi^{-1})(y)=\kappa y$, and let $\mathfrak{a}^\circ$ be the set of all $y\in\mathfrak{a}$ with $\Cent_{\mathbf{H}}(y)=\mathbf{L}$. We may assume that $\mathfrak{a}\neq0$, because otherwise $\rho=\rho'=0$. The map $\varphi$ commutes with $\varphi+\varphi^{-1}$ and therefore preserves $\mathfrak{a}$. As $\varphi$ has finite order, it is semisimple, and its eigenvalues on $\mathfrak{a}\otimes_{\RR}\CC$ are roots of unity. For such an eigenvalue $\mu$ we have $\kappa=\mu+\mu^{-1}$. Hence $|\kappa|\le2$. Let $\mathbf{T}$ be an $F$-stable maximal torus of $\mathbf{L}$, and let $\Psi$ be the set of all roots of $\mathbf{H}$ with respect to $\mathbf{T}$ that are not roots of $\mathbf{L}$. Then $\mathfrak{a}^\circ$ is the complement in $\mathfrak{a}$ of the sets on which some $\alpha\in\Psi$ vanishes. These sets are hyperplanes of $\mathfrak{a}$, because no root in $\Psi$ vanishes on $\rho\in\mathfrak{a}$. The map $\varphi$ permutes them, because $F(\mathbf{L})=\mathbf{L}$ and $\alpha\circ\varphi$ is a positive multiple of a root of $\mathbf{H}$ for every root $\alpha$ of $\mathbf{H}$. For $y\in\mathfrak{a}^\circ$ let $\mathbf{U}(y)=\mathbf{U}_{\mathbf{H}}(y)$. This group and $\mathcal{C}_{\mathbf{H}}(y)$ depend only on the component of $\mathfrak{a}^\circ$ that contains $y$. For $y,y',y''\in\mathfrak{a}^\circ$ we say that $y'$ lies between $y$ and $y''$ if there is no $\alpha\in\Psi$ whose sign on $y'$ differs both from its sign on $y$ and from its sign on $y''$.

\proofstep{Let $y,y'\in\mathfrak{a}^\circ$, and suppose that $y'$ lies between $y$ and $\varphi(y)$ and that $\varphi(y)$ lies between $y'$ and $\varphi(y')$. Then $\mathcal{C}_{\mathbf{H}}(y)\hs\mathcal{C}_{\mathbf{H}}(y')$.}
Let $\mathbf{U}=\mathbf{U}(y)$ and $\mathbf{V}=\mathbf{U}(y')$. By~\eqref{g2:sigma} we have $F(\mathbf{U})=\mathbf{U}(\varphi(y))$ and $F(\mathbf{V})=\mathbf{U}(\varphi(y'))$. Each of $\mathbf{U}$, $\mathbf{V}$, $F(\mathbf{U})$ and $F(\mathbf{V})$ is a product of its root subgroups in any order. The hypotheses for $\alpha$ and $-\alpha$ show that
\begin{equation}\label{g2:between}
\begin{gathered}
\mathbf{V}=(\mathbf{V}\cap\mathbf{U})(\mathbf{V}\cap F(\mathbf{U})),\qquad F(\mathbf{U})=(F(\mathbf{U})\cap\mathbf{V})(F(\mathbf{U})\cap F(\mathbf{V})),\\
\mathbf{U}\cap F(\mathbf{U})\le\mathbf{V},\qquad\mathbf{V}\cap F(\mathbf{V})\le F(\mathbf{U}).
\end{gathered}
\end{equation}
For $\nu\in\mathfrak{a}^\circ$ we write $\mathbf{Y}_\nu=\mathbf{Y}_{\mathbf{H}}(\nu)$. A point $g\mathbf{U}$ of $\mathbf{Y}_y$ satisfies $g\mathbf{U}\cap F(g\mathbf{U})\ne\emptyset$. Let $x$ be an element of this intersection. Then $x^{-1}F(x)\in F(\mathbf{U})\subseteq\mathbf{V}F(\mathbf{V})$ by~\eqref{g2:between}, and hence $x\mathbf{V}\in\mathbf{Y}_{y'}$. The intersection is a coset of $\mathbf{U}\cap F(\mathbf{U})$, and this group is contained in $\mathbf{V}$. Therefore $x\mathbf{V}$ does not depend on the choice of $x$, and we define $f(g\mathbf{U})=x\mathbf{V}$. The map $f\colon\mathbf{Y}_y\to\mathbf{Y}_{y'}$ is an $H\times L$-equivariant morphism. Indeed the triples $(g,u,w)$ with $g^{-1}F(g)=uw$, $u\in\mathbf{U}$, $w\in F(\mathbf{U})$ form a smooth cover of $\mathbf{Y}_y$ under the map $(g,u,w)\mapsto g\mathbf{U}$. On this cover we can take $x=gu$. The cover is obtained by base change first from $\mathbf{H}\to\mathbf{H}/\mathbf{U}$ and then from the smooth surjection $\mathbf{U}\times F(\mathbf{U})\to\mathbf{U}F(\mathbf{U})$. The multiplication map is a trivial torsor under $\mathbf{U}\cap F(\mathbf{U})$ by the root subgroup factorisation in Section~\ref{g1:position}, applied in $\mathbf{H}$. The two maps on the fibre product of the cover with itself agree since they agree on points and this fibre product is smooth over the reduced variety $\mathbf{Y}_y$. Hence the morphism descends.

The hypotheses of this step also hold for $y'$ and $\varphi(y)$ in place of $y$ and $y'$, as one sees by applying $\varphi$ to the first hypothesis on $y$ and $y'$. Let $f'\colon\mathbf{Y}_{y'}\to\mathbf{Y}_{\varphi(y)}$ be the corresponding morphism. By~\eqref{g2:between} we have $x^{-1}F(x)=vw$ with $v\in F(\mathbf{U})\cap\mathbf{V}$ and $w\in F(\mathbf{V})$. Then $xv\in x\mathbf{V}\cap F(x\mathbf{V})$, and hence
\begin{equation*}
 f'f(g\mathbf{U})=xv F(\mathbf{U})=F(g\mathbf{U}).
\end{equation*}
This composite is finite and bijective by Section~\ref{g2:levi}, since $\mathbf{Y}_y$ is the reduced inverse image of $\mathbf{Y}_{\varphi(y)}$. The hypotheses also hold for $\varphi(y)$ and $\varphi(y')$. Let $f''\colon\mathbf{Y}_{\varphi(y)}\to\mathbf{Y}_{\varphi(y')}$ be the corresponding morphism. As $f''f'$ is the map induced by $F$ on $\mathbf{Y}_{y'}$, it too is bijective. Hence $f'$ and $f$ are bijective. Moreover, $f$ is finite, since $f'f$ is finite and $f'$ is separated. The assertion of Step~1 follows from Lemma~\ref{g2:finite}.

\proofstep{The proposition holds if $\kappa\neq2$.}
If $\kappa=-2$, then $(\varphi+1)^2=0$ on $\mathfrak{a}$. Since $\varphi$ is semisimple, it acts as $-1$ on this space. Thus the hypotheses of Step~1 hold for any $y,y'\in\mathfrak{a}^\circ$. Suppose that $-2<\kappa<2$. As $\varphi^2-\kappa\varphi+1=0$ on $\mathfrak{a}$, the map $\varphi$ has no real eigenvalue on this space.

It suffices to compare two components separated by a single hyperplane. Indeed a line segment joining points of two given components can be chosen to avoid the intersections of distinct hyperplanes. Let $\ker\zeta$ be the separating hyperplane, where $\zeta$ is the restriction of a root to $\mathfrak{a}$. Choose $y_0$ in the closures of both components on no other hyperplane. Since $\zeta\circ\varphi$ is not a multiple of $\zeta$ and $\varphi$ permutes the hyperplanes, we have $\zeta(\varphi(y_0))\ne0$. Then $\zeta(\varphi^{-1}(y_0))=-\zeta(\varphi(y_0))$.

Choose points $y,y'$ in the two components sufficiently close to $y_0$, with $\zeta(y')$ of the same sign as $\zeta(\varphi(y_0))$. Then $\zeta(y')$ has the same sign as $\zeta(\varphi(y))$, and $\zeta(y)$ has the same sign as $\zeta(\varphi^{-1}(y'))$. Every root in $\Psi$ with opposite signs on $y$ and $y'$ restricts to a multiple of $\zeta$. Hence $y'$ lies between $y$ and $\varphi(y)$. Since $y$ lies between $\varphi^{-1}(y')$ and $y'$, applying $\varphi$ shows that $\varphi(y)$ lies between $y'$ and $\varphi(y')$. Thus $\mathcal{C}_{\mathbf{H}}(y)\hs\mathcal{C}_{\mathbf{H}}(y')$ by Step~1.

\proofstep{The proposition holds if $\kappa=2$.}
We have $(\varphi-1)^2=0$ on $\mathfrak{a}$. Since $\varphi$ is semisimple, it acts as $1$ on this space. By~\eqref{g2:sigma} the groups $\mathbf{U}=\mathbf{U}(\rho)$ and $\mathbf{U}'=\mathbf{U}(\rho')$ are $F$-stable. It follows from the Lang--Steinberg theorem for $\mathbf{U}$ and $\mathbf{U}'$ that $\mathbf{Y}_{\mathbf{H}}(\rho)$ and $\mathbf{Y}_{\mathbf{H}}(\rho')$ are the finite sets $H/U$ and $H/U'$. Hence the two complexes are the $(kH,kL)$-bimodules $k[H/U]$ and $k[H/U']$ in degree $0$. By \cite[Remark~6.12]{BDR17} the two Harish-Chandra induction functors $k[H/U]\otimes_{kL}-$ and $k[H/U']\otimes_{kL}-$ are naturally isomorphic, since both unipotent radicals are $F$-stable. Evaluating a natural isomorphism at $kL$ gives a $kH$-module isomorphism $k[H/U]\iso k[H/U']$ that commutes with all right multiplications by elements of $L$. Thus the two complexes are isomorphic. Dipper and Du~\cite[Main result~5.2]{DD93} proved the natural equivalence for associated parabolic subgroups of a group with a split $BN$-pair. For groups of rational points Howlett and Lehrer~\cite[Theorem~1.1]{HL94} gave an explicit bimodule isomorphism.
\end{proof}

\begin{corollary}\label{g2:twist}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $\mathbf{H}$ be an $F$-stable connected reductive subgroup of $\mathbf{G}$, let $\kappa\in\RR$, and let $(\mathbf{L},\rho)$ be a Levi pair in $\mathbf{H}$ that satisfies~\eqref{g2:eigen} for $\kappa$. Let $\sigma$ be a bijective isogeny of $\mathbf{G}$ with $\sigma F=F\sigma$, and let $(\sigma(\mathbf{L}),\rho')$ be a Levi pair in $\sigma(\mathbf{H})$ that satisfies~\eqref{g2:eigen} for $\kappa$. We use the complexes and twists of Section~\textup{\ref{g2:levi}}, with the twist by $\sigma$ given by the isomorphisms $H\to\sigma(H)$ and $L\to\sigma(L)$ induced by $\sigma$. Then $\via{\sigma}{\mathcal{C}_{\mathbf{H}}(\rho)}\hs\mathcal{C}_{\sigma(\mathbf{H})}(\rho')$ as complexes of $k[\sigma(H)\times\sigma(L)]$-modules. Moreover, for all integers $n$ the twist of $\mathcal{C}_{\mathbf{H}}(\rho)$ by the automorphisms $\sum_ga_gg\mapsto\sum_g\Frob^n(a_g)g$ of $kH$ and $kL$ is homotopy equivalent to $\mathcal{C}_{\mathbf{H}}(\rho)$.
\end{corollary}

\begin{proof}
Since $\sigma$ commutes with $F$, it commutes with $\varphi$ on cocharacters. By~\eqref{g2:sigma} the pair $(\sigma(\mathbf{L}),\sigma(\rho))$ is a Levi pair in $\sigma(\mathbf{H})$ that satisfies~\eqref{g2:eigen} for $\kappa$, and by Section~\ref{g2:levi} the isogeny $\sigma$ induces a finite bijective morphism from $\mathbf{Y}_{\mathbf{H}}(\rho)$ to $\mathbf{Y}_{\sigma(\mathbf{H})}(\sigma(\rho))$. The first assertion follows from Lemma~\ref{g2:finite} and Proposition~\ref{g2:change} for $\sigma(\mathbf{H})$. The second assertion holds, because $\mathcal{C}_{\mathbf{H}}(\rho)$ is obtained by extension of scalars from a complex over $\FF_p$.
\end{proof}

\subsection{Adapted Levi subgroups}

\begin{lemma}\label{g2:good}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $\mathbf{S}$ be an $F$-stable torus of $\mathbf{G}$, let $\mathbf{L}=\Cent_{\mathbf{G}}(\mathbf{S})$, let $\mathbf{T}$ be a maximal torus of $\mathbf{L}$, and let $\eta\in\CC$ be a root of unity. Let $Y(\mathbf{S})$ and $\varphi$ be as in Section~\textup{\ref{g2:levi}}. Suppose that every root of $\mathbf{G}$ with respect to $\mathbf{T}$ that vanishes on all $y\in Y(\mathbf{S})\otimes\CC$ with $\varphi(y)=\eta y$ vanishes on $Y(\mathbf{S})$. Then there is $\rho\in Y(\mathbf{S})_{\RR}$ such that $(\mathbf{L},\rho)$ is a Levi pair in $\mathbf{G}$ that satisfies~\eqref{g2:eigen} for $\kappa=\eta+\eta^{-1}$.
\end{lemma}

\begin{proof}
Let $E$ be the $\eta$-eigenspace of $\varphi$ on $Y(\mathbf{S})\otimes\CC$. The real parts of the elements of $E$ form a subspace $U$ on which $\varphi+\varphi^{-1}$ acts as $\eta+\eta^{-1}$. A root vanishes on $U$ if and only if it vanishes on $E$, since the imaginary parts also lie in $U$. By hypothesis these are precisely the roots of $\mathbf{L}$. Thus we can choose $\rho\in U$ outside the kernels of the other roots. This gives $\Cent_{\mathbf{G}}(\rho)=\mathbf{L}$, and $\mathbf{S}\le\Zent^\circ(\mathbf{L})$.
\end{proof}

Let $\Phi$ be the root system of a connected reductive group. The prime $p$ is \emph{good} for this group if for every closed subsystem $\Psi$ of $\Phi$ the group $\ZZ\Phi/\ZZ\Psi$ has no element of order $p$, see \cite[Section~14.2]{MT11}. Otherwise $p$ is \emph{bad} for this group.

\begin{definition}\label{g2:adapted}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $P$ be an abelian $p$-subgroup of $G$, and let $\mathbf{M}_1$ be an $F$-stable Levi subgroup of $\mathbf{G}$. We use the notation of Section~\textup{\ref{g2:levi}} for cocharacters and Levi pairs. We say that $\mathbf{M}_1$ is \emph{adapted} to $P$ if there are $\rho\in Y(\Zent^\circ(\mathbf{M}_1))_{\RR}$ and $\kappa\in\RR$ such that $(\mathbf{M}_1,\rho)$ is a Levi pair in $\mathbf{G}$ that satisfies~\eqref{g2:eigen} for $\kappa$, and if one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $\mathbf{M}_1=\Cent_{\mathbf{G}}(P)$.
\item The prime $p$ is good for $\mathbf{G}$, the commutator subgroup of $\mathbf{G}$ is simply connected, and $\mathbf{M}_1$ is the centraliser in $\mathbf{G}$ of the group of all $u\in P$ with $u^p=1$.
\end{enumerate}
If $\mathbf{M}_1$ is adapted to $P$, let $Z_1=P$ if $\mathbf{M}_1=\Cent_{\mathbf{G}}(P)$, and let $Z_1$ be the group of all $u\in P$ with $u^p=1$ otherwise.
\end{definition}

In both cases of Definition~\ref{g2:adapted} we have $\mathbf{M}_1=\Cent_{\mathbf{G}}(Z_1)$. As $P$ is abelian, it follows that
\begin{equation}\label{g2:zone}
Z_1\le P\le\Cent_{\mathbf{G}}(P)\le\mathbf{M}_1\qquad\text{and}\qquad Z_1\le\Zent(\mathbf{M}_1).
\end{equation}

\begin{theorem}\label{g2:main}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $b$ be a block of $kG$ with an abelian defect group $P$, and suppose that there is a Levi subgroup of $\mathbf{G}$ that is adapted to $P$ in the sense of Definition~\textup{\ref{g2:adapted}}. We use the group $\cA(G,b,P)$ and the twists by its elements as in Section~\textup{\ref{sec:results}}. Let $\Gamma$ be the subgroup of $\cA(G,b,P)$ generated by all pairs $(\alpha,\Frob^n)\in\cA(G,b,P)$ with $n\in\ZZ$ such that $\alpha$ is the restriction to $G$ of a bijective isogeny of $\mathbf{G}$ that commutes with $F$. Then there is a splendid Rickard complex $X$ of $(kGb,k\Norm_G(P)\br_P(b))$-bimodules such that $\via{\gamma}{X}\hs X$ for all $\gamma\in\Gamma$. In particular, if $\Gamma=\cA(G,b,P)$, then~\eqref{eq:strong} holds for $b$.
\end{theorem}

\begin{hypothesis}\label{g2:hyp}
Assume Hypothesis~\textup{\ref{g1:base}}. Let $b$ be a block of $kG$ with an abelian defect group $P$, and let $(P,e)$ be a maximal $b$-Brauer pair. Let $C=\Cent_G(P)$, $I=\Norm_G(P,e)$ and $\mathbf{M}=\Cent_{\mathbf{G}}(P)$, let $\mathbf{M}_1$ be a Levi subgroup of $\mathbf{G}$ that is adapted to $P$, and let $\kappa$, $\rho$ and $Z_1$ be as in Definition~\textup{\ref{g2:adapted}}. For a subgroup $Q$ of $P$ let
\begin{equation*}
\mathbf{H}_Q=\Cent^\circ_{\mathbf{G}}(Q),\qquad\mathbf{L}_Q=\mathbf{M}_1\cap\mathbf{H}_Q,\qquad L_Q^+=L_Q(I\cap H_Q),\qquad E_Q=(I\cap H_Q)/C,
\end{equation*}
let $b_Q$ be the block of $kH_Q$ with $\br_P(b_Q)e=e$, and let $\beta_Q$ be the block of $kL_Q$ with $\br_P(\beta_Q)e=e$. For the complex $\mathcal{C}_{\mathbf{H}_Q}(\rho)$ of Section~\textup{\ref{g2:levi}} let $\mathcal{C}_Q=\mathcal{C}_{\mathbf{H}_Q}(\rho)\beta_Q$, a complex of $(kH_Q,kL_Q)$-bimodules.
\end{hypothesis}

Assume Hypothesis~\ref{g2:hyp}, and let $Q\le P$. We verify that $\mathcal{C}_Q$, $b_Q$ and $\beta_Q$ are well defined. If $\mathbf{M}_1\neq\mathbf{M}$, then condition (b) of Definition~\ref{g2:adapted} holds. In this case $\Cent_{\mathbf{G}}(Q)$ is a Levi subgroup of $\mathbf{G}$ by \cite[Lemma~7.2]{KM13}, and it is equal to $\mathbf{H}_Q$. For $Q=P$ this shows that $\mathbf{M}$ is a Levi subgroup of $\mathbf{G}$. If $\mathbf{M}_1=\mathbf{M}$, then $\mathbf{M}$ is a Levi subgroup of $\mathbf{G}$ by definition. In both cases $\mathbf{M}$ is connected and centralises $P$. Hence $\mathbf{M}\le\mathbf{H}_Q$. As $\mathbf{M}\le\mathbf{M}_1$ by~\eqref{g2:zone}, we obtain
\begin{equation}\label{g2:cent}
\mathbf{H}_P=\mathbf{M}\le\mathbf{L}_Q\le\mathbf{H}_Q\qquad\text{and}\qquad L_Q=\Cent_{M_1}(Q),
\end{equation}
where the last equation holds because $\Cent_{\mathbf{G}}(Q)=\mathbf{H}_Q$ or $\mathbf{L}_Q=\mathbf{M}_1=\mathbf{M}$. By Lemma~\ref{g2:fixed}(ii) for $\mathbf{G}$ and $(\mathbf{M}_1,\rho)$ the pair $(\mathbf{L}_Q,\rho)$ is a Levi pair in $\mathbf{H}_Q$ that satisfies~\eqref{g2:eigen} for $\kappa$.

By Lemma~\ref{g2:subgroup} the blocks $b_Q$ and $\beta_Q$ exist, are unique and have $(P,e)$ as a maximal Brauer pair. We have $\mathbf{H}_1=\mathbf{G}$, $\mathbf{L}_1=\mathbf{M}_1$ and $b_1=b$. The group $I/C$ acts faithfully on $P$, since $C=\Cent_G(P)$, and its order is prime to $p$ by Lemma~\ref{lem:pairs}(iv). The subgroup $(I\cap L_Q)/C$ fixes every element of order $p$ of $P$ by~\eqref{g2:zone}. Hence, by \cite[Theorem~5.2.4]{Gor80},
\begin{equation}\label{g2:inert}
\Norm_{L_Q}(P,e)=I\cap L_Q=C,
\end{equation}
and Lemma~\ref{g2:nilpotent} applies to $\beta_Q$.

\begin{lemma}\label{g2:stab}
Assume Hypothesis~\textup{\ref{g2:hyp}}, and let $Q\le P$. Then the following hold.
\begin{enumerate}
\item The set $L_Q^+$ is a group with the normal subgroup $L_Q$, $L_Q^+/L_Q\iso E_Q$, and $L_Q^+$ is the stabiliser of $\beta_Q$ in $\Norm_{H_Q}(\mathbf{L}_Q)$. The element $\beta_Q$ is a block of $kL_Q^+$, and $(P,e)$ is a maximal Brauer pair for this block of $kL_Q^+$.
\item If $n\in\Norm_{H_Q}(\mathbf{L}_Q)$, then $\via{n}{\mathcal{C}_{\mathbf{H}_Q}(\rho)}\hs\mathcal{C}_{\mathbf{H}_Q}(\rho)$ as complexes of $k[H_Q\times L_Q]$-modules. If $n\in I$ and $R={}^nQ$, then $\via{n}{\mathcal{C}_Q}\hs\mathcal{C}_R$ as complexes of $k[H_R\times L_R]$-modules.
\item Let $R$ be a subgroup of $P$ that contains $Q$. Then $\mathcal{C}_Q(\DD R)\beta_R\hs k\Cent_{H_Q}(R)\otimes_{kH_R}\mathcal{C}_R$ as complexes of $k[\Cent_{H_Q}(R)\times L_R]$-modules.
\item We have $\mathcal{C}_Q(\DD P)\hs kC\br_P(\beta_Q)$ as complexes of modules for the normaliser of $\DD P$ in $H_Q\times L_Q$, where $(x,y)$ acts on $kC\br_P(\beta_Q)$ by $m\mapsto xmy^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{Let $n\in I$ and $R={}^nQ$. Then ${}^n\mathbf{H}_Q=\mathbf{H}_R$, ${}^n\mathbf{L}_Q=\mathbf{L}_R$ and ${}^n\beta_Q=\beta_R$. Moreover assertion \textup{(ii)} holds.}
As $n$ normalises $P$, it normalises the characteristic subgroup $Z_1$ of $P$ and hence $\mathbf{M}_1=\Cent_{\mathbf{G}}(Z_1)$. This proves the three equations, since ${}^n(P,e)=(P,e)$. The second assertion of (ii) follows from Corollary~\ref{g2:twist} applied to conjugation by $n$. For the first assertion apply the same corollary to conjugation by any $m\in\Norm_{H_Q}(\mathbf{L}_Q)$ with $\rho'=\rho$.

\proofstep{Assertion \textup{(i)} holds.}
The group $H_Q$ centralises $Q$. By Step~1 the group $I\cap H_Q$ normalises $\mathbf{L}_Q$ and fixes $\beta_Q$. As $I\cap L_Q=C$ by~\eqref{g2:inert}, it follows that $L_Q^+$ is a group with the normal subgroup $L_Q$ and that $L_Q^+/L_Q\iso E_Q$. If $n\in\Norm_{H_Q}(\mathbf{L}_Q)$ fixes $\beta_Q$, then ${}^n(P,e)$ is a maximal $\beta_Q$-Brauer pair. By Lemma~\ref{lem:pairs}(i) it is conjugate to $(P,e)$ in $L_Q$. Therefore $n\in L_Q(I\cap H_Q)=L_Q^+$.

Let $\beta'$ be a block of $kL_Q^+$ with $\beta'\beta_Q=\beta'$. The order of $E_Q$ is prime to $p$ by Lemma~\ref{lem:pairs}(iv). Hence $P$ is a defect group of $\beta'$ by Lemma~\ref{lem:cover}(i), and there is a block $e'$ of $kC$ with $\br_P(\beta')e'=e'$. Then $\br_P(\beta_Q)e'=e'$, and $e'$ is conjugate to $e$ under $\Norm_{L_Q}(P)$ by Lemma~\ref{lem:pairs}(i). Therefore $\br_P(\beta')e=e$. By Lemma~\ref{g2:subgroup} there is only one such block $\beta'$. So $\beta_Q=\beta'$ is a block of $kL_Q^+$, and (i) holds.

\proofstep{Assertion \textup{(iii)} holds.}
The group $\mathbf{H}_R$ is the identity component of $\Cent_{\mathbf{H}_Q}(R)$, and $\mathbf{L}_Q\cap\mathbf{H}_R=\mathbf{L}_R$. By Lemma~\ref{g2:fixed}(ii) we have $\mathcal{C}_{\mathbf{H}_Q}(\rho)(\DD R)\hs k\Cent_{H_Q}(R)\otimes_{kH_R}\mathcal{C}_{\mathbf{H}_R}(\rho)$. Moreover, $\Cent_{L_Q}(R)=L_R$ by~\eqref{g2:cent}, and $\br_R(\beta_Q)\beta_R=\beta_R$ by Lemma~\ref{lem:pairs}(ii). This proves (iii).

\proofstep{Assertion \textup{(iv)} holds.}
The group $\Cent_{\mathbf{H}_Q}(P)=\mathbf{M}$ is connected, and $\mathbf{U}_{\mathbf{G}}(\rho)\cap\mathbf{M}\le\mathbf{U}_{\mathbf{G}}(\rho)\cap\mathbf{M}_1=1$. By Lemma~\ref{g2:fixed}(ii) the fixed points of $\DD P$ on $\mathbf{Y}_{\mathbf{H}_Q}(\rho)$ are the cosets of the elements $g\in\mathbf{M}$ with $g^{-1}F(g)=1$, that is, of the elements of $C$. An element $(x,y)$ of the normaliser of $\DD P$ maps the coset of $m\in C$ to the coset of $xmy^{-1}$. Now (iv) follows from~\eqref{g2:rickard}.
\end{proof}

\begin{lemma}\label{g2:kill}
Assume Hypothesis~\textup{\ref{g2:hyp}}, let $Q\le P$, let $h\in H_Q$ with ${}^h\mathbf{L}_Q\neq\mathbf{L}_Q$, and let $(\mathbf{D},\rho')$ be a Levi pair in $\mathbf{L}_Q$ that satisfies~\eqref{g2:eigen} for $\kappa$ and for which $\mathbf{D}=\mathbf{L}_Q\cap{}^h\mathbf{L}_Q$. Let $R_{\mathbf{D},\rho'}^{\mathbf{L}_Q}$ be the induction functor of Section~\textup{\ref{g2:levi}}. Then $\beta_QR_{\mathbf{D},\rho'}^{\mathbf{L}_Q}(X)=0$ in $\Db(kL_Q)$ for all $X\in\Db(kD)$.
\end{lemma}

\begin{proof}
By~\eqref{g2:zone} and~\eqref{g2:cent} we have $Z_1\le\Zent(\mathbf{L}_Q)$. A maximal torus of $\mathbf{D}$ is a maximal torus of ${}^h\mathbf{L}_Q$ and therefore contains ${}^hZ_1$. Hence ${}^hZ_1\le\Zent(\mathbf{D})^F$. If ${}^hZ_1=Z_1$, then $h$ normalises $\mathbf{M}_1=\Cent_{\mathbf{G}}(Z_1)$ and thus $\mathbf{L}_Q=\mathbf{M}_1\cap\mathbf{H}_Q$, a contradiction. Choose $z\in{}^hZ_1\setminus Z_1$. If ${}^lz\in P$ for some $l\in L_Q$, then ${}^lz\in Z_1$, since either $Z_1=P$ or $z$ has order $p$ and $Z_1$ contains every element of order $p$ of $P$. As $L_Q$ centralises $Z_1$, this gives $z={}^lz\in Z_1$, a contradiction. The assertion follows from Theorem~\ref{g2:vanishing}.
\end{proof}

\begin{proposition}\label{g2:dl}
Assume Hypothesis~\textup{\ref{g2:hyp}}, let $Q\le P$, and let $\mathcal{M}_Q$ be the category of all $p$-permutation $k[H_Q\times L_Q^+]$-modules whose indecomposable direct summands have vertices conjugate to subgroups of $\DD P$. Then up to homotopy equivalence there is exactly one bounded complex $\mathcal{C}_Q^+$ over $\mathcal{M}_Q$ with the following two properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The restriction of $\mathcal{C}_Q^+$ to $H_Q\times L_Q$ is homotopy equivalent to $\mathcal{C}_Q$.
\item We have $\mathcal{C}_Q^+(\DD P)\hs kC\br_P(\beta_Q)$ as complexes of modules for the normaliser of $\DD P$ in $H_Q\times L_Q^+$, where $(x,y)$ acts on $kC\br_P(\beta_Q)$ by $m\mapsto xmy^{-1}$.
\end{enumerate}
Moreover the complex $\mathcal{C}_Q^+$ can be chosen as a splendid Rickard complex of $(kH_Qb_Q,kL_Q^+\beta_Q)$-bimodules.
\end{proposition}

\begin{proof}
We argue by induction on $|P:Q|$. We write $\mathbf{H}$, $\mathbf{L}$, $L^+$, $\beta$ and $\mathcal{C}$ for $\mathbf{H}_Q$, $\mathbf{L}_Q$, $L_Q^+$, $\beta_Q$ and $\mathcal{C}_Q$. Let $i$ be a primitive idempotent of $kL\beta$, and let $A=ikLi$. By Lemma~\ref{g2:nilpotent} the algebra $A\iso kP$ is symmetric and local. The complex $\mathcal{C}$ is a direct summand of $\mathcal{C}_{\mathbf{H}}(\rho)$. Hence its terms are projective as left $kH$-modules and as right $kL$-modules. Let $\mathcal{D}=\mathcal{C}\dual\otimes_{kH}\mathcal{C}$. Then $\mathcal{D}\iso\Hom_{kH}(\mathcal{C},\mathcal{C})$.

\proofstep{The complex $i\mathcal{D}i$ of right $A$-modules is isomorphic in the derived category to $A^s$ in degree $0$ for some $s\le|E_Q|$. In particular the cohomology of $\mathcal{D}$ is concentrated in degree $0$.}
Let $\mathcal{R}=R_{\mathbf{L},\rho}^{\mathbf{H}}$. We apply Lemma~\ref{g2:free} to the pair $(\mathbf{L},\rho)$ in $\mathbf{H}$ and to $X=kLi$. For $X'\in\Db(kL)$ we have $\RHom_{kL}(kLi,X')\iso iX'=i\beta X'$. Hence $X$ satisfies the hypothesis by Lemma~\ref{g2:kill}. Let $V_*=\bigoplus_{x\in W_{\mathbf{L}}}V_x$ with $W_{\mathbf{L}}$ and $V_x$ as in Section~\ref{g2:levi} for the pair $(\mathbf{L},\rho)$ in $\mathbf{H}$. Let $\Theta=i\mathcal{D}i\iso\Hom_{kH}(\mathcal{C}i,\mathcal{C}i)$. The terms of $(\mathcal{C}i)\dual\otimes_{kH}\mathcal{C}_{\mathbf{H}}(\rho)$ are projective right $kL$-modules. By Lemma~\ref{g2:nilpotent} the right $A$-module $kLi$ is projective, and $kLi\otimes_AiX'\iso\beta X'$ for all $kL$-modules $X'$. Therefore $\Theta$ is a perfect complex of right $A$-modules, $iV_*$ is a perfect complex of left $A$-modules, and
\begin{equation*}
\Theta\otimes_AiV_*\iso\Hom_{kH}(\mathcal{C}i,\mathcal{C}_{\mathbf{H}}(\rho))\otimes_{kL}\beta V_*\iso\RHom_{kH}(\mathcal{R}(kLi),\mathcal{R}(\beta V_*)).
\end{equation*}
Let $N_0=\Norm_H(\mathbf{L})$. By Lemmas~\ref{g2:free}(i) and~\ref{g2:stab}(ii), for $n\in N_0$ we have
\begin{equation*}
 \mathcal{R}(({}^n\beta)V_*)\iso \mathcal{R}(\via{n}{(\beta V_*)})\iso
 \via{n}{\mathcal{R}(\beta V_*)}\iso\mathcal{R}(\beta V_*),
\end{equation*}
since $n\in H$. By Lemma~\ref{g2:stab}(i) the orbit of $\beta$ under $N_0$ consists of $|N_0:L^+|$ distinct blocks. Thus $\RHom_{kH}(\mathcal{R}(kLi),\mathcal{R}(V_*))$ contains $|N_0:L^+|$ copies of $\Theta\otimes_A iV_*$ as a direct summand. By Lemma~\ref{g2:free}(ii) we have $\Theta\iso A^s$ in degree $0$ and $s|N_0:L^+|\le |N_0:L|$. Hence $s\le |L^+:L|=|E_Q|$. Since $kLikL=kL\beta$, the cohomology of $\mathcal{D}$ is concentrated in degree $0$.

\proofstep{For every $p$-subgroup $S$ of $L\times L$ the cohomology of $\mathcal{D}(S)$ is concentrated in degree $0$.}
By Lemma~\ref{g2:fixed}(i) the vertices of the terms of $\mathcal{C}$ are conjugate to subgroups of $\DD L$, since they fix points on $\mathbf{Y}_{\mathbf{H}}(\rho)$. The terms of $\mathcal{D}$ are $p$-permutation modules and are projective on both sides by Lemma~\ref{lem:bimodules}(iii). As $Q$ is central in $\mathbf{H}$, the group $\DD Q$ acts trivially on the variety and hence on $\mathcal{C}$ and $\mathcal{D}$. The groups $S$ and $S\DD Q$ have the same orbits on a permutation basis for $S\DD Q$. In both cases we divide the fixed space by the span of the sums over nonsingleton orbits. Thus the Brauer constructions at $S$ and at $S\DD Q$ agree as complexes of $k$-spaces, and we may assume that $\DD Q\le S$. For $S=\DD Q$ the claim follows from Step~1.

Suppose $\DD Q<S$ and let $R_1,R_2$ be the projections of $S$. Decompose $\mathcal{D}(S)$ by the blocks of $k\Cent_L(R_1)$ on the left and $k\Cent_L(R_2)$ on the right. Consider a nonzero summand. Then both projections of $S$ are injective by projectivity on each side. The blocks form $\beta$-Brauer pairs with $R_1,R_2$ since $\mathcal{D}=\beta\mathcal{D}\beta$. Conjugating by a pair $(l_1,l_2)\in L\times L$, we may assume $Q<R_j\le P$ and that the blocks are $\beta_{R_j}$ by Lemma~\ref{lem:pairs}(v) and~\eqref{g2:cent}. The conjugations fix $Q$ pointwise.

For $j=1,2$ let $p_j\colon S\to R_j$ be the projection. We apply Lemma~\ref{lem:tensor} with $p_1p_2^{-1}\colon R_2\to L$ as first map and the inclusion $R_2\to L$ as second map. Since the vertices of $\mathcal{C}$ are conjugate to subgroups of $\DD L$, only the inclusion of $R_2$ into $H$ can contribute up to $H$-conjugacy. The same restriction on the vertices of $\mathcal{C}\dual$ gives $S=\{(u,{}^yu):u\in R_1\}$ for some $y\in H$. Thus we have an isomorphism of complexes of $k$-spaces
\begin{equation*}
 \beta_{R_1}\mathcal{D}(S)\beta_{R_2}\iso
 \Hom_{k\Cent_H(R_2)}\bigl(\via{y}{(\mathcal{C}(\DD R_1)\beta_{R_1})},\mathcal{C}(\DD R_2)\beta_{R_2}\bigr).
\end{equation*}
In the first argument we twist only the left action. Left multiplication by $y$ induces an isomorphism from the Brauer construction at $\DD R_1$ to that at $\{({}^yu,u):u\in R_1\}$, and the terms are projective over $k\Cent_H(R_2)$ by Lemma~\ref{lem:bimodules}(ii). By Lemma~\ref{g2:stab}(iii) and Mackey's formula the right side is homotopy equivalent to the direct sum of
$\Hom_{kH_{R_2}}(\via{ty}{\mathcal{C}_{R_1}},\mathcal{C}_{R_2})$ as $t$ runs through representatives of the cosets of $H_{R_2}$ in $\Cent_H(R_2)$, since ${}^yH_{R_1}=H_{R_2}$.

By induction the proposition holds for $R_1$ and $R_2$ in place of $Q$. Hence $\mathcal{C}_{R_j}\hs b_{R_j}\mathcal{C}_{R_j}$ for $j=1,2$ by property (a) and the last assertion of the proposition. If the summand for $t$ in Mackey's formula is not acyclic, then the blocks ${}^{ty}b_{R_1}$ and $b_{R_2}$ of $kH_{R_2}$ are equal. Thus ${}^{ty}(P,e)$ and $(P,e)$ are maximal $b_{R_2}$-Brauer pairs, and $hty\in I$ for some $h\in H_{R_2}$ by Lemma~\ref{lem:pairs}(i). By Lemma~\ref{g2:stab}(ii) the first argument is homotopy equivalent to $\mathcal{C}_{R_2}$ over $kH_{R_2}$, since $h$ acts by an inner automorphism. Hence the summand is homotopy equivalent to $\mathcal{C}_{R_2}\dual\otimes_{kH_{R_2}}\mathcal{C}_{R_2}$, whose cohomology is concentrated in degree $0$ by Step~1 for $R_2$.

\proofstep{We have $\mathcal{C}\hs X_1\oplus X_2$, where $X_1$ is indecomposable up to homotopy, $X_1(\DD P)$ is not contractible and $X_2(\DD P)$ is contractible. Up to homotopy equivalence there is exactly one bounded complex $X^+$ over $\mathcal{M}_Q$ that has the property \textup{(b)} and whose restriction to $H\times L$ is homotopy equivalent to $X_1$.}
Let $Y=kH\beta$ as a $(kH,kL^+)$-bimodule, a summand of $kH$ by Lemma~\ref{g2:stab}(i). For $H\times L$ the vertices of $Y$ are conjugate to subgroups of $\DD L$, since $kH\iso k[(H\times L)/\DD L]$. By Step~2 the same holds for the vertices of the terms of $\mathcal{C}$. If $R$ is the second projection of such a vertex, then $\br_R(\beta)\ne0$, since $\beta$ acts as the identity on the right. Hence $R$ is conjugate in $L$ to a subgroup of $P$, and the vertex is conjugate in $H\times L$ to a subgroup of $\DD P$. This holds for $Y$ over $H\times L^+$ too, since $|L^+:L|=|E_Q|$ is prime to $p$.

Write $\pi$ for both quotient functors in Lemma~\ref{lem:extend} for the normal subgroup $H\times L$ of $H\times L^+$, where $\cV$ consists of the $p$-permutation modules with all vertices of order less than $|P|$. A module satisfies this condition if and only if its restriction to $H\times L$ does, since every $p$-subgroup lies in $H\times L$. On modules with vertices conjugate to subgroups of $\DD P$ the Brauer construction at $\DD P$ is fully faithful in both quotient categories by Lemma~\ref{lem:maps}(i). By Lemma~\ref{g2:stab}(iv) we have
\begin{equation*}
 \mathcal{C}(\DD P)\hs Y(\DD P)=kC\br_P(\beta)=(kL\beta)(\DD P)
\end{equation*}
over the normaliser of $\DD P$ in $H\times L$, which lies in $L\times L$ since $\Cent_H(P)\le L$. Thus by Lemma~\ref{lem:maps}(i) every endomorphism of $Y(\DD P)$ over this normaliser comes from right multiplication by an element of $\Zent(kL\beta)$. In particular its endomorphism ring is local. On $Y(\DD P)$ the larger normaliser acts as in (b).

By the Krull--Schmidt theorem write $\mathcal{C}=X_1\oplus X_2$ with $X_1$ indecomposable up to homotopy and $X_2(\DD P)\hs0$. The elements $(n,n)$ with $n\in I\cap H$ represent all cosets of $H\times L$ in $H\times L^+$ and normalise $\DD P$. Hence they preserve $X_1$ up to homotopy equivalence by Lemma~\ref{g2:stab}(ii) and uniqueness of the summand. This proves condition (a) of Lemma~\ref{lem:extend} for $X_1$. Condition (b) holds for $\pi Y$ by full faithfulness. Right multiplication by $z\in\Zent(kL\beta)$ on $X_1$ induces right multiplication by $\br_P(z)$ on $Y(\DD P)$. This proves surjectivity in (c). The kernel is nilpotent since $\End_{\Kh}(X_1)$ is finite dimensional and local. By Lemma~\ref{lem:extend} we obtain an extension $X^+$ as a summand of $X_1\otimes_{kL}kL^+$. Its terms are projective on both sides and belong to $\mathcal{M}_Q$. By full faithfulness a bounded complex $X'$ over $\mathcal{M}_Q$ has the property (b) in the proposition if and only if $\pi X'\hs\pi Y$. As $\pi X^+\hs\pi Y$, the complex $X^+$ has this property, and its uniqueness follows from the uniqueness in Lemma~\ref{lem:extend}.

\proofstep{We have $X_2\hs0$ and $\mathcal{D}^+=(X^+)\dual\otimes_{kH}X^+\hs kL^+\beta$ as complexes of $(kL^+,kL^+)$-bimodules.}
Up to homotopy the restriction of $\mathcal{D}^+$ to $L\times L$ is a summand of $\mathcal{D}$. Since $p\nmid |L^+:L|$, we obtain $\mathcal{D}^+\hs V$ for the $p$-permutation module $V=H^0(\mathcal{D}^+)$ by Step~2 and Lemma~\ref{lem:split}. For $p$-permutation $(kH,kL^+)$-bimodules projective on both sides the functor
\begin{equation*}
 (M,N)\longmapsto(M\dual\otimes_{kH}N)(\DD P)
\end{equation*}
factors through the quotient in Step~3 in both variables, with values in modules for the normaliser of $\DD P$ in $L^+\times L^+$. A map through a $p$-permutation module whose vertices have order less than $|P|$ induces zero on the Brauer construction at every subgroup of order $|P|$. Thus the induced map vanishes by the naturality in Lemma~\ref{lem:tensor} and~\eqref{eq:brauerrules}. The functor is additive in each variable and therefore preserves homotopy equivalences of bounded complexes in each variable. As $\pi X^+\hs\pi Y$, we obtain
\begin{equation*}
 V(\DD P)\iso H^0(\mathcal{D}^+(\DD P))\iso
 (Y\dual\otimes_{kH}Y)(\DD P)\iso (\beta kH\beta)(\DD P)
\end{equation*}
by symmetry of $kH$. The last module contains $(kL^+\beta)(\DD P)$ as a summand since $kL^+$ is a summand of $kH$ as a bimodule. Since $kL^+\beta$ is indecomposable with vertex $\DD P$ by Lemma~\ref{g2:stab}(i), it is a summand of $V$ by Lemma~\ref{lem:maps}(iii).

By Lemma~\ref{g2:nilpotent} write $kL\beta\iso\Mat_m(A)$ with $i$ the first diagonal matrix unit. By Step~1
\begin{equation*}
 \dim H^0(\mathcal{D})=m^2\dim iH^0(\mathcal{D})i=s\dim kL\beta\le |E_Q|\dim kL\beta=\dim kL^+\beta.
\end{equation*}
Thus $V\iso kL^+\beta$ and $H^0(X_2\dual\otimes_{kH}X_2)=0$, since $V\oplus H^0(X_2\dual\otimes_{kH}X_2)$ embeds in $H^0(\mathcal{D})$ as a $k$-space. Hence $X_2\dual\otimes_{kH}X_2\hs0$ by Step~2 and Lemma~\ref{lem:split}, and $X_2\dual\hs0$ by~\eqref{eq:adjoint} for the complex $X_2\dual$ of $(kL,kH)$-bimodules. Therefore $X_2\hs0$.

\proofstep{We have $b_QX^+\hs X^+$, and $b_QX^+$ is a splendid Rickard complex.}
By Steps~3 and~4 the complex $X^+$ has the properties (a) and (b), and it is unique up to homotopy equivalence. We have $(b_QX^+)(\DD P)\hs\br_P(b_Q)kC\br_P(\beta)$. This module is nonzero, since $\br_P(b_Q)e\br_P(\beta)=e$. Hence $b_QX^+$ is not contractible. By Step~4 and~\eqref{eq:oneblock} for the complex $(X^+)\dual$ of $(kL^+\beta,kH)$-bimodules we have $b'X^+\hs0$ for all blocks $b'\ne b_Q$ of $kH$, and $(b_QX^+)\dual$ is a Rickard complex. Therefore $b_QX^+\hs X^+$, and $b_QX^+$ is a splendid Rickard complex of $(kHb_Q,kL^+\beta)$-bimodules.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{g2:main}}]
Let $(P,e)$ be a maximal $b$-Brauer pair, let $\mathbf{M}_1$ be a Levi subgroup of $\mathbf{G}$ that is adapted to $P$, and assume Hypothesis~\ref{g2:hyp}. Then $L_1^+=M_1I$. Let $\beta=\beta_1$, and let $\mathcal{C}_1^+$ be a splendid Rickard complex of $(kGb,kL_1^+\beta)$-bimodules as in Proposition~\ref{g2:dl}. By Lemmas~\ref{g2:stab}(i) and~\ref{lem:pairs}(iv) the group $M_1$ is a normal subgroup of $L_1^+$ of index prime to $p$, and $\beta$ is a block of both $kM_1$ and $kL_1^+$. By Lemma~\ref{g2:nilpotent} condition~\eqref{eq:strong} holds for the block $\beta$ of $kM_1$. Thus condition (b) of Lemma~\ref{lem:transfer} holds for $L=L_1^+$, $L_0=M_1$, $a=\beta$ and $T=\mathcal{C}_1^+$. Hence by Lemma~\ref{lem:transfer} there is a splendid Rickard complex $X$ of $(kGb,k\Norm_G(P)\br_P(b))$-bimodules.

Let $\gamma=(\alpha,\Frob^n)\in\cA(G,b,P)$ be such that $\alpha$ is the restriction to $G$ of a bijective isogeny $\sigma$ of $\mathbf{G}$ with $\sigma F=F\sigma$. We have to show that $\via{\gamma}{X}\hs X$. Conjugations by elements of $\Norm_G(P)$ fix the isomorphism class of $X$. By Lemma~\ref{lem:pairs}(i) there is $h\in\Norm_G(P)$ with ${}^h\gamma(e)=e$. Composing $\sigma$ on the left with conjugation by $h$, we may assume that $\gamma(e)=e$. Then $\alpha(I)=I$. As $\alpha(P)=P$, we have $\sigma(Z_1)=Z_1$ and $\sigma(\mathbf{M}_1)=\mathbf{M}_1$. Hence $\alpha(M_1)=M_1$, $\alpha(L_1^+)=L_1^+$, and $\gamma(\beta)=\beta$, because $\br_P(\gamma(\beta))e=e$. By Corollary~\ref{g2:twist} the restriction of $\via{\gamma}{(\mathcal{C}_1^+)}$ to $G\times M_1$ is homotopy equivalent to $\mathcal{C}_1$. The map $m\mapsto\gamma(m)$ shows that $\via{\gamma}{(kC\br_P(\beta))}\iso kC\br_P(\beta)$. Hence $\via{\gamma}{(\mathcal{C}_1^+)}$ has the properties (a) and (b) in Proposition~\ref{g2:dl} for $Q=1$. As $\alpha(P)=P$, the automorphism $\alpha\times\alpha$ preserves $\DD P$. Thus the terms of the twisted complex belong to $\mathcal{M}_1$. By the uniqueness in Proposition~\ref{g2:dl} we obtain $\via{\gamma}{(\mathcal{C}_1^+)}\hs\mathcal{C}_1^+$. Thus the restriction of $\gamma$ to $kL_1^+$ satisfies the conditions on $\delta$ in Lemma~\ref{lem:transfer} with $\mu=1$. Hence $\via{\gamma}{X}\hs X$. This proves the theorem since these pairs generate $\Gamma$.
\end{proof}

\subsection{The action on cocharacters}\label{g3:cochar}

\begin{definition}\label{g3:set}
Assume Hypothesis~\ref{g1:base}, and suppose that $\mathbf{G}$ is simple and simply connected. We write $q$ for the positive real number and $\varphi$ for the linear maps of finite order such that $F=q\varphi$ on $Y(\mathbf{S})_{\RR}$ for every $F$-stable torus $\mathbf{S}$ of $\mathbf{G}$, see Section~\ref{g2:levi}.
\end{definition}

We assume that $\mathbf{G}$, $F$, $G$, $q$ and $\varphi$ are as in Definition~\ref{g3:set}. By \cite[Corollary~4.2.15(iii)]{DM20} there are an $F$-stable Borel subgroup $\mathbf{B}_0$ of $\mathbf{G}$ and an $F$-stable maximal torus $\mathbf{T}_0$ of $\mathbf{G}$ that is contained in $\mathbf{B}_0$. By \cite[Lemma~11.10(a) and Proposition~22.2(b)]{MT11} the map $\alpha\mapsto\alpha\circ F$ sends every root with respect to $\mathbf{T}_0$ to a root multiplied by $r^a$ for some integer $a\ge0$. Up to these factors it permutes the simple roots with respect to $\mathbf{T}_0$ and $\mathbf{B}_0$, and this permutation is an automorphism of the Coxeter diagram of $\mathbf{G}$. Hence the order $\delta$ of the permutation is $1$, $2$ or $3$, and it is $3$ only for type $\mathsf{D}_4$. Moreover, $\varphi^\delta=1$ on $Y(\mathbf{T}_0)_{\RR}$, because $\varphi$ has finite order and $\alpha\circ F^\delta$ is a positive multiple of $\alpha$ for every simple root $\alpha$. If $q$ is not a power of $r$, then by \cite[Lemma~22.3]{MT11} either $r=2$ and $\mathbf{G}$ is of type $\mathsf{B}_2$ or $\mathsf{F}_4$, or $r=3$ and $\mathbf{G}$ is of type $\mathsf{G}_2$. In both cases $q^2$ is a power of $r$ with an odd exponent and $G$ is a Suzuki group or a Ree group.

Let $\mathbf{T}$ be an $F$-stable maximal torus of $\mathbf{G}$, and let $W=\Norm_{\mathbf{G}}(\mathbf{T})/\mathbf{T}$. Conjugation by some element of $\mathbf{G}$ gives an isomorphism from $Y(\mathbf{T}_0)$ to $Y(\mathbf{T})$. By Section~\ref{g2:levi} the map $\varphi$ on $Y(\mathbf{T})_{\RR}$ corresponds to $w\varphi$ on $Y(\mathbf{T}_0)_{\RR}$ under this isomorphism for some element $w$ of the Weyl group of $\mathbf{T}_0$. Hence $\alpha\mapsto\alpha\circ F$ sends every root with respect to $\mathbf{T}$ to the product of a root with a power of $r$, the map $\varphi$ normalises $W$, and
\begin{equation}\label{g3:power}
\varphi^\delta\in W\quad\text{on }Y(\mathbf{T})_{\RR}.
\end{equation}

\subsection{Centralisers of abelian \texorpdfstring{$p$}{p}-subgroups}

\begin{proposition}\label{g3:key}
Let $\mathbf{G}$, $F$ and $G$ be as in Definition~\textup{\ref{g3:set}}, and suppose that $p$ is odd and good for $\mathbf{G}$. Let $P$ be an abelian $p$-subgroup of $G$, let $R$ be the group of all $u\in P$ with $u^p=1$, and let $\mathbf{M}_1=\Cent_{\mathbf{G}}(R)$. Then $\mathbf{M}_1$ is a Levi subgroup of $\mathbf{G}$ that is adapted to $P$ in the sense of Definition~\textup{\ref{g2:adapted}}.
\end{proposition}

\begin{proof}
Let $q$ and $\varphi$ be as in Definition~\ref{g3:set}. The group $\mathbf{M}_1$ is $F$-stable, since $F$ fixes every element of $R$, and it is a Levi subgroup of $\mathbf{G}$ by \cite[Lemma~7.2]{KM13}. As $\mathbf{G}$ is simply connected and equal to its commutator subgroup and $p$ is good for $\mathbf{G}$, condition (b) of Definition~\ref{g2:adapted} holds. Let $\mathbf{T}$ be an $F$-stable maximal torus of $\mathbf{M}_1$. It contains the central subgroup $R$ of $\mathbf{M}_1$. Let $Y=Y(\mathbf{T})$, let $W=\Norm_{\mathbf{G}}(\mathbf{T})/\mathbf{T}$, let $\Phi$ be the set of roots of $\mathbf{G}$ with respect to $\mathbf{T}$, and let $\Phi'$ be the set of all $\alpha\in\Phi$ with $\alpha(R)=1$. Then $\Phi'$ is the set of roots of $\mathbf{M}_1$. Let $\mathbf{S}=\Zent^\circ(\mathbf{M}_1)$. We have $\mathbf{M}_1=\Cent_{\mathbf{G}}(\mathbf{S})$ by \cite[Proposition~12.6]{MT11}, and $\Phi'$ is the set of all roots in $\Phi$ that vanish on $Y(\mathbf{S})$. By Lemma~\ref{g2:good} it suffices to find a root of unity $\eta\in\CC$ with the following property.
\begin{equation}\label{g3:eta}
\text{If $\alpha\in\Phi$ vanishes on all $y\in Y(\mathbf{S})\otimes\CC$ with $\varphi(y)=\eta y$, then $\alpha\in\Phi'$.}
\end{equation}
Let $d$ be the order of the image of $\varphi$ in $\langle W,\varphi\rangle/W$. By~\eqref{g3:power} the number $d$ divides the order $\delta$ of the permutation of the simple roots in Section~\ref{g3:cochar}. Every representative in $\Norm_{\mathbf{G}}(\mathbf{T})$ of an element of $W$ fixing $R$ pointwise belongs to $\mathbf{M}_1$ and therefore centralises $\mathbf{S}$. Hence
\begin{equation}\label{g3:trivial}
\text{if $w\in W$ fixes every element of $R$, then $w$ acts trivially on $Y(\mathbf{S})$.}
\end{equation}

\proofstep{If $p\nmid d$, then there is a root of unity $\eta$ with the property~\eqref{g3:eta}.}
Let $m=2(p-1)d$. By Section~\ref{g3:cochar} the number $q^2$ is a power of $r$. As $r\ne p$, the number $q^m=(q^2)^{(p-1)d}$ is an integer congruent to $1$ modulo $p$. Since $d$ divides $m$, we have $\varphi^m\in W$. The endomorphisms $F^m$ and $t\mapsto\varphi^m(t^{q^m})$ of $\mathbf{T}$ are equal, since both induce the map $q^m\varphi^m$ on $Y$. For $z\in R$ we have $F(z)=z$ and $z^p=1$. As $q^m\equiv1$ modulo $p$, it follows that $z=F^m(z)=\varphi^m(z^{q^m})=\varphi^m(z)$. By~\eqref{g3:trivial} the element $\varphi^m$ acts trivially on $Y(\mathbf{S})$. Hence $F^m=q^m\varphi^m=q^m$ on $Y(\mathbf{S})$.

The monic irreducible factors of the polynomial $X^m-q^m$ over $\QQ$ have integral coefficients. As $p$ divides $1-q^m$, there is such a factor $f$ with $p\mid f(1)$. Let $g\in\ZZ[X]$ be the polynomial with $X^m-q^m=f(X)g(X)$. As $p$ is odd and does not divide $d$, we have $p\nmid m$. Thus $1$ is a simple root of $X^m-q^m$ modulo $p$, and $p\nmid g(1)$. Let $\eta\in\CC$ satisfy $f(q\eta)=0$. Then $\eta^m=1$. Let $\alpha\in\Phi$ satisfy the hypothesis in~\eqref{g3:eta}. As $F=q\varphi$ on $Y(\mathbf{S})\otimes\CC$, the form $\alpha$ vanishes on the $q\eta$-eigenspace of $F$ on this space. The map $F$ and the form $\alpha$ are defined over $\QQ$, and the numbers $\mu\in\CC$ with $f(\mu)=0$ are conjugate over $\QQ$, because $f$ is irreducible. Hence $\alpha$ vanishes on the $\mu$-eigenspace of $F$ on $Y(\mathbf{S})\otimes\CC$ for each of these numbers $\mu$. As $\varphi$ has finite order, $F$ is diagonalisable on $Y(\mathbf{S})\otimes\CC$. Therefore the sum of these eigenspaces is the kernel of $f(F)$ on $Y(\mathbf{S})\otimes\CC$. This kernel contains the image of $g(F)$, because $f(F)g(F)=F^m-q^m=0$ on $Y(\mathbf{S})$. Hence $\alpha\circ g(F)=0$ on $Y(\mathbf{S})$.

Let $g(X)=\sum_ia_iX^i$ with $a_i\in\ZZ$. We also write $g(F)$ for the endomorphism $t\mapsto\prod_iF^i(t)^{a_i}$ of $\mathbf{T}$, which induces the map $g(F)$ on $Y$. By Section~\ref{g3:cochar} the character $\beta\circ F$ is an integral multiple of a root for every $\beta\in\Phi$. Hence the character $\alpha\circ g(F)$ of $\mathbf{T}$ is an integral linear combination of roots. As it vanishes on $Y(\mathbf{S})$ and $\mathbf{S}=\Zent^\circ(\mathbf{M}_1)$, it is also a rational linear combination of roots in $\Phi'$. A base of $\Phi'$ extends to a base of $\Phi$, since $\mathbf{M}_1$ is a Levi subgroup. Hence $\alpha\circ g(F)$ is an integral linear combination of roots in $\Phi'$, and it is trivial on $R$. For $z\in R$ we have $g(F)(z)=z^{g(1)}$, since $F(z)=z$, and hence $\alpha(z)^{g(1)}=1$. As $z^p=1$ and $p\nmid g(1)$, it follows that $\alpha(z)=1$. Therefore $\alpha\in\Phi'$.

\proofstep{If $p\mid d$, then there is a root of unity $\eta$ with the property~\eqref{g3:eta}.}
The odd prime $p$ divides $d$, the number $d$ divides $\delta$, and $\delta\le3$. Hence $p=d=\delta=3$. By Section~\ref{g3:cochar} the group $\mathbf{G}$ is of type $\mathsf{D}_4$, and $q$ is a power of $r$. Let $\varepsilon\in\{1,-1\}$ satisfy $q\equiv\varepsilon$ modulo $3$, and let $x=\varepsilon\varphi$. We have $-1\in W$ by \cite[Corollary~B.23]{MT11}. Thus the image of $x$ in $\langle W,\varphi\rangle/W$ has order $3$. In particular $x^3=\varepsilon\varphi^3\in W$. The endomorphisms $F^3$ and $t\mapsto\varphi^3(t^{q^3})$ of $\mathbf{T}$ are equal, since both induce the map $q^3\varphi^3$ on $Y$. For $z\in R$ we have $F(z)=z$ and $z^3=1$. Hence $z=F^3(z)=\varphi^3(z^\varepsilon)=x^3(z)$. By~\eqref{g3:trivial} the element $x^3$ acts trivially on $\mathfrak{a}=Y(\mathbf{S})_{\RR}$.

Let $V$ be the space of fixed points of $x$ in $\mathfrak{a}$. If $V=0$, then $Y(\mathbf{S})\otimes\CC$ is the sum of the eigenspaces of $x$ for the two primitive third roots of unity. A root that vanishes on either eigenspace vanishes on both by complex conjugation and hence belongs to $\Phi'$. As $\varphi=\varepsilon x$, we may take $\eta=\varepsilon\omega$ for a primitive third root of unity $\omega$.

Suppose that $V\ne0$. The $\varepsilon$-eigenspace of $\varphi$ on $Y(\mathbf{S})\otimes\CC$ is the complexification of $V$. To prove~\eqref{g3:eta} for $\eta=\varepsilon$ it suffices to show that every root vanishing on $V$ belongs to $\Phi'$. Choose a scalar product on $Y_{\RR}$ invariant under the finite group $\langle W,\varphi\rangle$. We regard a root $\alpha$ as the vector with $(\alpha,y)=\langle\alpha,y\rangle$ for every $y\in Y_{\RR}$. By Section~\ref{g3:cochar} the form $\alpha\circ\varphi$ is a positive multiple of a root. All roots have the same length since they are conjugate under $W$. As $\varphi$ preserves the scalar product, it permutes the roots, and so does $x$.

Let $\Psi=\Phi\cap V^\perp$. This is a root subsystem of $\Phi$, since the reflections for roots in $\Psi$ fix $V$ pointwise. It contains $\Phi'$, and the roots of $\Phi'$ span $\mathfrak{a}^\perp$ since $\mathbf{S}=\Zent^\circ(\mathbf{M}_1)$. Suppose that $\Psi$ contains a root outside $\Phi'$. Its projection on $U=\mathfrak{a}\cap V^\perp$ is nonzero, since it does not vanish on $\mathfrak{a}$. On $U$ the map $x$ has order $3$ and no nonzero fixed vector. Hence $\dim U$ is even. It is at most $3$, since $V\ne0$ and $\dim Y_{\RR}=4$. Therefore $\dim U=2$. Thus $U$ has no $x$-invariant real line. As $\Psi$ is $x$-stable, its projection spans $U$. Since the span of $\Psi$ contains $\mathfrak{a}^\perp$, the roots of $\Psi$ span $V^\perp=\mathfrak{a}^\perp\oplus U$.

Choose a base $\Pi$ of $\Psi$. As the Weyl group of $\Psi$ acts transitively on the bases, there is an element $w$ of this group such that $wx$ permutes $\Pi$. Since $wx$ fixes $V$ pointwise and $\Pi$ spans $V^\perp$, the order of $wx$ is the order of this permutation. But $w\in W$ and the image of $x$ modulo $W$ has order $3$. Thus $3$ divides the order of the permutation. Since $|\Pi|=\dim V^\perp\le3$, there are three simple roots and $wx$ permutes them cyclically. As $wx$ preserves the scalar product, if two vertices of the Coxeter diagram of $\Psi$ were joined by an edge, then every two vertices would be joined by an edge. This is impossible, since the Coxeter diagram of a finite root system has no cycle. Hence $\Psi$ has type $\mathsf{A}_1^3$ and $w$ preserves each of the three lines spanned by its roots. Thus $x$ permutes these lines cyclically. But $\dim\mathfrak{a}^\perp=3-\dim U=1$, and $\mathfrak{a}^\perp$ is an $x$-stable line spanned by a root of $\Phi'\subseteq\Psi$. This contradiction proves that $\Psi=\Phi'$, as required.
\end{proof}

\subsection{The blocks of the group of fixed points}

\begin{proposition}\label{g3:aut}
Let $\mathbf{G}$, $F$ and $G$ be as in Definition~\textup{\ref{g3:set}}, let $Z_0$ be a subgroup of $\Zent(G)$, and let $P$ be a $p$-subgroup of $G$ that contains all $p$-elements of $Z_0$. Let $\alpha$ be an automorphism of $G/Z_0$ such that $\alpha(PZ_0/Z_0)=PZ_0/Z_0$. Then there is a bijective isogeny $\sigma$ of $\mathbf{G}$ such that $\sigma F=F\sigma$, $\sigma(Z_0)=Z_0$ and $\sigma(P)=P$, and such that the automorphism of $G/Z_0$ induced by $\sigma$ is $\alpha$.
\end{proposition}

\begin{proof}
We use the lifting argument of Gorenstein, Lyons and Solomon~\cite[Theorem~2.5.14, p.~61]{GLS98}. For a simple algebraic group $\mathbf{X}$ over $\overline{\FF}_r$ let $\Aut_1(\mathbf{X})$ be the group of abstract automorphisms $\tau$ of $\mathbf{X}$ such that $\tau$ or $\tau^{-1}$ is an endomorphism of the algebraic group, see~\cite[Definition~1.15.1(c) and Theorem~1.15.7(a)]{GLS98}. Let $\pi\colon\mathbf{G}\to\mathbf{G}_a$ be an isogeny onto the adjoint group as in~\cite[Theorem~1.10.4(b)]{GLS98}. Since $\mathbf{G}$ is simply connected, $\pi$ induces an isomorphism $\Aut_1(\mathbf{G})\to\Aut_1(\mathbf{G}_a)$ by~\cite[Theorems~1.15.6(b), (c) and~1.15.7(b)]{GLS98}. Under this isomorphism $F$ maps to a Steinberg endomorphism $F_a$ with $\pi F=F_a\pi$.

By~\cite[Theorem~2.2.6(f)]{GLS98} the group $G$ is generated by its $r$-elements. The inverse image of $\mathbf{G}_a^{F_a}$ under $\pi$ consists of the elements fixed by $F$ modulo $\Zent(\mathbf{G})$. If $x$ is an $r$-element of this inverse image, then $x^{-1}F(x)$ is central. Thus $x$ and $F(x)$ commute, and $x^{-1}F(x)$ is an $r$-element. As $\Zent(\mathbf{G})$ lies in a torus, this gives $F(x)=x$, that is, $x\in G$. Since an $r$-element lifts to an $r$-element by taking the $r$-part of any lift, $K=\pi(G)$ is generated by the $r$-elements of $\mathbf{G}_a^{F_a}$. By~\cite[Theorem~2.2.6(c) and~(e)]{GLS98} the group $K$ is adjoint and $\Zent(K)=1$. Since $\ker\pi$ is central and $\Zent(K)=1$, the kernel of $\pi|_G$ is $Z=\Zent(G)$. Hence $\Zent(G/Z_0)=Z/Z_0$, and $\alpha$ induces an automorphism of $K$. By~\cite[Theorem~2.5.4]{GLS98} this automorphism extends to an element of $\Aut_1(\mathbf{G}_a)$ that commutes with $F_a$. The corresponding element $\tau$ of $\Aut_1(\mathbf{G})$ commutes with $F$ and thus stabilises $G$. Let $m$ be the order of $\alpha$. Take $\sigma=\tau$ if $\tau$ is a bijective isogeny and $\sigma=(\tau^{-1})^{m-1}$ otherwise. Then $\sigma$ is a bijective isogeny which commutes with $F$ and induces the same automorphism of $K$ as $\tau$, since $\alpha^{1-m}=\alpha$.

For $g\in G$ the elements $\sigma(g)Z_0$ and $\alpha(gZ_0)$ have the same image in $K$. As $Z/Z_0$ is central, the map $g\mapsto (\sigma(g)Z_0)\alpha(gZ_0)^{-1}$ is a homomorphism $G\to Z/Z_0$. Since $Z\le\ker\pi\le\Zent(\mathbf{G})$, the group $Z$ lies in every maximal torus of $\mathbf{G}$ by~\cite[Theorem~1.9.5(h)]{GLS98}. Thus $Z$ has order prime to $r$, and the homomorphism is trivial on the $r$-elements and hence on $G$. Therefore $\sigma(g)Z_0=\alpha(gZ_0)$ for all $g\in G$. In particular, $\sigma(Z_0)=Z_0$ and $\sigma(PZ_0)=PZ_0$. As $Z_0$ is central and its $p$-elements lie in $P$, the group $P$ is the only Sylow $p$-subgroup of $PZ_0$. Therefore $\sigma(P)=P$.
\end{proof}

\begin{theorem}\label{g3:good}
Let $\mathbf{G}$, $F$ and $G$ be as in Definition~\textup{\ref{g3:set}}, and suppose that $p$ is odd and good for $\mathbf{G}$. Then~\eqref{eq:strong} holds for every block of $kG$ with an abelian defect group.
\end{theorem}

\begin{proof}
Let $b$ be a block of $kG$ with an abelian defect group $P$. By Proposition~\ref{g3:key} there is a Levi subgroup of $\mathbf{G}$ that is adapted to $P$. Let $(\alpha,\Frob^n)\in\cA(G,b,P)$. Then $\alpha(P)=P$, and Proposition~\ref{g3:aut} applies with $Z_0=1$. Therefore $\alpha$ is the restriction to $G$ of a bijective isogeny of $\mathbf{G}$ that commutes with $F$. Hence $\Gamma=\cA(G,b,P)$ in Theorem~\ref{g2:main}, and~\eqref{eq:strong} follows for $b$.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Central quotients}

\begin{proposition}\label{g3:central}
Let $\mathbf{G}$, $F$ and $G$ be as in Definition~\textup{\ref{g3:set}}. Let $Z_0$ be a subgroup of $\Zent(G)$, $Z$ the group of all $p$-elements of $Z_0$ and $\bar{b}$ a block of $k[G/Z_0]$ with abelian defect groups. Then the following hold.
\begin{enumerate}
\item There is exactly one block $b$ of $kG$ whose image in $k[G/Z_0]$ is $\bar{b}$. If $P$ is a defect group of $b$, then $Z\le P$, and $PZ_0/Z_0$ is a defect group of $\bar{b}$.
\item The image $b_1$ of $b$ in $k[G/Z]$ is a block with abelian defect groups, and the quotient map from $k[G/Z]$ to $k[G/Z_0]$ induces an isomorphism from $k[G/Z]b_1$ onto $k[G/Z_0]\bar{b}$. If~\eqref{eq:strong} holds for $b_1$, then it holds for $\bar{b}$.
\item Suppose that the defect groups of $b$ are abelian. If~\eqref{eq:strong} holds for $b$, then it holds for $\bar{b}$. In particular, if $p$ is odd and good for $\mathbf{G}$, then~\eqref{eq:strong} holds for $\bar{b}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(i) follows from Theorem~\ref{lem:centrallift} for $G$ and its central subgroup $Z_0$. Let $P$ be a defect group of $b$. By Lemma~\ref{lem:quotient}(ii) the image $b_1$ is a block of $k[G/Z]$ with defect group $P/Z$. This group is isomorphic to $PZ_0/Z_0$, which is abelian by hypothesis. The image of $b_1$ in $k[G/Z_0]$ is $\bar{b}$, and the order of $Z_0/Z$ is prime to $p$. The isomorphism in~(ii) therefore follows from Theorem~\ref{lem:centrallift} for $G/Z$ and its central subgroup $Z_0/Z$. This proves the first assertion of~(ii).

By~(i) the group $P$ contains all $p$-elements of $Z_0$. Hence by Proposition~\ref{g3:aut} every automorphism of $G/Z_0$ that stabilises $PZ_0/Z_0$ is induced by an automorphism of $G$ that stabilises $Z_0$. This automorphism of $G$ stabilises $Z$ and induces an automorphism of $G/Z$ that stabilises $Z_0/Z$. Thus the second assertion of~(ii) follows from Theorem~\ref{lem:centrallift}(ii) for $G/Z$ and its central subgroup $Z_0/Z$. If $P$ is abelian, then the first assertion of~(iii) follows from Theorem~\ref{lem:centrallift}(ii) for $G$ and its central subgroup $Z_0$. The second assertion of~(iii) follows from the first and Theorem~\ref{g3:good}.
\end{proof}

\begin{lemma}\label{g3:cover}
Let $\ell$ be a prime, $\mathbf{X}$ a simple simply connected algebraic group over an algebraic closure of $\FF_\ell$, $F$ a Steinberg endomorphism of $\mathbf{X}$ and $X=\mathbf{X}^F$. Let $J$ be a quasisimple group such that $J/\Zent(J)\iso X/\Zent(X)$ and $\ell$ does not divide $|\Zent(J)|$. Then $X$ is perfect, $\ell$ does not divide $|\Zent(X)|$, and $J\iso X/N$ for some subgroup $N$ of $\Zent(X)$.
\end{lemma}

\begin{proof}
The group $S=X/\Zent(X)$ is simple and not abelian, because $J$ is quasisimple. Hence $X=[X,X]\Zent(X)$, and $X/[X,X]$ is isomorphic to a quotient of $\Zent(X)$. The order of $\Zent(X)$ is prime to $\ell$ by \cite[Corollary~24.13 and Table~24.2]{MT11}, and $X$ is generated by its $\ell$-elements by \cite[Theorem~2.2.6(f)]{GLS98}. Therefore $X/[X,X]$ is trivial. Let $\widehat{S}$ be the universal covering group of $S$. Then $X\iso\widehat{S}/N_0$ and $J\iso\widehat{S}/N_1$ with subgroups $N_0$ and $N_1$ of $\Zent(\widehat{S})$.

We regard $S$ as the group of Lie type given by $\mathbf{X}$ and $F$. The definitions of the canonical and exceptional parts of its Schur multiplier in~\cite[Definitions~6.1.1 and~6.1.3]{GLS98} depend on $\mathbf{X}$ and $F$. The canonical part is isomorphic to $\Zent(X)$. By \cite[Theorem~6.1.4]{GLS98} the order of $\Zent(\widehat{S})$ is the product of $|\Zent(X)|$ with the order of the exceptional part. The groups with a nontrivial exceptional part are listed in \cite[Table~6.1.3]{GLS98}. For the groups of Lie type in characteristic $\ell$ in this table, the exceptional part is an $\ell$-group, except for the commutator subgroup of $\Sp_4(2)$ and $\ell=2$. As $X$ is perfect and $\Sp_4(2)$ is not perfect, the exception does not occur. As $\Zent(\widehat{S}/N_0)=\Zent(\widehat{S})/N_0$, the order of $N_0$ is the order of the exceptional part. Hence $N_0$ is an $\ell$-group. The group $N_0N_1/N_1$ is isomorphic to a central $\ell$-subgroup of $J$. Therefore it is trivial, and $N_0\le N_1$. It follows that $J$ is isomorphic to the quotient of $X$ by a subgroup of $\Zent(X)$ that is isomorphic to $N_1/N_0$.
\end{proof}

\section{Bad primes and central quotients}\label{g4:sec}

Let $G$ be the group of fixed points of a Steinberg endomorphism $F$ of a simple simply connected algebraic group $\mathbf{G}$ as in Definition~\ref{g3:set}, and let $Z$ be a subgroup of $\Zent(G)$. Except in Lemma~\ref{g5:q8} we assume in this section that $p$ is odd. We prove~\eqref{eq:strong} for those blocks of $k[G/Z]$ with abelian defect groups for which it does not follow from Proposition~\ref{g3:central}(iii). For these blocks $p$ is bad for $\mathbf{G}$, or the corresponding block of $kG$ has nonabelian defect groups. In Theorem~\ref{g4:main} we assume~\eqref{eq:strong} for blocks with abelian defect groups of certain finite groups $J$ with $|J:\Zent(J)|<|G:\Zent(G)|$. This hypothesis is used for blocks that do not belong to isolated elements, and it is applied to blocks of central quotients of $\mathbf{L}^F$ for proper $F$-stable Levi subgroups $\mathbf{L}$ of $\mathbf{G}$. If $F$ is not a Frobenius endomorphism and $p$ is bad for $\mathbf{G}$, then $\mathbf{G}$ has type $\mathsf{F}_4$, and we use Corollary~\ref{cor:cyclic}. It remains to consider the case where $F$ is a Frobenius endomorphism and the corresponding block of $kG$ belongs to an isolated element. If this block has abelian defect groups, then we use Theorem~\ref{g2:main}. Otherwise $p=3$, and the algebra of the given block of $k[G/Z]$ is Morita equivalent to $k[(C_3\times C_3)\rtimes Q_8]$ or to the principal block algebra of $k\PSL_3(4)$. Here $Q_8$ denotes the quaternion group of order $8$, acting faithfully on $C_3\times C_3$.

We use the notation of Section~\ref{g2:levi}. Let $r$, $\mathbf{G}$, $F$, $G$ and $q$ be as in Definition~\ref{g3:set}. By \cite[Proposition~14.13]{MT11} an odd prime is bad for $\mathbf{G}$ if and only if it is $3$ and $\mathbf{G}$ has type $\mathsf{G}_2$, $\mathsf{F}_4$, $\mathsf{E}_6$ or $\mathsf{E}_7$, or it is $3$ or $5$ and $\mathbf{G}$ has type $\mathsf{E}_8$. The map $F$ is a Frobenius endomorphism if and only if $q$ is a power of $r$. Indeed, if $F$ is a Frobenius endomorphism, then we can take $m=1$ in the definition of $q$ in Section~\ref{g2:levi}, and $q$ is a power of $r$. Conversely, let $q$ be a power of $r$, and let $\mathbf{T}_0$ be as in Section~\ref{g3:cochar}. By \cite[Lemma~22.3]{MT11} the map $\chi\mapsto q^{-1}(\chi\circ F)$ on $X(\mathbf{T}_0)\otimes\RR$ permutes the roots with respect to $\mathbf{T}_0$. As $\mathbf{G}$ is simply connected, the group $X(\mathbf{T}_0)$ is the weight lattice. Hence this map restricts to an automorphism of finite order of $X(\mathbf{T}_0)$, and $F$ is a Frobenius endomorphism by \cite[Proposition~4.3.1]{DM20}. If $F$ is not a Frobenius endomorphism, then $\mathbf{G}$ has type $\mathsf{B}_2$, $\mathsf{G}_2$ or $\mathsf{F}_4$, see Section~\ref{g3:cochar}. For $\varepsilon\in\{1,-1\}$ and a power $q'$ of $r$ we write $\SL_n(\varepsilon q')$ for $\SL_n(q')$ if $\varepsilon=1$ and for $\SU_n(q')$ if $\varepsilon=-1$. We write $\mathsf{E}_6(q)$ and $\mathsf{E}_6(-q)$ for the groups $G$ of types $\mathsf{E}_6$ and ${}^2\mathsf{E}_6$.

\begin{definition}\label{g4:belong}
Let $\mathbf{G}$, $F$ and $G$ be as in Definition~\ref{g3:set}, let $(\mathbf{G}^*,F^*)$ be in duality with $(\mathbf{G},F)$, and let $s$ be a semisimple element of $\mathbf{G}^{*F^*}$ of order prime to $p$. We denote by $e_s^G$ the sum of all blocks of $kG$ that contain an irreducible character in the rational Lusztig series of $s$, see Section~\ref{g2:van}. A block $b$ of $kG$ \emph{belongs} to $s$ if $be_s^G=b$. The element $s$ is \emph{isolated} if $\Cent^\circ_{\mathbf{G}^*}(s)$ is not contained in a proper Levi subgroup of $\mathbf{G}^*$.
\end{definition}

By Brou\'e and Michel~\cite[Th\'eor\`eme~2.2]{BM89} and Hiss~\cite[Theorem~3.1]{Hiss90} as in~\cite[Theorem~2.3]{KM13}, every block of $kG$ belongs to some $s$, and $s$ is unique up to conjugation in $\mathbf{G}^{*F^*}$. Indeed the rational Lusztig series of the elements $st$ for the $p$-elements $t$ of $\Cent_{\mathbf{G}^*}(s)^{F^*}$ form a union of blocks, and every such block contains a character in the series of $s$. Let $\mathbf{L}$ be an $F$-stable Levi subgroup of $\mathbf{G}$ in duality with an $F^*$-stable Levi subgroup $\mathbf{L}^*$ of $\mathbf{G}^*$ that contains $s$, and let $L=\mathbf{L}^F$. We define $e_s^L$ in the same way.

\subsection{Blocks that do not belong to isolated elements}

\begin{proposition}\label{g4:isolated}
Let $\mathbf{G}$, $F$ and $G$ be as in Definition~\textup{\ref{g3:set}}. Suppose that $p$ is odd, that $\Zent(\mathbf{G})$ is cyclic and that $F$ is a Frobenius endomorphism. Let $Z$ be a $p$-subgroup of $\Zent(G)$, let $b$ be a block of $k[G/Z]$ with an abelian defect group $P$, and let $\hat{b}$ be the block of $kG$ with image $b$. Suppose that $\hat{b}$ belongs to an element that is not isolated. Assume in addition that~\eqref{eq:strong} holds for every block with a defect group isomorphic to $P$ of every finite group $J$ such that $|J:\Zent(J)|<|G:\Zent(G)|$ and $J/\Zent(J)$ is isomorphic to a section of $G/\Zent(G)$. Then~\eqref{eq:strong} holds for $b$.
\end{proposition}

\begin{proof}
Let $(\mathbf{G}^*,F^*)$ and $s$ be as in Definition~\ref{g4:belong} with $\hat{b}$ belonging to $s$. Let $q$ and $\varphi$ be as in Definition~\ref{g3:set}, and let $\mathbf{C}=\Cent^\circ_{\mathbf{G}^*}(s)$.

\proofstep{There are $\kappa\in\RR$ and a Levi pair $(\mathbf{L},\rho)$ in $\mathbf{G}$ that satisfies~\eqref{g2:eigen} for $\kappa$ and has the following properties. We have $\mathbf{L}\neq\mathbf{G}$, and $\mathbf{L}$ is in duality with an $F^*$-stable Levi subgroup $\mathbf{L}^*$ of $\mathbf{G}^*$ that contains $\mathbf{C}$ and is normalised by $\Cent_{\mathbf{G}^*}(s)^{F^*}$. For $L=\mathbf{L}^F$ let $N$ be the stabiliser in $\Norm_G(\mathbf{L})$ of the idempotent $e_s^L$ defined after Definition~\textup{\ref{g4:belong}}. Then $N/L$ is cyclic of order prime to $p$.}
Let $\mathbf{T}^*$ be an $F^*$-stable maximal torus of $\mathbf{C}$. Let $\mathbf{T}$ be an $F$-stable maximal torus in duality with $\mathbf{T}^*$. We choose a scalar product on $Y(\mathbf{T})_{\RR}$ that is invariant under the finite group generated by the Weyl group and $\varphi$. It gives an isomorphism from $Y(\mathbf{T})_{\RR}$ onto $X(\mathbf{T})\otimes\RR=Y(\mathbf{T}^*)_{\RR}$ that commutes with the Weyl group, and we regard these two spaces as equal. By duality $F^*$ acts on this space as the transpose of $F=q\varphi$, and hence as $q\varphi^{-1}$. A root of $\mathbf{G}$ and the corresponding root of $\mathbf{G}^*$ have the same kernel, namely the space of fixed points of the corresponding reflection.

As $s$ is not isolated, the group $\mathbf{C}$ is contained in a proper Levi subgroup $\Cent_{\mathbf{G}^*}(\mathbf{S})$ of $\mathbf{G}^*$ with a torus $\mathbf{S}\ne1$. The connected group $\mathbf{S}$ centralises $\mathbf{C}$ and its element $s$. Hence $\mathbf{S}\le\Zent^\circ(\mathbf{C})$ and $\Zent^\circ(\mathbf{C})\ne1$. The torus $\Zent^\circ(\mathbf{C})$ is $F^*$-stable, since $F^*(s)=s$. Choose a nonzero eigenspace $\mathfrak{a}$ of the symmetric map $\varphi+\varphi^{-1}$ on $Y(\Zent^\circ(\mathbf{C}))_{\RR}$, with eigenvalue $\kappa$. Since a finite union of proper subspaces cannot cover $\mathfrak{a}$, we can choose $\rho\in\mathfrak{a}$ outside the kernels of all roots nonzero on $\mathfrak{a}$. The roots vanishing at $\rho$ define Levi subgroups $\mathbf{L}=\Cent_{\mathbf{G}}(\rho)$ and $\mathbf{L}^*=\Cent_{\mathbf{G}^*}(\rho)$ in duality. The Levi subgroups are proper since the roots span the dual space. By the choice of $\rho$ these two groups are the centralisers of the whole eigenspace $\mathfrak{a}$. As $\varphi$ stabilises $\mathfrak{a}$, they are stable under $F$ and $F^*$, respectively. Thus $(\mathbf{L},\rho)$ is a Levi pair in $\mathbf{G}$ that satisfies~\eqref{g2:eigen} for $\kappa$. We have $\mathbf{C}\le\mathbf{L}^*$ since $\mathfrak{a}\subseteq Y(\Zent^\circ(\mathbf{C}))_{\RR}$. On $Y(\Zent^\circ(\mathbf{C}))_{\RR}$, $\varphi+\varphi^{-1}=q^{-1}F^*+q(F^*)^{-1}$. Hence $\Cent_{\mathbf{G}^*}(s)^{F^*}$ stabilises $\mathfrak{a}$ and normalises its centraliser $\mathbf{L}^*$. Therefore $\mathbf{L}^*$ satisfies the hypotheses of \cite[Section~2.10]{Ru22}.

By \cite[Section~2.10]{Ru22} the group $N$ is the group of fixed points of $F$ on the subgroup of $\Norm_{\mathbf{G}}(\mathbf{L})$ corresponding under duality to $\Cent_{\mathbf{G}^*}(s)^{F^*}\mathbf{L}^*$. By the Lang--Steinberg theorem for $\mathbf{L}$ we obtain $N/L$ by taking fixed points on the quotient by $\mathbf{L}$. Every coset of $\mathbf{L}^*$ in $\Cent_{\mathbf{G}^*}(s)^{F^*}\mathbf{L}^*$ has an $F^*$-fixed representative. Hence
\begin{equation*}
 N/L\iso\Cent_{\mathbf{G}^*}(s)^{F^*}/(\Cent_{\mathbf{G}^*}(s)^{F^*}\cap\mathbf{L}^*).
\end{equation*}
Since $\mathbf{C}\le\mathbf{L}^*$, the group $N/L$ is a quotient of a subgroup of $\Cent_{\mathbf{G}^*}(s)/\mathbf{C}$. By \cite[Proposition~14.20]{MT11} the exponent of $\Cent_{\mathbf{G}^*}(s)/\mathbf{C}$ divides the order of $s$, and this quotient embeds in the centre of the simply connected covering group of $\mathbf{G}^*$. This centre is isomorphic to $\Zent(\mathbf{G})$ by duality of the root systems. Thus $N/L$ is cyclic of order prime to $p$.

\proofstep{There are a block $c$ of $k[N/Z]$ and a splendid Rickard complex $X$ of $(k[G/Z]b,k[N/Z]c)$-bimodules.}
We have $\Zent(G)=\Zent(\mathbf{G})^F\le L$ by \cite[Corollary~24.13]{MT11}. Write $\bar{G}=G/Z$, $\bar{N}=N/Z$ and $\bar{L}=L/Z$. Since $N/L$ is cyclic, the extension required in Assumption~2.25 of~\cite[p.~565]{Ru22} exists.

In the field $\overline{\QQ}_p$ of Section~\ref{g2:van} choose a finite extension of $\QQ_p$ large enough for $G$ in the sense of \cite[Section~1.1]{Ru22}. Let $\OO_1$ be its ring of integers. Its residue field is a finite subfield of $k$. We also write $e_s^G$ and $e_s^L$ for the central idempotents of $\OO_1G$ and $\OO_1N$ with the images $e_s^G$ in $kG$ and $e_s^L$ in $kN$. Let $\mathrm{G}\Gamma_c(\mathbf{Y}_{\mathbf{G}}(\rho),\OO_1)$ be the complex obtained by extension of scalars from Rickard's complex over $\ZZ_p$ in \cite[Theorem~3.5]{Rickard94}. By \cite[Theorem~3.2 and the proof of Theorem~3.5]{Rickard94} we can choose its terms as direct summands of finite direct sums of modules $\OO_1[(G\times L)/S]$ for the stabilisers $S$ of points of $\mathbf{Y}_{\mathbf{G}}(\rho)$. Let $Y_0$ be a direct summand of this complex with no nonzero contractible direct summand, such that the quotient by $Y_0$ is contractible.

By Bonnaf\'e, Dat and Rouquier~\cite[Section~7]{BDR17} in the form of~\cite[Theorem~2.26]{Ru22} there is a complex $Y_1$ of $(\OO_1Ge_s^G,\OO_1Ne_s^L)$-bimodules that induces a splendid Rickard equivalence in the sense of \cite[Definitions~1.1 and~1.2]{Ru22}. The restriction of $Y_1$ to $G\times L$ is isomorphic to $Y_0e_s^L$. By the choice of $Y_0$ the complexes $Y_0e_s^L$ and $Y_1$ have no nonzero contractible direct summand. Hence the terms of $Y_1$ are $p$-permutation modules by \cite[Definition~1.2]{Ru22}. As the algebras $\OO_1Ge_s^G$ and $\OO_1Ne_s^L$ are symmetric, it follows that $k\otimes_{\OO_1}Y_1$ is a Rickard complex of $(kGe_s^G,kNe_s^L)$-bimodules whose terms are $p$-permutation modules. By \cite[Theorem~3.5]{Rickard94} the complexes $k\otimes_{\OO_1}\mathrm{G}\Gamma_c(\mathbf{Y}_{\mathbf{G}}(\rho),\OO_1)$ and $\mathcal{C}_{\mathbf{G}}(\rho)$ are homotopy equivalent. Hence the restriction of $k\otimes_{\OO_1}Y_1$ to $G\times L$ is homotopy equivalent to $\mathcal{C}_{\mathbf{G}}(\rho)e_s^L$. The group $\DD Z$ fixes every point of $\mathbf{Y}_{\mathbf{G}}(\rho)$ and is central in $G\times L$. Therefore $\DD Z$ acts trivially on the modules $\OO_1[(G\times L)/S]$ and hence on the terms of $Y_0$, $Y_1$ and $k\otimes_{\OO_1}Y_1$.

Let $Y$ be the direct summand $\hat{b}(k\otimes_{\OO_1}Y_1)$ of $k\otimes_{\OO_1}Y_1$. Then $Y\otimes_{kN}Y\dual\hs kG\hat{b}$. Since $zv=vz$ for $z\in Z$ and $v\in Y$, the complex $\bar{Y}=k\otimes_{kZ}Y$ is obtained by taking coinvariants under $Z$ on either side, or under $Z\times Z$. Its terms are projective on both sides by extension of scalars. They are $p$-permutation modules since coinvariants of permutation modules are permutation modules. The map sending the class of $f$ to the functional $[v]\mapsto\sum_{z\in Z}f(zv)$ gives $k\otimes_{kZ}Y\dual\iso\bar{Y}\dual$, since the terms of $Y$ are free over $kZ$. Thus
\begin{equation*}
 \bar{Y}\otimes_{k\bar{N}}\bar{Y}\dual\iso k\otimes_{kZ}(Y\otimes_{kN}Y\dual)\hs k\bar{G} b .
\end{equation*}
By~\eqref{eq:oneblock} there is exactly one block $c$ of $k\bar{N}$ such that the complex $X=\bar{Y}c$ is not contractible. This complex is a splendid Rickard complex of $(k\bar{G}b,k\bar{N}c)$-bimodules, and $X\hs\bar{Y}$.

\proofstep{Let $a$ be a block of $k\bar{L}$ covered by $c$. Then $a$ has a defect group isomorphic to $P$ and satisfies~\eqref{eq:strong}.}
By Step~1 the index $|\bar{N}:\bar{L}|=|N:L|$ is prime to $p$. So the index of $\bar{L}$ in the stabiliser of $a$ in $\bar{N}$ is prime to $p$. The assertion on the defect groups of $a$ follows from Lemma~\ref{lem:transfer} for the group $\bar{G}$, its block $b$ and the complex $X$, with $\bar{N}$, $c$ and $\bar{L}$ in place of $L$, $\beta$ and $L_0$.

The $r$-part of the order of $L$ is smaller than that of $G$ by \cite[Corollary~24.6]{MT11}, since $\mathbf{L}$ has fewer roots. As $\Zent(G)\le\Zent(L)$, the group $\bar{L}/\Zent(\bar{L})$ is a quotient of the proper subgroup $L/\Zent(G)$ of $G/\Zent(G)$. Thus~\eqref{eq:strong} holds for $a$ by hypothesis.

\proofstep{Let $\bar{\gamma}=(\bar{\alpha},\Frob^n)\in\cA(\bar{G},b,P)$. There is a monomial automorphism $\gamma'$ of $k\bar{N}$ that induces $\Frob^n$ on $k$, with $\mu(\bar{L})=1$ in~\eqref{eq:monomial}, such that $\gamma'(c)=c$, $\gamma'(\bar{L})=\bar{L}$ and $\via{(\bar{\gamma},\gamma')}{X}\hs X$.}
By Proposition~\ref{g3:aut} with $Z_0=Z$ and with the inverse image of $P$ in $G$ in place of $P$, there is a bijective isogeny $\sigma$ of $\mathbf{G}$ commuting with $F$, stabilising $Z$ and inducing $\bar{\alpha}$. By Lemma~\ref{lem:quotient}(ii) the pair $\gamma=(\sigma|_G,\Frob^n)$ fixes $\hat{b}$. Let $\sigma^*$ be a bijective isogeny dual to $\sigma$ and commuting with $F^*$, as in \cite[Remark~2.12]{Ru22}. Choose a positive integer $m$ prime to $|G|$ such that $\Frob^n(\zeta)=\zeta^m$ for every $|G|$-th root of unity $\zeta$ in $k$. Such an $m$ exists for every integer $n$ by the Chinese remainder theorem. A Galois automorphism that maps every $|G|$-th root of unity in characteristic $0$ to its $m$-th power induces the action of $\Frob^n$ on the $|G|$-th roots of unity in $k$ by reduction modulo $p$. The restriction of $\sigma$ to $\mathbf{L}$ is a bijective homomorphism of algebraic groups onto $\sigma(\mathbf{L})$ that commutes with $F$. The duality of an $F$-stable Levi subgroup of $\mathbf{G}$ with a Levi subgroup of $\mathbf{G}^*$ is obtained from the duality of $\mathbf{G}$ and $\mathbf{G}^*$ by conjugation. Hence the restriction of $\sigma^*$ to $(\sigma^*)^{-1}(\mathbf{L}^*)$ is dual to the restriction of $\sigma$ to $\mathbf{L}$. By \cite[Proposition~7.2]{Tay18} for $\sigma$ and for its restriction to $\mathbf{L}$, and by \cite[Proposition~3.3.15]{GM20} for the Galois action, we have
\begin{equation*}
 \gamma(e_s^G)=e_t^G,\qquad \gamma(e_s^L)=e_t^{\sigma(L)},\qquad t=(\sigma^*)^{-1}(s^m),
\end{equation*}
where $\sigma(\mathbf{L})$ is in duality with $(\sigma^*)^{-1}(\mathbf{L}^*)$. Since $\gamma$ fixes $\hat{b}$, this block belongs to both $s$ and $t$. Hence $t={}^hs$ for some $h\in\mathbf{G}^{*F^*}$ by the uniqueness after Definition~\ref{g4:belong}. As $s\in\mathbf{T}^{*F^*}$ and $|\mathbf{T}^{*F^*}|=|\mathbf{T}^F|$, the order of $s$ divides $|G|$. Hence $m$ is prime to the order of $s$, and $s^m$ and $s$ have the same centraliser in $\mathbf{G}^*$. Thus $\Cent^\circ_{\mathbf{G}^*}(t)=(\sigma^*)^{-1}(\mathbf{C})={}^h\mathbf{C}$. By Step~1 the group $\mathbf{L}^*$ is the centraliser of the $\kappa$-eigenspace of $q^{-1}F^*+q(F^*)^{-1}$ on $Y(\Zent^\circ(\mathbf{C}))_{\RR}$. As $\sigma^*$ and conjugation by $h$ commute with $F^*$, the same holds for $(\sigma^*)^{-1}(\mathbf{L}^*)$ and for ${}^h\mathbf{L}^*$ with ${}^h\mathbf{C}$ in place of $\mathbf{C}$. Hence $(\sigma^*)^{-1}(\mathbf{L}^*)={}^h\mathbf{L}^*$.

It follows that $(\sigma(\mathbf{L}),\gamma(e_s^L))$ and $(\mathbf{L},e_s^L)$ are conjugate under $G$. To see this, let $\vartheta$ be the linear character of $\mathbf{T}^F$ corresponding to $s$. The correspondence of rational conjugacy classes of pairs $(\mathbf{T},\vartheta)$ and $(\mathbf{T}^*,s)$ in \cite[Proposition~8.21]{CE04} extends to triples by adjoining dual Levi subgroups containing the tori. In fact, for fixed dual tori both the isomorphism $\Irr(\mathbf{T}^F)\to\mathbf{T}^{*F^*}$ and the bijection between the $F$-stable and $F^*$-stable Levi subgroups containing these tori commute with the actions of the corresponding rational Weyl groups. Thus we can take orbits on both sides. Now conjugation by $h$ sends $(\mathbf{L}^*,\mathbf{T}^*,s)$ to $((\sigma^*)^{-1}(\mathbf{L}^*),{}^h\mathbf{T}^*,t)$. The corresponding triples in $\mathbf{G}$ are conjugate under $G$. The first one is $(\mathbf{L},\mathbf{T},\vartheta)$. As $\sigma(\mathbf{L})$ is in duality with $(\sigma^*)^{-1}(\mathbf{L}^*)$, we can choose the second one in the form $(\sigma(\mathbf{L}),\mathbf{T}',\vartheta')$. For $\sigma(\mathbf{L})$ the pair $(\mathbf{T}',\vartheta')$ corresponds to $t$. Hence an element of $G$ that maps the first triple to the second one maps $e_s^L$ to $e_t^{\sigma(L)}=\gamma(e_s^L)$.

Choose $g\in G$ such that $\sigma_1=\intr(g)\sigma$ stabilises $\mathbf{L}$ and $\gamma_1=(\sigma_1|_G,\Frob^n)$ fixes $e_s^L$. Then $\sigma_1(N)=N$. By Step~2 the restriction of $Y$ to $G\times L$ is homotopy equivalent to $\hat{b}\mathcal{C}_{\mathbf{G}}(\rho)e_s^L$. By Corollary~\ref{g2:twist} this complex is homotopy equivalent to its twist by $\gamma_1$ on both sides. Taking coinvariants under $Z$ commutes with this twist. Hence the restriction of $\bar{Y}$ to $\bar{G}\times\bar{L}$ is homotopy equivalent to its twist by the pair $\bar{\gamma}_1$ induced by $\gamma_1$.

Let $X'$ be the twist of $X$ by $\bar{\gamma}_1$ on both sides. The restrictions of $X'$ and $X$ to $\bar{G}\times\bar{L}$ are homotopy equivalent, since $X\hs\bar{Y}$ and the restriction of $\bar{Y}$ is homotopy equivalent to its twist by $\bar{\gamma}_1$. Thus in the homotopy category $X$ is a direct summand of the complex induced from the restriction of $X'$, since $|\bar{N}:\bar{L}|$ is prime to $p$. As $\bar{N}/\bar{L}$ is cyclic of order prime to $p$, this induced complex is the direct sum of the $X'\otimes_k k_\nu$ for the linear characters $\nu\colon \bar{N}/\bar{L}\to k^\times$, with $\bar{N}$ acting on $k_\nu$ from the right. By Lemma~\ref{lem:oneside} the endomorphism ring of $X$ in the homotopy category is local, and the same holds for every twist. Hence $X\hs X'\otimes_k k_\nu$ for some $\nu$ by the Krull--Schmidt theorem.

Define the monomial automorphism $\gamma'$ of $k\bar{N}$ by $\gamma'(ux)=\nu(\bar{\gamma}_1(x)\bar{L})^{-1}\bar{\gamma}_1(ux)$ for $x\in \bar{N}$ and $u\in k$. By~\eqref{eq:twistdef}, $X'\otimes_k k_\nu$ is the twist of $X$ by $(\bar{\gamma}_1,\gamma')$. Twisting the left action by conjugation by $gZ$ gives an isomorphic complex, since this automorphism is inner. Thus $\via{(\bar{\gamma},\gamma')}{X}\hs X$, and $\gamma'(c)=c$ since $X$ is not contractible. As $\bar{\gamma}_1(\bar{L})=\bar{L}$, we also have $\gamma'(\bar{L})=\bar{L}$ and $\mu(\bar{L})=1$.

\proofstep{Condition~\eqref{eq:strong} holds for $b$.}
We use Lemma~\ref{lem:transfer} with the same groups, blocks and complex as in Step~3. The index of $\bar{L}$ in the stabiliser of $a$ in $\bar{N}$ is prime to $p$, and~\eqref{eq:strong} holds for $a$ by Step~3. So condition (b) of the lemma holds. For every $\bar{\gamma}\in\cA(\bar{G},b,P)$ the automorphism $\gamma'$ of Step~4 satisfies the conditions on $\delta$ in the lemma. Hence~\eqref{eq:strong} holds for $b$.
\end{proof}

\subsection{Exceptional groups at bad primes}

\begin{theorem}\label{g4:bad}
Let $\mathbf{G}$, $F$ and $G$ be as in Definition~\textup{\ref{g3:set}}. Suppose that $p$ is odd and bad for $\mathbf{G}$ and that $F$ is a Frobenius endomorphism. Let $b$ be a block of $kG$ that belongs to an isolated element and has abelian defect groups. Then~\eqref{eq:strong} holds for $b$.
\end{theorem}

\begin{proof}
As $p$ is odd and bad for $\mathbf{G}$, the group $\mathbf{G}$ is of exceptional type. Choose $(\mathbf{G}^*,F^*)$ and an isolated element $s$ to which $b$ belongs as in Definition~\ref{g4:belong}. Then $s$ is quasi-isolated, that is, $\Cent_{\mathbf{G}^*}(s)$ is not contained in a proper Levi subgroup of $\mathbf{G}^*$. Let $q$ and $\varphi$ be as in Definition~\ref{g3:set}, and let $d$ be the order of $q$ modulo $p$. An $F$-stable torus $\mathbf{S}$ of $\mathbf{G}$ is a $d$-torus if all eigenvalues of $\varphi$ on $Y(\mathbf{S})\otimes\CC$ are primitive $d$-th roots of unity. An $F$-stable Levi subgroup of $\mathbf{G}$ is $d$-split if it is the centraliser in $\mathbf{G}$ of a $d$-torus. By \cite[Definition~7.10 and Theorem~7.12(d)]{KM13} there are a $d$-split Levi subgroup $\mathbf{L}$ of $\mathbf{G}$, an irreducible character $\lambda$ of $\mathbf{L}^F$ of central $p$-defect and a maximal $b$-Brauer pair $(P,e)$ with the following properties. Let $A$ be the group of all $p$-elements of $\Zent(\mathbf{L})^F$, and let $u$ be the block of $k\mathbf{L}^F$ that contains $\lambda$. Then $\mathbf{L}=\Cent_{\mathbf{G}}(A)$, and $(A,u)$ is a normal Brauer subpair of $(P,e)$. That $\lambda$ is of central $p$-defect means that $\lambda(1)|\Zent(\mathbf{L})^F|$ and $|\mathbf{L}^F|$ have the same $p$-part, see \cite[Definition~2.4]{KM13}.

The $5$-blocks of $\mathsf{E}_8(q)$ that belong to an isolated element of order $6$ were omitted in \cite{KM13}. For these blocks see Tables~5 and~6 in~\cite[Section~6.2]{KM25}. The block in line~1 of Table~5 and its Ennola dual have nonabelian defect groups. In every other line of these two tables the relative Weyl group has order prime to $5$, and Kessar and Malle show that $(A,u)$ itself is a maximal Brauer pair. Kessar and Malle \cite[Proposition~6.9]{KM25} also corrected the distribution of some characters into blocks. These corrections concern only pairs $(\mathbf{L},\lambda)$ for which $\lambda$ is not of central $p$-defect.

As $P$ is abelian and contains $A$, we have $P\le\Cent_G(A)=\mathbf{L}^F$. As $(A,u)$ is a normal Brauer subpair of $(P,e)$, it follows that $\br_P(u)e=e$. Hence $P$ is contained in a defect group of $u$. Since $\lambda$ has central $p$-defect, $A$ is a defect group of $u$ by \cite[Proposition~2.5(c)]{KM13}. Therefore $P=A$ and $\Cent_{\mathbf{G}}(P)=\mathbf{L}$.

As $\mathbf{L}$ is $d$-split, there is a $d$-torus $\mathbf{S}$ of $\mathbf{G}$ with $\mathbf{L}=\Cent_{\mathbf{G}}(\mathbf{S})$. Let $\eta\in\CC$ be a primitive $d$-th root of unity. Since $F$ is a Frobenius endomorphism, $q$ is an integer, and $\varphi=q^{-1}F$ is defined over $\QQ$. Let $\mathbf{T}$ be a maximal torus of $\mathbf{L}$. If a root of $\mathbf{G}$ with respect to $\mathbf{T}$ vanishes on all $y\in Y(\mathbf{S})\otimes\CC$ with $\varphi(y)=\eta y$, then the same holds for all primitive $d$-th roots of unity in place of $\eta$, because they are conjugate over $\QQ$. As $\varphi$ has finite order and all its eigenvalues on $Y(\mathbf{S})\otimes\CC$ are primitive $d$-th roots of unity, the root vanishes on $Y(\mathbf{S})$. By Lemma~\ref{g2:good} there is $\rho$ such that $(\mathbf{L},\rho)$ is a Levi pair in $\mathbf{G}$ that satisfies~\eqref{g2:eigen} for $\kappa=\eta+\eta^{-1}$. As $\mathbf{L}=\Cent_{\mathbf{G}}(P)$, the group $\mathbf{L}$ is adapted to $P$ by Definition~\ref{g2:adapted}(a). The group $\Gamma$ in Theorem~\ref{g2:main} is equal to $\cA(G,b,P)$ by Proposition~\ref{g3:aut} with $Z_0=1$. Hence~\eqref{eq:strong} holds for $b$ by this theorem.
\end{proof}

\begin{lemma}\label{g4:ree}
Let $r$, $\mathbf{G}$, $F$, $G$ and $q$ be as in Definition~\textup{\ref{g3:set}}. Suppose that $p$ is odd and bad for $\mathbf{G}$ and that $F$ is not a Frobenius endomorphism. Then $p=3$, $r=2$ and $\mathbf{G}$ has type $\mathsf{F}_4$, and~\eqref{eq:strong} holds for every block of $kG$ with an abelian defect group.
\end{lemma}

\begin{proof}
As $F$ is not a Frobenius endomorphism, by Section~\ref{g3:cochar} the group $\mathbf{G}$ has type $\mathsf{B}_2$, $\mathsf{G}_2$ or $\mathsf{F}_4$ with $r=2$, $3$ or $2$, respectively, and $q^2$ is a power of $r$ with odd exponent. No odd prime is bad for $\mathsf{B}_2$, and $3$ is the only odd prime that is bad for $\mathsf{G}_2$ or $\mathsf{F}_4$. As $p\neq r$, the first assertion follows.

Let $b$ be a block of $kG$ with an abelian defect group $P$. We use the notation~\eqref{eq:notation}. By Corollary~\ref{cor:cyclic} we may assume that $P$ is not cyclic. As $q^2$ is a power of $2$ with odd exponent, we have $q^2\equiv2$ modulo $3$. Hence $3$ divides $q^2+1$.

\proofstep{There is an $F$-stable maximal torus $\mathbf{T}$ of $\mathbf{G}$ with $C=\mathbf{T}^F$. The group $P$ has rank $2$ and $I\ne H$.}
By Brauer's first main theorem $P$ is a defect group of the block $c$ of $kH$. Hence every normal $3$-subgroup of $H$ is contained in a conjugate of $P$ by~\eqref{eq:normalcentral}. As $P$ is normal in $H$, we have $P=\Osub_3(H)$. Thus $P$ is a radical $3$-subgroup of $G$. Since $P$ is abelian and not cyclic, by \cite[(2B)(b)]{An98} we have $C=\mathbf{T}^F$ for an $F$-stable maximal torus $\mathbf{T}$ of $\mathbf{G}$ and $P$ is the Sylow $3$-subgroup of $C$. In Shinoda's list~\cite[Theorem~3.1]{Shi75}, numbered as in~\cite[Table~I]{An98}, the group $C$ is conjugate to $T_1$, $T_6$, $T_7$ or $T_8$. The orders of $T_1$, $T_6$ and $T_7$ are $(q^2-1)^2$, $(q^2-\sqrt{2}q+1)^2$ and $(q^2+\sqrt{2}q+1)^2$, respectively. They are prime to $3$, since $3\mid q^2+1$ and $\sqrt{2}q$ is a power of $2$. Hence $C\iso T_8\iso C_{q^2+1}\times C_{q^2+1}$.

By \cite[Table~24.1]{MT11} the order of $G$ is divisible by $(q^8-1)(q^6+1)$ and hence by $3(q^2+1)^2$, since $3\mid q^4-q^2+1$. Let $S$ be a Sylow $3$-subgroup of $G$ containing $P$. Then $P<S$ by the order of $C$. As $\Norm_S(P)>P=S\cap C$, we have $3\mid |H:C|$. But $3\nmid |I:C|$ by Lemma~\ref{lem:pairs}(iv). This proves that $I\ne H$.

\proofstep{The group $[P,E]$ is cyclic.}
As $C$ is abelian, the unique simple $kCe$-module up to isomorphism is given by a linear character $\lambda\colon C\to k^\times$. The character $\lambda$ is fixed by $I$ and is nontrivial, since otherwise $H$ would stabilise $e$. The Weyl group of $\mathbf{T}$ contains $-1$ by \cite[Corollary~B.23]{MT11}. This element is fixed by $F$, since inversion on $\mathbf{T}$ commutes with $F$. By the Lang--Steinberg theorem it has a representative $n\in\Norm_G(\mathbf{T})$. Thus $n$ inverts $C$ and normalises $P$. Since $|C|$ is odd, $\lambda^{-1}\ne\lambda$ and $n\notin I$.

The quotient $H/C$ acts faithfully on $P$, and $nC$ acts on $P$ by inversion. Hence $nC$ is a central involution of $H/C$ outside $E$. Let $P_1=\{z\in P:z^3=1\}$. If $3^a$ is the $3$-part of $q^2+1$, then $P\iso C_{3^a}\times C_{3^a}$. The kernel of $\Aut(P)\to\Aut(P_1)$ consists of the matrices over $\ZZ/3^a\ZZ$ congruent to the identity modulo $3$ and has order $3^{4(a-1)}$. Thus $E\times\langle nC\rangle$ acts faithfully on $P_1$, since its order is prime to $3$. As $|\GL_2(3)|=48$, the group $E$ is a $2$-group. Its image in $\GL(P_1)$ does not contain $-1$, the image of $nC$.

Suppose that $E\ne1$ and choose an involution in $\Zent(E)$. Its eigenvalues on $P_1$ are $1$ and $-1$, and $E$ preserves both eigenspaces. Thus $E$ lies in the group of order $4$ of invertible diagonal matrices in an eigenbasis of this involution. As $-1\notin E$, this involution generates $E$ and $\Cent_P(E)\ne1$. By coprime action $P=\Cent_P(E)\times[P,E]$. Thus $[P,E]$ is cyclic since $P$ has rank $2$. This also holds for $E=1$, and~\eqref{eq:strong} holds for $b$ by Corollary~\ref{cor:cyclic}.
\end{proof}

\subsection{Nonabelian defect groups with abelian central quotients}

Let $Z\le\Zent(G)$. Suppose that a block of $k[G/Z]$ has abelian defect groups and that the corresponding block of $kG$ has nonabelian defect groups. Then the odd prime $p$ divides $|\Zent(G)|$ by Proposition~\ref{g3:central}(i). Hence $\mathbf{G}$ has type $\mathsf{A}$ or $\mathsf{E}_6$ by \cite[Corollary~24.13 and Table~24.2]{MT11}. If the block of $kG$ belongs to an isolated element, then $p=3$ and $G$ is isomorphic to $\SL_3(\varepsilon q)$ or $\mathsf{E}_6(\varepsilon q)$ with $3\mid q-\varepsilon$ and $9\nmid q-\varepsilon$ by Propositions~\ref{g4:typeA} and~\ref{g4:esix}. The symbols $\OO$, $K$ and $\Irr(b)$ have the meaning of Section~\ref{g2:van}. When using decomposition numbers and generalised decomposition numbers we work over a finite extension of $K$ in $\overline{K}$ that splits all the groups in question and their subgroups. Its residue field is still $k$.

\begin{lemma}\label{g5:q8}
Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$, and let the quaternion group $Q_8$ of order $8$ act trivially on $k^\times$. Then $H^2(Q_8,k^\times)=0$.
\end{lemma}
\begin{proof}
Let $a,b$ generate $Q_8$ with $a^2=b^2$ and $bab^{-1}=a^{-1}$. In a central extension of $Q_8$ by $k^\times$ let $u,v$ map to $a,b$, respectively. Then $vuv^{-1}=\lambda u^{-1}$ for some $\lambda\in k^\times$. We multiply $u$ by a square root of $\lambda^{-1}$. Then $vuv^{-1}=u^{-1}$. As $u^2v^{-2}\in k^\times$, we can then multiply $v$ by a square root of $u^2v^{-2}$ to get $u^2=v^2$. Then $u^2=vu^2v^{-1}=u^{-2}$, and $\langle u,v\rangle$ has order at most $8$. So it maps isomorphically onto $Q_8$, and the extension splits.
\end{proof}

\begin{lemma}\label{g4:form}
Let $p=3$, and let $k$ be an algebraic closure of $\FF_3$. Let $J$ be a finite group, let $b$ be a block of $kJ$ with a defect group $P\iso C_3\times C_3$, and let $E$ be the inertial quotient of $b$, which acts faithfully on $P$. Then the following hold.
\begin{enumerate}
\item Suppose that every element of $E$ acts on the vector space $P$ over $\FF_3$ with determinant $1$. Then $E$ is isomorphic to a subgroup of $Q_8$, no nonidentity element of $E$ fixes a nonidentity element of $P$, and $H^2(E,k^\times)=0$ for the trivial action of $E$ on $k^\times$. Moreover $|\Irr(b)|=l(b)+8/|E|$, where $l(b)$ is the number of isomorphism classes of simple $kJb$-modules.
\item Suppose that $J=\hat{J}/Z$ for a finite group $\hat{J}$ with a central subgroup $Z$ of order $3$, and that the block $\hat{b}$ of $k\hat{J}$ with image $b$ has a nonabelian defect group. Then every element of $E$ acts on $P$ with determinant $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The order of $E$ is prime to $3$ by Lemma~\ref{lem:pairs}(iv). We regard $E$ as a subgroup of $\SL_2(3)$ via its action on $P$. The Sylow $2$-subgroup of $\SL_2(3)$ is normal of index $3$ and isomorphic to $Q_8$. Hence it contains $E$. Since $-1$ is its unique involution, every nonidentity element $g$ of $E$ has a power equal to $-1$. If $g$ fixes $v\in P$, written additively, then $-v=v$ and $v=0$.

Let $1\to k^\times\to\hat{E}\to E\to1$ be a central extension. If $E$ is cyclic of order $n$ with a generator $x$, then $x$ has an inverse image $\hat{x}$ with $\hat{x}^n=1$, since $k$ is algebraically closed. Hence the extension splits. Otherwise $E\iso Q_8$ and the extension splits by Lemma~\ref{g5:q8}. Therefore $H^2(E,k^\times)=0$.

Let $(P,e)$ be a maximal $b$-Brauer pair. By Lemma~\ref{lem:pairs}(ii) for every $x\in P$ there is exactly one block $e_x$ of $k\Cent_J(x)$ with $\br_P(e_x)e=e$, and $P$ is a defect group of $e_x$. Thus $(P,e)$ is a maximal $e_x$-Brauer pair. Its inertial quotient is $\Cent_E(x)$, which is trivial for $x\ne1$. In this case $e_x$ has only one irreducible Brauer character by Lemma~\ref{g2:nilpotent}. By Lemma~\ref{lem:pairs}(iii) and~(v) the pairs $(x,e_x)$ for representatives $x$ of the $E$-orbits on $P$ represent the conjugacy classes of subsections of $b$. There are $8/|E|$ such orbits on $P\setminus\{1\}$. Hence $|\Irr(b)|=l(b)+8/|E|$ by \cite[Theorem~6.13.8]{Linck18}.

(ii) Let $D$ be the inverse image of $P$ in $\hat{J}$. By Lemma~\ref{lem:quotient}(ii) it is a defect group of $\hat{b}$. The group $D$ is not abelian, and $D/Z$ is elementary abelian of order $9$. Hence $[D,D]=Z=\Zent(D)$. The map $(xZ,yZ)\mapsto[x,y]$ is a nonzero alternating bilinear form on $P=D/Z$ with values in $Z\iso\FF_3$. The inverse image of $\Norm_J(P)$ in $\hat{J}$ normalises $D$ and centralises $Z$. Therefore $\Norm_J(P)$ preserves this form, and its elements act on $P$ with determinant $1$.
\end{proof}

\begin{proposition}\label{g4:typeA}
Let $r$, $\mathbf{G}$, $F$, $G$ and $q$ be as in Definition~\textup{\ref{g3:set}}. Suppose that $p$ is odd and that $\mathbf{G}=\SL_n(\overline{\FF}_r)$ and $G=\SL_n(\varepsilon q)$ with an integer $n\ge2$ and $\varepsilon\in\{1,-1\}$, where $\SL_n(-q)$ denotes $\SU_n(q)$. Let $Z$ be a subgroup of $\Zent(G)$, and let $\hat{b}$ be a block of $kG$ that belongs to an isolated element and has a nonabelian defect group $D$ such that $DZ/Z$ is abelian. Then $p=n=3$, the number $q-\varepsilon$ is divisible by $3$ and not by $9$, $D$ is a Sylow $3$-subgroup of $G$ of order $27$, and $\hat{b}$ is the principal block of $kG$. Moreover all unipotent characters of $G$ belong to $\hat{b}$.
\end{proposition}

\begin{proof}
Since $1\ne[D,D]\le Z$, the prime $p$ divides both $n$ and $q-\varepsilon$ by \cite[Table~24.2]{MT11}. Let $\hat{b}$ belong to the isolated element $s$ of $\mathbf{G}^*=\PGL_n(\overline{\FF}_r)$. Let $\hat{s}$ be a lift of $s$ to $\GL_n(\overline{\FF}_r)$. Each matrix in $\GL_n(\overline{\FF}_r)$ whose image centralises $s$ conjugates $\hat{s}$ to a scalar multiple of $\hat{s}$. Only finitely many scalars can occur, since they permute the eigenvalues of $\hat{s}$. Thus $\Cent^\circ_{\mathbf{G}^*}(s)$ is the image of the connected group $\Cent_{\GL_n(\overline{\FF}_r)}(\hat{s})$, and hence it is a Levi subgroup. As $s$ is isolated, we have $\Cent^\circ_{\mathbf{G}^*}(s)=\mathbf{G}^*$ and $s=1$. Hence $\hat{b}$ contains a unipotent character by Definition~\ref{g4:belong}.

Let $d$ be the order of $q$ modulo $p$. Thus $d=1$ for $\varepsilon=1$ and $d=2$ for $\varepsilon=-1$. We may suppose that $F$ raises every matrix entry to its $q$-th power if $\varepsilon=1$, and that it is the composite of this map with the inverse transpose if $\varepsilon=-1$. Then $F$ acts on $Y(\mathbf{T})$ as $\varepsilon q$ for the diagonal torus $\mathbf{T}$. Thus the map $\varphi$ of Definition~\ref{g3:set} acts on $Y(\mathbf{T})$ as $\varepsilon$, a primitive $d$-th root of unity, and $\mathbf{T}$ is a $d$-torus. As $\mathbf{T}$ is also a maximal torus of $\mathbf{G}$, it is a Sylow $d$-torus, that is, a $d$-torus of the largest possible dimension. We have $\Norm_G(\mathbf{T})/\mathbf{T}^F\iso\Sym_n$. By \cite[Example~4.6.22]{GM20} the number of constituents of the Lusztig induction $R_{\mathbf{T}}^{\mathbf{G}}(1)$ is $|\Irr(\Sym_n)|$, the number of all unipotent characters of $G$ by \cite[Section~4.3, pp.~297 and~299]{GM20}. The torus is its own centraliser. Hence $(\mathbf{T},1)$ is a unipotent $d$-cuspidal pair. Since $p$ is odd and good for $\mathbf{G}$, all these constituents belong to a single block by \cite[Theorem~22.9(i)]{CE04}. They include the trivial character. Thus $\hat{b}$ is the principal block, and $D$ is a Sylow $p$-subgroup of $G$.

Choose $u\in\overline{\FF}_r^\times$ whose order is the $p$-part of $q-\varepsilon$. The diagonal matrix $t=\mathrm{diag}(u,u^{-1},1,\dots,1)$ and the permutation matrix $w$ of the cycle $(1,2,\dots,p)$ lie in $G$. Since the conjugates of $t$ by powers of $w$ commute, $\langle t,w\rangle$ is a $p$-group. It lies in a conjugate of $D$, and $[D,D]\le Z$. Hence
\begin{equation*}
 t^{-1}wtw^{-1}=\mathrm{diag}(u^{-1},u^2,u^{-1},1,\dots,1)
\end{equation*}
is a scalar matrix. Since $u\ne1$, we have $n=3$ and $u^3=1$. Thus $p=3$ and $9\nmid q-\varepsilon$. By \cite[Table~24.1]{MT11} the order of $D$ is the $3$-part of $(q^2-1)(q^3-\varepsilon)$, which is $3\cdot9=27$.
\end{proof}

\begin{proposition}\label{g4:esix}
Let $p=3$, and let $\mathbf{G}$, $F$, $G$ and $q$ be as in Definition~\textup{\ref{g3:set}}. Suppose that $F$ is a Frobenius endomorphism and that $G=\mathsf{E}_6(\varepsilon q)$ in the notation of Section~\textup{\ref{g4:sec}}, with $\varepsilon\in\{1,-1\}$ such that $3$ divides $q-\varepsilon$. Let $\hat{b}$ be a block of $kG$ that belongs to an isolated element. Suppose that $\hat{b}$ has a nonabelian defect group $D$ such that $D/\Zent(G)$ is abelian. Then the following hold.
\begin{enumerate}
\item The number $q-\varepsilon$ is not divisible by $9$, the block $\hat{b}$ belongs to the element $1$, and $|D|=27$. No other block of $kG$ that belongs to the element $1$ has an image in $k[G/\Zent(G)]$ with noncyclic abelian defect groups.
\item Let $d$ be the order of $q$ modulo $3$. Then there is a unipotent $d$-cuspidal pair $(\mathbf{L},\lambda)$ in $\mathbf{G}$ with the following properties. The $F$-stable Levi subgroup $\mathbf{L}$ has type $\mathsf{D}_4$ and $|\Zent^\circ(\mathbf{L})^F|=(q-\varepsilon)^2$. The character $\lambda$ of $\mathbf{L}^F$ has degree $\frac{1}{2}q^3(q-\varepsilon)^4(q^2+\varepsilon q+1)$. The block $\hat{b}$ contains exactly three unipotent characters, namely the constituents of the virtual character $R_{\mathbf{L}}^{\mathbf{G}}(\lambda)$ obtained from $\lambda$ by Lusztig induction.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $(\mathbf{G}^*,F^*)$ and $s$ be as in Definition~\ref{g4:belong} with $\hat{b}$ belonging to $s$. By Bonnaf\'e's classification~\cite[Table~3]{Bon05} an isolated element $s\neq1$ of order prime to $3$ of the adjoint group $\mathbf{G}^*$ has order $2$, and $\Cent_{\mathbf{G}^*}(s)$ has type $\mathsf{A}_5\mathsf{A}_1$.

\proofstep{We have $s=1$.}
Suppose that $s$ has order $2$. By \cite[Theorem~1.2(b),(d), Proposition~4.3 and Table~3, case~13]{KM13}, and by Ennola duality for $\varepsilon=-1$, we may choose an $F$-stable maximal torus $\mathbf{T}$ with $F=\varepsilon q$ on $Y(\mathbf{T})$ such that $D$ normalises $\mathbf{T}$ and contains the group $A$ of all $3$-elements of $\mathbf{T}^F$. The image of $D$ in $\Norm_G(\mathbf{T})/\mathbf{T}^F$ is a Sylow $3$-subgroup of the group $W\iso\Sym_6\times\Sym_2$ that stabilises the character of $\mathbf{T}^F$ corresponding to $s$.

The group $W$ fixes $\Zent(G)\le A$ elementwise. The kernel of its action on $A/\Zent(G)$ is a $3$-group. Indeed an element of this kernel of prime order $\ell\ne3$ acts trivially on $A$, since it acts trivially on both $\Zent(G)$ and $A/\Zent(G)$. In particular it acts trivially on the elements of order dividing $3$ in $\mathbf{T}$, which all belong to $A$. Its matrix on $Y(\mathbf{T})$ is therefore congruent to the identity modulo $3$. The matrix has order $\ell$, since $W$ acts faithfully on $Y(\mathbf{T})$. This is a contradiction, because the matrices in $\GL_6(\ZZ_3)$ that are congruent to the identity modulo $3$ form a pro-$3$ group.

As $D/\Zent(G)$ is abelian, this kernel contains a Sylow $3$-subgroup of $W$. But $\Sym_6\times\Sym_2$ has no nontrivial normal $3$-subgroup. Hence $s=1$.

\proofstep{Assertions \textup{(i)} and \textup{(ii)} hold.}
As $D$ is not abelian, $D/\Zent(G)$ is not cyclic. By \cite[Proposition~8.3 and Table~10]{KM13} we have $9\nmid q-\varepsilon$, and only the entry with Levi subgroup of type $\mathsf{D}_4$ or its Ennola dual can give a block as in (i). This proves the uniqueness in (i).

Let $d$ be the order of $q$ modulo $3$. By \cite[Section~3.2, pp.~346--347 and~351--354]{En00} the unipotent $d$-cuspidal pairs up to conjugacy are the pairs listed under $7$, $8$ and $9$ for $\mathsf{E}_6(q)$ if $\varepsilon=1$, and the pairs listed under $10$, $11$ and $12$ for $\mathsf{E}_6(-q)$ if $\varepsilon=-1$. The pair numbered $8$ if $\varepsilon=1$ and $11$ if $\varepsilon=-1$ is the pair $(\mathbf{L},\lambda)$ corresponding to $\hat{b}$. In the notation of \cite[Table~10]{KM13} the character $\lambda$ is $\mathsf{D}_4[1]$ or its Ennola dual. By the calculation of Enguehard in \cite[Section~3.2]{En00} the numbers $|\Zent^\circ(\mathbf{L})^F|$ and $\lambda(1)$ are as in (ii), the relative Weyl group of $(\mathbf{L},\lambda)$ is isomorphic to $\Sym_3$, and $|D|$ is three times the $3$-part of $|\Zent^\circ(\mathbf{L})^F|$. Thus $|D|=27$.

By Brou\'e, Malle and Michel~\cite[Theorem~3.2(1)]{BMM93} the corresponding series partition the unipotent characters. By \cite[Th\'eor\`eme~A(a)--(c)]{En00} the series of the pair numbered $7$ if $\varepsilon=1$ and $10$ if $\varepsilon=-1$, whose Levi subgroup is a torus, belongs to the principal block, since it contains the trivial character. The two pairs listed under $9$ if $\varepsilon=1$ and under $12$ if $\varepsilon=-1$ also give the principal block, since their characters do not have central $3$-defect. The principal block is different from $\hat{b}$, since $|G|$ has $3$-part $3^{10}$. Thus the only unipotent characters in $\hat{b}$ are the constituents of $R_{\mathbf{L}}^{\mathbf{G}}(\lambda)$. By the comparison theorem of Brou\'e, Malle and Michel~\cite[Theorem~3.2(2)]{BMM93} there is one for each irreducible character of $\Sym_3$, and hence there are three.
\end{proof}

\subsection{Decomposition numbers}

\begin{proposition}\label{g4:numbers}
Let $p=3$, let $\mathbf{G}$, $F$, $G$ and $q$ be as in Definition~\textup{\ref{g3:set}}, and suppose that $F$ is a Frobenius endomorphism. Let $\varepsilon\in\{1,-1\}$ be such that $q-\varepsilon$ is divisible by $3$ and not by $9$. Suppose that one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have $\varepsilon=1$ and $G=\SL_3(q)$. Let $t=q$ and let $\hat{b}$ be the principal block of $kG$.
\item We have $G=\mathsf{E}_6(\varepsilon q)$. Let $t=q^4$ and let $\hat{b}$ be a block of $kG$ as in Proposition~\textup{\ref{g4:esix}}.
\end{enumerate}
Let $\bar{G}=G/\Zent(G)$, and let $b$ be the image of $\hat{b}$ in $k\bar{G}$. Let $\tilde{G}$ be the group of the fixed points of $F$ in $\mathbf{G}/\Zent(\mathbf{G})$, which contains $\bar{G}$ as a normal subgroup of index $3$, and let $\tilde{g}\in\tilde{G}\setminus\bar{G}$. The element $\tilde{g}$ acts by conjugation on the characters and on the modules of $\bar{G}$. For an ordinary character $\chi$ we write $\chi^\circ$ for its restriction to the elements of order prime to $3$. We use the same letter for a simple module and its Brauer character. Then the following hold.
\begin{enumerate}
\item The defect groups of $b$ are isomorphic to $C_3\times C_3$, and the inertial quotient of $b$ is isomorphic to $Q_8$.
\item The set $\Irr(b)$ consists of three real characters $\chi_1,\chi_2,\chi_3$ that are fixed by $\tilde{g}$ and three characters $\psi_1,\psi_2,\psi_3$ that are permuted transitively by $\tilde{g}$. We have $\chi_2(1)=t(t+1)\chi_1(1)$, $\chi_3(1)=t^3\chi_1(1)$ and $3\psi_i(1)=(t+1)(t^2+t+1)\chi_1(1)$ for $i=1,2,3$.
\item There are up to isomorphism five simple $k\bar{G}b$-modules $U,V,W_1,W_2,W_3$. The modules $U$ and $V$ are fixed by $\tilde{g}$, and with a suitable numbering
\begin{equation*}
\chi_1^\circ=U,\qquad\chi_2^\circ=U+V,\qquad\chi_3^\circ=V+W_1+W_2+W_3,\qquad\psi_i^\circ=U+V+W_i\quad(i=1,2,3).
\end{equation*}
\end{enumerate}
\end{proposition}

\begin{proof}
Let $r$ be the characteristic of the ground field of $\mathbf{G}$, and let $K$ and $\overline{K}$ be as in Section~\ref{g2:van}. We have $t\equiv1$ modulo $3$ and $t\ge4$. By \cite[Corollary~24.13 and Table~24.2]{MT11} the group $\Zent(G)=\Zent(\mathbf{G})^F$ has order $3$, and the index of $\bar{G}$ in $\tilde{G}$ is equal to this order by \cite[Proposition~24.21(a)]{MT11}. In case (a) a Sylow $3$-subgroup of $\SL_3(q)$ is generated by the diagonal matrices of determinant $1$ with entries of order dividing $3$ and the permutation matrix of a $3$-cycle. Indeed the subgroup they generate is nonabelian of order $27$, the $3$-part of $|\SL_3(q)|$. In case (b) the defect groups of $\hat{b}$ are nonabelian of order $27$ by Proposition~\ref{g4:esix}. Hence the defect groups of $b$ have order $9$, and they are not cyclic. Let $(P,e)$ be a maximal $b$-Brauer pair, let $E$ be the inertial quotient of $b$, and for $x\in P$ let $e_x$ be the block of $k\Cent_{\bar{G}}(x)$ with $\br_P(e_x)e=e$, see Lemma~\ref{lem:pairs}(ii). By Lemma~\ref{g4:form}(ii) every element of $E$ acts on $P$ with determinant $1$, and Lemma~\ref{g4:form}(i) applies to $b$.

\proofstep{The block $b$ contains exactly three unipotent characters $\chi_1,\chi_2,\chi_3$. They are real and fixed by $\tilde{g}$. If there are any other characters in $\Irr(b)$, then there are three, $\psi_1,\psi_2,\psi_3$, permuted transitively by $\tilde{g}$. The degrees of these characters are as in \textup{(ii)}.}
Unipotent characters of $G$ are trivial on $\Zent(G)$. In case (a) the group $G$ has three unipotent characters. Their degrees are $1$, $q(q+1)$ and $q^3$. A Sylow $3$-subgroup of $G$ is nonabelian with abelian quotient by $\Zent(G)$, and the principal block belongs to the isolated element $1$. Thus Proposition~\ref{g4:typeA} applies to $\hat{b}$, and the three characters, regarded as characters of $\bar{G}$, belong to $b$. In case (b) let $(\mathbf{L},\lambda)$ be as in Proposition~\ref{g4:esix}(ii). By this proposition the block $b$ contains exactly three unipotent characters. Since $|\bar{G}|$ has $3$-part $3^9$ and the defect groups of $b$ have order $9$, the degrees of these characters have $3$-part $3^7$ by \cite[Theorem~1.1]{KM13}. Exactly three degrees in the table for $G$ in \cite[pp.~480--481]{Carter85} have this property. They are $\chi_1(1)$, $t(t+1)\chi_1(1)$ and $t^3\chi_1(1)$, where $\Phi_j$ denotes the $j$-th cyclotomic polynomial and
\begin{equation}\label{g4:degree}
\chi_1(1)=\tfrac{1}{2}q^3(q-\varepsilon)^4(q^2+\varepsilon q+1)^2\Phi_5(\varepsilon q)\Phi_9(\varepsilon q).
\end{equation}
In both cases $\hat{b}$ is equal to its dual block, because $\hat{b}$ is the principal block or by the uniqueness in Proposition~\ref{g4:esix}(i). As the three unipotent characters in $\hat{b}$ have different degrees, $\chi_1,\chi_2,\chi_3$ are real. By Deligne and Lusztig~\cite[Proposition~7.10]{DL76} the unipotent characters of $\bar{G}$ are the restrictions of the unipotent characters of $\tilde{G}$. Hence $\tilde{g}$ fixes every unipotent character of $\bar{G}$.

As $\tilde{G}/\bar{G}$ is a $3$-group, there is only one block $\tilde{b}$ of $k\tilde{G}$ that covers $b$, and it contains a unipotent character. Since $\tilde{g}$ fixes $\chi_1$, it fixes $b$, and $\Irr(b)$ consists of the constituents of the restrictions to $\bar{G}$ of the irreducible characters of $\tilde{b}$. By \cite[Theorem~9.12(i)]{CE04} the irreducible characters of $\tilde{b}$ lie in the rational Lusztig series of $3$-elements $y$ of the group of rational points of the simply connected group in duality with $\mathbf{G}/\Zent(\mathbf{G})$. By Steinberg~\cite[Theorem~12.4]{Ste68} the group $G$ is generated by its unipotent elements. As $|\tilde{G}:\bar{G}|=3\ne r$, the unipotent elements of $\tilde{G}$ generate $\bar{G}$. Hence by Lusztig~\cite[(7.4.2) and~(7.5.5)]{Lu77} the central elements $z$ of the dual group fixed by the corresponding Steinberg endomorphism correspond to the linear characters of $\tilde{G}/\bar{G}$. Multiplication of $y$ by such an element $z$ corresponds to multiplication of the characters in its series by the corresponding linear character. Thus for central $y$ the restrictions to $\bar{G}$ of the characters in its series are unipotent.

In case (a) let $y$ be a noncentral $3$-element of $\SL_3(q)$. The Sylow $3$-subgroup of $\SL_3(q)$ described at the beginning of the proof has exponent $3$. As $3$ divides $q-1$, the matrix $y$ is diagonalisable over $\FF_q$. Its eigenvalues are $1,\omega,\omega^2$ with $\omega$ of order $3$, because their product is $1$ and they are not all equal. Thus all such elements are conjugate in $\GL_3(q)$ and also in $\SL_3(q)$, since the centraliser of $y$ in $\GL_3(q)$ contains matrices of every nonzero determinant. The centraliser of $y$ is a maximal torus, and by \cite[Theorem~2.6.4 and Corollary~2.6.6]{GM20} the series of $y$ contains only one character $\psi$, of degree $(q+1)(q^2+q+1)$. The class of $y$ is stable under multiplication by central elements. Hence $\psi$ is fixed by multiplication with the linear characters of $\tilde{G}/\bar{G}$, and its restriction to $\bar{G}$ is the sum of three different irreducible characters that are permuted transitively by $\tilde{g}$.

In case (b) there is also at most one irreducible character $\psi$ of $\tilde{b}$ whose restriction to $\bar{G}$ does not consist of unipotent characters. If such a character exists, then it lies in the series of an element whose centraliser is in duality with $\mathbf{L}$, and its restriction to $\bar{G}$ is the sum of three different irreducible characters that are permuted transitively by $\tilde{g}$. The Jordan correspondent of $\psi$ is $\mathsf{D}_4[1]$ or its Ennola dual and has degree $\lambda(1)$. Kessar and Malle~\cite[proof of Proposition~8.4]{KM13} prove these assertions for type $\mathsf{E}_6$ and include the Ennola dual case. By \cite[Corollary~2.6.6]{GM20} the degree $\psi(1)$ is the product of $\lambda(1)$ and the part of $|\mathbf{G}^F:\mathbf{L}^F|$ that is prime to $r$. This part is the value of $\Phi_3^2\Phi_5\Phi_6\Phi_8\Phi_9\Phi_{12}$ at $\varepsilon q$. As $\Phi_8=x^4+1$ and $\Phi_3\Phi_6\Phi_{12}=x^8+x^4+1$, it follows from~\eqref{g4:degree} and Proposition~\ref{g4:esix}(ii) that $\psi(1)=(t+1)(t^2+t+1)\chi_1(1)$.

\proofstep{There is just one conjugacy class of subsections $(x,e_x)$ with $x\ne1$. Its column in the generalised decomposition matrix is, up to sign, $(1,2,1,-1,-1,-1)$ in the order of \textup{(ii)}.}
By Step~1 and Lemma~\ref{g4:form}(i) we have $8/|E|<|\Irr(b)|\le6$, and $E$ is isomorphic to a subgroup of $Q_8$. Hence $E\neq1$, and $E$ contains $-1$. For $x\in P\setminus\{1\}$ the block $e_x$ has the defect group $P$ and the inertial quotient $\Cent_E(x)$ by Lemma~\ref{lem:pairs}(ii), and $\Cent_E(x)=1$ by Lemma~\ref{g4:form}(i). Hence $e_x$ has just one simple module up to isomorphism, and its basic algebra is $kP$ by Lemma~\ref{g2:nilpotent}. Therefore the Cartan number of $e_x$ is $9$. The entries of the column are integral linear combinations of values of linear characters of $\langle x\rangle$ at $x$. Hence they belong to $\ZZ[\omega]$ for an element $\omega$ of order $3$ in $\overline{K}^\times$, and the entries for $x^{-1}$ are obtained from them by $\omega\mapsto\omega^{-1}$. As $-1\in E$, the pairs $(x^{-1},e_x)$ and $(x,e_x)$ are conjugate. Therefore the entries are integers. By \cite[Theorem~6.13.8]{Linck18} the sum of their squares is $9$, and they give a relation among the restrictions to elements of order prime to $3$.

Let $d_1,d_2,d_3$ be the entries at the three unipotent characters and $D$ the sum of the remaining entries, with $D=0$ if there are none. Evaluating the relation at $1$ gives
\begin{equation*}
 d_1+d_2t(t+1)+d_3t^3+D(t+1)(t^2+t+1)/3=0 .
\end{equation*}
Thus $t^2+t+1$ divides $3(d_1-d_2+d_3)$. As the sum of the squares of all entries is $9$ and $t\ge4$, we have $3|d_1-d_2+d_3|\le9\sqrt{3}<21\le t^2+t+1$. Hence $d_2=d_1+d_3$. Cancelling $t^2+t+1$ gives $3(d_1+d_3t)+D(t+1)=0$. Hence $t+1$ divides $d_1-d_3$, since $t\equiv1$ modulo $3$. As $|d_1-d_3|\le3\sqrt{2}$, we obtain $d_1=d_3$ and $D=-3d_1$. If $d_1=0$, then the sum of the squares of all entries is even. Thus $d_1\ne0$ and the three further characters occur. The sum of the squares is at least $6d_1^2+D^2/3=9d_1^2$, with equality only if the last three entries are equal. This gives the stated column. By~\cite[Theorem~6.13.8]{Linck18} the columns are linearly independent. Hence there is only one such column.

\proofstep{Assertions \textup{(i)} and \textup{(ii)} hold, and $\chi_1^\circ,\chi_2^\circ,\chi_3^\circ$ form a $\ZZ$-basis of the group of virtual Brauer characters of $b$ fixed by $\tilde{g}$.}
By Step~2 we have $|\Irr(b)|=6$, and the pairs $(x,e_x)$ with $x\in P\setminus\{1\}$ are conjugate in $\bar{G}$. Hence $E$ acts transitively on $P\setminus\{1\}$ by Lemma~\ref{lem:pairs}(iii). It follows that $E\iso Q_8$ and $l(b)=5$ by Lemma~\ref{g4:form}(i). By \cite[Theorem~6.5.11(i)]{Linck18} the restrictions of the ordinary characters to the elements of order prime to $3$ generate the group of virtual Brauer characters. By Step~2
\begin{equation*}
 \chi_1^\circ+2\chi_2^\circ+\chi_3^\circ=\psi_1^\circ+\psi_2^\circ+\psi_3^\circ .
\end{equation*}
Omitting $\chi_3^\circ$ therefore gives a basis permuted by $\tilde{g}$. Hence $\chi_1^\circ$, $\chi_2^\circ$ and $\psi_1^\circ+\psi_2^\circ+\psi_3^\circ$ form a basis of the group of fixed points, and by the last equation $\chi_1^\circ,\chi_2^\circ,\chi_3^\circ$ is also a basis of this group. On the full group of virtual Brauer characters of $b$ the trace of $\tilde{g}$ is $2$, since $\tilde{g}$ fixes $\chi_1^\circ,\chi_2^\circ$ and cyclically permutes the $\psi_i^\circ$. Thus $\tilde{g}$ fixes two simple modules $U,V$ and permutes the other three $W_1,W_2,W_3$ transitively. In particular $U,V,W_+$ with $W_+=W_1+W_2+W_3$ give another basis of the group of fixed points.

\proofstep{The characters $\chi_1,\chi_2,\chi_3$ belong to one Harish-Chandra series. The corresponding characters $\xi_1,\xi_2,\xi_3$ of the relative Weyl group have the degrees $n$, $2n$ and $n$ for an integer $n$ that is not divisible by $3$. Moreover $\xi_1$ and $\xi_3$ have different values at a simple reflection whose parameter in the Hecke algebra is congruent to $1$ modulo $3$.}
Let $\mathbf{L}_1$ be a standard Levi subgroup, $\mu$ a cuspidal unipotent character of $L_1=\mathbf{L}_1^F$ and $W$ their relative Weyl group, as follows. In case \textup{(b)} with $\varepsilon=1$ take $\mathbf{L}_1$ of type $\mathsf{D}_4$ and $\mu=\mathsf{D}_4[1]$. Otherwise take $\mathbf{L}_1$ to be the standard $F$-stable maximal torus and $\mu=1$. By \cite[pp.~480--481]{Carter85} and \cite[Theorem~3.2.5, Example~3.2.6 and Tables~3.1 and~4.8]{GM20} the characters $\chi_i$ belong to this series. For $\varepsilon=1$ we have $W\iso\Sym_3$, and the Hecke algebra of $W$ has parameter $t$. Otherwise $W$ has type $\mathsf{F}_4$ and its Hecke algebra has parameters $q^2,q^2,q,q$ in the order of~\cite[Table~3.1]{GM20}. Choose a simple reflection $s$ with parameter $u=t$ or $q^2$, respectively. In both cases $u\equiv1$ modulo $3$.

Write $\xi_i$ for the character of $W$ that corresponds to $\chi_i$ by \cite[Theorem~3.2.5]{GM20} and the specialisation at $1$ of \cite[Examples~3.1.22 and~3.1.23]{GM20}. Its degree is the multiplicity of $\chi_i$ in Harish-Chandra induction from $\mu$. Suppose first that $W\iso\Sym_3$. By \cite[Example~3.2.17 and Theorem~3.2.18]{GM20} the degrees of the characters of $G$ corresponding to the trivial and sign characters of $\Sym_3$ are in the ratio $1:t^3$. As $1<t(t+1)<t^3$, these are $\chi_1$ and $\chi_3$. Thus $\xi_1(s)=1$ and $\xi_3(s)=-1$, and $\xi_2$ is the character of degree $2$. This proves the assertion with $n=1$.

Suppose now that $W$ has type $\mathsf{F}_4$. By the degree formula \cite[Theorem~3.2.18]{GM20} the degree of $\chi_i$ is the generic degree of $\xi_i$. The generic degrees for the parameters in the second diagram in \cite[p.~452]{Carter85} are given in \cite[p.~453]{Carter85}. Comparing them with the degrees in Step~1 gives $\xi_1=\varphi_{8,3}'$, $\xi_2=\varphi_{16,5}$ and $\xi_3=\varphi_{8,9}''$ in Carter's notation. Thus $n=8$. In this diagram the arrow points to the simple roots with parameter $q^2$, and in the diagram in \cite[p.~414]{Carter85} it points to the short roots. Hence $s$ is conjugate to the reflection denoted there by $\tau$. By \cite[p.~413]{Carter85} we have $\xi_1(s)=4$ and $\xi_3(s)=-4$.

\proofstep{There are additive maps $h,f$ from the group of virtual Brauer characters of $\bar{G}$ to $\ZZ$ with $0\le f\le h$ on Brauer characters, $h$ invariant under $\tilde{g}$, $h(\chi_i^\circ)=\xi_i(1)$ and $f(\chi_1^\circ)\ne f(\chi_3^\circ)$.}
We adapt the proof in~\cite[Theorem~5.28 and p.~87]{CE04} of Dipper's theorem~\cite{Dip90}. Let $N$ be the group of fixed points of $F$ on the unipotent radical of the standard parabolic subgroup with Levi subgroup $\mathbf{L}_1$, and let $J=[\mathbf{L}_1,\mathbf{L}_1]^F$. The restriction of $\mu$ to $J$ is irreducible by \cite[Proposition~2.3.15(b)]{GM20} applied to the quotient map from $\mathbf{L}_1$ to $\mathbf{L}_1/\Zent(\mathbf{L}_1)$ and its restriction to $[\mathbf{L}_1,\mathbf{L}_1]$. It has defect zero. Indeed suppose that $J\ne1$. Then we are in case \textup{(b)} with $\varepsilon=1$, and $J$ has type $\mathsf{D}_4$. By Proposition~\ref{g4:esix}(ii) the pair $(\mathbf{L},\lambda)$ is then a unipotent $1$-cuspidal pair, and therefore $\lambda$ is the cuspidal unipotent character $\mathsf{D}_4[1]$ of $\mathbf{L}^F$. Hence $\mathbf{L}$ is a Levi subgroup of an $F$-stable parabolic subgroup, and it is conjugate in $G$ to a standard Levi subgroup. There is only one standard Levi subgroup of type $\mathsf{D}_4$. Thus we may take $(\mathbf{L},\lambda)=(\mathbf{L}_1,\mu)$. Both $|J|$ and $\mu(1)$ then have $3$-part $3^5$ by \cite[Table~24.1]{MT11} and Proposition~\ref{g4:esix}(ii).

Let $w$ represent $s$ in $\Norm_G(\mathbf{L}_1)$ as in \cite[Section~10.1]{Carter85}. By \cite[Proposition~10.3.4(ii)]{Carter85} there is an intertwining operator for $w$ on the space of $\mu$ such that its square is the action of $w^2$. Thus it defines an extension of $\mu$ to $\langle L_1,w\rangle$. Let $\OO'$ be the ring of integers of a sufficiently large finite extension $K'$ of $K$ in $\overline{K}$. Choose an $\OO'\langle L_1,w\rangle$-lattice $M$ with this character and inflate its restriction to $L_1$ to $L_1N$.

The lattice $Q=\Ind_{JN}^G M$ is projective since $M$ is projective over $J$ and $3\nmid|N|$. There is a natural surjection from $Q$ onto $Y=\Ind_{L_1N}^G M$. Each $\chi_i$ occurs in both lattices with the same multiplicity $\xi_i(1)$. Indeed by \cite[Proposition~3.3.20]{GM20} the Harish-Chandra restriction of $\chi_i$ to $L_1$ has only unipotent constituents. Distinct such characters restrict to distinct irreducible characters of $J$ by \cite[Proposition~2.3.15(b)]{GM20}. The assertion now follows by Frobenius reciprocity.

By \cite[Propositions~10.1.3 and~10.1.4 and pp.~324 and~341]{Carter85} the generator $T_s$ of the Hecke algebra $\End_{K'G}(K'\otimes_{\OO'}Y)$ acts on $K'\otimes_{\OO'}Y$, written as a space of functions $\theta\colon G\to K'\otimes_{\OO'}M$, by
\begin{equation*}
 (T_s\theta)(y)=\frac{c}{|N|}\sum_{x\in N}w\,\theta(w^{-1}xy),
\end{equation*}
where $c^2$ is $u$ times a power of $r$. Thus $T_s$ preserves $Y$. As $(T_s-u)(T_s+1)=0$ and $u+1$ is a unit, $(T_s+1)/(u+1)$ is an idempotent with image $Y_1$ in $Y$. Under the specialisation in Step~4 the eigenvalues $u$ and $-1$ of $T_s$ correspond to the eigenvalues $1$ and $-1$ of $s$ in a representation with the character $\xi_i$. Hence the multiplicity of $\chi_i$ in $Y_1$ is $(\xi_i(1)+\xi_i(s))/2$.

Let $Q_1$ be a projective cover of $Y_1$. Its direct sum with a projective cover of the complement of $Y_1$ is a projective cover of $Y$, and hence it is isomorphic to a direct summand of $Q$. Since $\chi_i$ has the same multiplicity in $Q$ and in $Y$, it has the same multiplicity in $Q_1$ and in $Y_1$. For a $k\bar{G}$-module $X$ regarded as a $G$-module let $h(X)=\dim_k\Hom_{\OO'G}(Q,X)$ and $f(X)=\dim_k\Hom_{\OO'G}(Q_1,X)$. Since $Q$ and $Q_1$ are projective, these functions are additive and their values on $\chi_i^\circ$ are the multiplicities of $\chi_i$ in $Q$ and in $Q_1$. Since $Q_1$ is isomorphic to a direct summand of $Q$, we have $0\le f\le h$. Thus $f(\chi_1^\circ)\ne f(\chi_3^\circ)$ by Step~4.

Choose an inverse image $g\in\mathbf{G}$ of $\tilde{g}$. In an $F$-stable maximal torus of $\mathbf{L}_1$ choose $a$ with $a^{-1}F(a)=g^{-1}F(g)$. This is possible by the Lang--Steinberg theorem, since $g^{-1}F(g)$ is central. Then $ga^{-1}\in G$. Hence the image of $a$ represents $\tilde{g}\bar{G}$. Conjugation by $a$ stabilises $N$ and $J$ and fixes the restriction of $\mu$ to $J$ by~\cite[Proposition~2.3.15(b)]{GM20}. Since this restriction has defect zero, the reduction of $M$ is determined by it as a module for $J$, and thus $k\otimes_{\OO'}Q$ is fixed up to isomorphism. Hence $h$ is invariant.

\proofstep{Assertion \textup{(iii)} holds.}
By the two bases in Step~3 the values of $h$ on $U,V,W_+$ are multiples of $n$. Each of $U,V,W_+$ has a positive coefficient in the expansion of some $\chi_i^\circ$ in this basis, since the $\chi_i^\circ$ also form a basis and their coefficients are nonnegative. As $h$ is additive and takes nonnegative values on Brauer characters, these values lie between $0$ and $2n$. Since $h(W_+)=3h(W_1)$ and $3\nmid n$, we have $h(W_+)=f(W_+)=0$. Each of $\chi_1^\circ,\chi_3^\circ$ thus contains one simple module with $h=n$, with multiplicity $1$. These modules are different since the values of $f$ differ. Denote them by $U,V$, respectively. Then $h(U)=h(V)=n$. As $h(\chi_1^\circ)=h(\chi_3^\circ)=n$, the module $V$ does not occur in $\chi_1^\circ$, and $U$ does not occur in $\chi_3^\circ$. Let $S$ be one of the modules $U$ and $V$, and let $m$ be its multiplicity in $\chi_2^\circ$. As $\tilde{g}$ fixes $S$ and permutes $\psi_1,\psi_2,\psi_3$ transitively, $S$ occurs in $\psi_1^\circ$, $\psi_2^\circ$ and $\psi_3^\circ$ with the same multiplicity. Comparing the multiplicities of $S$ in Step~3, we obtain $1+2m\equiv0$ modulo $3$, whence $m\ge1$. Since $h(\chi_2^\circ)=2n$, the modules $U$ and $V$ both occur in $\chi_2^\circ$ with multiplicity $1$.

Consequently $\chi_1^\circ-\chi_2^\circ+\chi_3^\circ$ is a multiple of $W_+$. If we replace $\chi_3^\circ$ in the basis $\chi_1^\circ,\chi_2^\circ,\chi_3^\circ$ of Step~3 by this combination, then we obtain another basis. Thus the coefficient of $W_+$ is $1$ or $-1$, since a basis element is not divisible by any integer greater than $1$. The degree of $\chi_1^\circ-\chi_2^\circ+\chi_3^\circ$ is $(t-1)^2(t+1)\chi_1(1)>\chi_2(1)$ since $t\ge4$. Hence this combination is $W_+$ and neither $\chi_1^\circ$ nor $\chi_2^\circ$ contains $W_+$. This gives the first three equations in (iii). By Step~3 we have $\psi_1^\circ+\psi_2^\circ+\psi_3^\circ=3U+3V+W_+$. As $\tilde{g}$ fixes $U$ and $V$ and permutes $\psi_1,\psi_2,\psi_3$ transitively, we have $\psi_i^\circ=U+V+W_i$ with a suitable numbering.
\end{proof}

\subsection{The basic algebra}

\begin{proposition}\label{g4:order}
Let $p=3$, and let $\mathbf{G}$, $F$, $G$, $q$, $\varepsilon$ and $\hat{b}$ satisfy the hypotheses of Proposition~\textup{\ref{g4:numbers}}. Let $b$ be the image of $\hat{b}$ in $k[G/\Zent(G)]$. Then $k[G/\Zent(G)]b$ is Morita equivalent to the principal block algebra of $k\PSL_3(4)$.
\end{proposition}

\begin{proof}
We use the notation of Proposition~\ref{g4:numbers}. Let $\OO$ and $K$ be as in Section~\ref{g2:van}, and let $\mathcal{I}=\{U,V,W_1,W_2,W_3\}$.

\proofstep{There are an $\OO$-order $\Lambda$ and orthogonal primitive idempotents $e_i$ of $\Lambda$ indexed by $i\in\mathcal{I}$ with sum $1$ such that $k\otimes_{\OO}\Lambda$ is a basic algebra of $k[G/\Zent(G)]b$. The rings $e_i\Lambda e_i$ are independent of $G$ and $\hat{b}$ up to isomorphism.}
We also write $b$ for the block of $\OO\bar{G}$ with the image $b$ in $k\bar{G}$. For $i\in\mathcal{I}$ choose pairwise orthogonal primitive idempotents $e_i$ of $\OO\bar{G} b$ such that $k\bar{G}\bar{e}_i$ is a projective cover of $i$, where $\bar{e}_i$ is the image of $e_i$ in $k\bar{G}$. Such a family is obtained by lifting one diagonal matrix unit from each simple factor modulo the radical, since $\OO$ is complete. Let $e'=\sum_i e_i$ and $\Lambda=e'\OO\bar{G} e'$. Then $k\otimes_{\OO}\Lambda$ is a basic algebra of $k\bar{G}b$.

Let $S_i$ consist of the $\chi\in\Irr(b)$ for which $\chi^\circ$ contains $i$. Each $\chi\in\Irr(b)$ is fixed by the Galois group of $\overline{K}$ over $K$, since the restrictions $\chi^\circ$ are distinct and $K$ contains all roots of unity of order prime to $3$. Its central idempotent $e_\chi$ thus belongs to $K\bar{G}$. The rank of $e_i$ on an absolutely simple module of character $\chi$ is the multiplicity of $i$ in $\chi^\circ$, hence $1$ for $\chi\in S_i$ and $0$ otherwise. Thus the module $K\bar{G} e_\chi e_i$ has the character $\chi$ for $\chi\in S_i$, and $K$ is a splitting field for the block. Choose matrix units in each factor of $K\otimes_{\OO}\Lambda$ with the images of the $e_i$ on the diagonal. Then
\begin{equation*}
 \Lambda_{ij}=e_i\Lambda e_j\subset K^{S_i\cap S_j}
\end{equation*}
is an $\OO$-lattice spanning $K^{S_i\cap S_j}$ over $K$. For $x\in\Lambda_{ij}$ and $y\in\Lambda_{jl}$ we obtain $xy$ by extending both vectors by zero to $\Irr(b)$ and multiplying them coordinatewise.

By \cite[Theorem~1.1]{KM13} applied to $b$ the $3$-part of $|\bar{G}|/\chi_1(1)$ is $9$. Thus the symmetrising form of $\OO\bar{G}$ given by the coefficient at $1$ restricts to a unit times $\frac{1}{9}\sum_{\chi\in\Irr(b)}u_\chi\chi$ on $\Lambda$, where $u_\chi=\chi(1)/\chi_1(1)$. Write $\bar{u}_\chi$ for its image in $k$. By Proposition~\ref{g4:numbers}(ii) and $t\equiv1$ modulo $3$ we have
\begin{equation*}
 \bar{u}_{\chi_1}=\bar{u}_{\chi_3}=1,\qquad\bar{u}_{\chi_2}=\bar{u}_{\psi_i}=-1\quad (1\le i\le3).
\end{equation*}
Hence $\Lambda_{ij}$ and $\Lambda_{ji}$ are dual for the pairing $\frac{1}{9}\sum_{\chi\in S_i\cap S_j}u_\chi x_\chi y_\chi$.

For diagonal entries we have
\begin{equation*}
 \Lambda_{ii}=\OO1+3M_i,\qquad M_i=\{y\in\OO^{S_i}:\sum_{\chi\in S_i}u_\chi y_\chi\in3\OO\}.
\end{equation*}
Indeed the coordinates lie in $\OO$ since they are elements of $K$ integral over $\OO$. Their residues agree, since the ring $\Lambda_{ii}$ is local with residue field $k$. Pairing $1$ with $\Lambda_{ii}$ gives the inclusion from left to right. The pairing is integral on the right side by the definition of $M_i$ and integrality at $(1,1)$. Equality follows by self-duality. The lattice $M_i$ depends only on the set $S_i$ and on the residues $\bar{u}_\chi$ with $\chi\in S_i$, and by Proposition~\ref{g4:numbers} these are the same for all $G$ and $\hat{b}$. Hence the rings $\Lambda_{ii}$ are independent of $G$ and $\hat{b}$ up to isomorphism.

\proofstep{The order $\Lambda$ is determined up to isomorphism by four subspaces $D_i\subseteq k^{S_i\cap S_V}$ with $i\in\{U,W_1,W_2,W_3\}$.}
Let $\mathcal{J}=\{U,W_1,W_2,W_3\}$. For $i\in\mathcal{J}$ let $S_{iV}=S_i\cap S_V$. We have
\begin{equation*}
 S_{UV}=\{\chi_2,\psi_1,\psi_2,\psi_3\},\qquad
 S_{W_jV}=\{\chi_3,\psi_j\}.
\end{equation*}
For distinct $i,j\in\mathcal{J}$ the set $S_i\cap S_j$ is a singleton. By conjugation with diagonal matrices in the simple factors of $K\otimes_{\OO}\Lambda$ we may assume that the image of $\Lambda_{iV}$ under each coordinate projection is $\OO$ for every $i\in\mathcal{J}$. Indeed, if the diagonal entries for $V$ and $i$ are $1$ and $a$, respectively, then conjugation multiplies the corresponding coordinate by $a$. Since $\Lambda_{iV}\Lambda_{Vi}$ lies in the radical of $\Lambda_{ii}$, all coordinates of $\Lambda_{Vi}$ lie in $3\OO$. By duality
\begin{equation*}
 3\OO^{S_{iV}}\subseteq\Lambda_{iV}\subseteq\OO^{S_{iV}}.
\end{equation*}
Thus $\Lambda_{iV}$ is the inverse image of a subspace $D_i\subseteq k^{S_{iV}}$, and $\frac{1}{3}\Lambda_{Vi}$ is the inverse image of its orthogonal complement for the form $\sum_{\chi\in S_{iV}}\bar{u}_\chi x_\chi y_\chi$.

We show for $i\in\mathcal{J}$ that every diagonal matrix that maps $D_i$ into itself is a scalar matrix. Consider
\begin{equation*}
 R=\bigoplus_{i\in\mathcal{I}}3M_i/3\Lambda_{ii}\subset k\otimes_{\OO}\Lambda .
\end{equation*}
Each summand is the radical of $k\otimes_{\OO}\Lambda_{ii}$ and has dimension $|S_i|-1$. Thus $\dim R=4+4+3=11$. The centre of $k\otimes_{\OO}\Lambda$ is isomorphic to the centre of $k\bar{G}b$ and has dimension $|\Irr(b)|=6$. As $1\notin R$, the central elements in $R$ form a subspace of dimension at most $5$ and hence of codimension at least $6$ in $R$.

An element represented by $(3y_i)_i$ is central if and only if $(y_i-y_j)\Lambda_{ij}\subseteq\Lambda_{ij}$ for all $i\ne j$. This holds whenever $|S_i\cap S_j|=1$. For $i\in\mathcal{J}$ and $j=V$ it means that the residues of $y_i-y_V$ on $S_{iV}$ preserve $D_i$ by coordinatewise multiplication. As $\Lambda_{iV}$ and $\Lambda_{Vi}$ are dual, the condition for the pair $(V,i)$ is equivalent to this one. Since scalars preserve $D_i$, we obtain at most $|S_{iV}|-1$ equations for this pair. The bounds sum to $3+1+1+1=6$. Hence each is attained. This proves the assertion.

Consequently neither $D_i$ nor its orthogonal complement contains a coordinate line, since otherwise the projection onto it would preserve $D_i$. Both therefore project onto every coordinate. For distinct $i,j\in\mathcal{J}$ it follows that $\Lambda_{iV}\Lambda_{Vj}=3\OO$ on the single common coordinate. Hence $\Lambda_{ij}$ and $\Lambda_{ji}$ both contain $3\OO$ and equal it by duality. This leaves only the four spaces $D_i$.

\proofstep{The order $\Lambda$ is independent of $G$ and $\hat{b}$ up to isomorphism.}
Each $D_{W_j}$ is a line spanned by a vector with both coordinates nonzero. By conjugation with invertible diagonal matrices we can make each of them the span of $(1,1)$, changing only the entries for $W_j$. To determine $D_U$ we use the antiautomorphism induced by $g\mapsto g^{-1}$ on $\bar{G}$ and the automorphism induced by $\tilde{g}$. Both preserve the classes of $e_U$ and $e_V$, since $U$ and $V$ are fixed by $\tilde{g}$ and are self-dual by Proposition~\ref{g4:numbers}(ii),(iii). Applying the Krull--Schmidt theorem to the decompositions of the regular module given by $e_U,e_V,b-e_U-e_V$ and their images, we may compose each map with an inner automorphism such that it fixes $e_U$ and $e_V$.

Each map permutes the simple factors $K\bar{G}e_\chi$ of $K\bar{G} b$. For $\chi\in S_{UV}$ the spaces $e_UK\bar{G}e_\chi e_V$ and $e_VK\bar{G}e_\chi e_U$ have dimension $1$. Hence both maps permute the coordinates of Step~2 and multiply them by nonzero elements of $K$. After the compositions with inner automorphisms the antiautomorphism maps $\Lambda_{UV}$ onto $\Lambda_{VU}$, and the automorphism maps $\Lambda_{UV}$ onto itself. By Step~2 each coordinate projection maps $\Lambda_{UV}$ onto $\OO$ and $\Lambda_{VU}$ onto $3\OO$. Hence the antiautomorphism followed by division by $3$ induces a map from $D_U$ onto its orthogonal complement, and the automorphism induces a map from $D_U$ onto itself. Both maps permute the coordinates and multiply them by nonzero elements of $k$. In particular, $\dim D_U=2$.

The four coordinates on $D_U$ give points of the projective line of its dual. The automorphism given by $\tilde{g}$ acts on this line as an element of $\PGL_2(k)$ that fixes the point at $\chi_2$ and permutes the points at $\psi_1,\psi_2,\psi_3$ transitively. If two of the points at $\psi_1,\psi_2,\psi_3$ coincided, then all three would coincide by transitivity. The common kernel of the three coordinate forms on $D_U$ would then be the coordinate line at $\chi_2$, contrary to Step~2. Hence the element of $\PGL_2(k)$ has order $3$. With the fixed point at infinity it acts by translation, since $k$ has characteristic $3$. Taking one of the three points as origin and scaling the translation to $z\mapsto z+1$, we obtain $0,1,-1$ in some order. Thus after renumbering $\psi_j,W_j$ and rescaling by diagonal units at the entries for $U$ we have, with the coordinates in the order $\chi_2,\psi_1,\psi_2,\psi_3$,
\begin{equation*}
 D_U=\{(x,y,y+x,y-x):x,y\in k\}.
\end{equation*}
All lattices are now determined, since only the residues $\bar{u}_\chi$ occur in their descriptions. Thus $k\otimes_{\OO}\Lambda$ is independent of $G$ and $\hat{b}$ up to isomorphism. Taking $G=\SL_3(4)$ proves the proposition.
\end{proof}

Kunugi \cite[Theorem~1.2]{Ku00} proved Proposition~\ref{g4:order} in case (a) of Proposition~\ref{g4:numbers}.

\subsection{Blocks with inertial quotient isomorphic to \texorpdfstring{$Q_8$}{Q8}}\label{g4:criterionsec}

Every element of order $4$ in $\GL_2(3)$ has the characteristic polynomial $x^2+1$ and hence determinant $1$. Since $Q_8$ is generated by elements of order $4$, the group $\GL_2(3)$ has only one subgroup that is isomorphic to $Q_8$, namely the normal Sylow $2$-subgroup of $\SL_2(3)$.

\begin{theorem}\label{g4:criterion}
Let $p=3$, and let $k$ be an algebraic closure of $\FF_3$. Let $V_0$ be an elementary abelian group of order $9$, and let $A_0=k[V_0\rtimes Q_8]$, where $Q_8$ acts faithfully on $V_0$, and let $D_0$ be the principal block algebra of $k\PSL_3(4)$. Let $G$ be a finite group, let $b$ be a block of $kG$ with a defect group $P\iso C_3\times C_3$, and let $E$ be the inertial quotient of $b$. Suppose that every element of $E$ acts on the vector space $P$ over $\FF_3$ with determinant $1$ and that $kGb$ is Morita equivalent to $A_0$ or to $D_0$. Then the following hold.
\begin{enumerate}
\item We have $E\iso Q_8$.
\item The block algebra of the Brauer correspondent of $b$ in $k\Norm_G(P)$ is Morita equivalent to $A_0$.
\item Condition~\eqref{eq:strong} holds for $b$.
\end{enumerate}
\end{theorem}

\begin{proof}
We use the notation~\eqref{eq:notation}.

\proofstep{We have $E\iso Q_8$, and $B$ is Morita equivalent to $A_0$.}
The uniqueness of the subgroup of $\GL_2(3)$ isomorphic to $Q_8$ shows that $A_0$ is determined up to isomorphism and that $Q_8$ acts on $V_0$ with determinant $1$.

The number of isomorphism classes of simple modules and the dimension of the centre are invariant under Morita equivalences. For $A$ these numbers are $l(b)$ and $|\Irr(b)|$. The algebra $A_0$ has only one block, because $V_0$ is a normal $3$-subgroup of $V_0\rtimes Q_8$ that contains its centraliser. The inertial quotient of this block is $Q_8$. The simple $A_0$-modules are the five simple $kQ_8$-modules, because $V_0$ acts trivially on them. By Lemma~\ref{g4:form}(i) the centre of $A_0$ has the dimension $5+8/8=6$. The algebra $D_0$ has five simple modules, and its centre has the dimension $6$, by Proposition~\ref{g4:numbers} for the principal block of $k\SL_3(4)$. Hence $l(b)=5$ and $|\Irr(b)|=6$. By Lemma~\ref{g4:form}(i) the group $E$ is isomorphic to a subgroup of $Q_8$ with $8/|E|=1$, and $H^2(E,k^\times)=0$. Therefore $E\iso Q_8$. By Lemma~\ref{lem:kuelshammer}(i) and~(ii) the algebra $B$ is Morita equivalent to $k[P\rtimes E]$, and $k[P\rtimes E]\iso A_0$.

\proofstep{Condition~\eqref{eq:strong} holds for $b$.}
If $A$ is Morita equivalent to $A_0$, then~\eqref{eq:strong} holds for $b$ by Theorem~\ref{r2:uniform} for $s=0$ and the algebra $A_0$. Suppose that $A$ is Morita equivalent to $D_0$. By Proposition~\ref{g4:numbers} for the principal block of $k\SL_3(4)$ the simple $D_0$-modules have the dimensions $1$, $20-1=19$ and $35-20=15$, and there are three of dimension $15$. Craven and Rouquier \cite[Sections~3.1.1, 5.2 and~5.4.1]{CR13} proved that there is an equivalence from $\Db(D_0)$ to $\Db(A_0)$ that is perverse with respect to a function $\pi$ in the sense of Definition~\ref{r2:perverse}. The value of $\pi$ is $0$ on the module of dimension $1$, $2$ on the module of dimension $19$ and $3$ on the modules of dimension $15$.

By Proposition~\ref{g4:numbers}(iii) the Cartan number of a simple $D_0$-module $S$ with itself is $2$ if $\pi(S)=3$, and it is $5$ otherwise. The Cartan number of $S$ and a simple module $S'$ with $\pi(S')=3$ is $1$ if $\pi(S)=0$, and it is $2$ if $\pi(S)=2$. Thus a permutation preserving the Cartan matrix permutes the three modules of dimension $15$ among themselves and fixes each of the two remaining modules. We apply Theorem~\ref{r2:uniform} with $s=1$, taking $D_0$ and $A_0$ in place of $A_0$ and $A_1$, respectively. Since $\pi$ is constant on the three modules of dimension $15$, every permutation preserving the Cartan matrix preserves $\pi$. Thus condition~(b) holds. Hence~\eqref{eq:strong} holds for $b$.
\end{proof}

\subsection{Central quotients at odd primes}

\begin{theorem}\label{g4:main}
Suppose that $p$ is odd. Let $\mathbf{G}$, $F$, $G$ and $q$ be as in Definition~\textup{\ref{g3:set}}. Let $Z$ be a subgroup of $\Zent(G)$, let $b$ be a block of $k[G/Z]$ with an abelian defect group $P$, let $\hat{b}$ be the block of $kG$ with image $b$, and let $D$ be a defect group of $\hat{b}$. Suppose that $p$ is bad for $\mathbf{G}$ or that $D$ is not abelian. Suppose that~\eqref{eq:strong} holds for every block with a defect group isomorphic to $P$ of every finite group $J$ such that $|J:\Zent(J)|<|G:\Zent(G)|$ and $J/\Zent(J)$ is isomorphic to a section of $G/\Zent(G)$. Then~\eqref{eq:strong} holds for $b$.
\end{theorem}

\begin{proof}
Let $Z_p$ be the group of all $p$-elements of $Z$. By Proposition~\ref{g3:central}(i) the block $\hat{b}$ is the only block of $kG$ with image $b$, we have $Z_p\le D$, and $DZ/Z$ is a defect group of $b$. We may suppose that $P=DZ/Z$.

\proofstep{We may suppose that $Z$ is a $p$-group. If $D$ is not abelian, then $Z\neq1$, and $\mathbf{G}$ has type $\mathsf{A}$ or $\mathsf{E}_6$.}
By Proposition~\ref{g3:central}(ii) the image $b_1$ of $\hat{b}$ in $k[G/Z_p]$ is a block, and~\eqref{eq:strong} holds for $b$ if it holds for $b_1$. The group $D/Z_p$ is a defect group of $b_1$ by Lemma~\ref{lem:quotient}(ii). It is isomorphic to $P$, because $D\cap Z=Z_p$. Hence the hypotheses of the theorem hold for $Z_p$ and $b_1$ in place of $Z$ and $b$, and we may replace $Z$ and $b$ by $Z_p$ and $b_1$. Then $Z\le D$ and $P=D/Z$. If $D$ is not abelian, then $Z\neq1$, because $D/Z$ is abelian. In this case the odd prime $p$ divides $|\Zent(G)|$, and $\mathbf{G}$ has type $\mathsf{A}$ or $\mathsf{E}_6$ by \cite[Corollary~24.13 and Table~24.2]{MT11}.

\proofstep{We may suppose that $F$ is a Frobenius endomorphism and that $\hat{b}$ belongs to an isolated element.}
If $F$ is not a Frobenius endomorphism, then $\Zent(G)=1$ by Section~\ref{g3:cochar} and \cite[Corollary~24.13 and Table~24.2]{MT11}. In this case $D$ is abelian by Step~1. Hence $p$ is bad for $\mathbf{G}$ by hypothesis, and~\eqref{eq:strong} holds for $b$ by Lemma~\ref{g4:ree}. Suppose that $F$ is a Frobenius endomorphism. If $p$ is bad for $\mathbf{G}$, then $\mathbf{G}$ is of exceptional type. Otherwise $D$ is not abelian by hypothesis, and $\mathbf{G}$ has type $\mathsf{A}$ or $\mathsf{E}_6$ by Step~1. Hence $\Zent(\mathbf{G})$ is cyclic by \cite[Table~9.2]{MT11}. If $\hat{b}$ belongs to an element that is not isolated, then~\eqref{eq:strong} holds for $b$ by Proposition~\ref{g4:isolated}.

\proofstep{The theorem holds if $D$ is abelian.}
In this case $p$ is bad for $\mathbf{G}$ by hypothesis, and~\eqref{eq:strong} holds for $\hat{b}$ by Theorem~\ref{g4:bad}. Hence it holds for $b$ by Proposition~\ref{g3:central}(iii).

\proofstep{Suppose that $D$ is not abelian. Then $p=3$, $Z=\Zent(G)$ and $P\iso C_3\times C_3$, and every element of the inertial quotient of $b$ acts on $P$ with determinant $1$. Moreover, $G$ is isomorphic to $\SL_3(\varepsilon q)$ or $\mathsf{E}_6(\varepsilon q)$ with $\varepsilon\in\{1,-1\}$ such that $q-\varepsilon$ is divisible by $3$ and not by $9$, and in the first case $\hat{b}$ is the principal block of $kG$.}
Suppose that $\mathbf{G}$ has type $\mathsf{A}$. By Section~\ref{g3:cochar} the number $q$ is a power of $r$, and the number $\delta$ defined there is $1$ or $2$. By \cite[Remark~2.2.5(b)]{GLS98} the isogeny $F$ is determined by $q$ and $\delta$ up to conjugation by an automorphism of the algebraic group $\mathbf{G}$. Hence we may suppose that $\mathbf{G}=\SL_n(\overline{\FF}_r)$ and $G=\SL_n(\varepsilon q)$ with an integer $n\ge2$ and $\varepsilon\in\{1,-1\}$. By Proposition~\ref{g4:typeA} we have $p=n=3$, the number $q-\varepsilon$ is divisible by $3$ and not by $9$, the group $D$ has order $27$, and $\hat{b}$ is the principal block of $kG$. Hence $|\Zent(G)|=3$.

Suppose that $\mathbf{G}$ has type $\mathsf{E}_6$. As $p$ divides $|\Zent(G)|$, by \cite[Table~24.2]{MT11} we have $p=3=|\Zent(G)|$ and $G=\mathsf{E}_6(\varepsilon q)$ with $\varepsilon\in\{1,-1\}$ such that $3$ divides $q-\varepsilon$. The group $D/\Zent(G)$ is a quotient of $D/Z$. Hence it is abelian, and by Proposition~\ref{g4:esix} the number $q-\varepsilon$ is not divisible by $9$ and $|D|=27$.

In both cases $|\Zent(G)|=3$ and $Z\neq1$. Hence $Z=\Zent(G)$ and $|P|=9$. The group $P$ is not cyclic, because $D$ is not abelian. Therefore $P\iso C_3\times C_3$. The assertion on the inertial quotient holds by Lemma~\ref{g4:form}(ii).

\proofstep{The theorem holds if $D$ is not abelian.}
Let $\varepsilon$ be as in Step~4. If $\varepsilon=1$ or if $\mathbf{G}$ has type $\mathsf{E}_6$, then $k[G/Z]b$ is Morita equivalent to the principal block algebra of $k\PSL_3(4)$ by Proposition~\ref{g4:order}. Otherwise $G=\SU_3(q)$ and $b$ is the principal block of $k\PSU_3(q)$, with $q$ congruent to $2$ or $5$ modulo $9$. By \cite[Theorem~0.2 and Remark~0.3]{KK01} the algebra $k[G/Z]b$ is Morita equivalent to $k[P\rtimes Q_8]$ with $Q_8$ acting faithfully on $P$. In both cases~\eqref{eq:strong} holds for $b$ by Theorem~\ref{g4:criterion}.
\end{proof}

\section{The other quasisimple groups}

In this section we prove~\eqref{eq:strong} for all blocks of finite groups with abelian defect groups if $p=2$, and for the blocks with abelian defect groups of several families of quasisimple groups if $p$ is odd. We use the conventions of Sections~\ref{sec:results} and~\ref{sec:prelim}.

\begin{theorem}\label{g5:all}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$, $G$ a finite group and $b$ a block of $kG$ with an abelian defect group. Suppose that one of the following holds.
\begin{enumerate}
\item We have $p=2$.
\item The prime $p$ is odd, and $G$ is a quasisimple group with $G/\Zent(G)\iso\Alt_n$ for an integer $n\ge5$.
\item The prime $p$ is odd, and $G$ is a quasisimple group with $p\nmid|\Zent(G)|$ such that $G/\Zent(G)$ is a simple group of Lie type in characteristic $p$ in the sense of~\cite[Definition~2.2.8]{GLS98}.
\item We have $p=3$, and $G$ is a quasisimple group with $3\nmid|\Zent(G)|$ such that $G/\Zent(G)$ is isomorphic to $\PSL_3(4)$ or $M_{22}$.
\item We have $p=5$, and $G$ is isomorphic to the commutator subgroup of ${}^2\mathsf{F}_4(2)$.
\end{enumerate}
Then~\eqref{eq:strong} holds for $b$.
\end{theorem}

We prove (i), (ii), (iii) and (iv) in Theorems~\ref{g5:ptwo}, \ref{sp:main}, \ref{g5:lie} and~\ref{g5:l34}, respectively, and (v) in Proposition~\ref{g5:tits}. Even when a derived equivalence between $b$ and its Brauer correspondent is known, one still has to prove invariance under $\cA(G,b,P)$ for a defect group $P$ of $b$.

\subsection{Families of objects in a derived category}

Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$ and $B$ a symmetric $k$-algebra. A group $\Gamma$ \emph{acts on $B$ by semilinear automorphisms} if it acts on $B$ by ring automorphisms that map $k$ onto $k$. Then for every $\gamma\in\Gamma$ the twist $Y\mapsto\via{\gamma}{Y}$, see~\eqref{eq:twistdef}, is an equivalence of the triangulated category $\Db(B)$ with itself. In this case a family $(Y_1,\dots,Y_n)$ of objects of $\Db(B)$ is called \emph{$\Gamma$-stable} if for all $\gamma\in\Gamma$ and all $i$ the object $\via{\gamma}{Y_i}$ is isomorphic to some $Y_j$.

\begin{lemma}\label{g5:last}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$, $B$ a symmetric $k$-algebra and $\Gamma$ a group acting on $B$ by semilinear automorphisms. Let $Y_1,\dots,Y_n$ be objects of $\Db(B)$ which satisfy~\eqref{eq:orth} and generate $\Db(B)$ as a triangulated category. If $(Y_1,\dots,Y_{n-1})$ is $\Gamma$-stable, then $\via{\gamma}{Y_n}\iso Y_n$ for all $\gamma\in\Gamma$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:rickardsimples} there is a two-sided tilting complex $W$ for a symmetric algebra $D$ and $B$ such that the $S_i=W\otimes_BY_i$ are the simple $D$-modules up to isomorphism. For $\gamma\in\Gamma$ let $U_\gamma=W\otimes_B\via{\gamma}{Y_n}$. Choose a bounded complex representing $Y_n$. Its twists have nonzero terms in the same degrees. Since $W$ is bounded, only finitely many integers $j$ satisfy $H^j(U_\gamma)\ne0$ for some $\gamma\in\Gamma$. Let $l$ and $r$ be the least and greatest of these integers. Then $l\le0\le r$ since $U_1=S_n$.

Choose $\gamma,\delta\in\Gamma$ with $H^r(U_\gamma)\ne0$ and $H^l(U_\delta)\ne0$. For $i<n$ and $m\le0$ we have $\Hom(U_\gamma,S_i[m])=0=\Hom(S_i,U_\delta[m])$ by~\eqref{eq:orth}, since twists permute $Y_1,\dots,Y_{n-1}$ up to isomorphism. Thus every simple quotient of $H^r(U_\gamma)$ and every simple submodule of $H^l(U_\delta)$ is isomorphic to $S_n$ by truncation. Hence there is a composite
\begin{equation*}
 U_\gamma\longrightarrow S_n[-r]\longrightarrow U_\delta[l-r]
\end{equation*}
which is nonzero on $H^r$. We apply the inverse equivalence to this composite and twist by $\gamma^{-1}$ and $\delta^{-1}$, respectively. On applying $W\otimes_B-$ again we obtain nonzero maps
\begin{equation*}
 S_n\longrightarrow U_{\gamma^{-1}\delta}[l-r],\qquad U_{\delta^{-1}\gamma}\longrightarrow S_n[l-r].
\end{equation*}
The target of the first map has cohomology only in degrees at least $r$, and the target of the second is concentrated in degree $r-l$. By truncation the first map would be zero if $r>0$, and the second would be zero if $r-l>r$. Hence $r\le0$ and $r-l\le r$. Thus $r=l=0$ and we may take $\delta=\gamma$ for any $\gamma\in\Gamma$. The composite through $S_n$ is then invertible since $\End(U_\gamma)\iso k$ by~\eqref{eq:orth}. Hence $U_\gamma\iso S_n$, as required.
\end{proof}

\begin{lemma}\label{g5:trace}
Let $k$ be a field, $B$ a finite dimensional $k$-algebra, $X,Y$ bounded complexes of $B$-modules and $l$ an integer. Suppose that the complexes obtained from $X,Y$ by setting all terms of degree less than $l$ equal to $0$ are isomorphic. Suppose that for each $m<l$ the modules $X^m$ and $Y^m$ are isomorphic and projective and
\begin{equation*}
 \Hom_B(X^m,H^{m+1}(X))=0=\Hom_B(Y^m,H^{m+1}(Y)).
\end{equation*}
Then $X$ and $Y$ are isomorphic as complexes.
\end{lemma}
\begin{proof}
We use the argument of Holloway~\cite[Section~4.3]{Holloway03} and Robbins~\cite[pp.~7--8]{Robbins08}. We extend the isomorphism one degree at a time, starting with $m=l-1$. Suppose that it is defined in degrees greater than $m$. It gives an isomorphism between the kernels in degree $m+1$. The image of $d_X^m$ is the sum of the images of all maps from $X^m$ to $\ker d_X^{m+1}$, since every such map vanishes in $H^{m+1}(X)$. The same holds for $Y$. Since $X^m$ and $Y^m$ are isomorphic, the isomorphism of kernels maps $\operatorname{im}d_X^m$ onto $\operatorname{im}d_Y^m$. Each surjection from a projective module is the direct sum of a projective cover and a zero map, up to isomorphism. By uniqueness of projective covers and the Krull--Schmidt theorem the domains of the two zero maps are isomorphic. So the isomorphism extends to degree $m$, as required.
\end{proof}

\subsection{Blocks of full defect}

\begin{lemma}\label{g5:ti}
Assume the notation~\eqref{eq:notation} with $P\ne1$, and let $\Gamma$ be the group in~\eqref{eq:allgamma}. We use the quotient $\cP_{>1}(A,B)$ of Section~\textup{\ref{sec:glue}}. Suppose that $P$ is a Sylow $p$-subgroup of $G$ and $e=c$. Then the following hold.
\begin{enumerate}
\item We have $\br_Q(b)=e_Q$ and $\br_Q(c)=f_Q$ for all $Q\le P$. Every $p$-permutation $(A,B)$-bimodule whose vertices are conjugate to subgroups of $\DD P$ belongs to $\cP_1(A,B)$.
\item Suppose that for every $1<Q\le P$ the map $B_Q\to A_Q$, $x\mapsto e_Qx$, is an isomorphism of algebras. Then $bkGc$ belongs to $\cP_1(A,B)$, its image in $\Kb(\cP_{>1}(A,B))$ is normalised, invertible and $\Gamma$-invariant, and $(bkGc)_Q$ is a Rickard complex of $(A_Q,B_Q)$-bimodules for all $1<Q\le P$. Moreover $M\mapsto cM$ induces a $k$-linear equivalence $\Dsg(A)\to\Dsg(B)$ which commutes with twists by $\Gamma$ up to isomorphism.
\item Suppose that the hypothesis of \textup{(ii)} holds. Let $S_1,\dots,S_n$ be the simple $A$-modules up to isomorphism. If there is a $\Gamma$-stable family $(Y_1,\dots,Y_n)$ of objects of $\Db(B)$ that satisfies~\eqref{eq:orth} and $Y_i\iso cS_i$ in $\Dsg(B)$ for all $i$, then~\eqref{eq:strong} holds for $b$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Since $e=c$, we have $I=H$. Let $Q\le P$. By Lemma~\ref{lem:pairs}(v) each block occurring in $\br_Q(b)$ is of the form ${}^ge_U$ for some $U\le P$ and $g\in G$ with ${}^gU=Q$. As $P$ is abelian, ${}^gP$ and $P$ are Sylow $p$-subgroups of $\Cent_G(Q)$. Hence ${}^{xg}P=P$ for some $x\in\Cent_G(Q)$, and $xg\in H=I$. The element $x$ fixes the blocks of $k\Cent_G(Q)$, and ${}^{xg}U=Q$. Therefore ${}^ge_U={}^{xg}e_U=e_Q$ by Lemma~\ref{lem:pairs}(ii), and $\br_Q(b)=e_Q$. For $H$ each block in $\br_Q(c)$ equals ${}^hf_U$ for some $U\le P$ and $h\in H=I$ with ${}^hU=Q$. Thus ${}^hf_U=f_Q$ and $\br_Q(c)=f_Q$. Hence for an indecomposable $p$-permutation $(A,B)$-bimodule $M$ with vertex $\DD Q$ we have $M_Q=M(\DD Q)\ne0$, since $\br_Q(b)$ and $\br_Q(c)$ act as the identity on the two sides of $M(\DD Q)$. By Lemma~\ref{lem:vertex}(ii) it belongs to $\cP_1(A,B)$.

(ii) The bimodule $bkGc$ is a direct summand of the permutation module on $(G\times H)/\DD H$. Thus it belongs to $\cP_1(A,B)$ by (i), since $P$ is a Sylow $p$-subgroup of $H$. For $1<Q\le P$ the isomorphism in the hypothesis maps the identity element $f_Q$ of $B_Q$ to $e_Qf_Q$, and therefore $e_Qf_Q=e_Q$. Hence
\begin{equation*}
 (bkGc)_Q=e_Qk\Cent_G(Q)f_Q=A_Q
\end{equation*}
with right action through this isomorphism. This is a Rickard complex, since under the isomorphism it is the regular bimodule. For $Q=P$ we obtain $kCe$ with the action of $J_P$ in Lemma~\ref{lem:vertex}(iii). Thus $bkGc$ is normalised. Let $\gamma\in\Gamma$. As $\gamma(b)=b$ and $\gamma(c)=c$, the map $\via{\gamma}{m}\mapsto\gamma(m)$ is an isomorphism $\via{\gamma}{(bkGc)}\to bkGc$. Hence $bkGc$ is $\Gamma$-invariant. Its image in $\Kb(\cP_{>1}(A,B))$ is invertible by Proposition~\ref{prop:unique}(i).

By Lemma~\ref{r2:hat}(ii) the image of $bkGc$ is also invertible in $\Kb(\smod^\flat(A,B))$. Thus $(bkGc)\dual\otimes_A-$ induces an equivalence $\Dsg(A)\to\Dsg(B)$ by Proposition~\ref{prop:diff}(ii). As $(bkGc)\dual\iso ckGb$, this functor is isomorphic to $M\mapsto cM$. It commutes with twists by $\Gamma$ since every $\gamma\in\Gamma$ fixes $c$.

(iii) We have $(bkGc)\dual\otimes_AS_i\iso cS_i$ for all $i$, and the assertion follows from (ii) and Corollary~\ref{cor:laststep}.
\end{proof}

Under the assumptions of Lemma~\ref{g5:ti}, suppose in addition that $\Cent_G(Q)=\Cent_H(Q)$ for all $1<Q\le P$. Then $e_Q=f_Q$, since both blocks are determined by the same condition in Lemma~\ref{lem:pairs}(ii). Hence $A_Q=B_Q$ and the map in Lemma~\ref{g5:ti}(ii) is the identity.

To construct families as in Lemma~\ref{g5:ti}(iii) we use the extension closure defined before Proposition~\ref{lem:generate}.

\begin{proposition}\label{g5:words}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$, $B$ a symmetric $k$-algebra and $\Gamma$ a group acting on $B$ by semilinear automorphisms. Let $(Y_1,\dots,Y_n)$ be a $\Gamma$-stable family of objects of $\Db(B)$ that satisfies~\eqref{eq:orth} and generates $\Db(B)$ as a triangulated category. Let $J$ be a subset of $\{1,\dots,n\}$ such that the family $(Y_j)_{j\in J}$ is $\Gamma$-stable. We also write $Y_j$ for the image of $Y_j$ in $\Dsg(B)$ for $1\le j\le n$. For every $i\in\{1,\dots,n\}\setminus J$ let $N_i$ be an object of $\Dsg(B)$ with $\Hom_{\Dsg(B)}(Y_j,N_i[-1])=0=\Hom_{\Dsg(B)}(Y_j,N_i)$ for all $j\in J$. Suppose that for every such $i$ there is a triangle
\begin{equation*}
 Y_i\longrightarrow N_i[-1]\longrightarrow L_i\longrightarrow Y_i[1]
\end{equation*}
in $\Dsg(B)$ such that $L_i$ belongs to the extension closure of $\{Y_j:j\in J\}$ in $\Dsg(B)$. Then there is a $\Gamma$-stable family $(Y'_1,\dots,Y'_n)$ of objects of $\Db(B)$ that satisfies~\eqref{eq:orth} and generates $\Db(B)$ as a triangulated category such that the following hold.
\begin{enumerate}
\item We have $Y'_j=Y_j$ for all $j\in J$, and $Y'_i\iso N_i$ in $\Dsg(B)$ for all $i\in\{1,\dots,n\}\setminus J$.
\item If $\gamma\in\Gamma$ and $\via{\gamma}{Y_i}\iso Y_l$ with $1\le i,l\le n$, then $\via{\gamma}{Y'_i}\iso Y'_l$.
\end{enumerate}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:rickardsimples} there is an equivalence from $\Db(B)$ to the bounded derived category of a symmetric algebra $D$ that maps $Y_1,\dots,Y_n$ to the simple $D$-modules $S_1,\dots,S_n$. It induces an equivalence of the singularity categories, since it is given by a two-sided tilting complex. Under the equivalence of the bounded derived categories the twist by an element of $\Gamma$ corresponds to an equivalence of $\Db(D)$ with itself. This equivalence permutes the simple $D$-modules up to isomorphism, because the family $(Y_1,\dots,Y_n)$ is $\Gamma$-stable.

Let $\mathcal{T}=\{S_j:j\in J\}$, let $i\in\{1,\dots,n\}\setminus J$, let $S=S_i$, and let $N$ be the object of $\Dsg(D)$ that corresponds to $N_i$. In an injective hull $I$ of $S$ take the inverse image $F$ of the sum of all submodules of $I/S$ with composition factors in $\mathcal{T}$. This sum has the same property. Since $\soc(I)=S\notin\mathcal{T}$, the module $F$ has no simple submodule in $\mathcal{T}$. Nor does $I/F$, by maximality of $F/S$ in $I/S$. Thus $\Hom_D(R,F)=\Ext_D^1(R,F)=0$ for $R\in\mathcal{T}$.

For every $i\in\{1,\dots,n\}\setminus J$ we replace $S_i$ in the family $(S_1,\dots,S_n)$ by the object $F[1]$ constructed for $i$. Let $l\in\{1,\dots,n\}\setminus J$, let $S'=S_l$, and let $F'$ be the module constructed for $S'$ in the same way. Restriction to the socle embeds $\Hom_D(F,F')$ into $\Hom_D(S,S')$, since every map $F/S\to F'$ vanishes. For $D$-modules $M$ and $M'$ we have $\Hom_{\Db(D)}(M,M'[m])=0$ for $m<0$. By this equality, the injectivity of the restriction map and $\Hom_D(R,F)=\Ext_D^1(R,F)=0$ for $R\in\mathcal{T}$, the new family satisfies~\eqref{eq:orth}. It generates $\Db(D)$ as a triangulated category, since all composition factors of $F/S$ belong to $\mathcal{T}$.

In a triangle $S\to F\to E\to S[1]$ in $\Db(D)$ with $E$ in the extension closure of $\mathcal{T}$, the two equalities $\Hom(R,F[m])=0$ for $R\in\mathcal{T}$ and $m=0,1$ determine $F$ up to isomorphism. Indeed, let $F_1$ be another choice of $F$ for the same $S$. Since $E$ belongs to the extension closure of $\mathcal{T}$, we have $\Hom(E,F_1[m])=0$ for $m=0,1$. Hence restriction gives a bijection $\Hom(F,F_1)\to\Hom(S,F_1)$. The maps extending the two given maps from $S$ are therefore inverse to one another. Let $\gamma\in\Gamma$ and $\via{\gamma}{Y_i}\iso Y_l$, and let $\Theta$ be the equivalence of $\Db(D)$ with itself that corresponds to the twist by $\gamma$. It permutes the modules in $\mathcal{T}$ up to isomorphism, since the family $(Y_j)_{j\in J}$ is $\Gamma$-stable. Hence $l\notin J$ and $\Theta(S)\iso S_l$, and $\Theta$ preserves the extension closure of $\mathcal{T}$ and the two equalities. So the image under $\Theta$ of the triangle of $S\subseteq F$ shows that $\Theta(F)$ is isomorphic to the module constructed for $S_l$. This gives assertion (ii) for the objects $F[1]$.

For $R\in\mathcal{T}$ we have $\Hom(F,R[m])=0$ for $m<0$ since $F$ and $R$ are modules. Thus by Lemma~\ref{lem:qmaps} and the equalities $\Hom_D(R,F)=\Ext_D^1(R,F)=0$ we obtain $\Hom_{\Dsg(D)}(R,F[m])=0$ for $m=0,1$. By hypothesis there is a triangle $S\to N[-1]\to L\to S[1]$ in $\Dsg(D)$ with $L$ in the extension closure of $\mathcal{T}$, and $\Hom(R,N[-1])=0=\Hom(R,N)$ for all $R\in\mathcal{T}$. Applying the uniqueness argument in $\Dsg(D)$ to this triangle and the image of $S\to F\to F/S\to S[1]$, we obtain $F\iso N[-1]$ in $\Dsg(D)$. Thus the image of $F[1]$ in the singularity category is isomorphic to $N$. Let $Y'_j=Y_j$ for all $j\in J$, and for every $i\in\{1,\dots,n\}\setminus J$ let $Y'_i$ be an object of $\Db(B)$ which corresponds to the object $F[1]$ for $S=S_i$. Then the family $(Y'_1,\dots,Y'_n)$ has the properties in the proposition.
\end{proof}

\subsection{Defining characteristic}

\begin{lemma}\label{g5:defining}
Let $p$ be an odd prime and $k$ an algebraic closure of $\FF_p$. Let $G$ be a quasisimple group such that $p\nmid|\Zent(G)|$ and $G/\Zent(G)$ is a simple group of Lie type in characteristic $p$ in the sense of~\cite[Definition~2.2.8]{GLS98}. If $kG$ has a block with an abelian defect group that is not cyclic, then $G$ is isomorphic to $\SL_2(q)$ or $\PSL_2(q)$ for a power $q$ of $p$.
\end{lemma}
\begin{proof}
If $G/\Zent(G)$ is the commutator subgroup of ${}^2\mathsf{G}_2(3)$, then it is isomorphic to $\SL_2(8)$. A nonsplit torus of $\SL_2(8)$ is cyclic of order $9$ and hence is a Sylow $3$-subgroup. Since $3\nmid|\Zent(G)|$, the Sylow $3$-subgroups of $G$ are cyclic, contrary to the hypothesis. In all other cases $G/\Zent(G)$ is the adjoint version of a group of Lie type. Let $\hat{G}$ be the universal version of this group. By~\cite[Theorem~2.2.6(c), (e) and~(f)]{GLS98} it is a group $X$ as in Lemma~\ref{g3:cover} for $\ell=p$, and $\hat{G}/\Zent(\hat{G})\iso G/\Zent(G)$. By this lemma $p\nmid|\Zent(\hat{G})|$ and $G\iso\hat{G}/N$ for a subgroup $N$ of $\Zent(\hat{G})$. By Theorem~\ref{lem:centrallift} $k\hat{G}$ has a block with an abelian defect group that is not cyclic. This defect group is a Sylow $p$-subgroup $U$ of $\hat{G}$ by~\cite[Sections~8.5 and~8.6]{Hum06}.

Let $\hat{P}$ be a proper parabolic subgroup of $\hat{G}$ that contains the Borel subgroup $\Norm_{\hat{G}}(U)$, and let $V=\Osub_p(\hat{P})$. Then $V\le U$, $\Norm_{\hat{G}}(V)=\hat{P}$ and $\Cent_{\hat{G}}(V)=\Zent(V)\Zent(\hat{G})$ by~\cite[Theorem~2.6.5(d),(e)]{GLS98}. As $U$ is abelian, $U\le\Cent_{\hat{G}}(V)$. Since $p\nmid|\Zent(\hat{G})|$, it follows that $U=V$ and $\hat{P}=\Norm_{\hat{G}}(U)$. So no proper parabolic subgroup of $\hat{G}$ contains the Borel subgroup properly. Hence the twisted root system of $\hat{G}$ has rank $1$ by~\cite[Theorem~2.6.5(b)]{GLS98}. As $p$ is odd, $\hat{G}$ is $\SL_2(q)$, $\SU_3(q)$ or ${}^2\mathsf{G}_2(q)$ for a power $q$ of $p$ by~\cite[Proposition~2.3.2(d)]{GLS98}. For $\hat{G}=\SU_3(q)$ or ${}^2\mathsf{G}_2(q)$ the group $U$ is a root group that is not abelian, see the types IV and VII in~\cite[Theorem~2.4.1 and Table~2.4]{GLS98}. So $\hat{G}=\SL_2(q)$, and the lemma follows, since $|\Zent(\hat{G})|=2$.
\end{proof}

\begin{proposition}\label{g5:sl2}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$ and $q>3$ a power of $p$. Then~\eqref{eq:strong} holds for all blocks of $k\SL_2(q)$.
\end{proposition}
\begin{proof}
Let $G=\SL_2(q)$. Condition~\eqref{eq:strong} holds for blocks of defect zero. Let $b$ be a block of positive defect. By~\cite[Theorem~8.5]{Hum06} we may take for $P$ the group of upper unitriangular matrices, a Sylow $p$-subgroup of $G$. We use the notation~\eqref{eq:notation} and~\eqref{eq:allgamma}. Then $H$ consists of the upper triangular matrices in $G$, and $\Cent_G(Q)=P\,\Zent(G)=\Cent_H(Q)$ for $1<Q\le P$. As $C=P\times\Zent(G)$ and $kP$ is local, the blocks of $kC$ are the blocks of $k\Zent(G)$. They are fixed by $H$, since they are central in $kG$. Hence $e=c$ by Lemma~\ref{lem:pairs}(i).

\proofstep{The tilting complexes of Okuyama and Yoshii are constructed from $\Gamma$-invariant semisimple $B$-modules.}
For $\lambda\in\ZZ/(q-1)$ let $T_\lambda$ be the $kH$-module of dimension $1$ on which a matrix with diagonal $(x,x^{-1})$ acts as $x^\lambda$. These are all the simple $kH$-modules since $P$ is a normal $p$-subgroup and $H/P\iso\FF_q^\times$. By~\cite[Theorem~2.5.1]{GLS98} each automorphism of $G$ is a product of a field automorphism and conjugation by an element of $\GL_2(q)$. If it fixes $P$, then this matrix is upper triangular. Thus each $\gamma\in\Gamma$ acts on the $T_\lambda$ by multiplying the indices by a power of $p$.

We use the complexes of Okuyama~\cite{Oku00} and Yoshii~\cite{Yoshii09} as in~\cite[Propositions~5.1 and~5.2]{HLZ23}. For some integer $s$ there are symmetric algebras $A_0=A,\dots,A_{s+1}=B$ and algebra homomorphisms $\rho_t\colon B\to A_t$ with $\rho_0(x)=bx$ and $\rho_{s+1}=\id_B$. We use $\rho_t$ for the right action of $B$ on $A_t$. For $0\le t\le s$ the bimodule $A_t$ induces a stable equivalence of Morita type and has no nonzero projective direct summand. For each such $t$ there is a complex $D_t=(M_t\to A_t)$ of $(A_t,B)$-bimodules in degrees $-1,0$ with $M_t$ projective as a bimodule. As a complex of left modules $D_t$ is a tilting complex, that is, it satisfies the hypotheses on $L$ in Lemma~\ref{lem:twosided} for $A_t$ in place of $B$. The right action of $B$ on $D_t$ induces $\rho_{t+1}\colon B\to A_{t+1}=\End_{\Kb(A_t)}(D_t)^{\op}$.

By~\cite[Section~3.1]{HLZ23} the left $A_t$-module $M_t$ is a projective cover of $A_t\otimes_B U_t$ for a semisimple $B$-module $U_t$. The simple constituents of $U_t$ are the $T_\lambda$ for $\lambda$ in a subset $\mathcal{L}_t$ of $\ZZ/(q-1)$. The multiplicity of each constituent is the dimension of its projective cover over $B$. This dimension is $|P|$, since induction of a simple module from the diagonal subgroup to $H$ gives a projective module with simple head by Frobenius reciprocity. By~\cite[Remark~4.1]{HLZ23} multiplication by $p$ preserves $\mathcal{L}_t$. Hence $U_t$ is $\Gamma$-invariant.

These results over a finite splitting field $k'$ also hold over $k$ by extension of scalars. Suppose that over $k$ the bimodule $A_t$ has a nonzero projective direct summand. This summand, its inclusion and projection in $A_t$ and its inclusion and projection in a free module over $A_t\otimes_k B^{\op}$ are defined over a finite extension of $k'$. Restriction of scalars then contradicts the Krull--Schmidt theorem for a finite direct sum of copies of the bimodule over $k'$.

\proofstep{For $0\le t\le s+1$ there is a two-sided tilting complex $Z_t$ for $A$ and $A_t$ which upon restriction along $\rho_t$ is $\Gamma$-invariant in $\Db(A\otimes_kB^{\op})$ and isomorphic to $bkGc$ in $\Dsg(A\otimes_kB^{\op})$.}
The homomorphism $\rho_0$ maps the identity element $c$ of $B$ to the identity element $b$ of $A$. Hence $bc=b$. As $b$ is central in $kG$, we have $bkGc=kGbc=A$, and $B$ acts on $A$ from the right through $\rho_0$. Every $\gamma\in\Gamma$ fixes $b$ and $c$, and $\via{\gamma}{m}\mapsto\gamma(m)$ is an isomorphism $\via{\gamma}{(bkGc)}\to bkGc$ of $(A,B)$-bimodules. Hence we can take $Z_0=A$. Given $Z_t$ with $t\le s$, choose by Lemma~\ref{lem:twosided} a two-sided tilting complex $W$ for $A_{t+1}$ and $A_t$ with $W\otimes_{A_t}D_t\iso A_{t+1}$ in $\Db(A_{t+1})$. After twisting the left action on $W$ by an automorphism of $A_{t+1}$ we may assume that the isomorphism $\End_{\Kb(A_t)}(D_t)^{\op}\to\End_{A_{t+1}}(A_{t+1})^{\op}$ induced by $W\otimes_{A_t}-$ is the identity on $A_{t+1}$. Thus $W\otimes_{A_t}D_t$ has cohomology only in degree $0$, where it is $A_{t+1}$ with $B$ acting through $\rho_{t+1}$. Applying $W\dual\otimes_{A_{t+1}}-$ gives $W\dual\iso D_t$ in $\Db(A_t\otimes_kB^{\op})$. Hence the two-sided tilting complex $Z_{t+1}=Z_t\otimes_{A_t}W\dual$ restricts to $Z_t\otimes_{A_t}D_t$. In $\Dsg(A\otimes_kB^{\op})$ this tensor product is isomorphic to $Z_t$ since $M_t$ is projective as a bimodule.

For $\gamma\in\Gamma$ consider the equivalence
\begin{equation*}
 \Theta(Y)=Z_t\dual\otimes_A\via{\gamma}{(Z_t\otimes_{A_t}Y)}
 \qquad(Y\in\Db(A_t)).
\end{equation*}
By the induction hypothesis $\Theta(A_t)\iso A_t$. Each term of $Z_t$ is projective as a right $A_t$-module and hence over $B$, since $A_t$ is projective over $B$ by Step~1. Hence the invariance of $Z_t$ and of $U_t$ gives $\via{\gamma}{(Z_t\otimes_BU_t)}\iso\via{\gamma}{Z_t}\otimes_B\via{\gamma}{U_t}\iso Z_t\otimes_BU_t$ in $\Db(A)$. Applying $Z_t\dual\otimes_A-$ therefore gives $\Theta(A_t\otimes_B U_t)\iso A_t\otimes_B U_t$.

As $\Hom(A_t,Y[i])\iso H^i(Y)$, the functor $\Theta$ restricts to an equivalence of module categories. Hence $\Theta(M_t)\iso M_t$ by uniqueness of projective covers. Thus $\Theta(D_t)$ is the cone of a map $M_t\to A_t$. This cone is a tilting complex, since $D_t$ is a tilting complex and $\Theta$ is an equivalence. It has the same terms as $D_t$. By a result of Jensen, Su and Zimmermann~\cite[Corollary~8]{JSZ05} a tilting complex with only two nonzero terms, in adjacent degrees, is determined by these terms up to homotopy equivalence. Hence $\Theta(D_t)\iso D_t$, and $\via{\gamma}{Z_{t+1}}\iso Z_t\otimes_{A_t}\Theta(D_t)\iso Z_{t+1}$ in $\Db(A)$.

Let $V=Z_{t+1}\dual\otimes_A\via{\gamma}{Z_{t+1}}$, with $B$ acting on the right through $\rho_{t+1}$ before twisting. Thus $V\iso A_{t+1}$ in $\Db(A_{t+1})$. Both $Z_{t+1}$ and its twist are isomorphic to $bkGc$ in $\Dsg(A\otimes_kB^{\op})$. Tensoring on the left with $Z_{t+1}\dual$ preserves perfect complexes and gives $V\iso A_{t+1}$ in $\Dsg(A_{t+1}\otimes_kB^{\op})$. Hence $H^0(V)$ and $A_{t+1}$ are stably isomorphic bimodules by Lemma~\ref{lem:singular}(i). They have the same dimension, and $A_{t+1}$ has no nonzero projective direct summand by Step~1 or, for $t=s$, since $B$ is a block algebra of positive defect. Consequently $V\iso H^0(V)\iso A_{t+1}$ in $\Db(A_{t+1}\otimes_kB^{\op})$. Tensoring with $Z_{t+1}$ proves the induction step.

\proofstep{Condition~\eqref{eq:strong} holds for $b$.}
Let $S_1,\dots,S_n$ be the simple $A$-modules up to isomorphism. By Step~2 the equivalence $Z_{s+1}\dual\otimes_A-$ takes them to a $\Gamma$-stable family satisfying~\eqref{eq:orth}. Since $Z_{s+1}\iso bkGc$ in the singularity category, $Z_{s+1}\dual\otimes_AS_i\iso ckGb\otimes_AS_i=cS_i$ in $\Dsg(B)$. As $P$ is a Sylow $p$-subgroup of $G$, $e=c$ and $\Cent_G(Q)=\Cent_H(Q)$ for $1<Q\le P$, the hypotheses of Lemma~\ref{g5:ti}(ii) hold. Hence~\eqref{eq:strong} holds for $b$ by Lemma~\ref{g5:ti}(iii).
\end{proof}

Huang, Li and Zhang~\cite[Remark~4.1]{HLZ23} observed that the Galois group preserves the sets $\mathcal{L}_t$. They used this fact in~\cite[Proposition~5.4]{HLZ23} to construct a Rickard complex over $\FF_p$. This complex is splendid by a result of Chuang~\cite[Proposition~5.6]{HLZ23}. In Proposition~\ref{g5:sl2} we also prove invariance under diagonal and field automorphisms.

\begin{theorem}\label{g5:lie}
Let $p$ be an odd prime and $k$ an algebraic closure of $\FF_p$. Let $G$ be a quasisimple group such that $p\nmid|\Zent(G)|$ and $G/\Zent(G)$ is a simple group of Lie type in characteristic $p$ in the sense of~\cite[Definition~2.2.8]{GLS98}. Then~\eqref{eq:strong} holds for every block of $kG$ with an abelian defect group.
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:cyclic} we consider only blocks whose defect groups are not cyclic. By Lemma~\ref{g5:defining} and Proposition~\ref{g5:sl2} we may assume that $G=\PSL_2(q)$ for a power $q>3$ of $p$. By Theorem~\ref{lem:centrallift} every block of $kG$ is the image of a block of $k\SL_2(q)$, and the defect groups of the two blocks are isomorphic. By~\cite[Theorem~2.5.14(a)]{GLS98}, applied to $\PSL_2(q)$ as a group of Lie type in characteristic $p$, every automorphism of $\PSL_2(q)$ is induced by an automorphism of $\SL_2(q)$, and this automorphism stabilises the centre. So~\eqref{eq:strong} holds by Proposition~\ref{g5:sl2} and Theorem~\ref{lem:centrallift}(ii).
\end{proof}

\subsection{Characteristic \texorpdfstring{$2$}{2}}

\begin{proposition}\label{g5:kleinblock}
Let $k$ be an algebraic closure of $\FF_2$, $G$ a finite group and $b$ a block of $kG$ with a defect group isomorphic to $C_2\times C_2$. Then~\eqref{eq:strong} holds for $b$.
\end{proposition}
\begin{proof}
We use the notation~\eqref{eq:notation} with $p=2$. If $E=1$, then~\eqref{eq:strong} holds by Corollary~\ref{cor:cyclic}. Otherwise $|E|=3$, and $H^2(E,k^\times)=0$. So $B$ is Morita equivalent to $kL$ with $L=P\rtimes E\iso\Alt_4$ by Lemma~\ref{lem:kuelshammer}(i) and~(ii). By Erdmann~\cite{Erd82}, as in~\cite[Corollary~12.1.3 and Proposition~12.2.9]{Linck18}, the algebra $A$ is Morita equivalent to $kL$ or to the principal block algebra $A_0$ of $k\Alt_5$. In the first case~\eqref{eq:strong} holds by Theorem~\ref{r2:uniform} with $s=0$.

Suppose that $A$ is Morita equivalent to $A_0$. Since $L\iso\Alt_4$, we may take $L$ to be the normaliser of a Sylow $2$-subgroup of $\Alt_5$. Let $T_1,T_2,T_3$ be the simple $kL$-modules, where $T_1$ is the trivial module, and for $i=2,3$ let $W_i$ be the uniserial $kL$-module of length $2$ with head $T_1$ and socle $T_i$. By Rickard~\cite[Section~3]{Rickard96}, as in~\cite[Theorem~12.4.2]{Linck18}, there are a $k$-linear equivalence $\Psi\colon\Db(A_0)\to\Db(kL)$ of triangulated categories and a numbering $S_1,S_2,S_3$ of the simple $A_0$-modules such that $S_1$ is the trivial module, $\Psi(S_1)\iso T_1$ and $\Psi(S_i)\iso W_i[1]$ for $i=2,3$. Indeed for $i=2,3$ Linckelmann~\cite[p.~460]{Linck18} represents $\Psi(S_i)$ by the surjection from the projective cover of $T_i$ onto the restriction of $S_i$ to $L$. The kernel has head $T_1$ and socle $T_i$ by the radical layers of the cover. Hence $\Psi$ is perverse with respect to the function $\pi$ with $\pi(1)=0$ and $\pi(2)=\pi(3)=1$.

The ordinary characters in the principal $2$-block of $\Alt_5$ have degrees $1,3,3,5$, and their reductions are $S_1$, $S_1+S_2$, $S_1+S_3$ and $S_1+S_2+S_3$, respectively. So the Cartan number of $S_i$ with itself is $4$ for $i=1$ and $2$ for $i=2,3$. Hence every permutation of $\{1,2,3\}$ that preserves the Cartan matrix of $A_0$ fixes $1$. As $\pi(2)=\pi(3)$, the function $\pi$ satisfies condition (b) of Theorem~\ref{r2:uniform} for $s=1$, and~\eqref{eq:strong} holds by this theorem.
\end{proof}

\begin{lemma}\label{g5:inner}
Assume the notation~\eqref{eq:notation}, and let $X$ be a complex of $(A,B)$-bimodules. Let $(\alpha,1)\in\cA(G,b,P)$ be such that the restriction of $\alpha$ to $H$ is an inner automorphism of $H$. Then $\via{(\alpha,1)}{X}\iso X$ as complexes.
\end{lemma}
\begin{proof}
The pairs $(\intr(h),1)$ with $h\in H$ fix the isomorphism class of $X$. So we may assume that $\alpha$ is the identity on $H$. Let $\gamma=(\alpha,1)$. The $p$-permutation $k[G\times G]$-module $A$ is indecomposable with vertex $\DD P$. The module $\via{(\gamma,1)}{A}$, where $\gamma$ acts only on the left, is the twist of $A$ by the automorphism $(g,g')\mapsto(\alpha(g),g')$ of $G\times G$. This automorphism is the identity on $H\times H$, which contains $\DD P$ and $\Norm_{G\times G}(\DD P)$. Hence $\via{(\gamma,1)}{A}$ is also an indecomposable $p$-permutation module with vertex $\DD P$, and $a\mapsto\via{(\gamma,1)}{a}$ is an isomorphism from $A$ to $\via{(\gamma,1)}{A}$ on restriction to $\Norm_{G\times G}(\DD P)$. So the Brauer constructions of the two modules at $\DD P$ are isomorphic as modules for this normaliser. By Lemma~\ref{lem:maps}(iii) we have $\via{(\gamma,1)}{A}\iso A$. Since $\gamma$ is the identity on $B$, this gives $\via{\gamma}{X}\iso\via{(\gamma,1)}{A}\otimes_AX\iso X$.
\end{proof}

\begin{lemma}\label{g5:order8}
Let $k$ be an algebraic closure of $\FF_2$, let $G$ be the group $J_1$ or ${}^2\mathsf{G}_2(q)$ for an odd power $q$ of $3$, and let $b$ be the principal block of $kG$. Then~\eqref{eq:strong} holds for $b$.
\end{lemma}
\begin{proof}
We use the notation~\eqref{eq:notation} with $p=2$. We have $P\iso C_2\times C_2\times C_2$, and $H/P$ is a group of order $21$ that acts faithfully on $P$. For $q\ge27$ see~\cite[Theorem~6.5.5(f)]{GLS98}. For $J_1$ we have $P\iso C_2\times C_2\times C_2$ and $|H/P|=21$ by~\cite[Table~5.3f]{GLS98}. By the same table the centraliser of an involution of $J_1$ is isomorphic to $C_2\times\Alt_5$. A Sylow $2$-subgroup of $C_2\times\Alt_5$ is its own centraliser in this group. So $\Cent_G(P)=P$, and $H/P$ acts faithfully on $P$. The group ${}^2\mathsf{G}_2(3)$ is the extension of $\SL_2(8)$ by its field automorphisms. Hence in this case $H$ is isomorphic to the group of maps $x\mapsto ux^{2^i}+v$ of $\FF_8$ with $u\in\FF_8^\times$, $v\in\FF_8$ and $i\in\{0,1,2\}$. By~\cite[Theorem~4.36(a)]{CR13} there is a splendid Rickard complex for the principal blocks of $G$ and $H$ over the ring of $2$-adic integers. By reduction modulo $2$ and extension of scalars to $k$ we get a splendid Rickard complex $X$ of $(A,B)$-bimodules that is fixed by $(1,\Frob)$.

We claim that every automorphism $\alpha$ of $H$ is inner. The restriction of $\alpha$ to $P$ normalises the image of $H$ in $\Aut(P)\iso\GL_3(2)$. This image has order $21$. It is the normaliser of a Sylow $7$-subgroup of $\GL_3(2)$, and hence it is its own normaliser. So we may multiply $\alpha$ by an inner automorphism and assume that $\alpha$ is trivial on $P$. For $x\in H$ the elements $\alpha(x)$ and $x$ act on $P$ by the same automorphism. Therefore $z(x)=\alpha(x)x^{-1}$ belongs to $\Cent_H(P)=P$. The map $z$ is a cocycle of $H$ with values in $P$ that is trivial on $P$, and $H^1(H/P,P)=0$, since $|H/P|$ is odd. So $\alpha$ is the conjugation by an element of $P$. For $(\delta,1)\in\cA(G,b,P)$ the restriction of $\delta$ to $H$ is therefore inner. Hence $(\delta,1)$ fixes $X$ up to isomorphism by Lemma~\ref{g5:inner}. These pairs and $(1,\Frob)$ generate $\cA(G,b,P)$. Hence~\eqref{eq:strong} holds for $b$.
\end{proof}

\begin{theorem}\label{g5:ptwo}
Let $k$ be an algebraic closure of $\FF_2$, $G$ a finite group and $b$ a block of $kG$ with an abelian defect group. Then~\eqref{eq:strong} holds for $b$.
\end{theorem}
\begin{proof}
Suppose that~\eqref{eq:strong} fails for a block of $kG_0$ with an abelian defect group, where $G_0$ is a finite group. By Theorem~\ref{th:main} for $G_0$ and the class of all finite abelian $2$-groups there are a quasisimple group $G$ and a block $b$ of $kG$ with an abelian defect group for which~\eqref{eq:strong} fails. The centre of $G$ is cyclic of odd order, and $b$ lies over a faithful linear character of $\Zent(G)$. Moreover $\Cent_P(E)=1$ in the notation~\eqref{eq:notation} with $p=2$. Let $\OO$ be a complete discrete valuation ring of characteristic $0$ with residue field $k$. Choose $\OO$ to contain a primitive root of unity of order $|G|$, and let $\ob$ be the block of $\OO G$ over $b$. By a theorem of Eaton, Kessar, K\"ulshammer and Sambale \cite[Theorem~6.1]{EKKS14} one of the following cases holds. We show that~\eqref{eq:strong} holds for $b$ in each of them. This is a contradiction, which proves the theorem.

\proofcase{The group $G/\Zent(G)$ is $\SL_2(2^a)$ with $a\ge2$, ${}^2\mathsf{G}_2(q)$ with an odd power $q\ge27$ of $3$, or $J_1$, and $\ob$ is the principal block.}
Then $\Zent(G)=1$, because $b$ lies over a faithful character. So~\eqref{eq:strong} holds by Proposition~\ref{g5:sl2} and Lemma~\ref{g5:order8}.

\proofcase{The group $G$ is $\mathrm{Co}_3$, and $b$ is the only block of $kG$ with a defect group isomorphic to $C_2\times C_2\times C_2$.}
Let $R={}^2\mathsf{G}_2(3)$, let $b_0$ be the principal block of $kR$, let $\beta$ be the block of $k\Sym_3$ with trivial defect group, and let $S$ be its simple module. By~\cite[Lemma~4.2(ii),(xi)]{KMN11} there is a subgroup $L=R\times\Sym_3$ of $G$ with $P\le R$ and $\Norm_G(P)\le L$, and $b_0\otimes\beta$ is the Brauer correspondent of $b$ in $kL$. The $k[G\times G]$-module $kGb$ is indecomposable with vertex $\DD P$, and the normaliser of $\DD P$ in $G\times G$ is contained in $\Norm_G(P)\times\Norm_G(P)$ and hence in $G\times L$. Let $M$ be the Green correspondent of $kGb$ in $G\times L$. By a theorem of Koshitani, M\"uller and Noeske~\cite[Theorem~1.5]{KMN11} the Green correspondent $\hat{M}$ of $\OO G\ob$ in $G\times L$ induces a Morita equivalence between $\OO G\ob$ and the block algebra of the block of $\OO L$ over $b_0\otimes\beta$. The proofs of these results use computer calculations. By~\eqref{eq:permlift} reduction to $k$ preserves indecomposability and vertices of $p$-permutation modules. So the reduction of $\hat{M}$ to $k$ is isomorphic to the Green correspondent $M$ of $kGb$, and $M$ induces a Morita equivalence between $kGb$ and $kL(b_0\otimes\beta)$. As $\Frob$ fixes $b$, we have $\via{((1,\Frob),(1,\Frob))}{(kGb)}\iso kGb$. Hence $\via{((1,\Frob),(1,\Frob))}{M}\iso M$, because the Green correspondent is unique up to isomorphism. The module $S$ is projective and defined over $\FF_2$, since it is the natural module for $\Sym_3\iso\GL_2(2)$ after extension of scalars. So $T=M\otimes_{kL}(kRb_0\otimes_kS)$ is a splendid Rickard complex of $(kGb,kRb_0)$-bimodules, and $\via{((1,\Frob),(1,\Frob))}{T}\iso T$. All automorphisms of $G$ are inner by~\cite[Table~5.3j]{GLS98}. So every $\gamma\in\cA(G,b,P)$ is of the form $(\intr(h),\sigma)$ with $h\in H$, and $\via{(\gamma,\gamma')}{T}\iso T$ for $\gamma'=(1,\sigma)$. By Lemma~\ref{g5:order8} condition~\eqref{eq:strong} holds for $b_0$. So it holds for $b$ by Lemma~\ref{lem:transfer}, with $R$ in place of $L$ and $L_0$, with $b_0$ in place of $\beta$ and with $\delta=\gamma'$.

\proofcase{The group $G$ is a normal subgroup of a finite group $\tilde{G}$, and a nilpotent block of $\OO\tilde{G}$ covers $\ob$.}
By a theorem of Puig \cite[3.1 and Corollary~4.3]{Puig11} $\ob$ is inertial. So by~\cite[2.12 and 2.16]{Puig11} there is a bimodule for $\OO G\ob$ and the block of $\OO I$ over $e$ that induces a Morita equivalence and has an endo-permutation module as a source. Let $M$ be the reduction of this bimodule modulo the maximal ideal. By reducing the two isomorphisms of bimodules for this equivalence we see that the $(kGb,kIe)$-bimodule $M$ induces a Morita equivalence. It is a direct summand of the module induced from the reduction to $k$ of the endo-permutation source. Hence $M$ has an endo-permutation module as a source by Lemma~\ref{lem:endosource}. As $c$ is the sum of the $H$-conjugates of $e$ and $e(kHc)e=kIe$, the bimodule $M'=M\otimes_{kI}kH$ induces a Morita equivalence between $A$ and $B$. It is indecomposable, it is induced from $M$, and $M$ is a direct summand of its restriction to $G\times I$. So $M$ and $M'$ have a common source. As $A$ and $B$ are symmetric, $M'\otimes_B{M'}\dual\iso A$ and ${M'}\dual\otimes_AM'\iso B$. So~\eqref{eq:strong} holds for $b$ by Proposition~\ref{prop:endo}.

\proofcase{The block algebra $\OO G\ob$ is Morita equivalent to a block algebra of a group $L_0\times L_1$ with defect groups isomorphic to $P$, where $L_0$ is abelian and the block of $\OO L_1$ covered by this block has a defect group $V\iso C_2\times C_2$.}
Then $P\iso U\times V$ for the Sylow $2$-subgroup $U$ of $L_0$, and $kGb$ is Morita equivalent to $kU\otimes_kkL_1u_1$ for a block $u_1$ of $kL_1$. Let $E_1$ be an inertial quotient of $u_1$. The algebra $kU\otimes_kkL_1u_1$ is a block algebra of $k[U\times L_1]$ with defect group $U\times V$ and inertial quotient $E_1$, which acts trivially on $U$.

For an abelian $2$-group $D$ let $R(D)$ be the quotient of the graded algebra $H^*(D,k)$ by its nilradical. By a theorem of Linckelmann \cite[Theorem~1.1]{Linck10} block cohomology and Hochschild cohomology are isomorphic modulo their nilradicals. For a block with abelian defect group $D$ and inertial quotient $E_D$, every morphism between the subpairs of a maximal Brauer pair is induced by an element of its normaliser by Lemma~\ref{lem:pairs}(iii). Hence the block cohomology is $H^*(D,k)^{E_D}$. As $|E_D|$ is odd, taking $E_D$-invariants is exact. Thus the quotient of the block cohomology by its nilradical is $R(D)^{E_D}$. Hochschild cohomology is invariant under Morita equivalences. So
\begin{equation}\label{g5:hh}
 R(P)^E\iso R(U)\otimes_kR(V)^{E_1}
\end{equation}
as graded algebras.

We write $D$ as a direct product of nontrivial cyclic groups. By the cohomology of cyclic groups and the K\"unneth formula, $R(D)$ is a polynomial ring. It has one generator of degree $1$ for each factor of order $2$ and one of degree $2$ for each factor of order at least $4$. Let $W$ be the component of degree $1$ of $R(P)$. The component of degree $2$ is the sum of $S^2W$ and the image of $\Ext^1_{\ZZ}(P,k)$ under the natural map to $H^2(P,k)$ followed by the quotient map. Indeed, the class of degree $2$ from each cyclic factor is represented by an abelian extension, and the remaining products of classes of degree $1$ lie in $S^2W$. The element $\sum_{x\in E}x$ maps $P$ to $\Cent_P(E)=1$. So it acts as $0$ on $\Ext^1_{\ZZ}(P,k)$ and on the quotient $W$ of $\Hom(P,k)$. As $|E|$ is odd, these $kE$-modules have no nonzero fixed points. So the left side of~\eqref{g5:hh} is $0$ in degree $1$. Hence $U$ has no direct factor of order $2$, and $E_1\ne1$. So $|E_1|=3$, and $\dim W=2$, since $P\iso U\times V$. The kernel of $\Hom(P,k)\to W$ consists of the classes with square zero. In a decomposition of $P$ into cyclic groups it is spanned by the projections from the factors of order at least $4$ onto $\FF_2$. Hence the image of $\Hom(P,\FF_2)$ is an $E$-stable form of $W$ over $\FF_2$. As $W^E=0$, the group $E$ acts on $W$ through the subgroup of order $3$ of $\GL_2(2)$, and a generator of this subgroup has two distinct nontrivial cube roots of unity as eigenvalues. Hence $\dim(S^2W)^E=1$. By exactness of taking invariants, the left side of~\eqref{g5:hh} has dimension $1$ in degree $2$. The right side has dimension $1+r$ in degree $2$, where $r$ is the number of factors in a decomposition of $U$ into nontrivial cyclic groups. Hence $U=1$ and $P\iso C_2\times C_2$, and~\eqref{eq:strong} holds by Proposition~\ref{g5:kleinblock}.
\end{proof}

\subsection{Subgroups of index \texorpdfstring{$2$}{2}}

Let $p$ be an odd prime, $k$ an algebraic closure of $\FF_p$, $\hat{G}$ a finite group and $G$ a subgroup of index $2$ in $\hat{G}$. The \emph{sign automorphism} of $k\hat{G}$ with respect to $G$ is the $k$-algebra automorphism $\tau$ with $\tau(g)=g$ for $g\in G$ and $\tau(g)=-g$ for $g\in\hat{G}\setminus G$. It is a monomial automorphism as in~\eqref{eq:monomial}, and $kG$ is the set of its fixed points.

\begin{lemma}\label{g5:index2}
Let $p$ be an odd prime, $k$ an algebraic closure of $\FF_p$, $\hat{G}$ and $\hat{H}'$ finite groups, and $G$ and $H'$ subgroups of index $2$ in $\hat{G}$ and $\hat{H}'$, respectively. Let $\tau$ and $\tau'$ be the sign automorphisms of $k\hat{G}$ and $k\hat{H}'$ with respect to $G$ and $H'$. Suppose that $b$ is a block of $kG$ that is central in $k\hat{G}$, and that $c'$ is a central idempotent of $k\hat{H}'$ with $\tau'(c')=c'$. Let $X$ be a Rickard complex of $(k\hat{G}b,k\hat{H}'c')$-bimodules with $p$-permutation terms such that $\via{(\tau,\tau')}{X}\hs X$. Suppose that the restriction of $X$ to $G\times H'$ is fixed up to homotopy equivalence by $((1,\Frob),(1,\Frob))$. Then $c'$ is a block of $kH'$, and there is a splendid Rickard complex $Y$ of $(kGb,kH'c')$-bimodules. For all $u\in\hat{G}$, $w\in\hat{H}'\setminus H'$ and $\sigma\in\langle\Frob\rangle$ we have $\via{(\gamma,\gamma')}{Y}\iso Y$ for $\gamma=(\intr(u),\sigma)$ and one of the two pairs $\gamma'=(1,\sigma)$ and $\gamma'=(\intr(w),\sigma)$.
\end{lemma}
\begin{proof}
\proofstep{We may assume that $X=X_0\oplus X_1$ for complexes $X_0$ and $X_1$ of $(kG,kH')$-bimodules that satisfy the equations~\eqref{g5:odd}.}
We may assume that $X$ is minimal. Since homotopy equivalent minimal complexes are isomorphic, there is a $k$-linear automorphism $\varsigma$ of $X$ commuting with the differential such that $\varsigma(xmy)=\tau(x)\varsigma(m)\tau'(y)$ for $x\in k\hat{G}$, $m\in X$ and $y\in k\hat{H}'$. The generalised eigenspaces of $\varsigma$ are complexes of $(kG,kH')$-bimodules. We have $\varsigma(um)=-u\varsigma(m)$ and $\varsigma(mw)=-\varsigma(m)w$ for $u\in\hat{G}\setminus G$, $w\in\hat{H}'\setminus H'$ and $m\in X$. So multiplication by $u$ on the left and multiplication by $w$ on the right exchange the generalised eigenspaces for $\lambda$ and $-\lambda$ for every eigenvalue $\lambda$ of $\varsigma$. Moreover $\lambda\ne-\lambda$, since $\varsigma$ is invertible and $p$ is odd. Choose one eigenvalue in each pair $\{\lambda,-\lambda\}$ and let $X_0$ be the sum of the corresponding generalised eigenspaces and $X_1$ the sum of the others. Then $X=X_0\oplus X_1$ and
\begin{equation}\label{g5:odd}
 uX_0=X_1=X_0w,\qquad uX_1=X_0=X_1w\qquad(u\in\hat{G}\setminus G,\ w\in\hat{H}'\setminus H').
\end{equation}

\proofstep{The complex $X_0$ is a splendid Rickard complex of $(kGb,kH'c')$-bimodules that is indecomposable in the homotopy category, and $c'$ is a block of $kH'$.}
As $\tau'(c')=c'$, we have $c'\in kH'$. The terms of $X_0$ are direct summands of the restrictions of the terms of $X$ to $G\times H'$. So they are $p$-permutation modules that are projective on both sides. We regard $X_0\dual$ and $X_1\dual$ as subspaces of $X\dual=X_0\dual\oplus X_1\dual$. By~\eqref{g5:odd} $X=X_0\oplus X_0w$, and therefore
\begin{equation*}
 X\otimes_{k\hat{H}'}X\dual\iso X_0\otimes_{kH'}X\dual=(X_0\otimes_{kH'}X_0\dual)\oplus(X_0\otimes_{kH'}X_1\dual).
\end{equation*}
The functors $X\otimes_{k\hat{H}'c'}-$ and $X\dual\otimes_{k\hat{G}b}-$ are inverse equivalences on homotopy categories of bimodules by~\eqref{eq:rickard}. By Section~\ref{sec:perm} the evaluation map $X\otimes_{k\hat{H}'}X\dual\to k\hat{G}b$ is the counit of their adjunction. Hence it is a homotopy equivalence. For the symmetrising form given by the coefficient of $1$, the map in degree $0$ sends $m\otimes f$ to $\sum_{g\in\hat{G}} f(g^{-1}m)g$. By~\eqref{g5:odd} it maps the first summand to $kG$ and the second one to the span of $\hat{G}\setminus G$. So it is the direct sum of two maps of complexes of $(kG,kG)$-bimodules, and one of them is a homotopy equivalence $X_0\otimes_{kH'}X_0\dual\to kGb$. The dual decomposition has the same property~\eqref{g5:odd} with the two groups interchanged, since multiplication by an element outside either subgroup exchanges the two dual summands. Applying this decomposition to $X\dual$ in place of $X$, we see that the restriction of the evaluation map $X\dual\otimes_{k\hat{G}}X\to k\hat{H}'c'$ to the summand $X_0\dual\otimes_{kG}X_0$ gives $X_0\dual\otimes_{kG}X_0\hs kH'c'$. So $X_0$ is a Rickard complex. In the homotopy category the endomorphism algebra of $X_0$ is isomorphic to both $\Zent(kGb)$ and $\Zent(kH'c')$, by tensoring with $X_0\dual$ on the right and on the left. As $\Zent(kGb)$ is local, $X_0$ is indecomposable and $c'$ is a block of $kH'$. Thus $X_0$ is splendid.

\proofstep{Let $Y$ be a minimal complex that is homotopy equivalent to $X_0$. Then $Y$ has the properties in the lemma.}
The terms of $Y$ are isomorphic to direct summands of the terms of $X_0$. So $Y$ is a splendid Rickard complex of $(kGb,kH'c')$-bimodules by Step~2. Let $u\in\hat{G}$, $w\in\hat{H}'\setminus H'$ and $\sigma\in\langle\Frob\rangle$, and let $\gamma=(\intr(u),\sigma)$. The maps
\begin{equation*}
 \via{((\intr(u),1),(1,1))}{m}\mapsto um,\qquad\via{((1,1),(\intr(w),1))}{m}\mapsto mw^{-1}
\end{equation*}
are isomorphisms of complexes of $(kG,kH')$-bimodules from $\via{((\intr(u),1),(1,1))}{X}$ to $X$ and, by~\eqref{g5:odd}, from $\via{((1,1),(\intr(w),1))}{X_1}$ to $X_0$. So $X_1$ is indecomposable in the homotopy category, since $X_0$ has this property by Step~2. By the hypothesis on $\Frob$ and the first isomorphism we have
\begin{equation*}
 \via{(\gamma,(1,\sigma))}{X_0}\oplus\via{(\gamma,(1,\sigma))}{X_1}\hs X_0\oplus X_1
\end{equation*}
as complexes of $(kG,kH')$-bimodules. By the Krull--Schmidt theorem $\via{(\gamma,(1,\sigma))}{X_0}$ is homotopy equivalent to $X_0$ or to $X_1$, and the same holds for $\via{(\gamma,(1,\sigma))}{Y}$. In the first case $\via{(\gamma,\gamma')}{Y}\hs Y$ for $\gamma'=(1,\sigma)$. In the second case the second isomorphism gives $\via{(\gamma,\gamma')}{Y}\hs X_0\hs Y$ for $\gamma'=(\intr(w),\sigma)$. Since $Y$ and its twist are minimal, we have $\via{(\gamma,\gamma')}{Y}\iso Y$ in both cases.
\end{proof}

\subsection{Alternating groups}

In this subsection $p$ is an odd prime, $k$ is an algebraic closure of $\FF_p$ and $\ell=(p-1)/2$. For all $n\ge0$ let $\tau$ be the automorphism of $k\Sym_n$ with $\tau(g)=g$ for all even and $\tau(g)=-g$ for all odd permutations $g\in\Sym_n$. If $n\ge2$, then it is the sign automorphism of $k\Sym_n$ with respect to $\Alt_n$. We denote by $\Frob$ the automorphism $\sum a_gg\mapsto\sum\Frob(a_g)g$ of $k\Sym_n$ and of the group algebras of its subgroups. The blocks of $k\Sym_n$ are parametrised by the $p$-cores $\kappa$ of the partitions of $n$, and $(n-|\kappa|)/p$ is the \emph{weight} of the block. All blocks of $k\Sym_n$ are fixed by $\Frob$, and $\tau$ maps the block with core $\kappa$ to the block whose core is the transpose of $\kappa$. In the proof of Theorem~\ref{g5:alt} we use the next proposition to replace a block which is fixed by $\tau$ by a block of the same weight with a suitable core.

\begin{proposition}\label{g5:fold}
Let $p$ be an odd prime, $k$ an algebraic closure of $\FF_p$ and $n,n'\ge0$ integers. On $k\Sym_n$ and $k\Sym_{n'}$ let $\tau$ be the automorphism which multiplies each permutation by its sign, and let $\Frob$ be the automorphism $\sum a_gg\mapsto\sum\Frob(a_g)g$. Let $a$ and $a'$ be blocks of $k\Sym_n$ and $k\Sym_{n'}$ of the same positive weight with $\tau(a)=a$ and $\tau(a')=a'$. Then there is a splendid Rickard complex $X$ of $(k\Sym_na,k\Sym_{n'}a')$-bimodules with $\via{(\Frob,\Frob)}{X}\hs X$ and $\via{(\tau,\tau)}{X}\hs X$.
\end{proposition}
\begin{proof}
For a function $\beta\colon\ZZ/p\to\ZZ_{\ge0}$ with $\sum_i\beta(i)=m$ let $a_\beta$ be the block of $k\Sym_m$ that belongs to the partitions with $\beta(i)$ boxes of residue $i$ for all $i$. If there are no such partitions, then $a_\beta=0$. The integer $m$ varies with $\beta$. We consider the functors and complexes below on one source block at a time. For $i\in\ZZ/p$ let $E_i$ be the direct sum over all $\beta$ of the bimodules that describe induction from $k\Sym_ma_\beta$ to $k\Sym_{m+1}a_{\beta'}$, where $\beta'(i)=\beta(i)+1$ and $\beta'(j)=\beta(j)$ for $j\ne i$. Let $F_i$ be the corresponding restriction. By a theorem of Brundan and Kleshchev \cite[Main Theorem and Section~3]{BK09} $k\Sym_m$ is a cyclotomic quiver Hecke algebra of level $1$ and type $\mathsf{A}^{(1)}_{p-1}$. For a word $\mathbf{i}=(i_1,\dots,i_m)\in(\ZZ/p)^m$ and $1\le r<m$ we use the power series $q_r(\mathbf{i})$ given explicitly in~\cite[Section~3.3]{BK09}. These series have coefficients in $\FF_p$ and depend only on $i_r$ and $i_{r+1}$. Let $e(\mathbf{i})$, $y_r$ for $1\le r\le m$ and $\psi_r$ for $1\le r<m$ be the generators. For $m\ge1$ the inclusion $k\Sym_{m-1}\subseteq k\Sym_m$ maps $e(\mathbf{i})$ for a word of length $m-1$ to $\sum_{j\in\ZZ/p}e(\mathbf{i},j)$. Indeed the generalised eigenspaces for the first $m-1$ Jucys--Murphy elements decompose according to the last eigenvalue. The formulas for the $y_r$ and $\psi_r$ on the first $m-1$ positions do not change. Thus the isomorphisms are compatible with the inclusions. We use the $\ZZ$-grading of the quiver Hecke algebras and write $\langle1\rangle$ for the shift that lowers degrees by $1$. The elements $y_r$ and $\psi_r$ act on products of the functors $E_i$ from the right. Before grading shifts, the unit for $E_i$ left adjoint to $F_i$ is given on $k\Sym_ma_\beta$ by $x\mapsto a_{\beta'}x$. The counit is given by multiplication. We write $\alpha_i$ and $h_i$ for the simple roots and coroots of type $\mathsf{A}^{(1)}_{p-1}$, indexed by $i\in\ZZ/p$, and $\Lambda_0$ for the fundamental weight at $0$. The arrows of the quiver of type $\mathsf{A}^{(1)}_{p-1}$ are $i\to i+1$ for all $i\in\ZZ/p$. In the graded action we use induction without a shift and restriction on weight $\lambda$ with the shift $\langle1-\langle h_i,\lambda\rangle\rangle$, as in~\cite[Definition~2.2]{CLS20}.

\proofstep{For every set $S\subset\ZZ/p$ with one or two elements the functors $E_i$ and $F_i$ with $i\in S$ form a categorical action that satisfies the hypotheses of~\textup{\cite[Definition~2.8]{CLS20}}.}
We fix the values of $\beta$ outside $S$. By Kang and Kashiwara~\cite[Theorem~4.5 and Corollary~4.6]{KK12} and Webster~\cite[Theorem~1.6]{Web10} as in~\cite[Theorem~4.24]{Rouquier12} the functors $E_i,F_i$ with $i\in S$, the maps $y_r$ and $\psi_r$ and the units and counits give an action of the $2$-category of the Cartan matrix of $S$. For the graded isomorphisms between the composites of induction and restriction we use~\cite[Theorems~5.1 and~5.2]{KK12}. We follow~\cite[Remark~4.9]{Rouquier12} to interchange induction and restriction in the notation and reverse the weights. The weight of $a_\beta$ is $\sum_i\beta(i)\alpha_i-\Lambda_0$, restricted to $S$. The Cartan matrix of $S$ is nonsingular. Hence different functions $\beta$ have different weights. If $\beta(j)=s$ with $j\notin S$, then the first row and the first column of a partition that belongs to $\beta$ have fewer than $p(s+1)$ boxes. So only finitely many $\beta$ with $a_\beta\ne0$ occur. Thus $E_i$ and $F_i$ are locally nilpotent and the second adjunction follows from~\cite[Theorem~4.11]{Rouquier12}. By Brundan's theorem~\cite[Main Theorem]{Brundan16} we may use the presentation of Khovanov and Lauda~\cite{KhL10} with the parameters of Cautis and Lauda~\cite{CL15}. The word for $E_iE_j$ ends in $(j,i)$. We take $t_{ij}=-1$ for $i\to j$ and $t_{ij}=1$ for all other $i\ne j$, as in~\cite[Remark~3.2]{CLS20}. With right multiplication the two relations for equal indices are $y_{r+1}\psi_r-\psi_ry_r=\psi_ry_{r+1}-y_r\psi_r=1$ by~\cite[(1.12) and~(1.13)]{BK09}. The categories of graded bimodules have split idempotents and finite dimensional morphism spaces. The endomorphisms of all degrees of $k\Sym_ma_\beta$ as a bimodule form the centre of this algebra. It consists of symmetric polynomials in the Jucys--Murphy elements by Jucys~\cite{Juc74} and Murphy~\cite[1.9]{Mur83}. On $e(\mathbf{i})$ the $r$-th Jucys--Murphy element is $i_r+y_r$, and $y_r$ has degree $2$. The words $\mathbf{i}$ with $e(\mathbf{i})a_\beta\ne0$ are permutations of each other. Thus the component of degree $0$ of a symmetric polynomial in the Jucys--Murphy elements is a scalar multiple of $a_\beta$. Hence for $a_\beta\ne0$ the centre has no elements of negative degree and its component of degree $0$ is $k$.

\proofstep{For $i\in\ZZ/p$ let $s_i$ be the reflection for $i$ in the affine Weyl group of type $\mathsf{A}^{(1)}_{p-1}$, which acts on the weights. Write $s_i\beta$ for the function given by $(s_i\beta)(j)=\beta(j)-\delta_{ij}\langle h_i,\sum_l\beta(l)\alpha_l-\Lambda_0\rangle$. Then there is a complex $\Theta_i$ of bimodules that is fixed by $\Frob$ and gives for every $\beta$ with $a_\beta\ne0$ a splendid Rickard complex for the blocks $a_\beta$ and $a_{s_i\beta}$. The complexes $\Theta_i$ satisfy the braid relations up to homotopy equivalence.}
By~\cite[Proposition~2.9]{CLS20} the Rickard complexes in~\cite[Section~2.4, p.~99]{CLS20} are invertible in the homotopy categories of graded bimodules and satisfy the braid relations of the Cartan matrix of $S$. This is the form of the theorem of Cautis and Kamnitzer~\cite[Theorem~6.3]{CK12} for the conventions of~\cite[Definition~2.8]{CLS20}. Let $\Theta_i$ be the inverse of the complex for $i$. If $\lambda$ is the weight of the block on the left and $x=\langle h_i,\lambda\rangle$, then the term of $\Theta_i$ in degree $-j$ is
\begin{equation*}
 E_i^{(j+\max(x,0))}F_i^{(j+\max(-x,0))}\langle-j\rangle\qquad(j\ge0).
\end{equation*}
For $j>0$ the differential splits off one factor $E_i$ on the right of the first divided power and one factor $F_i$ on the left of the second, then applies multiplication $E_iF_i\to1$. From now on we forget the grading. A composite of induction and restriction between symmetric groups is given by a bimodule $k\Sigma$ for a finite set $\Sigma$ on which each of the two groups acts with trivial stabilisers. As direct summands of such bimodules the terms of $\Theta_i$ are $p$-permutation modules projective on both sides. The block idempotents and multiplication are defined over $\FF_p$, and the idempotents of the divided powers and the maps splitting off a factor come from the nil affine Hecke algebra over $\FF_p$, see~\cite[Section~2.3]{CLS20}. Thus $\Theta_i$ is defined over $\FF_p$. The inverse of $\Theta_i$ is its dual by the uniqueness of adjoint functors. Hence $\Theta_i$ is a splendid Rickard complex, and it is fixed by $\Frob$.

\proofstep{We have $\via{(\tau,\tau)}{\Theta_i}\hs\Theta_{-i}$ for all $i\in\ZZ/p$.}
Since $\tau$ maps the Jucys--Murphy elements to their negatives, $\tau(e(\mathbf{i}))=e(-\mathbf{i})$ and $\tau(y_r)=-y_r$. For $m\ge0$ let
\begin{equation*}
 U_m=\prod_{1\le r<t\le m}(1-y_t+y_r),\qquad \tau_m(x)=U_m^{-1}\tau(x)U_m.
\end{equation*}
The element $U_m$ is a unit since the $y_r$ commute and are nilpotent. Each $\psi_r$ commutes with symmetric polynomials in $y_r,y_{r+1}$ by~\cite[(1.12) and~(1.13)]{BK09}. Thus $U_{m-1}^{-1}U_m=\prod_{r<m}(1-y_m+y_r)$ centralises $k\Sym_{m-1}$ for $m\ge1$, and $\tau_m$ restricts to $\tau_{m-1}$.

Suppose $i_r=i_{r+1}$ and write $s=(r,r+1)$ and $d=y_{r+1}-y_r$. Let $x_j$ be the $j$-th Jucys--Murphy element. On $e(\mathbf{i})$ and $e(-\mathbf{i})$ we have $sd+ds=2$, since $d=x_{r+1}-x_r$ and $sx_{r+1}=x_rs+1$. By~\cite[Section~3.3]{BK09} we have $\psi_r=(1+s)(1+d)^{-1}$ on these idempotents. Thus on $e(-\mathbf{i})$
\begin{equation*}
 \tau(\psi_r)=(1-s)(1-d)^{-1}=-(1-d)\psi_r(1-d)^{-1},
\end{equation*}
since $(1-s)(1+d)+(1-d)(1+s)=0$. The product of the factors of $U_m$ other than $1-d$ is symmetric in $y_r,y_{r+1}$. Hence $\tau_m(\psi_r)=-\psi_r$ on $e(-\mathbf{i})$.

The automorphisms $\tau_m$ map $E_i,F_i$ to $E_{-i},F_{-i}$ and preserve inclusions and multiplication. On consecutive positions of $\mathbf{i}$ with the same residue, $\tau_m$ maps the image of each homogeneous element of degree $2d'$ of the nil affine Hecke algebra to $(-1)^{d'}$ times its image on $-\mathbf{i}$. Indeed $y_r$ and $\psi_r$ have degrees $2$ and $-2$ on these positions. Thus the idempotents of the divided powers correspond, and the maps splitting off a factor in Step~2 correspond up to sign. Starting in degree $0$, we choose the signs of the isomorphisms on consecutive terms such that the differentials agree. The claim follows since $\tau_m$ differs from $\tau$ by an inner automorphism.

\proofstep{A tensor product of complexes $\Theta_i$ and their duals has the properties in the proposition.}
Let $w$ be the common weight of $a$ and $a'$. By~\cite[Theorem~7.1]{ChR08} the blocks of weight $w$ form one orbit under the affine Weyl group. The block with empty core has weight $w\sum_i\alpha_i-\Lambda_0$ for the Lie algebra, since a rim $p$-hook contains each residue once. The negative of this weight takes the value $\delta_{i0}$ on $h_i$ and is therefore dominant. Thus its stabiliser is the standard parabolic subgroup generated by the $s_i$ with $i\ne0$.

In the coset of elements taking the block with empty core to $a$ there is therefore a unique element of least length. The involution $s_i\mapsto s_{-i}$ preserves this coset and hence fixes its shortest element, since transposition sends each residue $i$ to $-i$ and fixes both cores. Any two reduced expressions are related by braid relations. Hence by Steps~2 and~3 the tensor product $X_a$ of the $\Theta_i$ for a reduced expression is fixed up to homotopy equivalence by $(\tau,\tau)$ and by $\Frob$. Define $X_{a'}$ likewise. Then $X=X_a\otimes_{k\Sym_{pw}}X_{a'}\dual$ has the required properties.
\end{proof}

\begin{theorem}\label{g5:alt}
Let $p$ be an odd prime, $k$ an algebraic closure of $\FF_p$ and $n\ge5$ an integer. Then~\eqref{eq:strong} holds for every block of $k\Alt_n$ with an abelian defect group.
\end{theorem}
\begin{proof}
Let $G=\Alt_n$, and let $b$ be a block of $kG$ with an abelian defect group $P$. By Corollary~\ref{cor:cyclic} we may assume that $P$ is not cyclic. Since $p^2$ divides $|G|$, we have $n\ge6$. If $n=6$, then $p=3$ and~\eqref{eq:strong} holds by Theorem~\ref{g5:lie} since $\Alt_6\iso\PSL_2(9)$. Hence we may assume that $n\ge7$. Then $\Aut(G)=\Sym_n$. Let $H=\Norm_G(P)$, $\hat{H}=\Norm_{\Sym_n}(P)$ and $c=\br_P(b)$. Let $\tau$ be the sign automorphism of $k\Sym_n$ with respect to $G$.

\proofstep{There is a block $a$ of $k\Sym_n$ of weight $w$ with $1<w<p$ such that $b=a$ if $\tau(a)=a$ and $b=a+\tau(a)$ otherwise, and $\cA(G,b,P)$ is generated by $(1,\Frob)$ and the pairs $(\intr(h),1)$ with $h\in\hat{H}$.}
Let $a$ be a block of $k\Sym_n$ with $ab\ne0$, and let $w$ be its weight. By a theorem of Puig and Marichal proved in~\cite{Puig86}, the defect groups of $a$ are the conjugates of the Sylow $p$-subgroups of $\Sym_{pw}\le\Sym_n$, see also~\cite[p.~284]{ChR08}. As $|\Sym_n:G|=2$, the group $P$ is one of them by~\cite[Theorem~6.8.9(i)]{Linck18}. For $w\ge p$ they contain a wreath product $C_p\wr C_p$, which is not abelian. As $P$ is abelian and not cyclic, $1<w<p$, and $P$ is generated by $w$ cycles of length $p$ with disjoint supports. Let $r=n-pw$, and let $\Alt_r$ act on the set of the points that are fixed by $P$. There is a cycle $u\in\hat{H}$ of length $p-1$ whose support is contained in the support of one of these cycles. It is an odd permutation, and it centralises $\Alt_r$. We have $\Cent_G(P)=P\times\Alt_r$. The central idempotents of $k[P\times\Alt_r]$ belong to $k\Alt_r$, because $kP$ is a commutative local algebra. So $\br_P({}^ub)=\br_P(b)$, and ${}^ub=b$ by Brauer's first main theorem. Hence $b$ is a central idempotent of $k\Sym_n$, and $ab=a$. Let $a_0=a$ if $\tau(a)=a$, and $a_0=a+\tau(a)$ otherwise. Then $a_0$ is a nonzero central idempotent of $kG$ with $a_0b=a_0$. Hence $b=a_0$. As $\Frob$ fixes $a$, it fixes $b$. This proves the statement on $\cA(G,b,P)$.

\proofstep{Condition~\eqref{eq:strong} holds if $\tau(a)\ne a$.}
Let $\hat{c}=\br_P(a)$. Then $c=\hat{c}+\tau(\hat{c})$, and $\hat{c}\ne\tau(\hat{c})$ by Brauer's first main theorem. The map $x\mapsto xa$ is an isomorphism $kGb\to k\Sym_na$, because $kGb$ is the set of the elements $y+\tau(y)$ with $y\in k\Sym_na$. As $kHc$ consists of the sums $y+\tau(y)$ with $y\in k\hat{H}\hat{c}$, the map $x\mapsto x\hat{c}$ is an isomorphism $kHc\to k\hat{H}\hat{c}$. By a theorem of Chuang and Rouquier \cite[Theorem~7.6]{ChR08} there is a splendid Rickard complex over $\ZZ_{(p)}$ for the block of $\ZZ_{(p)}\Sym_n$ with the core of $a$ and its Brauer correspondent. Reduction modulo $p$ and extension of scalars to $k$ give a splendid Rickard complex of $(k\Sym_na,k\hat{H}\hat{c})$-bimodules that is defined over $\FF_p$. We regard it by means of the two isomorphisms as a splendid Rickard complex $X$ of $(kGb,kHc)$-bimodules. It is fixed by $(1,\Frob)$, and $\via{(\intr(h),1)}{m}\mapsto hmh^{-1}$ is an isomorphism onto $X$ for $h\in\hat{H}$. So $X$ is as in~\eqref{eq:strong}.

\proofstep{Condition~\eqref{eq:strong} holds if $\tau(a)=a$.}
Then $b=a$. To apply Lemma~\ref{g5:index2} for $\hat{G}=\Sym_n$, we construct a finite group $\hat{H}'$ with a subgroup $H'$ of index $2$, a block $c'$ of $k\hat{H}'$ and a complex $X$ with the following properties. The block $c'$ has a normal abelian defect group, and it is fixed by $\Frob$ and by the sign automorphism $\tau'$ of $k\hat{H}'$ with respect to $H'$. The complex $X$ is a splendid Rickard complex of $(k\Sym_na,k\hat{H}'c')$-bimodules, and it is fixed by $(\tau,\tau')$ and by $(\Frob,\Frob)$ up to homotopy equivalence. We construct $X$ as a tensor product of three complexes $X_1$, $X_2$ and $X_3$.

Let $\kappa$ be the $p$-core with $w+j(w-1)$ beads on runner $j$ for $0\le j<p$, as in~\cite[Section~4]{CK02}. Let $\ell=(p-1)/2$ and $d=w+\ell(w-1)$. There are $pd$ beads, and the numbers of beads on runners $j$ and $p-1-j$ sum to $2d$. Hence transposition fixes $\kappa$, since it reverses the first $2pd$ positions and interchanges beads and vacant positions. Let $r'=|\kappa|$ and $n'=pw+r'$, let $a'$ be the block of $k\Sym_{n'}$ with core $\kappa$, and let $X_1$ be the complex of Proposition~\ref{g5:fold} for $a$ and $a'$.

Let $L_1=\Sym_p\wr\Sym_w$ and $L=L_1\times\Sym_{r'}\le\Sym_{n'}$. Let $\varepsilon$ be the principal block of $k\Sym_p$, let $\varepsilon'$ be the block of $k\Sym_{r'}$ with core $\kappa$, and let $a''=\varepsilon^{\otimes w}\otimes\varepsilon'$. Both $\varepsilon$ and $\varepsilon'$ are fixed by $\tau$, and $\varepsilon'$ has defect zero. Let $P'$ be a Sylow $p$-subgroup of $\Sym_p^w\le L$. Then $\Norm_{\Sym_{n'}}(P')\le L$, since the normaliser permutes the orbits of length $p$.

By~\cite[p.~179]{CK02} $a''$ is a block of $kL$ with defect group $P'$. Let $X_2$ be the Green correspondent of $k\Sym_{n'}a'$ in $\Sym_{n'}\times L$. Chuang and Kessar~\cite[proof of Theorem~2]{CK02} prove that the Green correspondent over a complete discrete valuation ring induces a Morita equivalence between the corresponding block algebras. By~\eqref{eq:permlift} reduction to $k$ preserves indecomposability and vertices of $p$-permutation modules. Thus the Green correspondent reduces to $X_2$, and $X_2$ induces a Morita equivalence between $k\Sym_{n'}a'$ and $kLa''$. The restriction of $k\Sym_{n'}a'$ to $\Sym_{n'}\times L$ is a $p$-permutation module, and so is its direct summand $X_2$. Therefore $X_2$ is a splendid Rickard complex of $(k\Sym_{n'}a',kLa'')$-bimodules. The twists by $(\Frob,\Frob)$ and $(\tau,\tau)$ fix the isomorphism class of $k\Sym_{n'}a'$ and preserve the vertex $\DD P'$. As the Green correspondent is unique up to isomorphism, they also fix the isomorphism class of $X_2$.

Let $\hat{H}'=\Norm_{L_1}(P')\times\Sym_{r'}$, $H'=\hat{H}'\cap\Alt_{n'}$ and $c'=c_1\otimes\varepsilon'$ with $c_1=\br_{P'}(\varepsilon^{\otimes w})$. We choose a bijection from the first set of $p$ letters to $\FF_p$ under which the first factor of $P'$ acts by translations. Multiplication by a generator of $\FF_p^\times$ gives a $(p-1)$-cycle in $\hat{H}'$. It is odd. Hence $H'$ has index $2$ in $\hat{H}'$. Since $c'=\br_{P'}(a'')$ and $\hat{H}'=\Norm_L(P')$, the idempotent $c'$ is a block of $k\hat{H}'$ with the normal abelian defect group $P'$ by Brauer's first main theorem. It is fixed by $\Frob$ and by $\tau'$, since $a''$ is fixed by $\Frob$ and by the sign automorphism of $kL$, and both automorphisms commute with $\br_{P'}$. We claim that there is a splendid Rickard complex $Y_1$ of $(kL_1\varepsilon^{\otimes w},k\Norm_{L_1}(P')c_1)$-bimodules that is fixed by $\Frob$ and by the sign automorphism of $kL_1$ up to homotopy equivalence. If $p=3$, then $w=2$ and $P'$ is normal in $L_1$, and $Y_1=kL_1\varepsilon^{\otimes w}$ has this property. Let $p\ge5$. The principal block of $k\Alt_p$ is a central idempotent of $k\Sym_p$, and it is a sum of blocks with nontrivial defect groups. So it is $\varepsilon$, and $\varepsilon^{\otimes w}$ is a block of $k\Alt_p^w$. Condition~\eqref{eq:strong} holds for this block by Corollary~\ref{cor:cyclic} and Lemma~\ref{lem:centralproduct}(ii). The index of $\Alt_p^w$ in $L_1$ is $2^ww!$, which is prime to $p$, and the sign automorphism of $kL_1$ is a monomial automorphism that is trivial on $\Alt_p^w$. So $Y_1$ exists by Proposition~\ref{prop:up}. Now $X_3=Y_1\otimes_kk\Sym_{r'}\varepsilon'$ is a splendid Rickard complex of $(kLa'',k\hat{H}'c')$-bimodules, and it is fixed by $(\tau,\tau')$ and by $(\Frob,\Frob)$ up to homotopy equivalence. So $X=X_1\otimes_{k\Sym_{n'}}X_2\otimes_{kL}X_3$ has the required properties.

By Lemma~\ref{g5:index2} the idempotent $c'$ is a block of $kH'$. As $p$ is odd, $P'\le H'$. Hence $P'$ is a defect group of the block $c'$ of $kH'$ by Lemma~\ref{lem:cover}(i), and it is normal in $H'$ and abelian. By Step~1 each $\gamma\in\cA(G,b,P)$ has the form $(\intr(u),\sigma)$ with $u\in\hat{H}$ and $\sigma\in\langle\Frob\rangle$. Let $Y$ be the complex of Lemma~\ref{g5:index2}, and let $v\in\hat{H}'\setminus H'$. For every such $\gamma$ we have $\via{(\gamma,\gamma')}{Y}\iso Y$ for $\gamma'=(1,\sigma)$ or $\gamma'=(\intr(v),\sigma)$. Both pairs fix $c'$, since $c'$ is central in $k\hat{H}'$ and fixed by $\Frob$. Let $Y'$ be the complex of Lemma~\ref{lem:top} for $Y$ and the block $c'$ of $kH'$. Then $\via{\gamma}{Y'}\hs Y'$ for all $\gamma\in\cA(G,b,P)$ by Lemma~\ref{lem:top}(i). Hence~\eqref{eq:strong} holds for $b$.
\end{proof}

\subsection{The covering groups of \texorpdfstring{$\PSL_3(4)$ and $M_{22}$}{PSL3(4) and M22} for the prime \texorpdfstring{$3$}{3}}\label{g5:l34sec}

In this subsection $k$ is an algebraic closure of $\FF_3$, the group $P$ is isomorphic to $C_3\times C_3$, and $Q_8$ acts on $P$ such that it permutes the nonidentity elements of $P$ regularly. The simple modules of $k[P\rtimes Q_8]$ are four modules of dimension $1$ and one module $V$ of dimension $2$. They are isomorphic to their duals. We describe a module by its radical layers from the head down, separated by vertical bars, and write $xy$ for $x\oplus y$. Let $J$ be the radical of $kP$. As $3\nmid|Q_8|$, the radical of a $k[P\rtimes Q_8]$-module $M$ is $JM$, and the projective cover of a simple module $u$ is $\Ind_{Q_8}^{P\rtimes Q_8}(u)\iso kP\otimes_ku$. The $Q_8$-modules $J^i/J^{i+1}$ for $i=0,\dots,4$ are the trivial module, $V$, the sum of the three nontrivial modules of dimension $1$, $V$, and the trivial module. Indeed the associated graded algebra of $kP$ is the symmetric algebra on $J/J^2\iso V$ modulo the cubes of the elements of degree $1$. The module $V\otimes_kV$ is the direct sum of the four simple modules of dimension $1$, and $\bigwedge^2V$ is trivial. Multiplication induces a perfect pairing $J^i/J^{i+1}\times J^{4-i}/J^{5-i}\to J^4\iso k$ for $0\le i\le4$. Hence the radical series and the socle series of $kP$ agree. Let $x,y,z,w$ be the four simple modules of dimension $1$ in any order. Then the projective covers are
\begin{equation*}
 P_x=x\,|\,V\,|\,yzw\,|\,V\,|\,x,\qquad P_V=V\,|\,xyzw\,|\,VVV\,|\,xyzw\,|\,V .
\end{equation*}
For a module $M$ let $\Omega^{-1}M$ be the cokernel of an injective hull of $M$. We have $\Omega^{-1}x\iso P_x/x$, and this module has socle $V$. Let $U_{xy}=x\,|\,V\,|\,y$ be the quotient of $P_x/J^3P_x$ by the submodule $zw$ of $J^2P_x/J^3P_x$. For a simple module $u$ of dimension $1$ let $R_u$ be the image of a nonzero homomorphism $P_u\to JP_V/J^3P_V$. It does not depend on the choice of the homomorphism, because $u$ has multiplicity $1$ in $JP_V/J^3P_V$. Let $A_{xy}$ be the quotient of $P_V/J^3P_V$ by $R_z+R_w$.

\begin{lemma}\label{g5:qmodules}
Let $k$ be an algebraic closure of $\FF_3$, let $Q_8$ act regularly on the nonidentity elements of $P\iso C_3\times C_3$ and let $\Lambda=k[P\rtimes Q_8]$. Let $x,y,z,w$ be the four simple $\Lambda$-modules of dimension $1$ in any order, and let $V$ and $J$ be as in Section~\textup{\ref{g5:l34sec}}. For distinct $u,v\in\{x,y,z,w\}$ let $P_u$ be a projective cover of $u$ and let $U_{uv}$ and $A_{uv}$ be the modules defined in that section. For a $\Lambda$-module $M$ we write $\Omega M$ for the kernel of a projective cover and $\Omega^{-1}M$ for the cokernel of an injective hull of $M$. Then the following hold.
\begin{enumerate}
\item Up to isomorphism $U_{xy}$ is the only $\Lambda$-module with the radical layers $x\,|\,V\,|\,y$. We have $U_{xy}\dual\iso U_{yx}$. The module $\Omega U_{xy}$ has composition factors $z,w,V,x$ and socle $x$. In the injective hull $P_y$ of $U_{xy}$ we have $JU_{xy}=J^3P_y$.
\item Up to isomorphism $A_{xy}$ is the only $\Lambda$-module with the radical layers $V\,|\,xy\,|\,V$. Its socle is $V$ and $A_{xy}\dual\iso A_{xy}$.
\item There is an exact sequence $0\to\Omega^{-1}x\to\Omega A_{zw}\to U_{yx}\to0$.
\item The objects
\begin{equation*}
 x[1],\qquad y[-1],\qquad U_{yx},\qquad z,\qquad w
\end{equation*}
satisfy~\eqref{eq:orth} and generate $\Db(\Lambda)$ as a triangulated category. Moreover $\Ext^3_\Lambda(y,x)\iso k$.
\end{enumerate}
\end{lemma}
\begin{proof}
The radical and socle series of each projective cover agree, by the perfect pairings between the radical layers of $kP$. Thus a submodule of $J^iP_u$ not contained in $J^{i+1}P_u$ has Loewy length $5-i$.

(i) The module $U_{xy}$ is uniserial and the unique quotient of $P_x/J^3P_x$ with these factors. Every module with the radical layers $x\,|\,V\,|\,y$ is such a quotient. This proves the first assertion and the assertion about the dual of $U_{xy}$, and the kernel in $P_x$ gives the assertion about $\Omega U_{xy}$. Embed $U_{xy}$ in its injective hull $P_y$. Since the radical of $U_{xy}$ has Loewy length $2$, it lies in $J^3P_y$, the second term of the socle series of $P_y$, and equals it by dimension.

(ii) The $R_u$ generate $JP_V/J^3P_V$ by Nakayama's lemma. Thus the four $JR_u$, each a quotient of $V$, sum to $VVV$. Tensoring by linear characters permutes them transitively. Hence all four are simple and the map $\bigoplus_u JR_u\to VVV$, $(v_u)_u\mapsto\sum_u v_u$, has simple kernel. By transitivity each projection maps this kernel onto the corresponding summand. As it is simple, it meets the sum of any three of the four summands in $0$. So $VVV$ is the direct sum of any three of the modules $JR_u$. Hence $J^2A_{xy}\iso V$, and both $JR_x$ and $JR_y$ map onto $J^2A_{xy}$. This gives the stated layers and socle. Every module of dimension $6$ with head $V$, Loewy length $3$ and no composition factor $z$ or $w$ is a quotient of $P_V/J^3P_V$. The quotient map vanishes on $R_z$ and $R_w$, since every map from $P_z$ or $P_w$ to the module is zero. Thus the module is a quotient of $A_{xy}$ of the same dimension. This applies both to any module with the stated layers and to $A_{xy}\dual$.

(iii) For $u=x,y$ lift the map $P_u\to u\subseteq JP_V/J^2P_V$ to $JP_V$ and denote its image by $D_u$. It has Loewy length $4$. Hence $D_u\iso P_u/u$. Indeed the first two socle layers of $P_u$ are simple. Both images lie in $\Omega A_{zw}$, since $A_{zw}$ has neither factor. By the radical layers of $P_V$, $A_{zw}$ and $P_x$ the quotient $\Omega A_{zw}/D_x$ has the composition factors $x,y,V$. The image of $D_y$ in it has a factor $x$, since $D_x\cap D_y$ is proper in $D_x$ and $JD_x$ has no such factor. Every quotient of $P_y$ with a factor $x$ has at least three radical layers, the first two being $y,V$. Hence this image is the whole quotient and is isomorphic to $U_{yx}$.

(iv) Write the objects as $U_i[d_i]$ with $\Lambda$-modules $U_i$. For $n\le0$ the space $\Hom(U_i[d_i],U_j[d_j+n])$ is isomorphic to $\Ext^{d_j-d_i+n}_\Lambda(U_i,U_j)$ if $d_j-d_i+n\ge0$, and it is $0$ otherwise. The head of each $U_i$ is simple and occurs only once as a composition factor of $U_i$. Hence $\End_\Lambda(U_i)=k$. For $i\ne j$ and $d_i\le d_j$ we have $\Hom_\Lambda(U_i,U_j)=0$, since $U_{yx}$ has head $y$ and socle $x$. To prove~\eqref{eq:orth} it therefore remains to show that $\Ext^m_\Lambda(U_i,U_j)=0$ for all $i,j$ and $0<m\le d_j-d_i$.

For $u,v\in\{x,y,z,w\}$ we have $\Ext^1_\Lambda(u,v)=0$, since the radical of $P_u$ has head $V$. By~(i) with $x$ and $y$ interchanged the composition factors of $\Omega U_{yx}$ are $z,w,V,y$. Hence $\Ext^1_\Lambda(U_{yx},x)=0$. Interchanging $x$ and $y$ we obtain $\Ext^1_\Lambda(U_{xy},y)=0$. By~(i) we have $U_{xy}\dual\iso U_{yx}$, and $y$ is isomorphic to its dual. So taking duals gives $\Ext^1_\Lambda(y,U_{yx})=0$. This leaves only $\Ext^2_\Lambda(y,x)$. For $m=2,3$ we have
\begin{equation*}
 \Ext^m_\Lambda(y,x)\iso\Hom_{kQ_8}(y,H^m(P,k)\otimes_kx).
\end{equation*}
Indeed $\Ext^m_\Lambda(y,x)$ is isomorphic to the space of fixed points of $Q_8$ on $\Ext^m_{kP}(y,x)$, since $3\nmid|Q_8|$, and $P$ acts trivially on $x$ and $y$. We have $H^1(P,k)\iso(J/J^2)\dual\iso V$. By~\eqref{r2:bockstein} and the description of $H^*(P,k)$ in Section~\ref{r2:seccoh} we have $H^2(P,k)\iso V\oplus\bigwedge^2V$ and $H^3(P,k)\iso V\otimes_kV$, which is the direct sum of the four simple modules of dimension $1$. Thus $y$ does not occur in $H^2(P,k)\otimes_kx$, since $\bigwedge^2V$ is trivial and $x\ne y$. It occurs just once in $H^3(P,k)\otimes_kx$, since tensoring with $x$ permutes these four modules.

The triangulated subcategory generated by the five objects contains $x$ and $y$. The exact sequences
\begin{equation*}
 0\to x\to U_{yx}\to U_{yx}/x\to0,\qquad
 0\to V\to U_{yx}/x\to y\to0
\end{equation*}
show that it contains $V$ as well. Thus it contains all simple modules and hence all bounded complexes by composition series and truncation.
\end{proof}

\begin{theorem}\label{g5:l34}
Let $k$ be an algebraic closure of $\FF_3$ and $G$ a quasisimple group with $3\nmid|\Zent(G)|$ such that $G/\Zent(G)$ is isomorphic to $\PSL_3(4)$ or $M_{22}$. Then~\eqref{eq:strong} holds for every block of $kG$ with an abelian defect group.
\end{theorem}
\begin{proof}
Let $b$ be such a block, $P$ a defect group of $b$, $H=\Norm_G(P)$ and $c=\br_P(b)$. Write $A=kGb$ and $B=kHc$. We use~\eqref{eq:notation} with $p=3$ and~\eqref{eq:allgamma}.

\proofstep{We may assume that $G\ne4.M_{22}$, that $P$ is a Sylow $3$-subgroup of order $9$ and that $B\iso k[P\rtimes Q_8]$ with $Q_8$ acting regularly on $P\setminus\{1\}$.}
By Corollary~\ref{cor:cyclic} we may assume that $P$ is not cyclic. Since $|G|_3=9$, we have $P\iso C_3\times C_3$. The block $b$ lies over a linear character $\zeta$ of $\Zent(G)$, whose kernel $\{g\in\Zent(G):gb=b\}$ is $\cA(G,b,P)$-invariant. Factoring it out by Theorem~\ref{lem:centrallift}(i), we may assume $\zeta$ faithful. Thus $\Zent(G)$ is cyclic. In the notation of~\cite{Atlas85} let $L=\PSL_3(4)$. The possibilities for $G$ are $m.L$ with $m=1,2,4_1,4_2$ and $m.M_{22}$ with $m=1,2,4$. For a centre of order $4$ the Frobenius twist interchanges the two faithful characters. The pair $(1,\Frob)$ commutes with every pair in $\cA(G,b,P)$, and it maps $b$ to a block that lies over the other faithful character. So if $X$ is a complex as in~\eqref{eq:strong} for $b$, then $\via{(1,\Frob)}{X}$ is such a complex for this block. Hence it is enough to treat one of the two characters.

Suppose that $G=4.M_{22}$. Then $A$ is the block algebra denoted by $B_+$ in~\cite[Section~2.1]{MS08}, for a suitable choice of a primitive fourth root of unity in $k$. By~\cite[Section~2.1 and Table~1]{MS08} we have $B\iso k[P\rtimes Q_8]$ with $Q_8$ acting regularly on $P\setminus\{1\}$, and the simple $A$-modules have dimensions $56,56,64,160,160$. We use such an isomorphism to regard $B$-modules as $k[P\rtimes Q_8]$-modules. M\"uller and Schaps~\cite[Section~3.6]{MS08} proved that $A$ and $B$ are derived equivalent. For the invariance in~\eqref{eq:strong} we need a derived equivalence for which the images of the simple $A$-modules are known. We construct it from their stable equivalence and the five objects in~\cite[Section~3.3]{MS08}. By~\cite[Section~2.4]{MS08} there is an exact $k$-linear functor $\mathcal{F}$ from $A$-modules to $B$-modules which induces an equivalence $\smod(A)\to\smod(B)$. We order the simple $A$-modules by increasing dimension and denote the four simple $B$-modules of dimension $1$ by $x,y,z,w$. By a computer calculation of M\"uller and Schaps~\cite[Section~3.1]{MS08} we may order the modules of equal dimension on each side such that in $\smod(B)$ the images under $\mathcal{F}$ are isomorphic to
\begin{equation*}
 \Omega^{-1}x,\qquad\Omega y,\qquad U_{yx},\qquad z,\qquad w,
\end{equation*}
in this order. Indeed the module given there for the simple module of dimension $64$ has the radical layers $y\,|\,V\,|\,x$. Hence it is $U_{yx}$ by Lemma~\ref{g5:qmodules}(i).

As $\mathcal{F}$ is exact and $k$-linear, it is isomorphic to $M\otimes_A-$ for the $(B,A)$-bimodule $M=\mathcal{F}(A)$, and $M$ is projective as a right $A$-module. The module $A$ is $0$ in $\smod(A)$. Hence $M$ is $0$ in $\smod(B)$, that is, $M$ is projective as a left $B$-module. By Lemma~\ref{lem:singular}(i) $M\otimes_A-$ induces an equivalence $\Dsg(A)\to\Dsg(B)$, and in $\Dsg(B)$ we have $\Omega^{-1}x\iso x[1]$ and $\Omega y\iso y[-1]$. So the images of the simple $A$-modules under this equivalence are isomorphic to the five objects in Lemma~\ref{g5:qmodules}(iv), in the same order.

The algebras $A$ and $B$ are block algebras with defect group $P\ne1$. Hence they are symmetric, indecomposable as algebras and not semisimple. The five objects satisfy~\eqref{eq:orth} by Lemma~\ref{g5:qmodules}(iv). Thus by Lemma~\ref{lem:liftstable} with $T=M\dual$ there is a two-sided tilting complex $X_0$ for $A$ and $B$. The functor $\Psi=X_0\dual\otimes_A-$ is a $k$-linear equivalence $\Db(A)\to\Db(B)$ of triangulated categories, and it maps the simple $A$-modules in the chosen order to $x[1],y[-1],U_{yx},z,w$.

Let $S,S'$ be the simple $A$-modules with images $x[1],y[-1]$, respectively. Then $\Ext^1_A(S,S')=0$ since $\Hom_{\Db(B)}(x[1],y)=0$, whereas $\Ext^1_A(S',S)\iso\Ext^3_B(y,x)\iso k$ by Lemma~\ref{g5:qmodules}(iv). For $\gamma\in\Gamma$ the twist by $\gamma$ is an equivalence of the category of $A$-modules with itself, and it preserves dimensions. As $\Ext^1_A(S,S')=0$ and $\Ext^1_A(S',S)\ne0$, it does not exchange the two simple modules $S$ and $S'$ of dimension $56$. Hence it fixes them up to isomorphism. It permutes the isomorphism classes of the two simple modules of dimension $160$. Since twists commute with shifts, the family $\Psi^{-1}(x),\Psi^{-1}(y),\Psi^{-1}(z),\Psi^{-1}(w)$ is $\Gamma$-stable. On adjoining $\Psi^{-1}(V)$ we obtain a family which satisfies~\eqref{eq:orth} and generates $\Db(A)$, since $\Psi$ is an equivalence and $x,y,z,w,V$ are the simple $B$-modules. Thus $\Gamma$ fixes the isomorphism class of $\Psi^{-1}(V)$ by Lemma~\ref{g5:last}, and~\eqref{eq:strong} holds for $b$ by Corollary~\ref{r2:main}(ii).

For the remaining groups we have $C=P\times\Zent(G)$ and $H=P\rtimes F$ with $\Zent(G)\le F$ and $F/\Zent(G)\iso Q_8$ acting regularly on $P\setminus\{1\}$. For $G=m.L$ this follows from~\cite[pp.~23--24]{Atlas85}. In $L$ the centraliser of an element of order $3$ has order $9$ and the normaliser of a Sylow $3$-subgroup is isomorphic to $(C_3\times C_3)\rtimes Q_8$. As $\Zent(G)$ is a central subgroup of order prime to $3$, every complement $F$ of $P$ in $H$ contains $\Zent(G)$. For the same reason the groups $H$ and $\Cent_G(Q)$ with $1<Q\le P$ are the inverse images in $G$ of $\Norm_L(P\Zent(G)/\Zent(G))$ and $\Cent_L(Q\Zent(G)/\Zent(G))$, respectively. Hence $\Cent_G(Q)=P\times\Zent(G)=C$ for $1<Q\le P$. For $G=m.M_{22}$ we computed the normaliser and centralisers with GAP~\cite{GAP}. For $P=Q\times R$ with $|Q|=3$ we found
\begin{equation*}
 \Cent_G(Q)=Q\times(D\rtimes R),\qquad D=\Osub_2(\Cent_G(Q)),\qquad
 D/\Zent(G)\iso C_2\times C_2,\qquad \Cent_D(R)=\Zent(G).
\end{equation*}
The group $D$ is abelian. It is enough to make this calculation for one subgroup $Q$, since $H$ is transitive on the four subgroups of order $3$ in $P$.

Let $e_\zeta$ be the idempotent of $\zeta$ in $k\Zent(G)$. Since $kCe_\zeta\iso kP$ is local, $e=c=e_\zeta$. Thus $I=H$ and $E\iso Q_8$. For $1<U\le P$ we have $\Cent_H(U)=C$ and $f_U=e_\zeta$. By Lemma~\ref{g5:q8} the central extension obtained from $F$ by means of $\zeta$ splits. Hence $\zeta$ extends to a character $\hat{\zeta}$ of $F$. The map $uge_\zeta\mapsto\hat{\zeta}(g)u\bar{g}$ for $u\in P$, $g\in F$ and $\bar{g}=g\Zent(G)$ is an isomorphism from $B$ to $k[P\rtimes Q_8]$. We use it to regard $B$-modules as $k[P\rtimes Q_8]$-modules.

Suppose that $G=L$. Then $\zeta=1$ and $c=1$. So $b$ is the principal block of $kG$, and~\eqref{eq:strong} holds for $b$ by Theorem~\ref{g4:criterion}. Indeed $E$ lies in $\SL_2(3)$ since $E\iso Q_8$, by the observation at the start of Section~\ref{g4:criterionsec}. From now on we assume that $G\ne L$.

\proofstep{Up to projective direct summands the restrictions of the simple $A$-modules to $H$ are the modules in Table~\ref{tab:l34}.}
For each simple $A$-module $S$ we give its dimension and the nonprojective part of $cS=S|_H$. We denote the four linear characters of $Q_8$ by $\chi,\psi,\alpha,\beta$ and use the isomorphism $B\iso k[P\rtimes Q_8]$ of Step~1.

\begin{table}[ht]
\caption[Restrictions of simple modules up to projective direct summands]{Restrictions up to projective direct summands. Let $L=\PSL_3(4)$. For each group $G$ on the left let $k$, $b$ and $P$ be as in Theorem~\ref{g5:l34} and Step~1 of its proof. We use $H=\Norm_G(P)$ and the isomorphism $kH\br_P(b)\iso k[P\rtimes Q_8]$ of that step. Each arrow pairs the dimensions of simple $kGb$-modules with the nonprojective parts of their restrictions to $H$ in the same order. The four linear characters $\chi,\psi,\alpha,\beta$ of $Q_8$ are ordered separately for each group. We use the modules of Lemma~\ref{g5:qmodules} and the modules $Z_\alpha$, $Z_\beta$, $W$ in~\eqref{g5:bw}.}\label{tab:l34}
\begin{equation*}
\begin{aligned}
 2.L&:&&10,10\to\alpha,\beta,\quad 22,22\to U_{\chi\psi},U_{\psi\chi},\quad 6\to A_{\alpha\beta},\\
 M_{22}&:&&1\to\alpha,\quad55\to\beta,\quad49,49\to U_{\chi\psi},U_{\psi\chi},\quad231\to A_{\alpha\beta},\\
 4_2.L&:&&28,28\to\alpha,\beta,\quad 4\to U_{\chi\psi},\quad 60\to A_{\alpha\beta},\quad 16\to W,\\
 4_1.L&:&&8,8\to\Omega\chi,\Omega^{-1}\psi,\quad 40\to U_{\chi\psi},\quad 24,24\to Z_\alpha,Z_\beta,\\
 2.M_{22}&:&&10,10,154,154\to\chi,\psi,\alpha,\beta,\quad56\to V.
\end{aligned}
\end{equation*}
\end{table}
The modules $Z_\alpha$, $Z_\beta$ and $W$ occur in exact sequences
\begin{equation}\label{g5:bw}
 0\to\Omega^{-1}U_{\chi x}\to Z_x\to\chi\to0\quad(x=\alpha,\beta),\qquad 0\to\Omega^{-1}\psi\to W\to\Omega\chi\to0 .
\end{equation}
For the covers of $L$ we constructed the simple $A$-modules with GAP~\cite{GAP} over the field with $9$ elements as follows. Let $Y$ run through the inverse images of the maximal subgroups of indices $56$ and $120$ in $\PSL_3(4)$ for which $Y=\Zent(G)\times Y'$, where $Y'$ is the commutator subgroup of $Y$. We used right modules in GAP and obtained left modules by inversion. Thus we extended $\zeta^{-1}$ trivially on $Y'$ and induced to $G$. We checked that all the composition factors over $\FF_9$ are absolutely irreducible. Distinct simple modules remain nonisomorphic over $k$ since extension of scalars commutes with $\Hom$. The composition factors of dimension not divisible by $9$ give, up to isomorphism, the five simple modules in the list.

To check completeness we counted the $3$-regular classes and the ordinary irreducible characters of degree divisible by $9$ by means of~\cite{CTblLib}. The two numbers are $(9,4)$ for the simple group and $(16,6)$ for $m=2$, $(26,6)$ for $m=4_1$ and $(28,8)$ for $m=4_2$. Their difference is the number of nonprojective simple modules, since $|P|=9$. For $m=2,4_1,4_2$ we subtract the number for the quotient by the central involution, and for $m=4_1,4_2$ we divide the result by $2$. This gives five nonprojective simple modules over $\zeta$ in each case. Every block $b'$ over $\zeta$ of positive defect is equal to $b$. Indeed $\br_Q(b')\ne0$ for some $Q\le P$ of order $3$, since $P$ is a Sylow $3$-subgroup of $G$. For the covers of $L$ we have $\Cent_G(Q)=C$ by Step~1. So $\br_P(b')=\br_Q(b')\ne0$, and $P$ is a defect group of $b'$. By Step~1 the algebra $kHe_\zeta=B$ has only one block. Hence $b'=b$ by Brauer's first main theorem.

We restricted the modules to $H$ and removed the projective direct summands. We checked the dimension of the projective part by the rank of $\sum_{u\in P}u$, which counts the free summands on restriction to $P$ since this sum spans the socle of $kP$. Indeed the restriction of an indecomposable $kH$-module to the normal Sylow subgroup $P$ is a direct sum of indecomposable modules conjugate under $H$. Hence the restriction has a free summand only if the module is projective. We solved the linear equations for homomorphisms to find the isomorphisms with the modules in the list and the maps in~\eqref{g5:bw}. For $Z_x$ and $W$ the surjections have ranks $1$ and $8$, respectively. We checked the isomorphism types of the kernels by solving the linear equations for homomorphisms. The assertions over $k$ follow by extension of scalars.

For $m.M_{22}$ the numbers and dimensions of the simple modules follow from~\cite{CTblLib}. We computed the restrictions with GAP over the field with $9$ elements. Let $Y$ be the inverse image in $G$ of a subgroup $M_{10}$ for $m=1$ and of a subgroup $\PSL_2(11)$ for $m=2$. We induced to $G$ a linear character of $Y$ extending $\zeta$. For $m=1$ we used the trivial character. All the required simple modules occur among the composition factors. We restricted their matrices to $H$, removed the projective summands and computed the radical layers of the remaining modules. For $M_{22}$ the two modules of dimension $49$ give $\chi\,|\,V\,|\,\psi$ and $\psi\,|\,V\,|\,\chi$, and the module of dimension $231$ gives $V\,|\,\alpha\beta\,|\,V$. These layers determine the three modules up to isomorphism by Lemma~\ref{g5:qmodules}(i), (ii). All other entries for $M_{22}$ and $2.M_{22}$ are simple. On our computer the calculations in this step together took less than two minutes and used less than $1$~GB of memory.

\proofstep{We can take $T=bkGc$ in Corollary~\textup{\ref{cor:laststep}}.}
Let $Q\le P$ have order $3$. For $M_{22}$ and $2.M_{22}$ let $P=Q\times R$ and $D=\Osub_2(\Cent_G(Q))$ as in Step~1. We have $\Cent_G(Q)=D_0\rtimes C$ with $D_0=1$ for the covers of $L$ and $D_0=[D,R]$ for $M_{22}$ and $2.M_{22}$. Indeed, in the latter two cases $D=\Cent_D(R)\times[D,R]$ by coprime action. Let $a=|D_0|^{-1}\sum_{x\in D_0}x$. Then $e_\zeta a$ is a block of $k\Cent_G(Q)$, since multiplication by $a$ is an isomorphism from $kCe_\zeta$ to $k\Cent_G(Q)e_\zeta a$. We have $\br_P(e_\zeta a)=e$, since $\Cent_{D_0}(P)=1$ and $|D_0|\equiv1\pmod{3}$. Thus $e_Q=e_\zeta a$. For $Q=P$ the same assertion holds with $a=1$. By Step~1 we have $B_Q=kCe_\zeta$ for $1<Q\le P$. Hence the map $B_Q\to A_Q$, $x\mapsto e_Qx$, is the isomorphism given by multiplication by $a$. Thus by Lemma~\ref{g5:ti}(ii) we may take $T=bkGc$ in Corollary~\ref{cor:laststep}, and the functor $\Phi\colon M\mapsto cM$, which is isomorphic to $T\dual\otimes_A-$, induces an equivalence $\Dsg(A)\to\Dsg(B)$ which commutes with twists by $\Gamma$ up to isomorphism. For every simple $A$-module $S$ Table~\ref{tab:l34} gives $\Phi(S)$ up to isomorphism in $\Dsg(B)$.

\proofstep{Condition~\eqref{eq:strong} holds for $b$ if $G$ is $2.L$, $M_{22}$ or $4_2.L$.}
By Step~3, for any two distinct entries $T',N$ on the right of a single row of Table~\ref{tab:l34} we have
\begin{equation}\label{g5:row}
 \Hom_{\Dsg(B)}(T',N)=\Hom_{\Dsg(B)}(T',N[-1])=0 .
\end{equation}
Indeed, let $S$ and $S'$ be the simple $A$-modules that correspond to $T'$ and $N$ in Table~\ref{tab:l34}. By Lemma~\ref{lem:singular}(i) the two spaces are isomorphic to $\sHom_A(S,S')$ and $\sHom_A(S,\Omega S')$. Both are $0$, since $S$ and $S'$ are not isomorphic and $\Omega S'$ has socle $S'$. Moreover the modules on the right of the table have no nonzero projective direct summands. Hence by Step~3 and~\eqref{eq:quotientiso} the group $\Gamma$ permutes the isomorphism classes of the modules on the right that correspond to the simple $A$-modules of a given dimension. It fixes $V$ and preserves the pairs $\{\alpha,\beta\}$ and $\{\chi,\psi\}$ for $2.L$, $M_{22}$ and $4_2.L$. For $4_2.L$ and $4_1.L$ the module $U_{\chi\psi}$ corresponds to the unique simple $A$-module of dimension $4$ and $40$, respectively. Thus $\Gamma$ fixes $U_{\chi\psi}$ and therefore its head $\chi$ and its socle $\psi$ in both cases.

We apply Proposition~\ref{g5:words} repeatedly, starting with the family of the simple $B$-modules. In each application we name only the objects which change, and we describe them by their images in $\Dsg(B)$. By part~(ii) of the proposition the action of $\Gamma$ on the indices does not change. The action on the modules in Table~\ref{tab:l34} shows that $\Gamma$ fixes the index of $V$ and permutes the indices of $\chi$ and $\psi$, and for $G=4_2.L$ it fixes the index of $\psi$. Hence the family of the other objects is $\Gamma$-stable in each application. First we replace $\chi,\psi$ by $U_{\chi\psi},U_{\psi\chi}$, respectively. By Lemma~\ref{g5:qmodules}(i) $\Omega U_{\chi\psi}$ has socle $\chi$, and $\Omega U_{\chi\psi}/\chi$ has the composition factors $\alpha,\beta,V$. So the inclusion $\chi\to\Omega U_{\chi\psi}$ gives the required triangle. The modules $\alpha,\beta,V$ are not isomorphic to the socle $\chi$ of $\Omega U_{\chi\psi}$ or to the socle $\psi$ of $U_{\chi\psi}$. Thus both morphism spaces are zero. Interchanging $\chi$ and $\psi$ gives the triangle and both equalities for $U_{\psi\chi}$.

Next replace $V$ by $A_{\alpha\beta}$. By Lemma~\ref{g5:qmodules}(iii), $\Omega A_{\alpha\beta}$ has a submodule $P_\chi/\chi$ with quotient $U_{\psi\chi}$. The quotient of this submodule by its socle $V$ is isomorphic to $P_\chi/J^3P_\chi$, an extension of $U_{\chi\psi}$ by $\alpha\oplus\beta$. This gives the required triangle. For $2.L$ and $M_{22}$ both equalities in~\eqref{g5:row} hold for $N=A_{\alpha\beta}$ and $T'\in\{\alpha,\beta,U_{\chi\psi},U_{\psi\chi}\}$. For $4_2.L$ Table~\ref{tab:l34} gives both equalities except when $T'=U_{\psi\chi}$. In this case they follow from those for $T'=U_{\chi\psi}$ by tensoring with the linear character $\chi\otimes_k\psi$. This exchanges $\chi,\psi$ and $\alpha,\beta$ in pairs and preserves $A_{\alpha\beta}$ by the definition of $A_{\alpha\beta}$.

For $4_2.L$ replace $U_{\psi\chi}$ by $W$ in one further step. Consider the composite
\begin{equation*}
 U_{\psi\chi}\longrightarrow\psi\longrightarrow\Omega W
\end{equation*}
of a surjection and the map given by~\eqref{g5:bw}. By Lemma~\ref{g5:qmodules}(i) the kernel $JU_{\psi\chi}$ of the surjection is isomorphic to $J^3P_\chi$, and $P_\chi$ is an injective hull of $J^3P_\chi$. So in $\Dsg(B)$ the cone of the first map is $P_\chi/J^3P_\chi$ by Lemma~\ref{lem:singular}(i). By~\eqref{g5:bw} the cone of the second map is $\Omega^2\chi$. Dualising the sequence in Lemma~\ref{g5:qmodules}(iii) with $x=\chi,y=\psi$ and rotating the resulting triangle gives
\begin{equation*}
 A_{\alpha\beta}\longrightarrow\Omega^2\chi\longrightarrow U_{\chi\psi}\longrightarrow A_{\alpha\beta}[1].
\end{equation*}
Both cones therefore belong to the extension closure of $\{\alpha,\beta,U_{\chi\psi},A_{\alpha\beta}\}$. By the octahedral axiom the cone of the composite also belongs to this extension closure. For $N=W$ and each $T'$ in this set both equalities in~\eqref{g5:row} hold. Thus Corollary~\ref{cor:laststep} applies in all three cases.

\proofstep{Condition~\eqref{eq:strong} holds for $b$ if $G$ is $4_1.L$ or $2.M_{22}$.}
For $2.M_{22}$ the objects $\Phi(S)$ for the simple $A$-modules $S$ are isomorphic in $\Dsg(B)$ to the simple $B$-modules by Step~3. The simple $B$-modules form a $\Gamma$-stable family which satisfies~\eqref{eq:orth}. Hence Corollary~\ref{cor:laststep} applies. For $4_1.L$ take the family
\begin{equation*}
 \psi[1],\qquad\chi[-1],\qquad U_{\chi\psi},\qquad\alpha,\qquad\beta .
\end{equation*}
By Lemma~\ref{g5:qmodules}(iv) with $x=\psi$, $y=\chi$, $z=\alpha$ and $w=\beta$ it satisfies~\eqref{eq:orth} and generates $\Db(B)$ as a triangulated category. By Step~4 the group $\Gamma$ fixes $\chi$, $\psi$ and $U_{\chi\psi}$ up to isomorphism, and hence it permutes the isomorphism classes of $\alpha$ and $\beta$. Thus the family is $\Gamma$-stable. By Lemma~\ref{lem:singular}(i) we have $\psi[1]\iso\Omega^{-1}\psi$ and $\chi[-1]\iso\Omega\chi$ in $\Dsg(B)$. So the first three objects of the family are isomorphic in $\Dsg(B)$ to the first three entries on the right of the row for $4_1.L$ in Table~\ref{tab:l34}, up to their order.

For $4_1.L$ we apply Proposition~\ref{g5:words} once to replace $\alpha,\beta$ by $Z_\alpha,Z_\beta$. For $x=\alpha,\beta$ compose the socle inclusion $x\to U_{\chi x}$ with the map $U_{\chi x}\to\Omega Z_x$ given by~\eqref{g5:bw}. The cone of the inclusion is $P_\chi/J^2P_\chi\iso U_{\chi\psi}/\psi$, and the triangle $U_{\chi\psi}\to U_{\chi\psi}/\psi\to\psi[1]\to U_{\chi\psi}[1]$ shows that it belongs to the extension closure of $\{U_{\chi\psi},\psi[1]\}$. The cone of the second map is $\Omega\chi\iso\chi[-1]$. The octahedral axiom thus gives the required triangle, and both equalities in~\eqref{g5:row} hold for $N=Z_x$ and $T'\in\{\psi[1],\chi[-1],U_{\chi\psi}\}$. The result now follows from Corollary~\ref{cor:laststep}.
\end{proof}

\subsection{The commutator subgroup of \texorpdfstring{${}^2\mathsf{F}_4(2)$}{2F4(2)} for the prime \texorpdfstring{$5$}{5}}

\begin{proposition}\label{g5:tits}
Let $k$ be an algebraic closure of $\FF_5$, and let $G$ be the commutator subgroup of ${}^2\mathsf{F}_4(2)$. Then~\eqref{eq:strong} holds for every block of $kG$ with an abelian defect group.
\end{proposition}
\begin{proof}
Let $b$ be a block of $kG$ with an abelian defect group $P$. By Corollary~\ref{cor:cyclic} we may assume that $P$ is not cyclic. Then $P\iso C_5\times C_5$ is a Sylow $5$-subgroup of $G$. We use the notation~\eqref{eq:notation} with $p=5$ and the group $\Gamma$ in~\eqref{eq:allgamma}. By~\cite[pp.~74--75]{Atlas85} we have $|\Cent_G(u)|=50$ for $1\ne u\in P$, and $25$ does not divide the order of the centraliser of any involution of $G$. Hence no involution centralises $P$. So $\Cent_G(P)=P$, and $e=c=1$ since $kP$ is local. By~\eqref{eq:normalcentral} the algebra $kH$ has only one block, and $b$ is the principal block. Also $P$ is normal in $\Cent_G(u)$ for $1\ne u\in P$, since it has index $2$ in this group. Thus $\Cent_G(Q)\le\Cent_G(u)\le H$ for $1\ne u\in Q\le P$, and $\Cent_G(Q)=\Cent_H(Q)$ for $1<Q\le P$. So the hypotheses of Lemma~\ref{g5:ti}(ii) hold.

We use the complexes of Robbins~\cite[Section~3 and Appendices~A and~B]{Robbins08} for the derived equivalence of $A$ and $B$. We write $S_i,T_j$ for the simple modules of $A,B$, respectively, in the order of Robbins, with $1\le i,j\le14$. We regard a right module as a left module by letting $g$ act by right multiplication by $g^{-1}$. Let $R_i$ be the Green correspondent of $S_i$ and let $P_j$ be the projective cover of $T_j$. The complexes $X_i$ of~\cite[p.~5]{Robbins08} have $R_i$ in degree $0$, projective terms in negative degrees and no terms in positive degrees. By~\cite[Appendix~A]{Robbins08} the restriction of $S_i$ to $H$ is the direct sum of $R_i$ and a projective module. Thus $X_i\iso cS_i$ in $\Dsg(B)$. By a computer calculation of Robbins~\cite[p.~5]{Robbins08} the $X_i$ satisfy the conditions~(a) and~(b) in~\cite[Theorem~1.2]{Robbins08}. These are the conditions~\eqref{eq:orth}. By Lemma~\ref{g5:ti}(iii) it remains to prove that the family is $\Gamma$-stable.

\proofstep{Let $\gamma\in\Gamma$ induce the permutations $\rho,\tau$ on the indices of the $S_i,T_j$, respectively. Then both are trivial or we have $\rho=(2\,3)(7\,8)(11\,12)(13\,14)$ and $\tau=(3\,5)(4\,6)(8\,9)(10\,12)$.}
As $\via{\gamma}{S_i}\iso S_{\rho(i)}$, by restricting to $H$ and applying the Krull--Schmidt theorem we obtain $\via{\gamma}{R_i}\iso R_{\rho(i)}$. Hence the radical layers of $R_{\rho(i)}$ are obtained from those of $R_i$ by applying $\tau$ to the indices of the composition factors. We use the radical layers in~\cite[pp.~15--16]{Robbins08} and write $j$ for $T_j$. The sequence of lengths of the radical layers of $R_i$ determines $i$ except within the sets
\begin{equation*}
 \{1,2,3\},\qquad \{7,8\},\qquad \{11,12\},\qquad \{13,14\}.
\end{equation*}
Thus $\rho$ preserves each of these sets and fixes every other index. The first layer and the last two layers of $R_4$ show that $\tau$ fixes $14,11,2$, and the second layer of $R_5$ then shows that it fixes $7$.

The radical layers of $R_7,R_8$ are $3\,|\,10\,|\,13\,|\,8\,|\,5$ and $5\,|\,12\,|\,13\,|\,9\,|\,3$, respectively. Hence $\tau$ fixes $13$ and exchanges the indices in each of the pairs $(3,5),(10,12),(8,9)$ if $\rho$ interchanges $7$ and $8$, and fixes them otherwise. The head of $R_{11}$ is $11\oplus10$ and that of $R_{12}$ is $11\oplus12$. The second radical layer is $7\oplus8$ for $R_{13}$ and $7\oplus9$ for $R_{14}$. So $\rho$ interchanges $11$ with $12$ and $13$ with $14$ exactly when it interchanges $7$ and $8$. The second layers of $R_{11},R_{12}$ are $2\oplus4\oplus13\oplus13$ and $2\oplus6\oplus13\oplus13$, respectively. Thus $\tau$ preserves $\{4,6\}$ and interchanges $4$ and $6$ exactly in this case. This leaves only $1$, which $\tau$ fixes. Since $R_1=1$, $R_2=4$ and $R_3=6$, this proves the assertion.

\proofstep{For each $\gamma\in\Gamma$ let $\rho$ and $\tau$ be as in Step~1. Then $\via{\gamma}{X_i}\iso X_{\rho(i)}$ in $\Db(B)$ for all $i$.}
We have $\via{\gamma}{P_j}\iso P_{\tau(j)}$. By Step~1 the lists of projectives in~\cite[p.~5]{Robbins08} give isomorphic terms of $\via{\gamma}{X_i}$ and $X_{\rho(i)}$ in every negative degree. For $i\ne6$ and $m<0$, no $T_j$ with $P_j$ a summand of $X_i^m$ is a composition factor of $H^{m+1}(X_i)$ by~\cite[pp.~8, 18--19]{Robbins08}. Thus $\Hom_B(X_i^m,H^{m+1}(X_i))=0$ for these $i$ and $m$. The same holds for $\via{\gamma}{X_i}$ and, since $\rho(6)=6$, also for $X_{\rho(i)}$. Their terms in degree $0$ are $\via{\gamma}{R_i}$ and $R_{\rho(i)}$, which are isomorphic. This proves the assertion for $i\ne6$ by Lemma~\ref{g5:trace} with $l=0$.

As $P\ne1$, the block algebras $A$ and $B$ are symmetric, indecomposable and not semisimple. By Lemma~\ref{g5:ti}(ii) the functor $M\mapsto cM$ induces an equivalence $\Dsg(A)\to\Dsg(B)$. Since $X_i\iso cS_i$ in $\Dsg(B)$ and the $X_i$ satisfy~\eqref{eq:orth}, they generate $\Db(B)$ by Proposition~\ref{lem:generate}. Since $\rho(6)=6$ by Step~1 and $\via{\gamma}{X_i}\iso X_{\rho(i)}$ for $i\ne6$, the family $(X_i)_{i\ne6}$ is $\Gamma$-stable. Hence $\via{\gamma}{X_6}\iso X_6$ for all $\gamma\in\Gamma$ by Lemma~\ref{g5:last}.
\end{proof}

\subsection{Double covers of alternating groups}

\begin{theorem}\label{sp:main}
Let $p$ be an odd prime, $k$ an algebraic closure of $\FF_p$, $n\ge5$ an integer and $G$ a quasisimple group with $G/\Zent(G)\iso\Alt_n$. Then~\eqref{eq:strong} holds for every block of $kG$ with an abelian defect group.
\end{theorem}

In the rest of this subsection $p$ is an odd prime, $k$ is an algebraic closure of $\FF_p$ and $\ell=(p-1)/2$. For $n\ge0$ let $\widetilde{\Sym}_n$ be the group with the generators $z,t_1,\dots,t_{n-1}$ and the relations
\begin{equation*}
 z^2=t_j^2=1,\quad zt_j=t_jz,\quad t_jt_{j+1}t_j=t_{j+1}t_jt_{j+1},\quad t_jt_l=zt_lt_j\quad(|j-l|>1).
\end{equation*}
The homomorphism $\widetilde{\Sym}_n\to\Sym_n$ given by $z\mapsto1$ and $t_j\mapsto(j,j+1)$ is surjective and has kernel $\langle z\rangle$ of order $2$. For $V\subseteq\{1,\dots,n\}$ we denote by $\widetilde{\Sym}_V$ and $\widetilde{\Alt}_V$ the inverse images of the symmetric and the alternating group on $V$, and we write $\widetilde{\Alt}_n$ for $\widetilde{\Alt}_{\{1,\dots,n\}}$. The elements of $\widetilde{\Sym}_n\setminus\widetilde{\Alt}_n$ are called \emph{odd}. If $V$ and $V'$ are disjoint, then $\widetilde{\Alt}_V$ and $\widetilde{\Alt}_{V'}$ centralise each other.

By Theorem~\ref{g5:alt} and Theorem~\ref{lem:centrallift}(i) the main case of Theorem~\ref{sp:main} is that of a block $b$ of $k\widetilde{\Alt}_n$ with $zb=-b$. By the results of Brundan and Kleshchev~\cite[Corollary~16.5]{BK26} and Ebert, Lauda and Vera~\cite[Corollary~6.4]{ELV23}, such a block with an abelian defect group is derived equivalent to its Brauer correspondent. The proofs of these results use two kinds of equivalences. The equivalences of the first kind are given by complexes of bimodules and change the core of the block. The second kind is a Morita equivalence for RoCK blocks of weight $w$ with $0<w<p$ due to Kleshchev and Livesey~\cite[Theorem~D]{KlL25a}. For these blocks Du and Huang~\cite[Theorem~9.10]{DH26} constructed splendid Rickard complexes over $\FF_p$. In Proposition~\ref{sp:core} we construct splendid complexes for the change of core and describe their twists by $\Frob$.

\subsubsection{Superalgebras}
A \emph{superalgebra} is a $k$-algebra $A=A_0\oplus A_1$ with $A_jA_l\subseteq A_{j+l}$ for $j,l\in\ZZ/2$. We write $|a|=j$ for $0\ne a\in A_j$. The elements of $A_0$ are even and those of $A_1$ are odd. Homogeneous elements $a,a'$ \emph{supercommute} if $aa'=(-1)^{|a||a'|}a'a$. The product in the tensor product of two superalgebras is $(a\otimes b)(a'\otimes b')=(-1)^{|b||a'|}aa'\otimes bb'$. For superalgebras $A$ and $B$ an \emph{$(A,B)$-superbimodule} is an $(A,B)$-bimodule $M=M_0\oplus M_1$ with $A_jM_lB_{l'}\subseteq M_{j+l+l'}$, and its homomorphisms preserve the grading. We write $|x|=j$ for $0\ne x\in M_j$. The dual $M\dual$ is graded by $(M\dual)_j=\Hom_k(M_j,k)$. In complexes of superbimodules the differentials preserve the grading. In an isomorphism $\iso$ or a homotopy equivalence $\hs$ of such complexes all maps and homotopies preserve the grading.

Let $A$ and $B$ be superalgebras which are symmetric algebras with symmetrising forms that vanish on $A_1$ and $B_1$. A \emph{Rickard complex} of $(A,B)$-superbimodules is a bounded complex $X$ of $(A,B)$-superbimodules with terms that are projective as left $A$-modules and as right $B$-modules, such that~\eqref{eq:rickard} holds for complexes of superbimodules. Then $X\dual$ is a Rickard complex of $(B,A)$-superbimodules, and tensor products of Rickard complexes of superbimodules are again of this kind.

An idempotent $f\in A_0$ is \emph{full} if $AfA=A$. In this case $M\mapsto fM$ is an equivalence from the category of $A$-supermodules to that of $fAf$-supermodules. A \emph{Clifford superalgebra} with $u$ generators is the superalgebra on $u$ odd generators subject to the relations that each generator has square $1$ and distinct generators anticommute. It has dimension $2^u$, and it is a simple algebra if $u$ is even.

We fix $\mu\in k$ with $\mu^2=-1$. Let $u$ be even, and let $\mathcal{C}$ be a Clifford superalgebra with the generators $c^{(1)},\dots,c^{(u)}$. The elements $\varepsilon_j=\frac{1}{2}(1+\mu c^{(2j-1)}c^{(2j)})$ with $1\le j\le u/2$ are commuting even idempotents. Let $f$ be their product. The coefficient of $f$ at $1$ is $2^{-u/2}$. The conjugations by $c^{(2j-1)}$ and by $c^{(2j)}$ exchange $\varepsilon_j$ and $1-\varepsilon_j$ and fix the idempotents $\varepsilon_{j'}$ with $j'\ne j$. Moreover $c^{(2j-1)}c^{(2j)}\varepsilon_j=-\mu\varepsilon_j$. So $fcf\in kf$ for every product $c$ of generators. Since $f\ne0$ and $\mathcal{C}$ is simple, we obtain
\begin{equation}\label{sp:clifford}
 f\mathcal{C}f=kf,\qquad \mathcal{C}f\mathcal{C}=\mathcal{C}.
\end{equation}

\subsubsection{Twisted group algebras}\label{sp:twisted}
Let $\ell=(p-1)/2$. For $n\ge0$ we use the double cover $\widetilde{\Sym}_n$ of $\Sym_n$ with generators $z,t_1,\dots,t_{n-1}$ and relations given immediately after Theorem~\ref{sp:main}. The group $\widetilde{\Alt}_n$ is the inverse image of $\Alt_n$ in $\widetilde{\Sym}_n$. Let $\mathcal{T}_n$ be the superalgebra with the odd generators $t_1,\dots,t_{n-1}$ and the relations
\begin{equation*}
 t_j^2=1,\quad t_jt_{j+1}t_j=t_{j+1}t_jt_{j+1},\quad t_jt_l=-t_lt_j\quad(|j-l|>1).
\end{equation*}
We have $\mathcal{T}_n=k\widetilde{\Sym}_n(1-z)/2$ and $(\mathcal{T}_n)_0=k\widetilde{\Alt}_n(1-z)/2$. For $n\ge1$ the \emph{Jucys--Murphy elements} of $\mathcal{T}_n$ are the odd elements $M_1=0$ and $M_{j+1}=-t_jM_jt_j+t_j$ for $1\le j<n$, see~\cite[(5.3.1)]{KlL25a}.

By Brundan and Kleshchev~\cite[Section~3.1]{BK03} the elements $M_1^2,\dots,M_n^2$ commute. For $0\le i\le\ell$ let $q_i=i(i+1)/2\in\FF_p$. These elements are pairwise different, and by~\cite[Section~5.3a]{KlL25a} all eigenvalues of $M_1^2,\dots,M_n^2$ on $\mathcal{T}_n$ belong to $\{q_0,\dots,q_\ell\}$. We consider formal sums $\beta=\sum_{i=0}^{\ell}m_i(\beta)\alpha_i$ with integers $m_i(\beta)\ge0$, and we write $|\beta|=\sum_im_i(\beta)$. A \emph{word} of content $\beta$ is a sequence $\mathbf{i}=(i_1,\dots,i_{|\beta|})$ which contains each $i$ exactly $m_i(\beta)$ times. Let $b_\beta\in\mathcal{T}_{|\beta|}$ be the sum of the projections onto the simultaneous generalised eigenspaces of $(M_1^2,\dots,M_{|\beta|}^2)$ for the eigenvalues $(q_{i_1},\dots,q_{i_{|\beta|}})$, where $\mathbf{i}$ runs through the words of content $\beta$. It is a polynomial in the $M_j^2$ with coefficients in $\FF_p$, and it is central in $\mathcal{T}_{|\beta|}$ by~\cite[Lemma~5.3.4]{KlL25a}. Let $\mathcal{T}_\beta=\mathcal{T}_{|\beta|}b_\beta$.

We regard $\alpha_0,\dots,\alpha_\ell$ as the simple roots of type $\mathsf{A}^{(2)}_{2\ell}$ with the numbering of~\cite[Section~2.1d]{KlL25a}. Let $h_0,\dots,h_\ell$ be the simple coroots, $\Lambda_0$ the fundamental weight with $\langle h_i,\Lambda_0\rangle=\delta_{i0}$ and $\delta=2\alpha_0+\dots+2\alpha_{\ell-1}+\alpha_\ell$. Let $\rho$ be a $\bar{p}$-core, $|\rho|$ the sum of its parts, $h(\rho)$ the number of its parts and $\operatorname{cont}(\rho)$ its content~\cite[Section~2.3a]{KlL25a}. For an integer $w\ge0$ and $\beta=\operatorname{cont}(\rho)+w\delta$ we have $|\beta|=|\rho|+wp$, and we write $e_{\rho,w}=b_\beta$ and $\mathcal{T}_{\rho,w}=\mathcal{T}_\beta$. By~\cite[Section~5.3a]{KlL25a} we have
\begin{equation}\label{sp:cores}
 \text{For each content $\beta$, $\mathcal{T}_\beta\ne0$ if and only if $\beta=\operatorname{cont}(\rho)+w\delta$ for a $\bar{p}$-core $\rho$ and an integer $w\ge0$.}
\end{equation}
Let $w\ge1$ and $n=|\rho|+wp$. By Humphreys~\cite{Hum86} and Kessar~\cite[Proposition~3.16]{Kes96} the idempotent $e_{\rho,w}$ is a block of $k\widetilde{\Alt}_n$. By Cabanes~\cite[Theorems~A and~B]{Cab88} and Kessar~\cite[Proposition~3.16]{Kes96} its defect groups are the Sylow $p$-subgroups of the groups $\widetilde{\Sym}_V$ with $|V|=wp$. They are cyclic if and only if $w=1$, and by~\cite[Proposition~5.2.13]{KlL25a} they are abelian if and only if $w<p$. Every block $b$ of $k\widetilde{\Alt}_n$ with $zb=-b$ and a nontrivial defect group is one of the elements $e_{\rho,w}$ with $w\ge1$. The coefficients of $e_{\rho,w}$ belong to $\FF_p$, and $e_{\rho,w}$ is central in $k\widetilde{\Sym}_n$.

We take tensor products of the algebras $\mathcal{T}_\beta$ with Clifford superalgebras. We fix an integer $N\ge0$, and we consider only $\beta$ with $m_0(\beta)\le N$. The case $\mathcal{T}_\beta=0$ is allowed. Let $\mathcal{C}_\beta$ be the Clifford superalgebra with the generators $c_j$ for $1\le j\le|\beta|$ and $c'_l$ for $m_0(\beta)<l\le N$. Their number is
\begin{equation}\label{sp:number}
 u(\beta)=N+|\beta|-m_0(\beta).
\end{equation}
Let $\mathcal{B}_\beta=\mathcal{T}_\beta\otimes\mathcal{C}_\beta$. Let $0\le i\le\ell$ and suppose that $m_0(\beta+\alpha_i)\le N$. We map $\mathcal{T}_{|\beta|}\otimes\mathcal{C}_\beta$ into $\mathcal{T}_{|\beta|+1}\otimes\mathcal{C}_{\beta+\alpha_i}$ by sending the generators to those with the same names, except that $c'_{m_0(\beta)+1}$ maps to $c_{|\beta|+1}$ if $i=0$. Restriction to $\mathcal{B}_\beta$ followed by multiplication by $b_{\beta+\alpha_i}$ gives a homomorphism $\mathcal{B}_\beta\to\mathcal{B}_{\beta+\alpha_i}$ which need not preserve the identity. Compositions of these maps give homomorphisms $\mathcal{B}_\beta\to\mathcal{B}_{\beta+r\alpha_i}$ for $r\ge0$ with $m_0(\beta+r\alpha_i)\le N$. The image of the identity of $\mathcal{B}_\beta$ in $\mathcal{B}_{\beta+r\alpha_i}$ is again denoted by $b_\beta$.

Let $\mathcal{G}_\beta$ be the group with the generators $z$, $t_j$ for $1\le j<|\beta|$ and the $u(\beta)$ generators of $\mathcal{C}_\beta$. Its relations are those of $\widetilde{\Sym}_{|\beta|}$ for $z$ and the $t_j$, and the relations $zc=cz$, $c^2=1$ and $t_jc=zct_j$ for each generator $c$ of $\mathcal{C}_\beta$, with $cc'=zc'c$ for distinct generators $c,c'$. Choose one lift of each permutation to $\widetilde{\Sym}_{|\beta|}$. Every element of $\mathcal{G}_\beta$ is the product of a power of $z$, one of these lifts and an ordered product of distinct Clifford generators. The images in $\mathcal{T}_{|\beta|}\otimes\mathcal{C}_\beta$ of the products of the chosen lifts with these ordered products form a basis. Hence the group is finite and $\mathcal{B}_\beta=k\mathcal{G}_\beta b_\beta(1-z)/2$. We regard $\widetilde{\Sym}_{|\beta|}$ as a subgroup of $\mathcal{G}_\beta$. We give $z$ degree $0$ and the $t_j$ and Clifford generators degree $1$ in $\ZZ/2$. The coefficient at $1$ is a symmetrising form of $k\mathcal{G}_\beta$ which vanishes on the odd elements. The homomorphism $\mathcal{B}_\beta\to\mathcal{B}_{\beta+\alpha_i}$ is given by an injective homomorphism of groups $\mathcal{G}_\beta\to\mathcal{G}_{\beta+\alpha_i}$ and the multiplication by $b_{\beta+\alpha_i}$. So for $r,m\ge0$, whenever the three algebras are defined,
\begin{equation}\label{sp:permutation}
\begin{gathered}
 \text{$\mathcal{B}_{\beta+m\alpha_i}b_{\beta-r\alpha_i}\otimes_{\mathcal{B}_{\beta-r\alpha_i}}b_{\beta-r\alpha_i}\mathcal{B}_\beta$ is a direct summand of $k\mathcal{G}_{\beta+m\alpha_i}\otimes_{k\mathcal{G}_{\beta-r\alpha_i}}k\mathcal{G}_\beta$,}\\
 \text{and it is a $p$-permutation module and projective as a left and as a right module.}
\end{gathered}
\end{equation}

\subsubsection{Quiver Hecke superalgebras and the Frobenius automorphism of \texorpdfstring{$k$}{k}}
Choose $\xi,a_0,\dots,a_\ell\in k$ with $\xi^2=-2$ and $a_i^2=2q_i$. Let $\beta$ be a content with $m_0(\beta)\le N$ as in Section~\ref{sp:twisted}, and let $n=|\beta|$. By Sergeev~\cite[Section~2]{Ser99} and Yamaguchi~\cite{Yam99} and by~\cite[Proposition~5.1.3, (5.3.16) and Lemma~5.3.17]{KlL25a} the subalgebra of $\mathcal{T}_n\otimes\mathcal{C}_\beta$ generated by $\mathcal{T}_n$ and $c_1,\dots,c_n$ is isomorphic to the cyclotomic Sergeev superalgebra for $\Lambda_0$. Its generators besides the $c_j$ are
\begin{equation*}
 s_j=\xi^{-1}t_j(c_j-c_{j+1}),\qquad x_1=0\ (n>0),\qquad x_{j+1}=s_jx_js_j+(1+c_jc_{j+1})s_j .
\end{equation*}
The $x_j$ commute, $x_j^2=2M_j^2$, and conjugation by $c_j$ sends $x_j$ to $-x_j$ and fixes the other $x_l$. For a word $\mathbf{i}$ of content $\beta$ let $b(\mathbf{i})$ and $e(\mathbf{i})$ be the projections onto the simultaneous generalised eigenspaces of the $x_j^2$ at $2q_{i_j}$ and of the $x_j$ at $a_{i_j}$, respectively. In sums over $\mathbf{i}$ we take all words of content $\beta$. Let
\begin{equation*}
 \iota_\beta=\sum_{\mathbf{i}}e(\mathbf{i}),\qquad K_\beta=\iota_\beta\mathcal{B}_\beta\iota_\beta .
\end{equation*}
The idempotent $\iota_\beta$ is full since the conjugates of the $e(\mathbf{i})$ by products of the $c_j$ include all projections onto the simultaneous generalised eigenspaces on $\mathcal{B}_\beta$.

For any content $\beta$, without the bound on $m_0(\beta)$, write $R_\beta$ for the cyclotomic quiver Hecke superalgebra of $\beta$ and $\Lambda_0$~\cite[Definition~8.10]{KKO14}. The index $0$ is odd and $1,\dots,\ell$ are even. For $\widetilde{Q}_{i,j}$ in~\cite[(4.11)]{KKT16} we take the polynomials of~\cite[Section~3.1a]{KlL25a}, and for $R_\beta$ we take the polynomials $Q_{i,j}$ which correspond to them by~\cite[(3.17)]{KKT16}. We obtain $Q_{i,j}$ from $\widetilde{Q}_{i,j}$ by replacing the square of each variable of index $0$ by its negative. These polynomials satisfy the conditions of~\cite[Section~8.1]{KKO14}. Write $\mathcal{C}(N)$ for the Clifford superalgebra with $N$ generators. By~\cite[Theorems~3.13 and~5.4]{KKT16} and~\cite[Proposition~5.3.27 and Theorem~5.3.28]{KlL25a} we have for $m_0(\beta)\le N$ an isomorphism
\begin{equation}\label{sp:corner}
 R_\beta\otimes\mathcal{C}(N)\iso K_\beta .
\end{equation}
For $\beta=0$ we have $R_0=k$ and $K_0\iso\mathcal{C}(N)$. For $|\beta|>0$ the relation $x_1=0$ excludes all words whose first letter is not $0$. For a word with the first letter $0$ the first variable of the quiver Hecke superalgebra corresponds to $c_1$ times a power series in $x_1$ with leading term $x_1$. So the relation $x_1=0$ corresponds to the cyclotomic relations for $\Lambda_0$. For $1\le l\le m_0(\beta)$ the $l$-th generator of $\mathcal{C}(N)$ corresponds to $\sum_{\mathbf{i}}c_{j_l(\mathbf{i})}e(\mathbf{i})$, where $j_l(\mathbf{i})$ is the position of the $l$-th zero. For $m_0(\beta)<l\le N$ we use $\iota_\beta c'_l$. We write $e(\mathbf{i})$ also for the corresponding idempotent of $R_\beta$. For the generators $x_j$ and $\tau_j$ of~\cite[Definition~3.1]{KKT16} we write $z_j$ (the dot) and $\theta_j$ (the crossing), respectively.

Fix the choices in~\cite[(5.11)]{KKT16} for each pair of letters independently of the word length. For each $r$ the formulas for the first $r$ positions depend only on the first $r$ letters. For a content $\gamma$, a letter $i\in\{0,\dots,\ell\}$ and an integer $d\ge0$ we write $e(\gamma,i^d)$ for the sum of the $e(\mathbf{i})$ with the last $d$ letters equal to $i$ and initial segment of content $\gamma$. We use this notation also in all $R_{\gamma+d\alpha_i}$. The homomorphism $\mathcal{B}_\gamma\to\mathcal{B}_{\gamma+\alpha_i}$ followed by multiplication by the projection onto the generalised $a_i$-eigenspace of $x_{|\gamma|+1}$ induces
\begin{equation}\label{sp:maps}
 \psi\colon K_\gamma\longrightarrow e(\gamma,i) K_{\gamma+\alpha_i}e(\gamma,i).
\end{equation}
For $i=0$ the projection acts as the identity on the image. Otherwise it commutes with that image by~\cite[(5.3.7)--(5.3.12)]{KlL25a}. The map sends $e(\mathbf{i})$ to $e(\mathbf{i},i)$ and corresponds in~\eqref{sp:corner} to the homomorphism $R_\gamma\to R_{\gamma+\alpha_i}$ obtained by appending $i$ to the words and the identity on $\mathcal{C}(N)$. Indeed for $i=0$ the new letter is the $(m_0(\gamma)+1)$-st zero, and $c'_{m_0(\gamma)+1}$ maps to $c_{|\gamma|+1}$.

Let $\kappa=\xi^{p-1}$. Then $\kappa\in\{1,-1\}$, since $\xi^2=-2$ is a nonzero element of $\FF_p$. For $0\le i\le\ell$ choose $d_i\in\{0,1\}$ with $a_i^p=(-1)^{d_i}\kappa a_i$ and $d_0=0$. This is possible since $a_i^2\in\FF_p$ and $a_0=0$. For $\mathcal{B}_\beta\ne0$ let
\begin{equation}\label{sp:tau}
 d_\beta=\sum_i m_i(\beta)d_i,\qquad
 V_\beta=\sum_{\mathbf{i}} b(\mathbf{i})\prod_{j:\,d_{i_j}=1}c_j,\qquad
 \tau_\beta(a)=(-1)^{d_\beta|a|}V_\beta\Frob(a)V_\beta^{-1}
\end{equation}
for homogeneous $a\in\mathcal{B}_\beta$, where the product is in increasing order and $\Frob$ acts on the coefficients of $k\mathcal{G}_\beta$. Since each $c_j$ commutes with the orthogonal idempotents $b(\mathbf{i})$ whose sum is $b_\beta$, the element $V_\beta$ is a unit of parity $d_\beta$. Thus $\tau_\beta$ is a ring automorphism preserving parity. For $\mathcal{B}_\beta=0$ let $\tau_\beta$ be the zero map.

\begin{lemma}\label{sp:frobenius}
Let $p$ be an odd prime, let $k$ be an algebraic closure of $\FF_p$ and let $N\ge0$ be an integer. Let $\beta$ and $\mathcal{B}_\beta$ be as in Section~\textup{\ref{sp:twisted}} with $m_0(\beta)\le N$. We use the algebras $K_\beta$ and $R_\beta$ of~\eqref{sp:corner}. For each word $\mathbf{i}$ of content $\beta$ let $e(\mathbf{i})$ be its idempotent in $R_\beta$ and also its image in $K_\beta$ under~\eqref{sp:corner}. We write $\theta_j$ for the crossing in $R_\beta$ at positions $j,j+1$. For $\mathcal{B}_\beta\ne0$ let $\tau_\beta$ be the automorphism of~\eqref{sp:tau}. Then the following hold.
\begin{enumerate}
\item The automorphisms $\tau_\beta$ fix the idempotents $e(\mathbf{i})$. If $\beta=\gamma+\alpha_i$ with $\mathcal{B}_\gamma\ne0$ and $0\le i\le(p-1)/2$, then the map $\psi$ of~\eqref{sp:maps} satisfies $\psi(\tau_\gamma(a))=\tau_\beta(\psi(a))$ for all $a\in K_\gamma$.
\item There are choices in the construction of the isomorphisms~\eqref{sp:corner} such that for all $\beta$ with $\mathcal{B}_\beta\ne0$ and $m_0(\beta)\le N$, every word $\mathbf{i}$ of content $\beta$ and every $j$ with $i_j=i_{j+1}$ we have $\tau_\beta(a)=\pm a$ for the image $a\in K_\beta$ of $\theta_je(\mathbf{i})\otimes1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $\eta_i=(-1)^{d_i}\kappa$ for $0\le i\le\ell$. The automorphism $\Frob$ multiplies $\xi^{-1}$ by $\kappa$. Hence it multiplies $s_j$ and $x_j$ by $\kappa$ and fixes $x_j^2$. As $2q_i\in\FF_p$ for all $i$, it fixes $b(\mathbf{i})$. The product for $\mathbf{i}$ in~\eqref{sp:tau} has $d_\beta$ factors. Conjugation by it multiplies $x_j$ by $(-1)^{d_{i_j}}$ and $c_j$ by $(-1)^{d_\beta-d_{i_j}}$. Thus on $b(\mathbf{i})$ the automorphism $\tau_\beta$ multiplies $x_j$ and $c_j$ by $\eta_{i_j}$ and $(-1)^{d_{i_j}}$, respectively. Since $a_i^p=\eta_ia_i$ for all $i$, it fixes $e(\mathbf{i})$. On the image of $b_\gamma$ for $\beta=\gamma+\alpha_i$ the element $V_\beta$ is the image of $V_\gamma$ times $c_{|\beta|}^{d_i}$. If $d_i=1$, then $i\ne0$ and this last generator supercommutes with the image of $\mathcal{B}_\gamma$. So conjugation by it multiplies a homogeneous element $a$ of this image by $(-1)^{|a|}$. As $d_\beta=d_\gamma+1$, this sign cancels the change from $(-1)^{d_\gamma|a|}$ to $(-1)^{d_\beta|a|}$ in~\eqref{sp:tau}. Since $\tau_\beta$ also fixes $e(\gamma,i)$, this proves the assertion on~\eqref{sp:maps}.

(ii) Suppose that $i_j=i_{j+1}=i$. By~\cite[(5.3.7)--(5.3.12)]{KlL25a} the element $s_j$ commutes with $x_t^2$ for $t\notin\{j,j+1\}$. The symmetric polynomials in $x_1^2,x_2^2$ are central in the affine Sergeev superalgebra with the polynomial generators $x_1,x_2$~\cite[Theorem~14.3.1]{Kle05}. Hence $s_j$ also commutes with the symmetric polynomials in $x_j^2,x_{j+1}^2$. Thus it commutes with $b(\mathbf{i})$ since the same projection polynomial can be used in both positions. Conjugation by $s_j$ interchanges $c_j$ and $c_{j+1}$ and fixes the other Clifford generators. The product for $\mathbf{i}$ in~\eqref{sp:tau} contains $c_jc_{j+1}$ if $d_i=1$, and neither $c_j$ nor $c_{j+1}$ if $d_i=0$. So conjugation by $s_j$ multiplies it by $(-1)^{d_i}$, and $\tau_\beta$ multiplies $s_jb(\mathbf{i})$ by $(-1)^{d_i}\kappa=\eta_i$.

We check the crossing in the construction of~\cite[Section~5.3]{KKT16}, before passing to the cyclotomic quotient. Write $x,x'$ for the two consecutive variables. In the completed local ring at $(a_i,a_i)$ take the series $y=y(x)$ of~\cite[Sections~5.3.2 and~5.3.4]{KKT16} and write $y'=y(x')$. Explicitly, for $i<\ell$ take $\lambda^2=x^2+1/4$ with $\lambda(a_i)=i+1/2$. For $0<i<\ell$ let $y=\lambda-i-1/2$, for $i=\ell$ let $y=x^2-2q_i$, and for $i=0$ take $y^2=\lambda-1/2$ with $y=x+\cdots$. The series $y$ and $y'$ have zero constant term and nonzero linear term in $x-a_i$ and $x'-a_i$, respectively, since $a_i\ne0$ for $i>0$ and $\lambda-1/2=x^2+\cdots$ for $i=0$. Applying $\Frob$ to the coefficients and multiplying both variables by $\eta_i$ fixes $y,y'$ for $i\ne0$ and multiplies them by $\eta_i$ for $i=0$.

In the notation of~\cite[(4.17), (5.1)--(5.3) and Lemma~5.5]{KKT16} let
\begin{equation*}
 \varphi=s_j+(x-x')^{-1}-(x+x')^{-1}c_jc_{j+1},\qquad
 F=\varphi^2,\quad R=R_{a_i,a_i},\quad h=\frac{x-x'}{y-y'} .
\end{equation*} The unit $R/F$ is congruent to $h^2$ modulo $x-x'$. Since $p$ is odd there is a unique square root of $R/F$ with the same constant term as $h$. Its sum with $h$ is a unit. Hence the root is congruent to $h$ modulo $x-x'$. The quotient $R/F$ is symmetric and for $i=0$ it is even in both variables. By uniqueness the root has these properties as well. Hence we may use it as $G_{a_i,a_i}$ in~\cite[(5.11)]{KKT16}. The functions for the other points $(\pm a_i,\pm a_i)$ are then determined by~\cite[(5.11)(c)]{KKT16}. We now apply $\Frob$ to the coefficients and multiply $x$, $x'$ and $s_j$ by $\eta_i$ and the two Clifford generators by $(-1)^{d_i}$. These substitutions multiply $\varphi$ by $\eta_i$ and fix $R$, which is $-(y-y')^{-2}$ with the additional term $-(y+y')^{-2}$ if $i=0$. Thus they multiply the chosen root by the same sign as $h$, namely $\eta_i$ for $i\ne0$ and $1$ for $i=0$.

By~\cite[pp.~18, 22 and~45]{KKT16} the crossing on this pair is
\begin{equation*}
 \begin{cases}
 \varphi G_{a_i,a_i}-(y-y')^{-1}, & i\ne0,\\
 \tfrac{1}{2}(c_j-c_{j+1})\bigl(\varphi G_{0,0}-(y-y')^{-1}+(y+y')^{-1}c_jc_{j+1}\bigr),& i=0 ,
 \end{cases}
\end{equation*}
on the corresponding idempotent. These formulas are in the localisation of~\cite[Definition~5.3]{KKT16}, and the sums belong to the completed algebra by~\cite[Theorem~5.4]{KKT16}. They are fixed for $i\ne0$ and multiplied by $\eta_0$ for $i=0$. These substitutions preserve the relations of the affine Sergeev superalgebra on the two positions $j,j+1$. They extend to its completion at the points $(\pm a_i,\pm a_i)$, since $a_i^p=\eta_i a_i$. By (i) and the computation for $s_j$ they agree with $\tau_\beta$ on the image of this algebra on $b(\mathbf{i})$. This proves the lemma.
\end{proof}

\subsubsection{The complex for a simple reflection}
\begin{proposition}\label{sp:reflection}
Let $p$ be an odd prime and $k$ an algebraic closure of $\FF_p$, and let $N\ge0$ and $0\le i\le(p-1)/2$ be integers. Let $\beta$ be a formal sum as in Section~\textup{\ref{sp:twisted}} with $\mathcal{T}_\beta\ne0$, and let $\alpha_i$, $h_i$ and $\Lambda_0$ be as in that section. Suppose that $m=\langle h_i,\Lambda_0-\beta\rangle>0$ and that $\beta'=\beta+m\alpha_i$ satisfies $m_0(\beta')\le N$. For $\gamma=\beta,\beta'$ let $\mathcal{B}_\gamma$ and $\mathcal{G}_\gamma$ be as in Section~\textup{\ref{sp:twisted}} and $\tau_\gamma$ as in~\eqref{sp:tau}. Then there is a Rickard complex $\Theta_{\beta,i}$ of $(\mathcal{B}_{\beta'},\mathcal{B}_\beta)$-superbimodules whose terms are $p$-permutation $k[\mathcal{G}_{\beta'}\times\mathcal{G}_\beta]$-modules and which admits an additive bijection $t\colon\Theta_{\beta,i}\to\Theta_{\beta,i}$ preserving degrees and commuting with the differential such that
\begin{equation}\label{sp:semilinear}
 t(axb)=\tau_{\beta'}(a)t(x)\tau_\beta(b)\qquad(a\in\mathcal{B}_{\beta'},\ x\in\Theta_{\beta,i},\ b\in\mathcal{B}_\beta).
\end{equation}
\end{proposition}
\begin{proof}
For a content $\gamma$ let $R_\gamma$ be the cyclotomic quiver Hecke superalgebra defined before~\eqref{sp:corner}. For $d\ge0$ let $e(\gamma,i^d)$ be the sum of the idempotents of $R_{\gamma+d\alpha_i}$ for words whose last $d$ letters are $i$.

We first construct the reflection complex over the cyclotomic quiver Hecke superalgebras. Allowing a further algebra to act on the right gives the inverse up to homotopy as a complex of bimodules. We then pass through the full idempotents in~\eqref{sp:corner} and check the assertions on permutation modules and the Frobenius action.

\proofstep{There are a bounded complex $C$ of $(R_{\beta'},R_\beta)$-superbimodules and a bounded complex $Y$ of $(R_\beta,R_{\beta'})$-superbimodules with $C\otimes_{R_\beta}Y\hs R_{\beta'}$ and $Y\otimes_{R_{\beta'}}C\hs R_\beta$.}
Let $\beta_r=\beta-r\alpha_i$ for $0\le r\le m_i(\beta)$. For a content $\gamma$ and an integer $d\ge0$ let $\omega_{\gamma,d}\in R_{\gamma+d\alpha_i}$ be $e(\gamma,i^d)$ times the product of the crossings along a reduced expression for the longest element of the symmetric group on the last $d$ positions. For $d=0,1$ take $\omega_{\gamma,d}=e(\gamma,i^d)$. This element is defined up to sign and supercommutes with the image of $R_\gamma$ by~\cite[Definition~3.1]{KKT16}. Consider the terms and maps
\begin{equation*}
 C^{-r}=R_{\beta'}\omega_{\beta_r,m+r}\otimes_{R_{\beta_r}}\omega_{\beta_r,r} R_\beta,\qquad
 d^{-r}(v\otimes v')=v\otimes v'\quad(r>0),
\end{equation*}
where the tensor product on the right is over $R_{\beta_{r-1}}$ and all other terms are zero. The formula is balanced over $R_{\beta_r}$ since both actions are induced by the homomorphism $R_{\beta_r}\to R_{\beta_{r-1}}$ which appends $i$ to the words. The values of $d^{-r}$ belong to $C^{-r+1}$. Indeed, for $d\ge1$ the reduced expression in the definition of $\omega_{\beta_r,d}$ can be chosen to begin or to end with the one for $\omega_{\beta_{r-1},d-1}$. Hence $\omega_{\beta_r,d}$ belongs to $\omega_{\beta_{r-1},d-1}R_{\beta_r+d\alpha_i}$ and to $R_{\beta_r+d\alpha_i}\omega_{\beta_{r-1},d-1}$. For $r\ge2$ the composite of two consecutive maps is zero. Indeed we can choose the two reduced expressions so that the crossing of the first two of the $r$ appended strands occurs at the right end of the first product and the left end of the second. In the tensor product over $R_{\beta_{r-2}}$ this crossing belongs to the algebra over which we take the tensor product. Moving it across the tensor sign gives the square of a crossing of two equal letters, which is zero by~\cite[Definition~3.1]{KKT16}.

We show that these are the terms and differential of the Rickard complex for the simple reflection and that this complex has an inverse up to homotopy.

Fix a finite dimensional superalgebra $D$, also $\ZZ$-graded if $i=0$. For each $\gamma\in\beta+\ZZ\alpha_i$ with nonnegative coefficients let $\mathcal{D}_\gamma$ be the category of finitely generated $(R_\gamma,D)$-superbimodules, also $\ZZ$-graded if $i=0$. The weight of $\mathcal{D}_\gamma$ is $a=\langle h_i,\gamma-\Lambda_0\rangle$. Only finitely many such categories are nonzero by a result of Kang, Kashiwara and Oh in~\cite[Proposition~8.11]{KKO14}. Let $\mathcal{E}$ and $\mathcal{F}$ be the induction and restriction functors given by the bimodules $R_{\gamma+\alpha_i}e(\gamma,i)$ and $e(\gamma,i)R_{\gamma+\alpha_i}$, respectively. The counit of $\mathcal{E}\dashv\mathcal{F}$ is multiplication.

By~\cite[Section~16]{BK26} these functors on finitely generated projective graded left $R_\gamma$-supermodules give an integrable $2$-representation of the even or odd $\mathfrak{sl}_2$ $2$-category. On weight $a$ the restriction functor carries a shift of $a-1$ in units of the grading shift for $i$. As in~\cite[Section~2]{BK26} the morphisms in these $2$-representations are sums of homogeneous morphisms of any degree and parity. In the homotopy categories we use only the even morphisms of degree $0$. The same relations hold on the categories $\mathcal{D}_\gamma$. Indeed the transformations, including the inverses of the defining matrices, are between tensor functors. Consider such functors from projective graded left $R_\gamma$-supermodules to projective graded left $R_\nu$-supermodules. Let $f$ be the component of a homogeneous transformation on the regular left $R_\gamma$-module. For homogeneous $u\in R_\nu$, $v\in R_\gamma$ and $x$ in the source of $f$ we have $f(uxv)=(-1)^{|f||u|}uf(x)v$. The sign comes from left $R_\nu$-linearity of parity $|f|$. Naturality for $y\mapsto(-1)^{|y||v|}yv$ on $R_\gamma$ gives $(-1)^{|x||v|}f(xv)=(-1)^{|f||v|+(|f|+|x|)|v|}f(x)v$. For any $(R_\gamma,D)$-superbimodule $M$ the map $f\otimes 1_M$ is therefore well defined and has parity $|f|$. The relations hold on $\mathcal{D}_\gamma$ since tensoring the components on the regular module with $M$ preserves their sums and composites. For $i\ne0$ we also forget the $\ZZ$-grading. These categories admit parity shifts and, for $i=0$, grading shifts. Idempotents split, and integrability follows since only finitely many weights occur.

For homogeneous elements $u,x$ we write $\zeta_u(x)=(-1)^{|u||x|}xu$. By~\cite[Sections~7.5 and~8.3]{KKO14} the dot $z_j$ and the crossing $\theta_j$ of the quiver Hecke superalgebra act on powers of $\mathcal{E}$ by $\zeta_{z_j}$ and $\zeta_{\theta_j}$. The dot and the crossing of the $2$-category act by these maps for $i\ne0$, and by $\zeta_{z_j}$ and $-\zeta_{\theta_j}$ for $i=0$. In fact on two strands of index $0$ we have
\begin{equation*}
 \theta_j z_{j+1}+z_j\theta_j=\theta_j z_j+z_{j+1}\theta_j=1
\end{equation*}
by~\cite[Definition~3.1(iv)]{KKT16}. Since $\zeta_u\zeta_v=(-1)^{|u||v|}\zeta_{vu}$, the minus sign gives the constant $1$ in~\cite[(13.2)]{BK26}. It changes only the sign of one row or column of each matrix in~\cite[(13.5) and~(13.6)]{BK26}. The right mates on restriction use left multiplication in place of the maps $\zeta_u$.

For $i=0$ the divided powers are the images of idempotents $\pi\omega$ acting on the right or $\omega\pi$ acting on the left. In each case $\omega=\omega_{\gamma,d}$, and $\pi$ is an element with $\omega\pi\omega=\omega$ by~\cite[(5.27), (5.28) and (13.32)--(13.35)]{BK26}. Thus the images of these idempotents are the images of multiplication by $\omega$, independently of the sign of $\omega$. In degree $-r$ the grading shift of the complex of~\cite[Section~15]{BK26} is
\begin{equation*}
 r+\binom{m+r}{2}+\binom{r}{2}+\sum_{j=0}^{r-1}(-m-2j-1)=\binom{m}{2} .
\end{equation*}
Thus the shift is independent of $r$.

For $i\ne0$ the functors are biadjoint by~\cite[Theorem~5.16]{Rouquier08} and therefore exact. In the underlying abelian categories all objects have finite length and simple objects have endomorphism ring $k$. The dot has positive degree by Kang, Kashiwara and Tsuchioka~\cite[Section~3.6]{KKT16} and acts nilpotently since each $R_\gamma$ is finite dimensional by~\eqref{sp:corner}. Thus by~\cite[Theorem~5.22]{Rouquier08} we have an $\mathfrak{sl}_2$-categorification. The dots and crossings give an action of the nil affine Hecke algebra of~\cite[Section~3.1.6]{Rouquier08}. As explained in~\cite[Section~5.3.3]{Rouquier08}, multiplication by $\omega_{\gamma,d}$ then replaces the action of either element $c_d^\tau$ of Chuang and Rouquier~\cite[Section~3.1.4]{ChR08}.

The weights of $\mathcal{D}_\beta$ and $\mathcal{D}_{\beta'}$ are $-m$ and $m$, respectively. Thus the term in degree $-r$ uses $r$ restrictions followed by $m+r$ inductions, with their divided powers. For $r>m_i(\beta)$ the term vanishes since a word of content $\beta$ has fewer than $r$ letters $i$. For $i=0$ and for $i\ne0$ the differential is the restriction of the counit. It sends $v\otimes v'$ to $v\otimes v'$ over $R_{\beta_{r-1}}$. Hence for $i=0$ the terms and the differential of $C$ are those of the complex of Brundan and Kleshchev~\cite[Section~15]{BK26} up to the constant grading shift. For $i\ne0$ they are those of the complex of Chuang and Rouquier~\cite[Lemma~5.13 and Section~6.1]{ChR08}. Therefore $C\otimes_{R_\beta}-$ induces an equivalence $\Kb(\mathcal{D}_\beta)\to\Kb(\mathcal{D}_{\beta'})$ by~\cite[Theorem~15.5]{BK26} for $i=0$ and by~\cite[Theorem~6.4]{ChR08} for $i\ne0$. Since $\mathcal{T}_\beta\ne0$ and $\iota_\beta$ is full, we have $R_\beta\ne0$ by~\eqref{sp:corner}. Taking $D=k$ in the equivalence gives $R_{\beta'}\ne0$ and hence $\mathcal{B}_{\beta'}\ne0$.

Taking $D=R_{\beta'}$ gives a bounded complex $Y$ with $C\otimes_{R_\beta}Y\hs R_{\beta'}$. Since $C\otimes_{R_\beta}-$ is fully faithful for $D=R_\beta$, tensoring this homotopy equivalence on the right with $C$ shows that $Y\otimes_{R_{\beta'}}C\hs R_\beta$. For $i=0$ we now forget the $\ZZ$-grading.

\proofstep{There is a complex $\Theta_{\beta,i}$ with the properties in the proposition.}
Let $C_N$ correspond to $C\otimes\mathcal{C}(N)$ under~\eqref{sp:corner}. By~\eqref{sp:maps} its formula is the one for $C$ with $K$ in place of $R$. Indeed the isomorphism on tensor products sends $(v\otimes c)\otimes(v'\otimes c')$ to $(-1)^{|c||v'|}(v\otimes v')\otimes cc'$. By Lemma~\ref{sp:frobenius} the automorphisms $\tau_{\beta'}$ and $\tau_\beta$ preserve the first and second factors of each term, respectively, since each $\omega$ is fixed up to sign on each word. By Lemma~\ref{sp:frobenius}(i) applied to the maps~\eqref{sp:maps}, both actions on the image of $K_{\beta_r}$ are induced by $\tau_{\beta_r}$. Thus they induce a map on each tensor product, and these maps commute with the differential. Set
\begin{equation*}
 \Theta_{\beta,i}=\mathcal{B}_{\beta'}\iota_{\beta'}\otimes_{K_{\beta'}} C_N
 \otimes_{K_\beta}\iota_\beta\mathcal{B}_\beta .
\end{equation*}
We define $t$ by applying $\tau_{\beta'}$ to the first factor, the induced map on $C_N$ to the second and $\tau_\beta$ to the third. Then~\eqref{sp:semilinear} holds. Since the idempotents are full, applying the construction of $\Theta_{\beta,i}$ to $Y$ with $\beta$ and $\beta'$ interchanged gives a two-sided inverse up to homotopy.

For $\nu=\gamma+d\alpha_i$ the bimodule $\mathcal{B}_\nu e(\gamma,i^d)$ is a direct summand of $\mathcal{B}_\nu b_\gamma\iota_\gamma$ over $(\mathcal{B}_\nu,K_\gamma)$. Indeed the additional projections onto the generalised $a_i$-eigenspaces on the last $d$ positions commute with the image of $\mathcal{B}_\gamma$ as in~\eqref{sp:maps}. Thus right multiplication by these projections gives the required splitting. Over $(K_\gamma,\mathcal{B}_\nu)$ left multiplication by the same projections exhibits $e(\gamma,i^d)\mathcal{B}_\nu$ as a direct summand of $\iota_\gamma b_\gamma\mathcal{B}_\nu$. Since $\iota_{\beta_r}$ is full, it follows from the description of the divided powers in Step~1 that the term in degree $-r$ is a direct summand of
\begin{equation*}
 \mathcal{B}_{\beta'} b_{\beta_r}\iota_{\beta_r}\otimes_{K_{\beta_r}}\iota_{\beta_r}b_{\beta_r}\mathcal{B}_\beta
 \iso \mathcal{B}_{\beta'} b_{\beta_r}\otimes_{\mathcal{B}_{\beta_r}}b_{\beta_r}\mathcal{B}_\beta .
\end{equation*}
By~\eqref{sp:permutation} it is a $p$-permutation module and projective on both sides. Let $\Theta=\Theta_{\beta,i}$. For any superalgebra $D$ the functor $\Theta\otimes_{\mathcal{B}_\beta}-$ is an equivalence on bounded homotopy categories of superbimodules with right action by $D$. The symmetrising form induces $\Hom_{\mathcal{B}_{\beta'}}(\Theta,\mathcal{B}_{\beta'})\iso\Theta\dual$. The space on the left consists of all homomorphisms of left modules and has the natural $\ZZ/2$-grading. Since the terms are projective on the left, the right adjoint is $\Theta\dual\otimes_{\mathcal{B}_{\beta'}}-$. Taking $D=\mathcal{B}_\beta$ and $D=\mathcal{B}_{\beta'}$ and evaluating the unit and counit on the regular bimodules gives~\eqref{eq:rickard}.
\end{proof}

\subsubsection{Change of the core}
\begin{proposition}\label{sp:core}
Let $p$ be an odd prime and $k$ an algebraic closure of $\FF_p$. Let $w\ge1$ be an integer, let $\rho$ and $\rho'$ be $\bar{p}$-cores, and let $h(\rho)$ and $h(\rho')$ be the numbers of their parts. Suppose that $|\rho|-h(\rho)$ and $|\rho'|-h(\rho')$ have the same parity. Let $n=|\rho|+wp$ and $n'=|\rho'|+wp$, and let $e_{\rho,w}$ and $e_{\rho',w}$ be the blocks defined in Section~\textup{\ref{sp:twisted}}. For $r=n,n'$ we use the double covers $\widetilde{\Alt}_r\le\widetilde{\Sym}_r$ of that section. Then there is a splendid Rickard complex $X$ of $(k\widetilde{\Alt}_ne_{\rho,w},k\widetilde{\Alt}_{n'}e_{\rho',w})$-bimodules. For all $g\in\widetilde{\Sym}_n$, all $g'\in\widetilde{\Sym}_{n'}\setminus\widetilde{\Alt}_{n'}$ and all $\sigma\in\langle\Frob\rangle$ we have $\via{(\gamma,\gamma')}{X}\iso X$ for $\gamma=(\intr(g),\sigma)$ and one of the two pairs $\gamma'=(1,\sigma)$ and $\gamma'=(\intr(g'),\sigma)$.
\end{proposition}
\begin{proof}
We use the notation of Section~\ref{sp:twisted} for the roots and weights, the contents and the algebras attached to them. Let $\ell=(p-1)/2$. For each content $\beta$ and integer $N\ge m_0(\beta)$ we use $u(\beta)$ as in~\eqref{sp:number}.

\proofstep{There are integers $l\ge0$ and $i_1,\dots,i_l\in\{0,\dots,\ell\}$, and formal sums $\beta^0,\dots,\beta^l$ with $\mathcal{T}_{\beta^j}\ne0$ for all $j$, $\beta^0=\operatorname{cont}(\rho')+w\delta$, $\beta^l=\operatorname{cont}(\rho)+w\delta$ and $\beta^j=\beta^{j-1}+\langle h_{i_j},\Lambda_0-\beta^{j-1}\rangle\alpha_{i_j}\ne\beta^{j-1}$ for $1\le j\le l$. For every integer $N$ with $N\ge m_0(\beta^0)$ and $N\ge m_0(\beta^l)$ the numbers $u(\beta^0)$ and $u(\beta^l)$ have the same parity.}
The weights $\Lambda_0-\operatorname{cont}(\rho_1)$ for the $\bar{p}$-cores $\rho_1$ form the orbit of $\Lambda_0$ under the Weyl group by~\cite[Lemma~3.1.39]{KlL25a}. Since $\delta$ is fixed by the Weyl group, the weights $\Lambda_0-\operatorname{cont}(\rho_1)-w\delta$ also form one orbit. Choose a sequence of simple reflections taking $\Lambda_0-\beta^0$ to $\Lambda_0-\beta^l$. Omit each reflection that fixes the weight to which it is applied. The first statement now follows from~\eqref{sp:cores}.

By the definition in~\cite[Section~2.3a]{KlL25a} the residues of the nodes in a row are $0,1,\dots,\ell-1,\ell,\ell-1,\dots,1,0$, repeated with the period $p$. So a row of length $jp+r$ with $0<r<p$ contains $2j+1$ nodes of residue $0$. The parts of a $\bar{p}$-core are not divisible by $p$. Hence $m_0(\operatorname{cont}(\rho))$ and $h(\rho)$ have the same parity. By~\eqref{sp:number} $u(\beta^l)=N+|\rho|+wp-m_0(\operatorname{cont}(\rho))-2w$ has the same parity as $N+w+|\rho|-h(\rho)$. The corresponding statement holds for $\beta^0$ and $\rho'$.

\proofstep{Let $N$ be an integer such that $N\ge m_0(\beta^j)$ for all $j$ and $u(\beta^0)$ is even. Then there is a Rickard complex $\hat{X}$ of $(\mathcal{B}_{\beta^l},\mathcal{B}_{\beta^0})$-superbimodules with $p$-permutation terms over $k[\mathcal{G}_{\beta^l}\times\mathcal{G}_{\beta^0}]$ and an additive bijection $t$ as in~\eqref{sp:semilinear} for $\beta^l,\beta^0$.}
Let $m_j=\langle h_{i_j},\Lambda_0-\beta^{j-1}\rangle$. For $m_j>0$ take $X_j=\Theta_{\beta^{j-1},i_j}$ in Proposition~\ref{sp:reflection}. For $m_j<0$ take $X_j=(\Theta_{\beta^j,i_j})\dual$, since $\langle h_{i_j},\Lambda_0-\beta^j\rangle=-m_j$. On this dual we take the bijection $f\mapsto\Frob\circ f\circ t^{-1}$, where $t$ is the bijection on $\Theta_{\beta^j,i_j}$ in Proposition~\ref{sp:reflection}. Let $\hat{X}=X_l\otimes_{\mathcal{B}_{\beta^{l-1}}}\dots\otimes_{\mathcal{B}_{\beta^1}}X_1$, with $\hat{X}=\mathcal{B}_{\beta^0}$ if $l=0$. Its terms are $p$-permutation modules by Lemma~\ref{lem:bimodules}(iii). The tensor product of the bijections is well defined since the same $\tau_{\beta^j}$ occurs on both sides of each tensor product. For $l=0$ take $\tau_{\beta^0}$.

\proofstep{There is a complex $X$ with the properties in the proposition.}
By Step~1 and the choice of $N$ in Step~2 the numbers $u(\beta^0)$ and $u(\beta^l)$ are even. Let $\beta$ be one of $\beta^0$ and $\beta^l$, let $c^{(1)},\dots,c^{(u)}$ with $u=u(\beta)$ be the generators of $\mathcal{C}_\beta$, and let $f\in\mathcal{C}_\beta$ be the idempotent of~\eqref{sp:clifford}. Then $f$ is a full idempotent of $\mathcal{B}_\beta$, and $a\mapsto af$ is an isomorphism $\mathcal{T}_\beta\to f\mathcal{B}_\beta f$ of superalgebras. For the scalar $\mu\in k$ with $\mu^2=-1$ used to define $f$ we have $\Frob(\mu)\in\{\mu,-\mu\}$. Thus $\Frob(f)=vfv^{-1}$ for $v=1$ or $v=c^{(2)}c^{(4)}\cdots c^{(u)}$. We denote the elements $f$ and $v$ for $\beta^l$ by $f_l,v_l$ and for $\beta^0$ by $f_0,v_0$.

Let $X'=f_l\hat{X}f_0$. Since $f_l$ and $f_0$ are full, $M\mapsto f_lM$ and $M\mapsto Mf_0$ are equivalences between categories of supermodules. So the terms of $X'$ are projective on both sides, and~\eqref{eq:rickard} for $\hat{X}$ gives~\eqref{eq:rickard} for $X'$ with $(X')\dual=f_0\hat{X}\dual f_l$. Therefore $X'$ is a Rickard complex of $(\mathcal{T}_{\rho,w},\mathcal{T}_{\rho',w})$-superbimodules. Its terms are $p$-permutation modules for $\widetilde{\Sym}_n\times\widetilde{\Sym}_{n'}$, since they are summands of the restrictions of the terms of $\hat{X}$. Indeed $f_l$ and $f_0$ are even and hence commute with $\mathcal{T}_{\rho,w}$ and $\mathcal{T}_{\rho',w}$, respectively. The sign automorphisms of $k\widetilde{\Sym}_n$ and $k\widetilde{\Sym}_{n'}$ with respect to $\widetilde{\Alt}_n$ and $\widetilde{\Alt}_{n'}$ map $a$ to $(-1)^{|a|}a$ for homogeneous elements $a$ of $\mathcal{T}_{\rho,w}$ and of $\mathcal{T}_{\rho',w}$. So the map $x\mapsto(-1)^jx$ for $x\in X'_j$ with $j\in\ZZ/2$ gives an isomorphism of $X'$ with its twist by these two automorphisms.

On $\hat{X}$ the map $x\mapsto V_{\beta^l}^{-1}t(x)V_{\beta^0}$ commutes with the differential. By~\eqref{sp:tau} and~\eqref{sp:semilinear} it intertwines the actions of the even elements on both sides with their images under $\Frob$. Restricted to $X'$ and followed by $x\mapsto v_l^{-1}xv_0$, it gives an isomorphism from $\via{((1,\Frob),(1,\Frob))}{(X')}$ to $X'$ as complexes of $(k\widetilde{\Alt}_ne_{\rho,w},k\widetilde{\Alt}_{n'}e_{\rho',w})$-bimodules. Indeed $\Frob(f_j)=v_j f_jv_j^{-1}$ for $j=0,l$ and $v_j$ commutes with the corresponding even subalgebra of the twisted group algebra.

By the facts in Section~\ref{sp:twisted} the idempotents $e_{\rho,w}$ and $e_{\rho',w}$ are blocks of $k\widetilde{\Alt}_n$ and $k\widetilde{\Alt}_{n'}$, and they are central in $k\widetilde{\Sym}_n$ and $k\widetilde{\Sym}_{n'}$, respectively. Moreover $\mathcal{T}_{\rho,w}=k\widetilde{\Sym}_ne_{\rho,w}$ and $\mathcal{T}_{\rho',w}=k\widetilde{\Sym}_{n'}e_{\rho',w}$. We forget the grading of $X'$. Then $X'$ satisfies the hypotheses of Lemma~\ref{g5:index2} for $\hat{G}=\widetilde{\Sym}_n$, $G=\widetilde{\Alt}_n$, $b=e_{\rho,w}$, $\hat{H}'=\widetilde{\Sym}_{n'}$, $H'=\widetilde{\Alt}_{n'}$ and $c'=e_{\rho',w}$. Hence there is a complex $X$ with the required properties.
\end{proof}

By Proposition~\ref{sp:core} the conditions in the conjecture of Du and Huang~\cite[Conjecture~1.12]{DH26} suffice for a splendid Rickard equivalence over $k$ between spin blocks of positive weight of the groups $\widetilde{\Alt}_n$. Their conjecture asks for complexes over $\ZZ_p$ and $\FF_p$.

\subsubsection{RoCK blocks}
Let $w$ be a positive integer and $\rho$ a $\bar{p}$-core. Let $\ell=(p-1)/2$. For $1\le j\le\ell$ let $n_j$ be the number of the parts of $\rho$ which are congruent to $j$ modulo $p$. Then $\rho$ is called a \emph{$w$-Rouquier $\bar{p}$-core} if $n_1\ge w$ and $n_j-n_{j-1}\ge w-1$ for $2\le j\le\ell$, see~\cite[Section~4.1a]{KlL25a}. If $\rho$ is a $w$-Rouquier $\bar{p}$-core, then the block $e_{\rho,w}$ of Section~\ref{sp:twisted} is called a \emph{RoCK block}.

For $n\ge7$ we have $\Aut(\Alt_n)=\Sym_n$. Let $\alpha\in\Aut(\widetilde{\Alt}_n)$. Then there is $g\in\widetilde{\Sym}_n$ such that $\alpha$ and the conjugation by $g$ induce the same automorphism of $\Alt_n$. An automorphism of a perfect group $G$ which induces the identity on $G/\Zent(G)$ is the identity. Hence $\alpha=\intr(g)$. Let $e_{\rho,w}$ with $w\ge1$ be a block of $k\widetilde{\Alt}_n$, and let $D$ be a defect group of it. Since $e_{\rho,w}$ is central in $k\widetilde{\Sym}_n$ and has coefficients in $\FF_p$, we obtain
\begin{equation}\label{sp:pairs}
 \cA(\widetilde{\Alt}_n,e_{\rho,w},D)=\{(\intr(g),\sigma):g\in\Norm_{\widetilde{\Sym}_n}(D),\ \sigma\in\langle\Frob\rangle\}\qquad(n\ge7).
\end{equation}

\begin{proposition}\label{sp:rock}
Let $p$ be an odd prime and $k$ an algebraic closure of $\FF_p$. Let $w$ be an integer with $1<w<p$, let $\rho$ be a $w$-Rouquier $\bar{p}$-core, and let $n=|\rho|+wp$. Then~\eqref{eq:strong} holds for the block $e_{\rho,w}$ of $k\widetilde{\Alt}_n$ defined in Section~\textup{\ref{sp:twisted}}.
\end{proposition}
\begin{proof}
Let $V_0=\{1,\dots,|\rho|\}$, and for $1\le j\le w$ let $V_j=\{|\rho|+(j-1)p+1,\dots,|\rho|+jp\}$. Let $\widetilde{\Sym}_{V_1,\dots,V_w}$ be the inverse image of $\Sym_{V_1}\times\dots\times\Sym_{V_w}$ in $\widetilde{\Sym}_n$, let $L_+$ be its normaliser in $\widetilde{\Sym}_n$ and $L=L_+\cap\widetilde{\Alt}_n$. The group $L_+$ permutes the sets $V_1,\dots,V_w$, and it contains $\widetilde{\Sym}_{V_0}$. Let $D$ be a Sylow $p$-subgroup of $\widetilde{\Sym}_{V_1,\dots,V_w}$. It is an elementary abelian group of order $p^w$. As $w<p$, it is also a Sylow $p$-subgroup of $\widetilde{\Sym}_{V_1\cup\dots\cup V_w}$. Hence $D$ is a defect group of $b=e_{\rho,w}$ by the facts in Section~\ref{sp:twisted}. Following~\cite[6.12]{DH26} let $f\in\FF_pL_+$ be the product of $e_{\rho,0}$ for $V_0$ and of the idempotents $e_{\varnothing,1}$ for $V_1,\dots,V_w$. By~\cite[Lemma~6.14]{DH26} it is central in $kL_+$, it is a block of $kL$, and some Sylow $p$-subgroup of $\widetilde{\Sym}_{V_1,\dots,V_w}$ is a defect group of this block. As $p$ is odd, the Sylow $p$-subgroups of $\widetilde{\Sym}_{V_1,\dots,V_w}$ are the Sylow $p$-subgroups of its intersection with $L$, and so they are conjugate in $L$. Hence $D$ is a defect group of the block $f$ of $kL$.

\proofstep{Condition~\eqref{eq:strong} holds for the block $f$ of $kL$.}
Let $U$ be the subgroup of $L$ which is generated by all elements of $p$-power order. It is characteristic in $L$, and $p\nmid|L:U|$. Let $a$ be a block of $kU$ covered by $f$. The index of $U$ in the stabiliser of $a$ in $L$ is also prime to $p$. Hence by Proposition~\ref{prop:fong} condition~\eqref{eq:strong} holds for $f$ if it holds for $a$, and some conjugate of $D$ in $L$ is a defect group of $a$. We replace $a$ by a conjugate and assume that $D$ is a defect group of $a$.

Since $p\nmid w!$, an element of $L$ of $p$-power order fixes all sets $V_0,\dots,V_w$. As $\langle z\rangle$ has order $2$, every element of $p$-power order of $\Alt_n$ has a unique inverse image of $p$-power order in $\widetilde{\Alt}_n$. Hence every element of $L$ of $p$-power order is a product of elements of $p$-power order of the groups $\widetilde{\Alt}_{V_j}$. Thus $U$ is generated by the elements of $p$-power order of the subgroups $\widetilde{\Alt}_{V_j}$, which centralise each other. Let $p=3$. For $j\ge1$ the group $\widetilde{\Alt}_{V_j}$ is cyclic of order $6$. So $D$ is central in $U$, the inertial quotient of $a$ is trivial, and~\eqref{eq:strong} holds for $a$ by Corollary~\ref{cor:cyclic}. Let $p\ge5$. The groups $\widetilde{\Alt}_{V_j}$ with $j\ge1$, and also $\widetilde{\Alt}_{V_0}$ if $|V_0|\ge p$, are quasisimple with the centre $\langle z\rangle$, and they are generated by their elements of $p$-power order. If $|V_0|<p$, then $\widetilde{\Alt}_{V_0}$ has no nonidentity elements of $p$-power order. Hence $U$ is the central product of these quasisimple groups, and $\Zent(U)=\langle z\rangle$. For each factor $\widetilde{\Alt}_{V_j}$ of this central product the block of $k\widetilde{\Alt}_{V_j}$ covered by $a$ has defect group $D\cap\widetilde{\Alt}_{V_j}$ by Lemma~\ref{lem:centralproduct}(i). This group has order $p$ if $j\ge1$, and it is trivial if $j=0$. By Corollary~\ref{cor:cyclic} condition~\eqref{eq:strong} holds for all these blocks, and by Lemma~\ref{lem:centralproduct}(ii) it holds for $a$.

\proofstep{There is a splendid Rickard complex $T$ of $(k\widetilde{\Alt}_nb,kLf)$-bimodules such that $\via{(\gamma,\gamma')}{T}\hs T$ for all $g\in\Norm_{\widetilde{\Sym}_n}(D)$ and $\sigma\in\langle\Frob\rangle$, where $\gamma=(\intr(g),\sigma)$ and $\gamma'=(\intr(g)|_L,\sigma)$ belong to $\cA(\widetilde{\Alt}_n,b,D)$ and $\cA(L,f,D)$, respectively.}
By~\cite[Theorem~9.4 and Corollary~9.5]{DH26} there is an $(\FF_p\widetilde{\Sym}_nb,\FF_pL_+f)$-superbimodule $X$ such that $X_0$ induces a Morita equivalence between $\FF_p\widetilde{\Alt}_nb$ and $\FF_pLf$ and has an endo-permutation module $W$ as a source. Let $M=k\otimes_{\FF_p}X_0$. Then $M$ induces a Morita equivalence between $k\widetilde{\Alt}_nb$ and $kLf$, and it is a direct summand of the module induced from the endo-permutation module $k\otimes_{\FF_p}W$. Hence $M$ has an endo-permutation module as a source by Lemma~\ref{lem:endosource}. Since the algebras are symmetric, $M\otimes_{kL}M\dual\iso k\widetilde{\Alt}_nb$ and $M\dual\otimes_{k\widetilde{\Alt}_n}M\iso kLf$.

Let $g\in\Norm_{\widetilde{\Sym}_n}(D)$ and $\sigma\in\langle\Frob\rangle$, and let $\gamma,\gamma'$ be the pairs in Step~2. Then $g$ permutes the orbits $V_1,\dots,V_w$ of $D$ of length $p$. Hence $g\in L_+$, and $\intr(g)$ stabilises $L$. Since $f$ is central in $kL_+$ and has coefficients in $\FF_p$, we have $\gamma'\in\cA(L,f,D)$. The map $a\otimes x\mapsto\sigma(a)\otimes gxg^{-1}$ on $M$ with $a\in k$ and $x\in X_0$ gives $\via{(\gamma,\gamma')}{M}\iso M$. Choose source idempotents for the two blocks as in Theorem~\ref{th:resolve} with $P=P'=D$, and let $\psi$ and $V$ be as in part~(i). Since $D$ is abelian, by the construction in Section~\ref{sec:resolve} there is an endosplit $p$-permutation resolution $Y$ of $V$ with $\via{(\alpha,1)}{Y}\hs Y$ for every $\alpha\in\Aut(D)$ with $\via{(\alpha,1)}{V}\iso V$. By Theorem~\ref{th:resolve}(ii) there is a splendid Rickard complex $T$, and by part~(iii) we have $\via{(\gamma,\gamma')}{T}\hs T$ for all the stated pairs.

Since the number $n_1$ of parts of $\rho$ congruent to $1$ modulo $p$ is at least $w$, we have $|\rho|\ge1$ and $n\ge1+wp\ge7$. By~\eqref{sp:pairs} the pairs $\gamma$ of Step~2 are all pairs in $\cA(\widetilde{\Alt}_n,b,D)$. Hence the proposition follows from Steps~1 and~2 and Lemma~\ref{lem:transfer} with $L_0=L$, $\beta=f$ and $\delta=\gamma'$.
\end{proof}

\subsubsection{The equivalence with the Brauer correspondent}
\begin{proof}[Proof of Theorem~\textup{\ref{sp:main}}]
Let $b$ be a block of $kG$ with an abelian defect group $P$, and use the notation~\eqref{eq:notation}. By Corollary~\ref{cor:cyclic} we may assume that $[P,E]$ is not cyclic. In particular $P$ is not cyclic. The Sylow $p$-subgroups of $\Alt_n$ are cyclic if $n=5$, and also if $p\ge5$ and $n\le7$.

Suppose first that $p$ divides $|\Zent(G)|$. The Schur multiplier of $\Alt_n$ has order $2$ if $n\notin\{6,7\}$ and order $6$ if $n\in\{6,7\}$. Hence $p=3$, $n\in\{6,7\}$, and a Sylow $3$-subgroup $S$ of $G$ has order $27$. The Sylow $3$-subgroup $Z$ of $\Zent(G)$ has order $3$. It is normal in $G$, and so it is contained in $S$ and in $P$. If $S$ is abelian, then the transfer $G\to S$ maps every $z'\in Z\setminus\{1\}$ to $(z')^{|G:S|}\ne1$. This is impossible, since $G$ is perfect. So $S$ is not abelian, and $|P|\le9$. Since $Z\le\Cent_P(E)$ and $P=[P,E]\times\Cent_P(E)$, the group $[P,E]$ has order at most $3$. This contradicts the assumption that it is not cyclic. Therefore $p\nmid|\Zent(G)|$.

Consequently $P$ is isomorphic to a subgroup of $\Alt_n$. As $P$ is not cyclic, the Sylow $p$-subgroups of $\Alt_n$ are not cyclic. Hence $n\ge6$, and $n\ge8$ if $p\ge5$. So $|\Zent(G)|\le2$ in all cases, and $G$ is isomorphic to $\Alt_n$ or to $\widetilde{\Alt}_n$. If $\Zent(G)$ acts trivially on $b$, then~\eqref{eq:strong} holds for $b$ by Theorem~\ref{g5:alt} and Theorem~\ref{lem:centrallift}(i). So let $G=\widetilde{\Alt}_n$ and $zb=-b$, where $z$ is the central involution of $\widetilde{\Alt}_n$. If $n=6$, then $p=3$ and $G\iso\SL_2(9)$, and~\eqref{eq:strong} holds for $b$ by Theorem~\ref{g5:lie}.

Let $n\ge7$ and $\ell=(p-1)/2$. As $P$ is abelian and not cyclic, by Section~\ref{sp:twisted} we have $b=e_{\rho,w}$ for a $\bar{p}$-core $\rho$ and an integer $w$ with $1<w<p$. Let $\rho_1$ be the partition with the parts $j+ap$ for $1\le j\le\ell$ and $0\le a<jw$. These parts are pairwise different, and each of them is congruent to one of $1,\dots,\ell$ modulo $p$. So no part is divisible by $p$, and no two parts have the sum $p$. If $c>p$ is a part, then $c-p$ is also a part. Hence $\rho_1$ is a $\bar{p}$-core, see~\cite[Section~2.3a]{KlL25a}. For $1\le j\le\ell$ it has $jw$ parts congruent to $j$ modulo $p$. So it is a $w$-Rouquier $\bar{p}$-core. If we add the parts $\ell+\ell wp$ and $\ell+(\ell w+1)p$ to $\rho_1$, then for the same reasons we obtain again a $w$-Rouquier $\bar{p}$-core $\rho_2$. The numbers $|\rho_1|-h(\rho_1)$ and $|\rho_2|-h(\rho_2)$ differ by the odd number $2\ell+(2\ell w+1)p-2$. Let $\rho'$ be one of $\rho_1$ and $\rho_2$ such that $|\rho'|-h(\rho')$ and $|\rho|-h(\rho)$ have the same parity. Let $n'=|\rho'|+wp$, let $b'=e_{\rho',w}$, and let $X$ be the complex of Proposition~\ref{sp:core} for $\rho$ and $\rho'$. By~\eqref{sp:pairs} every pair in $\cA(G,b,P)$ has the form $\gamma=(\intr(g),\sigma)$ with $g\in\Norm_{\widetilde{\Sym}_n}(P)$ and $\sigma\in\langle\Frob\rangle$. Choose an odd element $g'\in\widetilde{\Sym}_{n'}$. By Proposition~\ref{sp:core} $\via{(\gamma,\gamma')}{X}\iso X$ for $\gamma'=(1,\sigma)$ or $\gamma'=(\intr(g'),\sigma)$. Both pairs fix $b'$ since it is central in $k\widetilde{\Sym}_{n'}$ and has coefficients in $\FF_p$. By Proposition~\ref{sp:rock} condition~\eqref{eq:strong} holds for $b'$. So it holds for $b$ by Lemma~\ref{lem:transfer} with $L=L_0=\widetilde{\Alt}_{n'}$, $\beta=b'$, $T=X$ and $\delta=\gamma'$.
\end{proof}

\section{A finite list of blocks}

\subsection{Sporadic groups and covering groups}

Let $p$ be a prime and $k$ an algebraic closure of $\FF_p$. Let $J$ and $J'$ be finite groups, $b_J$ a block of $kJ$ and $b_{J'}$ a block of $kJ'$. The pairs $(J,b_J)$ and $(J',b_{J'})$ are called isomorphic if there is an isomorphism $J\to J'$ whose $k$-linear extension $kJ\to kJ'$ maps $b_J$ to $b_{J'}$. In this case $b_J$ and $b_{J'}$ have isomorphic defect groups. If these are abelian, then the twist of a complex as in~\eqref{eq:strong} for $b_J$ by the isomorphism is such a complex for $b_{J'}$. Thus for abelian defect groups~\eqref{eq:strong} holds for $b_J$ if and only if it holds for $b_{J'}$.

We use the notation of the \emph{Atlas of Finite Groups}~\cite{Atlas85} for the sporadic groups, writing $\mathbb{B}$ for the Baby Monster and $\mathbb{M}$ for the Monster. For a nonabelian simple group $S$ and a positive integer $n$ we write $n.S$ for a quasisimple group $J$ with $J/\Zent(J)\iso S$ whose centre is cyclic of order $n$. In particular $1.S=S$. Suppose that $S$ is sporadic or one of the seven simple groups listed in Proposition~\ref{prop:enumeration} under the hypothesis that $|\Zent(J)|$ is even. By \cite[Section~6.1]{GLS98} the Schur multiplier of $S$ is cyclic, or it is the direct product of a group of order $1$ or $3$ with an elementary abelian group of order $4$. In the second case $\Aut(S)$ permutes the three subgroups of order $2$ of the Schur multiplier transitively by \cite[Theorem~6.3.1 and Table~6.3.1]{GLS98}. So $n.S$ is determined by $n$ and $S$ up to isomorphism.

In Table~\ref{tab:list} a prime $p$, a quasisimple group $J$ and a degree $d$ stand for a pair $(J,b_J)$ with the following properties. The block $b_J$ of $kJ$ lies over a faithful linear character of $\Zent(J)$ and contains an ordinary irreducible character of $J$ of degree $d$. By the character tables in~\cite{CTblLib} there are one or two such blocks. When there are two such blocks, the library gives the fusion of the classes of $J$ in a group containing $J$ as a subgroup of index $2$. Conjugation by an element outside $J$ interchanges the classes in each fibre of size $2$ and fixes the other classes. In each case the resulting permutation of the irreducible characters interchanges the two blocks. Hence the pair $(J,b_J)$ is determined by $p$, $J$ and $d$ up to isomorphism. Condition~\eqref{eq:strong} holds for the pairs marked by a dagger, by Proposition~\ref{list:ninelist} for $p=3$ and Proposition~\ref{list:jtwo} for $p=5$. In the two marked rows for $p=5$ the degrees are $1$ and $6$. Since these degrees are prime to $5$, both blocks have full defect. The first block is principal. The second is nonprincipal, as it lies over the faithful character of the centre of $2.J_2$.

\begin{table}[ht]
\centering\small
\caption{Pairs $(J,b_J)$ up to isomorphism for the primes $p$ shown. The $p$-block $b_J$ of the quasisimple group $J$ lies over a faithful linear character of $\Zent(J)$ and contains an ordinary irreducible character of degree $d$. A dagger marks the pairs in Propositions~\ref{list:ninelist} and~\ref{list:jtwo}}\label{tab:list}
\begin{tabular}[t]{@{}lr@{}}
\toprule
\multicolumn{2}{@{}l@{}}{$p=3$}\\
\midrule
$J$ & $d$\\
\midrule
$M_{11}$ & $1$\rlap{${}^\dagger$}\\
$M_{22}$ & $1$\rlap{${}^\dagger$}\\
$2.M_{22}$ & $10$\rlap{${}^\dagger$}\\
$4.M_{22}$ & $56$\rlap{${}^\dagger$}\\
$M_{23}$ & $1$\rlap{${}^\dagger$}\\
$\mathrm{HS}$ & $1$\rlap{${}^\dagger$}\\
$\mathrm{HS}$ & $77$\rlap{${}^\dagger$}\\
$2.\mathrm{HS}$ & $56$\rlap{${}^\dagger$}\\
$\mathrm{He}$ & $51$\rlap{${}^\dagger$}\\
$\mathrm{Suz}$ & $15795$\rlap{${}^\dagger$}\\
$\mathrm{O'N}$ & $1$\\
$\mathrm{O'N}$ & $10944$\rlap{${}^\dagger$}\\
$\mathrm{HN}$ & $8910$\rlap{${}^\dagger$}\\
$\mathrm{Co}_1$ & $2816856$\rlap{${}^\dagger$}\\
$J_4$ & $4290927$\rlap{${}^\dagger$}\\
$\mathrm{Fi}_{24}'$ & $54234085491$\\
$\mathbb{B}$ & $635966233056$\\
$\mathbb{B}$ & $7331420799495$\\
$\mathbb{B}$ & $38348970335820$\\
$2.\mathsf{F}_4(2)$ & $55080$\\
$2.{}^2\mathsf{E}_6(2)$ & $90419328$\\
$2.{}^2\mathsf{E}_6(2)$ & $1361048832$\\
\bottomrule
\end{tabular}\hfill
\begin{tabular}[t]{@{}lr@{}}
\toprule
\multicolumn{2}{@{}l@{}}{$p=5$}\\
\midrule
$J$ & $d$\\
\midrule
$J_2$ & $1$\rlap{${}^\dagger$}\\
$2.J_2$ & $6$\rlap{${}^\dagger$}\\
$\mathrm{He}$ & $1$\\
$\mathrm{Suz}$ & $1$\\
$2.\mathrm{Suz}$ & $364$\\
$3.\mathrm{Suz}$ & $66$\\
$6.\mathrm{Suz}$ & $12$\\
$\mathrm{Fi}_{22}$ & $1$\\
$2.\mathrm{Fi}_{22}$ & $352$\\
$3.\mathrm{Fi}_{22}$ & $351$\\
$6.\mathrm{Fi}_{22}$ & $1728$\\
$\mathrm{Fi}_{23}$ & $1$\\
$\mathrm{Fi}_{23}$ & $782$\\
$\mathrm{Co}_1$ & $27300$\\
$\mathrm{Fi}_{24}'$ & $1$\\
$\mathrm{Fi}_{24}'$ & $8671$\\
$\mathrm{Fi}_{24}'$ & $249458$\\
$3.\mathrm{Fi}_{24}'$ & $783$\\
$3.\mathrm{Fi}_{24}'$ & $25356672$\\
$\mathbb{B}$ & $9458750$\\
$\mathbb{B}$ & $309720864375$\\
$\mathbb{M}$ & $251098487132187500$\\
$2.\Omega_8^+(2)$ & $8$\\
$2.\mathsf{G}_2(4)$ & $12$\\
$2.\mathsf{F}_4(2)$ & $52$\\
$2.{}^2\mathsf{E}_6(2)$ & $2432$\\
$2.{}^2\mathsf{E}_6(2)$ & $537472$\\
$6.{}^2\mathsf{E}_6(2)$ & $494208$\\
\bottomrule
\end{tabular}\hfill
\begin{tabular}[t]{@{}lr@{}}
\toprule
\multicolumn{2}{@{}l@{}}{$p=7$}\\
\midrule
$J$ & $d$\\
\midrule
$\mathrm{Th}$ & $1$\\
$\mathrm{Co}_1$ & $1$\\
$2.\mathrm{Co}_1$ & $24$\\
$\mathbb{B}$ & $1$\\
$\mathbb{B}$ & $4371$\\
$\mathbb{B}$ & $63532485$\\
$2.\mathbb{B}$ & $96256$\\
$\mathbb{M}$ & $125510727015275$\\
$2.\mathsf{F}_4(2)$ & $52$\\
$2.{}^2\mathsf{E}_6(2)$ & $2432$\\
$6.{}^2\mathsf{E}_6(2)$ & $494208$\\
\midrule
\multicolumn{2}{@{}l@{}}{$p=11$}\\
\midrule
$J$ & $d$\\
\midrule
$\mathbb{M}$ & $1$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:enumeration}
Let $p$ be an odd prime, $k$ an algebraic closure of $\FF_p$ and $J$ a quasisimple group whose centre is cyclic of order prime to $p$, and let $S=J/\Zent(J)$. Suppose that $S$ is a sporadic group or isomorphic to the commutator subgroup of ${}^2\mathsf{F}_4(2)$, or that $|\Zent(J)|$ is even and $S$ is isomorphic to $\PSU_6(2)$, $\Sp_6(2)$, ${}^2\mathsf{B}_2(8)$, $\Omega_8^+(2)$, $\mathsf{G}_2(4)$, $\mathsf{F}_4(2)$ or ${}^2\mathsf{E}_6(2)$. Let $b_J$ be a block of $kJ$ that lies over a faithful linear character of $\Zent(J)$. Then the following hold.
\begin{enumerate}
\item The defect groups of $b_J$ are abelian and not cyclic if and only if one of the following conditions holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The pair $(J,b_J)$ is isomorphic to a pair in Table~\textup{\ref{tab:list}} for the prime $p$.
\item We have $p=5$, the group $J$ is isomorphic to the commutator subgroup of ${}^2\mathsf{F}_4(2)$, and $b_J$ is the principal block of $kJ$.
\end{enumerate}
\item If \textup{(a)} or \textup{(b)} holds, then the defect groups of $b_J$ are elementary abelian. Their order is $p^2$, except for the principal $3$-block of the O'Nan group, where it is $81$.
\end{enumerate}
\end{proposition}

\Needspace{6\baselineskip}\begin{proof}
Let $P_J$ be a defect group of $b_J$.

\proofstep{The proposition holds for $p\ge13$.}
Suppose that $P_J$ is abelian and not cyclic. Then $p^2$ divides $|P_J|$. Hence by the orders and the Schur multipliers in~\cite[pp.~239--242]{Atlas85} we have $p=13$ and $J$ is the Monster. By~\cite[Table~5.3z]{GLS98} the Sylow $13$-subgroups of $J$ are extraspecial of order $13^3$. By the normalisers in this table and the orders in~\cite[pp.~239--242]{Atlas85}, $13^2$ does not divide the order of the normaliser of any subgroup of prime order different from $13$. So $\Cent_J(P_J)$ is a $13$-group. The nonzero idempotent $\br_{P_J}(b_J)$ of its group algebra is therefore $1$. Hence the coefficient of the identity element in $b_J$ is $1$. Let $D$ be a Sylow $13$-subgroup of $J$ containing $P_J$. Then $\br_D(b_J)\ne0$, since it has the same coefficient of the identity element. This contradicts the maximality of $P_J$, since $P_J<D$.

\proofstep{The proposition holds for $p\le11$.}
Let $l$ be the number of isomorphism classes of simple $kJb_J$-modules. The ordinary character table of $J$ determines the blocks, their defects and the heights of the irreducible characters. For a generator $z$ of $\Zent(J)$ we take the blocks in which $\chi(z)/\chi(1)$ has order $|\Zent(J)|$ for $\chi$ in the block. Since $p\nmid|\Zent(J)|$, reduction preserves the order of this root of unity and hence faithfulness on $\Zent(J)$. The matrix of character values on the $p$-regular classes is the product of the decomposition matrix and the matrix of irreducible Brauer characters. The decomposition matrix has full column rank and the Brauer character table is invertible. Hence the rows for $b_J$ span a space of dimension $l$. The ordinary character tables of the groups $J$ are contained in the GAP character table library~\cite{CTblLib}. We used GAP~\cite{GAP} to compute the defects, heights and ranks for the groups $J$ in the proposition and the odd primes $p\le11$ with $p\nmid|\Zent(J)|$ and $p^2\mid|J|$. The computation takes a few seconds and less than $1$~GB of memory. The result is that $p^2$ divides $|P_J|$ and all characters in $b_J$ have height zero if and only if (a) or (b) holds. In this case $l>p-1$, and $|P_J|=p^2$ except for the principal $3$-block of the O'Nan group, where $|P_J|=81$.

If $P_J$ is abelian and not cyclic, then $p^2$ divides $|P_J|$, and all characters in $b_J$ have height zero by \cite[Theorem~1.1]{KM13}. So (a) or (b) holds. Suppose conversely that (a) or (b) holds. If $P_J$ were cyclic, then $l$ would divide $p-1$ by \cite[Theorems~11.1.1 and~11.1.3]{Linck18}. So $P_J$ is not cyclic. If $|P_J|=p^2$, then $P_J$ is elementary abelian. Otherwise $P_J$ is a Sylow $3$-subgroup of the O'Nan group. By~\cite[Table~5.3s]{GLS98} the Sylow $3$-subgroups of this group are elementary abelian.
\end{proof}

\subsection{Blocks with defect groups of order \texorpdfstring{$9$}{9}}

In this subsection we apply Theorem~\ref{r2:uniform} to perverse equivalences for blocks of the groups in Theorem~\ref{list:nine}.

Okuyama~\cite[Example~4.3]{Oku97} constructed a perverse equivalence for the principal $3$-block of $\Alt_8$. The perversity function has the value $1$ at one simple module and the value $0$ at the others. The images of the simple modules under the stable equivalence that we use are listed in~\cite[Lemma~3.8]{KMN13}. We prove what we need about these images and construct a perverse equivalence. The equivalence constructed in~\cite[Section~5.5.3.2]{CR13} is perverse with respect to a function with the values $0$ and $4$ at the simple modules of dimensions $1$ and $7$, respectively. The permutation which interchanges these two modules and fixes all the others preserves the Cartan matrix of the block. Therefore condition~(b) of Theorem~\ref{r2:uniform} does not hold for this function.

\begin{proposition}\label{list:alt8}
Assume the notation~\eqref{eq:notation} with $p=3$, $G=\Alt_8$ and the principal block $b$ of $kG$. Then $A$ has exactly five simple modules up to isomorphism, and they can be numbered $S_1,\dots,S_5$ such that $(\dim S_1,\ldots,\dim S_5)=(1,7,28,35,13)$. For this order and a suitable order of the simple $B$-modules there is an equivalence $\Db(A)\to\Db(B)$ which is perverse in the sense of Definition~\textup{\ref{r2:perverse}} with respect to a function $\pi\colon\{1,\dots,5\}\to\{0,1\}$ with $\pi(i)=0$ for $i\le4$.
\end{proposition}
\begin{proof}
Since $b$ is principal, $P$ is a Sylow $3$-subgroup of $G$. We have $P\iso C_3\times C_3$ and $B=kH$, and the five simple $B$-modules have dimensions $1,1,1,1,2$ by~\cite[Section~3]{KMN13}.

The number of isomorphism classes of simple $A$-modules and their dimensions follow from~\cite{CTblLib}. For $d=7,28,35$ there is exactly one irreducible character $\chi_d$ of $G$ of degree $d$, and its reduction modulo $3$ is the Brauer character of the simple $A$-module of dimension $d$.

The $k[G\times G]$-module $kGb$ is indecomposable with vertex $\DD P$. Let $M$ be its Green correspondent in $G\times H$ with respect to $\DD P$. By a result of Koshitani and Kunugi~\cite[Lemma~3.8]{KK02} it induces a stable equivalence of Morita type between $A$ and $B$. Since the simple modules of a block of positive defect are not projective, the objects $M\dual\otimes_AS_i$ of $\smod(B)$ are nonzero, indecomposable and pairwise nonisomorphic. As $M$ is indecomposable with vertex $\DD P$, these modules have no nonzero projective direct summand by Lemma~\ref{lem:singular}(ii). Hence they are indecomposable as modules.

\proofstep{For $i\le4$ the $B$-module $T_i=M\dual\otimes_AS_i$ is simple. The dimensions of $T_1$, $T_2$, $T_3$ and $T_4$ are $1$, $1$, $1$ and $2$.}
Let $D$ be the stabiliser in $G$ of the partition of $\{1,\dots,8\}$ into $\{1,2,3,4\}$ and $\{5,6,7,8\}$, and let $\tau=(1,5)(2,6)(3,7)(4,8)$. Every element of $D$ can be written uniquely as $xy\tau^m$, where $x$ is a permutation of $\{1,2,3,4\}$, $y$ is a permutation of $\{5,6,7,8\}$ and $m\in\{0,1\}$. As $\tau$ is even, $x$ and $y$ have the same sign. Let $\alpha(xy\tau^m)=(-1)^m$, and let $\beta(xy\tau^m)$ be the sign of $x$. Both maps are homomorphisms from $D$ to $\{1,-1\}$, since conjugation by $\tau$ interchanges the symmetric groups on the two sets. We regard $\alpha$ and $\beta$ as linear characters of $D$. A calculation with the cycle types of the elements of $D$ and the character table of $G$ in~\cite{CTblLib} shows that the scalar products of $\alpha$ with the restrictions of $\chi_7$, $\chi_{28}$ and $\chi_{35}$ to $D$ are $1$, $1$ and $0$. Those of $\beta$ are $0$, $0$ and $1$. As $|G:D|=35$, Frobenius reciprocity gives $\Ind_D^G\alpha=\chi_7+\chi_{28}$ and $\Ind_D^G\beta=\chi_{35}$.

Let $\lambda$ be $\alpha$ or $\beta$, and let $k_\lambda$ be the $kD$-module $k$ on which every $g\in D$ acts as multiplication by $\lambda(g)$. The kernel of $\lambda$ has index $2$ in $D$. So $k_\lambda$ is a direct summand of the permutation module on the cosets of this kernel, and $\Ind_D^Gk_\lambda$ is a $p$-permutation module. Since $k_\lambda\iso k_\lambda\dual$, we have $(\Ind_D^Gk_\lambda)\dual\iso\Ind_D^G(k_\lambda\dual)\iso\Ind_D^Gk_\lambda$. Its Brauer character is the restriction of $\Ind_D^G\lambda$ to the $3$-regular classes. Hence $\Ind_D^Gk_\beta$ is simple and isomorphic to $S_4$, and the composition factors of $\Ind_D^Gk_\alpha$ are $S_2$ and $S_3$, each with multiplicity $1$. The modules $S_2$ and $S_3$ are isomorphic to their duals, since $\chi_7$ and $\chi_{28}$ are real valued. So a simple submodule of $\Ind_D^Gk_\alpha$ is also isomorphic to a quotient of this module, and it is a direct summand, since it has multiplicity $1$. Thus $S_1,\dots,S_4$ are $p$-permutation modules.

Let $i\le4$. As $P$ permutes a basis of $S_i$ and $3\nmid\dim S_i$, we have $S_i(P)\ne0$. Hence $S_i$ has vertex $P$. Now $T_i$ is a direct summand of the restriction of $S_i$ to $H$, since $M$ is a direct summand of $kG$. For the same reason $M\otimes_BT_i$ is a direct summand of $\Ind_H^GT_i$, and it has $S_i$ as a direct summand by the stable equivalence. Thus $T_i$ has vertex $P$, since otherwise a proper subgroup of $P$ would be a vertex of $S_i$. By Green correspondence a complement of $T_i$ in the restriction has no direct summand with vertex $P$, and hence its Brauer construction at $P$ is $0$. Thus $T_i(P)\iso S_i(P)$. The indecomposable $p$-permutation module $T_i$ is a direct summand of the semisimple module $k[H/P]$ and hence simple. So $P$ acts trivially on $T_i$, and $\dim T_i\le2$. Now $\dim T_i=\dim S_i(P)\equiv\dim S_i\pmod{3}$, as required.

\proofstep{There is a perverse equivalence as in the proposition.}
Let $U=M\dual\otimes_AS_5$, and let $T_5$ be the simple $B$-module that is not isomorphic to any of $T_1,\dots,T_4$. It has dimension $1$ by Step~1. If $U$ is simple, then $M\dual\otimes_A-$ is a Morita equivalence by Lemma~\ref{lem:singular}(iii), and the proposition holds with $\pi=0$. Suppose that $U$ is not simple.

Every map from a projective module to $U$ vanishes on the socle of the projective module. Otherwise its restriction to some indecomposable direct summand would be injective, since this summand has a simple socle, and it would split, since projective modules are injective. This is impossible, since $U$ has no nonzero projective direct summand. Dually, the image of every map from $U$ to a projective module is contained in the radical of the projective module. So maps between $U$ and a simple module in either direction that factor through projective modules are zero. Let $i\le4$. As $\sHom_B(T_i,U)\iso\sHom_A(S_i,S_5)=0$ and $\sHom_B(U,T_i)\iso\sHom_A(S_5,S_i)=0$, there are no nonzero maps between $U$ and $T_i$. Thus $U/\rad(U)\iso T_5^{\oplus t}$ and $\soc(U)\iso T_5^{\oplus s}$ with $s,t\ge1$.

Let $V$ be the projective cover of $T_5$. It is also the injective hull of $T_5$, since $B$ is symmetric. For a $B$-module $W$ let $[W:T_5]$ be the multiplicity of $T_5$ as a composition factor of $W$. By~\cite[Lemma~3.4(iii)]{KMN13} we have $[V:T_5]=3$, since $\dim T_5=1$. As $U$ is indecomposable and not simple, $\soc(U)\subseteq\rad(U)$, and therefore $[U:T_5]\ge s+t$. The projective cover $V^{\oplus t}\to U$ vanishes on $\soc(V^{\oplus t})\iso T_5^{\oplus t}$. Hence $[U:T_5]\le2t$. Since the image of the injective hull $U\to V^{\oplus s}$ is contained in $\rad(V^{\oplus s})$, we have $[U:T_5]\le2s$. Hence $s=t$ and $[U:T_5]=2t$.

Let $F$ be the largest submodule of $V$ that contains $\soc(V)$ and for which $T_5$ is not a composition factor of $F/\soc(V)$. Let $N$ be the kernel of $V^{\oplus t}\to U$. Then $[N:T_5]=t$ and $\soc(V^{\oplus t})\subseteq N$, and hence $T_5$ is not a composition factor of $N/\soc(V^{\oplus t})$. Thus each of the $t$ projections $V^{\oplus t}\to V$ maps $N$ into $F$, and $N\subseteq F^{\oplus t}$. The image of $F^{\oplus t}$ in $U$ is a quotient of $(F/\soc(V))^{\oplus t}$. Therefore $T_5$ is not a composition factor of this image. As $\soc(U)\iso T_5^{\oplus s}$, the image is $0$. Hence $N=F^{\oplus t}$ and $U\iso(V/F)^{\oplus t}$. As $U$ is indecomposable, we get $t=1$.

As $\soc(V)\iso T_5$, the module $F$ has no simple submodule isomorphic to one of $T_1,\dots,T_4$. Nor does $V/F$ have such a submodule, since its inverse image in $V$ would contradict the maximality of $F$. Since $V$ is injective, we get $\Hom_B(T_i,F)=0=\Ext^1_B(T_i,F)$ for $i\le4$. As every map $F/\soc(V)\to F$ vanishes, restriction to the socle embeds $\End_B(F)$ into $\End_B(T_5)=k$. Hence the objects $T_1,\dots,T_4,F[1]$ satisfy~\eqref{eq:orth}. By Lemma~\ref{lem:singular}(i) we have $F[1]\iso V/F\iso U$ in $\Dsg(B)$, and $M\dual\otimes_A-$ induces an equivalence $\Dsg(A)\to\Dsg(B)$. The algebras $A$ and $B$ are block algebras with defect group $P\ne1$. Hence they are symmetric, indecomposable as algebras and not semisimple. Thus by Lemma~\ref{lem:liftstable} with $T=M$ there is a two-sided tilting complex $X_0$ for $A$ and $B$ with $X_0\dual\otimes_AS_i\iso T_i$ for $i\le4$ and $X_0\dual\otimes_AS_5\iso F[1]$ in $\Db(B)$. The functor $X_0\dual\otimes_A-$ is a $k$-linear equivalence $\Db(A)\to\Db(B)$ of triangulated categories. The only nonzero cohomology module of $F[1]$ is $F$ in degree $-1$. As $[F:T_5]=1$ and the other composition factors of $F$ are isomorphic to some of the modules $T_1,\dots,T_4$, the equivalence is perverse with respect to the function $\pi$ with $\pi(5)=1$ and $\pi(i)=0$ for $i\le4$.
\end{proof}

\begin{theorem}\label{list:nine}
Assume the notation~\eqref{eq:notation} with $p=3$ and $P\iso C_3\times C_3$. Let $G_0$ be one of the groups $\Alt_8$, $\Sym_6$, $\PSL_3(4)$, $M_{11}$ and $M_{23}$ and $b_0$ the principal block of $kG_0$, or let $G_0=\mathrm{HS}$ and let $b_0$ be a block of $kG_0$ with defect groups of order $9$. Let $A_0=kG_0b_0$. Suppose that there is an $(A,A_0)$-bimodule $M$ which is a $p$-permutation $k[G\times G_0]$-module and satisfies $M\otimes_{A_0}M\dual\iso A$ and $M\dual\otimes_AM\iso A_0$. For $G_0$ equal to $\Sym_6$, $M_{11}$ or $M_{23}$, suppose moreover that $\via{\gamma}{S}\iso S$ for all $\gamma\in\cA(G,b,P)$ with $\gamma(e)=e$ and all simple $A$-modules $S$. Then~\eqref{eq:strong} holds for $b$.
\end{theorem}
\begin{proof}
Let $P_0$ be a defect group of $b_0$, and let $H_0=\Norm_{G_0}(P_0)$, $c_0=\br_{P_0}(b_0)$ and $B_0=kH_0c_0$. By~\cite{CTblLib} the algebra $k\mathrm{HS}$ has exactly one nonprincipal block with defect groups of order $9$, we have $|P_0|=9$, and $G_0$ has no element of order $9$. Hence $P_0\iso C_3\times C_3$. There is an equivalence $\Psi\colon\Db(A_0)\to\Db(B_0)$ which is perverse with respect to a function $\pi$ in the sense of Definition~\ref{r2:perverse}. We use Proposition~\ref{list:alt8} for $\Alt_8$. For $\Sym_6$ and $M_{11}$ see~\cite[Sections~5.5.1 and~5.6.1]{CR13}, respectively, and for $\PSL_3(4)$ see~\cite[Sections~3.1.1, 5.2 and~5.4.1]{CR13}. For $M_{23}$ we use the equivalence of Okuyama~\cite[Example~4.7]{Oku97}, which is perverse by~\cite[Section~5.6.2.2]{CR13}. For the principal and the nonprincipal block of $\mathrm{HS}$ see~\cite[Sections~5.6.4.2 and~5.6.4.3]{CR13}, respectively. The equivalence for the nonprincipal block is given there over $\FF_3$. By~\cite[Section~5.6.4.3]{CR13} this block has seven simple modules over $\FF_3$, and by~\cite{CTblLib} it has seven simple modules over $k$. Hence all its simple modules over $\FF_3$ are absolutely simple. The same holds for its Brauer correspondent by~\cite[Sections~5.6 and~5.6.4.3]{CR13}. Thus we can extend the scalars to $k$. The equivalence $\Psi$ is $k$-linear, since it is given by a complex of bimodules. The derived equivalence for the nonprincipal block of $\mathrm{HS}$ was announced by Holm~\cite[p.~60]{Holm98} and proved by Koshitani, Kunugi and Waki~\cite[Theorem~0.2(ii)]{KKW02}.

\proofstep{The algebras $B$ and $B_0$ are Morita equivalent.}
By Corollary~\ref{r2:main}(i) for $G_0$ and $b_0$ there is a splendid Rickard complex $X_0$ of $(A_0,B_0)$-bimodules. The bimodule $M$ induces a Morita equivalence. So it is projective on both sides, and $X=M\otimes_{A_0}X_0$ is a splendid Rickard complex of $(A,B_0)$-bimodules by Lemma~\ref{lem:bimodules}(iii). Since $P_0$ is normal in $H_0$, by Lemma~\ref{lem:top} applied to $X$ there is a $(B,B_0)$-bimodule $W$ with $W\otimes_{B_0}W\dual\iso B$ and $W\dual\otimes_BW\iso B_0$. Hence $B$ and $B_0$ are Morita equivalent.

\proofstep{Condition~\eqref{eq:strong} holds for $b$.}
By Step~1 we can apply Theorem~\ref{r2:uniform} with $s=1$ and the algebras $A_0$ and $B_0$. For $\Sym_6$, $M_{11}$ and $M_{23}$ condition~(a) of this theorem holds by hypothesis. In the remaining cases we verify condition~(b). We regard $\pi$ as a function on the set of isomorphism classes of simple $A_0$-modules and the permutations in condition~(b) as permutations of this set. Let $C_0$ be the Cartan matrix of $A_0$. For a simple $A_0$-module $S$ let $m(S)$ be the sum of the squares of the entries in the row of $C_0$ for $S$. Every permutation preserving $C_0$ also preserves the numbers $m(S)$. We compute $C_0$ from the decomposition matrices in~\cite{CTblLib}.

\proofcase{Let $G_0=\Alt_8$.}
The numbers $m(S)$ are $26,26,18,15,29$ in order of increasing dimension of $S$. The number $18$ occurs only for the module of dimension $13$. Hence every permutation preserving $C_0$ fixes this module. By Proposition~\ref{list:alt8} the function $\pi$ is $0$ on the other simple modules. So it is constant on the orbits of these permutations, and condition~(b) holds.

\proofcase{Let $G_0=\PSL_3(4)$.}
The numbers $m(S)$ are $44,11,11,11,53$ in order of increasing dimension of $S$. The number $11$ occurs only for the three modules of dimension $15$. By~\cite[Section~5.4.1.2]{CR13} the function $\pi$ is $3$ on these three modules. Hence it is constant on the orbits of the permutations that preserve $C_0$, and condition~(b) holds.

\proofcase{Let $G_0=\mathrm{HS}$.}
For the principal block the numbers $m(S)$ are $30,28,16,11,22,23,37$ in order of increasing dimension of $S$. As they are distinct, every permutation preserving $C_0$ fixes all simple modules. For the nonprincipal block the numbers $m(S)$ in this order are $10,10,43,8,8,17,17$. The number $10$ occurs only for the two modules of dimension $49$. By~\cite[Section~5.6.4.3]{CR13} the function $\pi$ is $1$ on these two modules and $0$ on the others. Thus condition~(b) holds for both blocks.
\end{proof}

\begin{proposition}\label{list:ninelist}
Let $k$ be an algebraic closure of $\FF_3$, and let $(J,b_J)$ be a pair for the prime $3$ in Table~\textup{\ref{tab:list}} that is marked by a dagger. Then~\eqref{eq:strong} holds for $b_J$.
\end{proposition}
\begin{proof}
If $J/\Zent(J)\iso M_{22}$, then the assertion follows from Theorem~\ref{g5:l34}. In the remaining cases let $P$ be a defect group of $b_J$, let $A=kJb_J$ and let $B$ be the block algebra of the Brauer correspondent of $b_J$. By Proposition~\ref{prop:enumeration} we have $P\iso C_3\times C_3$. For the equivalences used in this proof that are stated over a complete discrete valuation ring, we take a splitting $3$-modular system with residue field $k$ and reduce the bimodules modulo the maximal ideal. The two isomorphisms of bimodules in the hypothesis of Theorem~\ref{list:nine} follow by reduction.

For $J=\mathrm{He}$ the block $b_J$ is not principal since $27$ divides $|J|$. Thus $A$ and $B$ are Morita equivalent by~\cite[p.~639]{KKW04}. Hence Theorem~\ref{r2:uniform} applies with $s=0$.

\proofstep{In the remaining cases there are $G_0$, $b_0$ and $M$ as in Theorem~\textup{\ref{list:nine}} for $J$ and $b_J$.}
If $J$ is $M_{11}$, $M_{23}$ or $\mathrm{HS}$, then we take $G_0=J$, $b_0=b_J$ and $M=kJb_J$. In all three cases $P$ has order $9$, and for $M_{11}$ and $M_{23}$ the block $b_J$ is the principal block, since $d=1$ in Table~\ref{tab:list}. In the six other cases let $b_0$ be the principal block of $kG_0$, where $G_0=\Alt_8$ for $J=2.\mathrm{HS}$ and $J=J_4$, $G_0=\Sym_6$ for $J=\mathrm{Co}_1$, $G_0=\mathrm{HS}$ for $J=\mathrm{HN}$ and $G_0=\PSL_3(4)$ for $J=\mathrm{Suz}$ and $J=\mathrm{O'N}$. For $\mathrm{HN}$, $\mathrm{Suz}$ and $\mathrm{O'N}$ the block $b_J$ is not principal since $27$ divides $|J|$.

For a suitable isomorphism from $P$ to a defect group of $b_0$ the block algebras $kJb_J$ and $kG_0b_0$ have isomorphic source algebras as interior $P$-algebras. This holds by~\cite[Theorem~1.5]{KMN13} for $2.\mathrm{HS}$, by~\cite[Theorem~1.2]{KMN14} for $J_4$, by~\cite[Theorem~1.5]{KMN15} for $\mathrm{Co}_1$ and by~\cite[Theorem~1.4]{KM10} for $\mathrm{HN}$. For $\mathrm{Suz}$ and $\mathrm{O'N}$ the source algebras are isomorphic as interior $P$-algebras by~\cite[pp.~639 and~664]{KKW04} and~\cite[pp.~178 and~203]{KKW02}, respectively. These results concern the principal block of $\PSL_3(q)$ for every prime power $q$ such that $q-1$ is divisible by $3$ and not by $9$, and we use them for $q=4$. Thus in all six cases there is a bimodule $M$ with the required properties by~\cite[Theorem~9.7.4]{Linck18}.

\proofstep{If $J$ is $M_{11}$, $M_{23}$ or $\mathrm{Co}_1$, then the group $\cA(J,b_J,P)$ of Section~\textup{\ref{sec:results}} fixes the simple $kJb_J$-modules up to isomorphism.}
All automorphisms of $J$ are inner by~\cite[pp.~239, 240 and~242]{Atlas85}. It is therefore enough to consider $\Frob$. For each of these three blocks the ordinary character table and the power map in~\cite{CTblLib} give $\chi(x^3)=\chi(x)$ for all $\chi\in\Irr(b_J)$ and all $3$-regular elements $x\in J$. Every irreducible Brauer character of $b_J$ is a linear combination of these restrictions, since the decomposition matrix has full column rank. Hence $\varphi(x^3)=\varphi(x)$ for every such Brauer character $\varphi$. Twisting by $\Frob$ raises each eigenvalue of $x$ to its third power. Hence it fixes each of these Brauer characters and therefore the isomorphism class of each simple module.

By Steps~1 and~2 and Theorem~\ref{list:nine} condition~\eqref{eq:strong} holds for $b_J$ in the remaining cases.
\end{proof}

\subsection{Blocks of groups of Lie type}

\begin{proposition}\label{g3:list}
Let $p$ be an odd prime, $k$ an algebraic closure of $\FF_p$ and $J$ a quasisimple group whose centre is cyclic of order prime to $p$, and suppose that $J/\Zent(J)$ is a simple group of Lie type in the sense of \cite[Definition~2.2.8]{GLS98}. Let $b_J$ be a block of $kJ$ with abelian defect groups that lies over a faithful linear character of $\Zent(J)$. Suppose that~\eqref{eq:strong} does not hold for $b_J$. Then one of the following holds.
\begin{enumerate}
\item There are a prime $\ell\ne p$, a simple simply connected algebraic group $\mathbf{X}$ over an algebraic closure of $\FF_\ell$, a Steinberg endomorphism $F$ of $\mathbf{X}$ and a surjective homomorphism $\mu$ from $X=\mathbf{X}^F$ onto $J$ with the following properties. The group $X$ is quasisimple, and the kernel of $\mu$ is contained in $\Zent(X)$. There is exactly one block $\hat{b}_J$ of $kX$ whose image under the map $kX\to kJ$ induced by $\mu$ is $b_J$. Moreover, $p$ is bad for $\mathbf{X}$, or the defect groups of $\hat{b}_J$ are not abelian.
\item The pair $(J,b_J)$ is isomorphic to a pair in Table~\textup{\ref{tab:list}} for the prime $p$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $S=J/\Zent(J)$. By Corollary~\ref{cor:cyclic} the defect groups of $b_J$ are not cyclic. In particular $p^2$ divides $|J|$. By Theorem~\ref{g5:all}(ii) the group $S$ is not isomorphic to an alternating group. We call $(\ell,\mathbf{X},F)$ a \emph{triple for $S$} if it has the following properties. The number $\ell$ is a prime, $\mathbf{X}$ is a simple simply connected algebraic group over an algebraic closure of $\FF_\ell$, and $F$ is a Steinberg endomorphism of $\mathbf{X}$. The group $X=\mathbf{X}^F$ is quasisimple, and $X/\Zent(X)\iso S$.

\proofstep{There is a triple for $S$.}
Suppose first that $S$ is isomorphic to the commutator subgroup of ${}^2\mathsf{F}_4(2)$. The Schur multiplier of $S$ is trivial by \cite[Section~6.1]{GLS98}. So $J\iso S$. As $J$ does not occur in Table~\ref{tab:list}, we have $p=5$ by Proposition~\ref{prop:enumeration}. Then~\eqref{eq:strong} holds for $b_J$ by Theorem~\ref{g5:all}(v), a contradiction. So $S$ is not isomorphic to this group, and it is the adjoint version of a group of Lie type by \cite[Definition~2.2.8 and Theorem~2.2.10]{GLS98}. By \cite[Theorem~2.2.6(c), (e) and~(f)]{GLS98} and \cite[Theorem~21.5]{MT11} there are $\ell$, $\mathbf{X}$ and $F$ that have all properties of a triple for $S$ except possibly that $X$ is quasisimple. As $S$ is simple and not abelian, $X$ is quasisimple by \cite[Theorem~2.2.7]{GLS98}.

\proofstep{If there are a triple $(\ell,\mathbf{X},F)$ for $S$ and a surjective homomorphism $\mu\colon\mathbf{X}^F\to J$, then \textup{(i)} holds.}
Let $X=\mathbf{X}^F$, and let $Z_0$ be the kernel of $\mu$. It is contained in $\Zent(X)$, because $X$ is quasisimple. If $\ell=p$, then~\eqref{eq:strong} holds for $b_J$ by Theorem~\ref{g5:all}(iii), a contradiction. So $\ell\ne p$. The map $\mu$ induces an isomorphism from $X/Z_0$ onto $J$, and Proposition~\ref{g3:central} with $r=\ell$ and $\mathbf{G}=\mathbf{X}$ applies to the block of $k[X/Z_0]$ that corresponds to $b_J$. By its part (i) there is exactly one block $\hat{b}_J$ of $kX$ whose image in $kJ$ is $b_J$. If $p$ is good for $\mathbf{X}$ and $\hat{b}_J$ has abelian defect groups, then~\eqref{eq:strong} holds for $b_J$ by Proposition~\ref{g3:central}(iii), a contradiction. So (i) holds.

\proofstep{If there is no surjective homomorphism $\mathbf{X}^F\to J$ for any triple $(\ell,\mathbf{X},F)$ for $S$, then \textup{(ii)} holds.}
By Lemma~\ref{g3:cover} the prime $\ell$ divides $|\Zent(J)|$ for every triple $(\ell,\mathbf{X},F)$ for $S$. We choose one such triple and write $X=\mathbf{X}^F$. We regard $S$ as the group of Lie type in characteristic $\ell$ that is given by $\mathbf{X}$ and $F$. As $\Zent(J)$ is isomorphic to a quotient of the Schur multiplier of $S$, the prime $\ell$ divides the order of this multiplier. By \cite[Corollary~24.13 and Table~24.2]{MT11} it does not divide $|\Zent(X)|$. Hence the exceptional part of the Schur multiplier of $S$ is not trivial by \cite[Section~6.1]{GLS98}, and $S$ is one of the groups for the characteristic $\ell$ in \cite[Table~6.1.3]{GLS98}. In particular $\ell\in\{2,3\}$.

The groups $\mathsf{A}_1(4)$, $\mathsf{A}_3(2)$ and $\mathsf{A}_1(9)$ and the commutator subgroup of $\mathsf{B}_2(2)$ in this table are isomorphic to alternating groups by \cite[Theorem~2.2.10]{GLS98}. So $S$ is none of them. The groups $\PSL_3(2)$ and $\PSU_4(2)$ in this table have Schur multipliers of order $2$, and they are isomorphic to $\PSL_2(7)$ and $\operatorname{PSp}_4(3)$ by~\cite[Theorem~2.2.10]{GLS98}. If $S$ were one of them, then there would be a triple for $S$ with $\ell=7$ or $\ell=3$. But neither of these primes divides $|\Zent(J)|$, a contradiction.

Suppose that $\ell=3$. Then $S$ is isomorphic to $\PSU_4(3)$, $\Omega_7(3)$ or $\mathsf{G}_2(3)$, and $p\ge5$, because $3$ divides $|\Zent(J)|$ and $p$ does not. By the orders in \cite[Table~24.1]{MT11} no square of a prime $p\ge5$ divides $|S|$. So $p^2$ does not divide $|J|$, a contradiction.

Hence $\ell=2$. Then $|\Zent(J)|$ is even, and $S$ is isomorphic to $\PSL_3(4)$, $\PSU_6(2)$, $\Sp_6(2)$, ${}^2\mathsf{B}_2(8)$, $\Omega_8^+(2)$, $\mathsf{G}_2(4)$, $\mathsf{F}_4(2)$ or ${}^2\mathsf{E}_6(2)$. If $S\iso\PSL_3(4)$, then $p=3$, because $|S|=2^6\cdot3^2\cdot5\cdot7$. Then~\eqref{eq:strong} holds for $b_J$ by Theorem~\ref{g5:all}(iv), a contradiction. For the other seven groups (ii) holds by Proposition~\ref{prop:enumeration}.
\end{proof}

\subsection{The Hall--Janko group and its double cover}

\begin{proposition}\label{list:jtwo}
Let $k$ be an algebraic closure of $\FF_5$, let $G=J_2$ or $2.J_2$, and let $b$ be a block of $kG$ of full defect. Suppose that $b$ is principal if $G=J_2$ and nonprincipal if $G=2.J_2$. Then~\eqref{eq:strong} holds for $b$.
\end{proposition}
\begin{proof}
Let $P$ be a defect group of $b$. We use the notation~\eqref{eq:notation} with $p=5$. Since $b$ has full defect, $P$ is a Sylow $5$-subgroup of $G$. By~\cite[Section~2]{Holloway03} we have $P\iso C_5\times C_5$, and for $G=2.J_2$ the block $b$ is the unique nonprincipal block of full defect. Write $S_1,\dots,S_6$ and $T_1,\dots,T_6$ for the simple right modules of $A$ and $B$, respectively, in the order of~\cite[Section~2]{Holloway03}. Let $X_1,\dots,X_6$ be the complexes of right $B$-modules in~\cite[Appendix~C]{Holloway03}. To apply Corollary~\ref{r2:main}(ii) we need an equivalence of derived categories taking each $S_i$ to $X_i$ and a construction of the $T_i$ from the $X_i$ compatible with twists.

\proofstep{There is a $k$-linear equivalence $\Psi\colon\Db(A^{\op})\to\Db(B^{\op})$ of triangulated categories with $\Psi(S_i)\iso X_i$ for $i=1,\dots,6$.}
This is due to Holloway~\cite[Theorem~4.4 and Section~4.2]{Holloway03}. The proof uses a stable equivalence which was constructed by Rouquier~\cite[Theorem~6.3]{Rouquier01} for principal blocks. We give the construction for both groups. By~\cite[Section~2]{Holloway03} the subgroups $Q'\le P$ of order $5$ with $\Cent_G(Q')\ne\Cent_H(Q')$ form one conjugacy class of $H$. Let $Q$ be one of them. Then $\Cent_G(Q)=Q\times L$ with $L\iso\Alt_5$ for $J_2$ and $L\iso\SL_2(5)$ for $2.J_2$. Let $R=P\cap L$. As $Q\le P\le\Cent_G(Q)$, we have $P=Q\times R$, and $R$ is a Sylow $5$-subgroup of $L$. Hence $\Cent_H(Q)=Q\times\Norm_L(R)$. The order of $\Zent(G)$ is prime to $5$, and $\Zent(G)\le\Zent(\Cent_G(Q))=Q\times\Zent(L)$. So $\Zent(G)\le\Zent(L)$, and both groups have the same order. As $\Cent_L(R)=R\times\Zent(L)$, we have $C=P\times\Zent(G)$. Since $kP$ is local, the blocks of $kC$ are the blocks of $k\Zent(G)$. They are fixed by $H$, since they are central in $kG$. Hence $I=H$ and $e=c$ by Lemma~\ref{lem:pairs}(i). Therefore $\br_{Q'}(b)=e_{Q'}$ and $\br_{Q'}(c)=f_{Q'}$ for all $Q'\le P$ by Lemma~\ref{g5:ti}(i).

As $kQ$ is local, $e_Q$ is a block of $kL$ and $f_Q$ is a block of $k\Norm_L(R)$. Moreover $f_Q=\br_P(e_Q)=\br_R(e_Q)$, since $Q$ centralises $L$. So $e_Q$ has the defect group $R$, and $f_Q$ is its Brauer correspondent.

The results of Rouquier in~\cite[Section~10.4]{Rouquier98} are stated over a complete discrete valuation ring with residue field $k$, and we reduce the bimodules modulo the maximal ideal. By~\cite[Section~10.4.1]{Rouquier98} the $(kLe_Q,k\Norm_L(R)f_Q)$-bimodule $e_QkLf_Q$ is the direct sum of an indecomposable bimodule with vertex $\DD R$ and a projective bimodule $N'$. We have $N'=0$, as in~\cite[Section~10.5]{Rouquier98}. Indeed let $S$ be a simple right $kLe_Q$-module. By~\cite[p.~219]{Rouquier98} the Steinberg module is the only simple $kL$-module of dimension at least $5$, and its block has defect zero. Thus $\dim_k S<5$. The projective summand $S\otimes_{kL}N'$ of the restriction of $S$ to $\Norm_L(R)$ has dimension divisible by $5$ and is therefore zero. This holds for every simple right $kLe_Q$-module $S$. Hence $N'=0$ by Nakayama's lemma. Thus $e_QkLf_Q$ is indecomposable.

Since $\Osub_5(L)=1$, the term in degree $-1$ in~\cite[Theorem~10.3]{Rouquier98} is a summand of the tensor product over $k$ of a projective left module and a projective right module and hence projective as a bimodule. By this theorem there are a projective $(kLe_Q,k\Norm_L(R)f_Q)$-bimodule $N_0$ and a homomorphism $\varphi_0\colon N_0\to e_QkLf_Q$ such that $N_0\xrightarrow{\varphi_0}e_QkLf_Q$, in degrees $-1$ and $0$, is a Rickard complex. For $N_0$ we take the bimodule that Holloway~\cite[Section~3]{Holloway03} obtained from Rouquier's theorem. It is denoted there by $P_1\otimes R_1$ for $J_2$ and by $P_2\otimes R_2$ for $2.J_2$. Let $N_1=kQ\otimes_kN_0$. As $e_Qk\Cent_G(Q)f_Q=kQ\otimes_ke_QkLf_Q$, the map $\varphi=1\otimes\varphi_0\colon N_1\to e_Qk\Cent_G(Q)f_Q$ gives a Rickard complex of $(A_Q,B_Q)$-bimodules.

As $I=H$, the groups $L_Q=\Cent_G(Q)\times\Cent_H(Q)$ and $J_Q=L_Q\,\DD\Norm_H(Q)$ of Section~\ref{sec:category} are the centraliser and the normaliser of $\DD Q$ in $G\times H$. We extend the action of $L_Q$ on $N_1$ to $J_Q$. By~\cite[Section~3]{Holloway03} we have $|J_Q:L_Q|=2$, and for $J_2$ the group $J_Q$ is the direct product of $L\times1$ and a second subgroup. Hence for $J_2$ there is $(u,h)\in J_Q\setminus L_Q$ such that $u$ centralises $L$. Then $u$ normalises $Q$ and does not centralise it.

For $2.J_2$ let $\bar{G}=G/\Zent(G)\iso J_2$, and let $\bar{Q}$ and $\bar{L}$ be the images of $Q$ and $L$ in $\bar{G}$. As $5\nmid|\Zent(G)|$, the image $\bar{Q}\times\bar{L}$ of $\Cent_G(Q)=Q\times L$ is $\Cent_{\bar{G}}(\bar{Q})$, and $\bar{L}\iso\Alt_5$. Let $\bar{P}$ be the image of $P$ in $\bar{G}$. By~\cite[Section~2]{Holloway03} the group $\Norm_{\bar{G}}(\bar{P})$ is solvable. Hence it does not contain $\bar{L}$. Thus the centralisers of $\bar{Q}$ in $\bar{G}$ and in $\Norm_{\bar{G}}(\bar{P})$ are different. By the case $G=J_2$ there is $\bar{u}\in\bar{G}$ which centralises $\bar{L}$ and normalises $\bar{Q}$ but does not centralise it. Let $u\in G$ be an inverse image of $\bar{u}$. Then $u$ normalises the unique Sylow $5$-subgroup $Q$ of $Q\Zent(G)$, and $x\mapsto uxu^{-1}x^{-1}$ is a homomorphism from $L$ to $\Zent(G)$. It is trivial, since $L$ is perfect. So in both cases $u$ centralises $L$ and normalises $Q$ and $P=Q\times R$. Hence $u\in H$ and $(u,u)\in J_Q\setminus L_Q$. As $|J_Q:L_Q|=2$, we have $(u^2,u^2)\in L_Q$, and so $u^2\in\Cent_G(Q)\cap\Cent_G(L)=Q\times\Zent(L)$.

Let $(u,u)$ act on $N_1$ by $y\otimes n\mapsto uyu^{-1}\otimes n$ for $y\in Q$ and $n\in N_0$. This is compatible with the action of $L_Q$. An element of $\Zent(L)$ acts by the same scalar on $kLe_Q$ and on $k\Norm_L(R)f_Q$, since $f_Q=\br_R(e_Q)$, and $Q$ is abelian. So $(u^2,u^2)\in L_Q$ acts as the identity on $N_1$, and applying the map defined for $(u,u)$ twice also gives the identity. Thus $N_1$ is a $kJ_Q$-module. Let $J_Q$ act on $e_Qk\Cent_G(Q)f_Q$ by $(g,h)x=gxh^{-1}$. As $(u,u)$ acts by $y\otimes n\mapsto uyu^{-1}\otimes n$ also on $kQ\otimes_ke_QkLf_Q$, the map $\varphi$ is $kJ_Q$-linear.

From now on we allow any extension of the action of $L_Q$ on $N_1$ to $J_Q$ and any $kJ_Q$-linear map $\varphi\colon N_1\to e_Qk\Cent_G(Q)f_Q$ which gives a Rickard complex of $(A_Q,B_Q)$-bimodules. Since $\DD Q$ acts trivially on $N_1$, we regard $N_1$ as a $k[J_Q/\DD Q]$-module. Its restriction to $L_Q/\DD Q\iso((Q\times Q)/\DD Q)\times(L\times\Norm_L(R))$ is projective, since $N_0$ is projective and $kQ$ is the regular module of $(Q\times Q)/\DD Q$. Hence $N_1$ is projective over $k[J_Q/\DD Q]$, since $5\nmid|J_Q:L_Q|$.

Let $N_2$ be the $k[G\times H]$-module induced from the $kJ_Q$-module $N_1$. Let $D$ be the complex with the terms $D^{-1}=bN_2c$ and $D^0=bkGc$ and the differential which maps $b((g,h)\otimes v)c$ to $bg\varphi(v)h^{-1}c$ for $g\in G$, $h\in H$ and $v\in N_1$. This differential is well defined, since $\varphi$ is $kJ_Q$-linear. The bimodule $D^0$ is a direct summand of the permutation module on $(G\times H)/\DD H$, and $N_2$ is a direct summand of a direct sum of copies of the permutation module on $(G\times H)/\DD Q$. As $P$ is a Sylow $5$-subgroup of $H$, the terms of $D$ belong to $\cP_1(A,B)$ by Lemma~\ref{g5:ti}(i).

The fixed points of $\DD Q$ on $(G\times H)/\DD Q$ are the elements of $J_Q/\DD Q$. Thus $v\mapsto1\otimes v$ induces an isomorphism from $k[J_Q/\DD Q]$ to the Brauer construction at $\DD Q$ of the $k[G\times H]$-module induced from it. Induction and the Brauer construction are additive, and $N_1$ is projective over $k[J_Q/\DD Q]$. Hence $v\mapsto1\otimes v$ induces an isomorphism $N_1\to N_2(\DD Q)$. As $\br_Q(b)=e_Q$ and $\br_Q(c)=f_Q$ act as the identity on $N_1$, the complex $D_Q$ is isomorphic to the Rickard complex given by $\varphi$. Conjugation with the elements of $H=I$ shows that $D_{Q'}$ is a Rickard complex for every conjugate $Q'$ of $Q$ in $H$. Let $1<Q'\le P$ be a subgroup which is not conjugate to $Q$ in $H$. Then $\DD Q'$ is not contained in a conjugate of $\DD Q$ in $G\times H$, and therefore $(D^{-1})_{Q'}=0$. Moreover $\Cent_G(Q')=\Cent_H(Q')$, by the choice of $Q$ if $|Q'|=5$ and by $C\le H$ if $Q'=P$. So $e_{Q'}=f_{Q'}$, since both blocks are determined by the same condition in Lemma~\ref{lem:pairs}(ii), and $D_{Q'}$ is the bimodule $A_{Q'}=B_{Q'}$ in degree $0$. For $Q'=P$ this is $kCe$ with the action of $J_P$ in Lemma~\ref{lem:vertex}(iii). Hence the image $\cX$ of $D$ in $\Kb(\cP_{>1}(A,B))$ is normalised, and it is invertible by Proposition~\ref{prop:unique}(i).

We take for $D$ the complex used in~\cite[Section~3]{Holloway03}, multiplying each term by $b$ on the left and by $c$ on the right. It has the form just considered, with the differential induced by adjunction as in~\cite[Section~6.2.1]{Rouquier01}. By Lemma~\ref{r2:hat}(ii) $\cX$ is invertible in $\Kb(\smod^\flat(A,B))$. Thus tensoring with $\cX$ and with $\cX\dual$ gives inverse equivalences, and the adjunction maps $A\to D\otimes_BD\dual\to A$ become isomorphisms in $\Kb(\smod^\flat(A,A))$. The composite is an endomorphism of the bimodule $A$ and hence multiplication by an element $z\in\Zent(A)$. As a complex, $A$ is concentrated in degree $0$. Hence its endomorphism ring in $\Kb(\smod^\flat(A,A))$ is its endomorphism ring in $\smod^\flat(A,A)$. Since $A$ is not projective as a bimodule, this ring is a nonzero quotient of the local ring $\Zent(A)$, and the image of $z$ in it is invertible. Hence $z$ is invertible, and $A$ is a direct summand of $D\otimes_BD\dual$ in the homotopy category of complexes of bimodules. Take a minimal complex representing the complement. By the argument before~\eqref{eq:quotientiso} its image in the quotient is minimal. It is also contractible, and hence zero. Thus all terms of this minimal complex are projective bimodules as required in~\cite[p.~117]{Holloway03}.

We regard $(A,B)$-bimodules as $(B^{\op},A^{\op})$-bimodules. Then the image of $D$ in $\Kb(\smod^\flat(B^{\op},A^{\op}))$ is invertible, and $-\otimes_AD$ induces an equivalence $\Dsg(A^{\op})\to\Dsg(B^{\op})$ by Proposition~\ref{prop:diff}(ii) for $B^{\op}$ and $A^{\op}$. This is used in the calculation of the complexes $S_1\otimes_AD,\dots,S_6\otimes_AD$ in~\cite[pp.~113--115]{Holloway03}. By the triangle~\cite[(4.5)]{Holloway03} we have $X_i\iso S_i\otimes_AD$ in $\Dsg(B^{\op})$ for all $i$. Holloway~\cite[pp.~117 and~121]{Holloway03} verified by computer the identities~\cite[(4.3)]{Holloway03} for morphism spaces in the homotopy category. By~\cite[pp.~116--117]{Holloway03} the natural maps from these morphism spaces to those in the derived category are isomorphisms for shifts $m\le0$. Hence the objects $X_1,\dots,X_6$ satisfy conditions (a) and (b) of~\cite[Theorem~4.4]{Holloway03}, that is,~\eqref{eq:orth}. Thus by Lemma~\ref{lem:liftstable} for $A^{\op}$ and $B^{\op}$ with $T=D\dual$ there is a two-sided tilting complex $X_0$ for $A^{\op}$ and $B^{\op}$ with $S_i\otimes_AX_0\dual\iso X_i$ in $\Db(B^{\op})$ for all $i$, and we can take $\Psi=-\otimes_AX_0\dual$.

\proofstep{Let $F\colon\Db(B^{\op})\to\Db(A)$ be the contravariant equivalence $Y\mapsto\Psi^{-1}(Y)\dual$. If $\via{\gamma}{F(T_i)}\iso F(T_i)$ for all $\gamma\in\cA(G,b,P)$ and $i=1,\dots,6$, then~\eqref{eq:strong} holds for $b$.}
The modules $T_1\dual,\dots,T_6\dual$ are the simple left $B$-modules up to isomorphism, and $Z\mapsto F(Z\dual)$ is a $k$-linear equivalence $\Db(B)\to\Db(A)$ of triangulated categories which maps $T_i\dual$ to $F(T_i)$. So the assertion follows from Corollary~\ref{r2:main}(ii) for the inverse of this equivalence.

In the rest of the proof let $\gamma\in\cA(G,b,P)$, and let $\Theta$ be the equivalence $Y\mapsto F^{-1}(\via{\gamma}{F(Y)})$ of triangulated categories from $\Db(B^{\op})$ to itself. An object $Y$ of $\Db(B^{\op})$ is called \emph{fixed} if $\Theta(Y)\iso Y$, that is, if $\via{\gamma}{F(Y)}\iso F(Y)$. By Step~1 we have $F(X_i)\iso S_i\dual$, and the simple left $A$-modules $S_1\dual,\dots,S_6\dual$ have distinct dimensions by~\cite[Section~2]{Holloway03}. Hence $X_i$ is fixed for $i=1,\dots,6$.

\proofstep{The following two statements on fixed objects hold.}
(a) Let $Y\to Y'\to Y''\to Y[1]$ be a triangle in $\Db(B^{\op})$ with $\Hom(Y,Y''[-1])=0$ and $\Hom(Y,Y'')=0$. If $Y'$ and one of $Y$ and $Y''$ are fixed, then all three objects are fixed.

Choose an isomorphism $\Theta(Y')\iso Y'$. The two equalities in (a) also hold with either $Y$ or $Y''$ replaced by its image under $\Theta$, since one is fixed and $\Theta$ is fully faithful. Hence the arrows $Y\to Y'$ and $\Theta(Y)\to Y'$ factor uniquely through each other by the exact sequences of morphism spaces. The two maps between $Y$ and $\Theta(Y)$ are inverse by uniqueness. Thus the two triangles are isomorphic, and in particular $\Theta(Y'')\iso Y''$.

The two vanishing conditions in (a) hold for the triangle of a short exact sequence $0\to Y\to Y'\to Y''\to0$ of modules with $\Hom(Y,Y'')=0$. They also hold for the truncation triangles in which $Y=M[-a]$ for the nonzero cohomology module $M=H^a(Y')$ of lowest degree, or $Y''=M[-a]$ for the nonzero cohomology module $M=H^a(Y')$ of highest degree. We say that removing $M$ from $Y'$ gives $Y''$ in the first case and $Y$ in the second. The resulting object has the same cohomology as $Y'$ in the degrees different from $a$ and no cohomology in degree $a$, and it is fixed if $Y'$ and $M$ are fixed.

(b) If a fixed module has a simple composition factor of multiplicity $1$ and all its other composition factors are fixed, then the simple module is fixed as well. This follows from Lemma~\ref{r2:onefactor} with $\mathcal{L}$ the set of isomorphism classes of the other composition factors.

Let $H_i^j=H^j(X_i)$ for $1\le i\le6$ and $j\in\ZZ$. We use the descriptions of the cohomology modules in~\cite[Appendix~D]{Holloway03}. In both cases we follow the proof in~\cite[Section~4.2]{Holloway03} that $X_1,\dots,X_6$ generate $\Db(B^{\op})$. We denote $T_i$ by $i$. For $J_2$ the module $T_1$ is the trivial module, which is denoted by $k$ in~\cite{Holloway03}. We write radical layers from the head down, separated by vertical bars, with a sum in each layer.

\proofstep{If $G=J_2$, then $T_1,\dots,T_6$ are fixed.}
The objects $X_1,X_2,X_5$ have only one nonzero cohomology module each. Thus the modules
\begin{equation*}
 1,\qquad U=H_2^{-3}=1\,|\,6\,|\,5\,|\,3,\qquad
 V=H_5^{-4}\iso H_4^{-3}=(1+4)\,|\,6\,|\,5\,|\,(2+3)\,|\,5
\end{equation*}
are fixed. Removing $H_3^{-1}=1$ from $X_3$ and $H_4^{-3}\iso V$ from $X_4$ shows that $W=H_3^{-2}=(4+1)\,|\,6\,|\,5\,|\,3$ and $H_4^{-2}=2$ are fixed. The exact sequences~\cite[(D.2) and~(D.3)]{Holloway03} are
\begin{equation*}
 \begin{aligned}
 0&\to (2\,|\,5)\to V\to W\to0,\\
 0&\to 5\to V\to H_6^{-3}\to0 .
 \end{aligned}
\end{equation*}
The module $2\,|\,5$ has head $2$, and $2$ is not a composition factor of $W$. So $\Hom(2\,|\,5,W)=0$, and $2\,|\,5$ is fixed by Step~3(a) and~\cite[(D.2)]{Holloway03}. As $2$ is fixed, $5$ is fixed by Step~3(b). The module $H_6^{-3}=(1+4)\,|\,6\,|\,5\,|\,(2+3)$ has no simple submodule isomorphic to $5$. Indeed such a submodule would map onto the third layer and generate $\rad^2(H_6^{-3})$ by Nakayama's lemma, and the fourth layer would then be zero. Thus $\Hom(5,H_6^{-3})=0$, and $H_6^{-3}$ is fixed by Step~3(a) and~\cite[(D.3)]{Holloway03}. We remove $H_6^{-2}=1$ and then $H_6^{-3}$ from $X_6$ and see that $H_6^{-4}=3$ is fixed. Now $1$, $5$ and $3$ are fixed. The remaining composition factor of $U$ is $6$, and the factors of $W$ are those of $U$ and one copy of $4$. Applying Step~3(b) first to $U$ and then to $W$ shows that $6$ and $4$ are fixed.

\proofstep{If $G=2.J_2$, then $T_1,\dots,T_6$ are fixed.}
The only nonzero cohomology modules of $X_2$ and $X_5$ are respectively
\begin{equation*}
 H_2^{-3}=2,\qquad U=H_5^{-5}=6\,|\,(2+4)\,|\,6\,|\,5\,|\,(1+3).
\end{equation*}
Thus both are fixed. Write
\begin{equation*}
 \begin{aligned}
 N&=H_6^{-2}=(6+2)\,|\,(2+4)\,|\,6\,|\,5\,|\,(1+3), & H_3^{-2}&=4\,|\,6\,|\,5\,|\,3,\\
 M&=H_6^{-1}=6\,|\,(2+4)\,|\,6\,|\,5\,|\,3, & H_4^{-2}&=6\,|\,2 .
 \end{aligned}
\end{equation*}
We follow the argument of Holloway~\cite[p.~121]{Holloway03} for condition~(c) of~\cite[Theorem~4.4]{Holloway03}. We deduce the following three exact sequences from the radical layers in~\cite[Appendix~D]{Holloway03}.
\begin{equation*}
 \begin{aligned}
 0&\to U\to N\to 2\to0,\\
 0&\to 1\to U\to M\to0,\\
 0&\to H_3^{-2}\to M\to H_4^{-2}\to0 .
 \end{aligned}
\end{equation*}
To prove these sequences, we first reduce to modules for a split extension of $P$ by a dihedral group. By~\cite[Section~2]{Holloway03} the modules $T_1,\dots,T_4$ have dimension $1$ and $T_5,T_6$ have dimension $2$. Let $\chi$ be the linear character of $H$ afforded by $T_2$. We tensor all the modules over $k$ with the one-dimensional module affording $\chi^{-1}$. This is an exact equivalence and preserves radical layers. Since the modules belong to the same block of $kH$, the group $\Zent(G)$ acts on all of them by the same character. Thus it acts trivially after tensoring. We retain the names of the modules, so that $T_2$ now denotes the trivial module.

With $\bar{G}$ and $\bar{P}$ as in Step~1 we have $H/\Zent(G)\iso\Norm_{\bar{G}}(\bar{P})$. Indeed the inverse image of $\Norm_{\bar{G}}(\bar{P})$ normalises $P$, since $P$ is the unique Sylow $5$-subgroup of $P\Zent(G)$. By~\cite[Section~2]{Holloway03} the group $\Norm_{\bar{G}}(\bar{P})$ is a semidirect product of $\bar{P}$ by the dihedral group $D_{12}$ of order $12$. Identifying $\bar{P}$ with $P$, we therefore work with right modules for $P\rtimes D_{12}$. Let $r$ be a rotation of order $6$ and $s$ a reflection in $D_{12}$.

Let $J=\rad(kP)$. The group $D_{12}$ acts on $kP$ by conjugation on the right. Its action on $J/J^2\iso k\otimes_{\FF_5}P$ is faithful, since $\Cent_G(P)=P\times\Zent(G)$ by Step~1. As $s$ conjugates $r$ to $r^{-1}$, the two eigenvalues of $r$ on $J/J^2$ are $\lambda$ and $\lambda^{-1}$ for a primitive sixth root of unity $\lambda$ in $k$. We say that a vector has weight $a\in\ZZ/6$ if $r$ acts on it as multiplication by $\lambda^a$. Since $5\nmid12$, we can lift a basis of $J/J^2$ to elements $x,y$ of $J$ of weights $1,-1$ interchanged by $s$. They commute since $P$ is abelian. They generate $J$ as an ideal by Nakayama's lemma. Since $J$ is nilpotent, their monomials together with $1$ span $kP$.

For every right $k[P\rtimes D_{12}]$-module $W$ we have $\rad(W)=WJ$, since $J$ is nilpotent and $kD_{12}$ is semisimple. For each $j\ge0$ multiplication gives a surjection of $kD_{12}$-modules
\begin{equation*}
 (WJ^j/WJ^{j+1})\otimes_k(J/J^2)\longrightarrow WJ^{j+1}/WJ^{j+2}.
\end{equation*}
Since $(wx)r=(wr)(r^{-1}xr)$ for $w\in W$, multiplication by $x$ raises the weight by $1$. Multiplication by $y$ lowers it by $1$.

The layers of $H_4^{-2}$ show that $T_6\otimes_k(J/J^2)$ has the trivial quotient $T_2$. This gives a nonzero map from $J/J^2$ to the contragredient of $T_6$. It is an isomorphism since the target is simple and both modules have dimension $2$. Thus $T_6$ has weights $1,-1$. The two simple $kD_{12}$-modules of dimension $2$ correspond to the two pairs of distinct inverse eigenvalues of $r$, since $s$ interchanges the two eigenspaces in each pair. Hence $T_5$ has weights $2,-2$. On a one-dimensional module the relation $srs=r^{-1}$ allows only the weights $0$ and $3$. The second layer of $U$ is a quotient of $T_6\otimes_k(J/J^2)$, whose weights are $0,2,-2$. Hence $T_4$ has weight $0$. There are exactly two linear characters of weight $0$, since $s$ can act by either sign. These are $T_2$ and $T_4$, so $T_1$ and $T_3$ have weight $3$.

Let $N'$ be the submodule of $N$ generated by a lift of the summand $T_6$ of its head as a $kD_{12}$-submodule. The other summand $T_2$ contributes nothing to $NJ/NJ^2$, since $T_2\otimes_k(J/J^2)$ has weights $1,-1$ and $NJ/NJ^2$ has only weight $0$. Thus $NJ=N'J+NJ^2$, and $NJ=N'J$ by Nakayama's lemma. Hence $N/N'\iso T_2$, and $N'$ has the same radical layers as $U$.

We determine the actions on $N'$, $U$ and $M$ from their radical layers. Let $W$ be any of the three modules. Since $kD_{12}$ is semisimple, we may choose $u,v\in W$ of weights $1,-1$ interchanged by $s$ whose images form a basis of the head. Then $ux,vy\in WJ^3$, since their weights $2,-2$ occur in neither the second nor the third layer. For $j=1,2,3$ the images of $uy^j,vx^j$ therefore span $WJ^j/WJ^{j+1}$. Indeed, since $x$ and $y$ commute, a monomial of degree $j$ divisible by $x$ sends $u$ into $WJ^{j+2}$, and one divisible by $y$ sends $v$ into $WJ^{j+2}$. Since $WJ^j/WJ^{j+1}$ has dimension $2$, the two images form a basis. The last layer $WJ^4$ has only weight $3$. Since $uy^3$ and $vx^3$ have weights $-2$ and $2$, the weight $2$ space of $WJ^3$ is spanned by $vx^3$. It follows that $ux=a vx^3$ for some $a\in k$, and applying $s$ gives $vy=a uy^3$. Replacing $u,v$ by $u-a vx^2,v-a uy^2$ preserves the weights and the action of $s$ and gives $ux=vy=0$.

For $W=N'$ and $W=U$ the vectors $uy^4,vx^4$ span the two-dimensional last layer. Hence the vectors $uy^j,vx^j$ for $0\le j\le4$ form a basis in each case. In both bases $s$ interchanges the two vectors for each $j$, and $r$ acts according to their weights. The actions of $x$ and $y$ are determined by $ux=vy=0$, commutativity and $WJ^5=0$. Thus $N'\iso U$, which proves the first sequence. For $W=M$ the vectors $uy^4,vx^4$ span the one-dimensional last layer $T_3$. Sending the basis vectors of $U$ to the corresponding vectors of $M$ commutes with the actions of $x,y,r,s$ and thus gives a surjective module homomorphism. It induces isomorphisms on the first four layers and a surjection $T_1\oplus T_3\to T_3$ on the last. Hence its kernel is isomorphic to $T_1$. This proves the second sequence.

For the third sequence let $u,v$ be the generators just chosen for $M$. The element $s$ interchanges $uy$ and $vx$. Thus one of $uy+vx$ and $uy-vx$ spans a copy of $T_4$ in $MJ$. Let $h$ be this vector and let $M'$ be the submodule it generates. The images of $hx$ and $hy$ span $MJ^2/MJ^3$, since $ux=vy=0$. Hence $M'J=MJ^2$ by Nakayama's lemma. It follows that the radical layers of $M'$ are those of $H_3^{-2}$, and the layers of $M/M'$ are those of $H_4^{-2}$.

The layers $T_6\,|\,T_2$ determine the quotient up to isomorphism. Indeed, after a choice of a $kD_{12}$-complement to the radical, the action of $J$ is given by a surjection $T_6\otimes_k(J/J^2)\to T_2$. This map is unique up to a scalar since $T_6$ is dual to the simple module $J/J^2$. Rescaling the identification of the radical with $T_2$ absorbs this scalar. Hence $M/M'\iso H_4^{-2}$.

For $W=M'$ or $H_3^{-2}$ let $w$ span a $kD_{12}$-submodule lifting its head $T_4$. We have $wxy=0$, since $wxy$ has weight $0$ and this weight is absent from $WJ^2$. Thus $wx,wy$ and $wx^2,wy^2$ give bases of the second and third layers. The vectors $wx^3,wy^3$ span the last layer $T_3$. For $i=3,4$ let $\varepsilon_i$ be the scalar by which $s$ acts on $T_i$. Then $\varepsilon_3 wx^3=(wx^3)s=\varepsilon_4 wy^3$, so both vectors are nonzero and their ratio is determined. Hence the actions of $x,y,r,s$ on the basis $w,wx,wy,wx^2,wy^2,wx^3$ agree for the two modules. Thus $M'\iso H_3^{-2}$, which proves the third sequence. Tensoring with the module affording $\chi$ gives the three sequences for the original modules. We resume the original notation.

The nonzero cohomology module of $X_6$ of lowest degree is $N$ in degree $-2$. Let $Y$ be the cone of the composite of the inclusion $U[2]\to N[2]$ from the first sequence and the truncation map $N[2]\to X_6$. By the long exact sequence of cohomology the nonzero cohomology modules of $Y$ are $2$ in degree $-2$ and $M$ in degree $-1$. Hence $\Hom(U[2],Y[-1])=0$ and $\Hom(U[2],Y)\iso\Hom(U,2)=0$, since $U$ has head $6$. So $Y$ is fixed by Step~3(a). As $2$ is fixed, $M$ is fixed by Step~3(a). The simple module $1$ is not a composition factor of $M$. So $\Hom(1,M)=0$, and $1$ is fixed by Step~3(a) and the second sequence.

Removing $H_3^{-4}$ and $H_3^{-3}$, both isomorphic to $U$, successively from $X_3$ shows that $H_3^{-2}$ is fixed. This module has head $4$, and $4$ is not a composition factor of $H_4^{-2}$. So $\Hom(H_3^{-2},H_4^{-2})=0$, and $H_4^{-2}$ is fixed by Step~3(a) and the third sequence. As $2$ is fixed, $6$ is fixed by Step~3(b). Removing $H_4^{-2}$ from $X_4$ gives $H_4^{-3}[3]$. Hence $H_4^{-3}$ is fixed. By~\cite[Appendix~D]{Holloway03} we have
\begin{equation*}
 H_4^{-3}\iso H_1^{-2}=6\,|\,(2+4)\,|\,6\,|\,5\,|\,1 .
\end{equation*}
So $H_1^{-2}$ is fixed. We remove it from $X_1$ and see that $H_1^{-1}=4\,|\,6$ is fixed. Now $1$, $2$ and $6$ are fixed. We apply Step~3(b) to $H_1^{-1}$, to $H_1^{-2}$ and to $H_3^{-2}$ in this order. It follows that $4$, then $5$ and then $3$ are fixed.
\end{proof}

\subsection{Proofs of the main theorems}

\begin{proof}[Proof of Theorem~\textup{\ref{th:relative}}]
Suppose that~\eqref{eq:strong} does not hold for $b$. We apply Theorem~\ref{th:main} with $G_0=G$ and the class $\mathcal{D}$ of all groups isomorphic to direct factors of $P$. Every group isomorphic to a direct factor of a group in $\mathcal{D}$ belongs to $\mathcal{D}$, and the class $\mathcal{I}$ contains $(G,b)$. So there is a pair $(J,b_J)$ in $\mathcal{I}$ such that~\eqref{eq:strong} does not hold for $b_J$ and $(|J:\Zent(J)|,|J|)$ is least in the lexicographic order. Let $P_J$ be a defect group of $b_J$ and $S=J/\Zent(J)$. By Theorem~\ref{th:main} the group $J$ is quasisimple, $\Zent(J)$ is cyclic of order prime to $p$, the block $b_J$ lies over a faithful linear character of $\Zent(J)$, and $P_J$ is not cyclic. The simple group $S$ is isomorphic to a section of $G$, and $P_J$ is isomorphic to a direct factor of $P$. If $(J,b_J)$ were isomorphic to a pair in Table~\ref{tab:list} for the prime $p$, then~\eqref{eq:strong} would hold for this pair by Proposition~\ref{list:ninelist}, by Proposition~\ref{list:jtwo} or by hypothesis, and hence for $b_J$. So this is not the case.

By Theorem~\ref{g5:all}(i) the prime $p$ is odd. The classification of the finite simple groups shows that $S$ is an alternating group, a sporadic group or a simple group of Lie type in the sense of~\cite[Definition~2.2.8]{GLS98}. The commutator subgroup of ${}^2\mathsf{F}_4(2)$ is a group of Lie type in this sense. By Theorem~\ref{g5:all}(ii) the group $S$ is not alternating, and by Proposition~\ref{prop:enumeration} it is not sporadic. So $S$ is a simple group of Lie type, and Proposition~\ref{g3:list}(i) holds for $J$ and $b_J$. Let $\ell$, $\mathbf{X}$, $F$, $X$, $\mu$ and $\hat{b}_J$ be as in this item, and let $Z_0$ be the kernel of $\mu$. Then $J\iso X/Z_0$ and $Z_0\le\Zent(X)$.

We verify the hypotheses of Theorem~\ref{g4:main} for $X$, $Z_0$ and the block of $k[X/Z_0]$ that corresponds to $b_J$. As $X$ is quasisimple, we have $\Zent(X/Z_0)=\Zent(X)/Z_0$, and it follows that $X/\Zent(X)\iso S$ and $|X:\Zent(X)|=|J:\Zent(J)|$. Let $L$ be a finite group such that $|L:\Zent(L)|<|J:\Zent(J)|$ and $L/\Zent(L)$ is isomorphic to a section of $S$, and let $b_L$ be a block of $kL$ with a defect group isomorphic to $P_J$. This defect group belongs to $\mathcal{D}$. The group $L/\Zent(L)$ is isomorphic to a section of $G$, because $S$ is isomorphic to a section of $G$. Thus $(L,b_L)$ belongs to $\mathcal{I}$, and~\eqref{eq:strong} holds for $b_L$ by the choice of $(J,b_J)$. By Proposition~\ref{g3:list}(i) the prime $p$ is bad for $\mathbf{X}$, or the defect groups of $\hat{b}_J$ are not abelian. Hence~\eqref{eq:strong} holds for $b_J$ by Theorem~\ref{g4:main}, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{th:first}}]
(i) For simple groups $S'$ and $S$ we write $S'\preceq S$ if $S'$ is isomorphic to a section of $S$. This relation is reflexive and transitive. By the subgroup lists and the table of sections of sporadic groups in~\cite[pp.~97, 163, 170, 191, 217 and~238]{Atlas85}, we have
\begin{equation}\label{eq:sections}
\begin{aligned}
 &\mathsf{G}_2(4)\preceq\mathrm{Suz}\preceq\mathrm{Co}_1,\qquad\Omega_8^+(2)\preceq\mathrm{Fi}_{22}\preceq\mathrm{Fi}_{23}\preceq\mathrm{Fi}_{24}',\\
 &\Omega_8^+(2)\preceq\mathsf{F}_4(2)\preceq{}^2\mathsf{E}_6(2)\preceq\mathbb{B}\preceq\mathbb{M} .
\end{aligned}
\end{equation}
Let $(J,b_J)$ be a pair for the prime $p$ in Table~\ref{tab:list} that is not marked by a dagger. Then $p\in\{3,5,7,11\}$, and by these relations $S'\preceq J/\Zent(J)$ for one of the groups $S'$ that are listed for $p$ in Theorem~\ref{th:first}. As $S'$ is not isomorphic to a section of $G$, the group $J/\Zent(J)$ is not isomorphic to a section of $G$. So the hypothesis of Theorem~\ref{th:relative} is satisfied for every block of $kG$ with an abelian defect group, and~\eqref{eq:strong} holds for all these blocks.

(ii) Let $k'$ be an algebraic closure of $k_0$. We apply~(i) with $k$ the algebraic closure of $\FF_p$ in $k'$. The image of $\ob$ in $k'G$ is a sum of blocks of $k'G$, and these belong to $kG$, because $k$ is algebraically closed. Let $b$ be one of them. By Theorem~\ref{th:descent} the group $P$ is a defect group of $b$. So~\eqref{eq:strong} holds for $b$ by~(i), and there is a splendid Rickard complex as in~(ii) by Theorem~\ref{th:descent}.
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:firstfactor}}]
Let $b$ be a block of $kG$ with a defect group isomorphic to $P$. By the classification of finite abelian groups for every integer $t\ge1$ the group $P$ has a direct factor isomorphic to $(C_p)^t$ if and only if $t\le m$. Let $\mathcal{T}$ be the set of pairs defined in Theorem~\ref{th:relative}. By Proposition~\ref{prop:enumeration} the defect groups of $b_J$ for $(J,b_J)\in\mathcal{T}$ are elementary abelian of order $p^2$ or $81$, where the order $81$ occurs only for $p=3$. Thus for $m<2$ there is no pair $(J,b_J)\in\mathcal{T}$ for which a defect group of $b_J$ is isomorphic to a direct factor of $P$.

Suppose that $m\ge2$. Theorem~\ref{th:first} applies unless $p=3$ and $m\in\{2,3\}$. In this case the defect groups of the principal block of $\mathrm{O'N}$ have rank $4>m$. Hence they are not isomorphic to direct factors of $P$. For every other pair $(J,b_J)\in\mathcal{T}$ the group $J/\Zent(J)$ is isomorphic to $\mathrm{Fi}_{24}'$ or has a section isomorphic to $\mathsf{F}_4(2)$ by~\eqref{eq:sections}. Thus $J/\Zent(J)$ cannot be isomorphic to a section of $G$.

Consequently~\eqref{eq:strong} holds for $b$ by Theorem~\ref{th:first} or Theorem~\ref{th:relative}. For~(ii) let $\ob$ and $D$ be as in the corollary, and let $k'$ be an algebraic closure of $k_0$. We apply~(i) with $k$ the algebraic closure of $\FF_p$ in $k'$. Let $b$ be a block of $kG$ with $b\,\overline{\ob}=b$ in $k'G$, where $\overline{\ob}$ is the image of $\ob$ in $k_0G$. By Theorem~\ref{th:descent} the group $D$ is a defect group of $b$. Since $D\iso P$, condition~\eqref{eq:strong} holds for $b$ by~(i). Thus (ii) follows from Theorem~\ref{th:descent}.
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:first}}]
For $p=2$ and $p\ge13$ there is no condition on $G$ in Theorem~\ref{th:first}. The order of every section of $G$ divides $|G|$. By~\cite[pp.~240--242]{Atlas85} the orders of $\mathrm{O'N}$, $\mathrm{Fi}_{24}'$ and $\mathsf{F}_4(2)$ are divisible by $5$ and by $7$. The orders of $\mathsf{G}_2(4)$, $\mathrm{He}$ and $\Omega_8^+(2)$ are divisible by $7$. Those of $\mathrm{Co}_1$, $\mathrm{Th}$ and $\mathsf{F}_4(2)$ are divisible by $13$, and that of $\mathbb{M}$ by $71$. Hence $G$ satisfies the hypothesis of Theorem~\ref{th:first}.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{th:full}}]
Let $\mathcal{T}$ be the set of pairs defined in Theorem~\ref{th:relative} for the prime $p$. By~\cite[Theorem~1.1]{Zha26}, condition~\eqref{eq:strong} holds for every pair in $\mathcal{T}$. Hence the hypothesis of Theorem~\ref{th:relative} holds for every finite group and every block with abelian defect groups. This proves \textup{(i)}.

For \textup{(ii)} take an algebraic closure $k'$ of $k_0$ and identify $k$ with the algebraic closure of $\FF_p$ in $k'$. Let $\overline{\ob}$ be the image of $\ob$ in $k_0G$. The block idempotents of $kG$ sum to $1$, so there is a block $b$ of $kG$ such that $b\overline{\ob}\ne0$. Since $b$ remains primitive in the centre of $k'G$, we have $b\overline{\ob}=b$. By Theorem~\ref{th:descent}, $P$ is a defect group of $b$. Apply \textup{(i)} to $b$ and then Theorem~\ref{th:descent} to obtain \textup{(ii)}.
\end{proof}
\subsection{Computer calculations}\label{list:calculations}

Calculations with GAP~4.16.0~\cite{GAP} are used for Proposition~\ref{prop:enumeration} and for Theorem~\ref{g5:l34}. The GAP character table library CTblLib~1.3.11~\cite{CTblLib} is used for Table~\ref{tab:list}, for Propositions~\ref{prop:enumeration}, \ref{list:alt8} and~\ref{list:ninelist} and for Theorems~\ref{g5:l34} and~\ref{list:nine}. In Theorems~\ref{g4:criterion} and~\ref{list:nine} we use the explicit calculations of Craven and Rouquier~\cite[Section~5]{CR13} for perverse equivalences.

We also use results of other authors obtained by computer calculations. In Theorem~\ref{g5:l34} we use the stable equivalence of M\"uller and Schaps~\cite[Section~2.4]{MS08} for the faithful $3$-blocks of $4.M_{22}$ and the calculation of the images of the simple modules in~\cite[Section~3.1]{MS08}. In Proposition~\ref{list:jtwo} we use the calculations of Holloway~\cite[Sections~2 to~4 and Appendices~C and~D]{Holloway03}, including the radical layers of the cohomology modules in both cases and the sequences (D.2) and (D.3) for the principal block. In Proposition~\ref{g5:tits} we use the calculations of Robbins~\cite[Section~3 and Appendices~A and~B]{Robbins08}. Another example is the Morita equivalence of Koshitani, M\"uller and Noeske~\cite[Theorem~1.5]{KMN11} in Theorem~\ref{g5:ptwo}. In Proposition~\ref{list:ninelist} we use the Morita equivalence of Koshitani, Kunugi and Waki~\cite[p.~639]{KKW04} for $\mathrm{He}$. We also use the isomorphisms of source algebras obtained by the same authors~\cite[Corollary~0.3]{KKW02} for $\mathrm{O'N}$ and~\cite[p.~639]{KKW04} for $\mathrm{Suz}$ and by Koshitani and M\"uller~\cite[Theorem~1.4]{KM10} for $\mathrm{HN}$. For $2.\mathrm{HS}$ the isomorphism of source algebras is due to Koshitani, M\"uller and Noeske~\cite[Theorem~1.5]{KMN13}. For $J_4$ and $\mathrm{Co}_1$ see~\cite[Theorem~1.2]{KMN14} and~\cite[Theorem~1.5]{KMN15}, respectively. For $p\ge13$ the proofs of Theorems~\ref{th:relative} and~\ref{th:first} do not use GAP, its character table library or any of the results cited in this subsection that depend on computer calculations.

\section{Corollaries}

The corollaries apply to every block which satisfies~\eqref{eq:strong} and has abelian defect groups. We use the following hypothesis except in Corollary~\ref{cor:weights}.

\begin{hypothesis}\label{hyp:cor}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$ and $(K,\OO,k_0)$ a $p$-modular system such that $k_0$ and $k$ are subfields of an algebraically closed field $k'$. Let $G$ be a finite group, $\ob$ a block of $\OO G$ with an abelian defect group $P$, $\overline{\ob}$ the image of $\ob$ in $k_0G$ and $H=\Norm_G(P)$. We denote by $\oc$ the block of $\OO H$ whose image in $k_0H$ is $\overline{\oc}=\br_P(\overline{\ob})$. Let $b$ be a block of $kG$ with $b\,\overline{\ob}=b$ in $k'G$, and suppose that~\eqref{eq:strong} holds for $b$.
Let $\overline{K}$ be an algebraic closure of $K$, and let $\overline{\QQ}_p$ be the algebraic closure of $\QQ_p$ in $\overline{K}$. We denote by $\Irr(\ob)$ and $\Irr(\oc)$ the sets of irreducible characters of $G$ and $H$ over $\overline{K}$ that belong to $\ob$ and $\oc$. A character $\chi\in\Irr(\ob)$ has height zero if $\chi(1)_p=|G:P|_p$, and $\chi'\in\Irr(\oc)$ has height zero if $\chi'(1)_p=|H:P|_p$. Let $\cA_p(G,P)$ be the group of all pairs $(\alpha,\tau)$ with $\alpha\in\Aut(G)$, $\alpha(P)=P$ and $\tau\in\Gal(\overline{\QQ}_p/\QQ_p)$. It acts on $\overline{\QQ}_pG$ and $\overline{\QQ}_pH$ by $(\alpha,\tau)(\sum a_gg)=\sum\tau(a_g)\alpha(g)$, and on the characters of $G$ and $H$ over $\overline{K}$ by $\via{(\alpha,\tau)}{\chi}(g)=\tau(\chi(\alpha^{-1}(g)))$.
\end{hypothesis}

By Proposition~\ref{cor:descentterms}(i) the blocks $\beta$ of $kG$ with $\beta\,\overline{\ob}=\beta$ are conjugate to $b$ under powers of $\Frob$, and $P$ is a defect group of each of them. The block $\oc$ exists by Brauer's first main theorem.

\begin{corollary}\label{cor:broue}
Assume Hypothesis~\textup{\ref{hyp:cor}}. Then the following hold.
\begin{enumerate}
\item The bounded derived categories of $\OO G\ob$ and $\OO H\oc$ are equivalent as $\OO$-linear triangulated categories, and those of $k_0G\overline{\ob}$ and $k_0H\overline{\oc}$ are equivalent as $k_0$-linear triangulated categories.
\item The $\OO$-algebras $\Zent(\OO G\ob)$ and $\Zent(\OO H\oc)$ are isomorphic.
\item If $K$ is a splitting field for all subgroups of $G$, then $\ob$ and $\oc$ are isotypic in the sense of\/~\textup{\cite[Definition~9.5.1]{Linck18}}.
\end{enumerate}
\end{corollary}
\begin{proof}
Let $T$ be a complex as in~\eqref{eq:strong}, and let $X$ be a complex as in Corollary~\ref{cor:normalised} for $T$. Let $k_1$, $\OO_1$ and $Y$ be as in Proposition~\ref{cor:descentterms} for this $X$, and let $Y_\OO=\OO\otimes_{\OO_1}Y$. By part~(ii) of this proposition the complex $Y_\OO$ is a splendid Rickard complex of $(\OO G\ob,\OO H\oc)$-bimodules, and by reduction the two homotopy equivalences in Definition~\ref{def:splendidO} hold also for $k_0\otimes_\OO Y_\OO$. Since the terms are projective on both sides, tensoring with these complexes and their duals gives (i). Tensoring on the left with $Y_\OO$ and on the right with its dual gives an equivalence of homotopy categories of bimodules taking $\OO H\oc$ to $\OO G\ob$. The endomorphism rings of these objects are the centres. This proves (ii).

(iii) Since $K$ splits every cyclic subgroup of $G$, it contains a root of unity whose order is the exponent of $G$. The residue field $k_2$ of the ring generated by this root over $\ZZ_p$ is a finite subfield of $k_0$ and of $k$. By Brauer's theorem it is a splitting field for all subgroups of $G$. Thus for every subgroup $U$ of $G$ the blocks of $kU$ and the blocks of $k_0U$ are the blocks of $k_2U$. In particular $\overline{\ob}=b$ and $k_1\subseteq k_2$. We assume the notation~\eqref{eq:notation}.

Let $i_0$ be a primitive idempotent of $(k_2Gb)^P$ with $\br_P(i_0)e\ne0$, and let $j_0$ be a primitive idempotent of $(k_2Hc)^P$ with $\br_P(j_0)e\ne0$. We show that $i_0$ and $j_0$ remain primitive over $k$ and over $k_0$. The homomorphism $\br_P$ maps the local algebra $i_0(k_2G)^Pi_0$ onto the nonzero algebra $\br_P(i_0)k_2C\br_P(i_0)$. As $k_2$ is a splitting field for $C$, the quotient of each of these two algebras by its radical is $k_2$. Hence $i_0(kG)^Pi_0$ and $i_0(k_0G)^Pi_0$ are local. For $j_0$ the image of the local algebra $j_0(k_2H)^Pj_0$ is $\br_P(j_0)k_2C\br_P(j_0)$, since $\Cent_H(P)=C$. Thus $j_0(kH)^Pj_0$ and $j_0(k_0H)^Pj_0$ are also local. So $i_0$ and $j_0$ are source idempotents for $(P,e)$ over $k$.

Since $\overline{\ob}=b$, by Proposition~\ref{cor:descentterms}(ii) we have $k\otimes_{\OO_1}Y\iso X$. By Corollary~\ref{cor:normalised}(ii) and Lemma~\ref{lem:vertex}(i), over $k$ each term is a summand of a sum of modules $kGi_0\otimes_{kR}j_0kH$ with $R\le P$. Let $V_2$ be a term of $k_2\otimes_{\OO_1}Y$. The inclusion and projection which exhibit $k\otimes_{k_2}V_2$ as such a summand are defined over some finite extension $k_3$ of $k_2$. Restriction of scalars to $k_2$ shows that $V_2^{\oplus [k_3:k_2]}$ is a direct summand of a direct sum of modules $k_2Gi_0\otimes_{k_2R}j_0k_2H$ with $R\le P$. Hence this holds for $V_2$ itself. We extend scalars to $k_0$. Since the reduction maps $(\OO G)^P\to(k_0G)^P$ and $(\OO H)^P\to(k_0H)^P$ are surjective, $i_0$ and $j_0$ lift to primitive idempotents $i$ of $(\OO G\ob)^P$ and $j$ of $(\OO H\oc)^P$. The modules $\OO Gi\otimes_{\OO R}j\OO H$ are summands of the permutation modules $\OO G\otimes_{\OO R}\OO H$ since $i,j$ commute with $R$. Let $V$ be a term of $Y_\OO$. Its reduction is a direct summand of the reduction of a direct sum of such modules. The inclusion and the projection lift to maps over $\OO$ by~\eqref{eq:permlift} with $\Lambda=\OO$. The composite of the two lifts on $V$ reduces to the identity and is invertible by Lemma~\ref{lem:lift}(i). Thus each term of $Y_\OO$ is a direct summand of a direct sum of modules $\OO Gi\otimes_{\OO R}j\OO H$ with $R\le P$. Hence $iY_\OO j$ is splendid for the source algebras by~\cite[p.~297]{Linck18}. For $U\le P$ we have $\br_U(i_0)e_U=\br_U(i_0)\ne0$ and $\br_U(j_0)f_U=\br_U(j_0)\ne0$ by Lemma~\ref{lem:source}(i) over $k$. These identities hold over $k_2$ and hence over $k_0$, since the blocks $e_U$ of $k\Cent_G(U)$ and $f_U$ of $k\Cent_H(U)$ are defined over $k_2$. Thus the lifts $i,j$ determine the pairs $(U,e_U),(U,f_U)$. By Lemma~\ref{lem:pairs}(iii) conjugation between such pairs in either group is induced on the subgroups by elements of $I$. Conversely $I$ permutes both families of pairs. Thus the two fusion systems on $P$ are equal. Hence $\ob$ and $\oc$ are isotypic by~\cite[Theorem~9.7.7(ii)]{Linck18}.
\end{proof}

For a sufficiently large field $K$, Corollary~\ref{cor:broue}(i) answers a question of Brou\'e~\cite[Question~6.2]{Broue90} for the block $\ob$, and Brou\'e's conjecture~\cite[Conjecture~6.1]{Broue90} for $\ob$ follows from Corollary~\ref{cor:broue}(iii). Brou\'e formulates both with the stabiliser of a maximal Brauer pair in place of $H$. This makes no difference, since the block of this stabiliser and $\oc$ are Morita equivalent and have the same source algebras by~\cite[pp.~46--47]{Linck18}.

\begin{corollary}\label{cor:characters}
Assume Hypothesis~\textup{\ref{hyp:cor}}. Then there are a bijection $\Irr(\ob)\to\Irr(\oc)$, $\chi\mapsto\chi'$, and a map $\varepsilon\colon\Irr(\ob)\to\{1,-1\}$ such that the following hold.
\begin{enumerate}
\item An element $\gamma$ of $\cA_p(G,P)$ maps $\Irr(\ob)$ onto itself if and only if it maps $\Irr(\oc)$ onto itself. In this case $(\via{\gamma}{\chi})'=\via{\gamma}{(\chi')}$ and $\varepsilon(\via{\gamma}{\chi})=\varepsilon(\chi)$ for all $\chi\in\Irr(\ob)$.
\item Let $\chi\in\Irr(\ob)$. Then $K(\chi')=K(\chi)$ and $\QQ_p(\chi')=\QQ_p(\chi)$. Let $L$ be one of the fields $K(\chi)$ and $\QQ_p(\chi)$, and let $V$ and $V'$ be the simple modules over $LG$ and $LH$ whose characters are multiples of $\chi$ and $\chi'$. Then the $L$-algebras $\End_{LG}(V)$ and $\End_{LH}(V')$ are isomorphic.
\item We have $\varepsilon(\chi)\chi(1)\equiv|G:H|\,\chi'(1)$ modulo $p\,|G:P|_p$ for all $\chi\in\Irr(\ob)$. In particular, $\chi$ has height zero if and only if $\chi'$ has height zero.
\end{enumerate}
\end{corollary}
\begin{proof}
Let $T$ be a complex as in~\eqref{eq:strong}, and let $X$ be a complex as in Corollary~\ref{cor:normalised} for $T$. Let $k_1$, $\zeta$, $\OO_1$ and $Y$ be as in Proposition~\ref{cor:descentterms} for this $X$.

\proofstep{The equivalence gives the bijection and the signs in \textup{(i)}.}
Let $L$ be a field between $\QQ_p(\zeta)$ and $\overline{K}$. As $Y$ is a splendid Rickard complex, $L\otimes_{\OO_1}Y$ gives an $L$-linear equivalence from the bounded derived category of $LH\oc$ to that of $LG\ob$. Since both algebras are semisimple, the indecomposable objects are the shifts of the simple modules. Hence for every simple $LH\oc$-module $V'$ there are a simple $LG\ob$-module $V$ and an integer $n$ with
\begin{equation}\label{eq:simple}
 Y\otimes_{\OO_1H}V'\iso V[n] ,
\end{equation}
and $V'\mapsto V$ gives a bijection between the isomorphism classes of simple modules. For $L=\overline{\QQ}_p$ let $\chi$ and $\chi'$ be the characters of $V$ and $V'$, respectively. The inverse bijection on characters is $\chi\mapsto\chi'$, and we take $\varepsilon(\chi)=(-1)^n$.

Let $\gamma=(\alpha,\tau)\in\cA_p(G,P)$. Since $\tau(\zeta)$ is a power of $\zeta$, the automorphism $\tau$ restricts to an automorphism of $\OO_1$. Hence $\gamma$ acts on $\OO_1G$ and $\OO_1H$ as in Proposition~\ref{cor:descentterms}(ii). Over $\overline{K}$ each block is the sum of the primitive central idempotents corresponding to its irreducible characters. Thus $\gamma$ maps $\Irr(\ob)$ onto itself if and only if $\gamma(\ob)=\ob$, and it maps $\Irr(\oc)$ onto itself if and only if $\gamma(\oc)=\oc$. The two conditions are equivalent by Brauer's first main theorem~\cite[Theorem~6.7.6(i)]{Linck18} over $\OO_1$, since $\gamma$ preserves $P$ and commutes with $\br_P$. In that case twisting~\eqref{eq:simple} gives the same formula with $\via{\gamma}{V'}$ and $\via{\gamma}{V}$ by Proposition~\ref{cor:descentterms}(ii). This proves (i).

\proofstep{Assertion \textup{(ii)} holds.}
For the rest of the proof let $\chi\in\Irr(\ob)$ and let $\chi'$ be its image under the bijection of Step~1. Any $\tau\in\Gal(\overline{\QQ}_p/\QQ_p)$ fixing $\chi$ or $\chi'$ fixes the block containing it, since each irreducible character belongs to exactly one block over $\OO_1$. Thus it fixes both characters by (i). It also fixes $\zeta$, since it fixes $\ob$ and hence the residue field $k_1$ pointwise by its definition. Consequently
\begin{equation*}
 \QQ_p(\zeta)\subseteq\QQ_p(\chi)=\QQ_p(\chi').
\end{equation*}
Take $L$ equal to this common field or its compositum with $K$. If the character of $V'$ is a multiple of $\chi'$, then extension to $\overline{K}$ in~\eqref{eq:simple} shows that the character of $V$ is the same multiple of $\chi$. Since the equivalence is fully faithful and commutes with shifts, it induces an isomorphism $\End_{LH}(V')\iso\End_{LG}(V)$ of $L$-algebras.

\proofstep{Assertion \textup{(iii)} follows by comparing $Y$ with induction.}
Write $X'=k\otimes_{\OO_1}Y$ and $U=kG\overline{\oc}$. Every indecomposable direct summand of a term of $X'$ or of the module $U$ has a vertex contained in $\DD P$, for $U$ by induction from $kH\overline{\oc}$. Let $\varphi$ and $r$ be as in Proposition~\ref{cor:descentterms}(i). By Proposition~\ref{cor:descentterms}(ii) we have $X'\iso\bigoplus_{0\le l<r}\via{\varphi^l}{X}$. By part~(i) of this proposition $\overline{\ob}$ is the sum of the blocks $\varphi^l(b)$ with $0\le l<r$. Hence $\overline{\oc}=\br_P(\overline{\ob})$ is the sum of the idempotents $\varphi^l(\br_P(b))$. The Brauer construction commutes with the twists by the powers of $\varphi$. Thus by Corollary~\ref{cor:normalised}(iii) we have
\begin{equation*}
 X'(\DD P)\hs k\Cent_G(P)\overline{\oc}=U(\DD P).
\end{equation*}
The last equality holds since $\overline{\oc}\in k\Cent_G(P)$. The sums of the even and odd terms of $X'$ have isomorphic Brauer constructions at $\DD P$ after adding $U$ to the odd sum, since the contractible cone of the homotopy equivalence has isomorphic even and odd sums. By Lemma~\ref{lem:maps}(iii) the direct sum of the indecomposable direct summands with vertex $\DD P$ of the even terms of $X'$ is isomorphic to the direct sum of those of $U$ and of the odd terms of $X'$.

Each remaining indecomposable direct summand has a vertex $\DD R$ with $R<P$. Hence it is a direct summand of $k[(G\times H)/\DD R]\iso kG\otimes_{kR}kH$ by Section~\ref{sec:perm}. Choose a finite extension of $\QQ_p(\zeta)$ with ring of integers $\OO'$ and an $\OO'H$-lattice $W$ of character $\chi'$. By taking a further finite unramified extension if necessary, we may choose $\OO'$ such that all these decompositions, isomorphisms and splittings are defined over its residue field. By~\eqref{eq:permlift} with $\Lambda=\OO'$ and Lemma~\ref{lem:lift}(i) every $p$-permutation module over the residue field of $\OO'$ lifts to a $p$-permutation module over $\OO'$, and this lift is unique up to isomorphism. Hence the direct sum of the indecomposable direct summands with vertex $\DD P$ of the even terms of $\OO'\otimes_{\OO_1}Y$ is isomorphic to the direct sum of those of $\OO'G\oc$ and of the odd terms of $\OO'\otimes_{\OO_1}Y$. Every other indecomposable direct summand of these modules is a direct summand of $\OO'G\otimes_{\OO'R}\OO'H$ for some $R<P$, since its complement in the reduction lifts as well.

We tensor over $\OO'H$ with $W$. By~\eqref{eq:simple} the alternating sum of the ranks of the terms of $Y\otimes_{\OO_1H}W$ is $\varepsilon(\chi)\chi(1)$. The module $\OO'G\oc\otimes_{\OO'H}W\iso\Ind_H^GW$ has rank $|G:H|\chi'(1)$. In the difference $\varepsilon(\chi)\chi(1)-{|G:H|}\,\chi'(1)$ the contributions of the lifts of the summands with vertex $\DD P$ cancel. So it is a sum of integers $\pm t$, where $t$ is the rank of a direct summand of $\Ind_R^G\Res_R^HW$ for some $R<P$. Let $a$ be an $\OO'G$-linear projection of $\Ind_R^G\Res_R^HW$ onto this summand. Its trace is $t$. Write $\Ind_R^G\Res_R^HW$ as the direct sum of the submodules $g\otimes W$ over $\OO'$ for $gR\in G/R$. The diagonal components of $a$ have the same trace, since the action of $G$ permutes these summands transitively and $a$ is $\OO'G$-linear. Thus $t\in |G:R|\OO'$, and $|G:R|_p$ divides the integer $t$. As $R<P$, we have $p\,|G:P|_p\mid t$. This proves the congruence. The two degrees are divisible by $|G:P|_p$ and $|H:P|_p$, respectively. Division of the congruence by $|G:P|_p$ gives
\begin{equation*}
 \varepsilon(\chi)\frac{\chi(1)}{|G:P|_p}\equiv |G:H|_{p'}\frac{\chi'(1)}{|H:P|_p}\pmod{p} .
\end{equation*}
Since $p\nmid|G:H|_{p'}$, the assertion about height zero follows.
\end{proof}

The endomorphism algebras in Corollary~\ref{cor:characters}(ii) are central division algebras over the common field of values. Thus the bijection preserves Schur indices and Brauer classes over the fields of values for both $K$ and $\QQ_p$. For a sufficiently large field $K$, Corollary~\ref{cor:characters}(iii) implies the stronger form of the Alperin--McKay conjecture due to Isaacs and Navarro~\cite[Conjecture~B]{IN02} for $\ob$.

Turull's conjecture~\cite[Conjecture~B]{Tur08} on the Alperin--McKay bijection, in the stronger form of~\cite[p.~80]{Tur13}, concerns all blocks with the same defect group $P$. First let $\ob$ be one such block over the ring of integers of a sufficiently large finite extension of $\QQ_p$. Suppose that~\eqref{eq:strong} holds for its reduction. Take the bijection $\chi\mapsto\chi'$ and the map $\varepsilon$ of Corollary~\ref{cor:characters}. By Corollary~\ref{cor:characters}(ii) we have $\QQ_p(\chi)=\QQ_p(\chi')$ for corresponding characters $\chi$ and $\chi'$, and the two division algebras over this common field have the same Brauer class. For a character $\chi$ of height zero, dividing the congruence in~(iii) by $|G:P|_p$ gives $\varepsilon(\chi)\chi(1)_{p'}\equiv |G:H|_{p'}\chi'(1)_{p'}$ modulo $p$. Hence $(|G|/\chi(1))_{p'}^2\equiv (|H|/\chi'(1))_{p'}^2$ modulo $p$.

Fix a sufficiently large finite Galois extension of $\QQ_p$, and consider all blocks $\ob$ with defect group $P$ over its ring of integers for which~\eqref{eq:strong} holds for their reductions $b$ in $kG$. For each such $b$ the action of $\tau\in\Gal(\overline{\QQ}_p/\QQ_p)$ on its coefficients is given by a power of $\Frob$. Twisting the complex by this power gives~\eqref{eq:strong} for the conjugate block, since the twist commutes with every pair in $\cA(G,b,P)$ and the stabilisers agree. Choose one representative of each orbit of $\Gal(\overline{\QQ}_p/\QQ_p)$ on these blocks. Extend its bijection to the orbit by $\via{(1,\tau)}{\chi}\mapsto\via{(1,\tau)}{\chi'}$ for $\tau\in\Gal(\overline{\QQ}_p/\QQ_p)$. This is well defined by Corollary~\ref{cor:characters}(i), and it maps the characters of each block to characters of its Brauer correspondent. Field automorphisms preserve degrees and carry isomorphic division algebras to isomorphic division algebras. The union of these bijections on characters of height zero gives a bijection as in Turull's conjecture if~\eqref{eq:strong} holds for all blocks of $kG$ with defect group $P$.

Kessar and Linckelmann~\cite[Theorem~1.3]{KL18} proved that a virtual Morita equivalence between blocks of group algebras over $\OO$ given by a virtual bimodule and its dual induces a bijection with signs that commutes with $\Gal(\overline{K}/K)$. Boltje~\cite[Theorem~1.4]{Bol24} proved that splendid Rickard equivalences over $\ZZ_p$ imply the stronger forms of the Alperin--McKay conjecture due to Isaacs and Navarro, to Navarro, and to Turull. Since $P$ is abelian, all characters in $\Irr(\ob)$ and $\Irr(\oc)$ have height zero by a theorem of Kessar and Malle~\cite[Theorem~1.1]{KM13}. In Corollary~\ref{cor:characters}(iii) the preservation of height zero follows directly from the congruence of degrees.

\begin{corollary}\label{cor:navarro}
Assume Hypothesis~\textup{\ref{hyp:cor}}. Let $n$ be a positive multiple of $|G|$, and let $\zeta_n\in\overline{\QQ}_p$ be a root of unity of order $n$. Let $\mathcal{H}_n$ be the group of all $\sigma\in\Gal(\QQ(\zeta_n)/\QQ)$ for which there is an integer $u\ge0$ such that $\sigma(\xi)=\xi^{p^u}$ for all roots of unity $\xi$ whose order divides $n$ and is prime to $p$. The pairs $(\alpha,\sigma)$ with $\alpha\in\Aut(G)$, $\alpha(P)=P$ and $\sigma\in\mathcal{H}_n$ act on the characters of $G$ and $H$ over $\overline{K}$ by $\via{(\alpha,\sigma)}{\chi}(g)=\sigma(\chi(\alpha^{-1}(g)))$. Then the following hold.
\begin{enumerate}
\item There is a bijection $\Irr(\ob)\to\Irr(\oc)$ which maps the characters of height zero onto the characters of height zero and commutes with all these pairs $(\alpha,\sigma)$ that map $\Irr(\ob)$ onto itself.
\item For every $\sigma\in\mathcal{H}_n$ the pair $(1,\sigma)$ fixes the same number of characters of height zero in $\Irr(\ob)$ and in $\Irr(\oc)$.
\end{enumerate}
\end{corollary}
\begin{proof}
Write $n=p^sm$ with $p\nmid m$. The extensions of $\QQ_p$ generated by the roots of unity of orders $p^s$ and $m$ are totally ramified and unramified, respectively. So they are linearly disjoint, and the restriction to $\QQ(\zeta_n)$ gives an isomorphism from $\Gal(\QQ_p(\zeta_n)/\QQ_p)$ onto $\mathcal{H}_n$. Thus every $\sigma\in\mathcal{H}_n$ extends to $\tau\in\Gal(\overline{\QQ}_p/\QQ_p)$. Since all character values lie in $\QQ(\zeta_n)$, (i) follows from Corollary~\ref{cor:characters}(i) and~(iii). If $\sigma$ stabilises $\Irr(\ob)$, then (ii) follows from (i). Otherwise $\tau$ fixes neither $\ob$ nor $\oc$ over the ring $\OO_1$ of Proposition~\ref{cor:descentterms} by Corollary~\ref{cor:characters}(i). Hence neither set has a fixed point.
\end{proof}

If $K$ contains a root of unity of order $|G|$, then Corollary~\ref{cor:navarro}(ii) is Navarro's stronger form of the Alperin--McKay conjecture~\cite[Conjecture~B]{Nav04} for the block $\ob$. Kessar and Linckelmann~\cite{KL18} proved that a virtual Morita equivalence over the ring $\OO_1$ of Proposition~\ref{cor:descentterms} given by a virtual bimodule and its dual implies this conjecture.

\begin{definition}\label{def:weights}
Let $p$ be a prime, $k$ an algebraic closure of $\FF_p$, $G$ a finite group and $b$ a block of $kG$ with defect group $P$. A \emph{$b$-weight} is a pair $(Q,W)$ with the following properties. The group $Q$ is a $p$-subgroup of $G$ and $W$ is a simple $k\Norm_G(Q)$-module on which $Q$ acts trivially. The module $W$ is projective over $k[\Norm_G(Q)/Q]$ and satisfies $\br_Q(b)W=W$. We take $W$ up to isomorphism, and $G$ acts on the set of $b$-weights by conjugation. The group $\cA(G,b,P)$ of Section~\textup{\ref{sec:results}} acts by twisting as in~\eqref{eq:twistdef}. An element $\gamma$ maps a simple $kGb$-module $V$ to $\via{\gamma}{V}$ and a $b$-weight $(Q,W)$ to $(\gamma(Q),\via{\gamma}{W})$. The twist $\via{\gamma}{W}$ is a $k\Norm_G(\gamma(Q))$-module defined by the restriction of $\gamma$ to $k\Norm_G(Q)$.
\end{definition}

\begin{corollary}\label{cor:weights}
Let $p$, $k$, $G$, $b$ and $P$ be as in Definition~\ref{def:weights}, and suppose that $P$ is abelian and that~\eqref{eq:strong} holds for $b$. Then for each $\gamma\in\cA(G,b,P)$ there is a bijection from the isomorphism classes of simple $kGb$-modules onto the $G$-conjugacy classes of $b$-weights which commutes with $\gamma$.
\end{corollary}
\begin{proof}
We assume the notation~\eqref{eq:notation} and fix $\gamma\in\cA(G,b,P)$.

\proofstep{The map $W\mapsto(P,W)$ gives a bijection from simple $kHc$-modules up to isomorphism onto $G$-conjugacy classes of $b$-weights.}
For such $W$ the normal $p$-subgroup $P$ acts trivially. The image of $kHc$ in $k[H/P]$ is a semisimple direct factor by Lemma~\ref{lem:kuelshammer}(i). Thus $W$ is projective over $k[H/P]$. The map is injective since $\Norm_G(P)=H$.

Conversely let $(Q,W)$ be a $b$-weight. Choose a block $e'$ of $k\Cent_G(Q)$ with $e'W\ne0$. Then $e'\br_Q(b)=e'$. By Lemma~\ref{lem:pairs}(ii) and~(v) we may assume after conjugation in $G$ that $Q\le P$ and that $e'$ has defect group $P$. Since $Q\le P$ is abelian, $Q$ is central in $\Cent_G(Q)$. The restriction of $W$ to $\Cent_G(Q)/Q$ is projective, and it is semisimple by Clifford's theorem. By Lemma~\ref{lem:quotient}(ii) the image of $e'$ in $k[\Cent_G(Q)/Q]$ is a block with defect group $P/Q$. It acts as the identity on a simple projective summand of this restriction and hence has defect zero. Thus $P=Q$ and $cW=W$.

\proofstep{There is a bijection between the isomorphism classes of simple $A$-modules and those of simple $B$-modules which commutes with $\gamma$.}
The Rickard equivalence induces an isomorphism of the Grothendieck groups of the bounded derived categories. By~\eqref{eq:strong} this isomorphism commutes with twisting by $\gamma$, since twisting commutes with tensor products. For each algebra the map $[Y]\mapsto\sum_j(-1)^j[H^j(Y)]$ is a $\gamma$-equivariant isomorphism from this group to the Grothendieck group of the category of modules. So for every integer $d\ge1$ the traces of $\gamma^d$ on the two groups are equal. In the bases given by the classes of the simple modules, the two matrices are permutation matrices. Their traces count the isomorphism classes of simple modules fixed by $\gamma^d$. These numbers determine the cycle type of the permutation induced by $\gamma$ on the isomorphism classes of simple modules. So the cycle type is the same for $A$ and for $B$, and the assertion of this step follows. The bijection of Step~1 also commutes with $\gamma$, since $\gamma(P)=P$. The composite of the two bijections has the required property.
\end{proof}

The case $\gamma=1$ is Alperin's weight conjecture for $b$~\cite[p.~371]{Alp87}. The stabiliser of $b$ in $\langle\Frob\rangle$ is cyclic. If $\gamma=(1,\sigma)$ and $\sigma$ generates this stabiliser, then Navarro's conjecture on the Galois action on weights~\cite[p.~1139]{Nav04} in Huang's blockwise form~\cite[Conjecture~2]{Huang24b} holds by Corollary~\ref{cor:weights}. Let $\overline{\QQ}_p$ be an algebraic closure of $\QQ_p$, and fix an isomorphism from its residue field to $k$. The action of the stabiliser of $b$ in $\Gal(\overline{\QQ}_p/\QQ_p)$ on these two finite sets factors through its action on the residue field. There is a finite subfield of $k$ over which $b$, all the simple modules and all the modules occurring in the $b$-weights are defined. Every element of the stabiliser acts on this field as a power of $\Frob$ fixing $b$, hence as a power of $\sigma$. The argument in Step~2 of the proof of Corollary~\ref{cor:weights} is due to Huang~\cite[proof of Theorem~1]{Huang24b}.


\begin{thebibliography}{999}

\bibitem{Alp87}
J.~L.~Alperin, \emph{Weights for finite groups}, Proc. Sympos. Pure Math. \textbf{47} (1987), 369--379.

\bibitem{An98}
J.~An, \emph{The Alperin and Dade conjectures for Ree groups ${}^2F_4(q^2)$ in non-defining characteristics}, J. Algebra \textbf{203} (1998), 30--49.

\bibitem{Asch00}
M.~Aschbacher, \emph{Finite Group Theory}, second ed., Cambridge Stud. Adv. Math., vol.~10, Cambridge University Press, Cambridge, 2000.

\bibitem{Bol24}
R.~Boltje, \emph{The Brou\'e invariant of a $p$-permutation equivalence}, Ann. Represent. Theory \textbf{1} (2024), 517--537.

\bibitem{BD12}
R.~Boltje and S.~Danz, \emph{A ghost ring for the left-free double Burnside ring and an application to fusion systems}, Adv. Math. \textbf{229} (2012), 1688--1733. We use the numbering of arXiv:1104.2244v2, 4~November 2011.

\bibitem{BY22}
R.~Boltje and D.~Y\i lmaz, \emph{Galois descent of equivalences between blocks of $p$-nilpotent groups}, Proc. Amer. Math. Soc. \textbf{150} (2022), 559--573. We use the numbering of arXiv:2102.13149v2, 2~June 2021.

\bibitem{Bon05}
C.~Bonnaf\'e, \emph{Quasi-isolated elements in reductive groups}, Comm. Algebra \textbf{33} (2005), 2315--2337.

\bibitem{BDR17}
C.~Bonnaf\'e, J.-F.~Dat and R.~Rouquier, \emph{Derived categories and Deligne--Lusztig varieties II}, Ann. of Math. (2) \textbf{185} (2017), 609--670.

\bibitem{BR03}
C.~Bonnaf\'e and R.~Rouquier, \emph{Cat\'egories d\'eriv\'ees et vari\'et\'es de Deligne--Lusztig}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{97} (2003), 1--59.

\bibitem{Braden03}
T.~Braden, \emph{Hyperbolic localization of intersection cohomology}, Transform. Groups \textbf{8} (2003), 209--216. We use the numbering of arXiv:math/0202251v5, 29~July 2003.

\bibitem{CTblLib}
T.~Breuer, \emph{CTblLib, the GAP Character Table Library}, Version 1.3.11, 2025, available at \url{https://www.math.rwth-aachen.de/~Thomas.Breuer/ctbllib/}.

\bibitem{Broue90}
M.~Brou\'e, \emph{Isom\'etries parfaites, types de blocs, cat\'egories d\'eriv\'ees}, Ast\'erisque \textbf{181--182} (1990), 61--92.

\bibitem{BMM93}
M.~Brou\'e, G.~Malle and J.~Michel, \emph{Generic blocks of finite reductive groups}, Ast\'erisque \textbf{212} (1993), 7--92.

\bibitem{BM89}
M.~Brou\'e and J.~Michel, \emph{Blocs et s\'eries de Lusztig dans un groupe r\'eductif fini}, J. Reine Angew. Math. \textbf{395} (1989), 56--67.

\bibitem{BP80}
M.~Brou\'e and L.~Puig, \emph{A Frobenius theorem for blocks}, Invent. Math. \textbf{56} (1980), 117--128.

\bibitem{Brundan16}
J.~Brundan, \emph{On the definition of Kac--Moody $2$-category}, Math. Ann. \textbf{364} (2016), 353--372. We use the numbering of arXiv:1501.00350v1, 2~January 2015.

\bibitem{BK03}
J.~Brundan and A.~Kleshchev, \emph{Representation theory of symmetric groups and their double covers}, in \emph{Groups, Combinatorics and Geometry} (Durham, 2001), World Scientific, River Edge, NJ, 2003, 31--53.

\bibitem{BK09}
J.~Brundan and A.~Kleshchev, \emph{Blocks of cyclotomic Hecke algebras and Khovanov--Lauda algebras}, Invent. Math. \textbf{178} (2009), 451--484.

\bibitem{BK26}
J.~Brundan and A.~Kleshchev, \emph{Odd Grassmannian bimodules and derived equivalences for spin symmetric groups}, Selecta Math. (N.S.) \textbf{32} (2026), Paper No.~9. We use the numbering of arXiv:2203.14149v3, 1~September 2025.

\bibitem{Cab88}
M.~Cabanes, \emph{Local structure of the $p$-blocks of $\widetilde{S}_n$}, Math. Z. \textbf{198} (1988), 519--543.

\bibitem{CE04}
M.~Cabanes and M.~Enguehard, \emph{Representation Theory of Finite Reductive Groups}, New Math. Monogr., vol.~1, Cambridge University Press, Cambridge, 2004.

\bibitem{CaR00}
J.~F.~Carlson and R.~Rouquier, \emph{Self-equivalences of stable module categories}, Math. Z. \textbf{233} (2000), 165--178.

\bibitem{Carter85}
R.~W.~Carter, \emph{Finite Groups of Lie Type: Conjugacy Classes and Complex Characters}, Pure Appl. Math., John Wiley \& Sons, Chichester, 1985.

\bibitem{CK12}
S.~Cautis and J.~Kamnitzer, \emph{Braiding via geometric Lie algebra actions}, Compos. Math. \textbf{148} (2012), 464--506.

\bibitem{CL15}
S.~Cautis and A.~D.~Lauda, \emph{Implicit structure in $2$-representations of quantum groups}, Selecta Math. (N.S.) \textbf{21} (2015), 201--244.

\bibitem{CLS20}
S.~Cautis, A.~D.~Lauda and J.~Sussan, \emph{Curved Rickard complexes and link homologies}, J. Reine Angew. Math. \textbf{769} (2020), 87--119.

\bibitem{CK02}
J.~Chuang and R.~Kessar, \emph{Symmetric groups, wreath products, Morita equivalences, and Brou\'e's abelian defect group conjecture}, Bull. London Math. Soc. \textbf{34} (2002), 174--185.

\bibitem{CK18}
J.~Chuang and R.~Kessar, \emph{On perverse equivalences and rationality}, in \emph{European Congress of Mathematics}, Eur. Math. Soc., Z\"urich, 2018, 257--262. We use the numbering of arXiv:1811.01000v1, 2~November 2018.

\bibitem{ChR08}
J.~Chuang and R.~Rouquier, \emph{Derived equivalences for symmetric groups and $\mathfrak{sl}_2$-categorification}, Ann. of Math. (2) \textbf{167} (2008), 245--298.

\bibitem{Atlas85}
J.~H.~Conway, R.~T.~Curtis, S.~P.~Norton, R.~A.~Parker and R.~A.~Wilson, \emph{$\mathbb{ATLAS}$ of Finite Groups}, Clarendon Press, Oxford, 1985.

\bibitem{CR13}
D.~A.~Craven and R.~Rouquier, \emph{Perverse equivalences and Brou\'e's conjecture}, Adv. Math. \textbf{248} (2013), 1--58.

\bibitem{Dade78}
E.~C.~Dade, \emph{Endo-permutation modules over $p$-groups II}, Ann. of Math. (2) \textbf{108} (1978), 317--346.

\bibitem{DL76}
P.~Deligne and G.~Lusztig, \emph{Representations of reductive groups over finite fields}, Ann. of Math. (2) \textbf{103} (1976), 103--161.

\bibitem{DM20}
F.~Digne and J.~Michel, \emph{Representations of Finite Groups of Lie Type}, second ed., London Math. Soc. Stud. Texts, vol.~95, Cambridge University Press, Cambridge, 2020.

\bibitem{Dip90}
R.~Dipper, \emph{On quotients of Hom-functors and representations of finite general linear groups I}, J. Algebra \textbf{130} (1990), 235--259.

\bibitem{DD93}
R.~Dipper and J.~Du, \emph{Harish-Chandra vertices}, J. Reine Angew. Math. \textbf{437} (1993), 101--130.

\bibitem{DH26}
Y.~Du and X.~Huang, \emph{The refined Brou\'e conjecture for RoCK blocks of double covers of symmetric and alternating groups}, arXiv:2510.02147v7, 6~October 2026.

\bibitem{DVV19}
O.~Dudas, M.~Varagnolo and E.~Vasserot, \emph{Categorical actions on unipotent representations of finite unitary groups}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{129} (2019), 129--197.

\bibitem{EKKS14}
C.~W.~Eaton, R.~Kessar, B.~K\"ulshammer and B.~Sambale, \emph{$2$-blocks with abelian defect groups}, Adv. Math. \textbf{254} (2014), 706--735.

\bibitem{ELV23}
M.~Ebert, A.~D.~Lauda and L.~Vera, \emph{Derived superequivalences for spin symmetric groups and odd $\mathfrak{sl}_2$-categorifications}, arXiv:2203.14153v2, 28~June 2023.

\bibitem{En00}
M.~Enguehard, \emph{Sur les $l$-blocs unipotents des groupes r\'eductifs finis quand $l$ est mauvais}, J. Algebra \textbf{230} (2000), 334--377.

\bibitem{Erd82}
K.~Erdmann, \emph{Blocks whose defect groups are Klein four groups: a correction}, J. Algebra \textbf{76} (1982), 505--518.

\bibitem{Eteve26}
A.~Eteve, \emph{On the Brou\'e--Digne--Michel conjectures: disjointness of the cohomology groups}, arXiv:2611.16017v3, 22~November 2026.

\bibitem{Evens91}
L.~Evens, \emph{The Cohomology of Groups}, Clarendon Press, Oxford, 1991.

\bibitem{Fong61}
P.~Fong, \emph{On the characters of $p$-solvable groups}, Trans. Amer. Math. Soc. \textbf{98} (1961), 263--284.

\bibitem{GAP}
The GAP Group, \emph{GAP -- Groups, Algorithms, and Programming}, Version 4.16.0, 2026, available at \url{https://www.gap-system.org/}.

\bibitem{GM20}
M.~Geck and G.~Malle, \emph{The Character Theory of Finite Groups of Lie Type: A Guided Tour}, Cambridge Stud. Adv. Math., vol.~187, Cambridge University Press, Cambridge, 2020.

\bibitem{Gor80}
D.~Gorenstein, \emph{Finite Groups}, second ed., Chelsea Publishing Co., New York, 1980.

\bibitem{GLS98}
D.~Gorenstein, R.~Lyons and R.~Solomon, \emph{The Classification of the Finite Simple Groups, Number 3. Part I, Chapter A: Almost Simple $\mathcal{K}$-Groups}, Math. Surveys Monogr., vol.~40, no.~3, Amer. Math. Soc., Providence, RI, 1998.

\bibitem{Hiss90}
G.~Hiss, \emph{Regular and semisimple blocks of finite reductive groups}, J. London Math. Soc. (2) \textbf{41} (1990), 63--68.

\bibitem{Holloway03}
M.~Holloway, \emph{Brou\'e's conjecture for the Hall--Janko group and its double cover}, Proc. London Math. Soc. (3) \textbf{86} (2003), 109--130.

\bibitem{Holm98}
T.~Holm, \emph{Derived categories, derived equivalences and representation theory}, in Proceedings of the Summer School on Representation Theory of Algebras, Finite and Reductive Groups, Cluj-Napoca, 1998, 33--66.

\bibitem{HL94}
R.~B.~Howlett and G.~I.~Lehrer, \emph{On Harish-Chandra induction and restriction for modules of Levi subgroups}, J. Algebra \textbf{165} (1994), 172--183. We use the numbering of the authors' preprint.

\bibitem{HX18}
W.~Hu and C.~Xi, \emph{Derived equivalences and stable equivalences of Morita type, II}, Rev. Mat. Iberoam. \textbf{34} (2018), 59--110.

\bibitem{HZZ24}
X.~Hu, K.~Zhang and Y.~Zhou, \emph{Brou\'e's abelian defect group conjecture for blocks with cyclic hyperfocal subgroups}, Bull. Lond. Math. Soc. \textbf{56} (2024), 2188--2211.

\bibitem{HZ22}
X.~Hu and Y.~Zhou, \emph{Blocks with cyclic hyperfocal subgroups}, J. Algebra \textbf{609} (2022), 734--763.

\bibitem{Huang23}
X.~Huang, \emph{Descent of equivalences for blocks with Klein four defect groups}, J. Algebra \textbf{614} (2023), 898--905. We use the numbering of arXiv:2106.03809v6, 15~October 2021.

\bibitem{Huang24a}
X.~Huang, \emph{Descent of splendid Rickard equivalences in alternating groups}, J. Algebra \textbf{658} (2024), 277--293.

\bibitem{Huang24b}
X.~Huang, \emph{Virtual Morita equivalences and Brauer character bijections}, Arch. Math. (Basel) \textbf{123} (2024), 117--121.

\bibitem{HLZ23}
X.~Huang, P.~Li and J.~Zhang, \emph{The strengthened Brou\'e abelian defect group conjecture for $\mathrm{SL}(2,p^n)$ and $\mathrm{GL}(2,p^n)$}, J. Algebra \textbf{633} (2023), 114--137.

\bibitem{HLZ24}
X.~Huang, P.~Li and J.~Zhang, \emph{Descent of splendid Rickard equivalences in $\mathrm{GL}_n(q)$}, J. Pure Appl. Algebra \textbf{228} (2024), Paper No.~107711. We use the numbering of arXiv:2302.12129v3, 9~June 2024.

\bibitem{Hum06}
J.~E.~Humphreys, \emph{Modular Representations of Finite Groups of Lie Type}, London Math. Soc. Lecture Note Ser., vol.~326, Cambridge University Press, Cambridge, 2006.

\bibitem{Hum86}
J.~F.~Humphreys, \emph{Blocks of projective representations of the symmetric groups}, J. London Math. Soc. (2) \textbf{33} (1986), 441--452.

\bibitem{IN02}
I.~M.~Isaacs and G.~Navarro, \emph{New refinements of the McKay conjecture for arbitrary finite groups}, Ann. of Math. (2) \textbf{156} (2002), 333--344.

\bibitem{JSZ05}
B.~T.~Jensen, X.~Su and A.~Zimmermann, \emph{Degenerations for derived categories}, J. Pure Appl. Algebra \textbf{198} (2005), 281--295. We use the numbering of arXiv:math/0409570v1, 29~September 2004.

\bibitem{Juc74}
A.~Jucys, \emph{Symmetric polynomials and the center of the symmetric group ring}, Rep. Math. Phys. \textbf{5} (1974), 107--112.

\bibitem{KK12}
S.-J.~Kang and M.~Kashiwara, \emph{Categorification of highest weight modules via Khovanov--Lauda--Rouquier algebras}, Invent. Math. \textbf{190} (2012), 699--742. We use the numbering of arXiv:1102.4677v4, 5~February 2012.

\bibitem{KKO14}
S.-J.~Kang, M.~Kashiwara and S.-J.~Oh, \emph{Supercategorification of quantum Kac--Moody algebras II}, Adv. Math. \textbf{265} (2014), 169--240.

\bibitem{KKT16}
S.-J.~Kang, M.~Kashiwara and S.~Tsuchioka, \emph{Quiver Hecke superalgebras}, J. Reine Angew. Math. \textbf{711} (2016), 1--54. We use the numbering of arXiv:1107.1039v2, 18~March 2013.

\bibitem{Kes96}
R.~Kessar, \emph{Blocks and source algebras for the double covers of the symmetric and alternating groups}, J. Algebra \textbf{186} (1996), 872--933.

\bibitem{KL18}
R.~Kessar and M.~Linckelmann, \emph{Descent of equivalences and character bijections}, in \emph{Geometric and Topological Aspects of the Representation Theory of Finite Groups}, Springer Proc. Math. Stat., vol.~242, Springer, Cham, 2018, 181--212.

\bibitem{KM13}
R.~Kessar and G.~Malle, \emph{Quasi-isolated blocks and Brauer's height zero conjecture}, Ann. of Math. (2) \textbf{178} (2013), 321--384.

\bibitem{KM25}
R.~Kessar and G.~Malle, \emph{Jordan correspondence and block distribution of characters}, J. Lond. Math. Soc. (2) \textbf{111} (2025), Paper No.~e70076.

\bibitem{KhL10}
M.~Khovanov and A.~D.~Lauda, \emph{A diagrammatic approach to categorification of quantum groups III}, Quantum Topol. \textbf{1} (2010), 1--92.

\bibitem{Kle05}
A.~Kleshchev, \emph{Linear and Projective Representations of Symmetric Groups}, Cambridge Tracts in Math., vol.~163, Cambridge University Press, Cambridge, 2005.

\bibitem{KlL25a}
A.~Kleshchev and M.~Livesey, \emph{RoCK blocks for double covers of symmetric groups and quiver Hecke superalgebras}, Mem. Amer. Math. Soc. \textbf{309} (2025), no.~1564. We use the numbering of arXiv:2201.06870v4, 30~November 2022.

\bibitem{KlL25b}
A.~Kleshchev and M.~Livesey, \emph{RoCK blocks for double covers of symmetric groups over a complete discrete valuation ring}, Ann. Represent. Theory \textbf{2} (2025), 85--171.

\bibitem{KK01}
S.~Koshitani and N.~Kunugi, \emph{The principal $3$-blocks of the $3$-dimensional projective special unitary groups in non-defining characteristic}, J. Reine Angew. Math. \textbf{539} (2001), 1--27.

\bibitem{KK02}
S.~Koshitani and N.~Kunugi, \emph{Brou\'e's conjecture holds for principal $3$-blocks with elementary abelian defect group of order $9$}, J. Algebra \textbf{248} (2002), 575--604.

\bibitem{KKW02}
S.~Koshitani, N.~Kunugi and K.~Waki, \emph{Brou\'e's conjecture for non-principal $3$-blocks of finite groups}, J. Pure Appl. Algebra \textbf{173} (2002), 177--211.

\bibitem{KKW04}
S.~Koshitani, N.~Kunugi and K.~Waki, \emph{Brou\'e's abelian defect group conjecture for the Held group and the sporadic Suzuki group}, J. Algebra \textbf{279} (2004), 638--666.

\bibitem{KM10}
S.~Koshitani and J.~M\"uller, \emph{Brou\'e's abelian defect group conjecture holds for the Harada--Norton sporadic simple group $\mathrm{HN}$}, J. Algebra \textbf{324} (2010), 394--429. We use the numbering of arXiv:0906.5124v1, 28~June 2009.

\bibitem{KMN11}
S.~Koshitani, J.~M\"uller and F.~Noeske, \emph{Brou\'e's abelian defect group conjecture holds for the sporadic simple Conway group $\mathrm{Co}_3$}, J. Algebra \textbf{348} (2011), 354--380.

\bibitem{KMN13}
S.~Koshitani, J.~M\"uller and F.~Noeske, \emph{Brou\'e's abelian defect group conjecture holds for the double cover of the Higman--Sims sporadic simple group}, J. Algebra \textbf{376} (2013), 152--173. We use the numbering of arXiv:1206.0358v1, 2~June 2012.

\bibitem{KMN14}
S.~Koshitani, J.~M\"uller and F.~Noeske, \emph{Brou\'e's abelian defect group conjecture for the sporadic simple Janko group $J_4$ revisited}, J. Algebra \textbf{398} (2014), 434--447. We use the numbering of arXiv:1212.2775v1, 12~December 2012.

\bibitem{KMN15}
S.~Koshitani, J.~M\"uller and F.~Noeske, \emph{Brou\'e's abelian defect group conjecture and $3$-decomposition numbers of the sporadic simple Conway group $\mathrm{Co}_1$}, J. Pure Appl. Algebra \textbf{219} (2015), 142--160. We use the numbering of arXiv:1309.7153v1, 27~September 2013.

\bibitem{Ku85}
B.~K\"ulshammer, \emph{Crossed products and blocks with normal defect groups}, Comm. Algebra \textbf{13} (1985), 147--168.

\bibitem{Ku00}
N.~Kunugi, \emph{Morita equivalent $3$-blocks of the $3$-dimensional projective special linear groups}, Proc. London Math. Soc. (3) \textbf{80} (2000), 575--589.

\bibitem{LSZ25}
P.~Li, P.~Shan and J.~Zhang, \emph{Categorical action for finite classical groups and its applications: Characteristic $0$}, Adv. Math. \textbf{471} (2025), Paper No.~110275.

\bibitem{Linck96}
M.~Linckelmann, \emph{Stable equivalences of Morita type for self-injective algebras and $p$-groups}, Math. Z. \textbf{223} (1996), 87--100.

\bibitem{Linck98}
M.~Linckelmann, \emph{On derived equivalences and local structure of blocks of finite groups}, Turkish J. Math. \textbf{22} (1998), 93--107.

\bibitem{Linck10}
M.~Linckelmann, \emph{Hochschild and block cohomology varieties are isomorphic}, J. Lond. Math. Soc. (2) \textbf{81} (2010), 389--411.

\bibitem{Linck18}
M.~Linckelmann, \emph{The Block Theory of Finite Group Algebras}, vol.~II, London Math. Soc. Stud. Texts, vol.~92, Cambridge University Press, Cambridge, 2018.

\bibitem{LZ24}
Y.~Liu and W.~Zheng, \emph{Enhanced six operations and base change theorem for higher Artin stacks},\newline
arXiv:1211.5948v4, 17~December 2024.

\bibitem{Lu77}
G.~Lusztig, \emph{Irreducible representations of finite classical groups}, Invent. Math. \textbf{43} (1977), 125--175.

\bibitem{MT11}
G.~Malle and D.~Testerman, \emph{Linear Algebraic Groups and Finite Groups of Lie Type}, Cambridge Stud. Adv. Math., vol.~133, Cambridge University Press, Cambridge, 2011.

\bibitem{Mar96}
A.~Marcus, \emph{On equivalences between blocks of group algebras: reduction to the simple components}, J. Algebra \textbf{184} (1996), 372--396.

\bibitem{Mar99}
A.~Marcus, \emph{Derived equivalences and Dade's invariant conjecture}, J. Algebra \textbf{221} (1999), 513--527.

\bibitem{Mar02}
A.~Marcus, \emph{Recent results on Brou\'e's abelian defect group conjecture}, in Proceedings of the Algebra Symposium Cluj-Napoca, EFES, Cluj-Napoca, 2002.

\bibitem{Miller25}
S.~K.~Miller, \emph{Galois descent of splendid Rickard equivalences for blocks of $p$-nilpotent groups}, Proc. Amer. Math. Soc. \textbf{153} (2025), 1893--1902. We use the numbering of arXiv:2405.16061v2, 9~October 2024.

\bibitem{Miller26}
S.~K.~Miller, \emph{On endosplit $p$-permutation resolutions and Brou\'e's conjecture for $p$-solvable groups}, Represent. Theory \textbf{30} (2026), 151--174. We use the numbering of arXiv:2408.04094v3, 4~January 2026.

\bibitem{MS08}
J.~M\"uller and M.~Schaps, \emph{The Brou\'e conjecture for the faithful $3$-blocks of $4.M_{22}$}, J. Algebra \textbf{319} (2008), 3588--3602.

\bibitem{Mur83}
G.~E.~Murphy, \emph{The idempotents of the symmetric group and Nakayama's conjecture}, J. Algebra \textbf{81} (1983), 258--265.

\bibitem{Nav98}
G.~Navarro, \emph{Characters and Blocks of Finite Groups}, London Math. Soc. Lecture Note Ser., vol.~250, Cambridge University Press, Cambridge, 1998.

\bibitem{Nav04}
G.~Navarro, \emph{The McKay conjecture and Galois automorphisms}, Ann. of Math. (2) \textbf{160} (2004), 1129--1140.

\bibitem{Oku97}
T.~Okuyama, \emph{Some examples of derived equivalent blocks of finite groups}, preprint, 1997.

\bibitem{Oku00}
T.~Okuyama, \emph{Derived equivalence in $\mathrm{SL}(2,q)$}, preprint, 2000.

\bibitem{Puig86}
L.~Puig, \emph{The Nakayama conjecture and the Brauer pairs}, in \emph{S\'eminaire sur les groupes finis}, tome~III, Publ. Math. Univ. Paris VII \textbf{25} (1986), 171--189.

\bibitem{Puig88}
L.~Puig, \emph{Nilpotent blocks and their source algebras}, Invent. Math. \textbf{93} (1988), 77--116.

\bibitem{Puig11}
L.~Puig, \emph{Nilpotent extensions of blocks}, Math. Z. \textbf{269} (2011), 115--136.

\bibitem{Rey63}
W.~F.~Reynolds, \emph{Blocks and normal subgroups of finite groups}, Nagoya Math. J. \textbf{22} (1963), 15--32.

\bibitem{Richarz19}
T.~Richarz, \emph{Spaces with $\mathbb{G}_m$-action, hyperbolic localization and nearby cycles}, J. Algebraic Geom. \textbf{28} (2019), 251--289.

\bibitem{Rickard89}
J.~Rickard, \emph{Derived categories and stable equivalence}, J. Pure Appl. Algebra \textbf{61} (1989), 303--317.

\bibitem{Rickard91}
J.~Rickard, \emph{Derived equivalences as derived functors}, J. London Math. Soc. (2) \textbf{43} (1991), 37--48.

\bibitem{Rickard94}
J.~Rickard, \emph{Finite group actions and \'etale cohomology}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{80} (1994), 81--94.

\bibitem{Rickard96}
J.~Rickard, \emph{Splendid equivalences: derived categories and permutation modules}, Proc. London Math. Soc. (3) \textbf{72} (1996), 331--358.

\bibitem{Rickard98a}
J.~Rickard, \emph{The abelian defect group conjecture}, in \emph{Proceedings of the International Congress of Mathematicians (Berlin, 1998)}, Doc. Math. Extra Vol.~II (1998), 121--128.

\bibitem{Rickard98}
J.~Rickard, \emph{Triangulated categories in the modular representation theory of finite groups}, in \emph{Derived Equivalences for Group Rings}, Lecture Notes in Math., vol.~1685, Springer, Berlin, 1998, 177--198.

\bibitem{Rickard02}
J.~Rickard, \emph{Equivalences of derived categories for symmetric algebras}, J. Algebra \textbf{257} (2002), 460--481.

\bibitem{Robbins08}
D.~Robbins, \emph{Brou\'e's abelian defect group conjecture for the Tits group}, arXiv:0807.3105v1, 19~July 2008.

\bibitem{Rouquier98}
R.~Rouquier, \emph{The derived category of blocks with cyclic defect groups}, in \emph{Derived Equivalences for Group Rings}, Lecture Notes in Math., vol.~1685, Springer, Berlin, 1998, 199--220.

\bibitem{Rouquier01}
R.~Rouquier, \emph{Block theory via stable and Rickard equivalences}, in \emph{Modular Representation Theory of Finite Groups} (Charlottesville, VA, 1998), de Gruyter, Berlin, 2001, 101--146.

\bibitem{Rouquier08}
R.~Rouquier, \emph{$2$-Kac--Moody algebras}, arXiv:0812.5023v1, 30~December 2008.

\bibitem{Rouquier12}
R.~Rouquier, \emph{Quiver Hecke algebras and $2$-Lie algebras}, Algebra Colloq. \textbf{19} (2012), 359--410.

\bibitem{Ru22}
L.~Ruhstorfer, \emph{Derived equivalences and equivariant Jordan decomposition}, Represent. Theory \textbf{26} (2022), 542--584.

\bibitem{Ser99}
A.~N.~Sergeev, \emph{The Howe duality and the projective representations of symmetric groups}, Represent. Theory \textbf{3} (1999), 416--434.

\bibitem{Shi75}
K.~Shinoda, \emph{The conjugacy classes of the finite Ree groups of type $F_4$}, J. Fac. Sci. Univ. Tokyo Sect. IA Math. \textbf{22} (1975), 1--15.

\bibitem{Ste68}
R.~Steinberg, \emph{Endomorphisms of linear algebraic groups}, Mem. Amer. Math. Soc. \textbf{80} (1968).

\bibitem{Tay18}
J.~Taylor, \emph{Action of automorphisms on irreducible characters of symplectic groups}, J. Algebra \textbf{505} (2018), 211--246.

\bibitem{Tur08}
A.~Turull, \emph{Strengthening the McKay conjecture to include local fields and local Schur indices}, J. Algebra \textbf{319} (2008), 4853--4868.

\bibitem{Tur13}
A.~Turull, \emph{The strengthened Alperin--McKay conjecture for $p$-solvable groups}, J. Algebra \textbf{394} (2013), 79--91.

\bibitem{W05}
A.~Watanabe, \emph{On perfect isometries for blocks with abelian defect groups and cyclic hyperfocal subgroups}, Kumamoto J. Math. \textbf{18} (2005), 85--92.

\bibitem{Web10}
B.~Webster, \emph{Knot invariants and higher representation theory I: diagrammatic and geometric categorification of tensor products}, arXiv:1001.2020v5, 2~October 2010.

\bibitem{WZZ18}
C.~Wu, K.~Zhang and Y.~Zhou, \emph{Blocks with defect group $\mathbb{Z}_{2^n}\times\mathbb{Z}_{2^n}\times\mathbb{Z}_{2^m}$}, J. Algebra \textbf{510} (2018), 469--498.

\bibitem{Yam99}
M.~Yamaguchi, \emph{A duality of the twisted group algebra of the symmetric group and a Lie superalgebra}, J. Algebra \textbf{222} (1999), 301--327.

\bibitem{Yoshii09}
Y.~Yoshii, \emph{Brou\'e's conjecture for the nonprincipal block of $\mathrm{SL}(2,q)$ with full defect}, J. Algebra \textbf{321} (2009), 2486--2499.

\bibitem{Zha26}
B.~Zhang, \emph{The Kessar--Linckelmann conjecture for sporadic groups and exceptional covering groups},\newline \url{https://hexagonmath.org/2612.12697}.

\bibitem{Zhou15}
Y.~Zhou, \emph{Equivariant splendid Rickard equivalences}, J. Algebra \textbf{422} (2015), 78--88.

\end{thebibliography}
\end{document}